%% file: main.tex
\documentclass[11pt,leqno]{article}
\usepackage[a4paper,left=23mm,right=23mm,top=23mm,bottom=22mm]{geometry}
\input{dirichlet_macros.tex}
\usepackage{longtable}
\usepackage{graphicx,xcolor}
\usepackage[unicode,bookmarksopen=true,bookmarksnumbered=false,hidelinks,plainpages=false,pdfpagelabels,hypertexnames=false,pdfpagemode=UseOutlines,bookmarksopenlevel=0,pageanchor=false]{hyperref}
\usepackage{bookmark}
\newcommand{\DWDocNS}{dirichlet-werke-I-bi}
\makeatletter
\let\dw@orig@Hy@MakeCurrentHrefAuto\Hy@MakeCurrentHrefAuto
\renewcommand{\Hy@MakeCurrentHrefAuto}[1]{\dw@orig@Hy@MakeCurrentHrefAuto{\DWDocNS-#1}}
\makeatother

\definecolor{Ink}{HTML}{182D3E}
\definecolor{Slate}{HTML}{335767}
\definecolor{Bronze}{HTML}{84542B}
\hypersetup{pdftitle={G. Lejeune Dirichlet, Works, Volume I (1889). AI-transcribed original French, Latin and German texts with an English AI translation},pdfsubject={Papers I to XXXVI. Edited by Leopold Kronecker. Generated under the coordination of Floris Alderliefste.},
pdfauthor={G. Lejeune Dirichlet},pdfcreator={pdfLaTeX},pdfdisplaydoctitle=true,pdfstartview=FitH}
\pdftrailerid{}
\input{glyphtounicode}
\colorlet{FlowBlue}{Slate}\colorlet{FlowInk}{Ink}\colorlet{FlowRule}{Slate!42}
\input{flow.tex}
\newcommand{\DTo}[2]{\hyperlink{\DSide-#1}{#2}}
\newcommand{\DMarkPage}[2]{\bookmark[dest=\DSide-#1,level=1]{#2}}
\newcommand{\DPlate}{\noindent\makebox[\linewidth]{%
  \includegraphics[width=.745\linewidth,trim=214bp 653bp 345bp 260bp,clip]{Plate.png}}\par\bigskip}
\newcommand{\DTitle}[2]{\noindent{\sffamily\small\color{Bronze}\textls[125]{#1}\par}\vspace{6pt}{\huge\color{Ink}#2\par}\vspace{9pt}{\color{Bronze}\hrule height .55pt}\vspace{11pt}}
\newcommand{\DSub}[1]{\par\addvspace{11pt}\noindent{\sffamily\bfseries\color{Slate}#1\par}\nobreak}
\newcommand{\Link}[2]{\hyperlink{#1}{\textcolor{Slate}{#2}}}
\newcommand{\Ext}[2]{\href{#1}{\textcolor{Slate}{#2}}}
\newcommand{\DReturn}{{\small\sffamily\Link{dirichlet-werke-I-bi-opening}{Title}\quad\Link{dirichlet-werke-I-bi-contents-a}{Papers I--XVIII}\quad\Link{dirichlet-werke-I-bi-contents-b}{Papers XIX--XXXVI}}}
\renewcommand*{\HyperDestNameFilter}[1]{\ifnum\pdfmatch{^(Doc-Start|table[.])}{#1}>0 \DWDocNS-\fi#1}
\begin{document}

\input{edition.tex}
\def\DSide{dirichlet-werke-I-bi-o}\def\DOther{dirichlet-werke-I-bi-e}
\bookmark[dest=dirichlet-werke-I-bi-o-L0008,level=0]{Part I. AI-transcribed original texts}
\input{original.tex}
\def\DSide{dirichlet-werke-I-bi-e}\def\DOther{dirichlet-werke-I-bi-o}
\bookmark[dest=dirichlet-werke-I-bi-e-L0008,level=0]{Part II. English AI translation}
\input{english.tex}

\input{appendix.tex}
\end{document}

%% file: dirichlet_macros.tex
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsfonts,array}
\usepackage[expansion=false,protrusion=true]{microtype}
\makeatletter
\newcommand{\DPage}[3]{\par\def\DLeaf{#1}\def\DPaper{#2}\def\DFolio{#3}\ignorespaces}
\newcommand{\DHead}[2]{%
  \if\relax\detokenize{#1#2}\relax\else
    \par\begingroup\small\noindent
    \hbox to\linewidth{%
      \ifodd\DLeaf\relax\else\rlap{#1}\fi
      \hfil{#2}\hfil
      \ifodd\DLeaf\relax\llap{#1}\fi}%
    \par\endgroup\nobreak\smallskip
  \fi\ignorespaces}
\newcommand{\DSig}[2]{\par\nobreak\smallskip\noindent
  {\scriptsize #1\hfill #2\hspace*{.14\linewidth}}\par}
\newcommand{\DRule}[1][.22\linewidth]{\par\nobreak\smallskip
  \noindent\makebox[\linewidth]{\rule{#1}{.4pt}}\par\nobreak\smallskip}
\newcommand{\DBand}[1]{\DRule[.74\linewidth]
  \begingroup\centering\small #1\par\endgroup\DRule[.74\linewidth]}
\newcommand{\DMark}[1]{\ifmmode\text{\normalfont #1}\else\mbox{\normalfont #1}\fi}
\newcommand{\DNote}[2]{\par\begingroup\footnotesize\noindent
  \if\relax\detokenize{#1}\relax\else\DMark{#1}\,\fi#2\par\endgroup}

\newcommand{\DRight}[1]{\quad\text{#1}}
\newcommand{\Dmod}[1]{\;(\mathrm{mod.}\,#1)}
\newcommand{\Dimod}[1]{\;(\mathit{mod}\,#1)}
\newcommand{\Dleg}[2]{\left(\frac{#1}{#2}\right)}
\newcommand{\Dsqleg}[2]{\left[\frac{#1}{#2}\right]}
\newcommand{\Dsum}{\mathop{\varSigma}}
\newcommand{\Dprod}{\mathop{\varPi}}
\providecommand{\pdot}{\mathbin{.}}
\newcommand{\D@repeat}[2]{\begingroup\count@=#1\relax
  \ifnum\count@>0 #2\advance\count@ by -1\relax
  \loop\ifnum\count@>0\kern.16em#2\advance\count@ by -1\relax\repeat\fi
  \endgroup}
\newcommand{\Ddots}[1]{\ifmmode\mathinner{\D@repeat{#1}{{.}}}\else\D@repeat{#1}{.}\fi}
\newcommand{\Dcdots}[1]{\ifmmode\mathinner{\D@repeat{#1}{{\cdot}}}\else
  \ensuremath{\Dcdots{#1}}\fi}
\newcommand{\Drowdots}[2]{\leavevmode\hbox to #2{\count@=#1\relax
  \hfil\loop\ifnum\count@>0 .\hfil\advance\count@ by -1\relax\repeat}}
\newcommand{\SourceUncertain}[1]{%
  \ifmmode{#1}^{\dagger}\else#1\textsuperscript{\ensuremath{\dagger}}\fi}
\makeatother

%% file: edition.tex
\begingroup
\color{Ink}\parindent=0pt
\hypertarget{dirichlet-werke-I-bi-opening}{}\bookmark[dest=dirichlet-werke-I-bi-opening,level=0]{G. Lejeune Dirichlet, Works I}
\vspace*{6mm}
{\sffamily\color{Bronze}\small\textls[160]{BERLIN\quad 1889}\par}
\vspace{16pt}
{\fontsize{25}{28}\selectfont G. Lejeune Dirichlet\par}
\vspace{7pt}
{\fontsize{50}{55}\selectfont Works\par}
\vspace{5pt}
{\fontsize{27}{32}\selectfont Volume I\par}
\vspace{16pt}
{\color{Bronze}\hrule height .55pt}
\vspace{16pt}
{\Large Papers I--XXXVI\par}
\vspace{10pt}
{\large Edited by Leopold Kronecker\par}
{\large Berlin, Georg Reimer, 1889\par}
\vspace{18pt}
\vspace{4pt}
\newcommand{\Rule}{{\color{FlowRule}\hrule height .45pt}}
\newcommand{\Series}[1]{{\sffamily\small\bfseries\color{Bronze}\textls[100]{#1}}}
\newcommand{\ReadingChoice}[4]{%
  \par\vskip 12pt\noindent
  \Link{#1}{\hbox to\linewidth{%
    \vbox{\hbox{\fontsize{20}{24}\selectfont #2}%
          \kern 5pt\hbox{\large\color{Ink}#3}}%
    \hfil\raisebox{10pt}{\large\sffamily PDF p.~#4\enspace{\Large\(\longrightarrow\)}}}}%
  \par\vskip 12pt\Rule}
\noindent\Series{READ THE TEXTS}\par\vskip 7pt\Rule
\ReadingChoice{dirichlet-werke-I-bi-o-L0010}{AI-transcribed original texts}
  {French, Latin and German}{\PageFor{dirichlet-werke-I-bi-o-L0010}}
\ReadingChoice{dirichlet-werke-I-bi-e-L0010}{English translations}
  {AI translations of the preface, papers and notes}{\PageFor{dirichlet-werke-I-bi-e-L0010}}
\vskip 12pt
Select a printed page number in the margin to switch languages at that passage.\par
\vskip 22pt
\begin{minipage}[t]{.5\linewidth}\raggedright
\Series{CONTENTS}\par\medskip
\large\Link{dirichlet-werke-I-bi-contents-a}{Papers I--XVIII}\par\smallskip
\Link{dirichlet-werke-I-bi-contents-b}{Papers XIX--XXXVI}\par\smallskip
\Link{dirichlet-werke-I-bi-about}{Sources and contributors}
\end{minipage}\hfill
\begin{minipage}[t]{.44\linewidth}\raggedright
\Series{EDITORIAL APPENDIX}\par\medskip
\large\Link{dirichlet-werke-I-bi-notation}{Notation}\par\smallskip
\Link{dirichlet-werke-I-bi-symbols}{Symbols by paper}\par\smallskip
\Link{dirichlet-werke-I-bi-glossary}{Glossary}\par\smallskip
\Link{dirichlet-werke-I-bi-app-D-bib}{English references}
\end{minipage}\par
\vfill
{\color{Bronze}\hrule height .55pt}\medskip
{\small\textbf{Generated under the coordination of Floris Alderliefste.}\par}
\clearpage
\hypertarget{dirichlet-werke-I-bi-about}{}\bookmark[dest=dirichlet-werke-I-bi-about,level=0]{Sources, contributors and checks}
\DTitle{ABOUT THIS EDITION}{Sources, contributors and checks}
\parskip=6pt
\DSub{The Berlin volume}
G. Lejeune Dirichlet wrote the papers. Leopold Kronecker edited
\textit{G. Lejeune Dirichlet's Werke}, vol.~I (Berlin, Georg Reimer, 1889),
for the Royal Prussian Academy of Sciences. He wrote the preface and
signed his notes K. The two opening memoirs have nearly identical titles.
Paper~I follows the copy found among Dirichlet's papers. Paper~II gives
the version printed in Crelle's \textit{Journal}. Kronecker explains
the distinction in the \Link{dirichlet-werke-I-bi-e-L0013}{preface}.

The \Ext{https://archive.org/details/werkehrsgaufvera01lejeuoft}{University of Toronto copy}
supplies the page sequence and the portrait by Julius Schrader, with photogravure
and printing credited to H.~Riffarth, Berlin. A dagger marks the uncertain
last digit of the artist's date. The \Ext{https://doi.org/10.3931/e-rara-17606}{ETH-Bibliothek Zürich copy, Rar 1513}
and the University of Michigan copy supply further readings. The texts follow the 1889 printing. The
\Ext{https://www.e-rara.ch/i3f/v20/5613694/full/full/0/default.jpg}{errata printed in Volume II} can be consulted separately.

\DSub{Transcription and translation}
For Papers I--IV both languages draw on the AI-produced working texts in
\Ext{https://github.com/KokunoYumeto/modern-latex-manuscripts/blob/8721f0c02561dec619b5ea65872fa5846c6c5565/working-texts/dirichlet.zip}{\textit{modern-latex-manuscripts}},
revision \texttt{8721f0c02561}. They include the September translation of
Paper~IV by ChatGPT Pro, whose effort setting is unrecorded.
The earlier texts were compared with the printed volume. The separate
title pages of Papers II and IV are translated from the print.

The \Link{dirichlet-werke-I-bi-d-provenance}{production note} identifies the AI systems used for the transcription and the English translation. It describes the extent of comparison with the printed volume.

\DSub{Reading the two texts}
The contents tables link to each paper in the language of that table. Select a printed page number in the margin to read the same passage in the other language. The glossary gives the terms in context. The list of symbols distinguishes their uses in different papers.

\DSub{Rights}
The 1889 edition and portrait are in the public domain in the European
Union and the United States. The earlier project and this edition dedicate
any rights they hold in the AI-produced transcription, translation,
corrections and typesetting under \Ext{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0}.
This educational, non-profit edition claims no rights in third-party material
or the digitizations.
\vfill
\DReturn
\clearpage
\endgroup
\begingroup\color{Ink}\parindent=0pt
\hypertarget{dirichlet-werke-I-bi-contents-a}{}\bookmark[dest=dirichlet-werke-I-bi-contents-a,level=0]{Guide to Papers I--XVIII}
\DTitle{CONTENTS}{Papers I--XVIII}
Select a PDF page number below to open either version. In the text, select a printed page number in the margin to switch languages at that passage.\par
\bigskip
\renewcommand{\arraystretch}{1.54}
\begin{tabular*}{\linewidth}{@{}l@{\hspace{9pt}}l@{\extracolsep{\fill}}rr@{}}
{\sffamily\small No.}&{\sffamily\small Subject}&{\sffamily\small Original}&{\sffamily\small English}\\[3pt]
{\color{Bronze}\small I}&{\small Fifth powers, posthumous memoir}&\Link{dirichlet-werke-I-bi-o-L0021}{\PageFor{dirichlet-werke-I-bi-o-L0021}}&\Link{dirichlet-werke-I-bi-e-L0021}{\PageFor{dirichlet-werke-I-bi-e-L0021}}\\
{\color{Bronze}\small II}&{\small Fifth powers, Crelle printing}&\Link{dirichlet-werke-I-bi-o-L0041}{\PageFor{dirichlet-werke-I-bi-o-L0041}}&\Link{dirichlet-werke-I-bi-e-L0041}{\PageFor{dirichlet-werke-I-bi-e-L0041}}\\
{\color{Bronze}\small III}&{\small Linear forms and prime divisors}&\Link{dirichlet-werke-I-bi-o-L0067}{\PageFor{dirichlet-werke-I-bi-o-L0067}}&\Link{dirichlet-werke-I-bi-e-L0067}{\PageFor{dirichlet-werke-I-bi-e-L0067}}\\
{\color{Bronze}\small IV}&{\small Prime divisors of quartic expressions}&\Link{dirichlet-werke-I-bi-o-L0083}{\PageFor{dirichlet-werke-I-bi-o-L0083}}&\Link{dirichlet-werke-I-bi-e-L0083}{\PageFor{dirichlet-werke-I-bi-e-L0083}}\\
{\color{Bronze}\small V}&{\small New proofs in number theory}&\Link{dirichlet-werke-I-bi-o-L0119}{\PageFor{dirichlet-werke-I-bi-o-L0119}}&\Link{dirichlet-werke-I-bi-e-L0119}{\PageFor{dirichlet-werke-I-bi-e-L0119}}\\
{\color{Bronze}\small VI}&{\small Indeterminate analysis}&\Link{dirichlet-werke-I-bi-o-L0125}{\PageFor{dirichlet-werke-I-bi-o-L0125}}&\Link{dirichlet-werke-I-bi-e-L0125}{\PageFor{dirichlet-werke-I-bi-e-L0125}}\\
{\color{Bronze}\small VII}&{\small Definite integrals}&\Link{dirichlet-werke-I-bi-o-L0129}{\PageFor{dirichlet-werke-I-bi-o-L0129}}&\Link{dirichlet-werke-I-bi-e-L0129}{\PageFor{dirichlet-werke-I-bi-e-L0129}}\\
{\color{Bronze}\small VIII}&{\small Convergence of trigonometric series}&\Link{dirichlet-werke-I-bi-o-L0137}{\PageFor{dirichlet-werke-I-bi-o-L0137}}&\Link{dirichlet-werke-I-bi-e-L0137}{\PageFor{dirichlet-werke-I-bi-e-L0137}}\\
{\color{Bronze}\small IX}&{\small Sine and cosine series}&\Link{dirichlet-werke-I-bi-o-L0153}{\PageFor{dirichlet-werke-I-bi-o-L0153}}&\Link{dirichlet-werke-I-bi-e-L0153}{\PageFor{dirichlet-werke-I-bi-e-L0153}}\\
{\color{Bronze}\small X}&{\small Heat}&\Link{dirichlet-werke-I-bi-o-L0181}{\PageFor{dirichlet-werke-I-bi-o-L0181}}&\Link{dirichlet-werke-I-bi-e-L0181}{\PageFor{dirichlet-werke-I-bi-e-L0181}}\\
{\color{Bronze}\small XI}&{\small Reciprocity}&\Link{dirichlet-werke-I-bi-o-L0193}{\PageFor{dirichlet-werke-I-bi-o-L0193}}&\Link{dirichlet-werke-I-bi-e-L0193}{\PageFor{dirichlet-werke-I-bi-e-L0193}}\\
{\color{Bronze}\small XII}&{\small Fourteenth powers}&\Link{dirichlet-werke-I-bi-o-L0209}{\PageFor{dirichlet-werke-I-bi-o-L0209}}&\Link{dirichlet-werke-I-bi-e-L0209}{\PageFor{dirichlet-werke-I-bi-e-L0209}}\\
{\color{Bronze}\small XIII}&{\small Quadratic forms}&\Link{dirichlet-werke-I-bi-o-L0215}{\PageFor{dirichlet-werke-I-bi-o-L0215}}&\Link{dirichlet-werke-I-bi-e-L0215}{\PageFor{dirichlet-werke-I-bi-e-L0215}}\\
{\color{Bronze}\small XIV}&{\small Indeterminate equations}&\Link{dirichlet-werke-I-bi-o-L0239}{\PageFor{dirichlet-werke-I-bi-o-L0239}}&\Link{dirichlet-werke-I-bi-e-L0239}{\PageFor{dirichlet-werke-I-bi-e-L0239}}\\
{\color{Bronze}\small XV}&{\small Summation by definite integrals}&\Link{dirichlet-werke-I-bi-o-L0257}{\PageFor{dirichlet-werke-I-bi-o-L0257}}&\Link{dirichlet-werke-I-bi-e-L0257}{\PageFor{dirichlet-werke-I-bi-e-L0257}}\\
{\color{Bronze}\small XVI}&{\small Summation by definite integrals}&\Link{dirichlet-werke-I-bi-o-L0277}{\PageFor{dirichlet-werke-I-bi-o-L0277}}&\Link{dirichlet-werke-I-bi-e-L0277}{\PageFor{dirichlet-werke-I-bi-e-L0277}}\\
{\color{Bronze}\small XVII}&{\small Eulerian integrals}&\Link{dirichlet-werke-I-bi-o-L0291}{\PageFor{dirichlet-werke-I-bi-o-L0291}}&\Link{dirichlet-werke-I-bi-e-L0291}{\PageFor{dirichlet-werke-I-bi-e-L0291}}\\
{\color{Bronze}\small XVIII}&{\small Least squares}&\Link{dirichlet-werke-I-bi-o-L0299}{\PageFor{dirichlet-werke-I-bi-o-L0299}}&\Link{dirichlet-werke-I-bi-e-L0299}{\PageFor{dirichlet-werke-I-bi-e-L0299}}\\
\end{tabular*}
\vfill
{\color{Bronze}\hrule height .4pt}\medskip
{\small\Link{dirichlet-werke-I-bi-o-L0013}{Preface}\quad\Link{dirichlet-werke-I-bi-o-L0015}{Original contents}\quad\Link{dirichlet-werke-I-bi-e-L0015}{English contents}\quad\Link{dirichlet-werke-I-bi-notation}{Notation}\quad\Link{dirichlet-werke-I-bi-glossary}{Glossary}\par}
\medskip\DReturn
\clearpage\endgroup
\begingroup\color{Ink}\parindent=0pt
\hypertarget{dirichlet-werke-I-bi-contents-b}{}\bookmark[dest=dirichlet-werke-I-bi-contents-b,level=0]{Guide to Papers XIX--XXXVI}
\DTitle{CONTENTS}{Papers XIX--XXXVI}
Select a PDF page number below to open either version. In the text, select a printed page number in the margin to switch languages at that passage.\par
\bigskip
\renewcommand{\arraystretch}{1.54}
\begin{tabular*}{\linewidth}{@{}l@{\hspace{9pt}}l@{\extracolsep{\fill}}rr@{}}
{\sffamily\small No.}&{\sffamily\small Subject}&{\sffamily\small Original}&{\sffamily\small English}\\[3pt]
{\color{Bronze}\small XIX}&{\small Series in two angles}&\Link{dirichlet-werke-I-bi-o-L0303}{\PageFor{dirichlet-werke-I-bi-o-L0303}}&\Link{dirichlet-werke-I-bi-e-L0303}{\PageFor{dirichlet-werke-I-bi-e-L0303}}\\
{\color{Bronze}\small XX}&{\small Arithmetic progression, notice}&\Link{dirichlet-werke-I-bi-o-L0327}{\PageFor{dirichlet-werke-I-bi-o-L0327}}&\Link{dirichlet-werke-I-bi-e-L0327}{\PageFor{dirichlet-werke-I-bi-e-L0327}}\\
{\color{Bronze}\small XXI}&{\small Primes in arithmetic progressions}&\Link{dirichlet-werke-I-bi-o-L0333}{\PageFor{dirichlet-werke-I-bi-o-L0333}}&\Link{dirichlet-werke-I-bi-e-L0333}{\PageFor{dirichlet-werke-I-bi-e-L0333}}\\
{\color{Bronze}\small XXII}&{\small Indeterminate equation and circular functions}&\Link{dirichlet-werke-I-bi-o-L0363}{\PageFor{dirichlet-werke-I-bi-o-L0363}}&\Link{dirichlet-werke-I-bi-e-L0363}{\PageFor{dirichlet-werke-I-bi-e-L0363}}\\
{\color{Bronze}\small XXIII}&{\small Asymptotic laws}&\Link{dirichlet-werke-I-bi-o-L0371}{\PageFor{dirichlet-werke-I-bi-o-L0371}}&\Link{dirichlet-werke-I-bi-e-L0371}{\PageFor{dirichlet-werke-I-bi-e-L0371}}\\
{\color{Bronze}\small XXIV}&{\small Infinite series in number theory}&\Link{dirichlet-werke-I-bi-o-L0377}{\PageFor{dirichlet-werke-I-bi-o-L0377}}&\Link{dirichlet-werke-I-bi-e-L0377}{\PageFor{dirichlet-werke-I-bi-e-L0377}}\\
{\color{Bronze}\small XXV}&{\small Multiple integrals, French account}&\Link{dirichlet-werke-I-bi-o-L0395}{\PageFor{dirichlet-werke-I-bi-o-L0395}}&\Link{dirichlet-werke-I-bi-e-L0395}{\PageFor{dirichlet-werke-I-bi-e-L0395}}\\
{\color{Bronze}\small XXVI}&{\small Multiple integrals, German notice}&\Link{dirichlet-werke-I-bi-o-L0401}{\PageFor{dirichlet-werke-I-bi-o-L0401}}&\Link{dirichlet-werke-I-bi-e-L0401}{\PageFor{dirichlet-werke-I-bi-e-L0401}}\\
{\color{Bronze}\small XXVII}&{\small Multiple integrals, Academy memoir}&\Link{dirichlet-werke-I-bi-o-L0411}{\PageFor{dirichlet-werke-I-bi-o-L0411}}&\Link{dirichlet-werke-I-bi-e-L0411}{\PageFor{dirichlet-werke-I-bi-e-L0411}}\\
{\color{Bronze}\small XXVIII}&{\small Analysis applied to number theory}&\Link{dirichlet-werke-I-bi-o-L0431}{\PageFor{dirichlet-werke-I-bi-o-L0431}}&\Link{dirichlet-werke-I-bi-e-L0431}{\PageFor{dirichlet-werke-I-bi-e-L0431}}\\
{\color{Bronze}\small XXIX}&{\small Property of quadratic forms}&\Link{dirichlet-werke-I-bi-o-L0517}{\PageFor{dirichlet-werke-I-bi-o-L0517}}&\Link{dirichlet-werke-I-bi-e-L0517}{\PageFor{dirichlet-werke-I-bi-e-L0517}}\\
{\color{Bronze}\small XXX}&{\small Complex numbers, shorter account}&\Link{dirichlet-werke-I-bi-o-L0523}{\PageFor{dirichlet-werke-I-bi-o-L0523}}&\Link{dirichlet-werke-I-bi-e-L0523}{\PageFor{dirichlet-werke-I-bi-e-L0523}}\\
{\color{Bronze}\small XXXI}&{\small Complex numbers, longer account}&\Link{dirichlet-werke-I-bi-o-L0529}{\PageFor{dirichlet-werke-I-bi-o-L0529}}&\Link{dirichlet-werke-I-bi-e-L0529}{\PageFor{dirichlet-werke-I-bi-e-L0529}}\\
{\color{Bronze}\small XXXII}&{\small Quadratic forms with complex coefficients}&\Link{dirichlet-werke-I-bi-o-L0553}{\PageFor{dirichlet-werke-I-bi-o-L0553}}&\Link{dirichlet-werke-I-bi-e-L0553}{\PageFor{dirichlet-werke-I-bi-e-L0553}}\\
{\color{Bronze}\small XXXIII}&{\small Theory of numbers}&\Link{dirichlet-werke-I-bi-o-L0639}{\PageFor{dirichlet-werke-I-bi-o-L0639}}&\Link{dirichlet-werke-I-bi-e-L0639}{\PageFor{dirichlet-werke-I-bi-e-L0639}}\\
{\color{Bronze}\small XXXIV}&{\small Homogeneous functions}&\Link{dirichlet-werke-I-bi-o-L0645}{\PageFor{dirichlet-werke-I-bi-o-L0645}}&\Link{dirichlet-werke-I-bi-e-L0645}{\PageFor{dirichlet-werke-I-bi-e-L0645}}\\
{\color{Bronze}\small XXXV}&{\small Continued fractions and applications}&\Link{dirichlet-werke-I-bi-o-L0653}{\PageFor{dirichlet-werke-I-bi-o-L0653}}&\Link{dirichlet-werke-I-bi-e-L0653}{\PageFor{dirichlet-werke-I-bi-e-L0653}}\\
{\color{Bronze}\small XXXVI}&{\small Complex units}&\Link{dirichlet-werke-I-bi-o-L0659}{\PageFor{dirichlet-werke-I-bi-o-L0659}}&\Link{dirichlet-werke-I-bi-e-L0659}{\PageFor{dirichlet-werke-I-bi-e-L0659}}\\
\end{tabular*}
\vfill
{\color{Bronze}\hrule height .4pt}\medskip
{\small\Link{dirichlet-werke-I-bi-o-L0013}{Preface}\quad\Link{dirichlet-werke-I-bi-o-L0015}{Original contents}\quad\Link{dirichlet-werke-I-bi-e-L0015}{English contents}\quad\Link{dirichlet-werke-I-bi-notation}{Notation}\quad\Link{dirichlet-werke-I-bi-glossary}{Glossary}\par}
\medskip\DReturn
\clearpage\endgroup

%% file: original.tex
\ReadBegin{23}%
\def\ThisPrefix{dirichlet-werke-I-bi-o-}%
\def\Twin{dirichlet-werke-I-bi-e-}%
\def\BookName{DIRICHLET}%
\def\LangName{Original}%
\def\TwinName{English}%
\def\FrontKey{dirichlet-werke-I-bi-opening}%
\DMarkPage{L0008}{Portrait}%
\begingroup%
\PrintInfo{\DPage{8}{Front}{}\DHead{}{}}%
\Folio{L0008}{Volume I}{contents-a}{\PrintNumber{L0008}{Fig.}}%
\vspace*{3mm}\DPlate
\noindent\textit{Julius Schrader. \SourceUncertain{1853}}

\begin{center}
\bigskip
{\Large\textit{G. Lejeune. Dirichlet}\par}

\bigskip
{\tiny Photogravure u. Druck v. H. Riffarth. Berlin.\par}
\end{center}%
\par\endgroup%
\clearpage
\DMarkPage{L0010}{General title}%
\begingroup%
\PrintInfo{\DPage{10}{Front}{}\DHead{}{}}%
\Folio{L0010}{Volume I}{contents-a}{\PrintNumber{L0010}{Tit.}}%
\vspace*{25mm}
\begin{center}
{\Huge\textls{G. LEJEUNE DIRICHLET’S}\par}
\medskip
{\Huge\textls{WERKE.}\par}
\end{center}
\DRule
\begin{center}
{\small HERAUSGEGEBEN AUF VERANLASSUNG\par}
{\tiny DER\par}
{\small KÖNIGLICH PREUSSISCHEN AKADEMIE DER WISSENSCHAFTEN.\par}
\end{center}
\DRule
\vspace{4\baselineskip}
\begin{center}
IN ZWEI BÄNDEN.\par
\end{center}
\vspace{3\baselineskip}
\DRule[.7\linewidth]
\begin{center}
{\large\textls{BERLIN.}\par}
{\footnotesize\textls{DRUCK UND VERLAG VON GEORG REIMER.}\par}
{\footnotesize 1889.\par}
\end{center}%
\par\endgroup%
\clearpage
\DMarkPage{L0011}{Volume I}%
\begingroup%
\PrintInfo{\DPage{11}{Front}{}\DHead{}{}}%
\Folio{L0011}{Volume I}{contents-a}{\PrintNumber{L0011}{I}}%
\vspace*{24mm}
\begin{center}
{\Huge\textls{G. LEJEUNE DIRICHLET’S}\par}
\medskip
{\Huge\textls{WERKE.}\par}
\end{center}
\DRule
\begin{center}
{\small HERAUSGEGEBEN AUF VERANLASSUNG\par}
{\tiny DER\par}
{\small KÖNIGLICH PREUSSISCHEN AKADEMIE DER WISSENSCHAFTEN\par}
\medskip
{\tiny VON\par}
\medskip
{\textbf{\textls{L. KRONECKER.}}\par}
\end{center}
\DRule
\vspace{2\baselineskip}
\begin{center}
{\textbf{ERSTER BAND.}\par}
\bigskip
{\footnotesize MIT G. LEJEUNE DIRICHLET’S BILDNISS.\par}
\end{center}
\DRule[.7\linewidth]
\begin{center}
{\large\textls{BERLIN.}\par}
{\footnotesize\textls{DRUCK UND VERLAG VON GEORG REIMER.}\par}
{\footnotesize 1889.\par}
\end{center}%
\par\endgroup%
\clearpage
\DMarkPage{L0013}{Preface by Leopold Kronecker}%
\begingroup%
\PrintInfo{\DPage{13}{Front}{V}\DHead{}{}}%
\Folio{L0013}{Volume I}{contents-a}{\PrintNumber{L0013}{V}}%
\begin{center}
{\LARGE\textls{VORWORT.}\par}
\end{center}
\DRule

Es war anfangs meine Absicht, die sämmtlichen von \textsc{Dirichlet} selbst veröffentlichten Arbeiten, welche in dieser Ausgabe seiner Werke die erste Abtheilung bilden sollen, in einem Bande zu vereinigen. Aber ein solcher wäre, wie sich erst beim weiteren Fortschreiten des nicht raumsparenden Druckes zeigte, für den Handgebrauch zu umfangreich geworden. Der Band musste deshalb schon vor Beendigung der ersten Abtheilung an einer geeigneten Stelle förmlich abgeschlossen werden; er enthält nunmehr, grossen Theils in chronologischer Folge, alle Arbeiten, welche \textsc{Dirichlet} vor 1843, also vor seiner italienischen Reise, veröffentlicht hat, sowie den im Monatsbericht der hiesigen Akademie vom März 1846 erschienenen Aufsatz \textit{„Zur Theorie der complexen Einheiten“}, welcher sich gedanklich unmittelbar an die drei vorhergehenden Arbeiten anreiht. Diesen Aufsatz hat \textsc{Dirichlet} zwar erst ein Jahr nach seiner Rückkehr aus Italien in der Akademie gelesen, aber die ebenso grundlegenden als weittragenden Untersuchungen, über welche er darin „einige Mittheilungen machte“, hatte er --- wie ich aus seinem eigenen Munde weiss --- bereits während seines Aufenthaltes in Italien vollständig zu Ende geführt.

Die Abhandlung \textit{„Mémoire sur l’impossibilité de quelques Équations indéterminées du cinquième degré“}, mit welcher der Band beginnt, ist typographisch getreu nach einem Exemplar abgedruckt, welches sich in \textsc{Dirichlet}’s Nachlass vorgefunden hat. Dieses zeigt vielfach redactionelle Abweichungen von der unter demselben Titel im \textsc{Crelle}schen Journal veröffentlichten, im vorliegenden Bande an zweiter Stelle abgedruckten Abhandlung, enthält den Text%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{14}{Front}{VI}\DHead{VI}{\footnotesize\textls{VORWORT.}}}%
\Folio{L0014}{Volume I}{contents-a}{\PrintNumber{L0014}{VI}}%
aber wahrscheinlich genau so, wie er im Jahre 1825 der Pariser Akademie vorgelegen hat. Gewisses lässt sich freilich nicht darüber feststellen, da die Aufnahme der Abhandlung in die Sammlung der \textit{Mémoires des Savans étrangers} nur beschlossen worden aber niemals erfolgt ist. Exemplare derselben Art, wie das erwähnte in \textsc{Dirichlet}’s Nachlass, finden sich meines Wissens noch in Göttingen im Nachlass von \textsc{Gauss}, hier in Berlin in der königlichen Bibliothek, in Paris in der Bibliothek des Instituts und zwar im \textit{Fonds Huzard}. Sie tragen auf der letzten (zwanzigsten) Seite den Vermerk: \textit{„Imprimerie de Huzard-Courcier, Rue du Jardinet n\textsuperscript{o} 12“}. Ueber ihre Entstehungsweise habe ich aber noch nicht vollständige Aufklärung erlangen können. Was ich darüber in Erfahrung gebracht habe, werde ich in den Anmerkungen im zweiten Bande mittheilen, namentlich alle Ergebnisse der Akten der Pariser \textit{Académie des Sciences}, welche deren beständiger Secretar, Herr \textsc{Bertrand}, mit gewohnter Sorgfalt ermittelt und mit freundlichster Bereitwilligkeit zu meiner Verfügung gestellt hat, sowie ferner einige werthvolle Notizen, welche ich den Herren \textsc{Ernst Schering} in Göttingen und \textsc{Jules Tannery} in Paris verdanke.

Bei der Herausgabe dieses Bandes hat mich Herr \textsc{Lampe} auf’s Wirksamste unterstützt, ferner bei der Textrevision der sämmtlichen (mehr als funfzig Bogen füllenden) französischen Arbeiten auch Herr \textsc{Molk}, und mein verehrter Freund, Herr \textsc{Hermite}, hat die grosse Güte gehabt, mit seinem Kennerblick jeden einzelnen der französischen Correcturbogen durchzusehen. Ausserdem habe ich mich bei der Revision von Originaltexten und Correcturbogen noch der gefälligen Mithülfe der Herren \textsc{Hensel}, \textsc{Hettner} und \textsc{Schwering} erfreut, und auch die Herren \textsc{Gutzmer}, \textsc{Richard Müller} und \textsc{Schrentzel} haben mir in den Angelegenheiten der Herausgabe bereitwilligst Beistand geleistet.

Es ist mir eine angenehme Pflicht den genannten Herren an dieser Stelle meinen wärmsten Dank auszusprechen.

Berlin, den 14. October 1889.

{\raggedleft\textsc{L. Kronecker}.\hspace*{.1\linewidth}\par}%
\par\endgroup%
\clearpage
\DMarkPage{L0015}{Table of contents}%
\begingroup%
\PrintInfo{\DPage{15}{Front}{VII}\DHead{}{}}%
\Folio{L0015}{Volume I}{contents-a}{\PrintNumber{L0015}{VII}}%
\parskip=2.2pt%
{\centering\LARGE\textls[150]{INHALTS-VERZEICHNISS.}\par}

\DRule

\noindent\hfill{\scriptsize Seite}\par

\addvspace{5pt}{\noindent\leftskip=4em\rightskip=2.5em\parfillskip=-\rightskip\llap{I.\enspace}\DTo{L0021}{Mémoire sur l’impossibilité de quelques Équations indéterminées du cinquième degré.}\nobreak\dotfill\nobreak\makebox[2.5em][r]{\DTo{L0021}{1}}\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent\hspace*{1.5em}Lu à l’Académie Royale des Sciences (Institut de France), le 11 juillet 1825.\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent Abgedruckt nach einem Exemplare, welches sich in \textsc{Lejeune Dirichlet}’s Nachlass vorgefunden hat.\par}

\addvspace{5pt}{\noindent\leftskip=4em\rightskip=2.5em\parfillskip=-\rightskip\llap{II.\enspace}\DTo{L0041}{Mémoire sur l’impossibilité de quelques équations indéterminées du cinquième degré.}\nobreak\dotfill\nobreak\makebox[2.5em][r]{\DTo{L0041}{21}}\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent\hspace*{1.5em}Lu à l’Académie Royale des Sciences (Institut de France), le 11 juillet 1825.\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent \textsc{Crelle}, Journal für die reine und angewandte Mathematik, Bd. 3, S. 354---375. (1828.)\par}

\addvspace{5pt}{\noindent\leftskip=4em\rightskip=2.5em\parfillskip=-\rightskip\llap{III.\enspace}\DTo{L0067}{De formis linearibus, in quibus continentur divisores primi quarumdam formularum graduum superiorum commentatio,}\nobreak\dotfill\nobreak\makebox[2.5em][r]{\DTo{L0067}{47}}\par}

{\leftskip=4em\rightskip=2.5em\relax\small\noindent quam ad veniam docendi ab amplissimo philosophorum ordine in regia universitate litterarum Vratislaviensi impetrandam conscripsit \textsc{Gustavus Lejeune Dirichlet}, philosophiae doctor.\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent Vratislaviae, typis Kupferianis.\hfill(Wahrscheinlich 1828.)\par}

\addvspace{5pt}{\noindent\leftskip=4em\rightskip=2.5em\parfillskip=-\rightskip\llap{IV.\enspace}\DTo{L0083}{Recherches sur les diviseurs premiers d’une classe de formules du quatrième degré.}\nobreak\dotfill\nobreak\makebox[2.5em][r]{\DTo{L0083}{63}}\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent \textsc{Crelle}, Journal für die reine und angewandte Mathematik, Bd. 3, S. 35---69. (1828.)\par}

\addvspace{5pt}{\noindent\leftskip=4em\rightskip=2.5em\parfillskip=-\rightskip\llap{V.\enspace}\DTo{L0119}{Démonstrations nouvelles de quelques théorèmes relatifs aux nombres.}\nobreak\dotfill\nobreak\makebox[2.5em][r]{\DTo{L0119}{99}}\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent \textsc{Crelle}, Journal für die reine und angewandte Mathematik, Bd. 3, S. 390---393. (1828.)\par}

\addvspace{5pt}{\noindent\leftskip=4em\rightskip=2.5em\parfillskip=-\rightskip\llap{VI.\enspace}\DTo{L0125}{Question d’analyse indéterminée.}\nobreak\dotfill\nobreak\makebox[2.5em][r]{\DTo{L0125}{105}}\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent \textsc{Crelle}, Journal für die reine und angewandte Mathematik, Bd. 3, S. 407---408. (1828.)\par}

\addvspace{5pt}{\noindent\leftskip=4em\rightskip=2.5em\parfillskip=-\rightskip\llap{VII.\enspace}\DTo{L0129}{Note sur les intégrales définies.}\nobreak\dotfill\nobreak\makebox[2.5em][r]{\DTo{L0129}{109}}\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent \textsc{Crelle}, Journal für die reine und angewandte Mathematik, Bd. 4, S. 94---98. (1829.)\par}

\addvspace{5pt}{\noindent\leftskip=4em\rightskip=2.5em\parfillskip=-\rightskip\llap{VIII.\enspace}\DTo{L0137}{Sur la convergence des séries trigonométriques qui servent à représenter une fonction arbitraire entre des limites données.}\nobreak\dotfill\nobreak\makebox[2.5em][r]{\DTo{L0137}{117}}\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent \textsc{Crelle}, Journal für die reine und angewandte Mathematik, Bd. 4, S. 157---169. (1829.)\par}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{16}{Front}{VIII}\DHead{VIII}{\footnotesize INHALTS-VERZEICHNISS.}}%
\Folio{L0016}{Volume I}{contents-a}{\PrintNumber{L0016}{VIII}}%
\parskip=2.2pt%
\noindent\hfill{\scriptsize Seite}\par

\addvspace{5pt}{\noindent\leftskip=4em\rightskip=2.5em\parfillskip=-\rightskip\llap{IX.\enspace}\DTo{L0153}{Ueber die Darstellung ganz willkürlicher Functionen durch Sinus- und Cosinusreihen.}\nobreak\dotfill\nobreak\makebox[2.5em][r]{\DTo{L0153}{133}}\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent Repertorium der Physik, unter Mitwirkung der Herren \textsc{Lejeune Dirichlet}, \textsc{Jacobi}, \textsc{Neumann}, \textsc{Riess}, \textsc{Strehlke}, herausgegeben von \textsc{Heinrich Wilhelm Dove} und \textsc{Ludwig Moser}. Bd. I, 1837, S. 152---174.\par}

\addvspace{5pt}{\noindent\leftskip=4em\rightskip=2.5em\parfillskip=-\rightskip\llap{X.\enspace}\DTo{L0181}{Solution d’une question relative à la théorie mathématique de la chaleur.}\nobreak\dotfill\nobreak\makebox[2.5em][r]{\DTo{L0181}{161}}\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent \textsc{Crelle}, Journal für die reine und angewandte Mathematik, Bd. 5, S. 287---295. (1830.)\par}

\addvspace{5pt}{\noindent\leftskip=4em\rightskip=2.5em\parfillskip=-\rightskip\llap{XI.\enspace}\DTo{L0193}{Démonstration d’une propriété analogue à la loi de réciprocité qui existe entre deux nombres premiers quelconques.}\nobreak\dotfill\nobreak\makebox[2.5em][r]{\DTo{L0193}{173}}\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent \textsc{Crelle}, Journal für die reine und angewandte Mathematik, Bd. 9, S. 379---389. (1832.)\par}

\addvspace{5pt}{\noindent\leftskip=4em\rightskip=2.5em\parfillskip=-\rightskip\llap{XII.\enspace}\DTo{L0209}{Démonstration du théorème de Fermat pour le cas des 14\textsuperscript{ièmes} puissances.}\hfill\makebox[2.5em][r]{\DTo{L0209}{189}}\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent \textsc{Crelle}, Journal für die reine und angewandte Mathematik, Bd. 9, S. 390---393. (1832.)\par}

\addvspace{5pt}{\noindent\leftskip=4em\rightskip=2.5em\parfillskip=-\rightskip\llap{XIII.\enspace}\DTo{L0215}{Untersuchungen über die Theorie der quadratischen Formen.}\nobreak\dotfill\nobreak\makebox[2.5em][r]{\DTo{L0215}{195}}\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent Abhandlungen der Königlich Preussischen Akademie der Wissenschaften von 1833, S. 101---121.\par}

\addvspace{5pt}{\noindent\leftskip=4em\rightskip=2.5em\parfillskip=-\rightskip\llap{XIV.\enspace}\DTo{L0239}{Einige neue Sätze über unbestimmte Gleichungen.}\nobreak\dotfill\nobreak\makebox[2.5em][r]{\DTo{L0239}{219}}\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent Abhandlungen der Königlich Preussischen Akademie der Wissenschaften von 1834, S. 649---664.\par}

\addvspace{5pt}{\noindent\leftskip=4em\rightskip=2.5em\parfillskip=-\rightskip\llap{XV.\enspace}\DTo{L0257}{Ueber eine neue Anwendung bestimmter Integrale auf die Summation endlicher oder unendlicher Reihen.}\nobreak\dotfill\nobreak\makebox[2.5em][r]{\DTo{L0257}{237}}\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent Abhandlungen der Königlich Preussischen Akademie der Wissenschaften von 1835, S. 391---407.\par}

\addvspace{5pt}{\noindent\leftskip=4em\rightskip=2.5em\parfillskip=-\rightskip\llap{XVI.\enspace}\DTo{L0277}{Sur l’usage des intégrales définies dans la sommation des séries finies ou infinies.}\nobreak\dotfill\nobreak\makebox[2.5em][r]{\DTo{L0277}{257}}\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent \textsc{Crelle}, Journal für die reine und angewandte Mathematik, Bd. 17, S. 57---67. (1837.)\par}

\addvspace{5pt}{\noindent\leftskip=4em\rightskip=2.5em\parfillskip=-\rightskip\llap{XVII.\enspace}\DTo{L0291}{Sur les intégrales Eulériennes.}\nobreak\dotfill\nobreak\makebox[2.5em][r]{\DTo{L0291}{271}}\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent \textsc{Crelle}, Journal für die reine und angewandte Mathematik, Bd. 15, S. 258---263. (1836.)\par}

\addvspace{5pt}{\noindent\leftskip=4em\rightskip=2.5em\parfillskip=-\rightskip\llap{XVIII.\enspace}\DTo{L0299}{Ueber die Methode der kleinsten Quadrate.}\nobreak\dotfill\nobreak\makebox[2.5em][r]{\DTo{L0299}{279}}\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent Bericht über die Verhandlungen der Königl. Preuss. Akademie der Wissenschaften. Jahrg. 1836, S. 67---68.\par}

\addvspace{5pt}{\noindent\leftskip=4em\rightskip=2.5em\parfillskip=-\rightskip\llap{XIX.\enspace}\DTo{L0303}{Sur les séries dont le terme général dépend de deux angles, et qui servent à exprimer des fonctions arbitraires entre des limites données.}\nobreak\dotfill\nobreak\makebox[2.5em][r]{\DTo{L0303}{283}}\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent \textsc{Crelle}, Journal für die reine und angewandte Mathematik, Bd. 17, S. 35---56. (1837.)\par}

\addvspace{5pt}{\noindent\leftskip=4em\rightskip=2.5em\parfillskip=-\rightskip\llap{XX.\enspace}\DTo{L0327}{Beweis eines Satzes über die arithmetische Progression.}\nobreak\dotfill\nobreak\makebox[2.5em][r]{\DTo{L0327}{307}}\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent Bericht über die Verhandlungen der Königl. Preuss. Akademie der Wissenschaften. Jahrg. 1837, S. 108---110.\par}

\addvspace{5pt}{\noindent\leftskip=4em\rightskip=2.5em\parfillskip=-\rightskip\llap{XXI.\enspace}\DTo{L0333}{Beweis des Satzes, dass jede unbegrenzte arithmetische Progression, deren erstes Glied und Differenz ganze Zahlen ohne gemeinschaftlichen Factor sind, unendlich viele Primzahlen enthält.}\nobreak\dotfill\nobreak\makebox[2.5em][r]{\DTo{L0333}{313}}\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent Abhandlungen der Königlich Preussischen Akademie der Wissenschaften von 1837, S. 45---81.\par}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{17}{Front}{IX}\DHead{IX}{\footnotesize INHALTS-VERZEICHNISS.}\DSig{G. Lejeune Dirichlet’s Werke.}{*}}%
\Folio{L0017}{Volume I}{contents-a}{\PrintNumber{L0017}{IX}}%
\parskip=2.2pt%
\noindent\hfill{\scriptsize Seite}\par

\addvspace{5pt}{\noindent\leftskip=4em\rightskip=2.5em\parfillskip=-\rightskip\llap{XXII.\enspace}\DTo{L0363}{Sur la manière de résoudre l’équation $t^2-pu^2=1$ au moyen des fonctions circulaires.}\nobreak\dotfill\nobreak\makebox[2.5em][r]{\DTo{L0363}{343}}\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent \textsc{Crelle}, Journal für die reine und angewandte Mathematik, Bd. 17, S. 286---290. (1837.)\par}

\addvspace{5pt}{\noindent\leftskip=4em\rightskip=2.5em\parfillskip=-\rightskip\llap{XXIII.\enspace}\DTo{L0371}{Ueber die Bestimmung asymptotischer Gesetze in der Zahlentheorie.}\nobreak\dotfill\nobreak\makebox[2.5em][r]{\DTo{L0371}{351}}\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent Bericht über die Verhandlungen der Königl. Preuss. Akademie der Wissenschaften. Jahrg. 1838, S. 13---15.\par}

\addvspace{5pt}{\noindent\leftskip=4em\rightskip=2.5em\parfillskip=-\rightskip\llap{XXIV.\enspace}\DTo{L0377}{Sur l’usage des séries infinies dans la théorie des nombres.}\nobreak\dotfill\nobreak\makebox[2.5em][r]{\DTo{L0377}{357}}\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent \textsc{Crelle}, Journal für die reine und angewandte Mathematik, Bd. 18, S. 259---274. (1838.)\par}

\addvspace{5pt}{\noindent\leftskip=4em\rightskip=2.5em\parfillskip=-\rightskip\llap{XXV.\enspace}\DTo{L0395}{Sur une nouvelle méthode pour la détermination des intégrales multiples.}\hfill\makebox[2.5em][r]{\DTo{L0395}{375}}\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent Comptes rendus hebdomadaires des séances de l’Académie des Sciences. Tome VIII, p. 156---160. (1839.)\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent (\textsc{Liouville}, Journal de Mathématiques, Sér. I, Tome IV, p. 164---168.)\par}

\addvspace{5pt}{\noindent\leftskip=4em\rightskip=2.5em\parfillskip=-\rightskip\llap{XXVI.\enspace}\DTo{L0401}{Ueber eine neue Methode zur Bestimmung vielfacher Integrale.}\nobreak\dotfill\nobreak\makebox[2.5em][r]{\DTo{L0401}{381}}\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent Bericht über die Verhandlungen der Königl. Preuss. Akademie der Wissenschaften. Jahrg. 1839, S. 18---25.\par}

\addvspace{5pt}{\noindent\leftskip=4em\rightskip=2.5em\parfillskip=-\rightskip\llap{XXVII.\enspace}\DTo{L0411}{Ueber eine neue Methode zur Bestimmung vielfacher Integrale.}\nobreak\dotfill\nobreak\makebox[2.5em][r]{\DTo{L0411}{391}}\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent Abhandlungen der Königlich Preussischen Akademie der Wissenschaften von 1839, S. 61---79.\par}

\addvspace{5pt}{\noindent\leftskip=4em\rightskip=2.5em\parfillskip=-\rightskip\llap{XXVIII.\enspace}\DTo{L0431}{Recherches sur diverses applications de l’analyse infinitésimale à la théorie des nombres.}\nobreak\dotfill\nobreak\makebox[2.5em][r]{\DTo{L0431}{411}}\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent \textsc{Crelle}, Journal für die reine und angewandte Mathematik, Bd. 19, S. 324---369, Bd. 21, S. 1---12 und S. 134---155. (1839, 1840.)\par}

\addvspace{5pt}{\noindent\leftskip=4em\rightskip=2.5em\parfillskip=-\rightskip\llap{XXIX.\enspace}\DTo{L0517}{Ueber eine Eigenschaft der quadratischen Formen.}\nobreak\dotfill\nobreak\makebox[2.5em][r]{\DTo{L0517}{497}}\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent Bericht über die Verhandlungen der Königl. Preuss. Akademie der Wissenschaften. Jahrg. 1840, S. 49---52.\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent (\textsc{Crelle}, Journal für die reine und angewandte Mathematik, Bd. 21, S. 98---100.)\par}

\addvspace{5pt}{\noindent\leftskip=4em\rightskip=2.5em\parfillskip=-\rightskip\llap{XXX.\enspace}\DTo{L0523}{Untersuchungen über die Theorie der complexen Zahlen.}\nobreak\dotfill\nobreak\makebox[2.5em][r]{\DTo{L0523}{503}}\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent Bericht über die Verhandlungen der Königl. Preuss. Akademie der Wissenschaften. Jahrg. 1841, S. 190---194.\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent (\textsc{Crelle}, Journal für die reine und angewandte Mathematik, Bd. 22, S. 375---378.)\par}

\addvspace{5pt}{\noindent\leftskip=4em\rightskip=2.5em\parfillskip=-\rightskip\llap{XXXI.\enspace}\DTo{L0529}{Untersuchungen über die Theorie der complexen Zahlen.}\nobreak\dotfill\nobreak\makebox[2.5em][r]{\DTo{L0529}{509}}\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent Abhandlungen der Königlich Preussischen Akademie der Wissenschaften von 1841, S. 141---161.\par}

\addvspace{5pt}{\noindent\leftskip=4em\rightskip=2.5em\parfillskip=-\rightskip\llap{XXXII.\enspace}\DTo{L0553}{Recherches sur les formes quadratiques à coefficients et à indéterminées complexes.}\nobreak\dotfill\nobreak\makebox[2.5em][r]{\DTo{L0553}{533}}\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent \textsc{Crelle}, Journal für die reine und angewandte Mathematik, Bd. 24, S. 291---371. (1842.)\par}

\addvspace{5pt}{\noindent\leftskip=4em\rightskip=2.5em\parfillskip=-\rightskip\llap{XXXIII.\enspace}\DTo{L0639}{Sur la théorie des nombres.}\nobreak\dotfill\nobreak\makebox[2.5em][r]{\DTo{L0639}{619}}\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent Comptes rendus hebdomadaires des séances de l’Académie des Sciences, Tome X, p. 285---288. (1840.)\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent (\textsc{Liouville}, Journal de Mathématiques, Sér. I, Tome V, p. 72---74.)\par}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{18}{Front}{X}\DHead{X}{\footnotesize INHALTS-VERZEICHNISS.}}%
\Folio{L0018}{Volume I}{contents-a}{\PrintNumber{L0018}{X}}%
\parskip=2.2pt%
\noindent\hfill{\scriptsize Seite}\par

\addvspace{5pt}{\noindent\leftskip=4em\rightskip=2.5em\parfillskip=-\rightskip\llap{XXXIV.\enspace}\DTo{L0645}{Einige Resultate von Untersuchungen über eine Classe homogener Functionen des dritten und der höheren Grade.}\nobreak\dotfill\nobreak\makebox[2.5em][r]{\DTo{L0645}{625}}\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent Bericht über die Verhandlungen der Königl. Preuss. Akademie der Wissenschaften. Jahrg. 1841, S. 280---285.\par}

\addvspace{5pt}{\noindent\leftskip=4em\rightskip=2.5em\parfillskip=-\rightskip\llap{XXXV.\enspace}\DTo{L0653}{Verallgemeinerung eines Satzes aus der Lehre von den Kettenbrüchen nebst einigen Anwendungen auf die Theorie der Zahlen.}\nobreak\dotfill\nobreak\makebox[2.5em][r]{\DTo{L0653}{633}}\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent Bericht über die Verhandlungen der Königl. Preuss. Akademie der Wissenschaften. Jahrg. 1842, S. 93---95.\par}

\addvspace{5pt}{\noindent\leftskip=4em\rightskip=2.5em\parfillskip=-\rightskip\llap{XXXVI.\enspace}\DTo{L0659}{Zur Theorie der complexen Einheiten.}\nobreak\dotfill\nobreak\makebox[2.5em][r]{\DTo{L0659}{639}}\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent Bericht über die Verhandlungen der Königl. Preuss. Akademie der Wissenschaften. Jahrg. 1846, S. 103---107.\par}

\DRule%
\par\endgroup%
\clearpage
\DMarkPage{L0019}{Division I}%
\begingroup%
\PrintInfo{\DPage{19}{Front}{}\DHead{}{}}%
\Folio{L0019}{Volume I}{contents-a}{\PrintNumber{L0019}{Div.}}%
{\centering\LARGE\textls[300]{I. ABTHEILUNG,}\par}

\bigskip

{\centering\footnotesize ENTHALTEND\par}

\bigskip

{\centering\large DIE VON G. LEJEUNE DIRICHLET SELBST VERÖFFENTLICHTEN ARBEITEN.\par}%
\par\endgroup%
\Needspace{.49\textheight}\bigskip%
\DMarkPage{L0021}{I. Fifth powers, posthumous memoir}%
\begingroup%
\PrintInfo{\DPage{21}{I}{1}\DHead{}{}\DSig{G. Lejeune Dirichlet’s Werke.}{1}}%
\PrintInfo{\DPage{22}{I}{2}\DHead{}{}}%
\Folio{L0021}{Volume I\enspace / \enspace I}{contents-a}{\PrintNumber{L0021}{1}--\PrintNumber{L0022}{2}}%
\begin{center}
{\Large\textls{MÉMOIRE}\par}
{\normalsize\itshape Sur l’impossibilité de quelques Équations indéterminées du cinquième degré,\par}
{\footnotesize LU A L’ACADÉMIE ROYALE DES SCIENCES (INSTITUT DE FRANCE), LE 11 JUILLET 1825,\par}
{\normalsize PAR G. LEJEUNE DIRICHLET.\par}
\smallskip
{\footnotesize (D’après le Rapport de MM. Lacroix et Legendre, ce Mémoire a été approuvé, et doit être imprimé dans le Recueil des Mémoires des Savans étrangers.)\par}
\end{center}
\smallskip{}
\begin{center}{\fontsize{8.1}{10.2}\selectfont (Abgedruckt nach einem Exemplare, welches sich in Lejeune Dirichlet’s Nachlass vorgefunden hat.)}\end{center}
\smallskip{}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{23}{I}{3}\DHead{}{}\DSig{}{1\textsuperscript{*}}}%
\Folio{L0023}{Volume I\enspace / \enspace I}{contents-a}{\PrintNumber{L0023}{3}}%
\begin{center}
{\Large\textls{MÉMOIRE}\par}
{\normalsize\itshape Sur l’impossibilité de quelques Équations indéterminées du cinquième degré,\par}
{\footnotesize LU A L’ACADÉMIE ROYALE DES SCIENCES (INSTITUT DE FRANCE), LE 11 JUILLET 1825,\par}
{\normalsize PAR G. LEJEUNE DIRICHLET.\par}
\smallskip
{\footnotesize (D’après le Rapport de MM. Lacroix et Legendre, ce Mémoire a été approuvé, et doit être imprimé dans le Recueil des Mémoires des Savans étrangers.)\par}
\end{center}
\DRule[.09\linewidth]

On sait que la théorie des équations indéterminées des degrés supérieurs au second, est encore très peu avancée; il est vrai qu’il y a une infinité d’équations de tous les degrés dont on peut démontrer l’impossibilité en faisant voir que quelles que soient les valeurs que l’on attribue aux indéterminées, les deux membres de l’équation proposée ne peuvent jamais donner le même reste lorsqu’on les divise par un certain nombre ou module; mais lorsqu’une équation ne peut pas être traitée par ce moyen, il devient difficile de prouver qu’elle est impossible, et on n’y est parvenu, jusqu’à présent, que pour un très petit nombre d’équations. Toutes ces équations sont très particulières, et d’une forme telle, que lorsqu’on cherche à les résoudre, on est naturellement conduit à une ou plusieurs formules quadratiques qu’il s’agit d’égaler à des puissances parfaites. On satisfait ensuite de la manière la plus générale à cette condition, en exprimant les indéterminées par d’autres indéterminées, dont les premières deviennent des fonctions entières, et il se trouve, du moins dans tous les cas où la méthode dont il est question réussit, que les nouvelles indéterminées ou d’autres quantités qui en dépendent d’une manière très simple, satisfont également à une équation semblable à l’équation proposée. Comme les nouvelles indéterminées sont en même temps plus petites que les indéterminées primitives, l’impossibilité de l’équation proposée se trouve établie; car il est évident que si elle était possible, on aurait le moyen d’obtenir une suite décroissante et indéfinie de nombres entiers, ce qui implique contradiction. C’est de cette%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{24}{I}{4}\DHead{4}{\footnotesize MÉMOIRE SUR L’IMPOSSIBILITÉ}}%
\Folio{L0024}{Volume I\enspace / \enspace I}{contents-a}{\PrintNumber{L0024}{4}}%
manière que Fermat et Euler ont prouvé l’impossibilité de plusieurs équations du troisième et du quatrième degré.

En essayant d’appliquer des considérations semblables à quelques équations du cinquième degré et d’une forme analogue à celles des équations traitées par Fermat et Euler, on est arrêté tout aussitôt. La formule quadratique à laquelle on arrive, et qu’il faut égaler à une cinquième puissance, admet plusieurs solutions différentes, et parmi ces solutions, il n’y en a qu’une seule qui conduise à une équation semblable à l’équation proposée. En réfléchissant à cette difficulté, j’ai reconnu qu’elle pouvait être levée très simplement en assujettissant à quelques conditions le nombre déterminé qui entre dans l’équation. Il résulte d’un théorème exposé dans les préliminaires, que lorsque ces conditions se trouvent remplies, les différentes solutions dont la formule quadratique est susceptible, en général, doivent être rejetées, à l’exception d’une seule, qui est précisément celle de laquelle on déduit des nombres qui satisfont à une équation semblable à l’équation proposée. On parvient ainsi à établir l’impossibilité d’une classe assez étendue d’équations indéterminées du cinquième degré. Le premier membre de ces équations est la somme ou la différence de deux cinquièmes puissances, et le second membre est le produit d’une cinquième puissance et d’un nombre déterminé assujetti à différentes conditions. En attribuant à ce nombre des valeurs particulières compatibles avec ces conditions, on peut obtenir autant de théorèmes particuliers que l’on veut. Cette généralité de nos théorèmes est d’autant plus singulière, que les équations analogues du troisième et du quatrième degré, dont l’impossibilité a été démontrée jusqu’à présent, ne sont qu’en nombre fini et même très petit.
\DRule

Les nombres $\mathrm{P}$ et $\mathrm{Q}$ devant être premiers entre eux, l’un pair, l’autre impair, et le premier de plus non-divisible par $5$, on peut démontrer que, pour égaler le binome $\mathrm{P}^2-5\mathrm{Q}^2$ à une cinquième puissance avec toute la généralité convenable, on n’a qu’à poser
\[
\mathrm{P}+\mathrm{Q}\sqrt{5}=(\mathrm{M}\pm \mathrm{N}\sqrt{5})^5(t\pm u\sqrt{5}),
\]
\noindent les parties rationnelles et les coefficiens de $\sqrt{5}$ étant égalés séparément, $t$ et $u$ satisfaisant généralement à l’équation $t^2-5u^2=1$, et les nombres $\mathrm{M}$ et $\mathrm{N}$ étant premiers entre eux, l’un pair, l’autre impair, et le premier non-divisible%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{25}{I}{5}\DHead{5}{\footnotesize DE QUELQUES ÉQUATIONS INDÉTERMINÉES DU CINQUIÈME DEGRÉ.}}%
\Folio{L0025}{Volume I\enspace / \enspace I}{contents-a}{\PrintNumber{L0025}{5}}%
par $5$\DMark{(*)}\PrintNote{L0025-1}{5}{\DMark{(*)}\, Pour ne pas donner trop d’étendue à ce Mémoire, je supprime ici une première partie du mémoire manuscrit contenant quelques théorèmes sur les nombres en tant qu’ils sont de la forme $t^2-au^2$, et la démonstration de la proposition dont il s’agit, fondée sur ces théorèmes.}. Cela supposé, il n’est pas difficile d’établir le théorème que nous allons énoncer.
\begin{center}\textit{Théorème I.}\end{center}
\indent „Les nombres $\mathrm{P}$ et $\mathrm{Q}$ devant être premiers entre eux, l’un pair, l’autre\par
\noindent „impair, et le dernier devant être de plus divisible par $5$, je dis que pour\par
\noindent „égaler le binome $\mathrm{P}^2-5\mathrm{Q}^2$ de la manière la plus générale à une cinquième\par
\noindent „puissance, il suffira de poser\par
\[
\mathrm{P}+\mathrm{Q}\sqrt{5}=(\varphi+\psi\sqrt{5})^5.
\]
\noindent „Les indéterminées $\varphi$ et $\psi$ étant premières entre elles, l’une paire, l’autre\par
\noindent „impaire, et la première de plus non-divisible par $5$\DMark{(**)}\PrintNote{L0025-2}{5}{\DMark{(**)}\, Il n’est peut-être pas inutile de faire remarquer qu’il y a des théorèmes analogues pour beaucoup d’autres nombres premiers, et que pour les établir, on peut faire usage des mêmes considérations dont nous nous servons ici.}.“\par

Pour égaler $\mathrm{P}^2-5\mathrm{Q}^2$ à une cinquième puissance, nous poserons, d’après ce qui vient d’être dit,
\[
\mathrm{P}+\mathrm{Q}\sqrt{5}=(\mathrm{M}\pm \mathrm{N}\sqrt{5})^5(t\pm u\sqrt{5}).
\]

$\mathrm{N}$ n’étant pas divisible par $5$, si nous faisons pour un instant
\[
(\mathrm{M}+\mathrm{N}\sqrt{5})^5=\mathrm{M}'+\mathrm{N}'\sqrt{5},
\]
\noindent il sera facile de voir que $\mathrm{N}'$ est divisible par $5$, et que $\mathrm{M}'$ ne l’est pas. En substituant l’expression précédente dans la valeur de $\mathrm{P}+\mathrm{Q}\sqrt{5}$, on aura
\[
\mathrm{P}+\mathrm{Q}\sqrt{5}=(\mathrm{M}'\pm \mathrm{N}'\sqrt{5})(t\pm u\sqrt{5}),
\]
\noindent d’où l’on tire
\[
\mathrm{Q}=\pm \mathrm{M}'u\pm \mathrm{N}'t.
\]
\noindent $\mathrm{N}'$ étant divisible par $5$, et $\mathrm{M}'$ ne l’étant pas, il est évident que $\mathrm{Q}$ ne pourra être divisible par $5$, qu’autant que $u$ le sera. Les valeurs les plus petites qui satisfassent à l’équation
\[
t^2-5u^2=1,
\]
\noindent sont celles-ci,
\[
t=9,\quad u=4.
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{26}{I}{6}\DHead{6}{\footnotesize MÉMOIRE SUR L’IMPOSSIBILITÉ}}%
\Folio{L0026}{Volume I\enspace / \enspace I}{contents-a}{\PrintNumber{L0026}{6}}%
\noindent Les valeurs générales seront par conséquent données par cette formule,
\[
t+u\sqrt{5}=(9+4\sqrt{5})^p,
\]
\noindent dans laquelle $p$ est un nombre entier, positif quelconque\DMark{(*)}\PrintNote{L0026-1}{6}{\DMark{(*)}\, Voyez les Additions à l’Algèbre d’Euler (art. 75), ou les \textit{Disquisitiones arithmeticae} (art. 200).}; on tire de là
\[
u=\frac{p}{1}9^{p-1}\pdot 4+\frac{p(p-1)(p-2)}{1\pdot 2\pdot 3}9^{p-3}\pdot 4^3\pdot 5+\mathrm{etc.}
\]

Tous les termes de cette valeur, à partir du second, étant divisibles par $5$, quel que soit $p$, on voit que pour que $u$ puisse être divisible par $5$, il faut que le premier terme, et par conséquent aussi $p$, soit divisible par $5$. Si nous faisons donc $p=5p'$, $p'$ étant un entier, et que nous substituions la valeur de $t+u\sqrt{5}$ dans celle de $\mathrm{P}+\mathrm{Q}\sqrt{5}$, nous aurons
\[
\mathrm{P}+\mathrm{Q}\sqrt{5}=(\mathrm{M}\pm \mathrm{N}\sqrt{5})^5(9\pm4\sqrt{5})^{5p'},
\]
\noindent résultat qui, par l’introduction des nouvelles indéterminées, $\varphi$ et $\psi$ qui sont telles que
\[
(\mathrm{M}\pm \mathrm{N}\sqrt{5})(9\pm4\sqrt{5})^{p'}=\varphi+\psi\sqrt{5},
\]
\noindent se change en celui-ci,
\[
\mathrm{P}+\mathrm{Q}\sqrt{5}=(\varphi+\psi\sqrt{5})^5.
\]

La forme de la solution donnée par l’énoncé du théorème se trouvant ainsi justifiée, il ne reste plus qu’à déterminer la nature des indéterminées.

Comme on a
\[
\mathrm{P}^2-5\mathrm{Q}^2=(\varphi^2-5\psi^2)^5,
\]
\noindent et que les nombres $\mathrm{P}$ et $\mathrm{Q}$ sont respectivement divisibles par $\varphi$ et $\psi$, on voit facilement que les indéterminées $\varphi$ et $\psi$ doivent être supposées premières entre elles, l’une paire, l’autre impaire, et la première de plus non-divisible par $5$. On peut même ajouter que $\varphi$ ou $\psi$ sera impaire selon que $\mathrm{P}$ et $\mathrm{Q}$ l’est. Réciproquement, si les indéterminées $\varphi$ et $\psi$ satisfont aux conditions précédentes, les nombres $\mathrm{P}$ et $\mathrm{Q}$ déterminés par la formule
\[
\mathrm{P}+\mathrm{Q}\sqrt{5}=(\varphi+\psi\sqrt{5})^5,
\]
\noindent seront premiers entre eux, comme il est facile de s’en assurer. Ces préliminaires établis, nous pourrons nous occuper des théorèmes qui font l’objet principal de ce Mémoire. Le premier de ces théorèmes peut s’énoncer de la manière suivante.%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{27}{I}{7}\DHead{7}{\footnotesize DE QUELQUES ÉQUATIONS INDÉTERMINÉES DU CINQUIÈME DEGRÉ.}}%
\Folio{L0027}{Volume I\enspace / \enspace I}{contents-a}{\PrintNumber{L0027}{7}}%
\begin{center}\textit{Théorème II.}\end{center}
\indent „Les nombres $m$ et $n$ étant positifs, plus grands que zéro, et le second\par
\noindent „de plus différent de $2$, et le nombre $\mathrm{A}$ n’étant divisible ni par $2$ ni par $5$,\par
\noindent „ni par aucun nombre premier de l’une de ces formes $10k\pm1$\DMark{(*)}\PrintNote{L0027-1}{7}{\DMark{(*)}\, Les théorèmes de ce Mémoire, de même que ceux qui sont contenus dans l’addition, sont susceptibles d’une extension que je vais indiquer en deux mots. Ces théorèmes ont encore lieu quand même $\mathrm{A}$ aurait des diviseurs premiers de la forme $10k-1$. On verra en effet que notre démonstration suppose uniquement que le nombre $\mathrm{A}$ ne puisse avoir aucun diviseur commun avec la formule $t^4+10t^2s^2+5s^4$, $t$ et $s$ étant supposés premiers entre eux. Or, cette formule pouvant se mettre sous la forme $\frac{(t+s)^5+(t-s)^5}{2t}$, et le nombre $5$ étant premier, il résulte des théorèmes connus d’Euler sur les formes linéaires des diviseurs premiers de l’expression $x^n\pm y^n$, que notre formule n’a que des diviseurs premiers de la forme $10k+1$, et est par conséquent première à $\mathrm{A}$. Voyez la Théorie des nombres ou le Mémoire d’Euler, \textit{circa divisores numerorum}, dans le 1\textsuperscript{er} vol. des \textit{Novi Acad. Comment. Petrop.}}, il sera im-\par
\noindent „possible de trouver deux nombres $x$ et $y$ premiers entre eux, tels que\par
\noindent „$x^5\pm y^5=2^m5^n\mathrm{A}z^5$ $(\alpha)$.“\par

Supposons, contre l’énoncé du théorème, que l’équation soit possible. Comme le second membre est pair ($m$ ayant été supposé $>0$), il faut que les nombres $x$ et $y$, qui sont premiers entre eux, soient impairs l’un et l’autre. Si nous faisons $x\pm y=2p$, $x\mp y=2q$, et par suite,
\[
x=p+q,\quad \pm y=p-q,
\]
\noindent les nombres $p$ et $q$ seront entiers, premiers entre eux, et de plus l’un pair, l’autre impair. En substituant les valeurs précédentes de $x$ et $\pm y$ dans l’équation $(\alpha)$, on la changera en celle-ci:
\[
2p(p^4+10p^2q^2+5q^4)=2^m5^n\mathrm{A}z^5.
\]

Le premier membre ne peut être égal au second membre, qui est divisible par $5$, qu’autant qu’on suppose $p$ divisible par $5$. Faisant donc $p=5r$, nous aurons
\[
2\pdot 5^2r(q^4+2\pdot 5^2q^2r^2+5^3r^4)=2^m5^n\mathrm{A}z^5.
\]

Le nombre $n$ est par hypothèse égal à l’unité ou plus grand que $2$. Si $n$ est égal à l’unité, il faudra, dans l’équation précédente, supposer $z$ divisible par $5$. On pourra, dans ce cas, mettre $5z$ à la place de $z$, ou, ce qui est la même chose, donner à $5$ l’exposant $6$, d’où l’on voit que l’on peut supposer dans tous les cas, que $n>2$. Si l’on met maintenant l’équation précédente sous cette forme,
\[
r(q^4+2\pdot 5^2q^2r^2+5^3r^4)=2^{m-1}5^{n-2}\mathrm{A}z^5,
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{28}{I}{8}\DHead{8}{\footnotesize MÉMOIRE SUR L’IMPOSSIBILITÉ}}%
\Folio{L0028}{Volume I\enspace / \enspace I}{contents-a}{\PrintNumber{L0028}{8}}%
\noindent et qu’on se rappelle que les nombres $q$ et $p=5r$, sont premiers entre eux, et de plus, l’un pair, l’autre impair, il sera facile de voir que le facteur trinome est impair, non-divisible par $5$, et premier à $r$; il faut donc que $r$ soit divisible par $5$, $n$ étant $>2$. Choisissons actuellement deux nombres positifs, $\mu$ et $\nu$, tels que\DMark{(*)}\PrintNote{L0028-1}{8}{\DMark{(*)}\, Si $m-1$ était divisible par $5$, on choisirait pour $\mu$ une autre valeur que zéro pour éviter les exposans négatifs dans ce qui va suivre.} $m+\mu-1$, $n+\nu-2$, soient divisibles par $5$, et un nombre $\mathrm{B}$ qui n’ait d’autres diviseurs premiers que le nombre $\mathrm{A}$, et tel que le produit $\mathrm{AB}$ soit une cinquième puissance. Si nous multiplions l’équation précédente par $2^{\mu}5^{\nu}\mathrm{B}$, nous aurons celle-ci:
\[
2^{\mu}5^{\nu}\mathrm{B}r(q^4+2\pdot 5^2q^2r^2+5^3r^4)=2^{m+\mu-1}5^{n+\nu-2}\mathrm{AB}z^5.
\]

Le second membre de cette équation étant une cinquième puissance, le premier membre en sera pareillement une. Or, je dis que les deux facteurs dans lesquels ce premier membre peut se décomposer, le facteur $2^{\mu}5^{\nu}\mathrm{B}r$ et le facteur trinome, sont premiers entre eux. En effet, nous avons déjà vu plus haut que le facteur trinome est premier à $2^{\mu}5^{\nu}r$, et pour s’assurer qu’il est également premier à $\mathrm{B}$, on le mettra sous cette forme,
\[
(q^2+5^2r^2)^2-5(10r^2)^2.
\]

Les nombres $q^2+5^2r^2$ et $10r^2$ étant évidemment premiers entre eux, tout nombre premier par lequel le facteur trinome est divisible, sera de l’une de ces deux formes, $10k\pm1$, dont aucune ne convient par hypothèse aux nombres premiers diviseurs de $\mathrm{A}$, et par conséquent aussi de $\mathrm{B}$, $\mathrm{B}$ n’ayant pas d’autres diviseurs premiers que $\mathrm{A}$. Il faut donc que le nombre $2^{\mu}5^{\nu}\mathrm{B}r$ et le facteur trinome soient des cinquièmes puissances l’un et l’autre.

Le facteur trinome pouvant s’écrire de cette manière,
\[
(q^2+5^2r^2)^2-5(10r^2)^2,
\]
\noindent et les nombres $q^2+5^2r^2$, $10r^2$ étant premiers entre eux, le premier impair et le second pair et divisible par $5$, il suffira, en vertu du théorème I, pour égaler le facteur trinome avec toute la généralité convenable à une cinquième puissance, de poser ces deux équations,
\begin{align*}
q^2+5^2r^2&=t(t^4+2\pdot 5^2t^2s^2+5^3s^4),\\
10r^2&=5s(t^4+10t^2s^2+5s^4).
\end{align*}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{29}{I}{9}\DHead{9}{\footnotesize DE QUELQUES ÉQUATIONS INDÉTERMINÉES DU CINQUIÈME DEGRÉ.}\DSig{G. Lejeune Dirichlet’s Werke.}{2}}%
\Folio{L0029}{Volume I\enspace / \enspace I}{contents-a}{\PrintNumber{L0029}{9}}%
Les nombres $s$ et $t$ doivent être supposés premiers entre eux, et de plus le premier pair et le second impair et non-divisible par $5$. Il suit de là que $s$ doit être divisible par $5$; en effet $t$ n’étant pas divisible par $5$, le second membre de la seconde équation ne peut être divisible par $5^2$ qu’autant que $s$ est divisible par $5$; mais le premier membre qui a $r^2$ pour facteur, est divisible par $5^2$; donc $s$ est divisible par $5$.

Nous avons vu plus haut que $2^{\mu}5^{\nu}\mathrm{B}r$ devait être une cinquième puissance. Le nombre $2^{2\mu}5^{2\nu}\mathrm{B}^2r^2$, carré du nombre précédent, devra donc être une puissance du même degré, et même du dixième degré. Or, en multipliant par $2^{2\mu-1}5^{2\nu-1}\mathrm{B}^2$ les deux membres de la dernière équation, on aura celle-ci:
\[
2^{2\mu}5^{2\nu}\mathrm{B}^2r^2=2^{2\mu-1}5^{2\nu}\mathrm{B}^2s(t^4+10t^2s^2+5s^4).
\]

Si donc nous faisons pour abréger: $2\mu-1=g$, $2\nu=h$, $\mathrm{B}^2=\mathrm{C}$, tout se réduira à faire voir qu’il est impossible de trouver deux nombres $s$ et $t$ premiers entre eux, et dont le premier soit de plus pair et divisible par $5$, tels que le produit
\[
2^g5^h\mathrm{C}s(t^4+10t^2s^2+5s^4)\DRight{($\beta$)}
\]
\noindent soit une cinquième puissance.

En ayant égard à la nature des diviseurs premiers de $\mathrm{C}$, on s’assurera facilement que le facteur $2^g5^h\mathrm{C}s$ et le facteur trinôme sont premiers entre eux. Il faudrait donc, pour que le produit $(\beta)$ pût être une cinquième puissance, que chacun de ces facteurs en fût pareillement une. Le facteur trinôme peut s’écrire de cette manière:
\[
(t^2+5s^2)^2-5(2s^2)^2.
\]

Comme les nombres $t^2+5s^2$, $2s^2$ sont évidemment premiers entre eux, et de plus le premier impair et le second pair et divisible par $5$, le théorème I est applicable ici, et l’on pourra poser
\begin{align*}
t^2+5s^2&=t'({t'}^4+2\pdot 5^2{t'}^2{s'}^2+5^3{s'}^4)\\
2s^2&=5s'({t'}^4+10{t'}^2{s'}^2+5{s'}^4).
\end{align*}

Les nombres $s'$ et $t'$ doivent être supposés premiers entre eux, et de plus le premier pair et le second impair et non-divisible par $5$. Comme $t'$ n’est pas divisible par $5$, il est évident par la seconde équation, dont le premier membre renferme le facteur $s^2$, et est par conséquent divisible par $5^2$, que $s'$%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{30}{I}{10}\DHead{10}{\footnotesize MÉMOIRE SUR L’IMPOSSIBILITÉ}}%
\Folio{L0030}{Volume I\enspace / \enspace I}{contents-a}{\PrintNumber{L0030}{10}}%
doit être divisible par $5$. Ainsi les nombres $s'$ et $t'$ sont premiers entre eux, de même que les nombres $s$ et $t$, et le premier $s'$ est en outre pair et divisible par $5$ comme $s$.

Il est facile encore de voir que $s'$ est plus petit que $s$; car on conclut immédiatement de la dernière équation $5^2{s'}^5<2s^2$ et par suite $s'<\sqrt[5]{\frac{2s^2}{25}}$.

On a vu plus haut que $2^g5^h\mathrm{C}s$ devait être une cinquième puissance. Le nombre $2^{2g}5^{2h}\mathrm{C}^2s^2$, carré du précédent, devra donc être une puissance du même degré. Or, en multipliant les deux membres de la dernière équation par $2^{2g-1}5^{2h}\mathrm{C}^2$, on aura
\[
2^{2g}5^{2h}\mathrm{C}^2s^2=2^{2g-1}5^{2h+1}\mathrm{C}^2s'({t'}^4+10{t'}^2{s'}^2+5{s'}^4),
\]
\noindent ou ce qui est la même chose en faisant $2g-1=g'$, $2h+1=h'$, $\mathrm{C}^2=\mathrm{C}'$, dans le second membre,
\[
2^{2g}5^{2h}\mathrm{C}^2s^2=2^{g'}5^{h'}\mathrm{C}'s'({t'}^4+10{t'}^2{s'}^2+5{s'}^4),\DRight{($\beta'$)}
\]
\noindent équation dont les deux membres doivent être des puissances du cinquième degré.

Nous voilà donc arrivés à un produit $(\beta')$ semblable au produit $(\beta)$, mais dans lequel le nombre $s'$ est plus petit que le nombre $s$ du produit $(\beta)$, et ce produit $(\beta')$ serait une cinquième puissance, si le produit $(\beta)$ en était une. En traitant le produit $(\beta')$ comme nous avons traité le produit $(\beta)$, on arriverait à un troisième produit $(\beta^{\prime\prime})$, dans lequel le nombre $s^{\prime\prime}$ serait plus petit que $s'$, et l’on pourrait continuer ce procédé aussi loin que l’on voudrait. Il est facile de voir en outre que quelque loin que l’on prolonge les séries $s,\ s',\ s^{\prime\prime},\ \Ddots{3};\ t,\ t',\ t^{\prime\prime},\ \Ddots{3}$, on ne pourra jamais rencontrer un terme égal à zéro; car il est évident que si l’on supposait nul un de ces termes, on conclurait en remontant que $s=0$, cas évident, et qui d’ailleurs est exclu, puisque les nombres $s$ et $t$ ont été supposés premiers entre eux.

Si donc le produit $(\beta)$ pouvait être une cinquième puissance, on pourrait obtenir, par l’analyse précédente, une suite indéfinie de nombres entiers positifs, dans laquelle chaque terme serait plus petit que le terme précédent, sans qu’aucun des termes ne fût nul: ce qui implique contradiction. On doit conclure de là que le produit $(\beta)$ ne saurait être une puissance du cinquième degré.
\DRule%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{31}{I}{11}\DHead{11}{\footnotesize DE QUELQUES ÉQUATIONS INDÉTERMINÉES DU CINQUIÈME DEGRÉ.}\DSig{}{2\textsuperscript{*}}}%
\Folio{L0031}{Volume I\enspace / \enspace I}{contents-a}{\PrintNumber{L0031}{11}}%
Le théorème II se trouvant ainsi établi, nous allons donner le moyen d’en déduire un autre théorème plus général. Considérons l’équation
\[
x^5\pm y^5=2^m\mathrm{A}z^5,
\]
\noindent dans laquelle nous supposons $x$ et $y$ premiers entre eux, $m>0$, et $\mathrm{A}$ soumis aux mêmes restrictions que dans l’énoncé du théorème II. Soient $\alpha$, $\beta$, $\gamma$ des nombres positifs moindres que $5$, et tels que $x\equiv\alpha$, $\pm y\equiv\beta$, $z\equiv\gamma\Dimod{5}$ et soit encore $\mathrm{H}$ un nombre positif $<25$ et tel que $2^m\mathrm{A}\equiv \mathrm{H}\Dimod{25}$. Comme $5$ est un nombre premier, on aura
\[
x^5\equiv x,\quad y^5\equiv y,\quad z^5\equiv z,\quad\Dimod{5}.
\]
\noindent On conclut de là, en ayant égard à l’équation posée plus haut,
\[
x\pm y\equiv2^m\mathrm{A}z\quad\Dimod{5},
\]
\noindent et partant
\[
\alpha+\beta\equiv \mathrm{H}\gamma\quad\Dimod{5}.
\]

Comme $\alpha$ est le reste de $x$, on pourra poser $x=\alpha+5k$, $k$ étant un entier; on tire de là, en élevant les deux membres à la cinquième puissance,
\[
x^5=\alpha^5+5\pdot\alpha^4(5k)+\frac{5\pdot 4}{1\pdot 2}\alpha^3(5k)^2+\mathrm{etc.},
\]
\noindent et on aura donc
\[
x^5\equiv\alpha^5\quad\Dimod{25}.
\]
\noindent On trouvera de la même manière $\pm y^5\equiv\beta^5$, $z^5\equiv\gamma^5\Dimod{25}$, et comme on a aussi $2^m\mathrm{A}\equiv \mathrm{H}\Dimod{25}$, on trouvera, en ayant égard à l’équation citée,
\[
\alpha^5+\beta^5\equiv \mathrm{H}\gamma^5\quad\Dimod{25}.
\]

Si maintenant, en substituant dans cette congruence, successivement pour $\alpha$, $\beta$, toutes les combinaisons que l’on peut former avec les nombres positifs moindres que $5$, et pour $\gamma$ les valeurs correspondantes également moindres que $5$, données par la formule
\[
\alpha+\beta\equiv \mathrm{H}\gamma\quad\Dimod{5},
\]
\noindent on trouve que la congruence $\alpha^5+\beta^5\equiv \mathrm{H}\gamma^5\Dimod{25}$ ne peut subsister que lorsque $\gamma$ est nul, on sera assuré que l’équation
\[
x^5\pm y^5=2^m\mathrm{A}z^5
\]
\noindent ne peut avoir lieu, à moins qu’on ne suppose $z$ divisible par $5$. On pourra donc, dans ce cas, mettre $5z$ à la place de $z$, ce qui change notre équation%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{32}{I}{12}\DHead{12}{\footnotesize MÉMOIRE SUR L’IMPOSSIBILITÉ}}%
\Folio{L0032}{Volume I\enspace / \enspace I}{contents-a}{\PrintNumber{L0032}{12}}%
en celle-ci:
\[
x^5\pm y^5=2^m5^5\mathrm{A}z^5,
\]
\noindent qui rentre évidemment dans le théorème II, et par conséquent est impossible. Or, ce cas a lieu toutes les fois que le nombre $\mathrm{H}$ est un des huit nombres suivans, $3$, $4$, $9$, $12$, $13$, $16$, $21$, $22$, comme on peut s’en assurer par un calcul très simple. Nous avons donc ainsi ce nouveau théorème:
\begin{center}\textit{Théorème III.}\end{center}
\indent „Les nombres $m$ et $\mathrm{A}$ étant soumis aux mêmes restrictions que dans\par
\noindent „l’énoncé du théorème II, si le nombre $2^m\mathrm{A}$, étant divisé par $25$, donne un des\par
\noindent „huit restes suivans, $3$, $4$, $9$, $12$, $13$, $16$, $21$, $22$, il sera impossible de trouver\par
\noindent „deux nombres $x$ et $y$ premiers entre eux, tels que l’on ait $x^5\pm y^5=2^m\mathrm{A}z^5$.“\par

Pour donner un exemple bien simple, considérons les deux équations suivantes: $x^5\pm y^5=4z^5$, $x^5\pm y^5=16z^5$.

Comme dans ces équations on peut, sans nuire à la généralité, supposer les nombres $x$ et $y$ premiers entre eux, il sera facile de voir qu’elles rentrent dans le théorème II. En effet, si l’on fait $\mathrm{A}=1$, et successivement $m=2$, $m=4$, on aura respectivement
\[
2^m\mathrm{A}=4,\quad 2^m\mathrm{A}=16.
\]
\noindent Il est donc prouvé que les deux équations précédentes sont impossibles.

Considérons encore l’équation
\[
x^5\pm y^5=z^5,
\]
\noindent qui est une de celles que Fermat a assurées être impossibles. Par des considérations semblables à celles qui nous ont servi pour établir le théorème précédent, on peut s’assurer que cette équation ne saurait subsister, à moins qu’une des indéterminées $x$, $y$, $z$, ne soit divisible par $5$. Soit $z$ l’indéterminée divisible par $5$, car il est évident qu’on peut faire en sorte qu’une quelconque des indéterminées se trouve toute seule dans un membre. D’un autre côté, si l’on suppose ces indéterminées premières entre elles, l’une d’elles sera paire et les deux autres seront impaires. Si $z$ était paire, on pourrait remplacer cette indéterminée par $2\pdot5\pdot z$, ce qui changerait l’équation précédente en celle-ci:
\[
x^5\pm y^5=2^55^5z^5,
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{33}{I}{13}\DHead{13}{\footnotesize DE QUELQUES ÉQUATIONS INDÉTERMINÉES DU CINQUIÈME DEGRÉ.}}%
\Folio{L0033}{Volume I\enspace / \enspace I}{contents-a}{\PrintNumber{L0033}{13}}%
\noindent qui est impossible, puisqu’elle rentre évidemment dans le théorème II. Il ne resterait donc qu’à traiter le cas où l’indéterminée divisible par $5$, serait impaire; mais la méthode exposée dans ce Mémoire paraît insuffisante pour ce cas, et je ne vois pas comment on pourrait compléter la démonstration du cas particulier du théorème de Fermat, dont il vient d’être question.
\DRule
\par\Needspace{9\baselineskip}%
\begin{center}{\large ADDITION AU MÉMOIRE PRÉCÉDENT.}\end{center}
\begin{center}
\smallskip
{\footnotesize (Cette Addition a été présentée à l’Académie, et paraphée par M. le secrétaire perpétuel Fourier, le 14 novembre 1825.)\par}
\end{center}
\DRule[.09\linewidth]

Depuis que le Mémoire précédent a été présenté à l’Académie, M. Legendre a publié un second supplément à sa Théorie des nombres, dans lequel il démontre l’impossibilité de l’équation
\[
x^5\pm y^5=z^5.
\]
\noindent Le cas de l’indéterminée divisible en même temps par $2$ et par $5$, est traité dans cet ouvrage comme dans le Mémoire précédent, et l’auteur prouve ensuite l’impossibilité de l’autre cas au moyen d’une analyse nouvelle, quoique du même genre que celle qui sert pour le premier cas. L’objet de cette addition est d’établir deux théorèmes nouveaux sur les équations indéterminées du cinquième degré, et qui comprennent, comme cas particulier, le théorème de Fermat pour les cinquièmes puissances. Pour y parvenir, je m’appuie sur les résultats obtenus dans ce qui précède, et je fais usage d’une analyse semblable à celle dont M. Legendre s’est servi dans l’ouvrage cité, et que je présente de manière à montrer la grande analogie qu’elle a avec la méthode exposée dans le mémoire précédent.

Les nombres $\mathrm{P}$ et $\mathrm{Q}$, dont le premier est supposé n’être pas divisible par $5$, étant impairs tous les deux, et n’ayant pas de diviseur commun, le nombre $\mathrm{P}^2-5\mathrm{Q}^2$ sera de la forme $8k+4$, et l’on pourra faire
\[
\mathrm{P}^2-5\mathrm{Q}^2=4\mathrm{L},
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{34}{I}{14}\DHead{14}{\footnotesize MÉMOIRE SUR L’IMPOSSIBILITÉ}}%
\Folio{L0034}{Volume I\enspace / \enspace I}{contents-a}{\PrintNumber{L0034}{14}}%
\noindent $\mathrm{L}$ étant un nombre impair et non-divisible par $5$. Si nous multiplions membre par membre l’équation précédente et celle-ci,
\[
3^2-5\pdot 1^2=4,
\]
\noindent nous aurons
\[
(3\mathrm{P}\pm5\mathrm{Q})^2-5(\mathrm{P}\pm3\mathrm{Q})^2=16\mathrm{L}.
\]

Comme les nombres $\mathrm{P}$ et $\mathrm{Q}$ sont impairs tous les deux, il est évident qu’en déterminant convenablement le signe, les expressions
\[
\frac{3\mathrm{P}\pm5\mathrm{Q}}{4},\quad\frac{\mathrm{P}\pm3\mathrm{Q}}{4},
\]
\noindent seront entières l’une et l’autre; faisant en conséquence
\[
\frac{3\mathrm{P}\pm5\mathrm{Q}}{4}=\mathrm{P}',\quad\frac{\pm(\mathrm{P}\pm3\mathrm{Q})}{4}=\mathrm{Q}',
\]
\noindent le signe en dehors de la parenthèse étant choisi de manière à donner une valeur positive pour $\mathrm{Q}'$, l’équation obtenue plus haut se changera en celle-ci, ${\mathrm{P}'}^2-5{\mathrm{Q}'}^2=\mathrm{L}$, et l’on s’assurera facilement que l’on a
\[
\mathrm{P}+\mathrm{Q}\sqrt{5}=(\mathrm{P}'\pm \mathrm{Q}'\sqrt{5})(3\pm\sqrt{5}).
\]
\noindent les signes étant convenablement choisis, et que les nombres $\mathrm{P}'$ et $\mathrm{Q}'$ sont premiers entre eux, et de plus l’un pair, l’autre impair.

Supposons maintenant que le nombre $\mathrm{L}$ doive être une cinquième puissance. On satisfera à cette condition de la manière la plus générale en posant
\[
\mathrm{P}'+\mathrm{Q}'\sqrt{5}=(\mathrm{M}\pm \mathrm{N}\sqrt{5})^5(9\pm4\sqrt{5})^p.
\]
\noindent En substituant cette valeur dans la dernière équation, on aura celle-ci:
\[
\mathrm{P}+\mathrm{Q}\sqrt{5}=(\mathrm{M}\pm \mathrm{N}\sqrt{5})^5(9\pm4\sqrt{5})^p(3\pm\sqrt{5}),
\]
\noindent dans laquelle les signes sont indépendans, comme dans les deux équations précédentes. On peut faire $p=5k\pm r$, $k$ étant entier et positif, et $r$ ayant une de ces trois valeurs, $0$, $1$, $2$, la quantité $(9\pm4\sqrt{5})^p$ se décomposera ainsi en ces deux facteurs $(9\pm4\sqrt{5})^{5k}$ et $(9\pm4\sqrt{5})^{\pm r}$ dont le premier peut être omis parce qu’il rentre dans $(\mathrm{M}\pm \mathrm{N}\sqrt{5})^5$. Si nous observons de plus qu’en vertu de l’équation
\[
9\pm4\sqrt{5}=(9\mp4\sqrt{5})^{-1},
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{35}{I}{15}\DHead{15}{\footnotesize DE QUELQUES ÉQUATIONS INDÉTERMINÉES DU CINQUIÈME DEGRÉ.}}%
\Folio{L0035}{Volume I\enspace / \enspace I}{contents-a}{\PrintNumber{L0035}{15}}%
\noindent on peut changer dans $(9\pm4\sqrt{5})^{\pm r}$ simultanément les signes de $r$ et du radical, nous pouvons supposer le signe de $r$ positif, et l’équation donnée plus haut deviendra
\[
\mathrm{P}+\mathrm{Q}\sqrt{5}=(\mathrm{M}\pm \mathrm{N}\sqrt{5})^5(9\pm4\sqrt{5})^r(3\pm\sqrt{5}).
\]
\noindent $\mathrm{L}$ devant toujours être la cinquième puissance d’un nombre impair et non-divisible par $5$, déterminons les conditions nécessaires pour que $\mathrm{Q}$ soit divisible par $5$. Comme le coefficient de $\sqrt{5}$, dans le développement de $(\mathrm{M}\pm \mathrm{N}\sqrt{5})^5$ est divisible par $5$, et que la partie rationnelle de ce développement ne l’est pas, $\mathrm{M}$ n’étant pas divisible par $5$, on conclut, comme dans la démonstration du théorème I, que pour que $\mathrm{Q}$ puisse être divisible par $5$, il faut que le coefficient de $\sqrt{5}$, dans la valeur développée de $(9\pm4\sqrt{5})^r(3\pm\sqrt{5})$ le soit.

Or, en substituant pour $r$ successivement les trois valeurs $0$, $1$, $2$, on trouve que cela n’a lieu que dans le cas de $r=2$, les signes des radicaux dans les deux facteurs $(9\pm4\sqrt{5})^r$ et $(3\pm\sqrt{5})$ étant en même temps opposés. Si l’on fait attention que l’on a
\[
\frac{(3\pm\sqrt{5})^3}{2^3}=9\pm4\sqrt{5}\quad\text{et}\quad3\mp\sqrt{5}=\frac{4}{3\pm\sqrt{5}},
\]
\noindent on trouvera que le produit précédent sera, dans le cas dont il s’agit, équivalent à
\[
\frac{(3\pm\sqrt{5})^5}{2^4},
\]
\noindent valeur dont la substitution dans l’équation obtenue plus haut, la change en celle-ci:
\[
\mathrm{P}+\mathrm{Q}\sqrt{5}=\frac{(\mathrm{M}\pm \mathrm{N}\sqrt{5})^5(3\pm\sqrt{5})^5}{2^4}.
\]

Les nombres $\mathrm{M}$ et $\mathrm{N}$ étant l’un pair, l’autre impair, les nombres $\varphi$ et $\psi$ déterminés par l’équation
\[
\varphi+\psi\sqrt{5}=(\mathrm{M}\pm \mathrm{N}\sqrt{5})(3\pm\sqrt{5})
\]
\noindent seront impairs l’un et l’autre, et l’on aura
\[
\mathrm{P}+\mathrm{Q}\sqrt{5}=\frac{(\varphi+\psi\sqrt{5})^5}{2^4}
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{36}{I}{16}\DHead{16}{\footnotesize MÉMOIRE SUR L’IMPOSSIBILITÉ}}%
\Folio{L0036}{Volume I\enspace / \enspace I}{contents-a}{\PrintNumber{L0036}{16}}%
\noindent et par conséquent
\begin{align*}
\mathrm{P}&=\varphi\,\frac{(\varphi^4+2\pdot 5^2\varphi^2\psi^2+5^3\psi^4)}{2^4},\\
\mathrm{Q}&=5\psi\,\frac{(\varphi^4+10\varphi^2\psi^2+5\psi^4)}{2^4}.
\end{align*}

Pour que $\mathrm{P}$ et $\mathrm{Q}$ soient premiers entre eux, il faut que $\varphi$ et $\psi$ n’aient pas de diviseur commun, et que le premier de ces nombres ne soit pas divisible par $5$, et réciproquement, si les nombres $\varphi$ et $\psi$, dont le premier est supposé ne pas être divisible par $5$, n’ont pas de diviseur commun, et sont impairs l’un et l’autre, les nombres $\mathrm{P}$ et $\mathrm{Q}$ seront entiers et premiers entre eux. En effet, le quart de la quantité $\varphi^4+10\varphi^2\psi^2+5\psi^4$, pouvant se mettre sous la forme
\[
\left(\frac{\varphi^2+5\psi^2}{2}\right)^2-5(\psi^2)^2,
\]
\noindent et cette dernière expression étant évidemment le quadruple d’un nombre impair, on voit que la valeur de $\mathrm{Q}$ est entière et impaire; la même chose se prouvera pour la valeur de $\mathrm{P}$, et l’on s’assurera facilement que les nombres $\mathrm{P}$ et $\mathrm{Q}$, qui sont impairs tous les deux, n’ont pas de diviseur commun. Nous avons donc ainsi ce théorème:
\begin{center}\textit{Théorème IV.}\end{center}
\indent „Les nombres $\mathrm{P}$ et $\mathrm{Q}$ devant être premiers entre eux, et impairs l’un\par
\noindent „et l’autre, et le dernier devant être divisible par $5$, je dis que pour égaler le\par
\noindent „binome $\mathrm{P}^2-5\mathrm{Q}^2$, au quadruple d’une cinquième puissance avec toute la géné-\par
\noindent „ralité convenable, il suffira de poser\par
\[
\mathrm{P}+\mathrm{Q}\sqrt{5}=\frac{(\varphi+\psi\sqrt{5})^5}{2^4},
\]
\noindent „les nombres indéterminés $\varphi$ et $\psi$ étant premiers entre eux, impairs l’un et\par
\noindent „l’autre, et le premier de plus non-divisible par $5$\DMark{(*)}\PrintNote{L0036-1}{16}{\DMark{(*)}\, Ce théorème, comme le théorème I, a ses analogues pour beaucoup d’autres nombres premiers.}.“\par

Voici maintenant le premier des théorèmes nouveaux que nous avons annoncés au commencement de cette addition.%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{37}{I}{17}\DHead{17}{\footnotesize DE QUELQUES ÉQUATIONS INDÉTERMINÉES DU CINQUIÈME DEGRÉ.}\DSig{G. Lejeune Dirichlet’s Werke.}{3}}%
\Folio{L0037}{Volume I\enspace / \enspace I}{contents-a}{\PrintNumber{L0037}{17}}%
\begin{center}\textit{Théorème V.}\end{center}
\indent „La lettre $n$ désignant un nombre positif autre que $0$ et $2$, et le\par
\noindent „nombre $\mathrm{A}$ n’étant divisible ni par $2$ ni par $5$, ni par aucun nombre premier\par
\noindent „de l’une de ces deux formes $10k\pm1$, il sera impossible de trouver deux\par
\noindent „nombres $x$ et $y$ premiers entre eux, et tels que\par
\[
x^5\pm y^5=5^n\mathrm{A}z^5\DRight{($\gamma$).“}
\]

Les nombres $x$ et $y$ peuvent être impairs tous les deux, ou l’un pair et l’autre impair. Dans le premier cas, $z$ sera divisible par $2$, et l’on pourra mettre $2z$ à la place de $z$, ce qui changera l’équation $(\gamma)$ en celle-ci:
\[
x^5\pm y^5=2^55^n\mathrm{A}z^5,
\]
\noindent qui est impossible puisqu’elle rentre évidemment dans le théorème II. Reste donc à prouver l’impossibilité du second cas où l’on suppose les nombres $x$, $y$, l’un pair, l’autre impair. Si nous faisons
\[
x\pm y=p,\quad x\mp y=q,
\]
\noindent nous aurons
\[
2x=p+q,\quad\pm2y=p-q,
\]
\noindent et les nombres $p$ et $q$ seront premiers entre eux, et de plus impairs l’un et l’autre. En substituant les valeurs précédentes de $2x$ et $\pm2y$ dans l’équation $(\gamma)$, après en avoir multiplié les deux membres par $2^5$, on aura
\[
p(p^4+10p^2q^2+5q^4)=2^45^n\mathrm{A}z^5.
\]
\noindent Comme $p$ doit évidemment être divisible par $5$, nous ferons $p=5r$, ce qui donnera
\[
5^2r(q^4+2\pdot 5^2q^2r^2+5^3r^4)=2^45^n\mathrm{A}z^5.
\]
\noindent Le nombre $n$ est par hypothèse égal à l’unité ou plus grand que $2$. Si $n$ est égal à l’unité, il faudra, dans l’équation précédente, supposer $z$ divisible par $5$. On pourra donc, dans ce cas, mettre $5z$ à la place de $z$, ou, ce qui est la même chose, donner à $5$ l’exposant $6$, d’où l’on voit que l’on peut supposer dans tous les cas que $n>2$.

Si l’on met l’équation précédente sous cette forme
\[
r(q^4+2\pdot 5^2q^2r^2+5^3r^4)=2^45^{n-2}\mathrm{A}z^5,
\]
\noindent et qu’on fasse attention que $n>2$, et que $q$ est premier à $p=5r$, on voit que $r$ doit être supposé divisible par $5$.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{38}{I}{18}\DHead{18}{\footnotesize MÉMOIRE SUR L’IMPOSSIBILITÉ}}%
\Folio{L0038}{Volume I\enspace / \enspace I}{contents-a}{\PrintNumber{L0038}{18}}%
Choisissons maintenant un nombre positif $\nu$ tel que $n+\nu-2$ soit divisible par $5$ et un nombre $\mathrm{B}$ qui n’ait d’autre diviseur premier que le nombre $\mathrm{A}$ et tel que le produit $\mathrm{AB}$ soit une cinquième puissance. Multipliant la dernière équation par $5^{\nu}\mathrm{B}$, nous aurons
\[
5^{\nu}\mathrm{B}r(q^4+2\pdot 5^2q^2r^2+5^3r^4)=2^45^{n+\nu-2}\mathrm{AB}z^5.
\]

Le facteur trinome pouvant se mettre sous la forme $(q^2+5^2r^2)^2-5(10r^2)^2$ et les nombres $q^2+5^2r^2$, $10r^2$ n’ayant évidemment d’autre diviseur commun que $2$, tous les diviseurs premiers impairs du facteur trinome seront d’une de ces formes $10k\pm1$, et le facteur trinome sera par conséquent premier à $\mathrm{B}$. Il est évident qu’il est aussi premier à $5^{\nu}r$, et par conséquent à $5^{\nu}\mathrm{B}r$.

Comme le facteur $5^{\nu}\mathrm{B}r$ et le facteur trinome sont premiers entre eux, et que le premier de ces facteurs est impair, il faut en vertu de la dernière équation, dont le second membre est le produit de $2^4$ et de la cinquième puissance d’un nombre impair, que $5^{\nu}\mathrm{B}r$ soit une cinquième puissance, et le facteur trinome une cinquième puissance multipliée par $2^4$.

Le quart du facteur trinome devant être le quadruple d’une cinquième puissance, et ce quart pouvant se mettre sous la forme
\[
\left(\frac{q^2+5^2r^2}{2}\right)^2-5(5r^2)^2,
\]
\noindent où les nombres $\dfrac{q^2+5^2r^2}{2}$, $5r^2$, sont évidemment premiers entre eux, impairs l’un et l’autre, et le dernier de plus divisible par $5$, il suffira en vertu du théorème établi au commencement de cette addition, pour égaler le quart du facteur trinome au quadruple d’une cinquième puissance, de poser ces deux équations
\begin{align*}
\frac{q^2+5^2r^2}{2}&=t\,\frac{(t^4+2\pdot 5^2t^2s^2+5^3s^4)}{2^4}\\
5r^2&=5s\,\frac{(t^4+10t^2s^2+5s^4)}{2^4},
\end{align*}
\noindent les nombres indéterminés $t$ et $s$ devant être supposés premiers entre eux, impairs l’un et l’autre, et le premier de plus non-divisible par $5$. Comme $t$ n’est pas divisible par $5$, et que $r$ l’est comme nous l’avons vu ci-dessus, il faut, en vertu de la dernière des équations précédentes, que $s$ soit divisible par $5$.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{39}{I}{19}\DHead{19}{\footnotesize DE QUELQUES ÉQUATIONS INDÉTERMINÉES DU CINQUIÈME DEGRÉ.}\DSig{}{3\textsuperscript{*}}}%
\Folio{L0039}{Volume I\enspace / \enspace I}{contents-a}{\PrintNumber{L0039}{19}}%
Nous avons vu plus haut que $5^{\nu}\mathrm{B}r$ devait être une cinquième puissance. Le nombre $5^{2\nu}\mathrm{B}^2r^2$, carré du précédent, devra donc être une puissance du même degré, et même du dixième degré.

Or, en multipliant par $2^4\pdot 5^{2\nu-1}\mathrm{B}^2$ les deux membres de la dernière équation, on aura celle-ci:
\[
2^45^{2\nu}\mathrm{B}^2r^2=5^{2\nu}\mathrm{B}^2s(t^4+10t^2s^2+5s^4).
\]

Si donc nous faisons pour abréger $2\nu=h$, $\mathrm{B}^2=\mathrm{C}$, tout se réduit à faire voir qu’il est impossible de trouver deux nombres $t$ et $s$ premiers entre eux, impairs l’un et l’autre, et dont le dernier $s$ soit de plus divisible par $5$, tels que le produit
\[
5^h\mathrm{C}s(t^4+10t^2s^2+5s^4)\DRight{($\delta$)}
\]
\noindent soit une cinquième puissance multipliée pas $2^4$.

Il est facile de voir que le produit $(\delta)$ ne saurait être le produit de $2^4$ et d’une cinquième puissance, à moins que $5^h\mathrm{C}s$ ne soit une cinquième puissance, et le facteur trinome une cinquième puissance multipliée par $2^4$.

Le quart du facteur trinome devant être le quadruple d’une cinquième puissance, et ce quart pouvant se mettre sous la forme
\[
\left(\frac{t^2+5s^2}{2}\right)^2-5(s^2)^2,
\]
\noindent où les nombres $\dfrac{t^2+5s^2}{2}$, $s^2$ sont évidemment premiers entre eux, impairs l’un et l’autre, et le dernier de plus divisible par $5$, il suffira, pour égaler le facteur trinome divisé par $4$ au quadruple d’une cinquième puissance, de poser ces équations
\begin{align*}
\frac{t^2+5s^2}{2}&=t'\,\frac{({t'}^4+2\pdot 5^2{t'}^2{s'}^2+5^3{s'}^4)}{2^4}\\
s^2&=5s'\,\frac{({t'}^4+10{t'}^2{s'}^2+5{s'}^4)}{2^4},
\end{align*}
\noindent les nombres $t'$ et $s'$ étant supposés premiers entre eux, impairs l’un et l’autre, et le premier $t'$ de plus non-divisible par $5$. Comme $s$ est divisible par $5$, et que $t'$ ne l’est plus, il faut, d’après la dernière équation, que $s'$ soit aussi divisible par $5$. On conclut encore de la dernière équation, que $\dfrac{25}{16}{s'}^5<s^2$ et par suite que $s'$ est beaucoup plus petit que $s$.

Le nombre $5^h\mathrm{C}s$ devant être une cinquième puissance, $5^{2h}\mathrm{C}^2s^2$ carré du nombre précédent, devra être une puissance du même degré, et même du dixième%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{40}{I}{20}\DHead{20}{\footnotesize SUR L’IMPOSSIBILITÉ DE QUELQUES ÉQUAT. INDÉTERM. DU CINQUIÈME DEGRÉ.}}%
\Folio{L0040}{Volume I\enspace / \enspace I}{contents-a}{\PrintNumber{L0040}{20}}%
degré. Or, en multipliant par $2^45^{2h}\mathrm{C}^2$ les deux membres de la dernière équation, on aura celle-ci:
\[
2^45^{2h}\mathrm{C}^2s^2=5^{2h+1}\mathrm{C}^2s'({t'}^4+10{t'}^2{s'}^2+5{s'}^4)
\]
\noindent ou ce qui est la même chose, en faisant $2h+1=h'$, $\mathrm{C}^2=\mathrm{C}'$, dans le second membre,
\[
2^45^{2h}\mathrm{C}^2s^2=5^{h'}\mathrm{C}'s'({t'}^4+10{t'}^2{s'}^2+5{s'}^4),\DRight{($\delta'$)}
\]
\noindent équation dont les deux membres devront être des cinquièmes puissances multipliées par $2^4$.

Le produit $(\delta')$ étant parfaitement semblable au produit $(\delta)$, et le nombre $s'$ étant beaucoup plus petit que le nombre $s$, on conclura, comme dans la démonstration du théorème II du mémoire précédent, que le produit $(\delta)$ ne saurait être égal à une cinquième puissance, multipliée par $2^4$, et que par conséquent l’équation $(\gamma)$ ne saurait avoir lieu.
\DRule

Le théorème de Fermat, pour le cas des cinquièmes puissances, est compris comme cas particulier dans le théorème que nous venons d’établir. En effet, l’équation $x^5\pm y^5=z^5$ ne pouvant avoir lieu, à moins qu’une des indéterminées, $z$ par exemple, ne soit divisible par $5$, nous pouvons mettre $5z$ à la place de $z$; ce qui donnera $x^5\pm y^5=5^5z^5$, équation impossible, puisqu’elle rentre dans le dernier théorème.

Un raisonnement tout-à-fait semblable à celui au moyen duquel nous avons établi le théorème III, en partant du théorème II, peut servir à déduire du théorème que nous venons de démontrer un nouveau théorème qui peut s’énoncer comme il suit:
\begin{center}\textit{Théorème VI.}\end{center}
\indent „Le nombre $\mathrm{A}$ étant soumis aux mêmes restrictions que dans l’énoncé\par
\noindent „du théorème V, et ce nombre donnant un des huit restes suivans, $3$, $4$, $9$,\par
\noindent „$12$, $13$, $16$, $21$, $22$, lorsqu’il est divisé par $25$, il sera impossible de trouver\par
\noindent „deux nombres $x$ et $y$ premiers entre eux, et tels que l’on ait $x^5\pm y^5=\mathrm{A}z^5$.“\par
\begin{center}{\small FIN.}\end{center}
\DRule%
\par\endgroup%
\Needspace{.58\textheight}\bigskip%
\DMarkPage{L0041}{II. Fifth powers, Crelle printing}%
\begingroup%
\PrintInfo{\DPage{41}{II}{21}\DHead{}{}}%
\PrintInfo{\DPage{42}{II}{22}\DHead{}{}}%
\Folio{L0041}{Volume I\enspace / \enspace II}{contents-a}{\PrintNumber{L0041}{21}--\PrintNumber{L0042}{22}}%
\begin{center}
{\Large MÉMOIRE SUR L’IMPOSSIBILITÉ DE QUELQUES\\[4pt]
ÉQUATIONS INDÉTERMINÉES DU CINQUIÈME\\[4pt]
DEGRÉ.\par}
\smallskip{}
{\small PAR\par}
\smallskip{}
{\large Mr. LEJEUNE DIRICHLET,\par}
{\footnotesize PROFESSEUR EN MATHÉMATIQUES.\par}
\smallskip{}
{\small LU A L’ACADÉMIE ROYALE DES SCIENCES (INSTITUT DE FRANCE), LE 11 JUILLET 1825,\\
PAR L’AUTEUR.\par}
\end{center}
\smallskip{}
\DBand{\textls{Crelle}, Journal für die reine und angewandte Mathematik, Bd.~3 S.~354---375.}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{43}{II}{23}\DHead{}{}}%
\Folio{L0043}{Volume I\enspace / \enspace II}{contents-a}{\PrintNumber{L0043}{23}}%
\begin{center}
{\Large MÉMOIRE SUR L’IMPOSSIBILITÉ DE QUELQUES ÉQUATIONS\\
INDÉTERMINÉES DU CINQUIÈME DEGRÉ.\par}
{\small Lu à l’Académie royale des Sciences (Institut de France) le 11 juillet 1825, par l’auteur.\par}
\smallskip
{\footnotesize (D’APRÈS LE RAPPORT DE MM. LACROIX ET LEGENDRE, CE MÉMOIRE A ÉTÉ APPROUVÉ, ET
DOIT ÊTRE IMPRIMÉ DANS LE RECUEIL DES MÉMOIRES DE SAVANTS ÉTRANGERS\DMark{*)}\PrintNote{L0043-1}{23}{\DMark{*)}\, Ce Mémoire n’a pas encore été publié jusqu’ici.\hfill\textls{(Note d. réd.)}}).\par}
\end{center}
\DRule[.09\linewidth]

On sait que la théorie des équations indéterminées des degrés supérieurs au second, est encore très peu avancée; il est vrai qu'il y a une infinité d'équations de tous les degrés dont on peut démontrer l'impossibilité en faisant voir que quelles que soient les valeurs que l'on attribue aux indéterminées, les deux membres de l'équation proposée ne peuvent jamais donner le même reste lorsqu'on les divise par un certain nombre ou module; mais lorsqu'une équation ne peut pas être traitée par ce moyen, il devient difficile de prouver qu'elle est impossible, et on n'y est parvenu, jusqu'à présent, que pour un très petit nombre d'équations. Toutes ces équations sont très particulières, et d'une forme telle, que lorsqu'on cherche à les résoudre, on est naturellement conduit à une ou plusieurs formules quadratiques qu'il s'agit d'égaler à des puissances parfaites. On satisfait ensuite de la manière la plus générale à cette condition, en exprimant les indéterminées par d'autres, dont les premières deviennent des fonctions entières, et il se trouve, du moins dans tous les cas où la méthode dont il est question réussit, que les nouvelles indéterminées ou d'autres quantités qui en dépendent d'une manière très simple, satisfont également à une équation semblable à l'équation proposée. Comme les nouvelles indéterminées sont en même temps plus petites que les indéterminées primitives, l'impossibilité de l'équation proposée se trouve établie; car il est évident que si elle était possible, on aurait le moyen d'obtenir une suite décroissante et indéfinie de nombres entiers, ce qui implique contradiction. C'est de cette%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{44}{II}{24}\DHead{24}{\footnotesize MÉMOIRE SUR L’IMPOSSIBILITÉ}}%
\Folio{L0044}{Volume I\enspace / \enspace II}{contents-a}{\PrintNumber{L0044}{24}}%
manière que \textsc{Fermat} et \textsc{Euler} ont prouvé l'impossibilité de plusieurs équations du troisième et du quatrième degré.

En essayant d'appliquer des considérations semblables à quelques équations du cinquième degré et d'une forme analogue à celles des équations traitées par \textsc{Fermat} et \textsc{Euler}, on est arrêté tout aussitôt. La formule quadratique à laquelle on arrive, et qu'il faut égaler à une cinquième puissance, admet plusieurs solutions différentes, et parmi ces solutions, il n'y en a qu'une seule qui conduise à une équation semblable à l'équation proposée. En réfléchissant à cette difficulté, j'ai reconnu qu'elle pouvait être levée très simplement en assujettissant à quelques conditions le nombre déterminé qui entre dans l'équation. Il résulte d'un théorème exposé dans les préliminaires, que lorsque ces conditions se trouvent remplies, les différentes solutions dont la formule quadratique est susceptible, en général, doivent être rejetées, à l'exception d'une seule, qui est précisément celle de laquelle on déduit des nombres qui satisfont à une équation semblable à l'équation proposée. On parvient ainsi à établir l'impossibilité d'une classe assez étendue d'équations indéterminées du cinquième degré. Le premier membre de ces équations est la somme ou la différence de deux cinquièmes puissances, et le second membre est le produit d'une cinquième puissance et d'un nombre déterminé assujetti à différentes conditions. En attribuant à ce nombre des valeurs particulières compatibles avec ces conditions, on peut obtenir autant de théorèmes particuliers que l'on veut. Cette généralité de nos théorèmes est d'autant plus singulière, que les équations analogues du troisième et du quatrième degré, dont l'impossibilité a été démontrée jusqu'à présent, ne sont qu'en nombre fini et même très petit.

\begin{center}\textls{Théorème I.}\end{center}

\indent „Soit $l$ un nombre premier impair non-diviseur du nombre $a$ et supposons que l'on ait:
\begin{equation*}
\tag*{(1)}\delta^2-a\varepsilon^2=l;
\end{equation*}
\noindent on satisfera, comme on sait, à l'équation:
\begin{equation*}
\tag*{(2)}d^2-ae^2=l^n
\end{equation*}
\noindent par les nombres $d$ et $e$ que donne la formule:
\begin{equation*}
\tag*{(3)}(\delta+\varepsilon\sqrt{a})^n=d+e\sqrt{a},
\end{equation*}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{45}{II}{25}\DHead{25}{\footnotesize DE QUELQUES ÉQUATIONS INDÉTERMINÉES DU CINQUIÈME DEGRÉ.}\DSig{G. Lejeune Dirichlet’s Werke.}{4}}%
\Folio{L0045}{Volume I\enspace / \enspace II}{contents-a}{\PrintNumber{L0045}{25}}%
\noindent lorsqu'on y égale les parties rationnelles et les coefficients de $\sqrt{a}$; je dis de plus que les nombres $d$ et $e$ ainsi obtenus seront premiers entre eux\DMark{*)}\PrintNote{L0045-1}{25}{\DMark{*)}\, Si le nombre $l$, au lieu d'être premier, était un nombre impair quelconque et que les nombres $\delta$ et $a\varepsilon$ fussent premiers entre eux, les nombres $d$ et $ae$ seraient également premiers entre eux, comme il est facile de s'en assurer par un raisonnement parfaitement semblable à celui dont nous faisons usage dans le texte.}.“

Il est évident, par l'équation (2), que si les nombres $d$ et $e$ avaient un diviseur commun, ce ne pourrait être que le nombre $l$ ou une puissance de ce nombre. Il suffira donc de faire voir que $d$ n'est pas divisible par $l$. La formule (3) donne cette valeur de $d$:
\[
d=\delta^n+\frac{n(n-1)}{1\pdot 2}a\delta^{n-2}\varepsilon^2+\frac{n(n-1)(n-2)(n-3)}{1\pdot 2\pdot 3\pdot 4}a^2\delta^{n-4}\varepsilon^4+\mathrm{etc.}
\]
\noindent D'un autre côté, on conclut de l'équation (1), en se servant du signe employé par M. \textsc{Gauss}:
\[
\delta^2\equiv a\varepsilon^2,
\quad \delta^4\equiv a^2\varepsilon^4,
\quad \delta^6\equiv a^3\varepsilon^6,
\quad \Ddots{3} \Dmod{l},
\]
\noindent et en multipliant respectivement par $\delta^{n-2}$, $\delta^{n-4}$, \Ddots{3}:
\[
\delta^n\equiv a\delta^{n-2}\varepsilon^2,
\quad \delta^n\equiv a^2\delta^{n-4}\varepsilon^4,
\quad \Ddots{3} \Dmod{l}.
\]
\noindent En combinant ces congruences avec l'équation qui donne $d$, on aura:
\[
d\equiv\delta^n\left(1+\frac{n(n-1)}{1\pdot 2}+\frac{n(n-1)(n-2)(n-3)}{1\pdot 2\pdot 3\pdot 4}+\mathrm{etc.}\right),
\]
\noindent ou, ce qui est la même chose, la quantité entre les crochets étant le développement de $\frac12[(1+1)^n+(1-1)^n]$ et par conséquent égale à $2^{n-1}$:
\[
d\equiv2^{n-1}\delta^n\Dmod{l}.
\]
\noindent Il est maintenant facile de voir que $d$ n'est pas divisible par $l$, car il faudrait pour cela que $\delta$ fût divisible par $l$; mais la seule inspection de l'équation (1) montre que cela est impossible, $\delta$ et $\varepsilon$ étant évidemment premiers entre eux et $a$ non divisible par $l$.

\begin{center}\textls{Théorème II.}\end{center}

\indent „La lettre $l$ désignant un nombre premier impair non-diviseur de $a$, si l'on suppose que l'on ait:
\begin{align*}
\tag*{(4)}d^2-ae^2&=l^n,\\
\tag*{(5)}d'^2-ae'^2&=l^n,
\end{align*}
\noindent les nombres $d$ et $e$, $d'$ et $e'$ étant premiers entre eux, je dis que l'on pourra%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{46}{II}{26}\DHead{26}{\footnotesize MÉMOIRE SUR L’IMPOSSIBILITÉ}}%
\Folio{L0046}{Volume I\enspace / \enspace II}{contents-a}{\PrintNumber{L0046}{26}}%
trouver deux nombres $t$ et $u$ satisfaisant à l'équation:
\begin{equation*}
\tag*{(6)}t^2-au^2=1
\end{equation*}
\noindent et en outre tels que l'on ait:
\begin{equation*}
\tag*{(7)}(d'\pm e'\sqrt{a})(t\pm u\sqrt{a})=d+e\sqrt{a},
\end{equation*}
\noindent les signes étant convenablement choisis et les parties rationnelles et les coefficients de $\sqrt{a}$ égalés séparément.“

Les équations (4) et (5) donnent immédiatement:
\[
d^2\equiv ae^2,
\quad d'^2\equiv ae'^2,\Dmod{l^n};
\]
\noindent on conclut de là en multipliant membre à membre:
\[
d^2d'^2\equiv a^2e^2e'^2\Dmod{l^n},
\]
\noindent et en transposant:
\[
d^2d'^2-a^2e^2e'^2\equiv(dd'+aee')(dd'-aee')\equiv0\Dmod{l^n}.
\]
\noindent On voit par cette congruence qu'un des nombres $dd'+aee'$, $dd'-aee'$ est divisible par $l^n$ ou qu'ils sont l'un et l'autre divisibles par $l$\DMark{*)}\PrintNote{L0046-1}{26}{\DMark{*)}\, Dans le cas de $n=1$, la première hypothèse est comprise dans la seconde et a par conséquent nécessairement lieu, mais le même raisonnement prouverait toujours l'impossibilité de la seconde.}.

Mais il est facile de voir que ce dernier cas est impossible; en effet, si ces nombres étaient tous les deux divisibles par $l$, leur somme $2dd'$ le serait également; il faudrait donc, dans ce cas, qu'un des nombres $d$, $d'$ fût divisible par $l$; mais on s'assurera facilement que cela ne saurait être, en ayant égard aux suppositions faites dans l'énoncé du théorème. L'expression $\dfrac{dd'\pm aee'}{l^n}$ avec le signe convenable sera donc un entier. Nous ferons, pour plus de simplicité, $i=\pm1$, $i$ étant choisi de manière à rendre entière l'expression précédente.

Si l'on multiplie membre à membre les équations (4) et (5), on aura celle-ci:
\[
(dd'\pm aee')^2-a(d'\pm de')^2=e^{2n},
\]
\noindent dans laquelle on peut prendre à volonté les signes supérieurs ou les signes inférieurs. On a donc aussi:
\[
(dd'+iaee')^2-a(d'e+ide')^2=l^{2n}.
\]
\noindent Le nombre $dd'+iaee'$ étant divisible par $l^n$, et $a$ n'étant pas divisible par $l$,%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{47}{II}{27}\DHead{27}{\footnotesize DE QUELQUES ÉQUATIONS INDÉTERMINÉES DU CINQUIÈME DEGRÉ.}\DSig{}{4\textsuperscript{*}}}%
\Folio{L0047}{Volume I\enspace / \enspace II}{contents-a}{\PrintNumber{L0047}{27}}%
on voit, par l'équation précédente que $d'e+ide'$ est également divisible par $l^n$. Cela posé, je dis qu'on aura:
\[
t=\frac{dd'+iaee'}{l^n},\qquad
u=\frac{i'(d'e+ide')}{l^n},
\]
\noindent $i'$ étant $1$, ou $-1$ selon que la quantité entre les parenthèses est positive ou négative. En effet, on aura en divisant les deux nombres de l'équation donnée plus haut par $l^{2n}$:
\[
\left(\frac{dd'+iaee'}{l^n}\right)^2-a\left(\frac{d'e+ide'}{l^n}\right)^2=1,
\]
\noindent ou, ce qui est la même chose, $t^2-au^2=1$, et on s'assurera facilement par la substitution que les valeurs précédentes de $t$ et $u$ satisfont aussi à l'équation (7), en y déterminant les signes de cette manière:
\[
(d'-ie'\sqrt{a})(t+i'u\sqrt{a})=d+e\sqrt{a}.
\]

\textls{Remarque.} Comme il est évident qu'on peut changer simultanément les signes de $e'$, $u$, $e$ dans l'équation:
\[
(d'\pm e'\sqrt{a})(t\pm u\sqrt{a})=d+e\sqrt{a},
\]
\noindent on voit que l'on peut poser:
\[
(d'\pm e'\sqrt{a})(t\pm u\sqrt{a})=(d\pm e\sqrt{a}),
\]
\noindent le signe de $e$ étant à volonté et les signes de $e'$ et $u$ étant convenablement choisis.

\begin{center}\textls{Théorème III.}\end{center}

\indent „La lettre $l$ désignant un nombre premier impair non-diviseur de $a$, et $k$ un nombre impair qui n'a pas de diviseur commun avec $a$ et qui n'est pas divisible par $l$, si nous supposons que l'on ait ces deux équations $D^2-aE^2=l^nk$, $d^2-ae^2=l^n$, et que les nombres $D$ et $E$, $d$ et $e$ soient premiers entre eux, je dis que l'on pourra trouver deux nombres $D'$ et $E'$, premiers entre eux, satisfaisant à l'équation $D'^2-5E'^2=k$, et en outre tels que l'on ait:
\[
(D'\pm E'\sqrt{a})(d\pm e\sqrt{a})=D+E\sqrt{a},
\]
\noindent les signes étant convenablement choisis et les parties rationnelles et les coefficients de $\sqrt{a}$ étant égalés séparément.“

La démonstration de ce théorème est tellement semblable à celle du théorème II. que nous nous dispenserons de la développer ici.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{48}{II}{28}\DHead{28}{\footnotesize MÉMOIRE SUR L’IMPOSSIBILITÉ}}%
\Folio{L0048}{Volume I\enspace / \enspace II}{contents-a}{\PrintNumber{L0048}{28}}%
Il y a ici une remarque semblable à faire et l'on voit très facilement que l'on peut poser:
\[
(D'\pm E'\sqrt{a})(d\pm e\sqrt{a})=D\pm E\sqrt{a},
\]
\noindent le signe de $E$ étant à volonté et les signes de $E'$ et $e$ étant convenablement choisis.

Les théorèmes que nous venons d'établir et qui peuvent être utiles dans plusieurs occasions, vont nous servir maintenant à établir une proposition relative à la manière de rendre le binôme $P^2-5Q^2$, dans lequel $P$ et $Q$ sont des nombres indéterminés soumis à la restriction d'être premiers entre eux, égal à une cinquième puissance. Cette proposition consiste en ce que, pour égaler le binôme $P^2-5Q^2$ de la manière la plus générale à une cinquième puissance impaire et non-divisible par $5$, on n'a qu'à poser:
\[
P+Q\sqrt{5}=(M\pm N\sqrt{5})^5(t\pm u\sqrt{5}),
\]
\noindent $M$ et $N$ étant de nouvelles indéterminées soumises à la seule restriction d'être premières entre elles, l'une paire, l'autre impaire et la première de plus non-divisible par $5$; et les lettres $t$ et $u$ désignant la solution générale de l'équation $t^2-5u^2=1$; ce qui veut dire que toutes les fois que, $P$ et $Q$ étant premiers entre eux, le binôme $P^2-5Q^2$ est une cinquième puissance impaire non-divisible par $5$, il existe des nombres $M$ et $N$ premiers entre eux et tels qu'on ait:
\[
P+Q\sqrt{5}=(M\pm N\sqrt{5})^5(t\pm u\sqrt{5}),
\]
\noindent $t$ et $u$ satisfaisant à l'équation $t^2-5u^2=1$.

Pour nous assurer de la vérité de cette proposition, posons $P^2-5Q^2=L$, $L$ désignant une cinquième puissance impaire, non-divisible par $5$ et voyons ce qui en résulte sur la nature des nombres $P$ et $Q$. Désignons par $l$ l'un quelconque des diviseurs premiers de $L$ et soit $l^{5n}$ la puissance la plus élevée de $l$, qui divise $L$, de sorte qu'en faisant $L=l^{5n}L'$, $L'$ soit premier à $l$. Il résulte d'un théorème connu, que le nombre $l$ qui divise $P^2-5Q^2$ sera lui-même de la forme $\delta^2-5\varepsilon^2$. Si nous posons maintenant:
\[
(\delta+\varepsilon\sqrt{5})^n=d+e\sqrt{5},\qquad
(\delta+\varepsilon\sqrt{5})^{5n}=D+E\sqrt{5},
\]
\noindent $d$ et $e$, $D$ et $E$ seront premiers entre eux en vertu du théorème I., et l'on aura l'équation:
\[
(d+e\sqrt{5})^5=D+E\sqrt{5}.
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{49}{II}{29}\DHead{29}{\footnotesize DE QUELQUES ÉQUATIONS INDÉTERMINÉES DU CINQUIÈME DEGRÉ.}}%
\Folio{L0049}{Volume I\enspace / \enspace II}{contents-a}{\PrintNumber{L0049}{29}}%
\noindent Si l'on applique ensuite le théorème III. aux équations:
\[
D^2-5E^2=l^{5n},\qquad P^2-5Q^2=l^{5n}L',
\]
\noindent qui se déduisent immédiatement de ce qui précède, on verra qu'il existe des nombres $P'$ et $Q'$, premiers entre eux et tels qu'on ait:
\[
P'^2-5Q'^2=L',\qquad P+Q\sqrt{5}=(D\pm E\sqrt{5})(P'\pm Q'\sqrt{5}),
\]
\noindent ou, ce qui revient au même, en remplaçant $D+E\sqrt{5}$ par $(d+e\sqrt{5})^5$:
\[
P+Q\sqrt{5}=(d\pm e\sqrt{5})^5(P'\pm Q'\sqrt{5}).
\]
\noindent L'équation $P'^2-5Q'^2=L'$ à laquelle nous venons de parvenir, est entièrement analogue à l'équation $P^2-5Q^2=L$, car le nombre $L'$ que l'on obtient en divisant $L$ par $l^{5n}$ est une cinquième puissance, comme $L$. Supposons pour un instant que la proposition que nous cherchons à démontrer soit vraie pour l'équation $P'^2-5Q'^2=L'$, et voyons comment on pourrait en conclure qu'elle a également lieu pour le binôme $P^2-5Q^2$. Dans la supposition que nous venons de faire, il existe des nombres $M'$ et $N'$ tels qu'on ait:
\[
P+Q\sqrt{5}=(M'\pm N'\sqrt{5})^5(t\pm u\sqrt{5}).
\]

En mettant cette valeur de $P'+Q'\sqrt{5}$ dans l'équation obtenue plus haut et dont le premier membre renferme $P+Q\sqrt{5}$, il viendra celle-ci:
\[
P+Q\sqrt{5}=(M'\pm N'\sqrt{5})^5(d\pm e\sqrt{5})^5(t\pm u\sqrt{5}),
\]
\noindent dans laquelle les signes dépendent de ceux qui se trouvent dans les deux équations dont la combinaison l'a produite. Si nous posons maintenant:
\[
(M'\pm N'\sqrt{5})(d\pm e\sqrt{5})=M\pm N\sqrt{5},
\]
\noindent le signe de $N$ étant $+$ ou $-$, selon que le coefficient de $\sqrt{5}$, dans la valeur développée du premier membre, est positif ou négatif, l'équation précédente se changera en celle-ci:
\[
P+Q\sqrt{5}=(M\pm N\sqrt{5})^5(t\pm u\sqrt{5}),
\]
\noindent qui est conforme à l'énoncé de la proposition dont nous nous occupons.

Ayant ainsi fait voir que la proposition en question est vraie pour le binôme $P^2-5Q^2$ égal à la cinquième puissance $L$, si elle est supposée avoir lieu pour le binôme $P'^2-5Q'^2$, égal à la cinquième puissance $L'$, qui a un diviseur premier de moins que $L$, il ne reste, pour rendre la démonstration%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{50}{II}{30}\DHead{30}{\footnotesize MÉMOIRE SUR L’IMPOSSIBILITÉ}}%
\Folio{L0050}{Volume I\enspace / \enspace II}{contents-a}{\PrintNumber{L0050}{30}}%
complète, qu'à prouver la vérité de notre proposition pour le cas où le binôme $P^2-5Q^2$ est une cinquième puissance qui n'a qu'un seul diviseur premier $l$. Or, c'est ce qu'il est très facile de faire en s'appuyant sur le théorème II. En effet, dans le cas que nous venons d'énoncer, on a $P^2-5Q^2=l^{5n}$; d'un autre côté, le nombre $l$ pouvant être mis sous la forme $\delta^2-5\varepsilon^2$, si l'on fait:
\[
(\delta+\varepsilon\sqrt{5})^n=M+N\sqrt{5},
\qquad
(\delta+\varepsilon\sqrt{5})^{5n}=D+E\sqrt{5},
\]
\noindent on aura aussi:
\[
D+E\sqrt{5}=(M+N\sqrt{5})^5,\qquad D^2-5E^2=l^{5n},
\]
\noindent $D$ et $E$ étant premiers entre eux en vertu du théorème I. Cela posé, il résulte immédiatement de l'application du théorème II. aux équations:
\[
P^2-5Q^2=l^{5n},\qquad D^2-5E^2=l^{5n},
\]
\noindent qu'on a la relation:
\[
P+Q\sqrt{5}=(D\pm E\sqrt{5})(t\pm u\sqrt{5}),
\]
\noindent $t$ et $u$ satisfaisant à l'équation $t^2-5u^2=1$ et les signes étant convenablement choisis; ou, ce qui revient au même, en mettant $(M\pm N\sqrt{5})^5$ à la place de $D\pm E\sqrt{5}$:
\[
P+Q\sqrt{5}=(M\pm N\sqrt{5})^5(t\pm u\sqrt{5}),
\]
\noindent résultat conforme à l'énoncé de notre proposition. Il est ainsi prouvé que toutes les fois que $P^2-5Q^2$ est une cinquième puissance impaire, il existe des nombres $M$ et $N$ qui satisfont à la formule précédente. Quant à l'inverse de cette proposition, savoir qu'en attribuant dans la formule précédente à $M$ et $N$ des valeurs soumises aux seules restrictions déjà plusieurs fois énoncées, on obtiendra des nombres $P$ et $Q$ premiers entre eux et tels que $P^2-5Q^2$ soit une cinquième puissance, la démonstration en est tellement simple qu'il est inutile de nous y arrêter. --- Au moyen de ce qui précède il sera facile d'établir le théorème que nous allons énoncer et qui servira de base aux propositions qui font l'objet principal de ce mémoire.

\begin{center}\textls{Théorème IV.}\end{center}

\indent „Les nombres $P$ et $Q$ devant être premiers entre eux, l'un pair, l'autre impair, et le dernier devant être de plus divisible par $5$, je dis que pour égaler le binôme $P^2-5Q^2$ de la manière la plus générale à une cinquième%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{51}{II}{31}\DHead{31}{\footnotesize DE QUELQUES ÉQUATIONS INDÉTERMINÉES DU CINQUIÈME DEGRÉ.}}%
\Folio{L0051}{Volume I\enspace / \enspace II}{contents-a}{\PrintNumber{L0051}{31}}%
puissance, il suffira de poser:
\[
P+Q\sqrt{5}=(\varphi+\psi\sqrt{5})^5.
\]
\noindent Les indéterminées $\varphi$ et $\psi$ étant premières entre elles, l'une paire, l'autre impaire, et la première de plus non-divisible par $5$\DMark{*)}\PrintNote{L0051-1}{31}{\DMark{*)}\, Il n'est peut-être pas inutile de faire remarquer qu'il y a des théorèmes analogues pour beaucoup d'autres nombres premiers, et que pour les établir, on peut faire usage des mêmes considérations dont nous nous servons ici.}.“

Pour égaler $P^2-5Q^2$ à une cinquième puissance, nous poserons, d'après ce qui vient d'être dit:
\[
P+Q\sqrt{5}=(M\pm N\sqrt{5})^5(t\pm u\sqrt{5}).
\]
\noindent Le nombre $M$ n'étant pas divisible par $5$, si nous faisons pour un instant:
\[
(M+N\sqrt{5})^5=M'+N'\sqrt{5},
\]
\noindent il sera facile de voir que $N'$ est divisible par $5$, et que $M'$ ne l'est pas. En substituant l'expression précédente dans la valeur de $P+Q\sqrt{5}$, on aura:
\[
P+Q\sqrt{5}=(M'\pm N'\sqrt{5})(t\pm u\sqrt{5}),
\]
\noindent d'où l'on tire:
\[
Q=\pm M'u\pm N't.
\]
\noindent $N'$ étant divisible par $5$, et $M'$ ne l'étant pas, il est évident que $Q$ ne pourra être divisible par $5$, qu'autant que $u$ le sera. Les valeurs les plus petites qui satisfassent à l'équation:
\[
t^2-5u^2=1,
\]
\noindent sont celles-ci:
\[
t=9,\qquad u=4.
\]
\noindent Les valeurs générales seront par conséquent données par cette formule:
\[
t+u\sqrt{5}=(9+4\sqrt{5})^p,
\]
\noindent dans laquelle $p$ est un nombre entier, positif quelconque\DMark{**)}\PrintNote{L0051-2}{31}{\DMark{**)}\, Voyez les Additions à l'Algèbre d'\textsc{Euler} (art. 75).}; on tire de là
\[
u=\frac{p}{1}9^{p-1}\pdot 4+\frac{p(p-1)(p-2)}{1\pdot 2\pdot 3}9^{p-3}\pdot 4^3\pdot 5+\mathrm{etc.}
\]

Tous les termes, à partir du second, étant divisibles par $5$, quel que soit $p$, on voit que pour que $u$ puisse être divisible par $5$, il faut que le premier terme, et par conséquent aussi $p$, soit divisible par $5$. Si nous faisons donc $p=5p'$, $p'$ étant un entier, et que nous substituions la%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{52}{II}{32}\DHead{32}{\footnotesize MÉMOIRE SUR L’IMPOSSIBILITÉ}}%
\Folio{L0052}{Volume I\enspace / \enspace II}{contents-a}{\PrintNumber{L0052}{32}}%
valeur de $t+u\sqrt{5}$ dans celle de $P+Q\sqrt{5}$, nous aurons:
\[
P+Q\sqrt{5}=(M\pm N\sqrt{5})^5(9\pm4\sqrt{5})^{5p'},
\]
\noindent résultat qui, par l'introduction des nouvelles indéterminées $\varphi$ et $\psi$ telles que l'on ait:
\[
(M\pm N\sqrt{5})(9\pm4\sqrt{5})^{p'}=\varphi+\psi\sqrt{5},
\]
\noindent se change en celui-ci:
\[
P+Q\sqrt{5}=(\varphi+\psi\sqrt{5})^5.
\]

La forme de la solution donnée par l'énoncé du théorème se trouvant ainsi justifiée, il ne reste plus qu'à déterminer la nature des indéterminées.

Comme on a:
\[
P^2-5Q^2=(\varphi^2-5\psi^2)^5,
\]
\noindent et que les nombres $P$ et $Q$ sont respectivement divisibles par $\varphi$ et $\psi$, on voit facilement que les indéterminées $\varphi$ et $\psi$ doivent être supposées premières entre elles, l'une paire, l'autre impaire, et la première de plus non-divisible par $5$. On peut même ajouter que $\varphi$ ou $\psi$ sera impaire selon que $P$ ou $Q$ l'est. Réciproquement, si les indéterminées $\varphi$ et $\psi$ satisfont aux conditions précédentes, les nombres $P$ et $Q$ déterminés par la formule:
\[
P+Q\sqrt{5}=(\varphi+\psi\sqrt{5})^5,
\]
\noindent seront premiers entre eux, comme il est facile de s'en assurer. Ces préliminaires établis, nous pourrons nous occuper des théorèmes qui font l'objet principal de ce Mémoire. Le premier de ces théorèmes peut s'énoncer de la manière suivante.

\begin{center}\textls{Théorème V.}\end{center}

\indent „Les nombres $m$ et $n$ étant positifs, plus grands que zéro, le second de plus différent de $2$, et le nombre $A$ n'étant divisible ni par $2$ ni par $5$, ni par aucun nombre premier de la forme $10k+1$, il sera impossible de trouver deux nombres $x$ et $y$ premiers entre eux, tels que:
\begin{equation*}
\tag*{($\alpha$)}x^5\pm y^5=2^m5^nAz^5.\text{“}
\end{equation*}

Supposons, contre l'énoncé du théorème, que l'équation soit possible. Comme le second membre est pair ($m$ ayant été supposé $>0$), il faut que les nombres $x$ et $y$, qui sont premiers entre eux, soient impairs l'un et l'autre. Si%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{53}{II}{33}\DHead{33}{\footnotesize DE QUELQUES ÉQUATIONS INDÉTERMINÉES DU CINQUIÈME DEGRÉ.}\DSig{G. Lejeune Dirichlet’s Werke.}{5}}%
\Folio{L0053}{Volume I\enspace / \enspace II}{contents-a}{\PrintNumber{L0053}{33}}%
nous faisons $x\pm y=2p$, $x\mp y=2q$, et par suite:
\[
x=p+q,\qquad \pm y=p-q,
\]
\noindent les nombres $p$ et $q$ seront entiers, premiers entre eux, et de plus l'un pair, l'autre impair. En substituant les valeurs précédentes de $x$ et de $\pm y$ dans l'équation $(\alpha)$, on la changera en celle-ci:
\[
2p(p^4+10p^2q^2+5q^4)=2^m5^nAz^5.
\]

Le premier membre ne peut être égal au second membre, qui est divisible par $5$, qu'autant qu'on suppose $p$ divisible par $5$. Faisant donc $p=5r$, nous aurons:
\[
2\pdot 5^2r(q^4+2\pdot 5^2q^2r^2+5^3r^4)=2^m5^nAz^5.
\]

Le nombre $n$ est, par hypothèse, égal à l'unité ou plus grand que $2$. Si $n$ est égal à l'unité, il faudra, dans l'équation précédente, supposer $z$ divisible par $5$. On pourra, dans ce cas, mettre $5z$ à la place de $z$, ou, ce qui est la même chose, donner à $5$ l'exposant $6$, d'où l'on voit que l'on peut supposer, dans tous les cas, $n>2$. Si l'on met maintenant l'équation précédente sous cette forme:
\[
r(q^4+2\pdot 5^2q^2r^2+5^3r^4)=2^{m-1}5^{n-2}Az^5,
\]
\noindent et qu'on se rappelle que les nombres $q$ et $p=5r$ sont premiers entre eux, et de plus l'un pair l'autre impair, il sera facile de voir que le facteur trinôme est impair, non-divisible par $5$ et premier à $r$; il faut donc que $r$ soit divisible par $5$, $n$ étant $>2$. Choisissons actuellement deux nombres positifs, $\mu$ et $\nu$, tels que\DMark{*)}\PrintNote{L0053-1}{33}{\DMark{*)}\, Si $m-1$ était divisible par $5$, on choisirait pour $\mu$ une autre valeur que zéro pour éviter les exposants négatifs dans ce qui va suivre.} $m+\mu-1$, $n+\nu-2$, soient divisibles par $5$, et un nombre $B$ qui n'ait d'autres diviseurs premiers que ceux du nombre $A$ et tel que le produit $AB$ soit une cinquième puissance. Si nous multiplions l'équation précédente par $2^\mu5^\nu B$, nous aurons:
\[
2^\mu5^\nu Br(q^4+2\pdot 5^2q^2r^2+5^3r^4)=2^{m+\mu-1}5^{n+\nu-2}ABz^5.
\]

Le second membre de cette équation étant une cinquième puissance, le premier membre en sera pareillement une. Or je dis que les deux facteurs dans lesquels ce premier membre peut se décomposer, le facteur $2^\mu5^\nu Br$ et le facteur trinôme, sont premiers entre eux. En effet, nous avons déjà vu plus haut que le facteur trinôme est premier à $2^\mu5^\nu r$, et il résulte d'un autre%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{54}{II}{34}\DHead{34}{\footnotesize MÉMOIRE SUR L’IMPOSSIBILITÉ}}%
\Folio{L0054}{Volume I\enspace / \enspace II}{contents-a}{\PrintNumber{L0054}{34}}%
côté des théorèmes connus d'\textsc{Euler} sur la forme linéaire des diviseurs premiers de la formule $x^n\pm y^n$ (\textit{Théorie des nombres, no.} 156) que le facteur trinôme, dans lequel $q$ et $r$ n'ont pas de diviseur commun, n'est divisible que par des nombres premiers de la forme $10k+1$, qui, d'après les suppositions faites dans l'énoncé du théorème, ne convient à aucun des diviseurs de $A$, et par conséquent aussi de $B$, $B$ n'ayant pas d'autres diviseurs premiers que ceux du nombre $A$. Il faut donc que le nombre $2^\mu5^\nu Br$ et le facteur trinôme soient des cinquièmes puissances l'un et l'autre.

Le facteur trinôme pouvant s'écrire de cette manière:
\[
(q^2+5^2r^2)^2-5(10r^2)^2,
\]
\noindent et les nombres $q^2+5^2r^2$, $10r^2$ étant premiers entre eux, le premier impair, le second pair et divisible par $5$, il suffira, en vertu du théorème I., pour égaler le facteur trinôme avec toute la généralité convenable à une cinquième puissance, de poser ces deux équations:
\begin{align*}
q^2+5^2r^2&=t(t^4+2\pdot 5^2t^2s^2+5^3s^4),\\
10r^2&=5s(t^4+10t^2s^2+5s^4).
\end{align*}
\noindent Les nombres $s$ et $t$ doivent être supposés premiers entre eux, et de plus le premier pair, le second impair et non-divisible par $5$. Il suit de là que $s$ doit être divisible par $5$; en effet $t$ n'étant pas divisible par $5$, le second membre de la seconde équation ne peut être divisible par $5^2$ qu'autant que $s$ est divisible par $5$; mais le premier membre qui a $r^2$ pour facteur, est divisible par $5^2$; donc $s$ est divisible par $5$.

Nous avons vu plus haut que $2^\mu5^\nu Br$ devait être une cinquième puissance. Le nombre $2^{2\mu}5^{2\nu}B^2r^2$, carré du nombre précédent, devra donc être une puissance du même degré, et même du dixième degré. Or, en multipliant par $2^{2\mu-1}5^{2\nu-1}B^2$ les deux membres de la dernière équation, on aura celle-ci:
\[
2^{2\mu}5^{2\nu}B^2r^2=2^{2\mu-1}5^{2\nu}B^2s(t^4+10t^2s^2+5s^4).
\]
\noindent Si donc nous faisons pour abréger $2\mu-1=g$, $2\nu=h$, $B^2=C$, tout se réduira à faire voir qu'il est impossible de trouver deux nombres $s$ et $t$ premiers entre eux, et dont le premier soit de plus pair et divisible par $5$, tels que le produit:
\begin{equation*}
\tag*{($\beta$)}2^g5^hCs(t^4+10t^2s^2+5s^4)
\end{equation*}
\noindent soit une cinquième puissance.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{55}{II}{35}\DHead{35}{\footnotesize DE QUELQUES ÉQUATIONS INDÉTERMINÉES DU CINQUIÈME DEGRÉ.}\DSig{}{5\textsuperscript{*}}}%
\Folio{L0055}{Volume I\enspace / \enspace II}{contents-a}{\PrintNumber{L0055}{35}}%
En ayant égard à la nature des diviseurs premiers de $C$, on s'assurera facilement que le facteur $2^g5^hCs$ et le facteur trinôme sont premiers entre eux. Il faudrait donc, pour que le produit $(\beta)$ pût être une cinquième puissance, que chacun de ces facteurs en fût pareillement une. Le facteur trinôme peut s'écrire de cette manière:
\[
(t^2+5s^2)^2-5(2s^2).
\]

Comme les nombres $t^2+5s^2$ et $2s^2$ sont évidemment premiers entre eux, et de plus le premier impair et le second pair et divisible par $5$, le théorème I. est applicable ici, et l'on pourra poser:
\begin{align*}
t^2+5s^2&=t'(t'^4+2\pdot 5^2t'^2s'^2+5^3s'^4),\\
2s^2&=5s'(t'^4+10t'^2s'^2+5s'^4).
\end{align*}

Les nombres $s'$ et $t'$ doivent être supposés premiers entre eux, et de plus le premier pair, le second impair et non-divisible par $5$. Comme $t'$ n'est pas divisible par $5$, il est évident par la seconde équation, dont le premier membre renferme le facteur $s^2$ et est par conséquent divisible par $5^2$, que $s'$ doit être divisible par $5$. Ainsi les nombres $s'$ et $t'$ sont premiers entre eux, de même que les nombres $s$ et $t$, et le premier $s'$ est en outre pair et divisible par $5$ comme $s$.

Il est facile encore de voir que $s'$ est plus petit que $s$; car on conclut immédiatement de la dernière équation $5^2s'^5<2s^2$ et par suite $s'<\sqrt[5]{\dfrac{2s^2}{25}}$.

On a vu plus haut que $2^g5^hCs$ devait être une cinquième puissance. Le nombre $2^{2g}5^{2h}C^2s^2$, carré du précédent, devra donc être une puissance du même degré. Or, en multipliant les deux membres de la dernière équation par $2^{2g-1}5^{2h}C^2$, on aura:
\[
2^{2g}5^{2h}C^2s^2=2^{2g-1}5^{2h+1}C^2s'(t'^4+10t'^2s'^2+5s'^4),
\]
\noindent ou, ce qui est la même chose, en faisant $2g-1=g'$, $2h+1=h'$, $C^2=C'$, dans le second membre:
\begin{equation*}
\tag*{($\beta'$)}2^{2g}5^{2h}C^2s^2=2^{g'}5^{h'}C's'(t'^4+10t'^2s'^2+5s'^4),
\end{equation*}
\noindent équation dont les deux membres doivent être des puissances du cinquième degré.

Nous voilà donc arrivé à un produit $(\beta')$ semblable au produit $(\beta)$, mais dans lequel le nombre $s'$ est plus petit que le nombre $s$ du produit $(\beta)$, et ce produit $(\beta')$ serait une cinquième puissance, si le produit $(\beta)$ en était%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{56}{II}{36}\DHead{36}{\footnotesize MÉMOIRE SUR L’IMPOSSIBILITÉ}}%
\Folio{L0056}{Volume I\enspace / \enspace II}{contents-a}{\PrintNumber{L0056}{36}}%
une. En traitant le produit $(\beta')$ comme nous avons traité le produit $(\beta)$, on arriverait à un troisième produit $(\beta'')$, dans lequel le nombre $s''$ serait plus petit que $s'$, et l'on pourrait continuer ce procédé aussi loin que l'on voudrait. Il est facile de voir en outre que quelque loin que l'on prolonge les séries $s,s',s'',\Ddots{3}$; $t,t',t'',\Ddots{3}$, on ne pourra jamais rencontrer un terme égal à zéro; car il est évident que si l'on supposait nul un de ces termes, on conclurait en remontant que $s=0$, cas évident, et qui d'ailleurs est exclu, puisque les nombres $s$ et $t$ ont été supposés premiers entre eux.

Si donc le produit $(\beta)$ pouvait être une cinquième puissance, on pourrait obtenir, par l'analyse précédente, une suite indéfinie de nombres entiers positifs, dans laquelle chaque terme serait plus petit que le terme précédent, sans qu'aucun des termes fût nul; ce qui implique contradiction. On doit conclure de là que le produit $(\beta)$ ne saurait être une puissance du cinquième degré.

\DRule

Le théorème V. se trouvant ainsi établi, nous allons donner le moyen d'en déduire un autre plus général. Considérons l'équation:
\[
x^5\pm y^5=2^mAz^5,
\]
\noindent dans laquelle nous supposons $x$ et $y$ premiers entre eux, $m>0$, et $A$ soumis aux mêmes restrictions que dans l'énoncé du théorème V. Soient $\alpha$, $\beta$, $\gamma$ des nombres positifs moindres que $5$, et tels que $x\equiv\alpha$, $\pm y\equiv\beta$, $z\equiv\gamma\Dmod{5}$, et soit encore $H$ un nombre positif $<25$ et tel que $2^mA\equiv H\Dmod{25}$. Comme $5$ est un nombre premier, on aura:
\[
x^5\equiv x,\quad y^5\equiv y,\quad z^5\equiv z\Dmod{5}.
\]
\noindent On conclut de là, en ayant égard à l'équation posée plus haut:
\[
x\pm y\equiv 2^mAz\Dmod{5},
\]
\noindent et partant:
\[
\alpha+\beta\equiv H\gamma\Dmod{5}.
\]

Comme $\alpha$ est le reste de $x$, on pourra poser $x=\alpha+5k$, $k$ étant un entier; on tire de là, en élevant les deux membres à la cinquième puissance:
\[
x^5=\alpha^5+5\alpha^4(5k)+\frac{5\pdot 4}{1\pdot 2}\alpha^3(5k)^2+\mathrm{etc.},
\]
\noindent on aura donc:
\[
x^5\equiv\alpha^5\Dmod{25}.
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{57}{II}{37}\DHead{37}{\footnotesize DE QUELQUES ÉQUATIONS INDÉTERMINÉES DU CINQUIÈME DEGRÉ.}}%
\Folio{L0057}{Volume I\enspace / \enspace II}{contents-a}{\PrintNumber{L0057}{37}}%
\noindent On trouvera de la même manière $\pm y^5\equiv\beta^5$, $z^5\equiv\gamma^5\Dmod{25}$, et comme on a aussi $2^mA\equiv H\Dmod{25}$, on obtiendra, en ayant égard à l'équation citée:
\[
\alpha^5+\beta^5\equiv H\gamma^5\Dmod{25}.
\]
\noindent Si maintenant, en substituant dans cette congruence successivement pour $\alpha$, $\beta$ toutes les combinaisons que l'on peut former avec les nombres positifs moindres que $5$, et pour $\gamma$ les valeurs correspondantes également moindres que $5$, données par la formule:
\[
\alpha+\beta\equiv H\gamma\Dmod{5},
\]
\noindent on trouve que la congruence $\alpha^5+\beta^5\equiv H\gamma^5\Dmod{25}$ ne peut subsister que lorsque $\gamma$ est nul, on sera assuré que l'équation:
\[
x^5\pm y^5=2^mAz^5
\]
\noindent ne peut avoir lieu, à moins qu'on ne suppose $z$ divisible par $5$. On pourra donc, dans ce cas, mettre $5z$ à la place de $z$, ce qui change notre équation en celle-ci:
\[
x^5\pm y^5=2^m5^5Az^5,
\]
\noindent qui rentre évidemment dans le théorème II., et par conséquent est impossible. Or ce cas a lieu toutes les fois que le nombre $H$ est un des huit nombres suivants $3$, $4$, $9$, $12$, $13$, $16$, $21$, $22$, comme on peut s'en assurer par un calcul très simple. Nous avons donc ainsi ce nouveau théorème:

\begin{center}\textls{Théorème VI.}\end{center}

\indent „Les nombres $m$ et $A$ étant soumis aux mêmes restrictions que dans l'énoncé du théorème II., si le nombre $2^mA$, étant divisé par $25$, donne un des huit restes suivants, $3$, $4$, $9$, $12$, $13$, $16$, $21$, $22$, il sera impossible de trouver deux nombres $x$ et $y$ premiers entre eux, tels que l'on ait $x^5\pm y^5=2^mAz^5$.“

Pour donner un exemple bien simple, considérons les deux équations:
\[
x^5\pm y^5=4z^5,
\qquad
x^5\pm y^5=16z^5.
\]

Comme dans ces équations on peut, sans nuire à la généralité, supposer les nombres $x$ et $y$ premiers entre eux, il sera facile de voir qu'elles rentrent dans le théorème II. En effet, si l'on fait $A=1$, et successivement $m=2$, $m=4$, on aura respectivement:
\[
2^mA=4,\qquad 2^mA=16.
\]
\noindent Il est donc prouvé que les deux équations précédentes sont impossibles.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{58}{II}{38}\DHead{38}{\footnotesize MÉMOIRE SUR L’IMPOSSIBILITÉ}}%
\Folio{L0058}{Volume I\enspace / \enspace II}{contents-a}{\PrintNumber{L0058}{38}}%
Considérons encore l'équation:
\[
x^5\pm y^5=z^5,
\]
\noindent qui est une de celles que \textsc{Fermat} a assuré être impossibles. Par des considérations semblables à celles qui nous ont servi pour établir le théorème précédent, on peut s'assurer que cette équation ne saurait subsister, à moins qu'une des indéterminées $x$, $y$, $z$ ne soit divisible par $5$. Soit $z$ l'indéterminée divisible par $5$, car il est évident qu'on peut faire en sorte qu'une quelconque des indéterminées se trouve toute seule dans un membre. D'un autre côté, si l'on suppose ces indéterminées premières entre elles, l'une d'elles sera paire et les deux autres seront impaires. Si $z$ était paire, on pourrait remplacer cette indéterminée par $2\pdot5\pdot z$, ce qui changerait l'équation précédente en celle-ci:
\[
x^5\pm y^5=2^55^5z^5,
\]
\noindent qui est impossible, puisqu'elle rentre évidemment dans le théorème II. Il ne resterait donc qu'à traiter le cas où l'indéterminée divisible par $5$ serait impaire; mais la méthode exposée dans ce Mémoire paraît insuffisante pour ce cas, et je ne vois pas comment on pourrait compléter la démonstration du cas particulier du théorème de \textsc{Fermat}, dont il vient d'être question.

\DRule
\par\Needspace{9\baselineskip}%
\begin{center}{\Large ADDITION AU MÉMOIRE PRÉCÉDENT.}\end{center}

Depuis que le Mémoire précédent a été présenté à l'Académie, M. \textsc{Legendre} a publié un second supplément à sa Théorie des Nombres, dans lequel il démontre l'impossibilité de l'équation:
\[
x^5\pm y^5=z^5.
\]
\noindent Le cas de l'indéterminée divisible en même temps par $2$ et par $5$, est traité dans cet ouvrage comme dans le Mémoire précédent, et l'auteur prouve ensuite l'impossibilité de l'autre cas au moyen d'une analyse nouvelle. L'objet de cette addition est d'établir deux théorèmes nouveaux sur les équations indéterminées du cinquième degré et qui comprennent, comme cas particulier, le théorème de \textsc{Fermat} pour les cinquièmes puissances. J'y parviens en partant des résultats obtenus dans ce qui précède et en faisant usage d'une analyse qui diffère à plusieurs égards de celle de M. \textsc{Legendre} et qui est entièrement analogue à la méthode exposée dans le Mémoire précédent. On a vu que le succès de l'analyse%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{59}{II}{39}\DHead{39}{\footnotesize DE QUELQUES ÉQUATIONS INDÉTERMINÉES DU CINQUIÈME DEGRÉ.}}%
\Folio{L0059}{Volume I\enspace / \enspace II}{contents-a}{\PrintNumber{L0059}{39}}%
que nous y avons employée, est fondé sur ce que, pour égaler à une cinquième puissance impaire le binôme $P^2-5Q^2$, dans lequel $Q$ doit être divisible par $5$, il suffit de poser:
\[
P+Q\sqrt{5}=(\varphi+\psi\sqrt{5})^5,
\]
\noindent parce que cette circonstance donne lieu à la reproduction continuelle de l'expression que nous avons appelée facteur trinôme. En traitant les nouvelles équations qui font l'objet de cette addition, on est également conduit au binôme $P^2-5Q^2$, $Q$ étant toujours divisible par $5$; mais il y a cette différence que les nombres $P$ et $Q$, qui précédemment étaient l'un pair, l'autre impair, sont ici impairs tous les deux et que le binôme $P^2-5Q^2$, qui dans l'autre cas devait être une cinquième puissance impaire, doit être égalé ici au quadruple d'une pareille puissance. Or la formule qui satisfait de la manière la plus générale à cette dernière condition, est susceptible d'être rendue parfaitement semblable à celle qui sert à remplir la première; car j'ai remarqué qu'on peut la présenter de cette manière:
\[
P+Q\sqrt{5}=\frac{(\varphi+\psi\sqrt{5})^5}{16},
\]
\noindent expression qui ne se distingue du résultat qu'on vient de rappeler qu'en ce que les indéterminées $\varphi$ et $\psi$, au lieu d'être l'une paire, l'autre impaire, doivent être impaires toutes les deux. Dès qu'on a fait cette remarque et qu'en traitant les nouvelles équations qui vont nous occuper, on est arrivé au binôme qu'il s'agit d'égaler au quadruple d'une cinquième puissance, on voit d'un seul coup d'oeil qu'on doit réussir à prouver l'impossibilité de ces équations, en faisant usage d'un procédé tout à fait analogue à la marche que nous avons suivie dans la démonstration du théorème V. --- Nous allons maintenant entrer en matière en commençant par établir la proposition que nous avons déjà énoncée.

Les nombres $P$ et $Q$, dont le premier est supposé n'être pas divisible par $5$, étant impairs tous les deux, et n'ayant pas de diviseur commun, le nombre $P^2-5Q^2$ sera de la forme $8k+4$, et l'on pourra faire:
\[
P^2-5Q^2=4L,
\]
\noindent $L$ étant un nombre impair et non-divisible par $5$. Si nous multiplions membre à membre l'équation précédente et celle-ci:
\[
3^2-5\pdot 1^2=4,
\]
\noindent nous aurons:
\[
(3P\pm5Q)^2-5(P\pm3Q)^2=16L.
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{60}{II}{40}\DHead{40}{\footnotesize MÉMOIRE SUR L’IMPOSSIBILITÉ}}%
\Folio{L0060}{Volume I\enspace / \enspace II}{contents-a}{\PrintNumber{L0060}{40}}%
Comme les nombres $P$ et $Q$ sont impairs tous les deux, il est évident qu'en déterminant convenablement le signe, les expressions:
\[
\frac{3P\pm5Q}{4},\qquad \frac{P\pm3Q}{4}
\]
\noindent seront entières l'une et l'autre; faisant en conséquence:
\[
\frac{3P\pm5Q}{4}=P',\qquad \frac{\pm(P\pm3Q)}{4}=Q',
\]
\noindent le signe en dehors de la parenthèse étant choisi de manière à donner une valeur positive pour $Q'$, l'équation obtenue plus haut se changera en celle-ci: $P'^2-5Q'^2=L$, et l'on s'assurera facilement que l'on a:
\[
P+Q\sqrt{5}=(P'\pm Q'\sqrt{5})(3\pm\sqrt{5}),
\]
\noindent les signes étant convenablement choisis, et que les nombres $P'$ et $Q'$ sont premiers entre eux, et de plus l'un pair, l'autre impair.

Supposons maintenant que le nombre $L$ doive être une cinquième puissance. On satisfera à cette condition de la manière la plus générale en posant:
\[
P'+Q'\sqrt{5}=(M\pm N\sqrt{5})^5(9\pm4\sqrt{5})^p.
\]
\noindent En substituant cette valeur dans la dernière équation, on aura celle-ci:
\[
P+Q\sqrt{5}=(M\pm N\sqrt{5})^5(9\pm4\sqrt{5})^p(3\pm\sqrt{5}),
\]
\noindent dans laquelle les signes sont indépendants, comme dans les deux équations précédentes. On peut faire $p=5k\pm r$, $k$ étant entier et positif, et $r$ ayant une des trois valeurs $0$, $1$, $2$, la quantité $(9\pm4\sqrt{5})^p$ se décomposera ainsi en deux facteurs $(9\pm4\sqrt{5})^{5k}$ et $(9\pm4\sqrt{5})^{\pm r}$ dont le premier peut être omis parce qu'il rentre dans $(M\pm N\sqrt{5})^5$. Si nous observons de plus qu'en vertu de l'équation:
\[
9\pm4\sqrt{5}=(9\mp4\sqrt{5})^{-1}
\]
\noindent on peut changer dans $(9\pm4\sqrt{5})^{\pm r}$ simultanément les signes de $r$ et du radical, nous pouvons supposer $r$ positif, et l'équation donnée plus haut deviendra:
\[
P+Q\sqrt{5}=(M\pm N\sqrt{5})^5(9\pm4\sqrt{5})^r(3\pm\sqrt{5}).
\]

$L$ devant toujours être la cinquième puissance d'un nombre impair et%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{61}{II}{41}\DHead{41}{\footnotesize DE QUELQUES ÉQUATIONS INDÉTERMINÉES DU CINQUIÈME DEGRÉ.}\DSig{G. Lejeune Dirichlet’s Werke.}{6}}%
\Folio{L0061}{Volume I\enspace / \enspace II}{contents-a}{\PrintNumber{L0061}{41}}%
non-divisible par $5$, déterminons les conditions nécessaires pour que $Q$ soit divisible par $5$. Comme le coefficient de $\sqrt{5}$ dans le développement de $(M\pm N\sqrt{5})^5$ est divisible par $5$, et que la partie rationnelle de ce développement ne l'est pas, $M$ n'étant pas divisible par $5$, on conclut, comme dans la démonstration du théorème IV., qu'il faut, pour que $Q$ puisse être divisible par $5$, que le coefficient de $\sqrt{5}$, dans la valeur développée de $(9\pm4\sqrt{5})^r(3\pm\sqrt{5})$ le soit.

Or, en substituant pour $r$ successivement les trois valeurs $0$, $1$, $2$, on trouve que cela n'a lieu que dans le cas de $r=2$, les signes des radicaux dans les deux facteurs $(9\pm4\sqrt{5})^r$ et $(3\pm\sqrt{5})$ étant en même temps opposés. Si l'on fait attention que l'on a:
\[
\frac{(3\pm\sqrt{5})^3}{2^3}=9\pm4\sqrt{5}\quad\text{et}\quad3\mp\sqrt{5}=\frac{4}{3\pm\sqrt{5}},
\]
\noindent on trouvera que le produit précédent sera, dans le cas dont il s'agit, équivalent à:
\[
\frac{(3\pm\sqrt{5})^5}{2^4},
\]
\noindent valeur dont la substitution dans l'équation obtenue plus haut, la change en celle-ci:
\[
P+Q\sqrt{5}=\frac{(M\pm N\sqrt{5})^5(3\pm\sqrt{5})^5}{2^4}.
\]

Les nombres $M$ et $N$ étant l'un pair, l'autre impair, les nombres $\varphi$ et $\psi$ déterminés par l'équation:
\[
\varphi+\psi\sqrt{5}=(M\pm N\sqrt{5})(3\pm\sqrt{5})
\]
\noindent seront impairs l'un et l'autre, et l'on aura:
\[
P+Q\sqrt{5}=\frac{(\varphi+\psi\sqrt{5})^5}{2^4}
\]
\noindent et par conséquent:
\begin{align*}
P&=\varphi\,\frac{(\varphi^4+2\pdot5^2\varphi^2\psi^2+5^3\psi^4)}{2^4},\\
Q&=5\psi\,\frac{(\varphi^4+10\varphi^2\psi^2+5\psi^4)}{2^4}.
\end{align*}
\noindent Pour que $P$ et $Q$ soient premiers entre eux, il faut que $\varphi$ et $\psi$ n'aient pas de%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{62}{II}{42}\DHead{42}{\footnotesize MÉMOIRE SUR L’IMPOSSIBILITÉ}}%
\Folio{L0062}{Volume I\enspace / \enspace II}{contents-a}{\PrintNumber{L0062}{42}}%
diviseur commun, et que le premier de ces nombres ne soit pas divisible par $5$, et réciproquement, si les nombres $\varphi$ et $\psi$, dont le premier est supposé ne pas être divisible par $5$, n'ont pas de diviseur commun et sont impairs l'un et l'autre, les nombres $P$ et $Q$ seront entiers et premiers entre eux. En effet, le quart de la quantité $\varphi^4+10\varphi^2\psi^2+5\psi^4$ pouvant se mettre sous la forme:
\[
\left(\frac{\varphi^2+5\psi^2}{2}\right)^2-5(\psi^2)^2,
\]
\noindent et cette dernière expression étant évidemment le quadruple d'un nombre impair, on voit que la valeur de $Q$ est entière et impaire; la même chose se prouvera pour la valeur de $P$, et l'on s'assurera facilement que les nombres $P$ et $Q$, qui sont impairs tous les deux, n'ont pas de diviseur commun. Nous avons donc ainsi ce théorème:

\begin{center}\textls{Théorème VII.}\end{center}

\indent „Les nombres $P$ et $Q$ devant être premiers entre eux, impairs l'un et l'autre, et le dernier devant être divisible par $5$, je dis que pour égaler le binôme $P^2-5Q^2$ au quadruple d'une cinquième puissance avec toute la généralité convenable, il suffira de poser:
\[
P+Q\sqrt{5}=\frac{(\varphi+\psi\sqrt{5})^5}{2^4},
\]
\noindent les nombres indéterminés $\varphi$ et $\psi$ étant premiers entre eux, impairs l'un et l'autre et le premier de plus non-divisible par $5$\DMark{*)}\PrintNote{L0062-1}{42}{\DMark{*)}\, Ce théorème, comme le théorème IV, a ses analogues pour beaucoup d'autres nombres premiers.}.“

Voici maintenant le premier des théorèmes nouveaux que nous avons annoncés au commencement de cette addition.

\begin{center}\textls{Théorème VIII.}\end{center}

\indent „La lettre $n$ désignant un nombre positif autre que $0$ et $2$, et le nombre $A$ n'étant divisible ni par $2$, ni par $5$, ni par aucun nombre premier de la forme $10k+1$, il sera impossible de trouver deux nombres $x$ et $y$ premiers entre eux et tels que:
\begin{equation*}
\tag*{($\gamma$)}x^5\pm y^5=5^nAz^5.\text{“}
\end{equation*}

Les nombres $x$ et $y$ peuvent être impairs tous les deux, ou l'un pair%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{63}{II}{43}\DHead{43}{\footnotesize DE QUELQUES ÉQUATIONS INDÉTERMINÉES DU CINQUIÈME DEGRÉ.}\DSig{}{6\textsuperscript{*}}}%
\Folio{L0063}{Volume I\enspace / \enspace II}{contents-a}{\PrintNumber{L0063}{43}}%
et l'autre impair. Dans le premier cas, $z$ sera divisible par $2$, et l'on pourra mettre $2z$ à la place de $z$, ce qui changera l'équation $(\gamma)$ en celle-ci:
\[
x^5\pm y^5=2^55^nAz^5,
\]
\noindent qui est impossible puisqu'elle rentre évidemment dans le théorème V. Reste donc à prouver l'impossibilité du second cas où l'on suppose les nombres $x$, $y$ l'un pair, l'autre impair. Si nous faisons:
\[
x\pm y=p,
\qquad
x\mp y=q,
\]
\noindent nous aurons:
\[
2x=p+q,
\qquad
\pm2y=p-q,
\]
\noindent et les nombres $p$ et $q$ seront premiers entre eux et de plus impairs l'un et l'autre. En substituant les valeurs précédentes de $2x$ et $\pm2y$ dans l'équation $(\gamma)$, après en avoir multiplié les deux membres par $2^5$, on aura:
\[
p(p^4+10p^2q^2+5q^4)=2^45^nAz^5.
\]
\noindent Comme $p$ doit évidemment être divisible par $5$, nous ferons $p=5r$, ce qui donnera:
\[
5^2r(q^4+2\pdot 5^2q^2r^2+5^3r^4)=2^45^nAz^5.
\]
\noindent Le nombre $n$ est par hypothèse égal à l'unité ou plus grand que $2$. Si $n$ est égal à l'unité, il faudra, dans l'équation précédente, supposer $z$ divisible par $5$. On pourra donc, dans ce cas, mettre $5z$ à la place de $z$ ou, ce qui est la même chose, donner à $5$ l'exposant $6$, d'où l'on voit que l'on peut supposer dans tous les cas $n>2$.

Si l'on met l'équation précédente sous cette forme:
\[
r(q^4+2\pdot 5^2q^2r^2+5^3r^4)=2^45^{n-2}Az^5,
\]
\noindent et qu'on fasse attention que $n>2$ et que $q$ est premier à $p=5r$, on voit que $r$ doit être supposé divisible par $5$.

Choisissons maintenant un nombre positif $\nu$ tel que $n+\nu-2$ soit divisible par $5$ et un nombre $B$ qui n'ait d'autres diviseurs premiers que ceux du nombre $A$ et tel que le produit $AB$ soit une cinquième puissance. Multipliant la dernière équation par $5^\nu B$, nous aurons:
\[
5^\nu Br(q^4+2\pdot 5^2q^2r^2+5^3r^4)=2^45^{n+\nu-2}ABz^5.
\]

Tous les diviseurs du facteur trinôme, dans lequel $q$ et $r$ sont premiers%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{64}{II}{44}\DHead{44}{\footnotesize MÉMOIRE SUR L’IMPOSSIBILITÉ}}%
\Folio{L0064}{Volume I\enspace / \enspace II}{contents-a}{\PrintNumber{L0064}{44}}%
entre eux, étant de la forme $10k+1$, il est évident qu'il n'a aucun diviseur commun avec $B$; il n'est pas moins évident qu'il est aussi premier à $5^\nu r$, et par conséquent à $5^\nu Br$.

Comme le facteur $5^\nu Br$ et le facteur trinôme sont premiers entre eux et que le premier de ces facteurs est impair, il faut, en vertu de la dernière équation, dont le second membre est le produit de $2^4$ et de la cinquième puissance d'un nombre impair, que $5^\nu Br$ soit une cinquième puissance, et le facteur trinôme une cinquième puissance multipliée par $2^4$.

Le quart du facteur trinôme devant être le quadruple d'une cinquième puissance, et ce quart pouvant se mettre sous la forme:
\[
\left(\frac{q^2+5^2r^2}{2}\right)^2-5(5r^2)^2,
\]
\noindent où les nombres $\dfrac{q^2+5^2r^2}{2}$, $5r^2$ sont évidemment premiers entre eux, impairs l'un et l'autre et le dernier de plus divisible par $5$, il suffira, en vertu du théorème établi au commencement de cette addition, pour égaler le quart du facteur trinôme au quadruple d'une cinquième puissance, de poser ces deux équations:
\begin{align*}
\frac{q^2+5^2r^2}{2}&=t\,\frac{(t^4+2\pdot5^2t^2s^2+5^3s^4)}{2^4},\\
5r^2&=5s\,\frac{(t^4+10t^2s^2+5s^4)}{2^4},
\end{align*}
\noindent les nombres indéterminés $t$ et $s$ devant être supposés premiers entre eux, impairs l'un et l'autre et le premier de plus non-divisible par $5$. Comme $t$ n'est pas divisible par $5$ et que $r$ l'est ainsi que nous l'avons vu ci-dessus, il faut, en vertu de la dernière des équations précédentes, que $s$ soit divisible par $5$.

Nous avons vu plus haut que $5^\nu Br$ devait être une cinquième puissance. Le nombre $5^{2\nu}B^2r^2$, carré du précédent, devra donc être une puissance du même degré, et même du dixième degré.

Or, en multipliant par $2^45^{2\nu-1}B^2$ les deux membres de la dernière équation, on aura celle-ci:
\[
2^45^{2\nu}B^2r^2=5^{2\nu}B^2s(t^4+10t^2s^2+5s^4).
\]

Si donc nous faisons pour abréger $2\nu=h$, $B^2=C$, tout se réduit à%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{65}{II}{45}\DHead{45}{\footnotesize DE QUELQUES ÉQUATIONS INDÉTERMINÉES DU CINQUIÈME DEGRÉ.}}%
\Folio{L0065}{Volume I\enspace / \enspace II}{contents-a}{\PrintNumber{L0065}{45}}%
faire voir qu'il est impossible de trouver deux nombres $t$ et $s$ premiers entre eux, impairs l'un et l'autre, et dont le dernier $s$ soit de plus divisible par $5$, tels que le produit:
\begin{equation*}
\tag*{($\delta$)}5^hCs(t^4+10t^2s^2+5s^4)
\end{equation*}
\noindent soit une cinquième puissance multipliée par $2^4$.

Il est facile de voir que l'expression $(\delta)$ ne saurait être le produit de $2^4$ et d'une cinquième puissance, à moins que $5^hCs$ ne soit une cinquième puissance, et le facteur trinôme une cinquième puissance multipliée par $2^4$.

Le quart du facteur trinôme devant être le quadruple d'une cinquième puissance, et ce quart pouvant se mettre sous la forme:
\[
\left(\frac{t^2+5s^2}{2}\right)^2-5(s^2)^2,
\]
\noindent où les nombres $\dfrac{t^2+5s^2}{2}$, $s^2$ sont évidemment premiers entre eux, impairs l'un et l'autre, et le dernier de plus divisible par $5$, il suffira, pour égaler le facteur trinôme divisé par $4$ au quadruple d'une cinquième puissance, de poser ces équations:
\begin{align*}
\frac{t^2+5s^2}{2}&=t'\,\frac{(t'^4+2\pdot5^2t'^2s'^2+5^3s'^4)}{2^4},\\
s^2&=5s'\,\frac{(t'^4+10t'^2s'^2+5s'^4)}{2^4},
\end{align*}
\noindent les nombres $t'$ et $s'$ étant supposés premiers entre eux, impairs l'un et l'autre, et le premier $t'$ de plus non-divisible par $5$. Comme $s$ est divisible par $5$, et que $t'$ ne l'est plus, il faut, d'après la dernière équation, que $s'$ soit aussi divisible par $5$. On conclut encore de la dernière équation qu'on a: $\dfrac{25}{16}s'^5<s^2$ et par suite que $s'$ est beaucoup plus petit que $s$.

Le nombre $5^hCs$ devant être une cinquième puissance, $5^{2h}C^2s^2$, carré du nombre précédent, devra être une puissance du même degré et même du dixième degré. Or, en multipliant par $2^45^{2h}C^2$ les deux membres de la dernière équation, on aura celle-ci:
\[
2^45^{2h}C^2s^2=5^{2h+1}C^2s'(t'^4+10t'^2s'^2+5s'^4)
\]
\noindent ou, ce qui est la même chose, en faisant $2h+1=h'$, $C^2=C'$ dans le second%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{66}{II}{46}\DHead{46}{\footnotesize SUR L’IMPOSSIBILITÉ DE QUELQUES ÉQUAT. INDÉTERM. DU CINQUIÈME DEGRÉ.}}%
\Folio{L0066}{Volume I\enspace / \enspace II}{contents-a}{\PrintNumber{L0066}{46}}%
membre:
\begin{equation*}
\tag*{($\delta'$)}2^45^{2h}C^2s^2=5^{h'}C's'(t'^4+10t'^2s'^2+5s'^4),
\end{equation*}
\noindent équation dont les deux membres devront être des cinquièmes puissances multipliées par $2^4$.

Le produit $(\delta')$ étant parfaitement semblable au produit $(\delta)$, et le nombre $s'$ étant beaucoup plus petit que le nombre $s$, on conclura, comme dans la démonstration du théorème V. du mémoire précédent, que le produit $(\delta)$ ne saurait être égal à une cinquième puissance, multipliée par $2^4$, et que par conséquent l'équation $(\gamma)$ ne saurait avoir lieu.

\DRule

Le théorème de \textsc{Fermat}, pour le cas des cinquièmes puissances, est compris comme cas particulier dans le théorème que nous venons d'établir. En effet, l'équation $x^5\pm y^5=z^5$ ne pouvant avoir lieu, à moins qu'une des indéterminées, $z$ par exemple, ne soit divisible par $5$, nous pouvons mettre $5z$ à la place de $z$; ce qui donnera $x^5\pm y^5=5^5z^5$, équation impossible, puisqu'elle rentre dans le dernier théorème.

Un raisonnement tout-à-fait semblable à celui au moyen duquel nous avons établi le théorème VI., en partant du théorème V., peut servir à déduire du théorème que nous venons de démontrer un nouveau théorème qui peut s'énoncer comme il suit:

\begin{center}\textls{Théorème IX.}\end{center}

\indent „Le nombre $A$ étant soumis aux mêmes restrictions que dans l'énoncé du théorème VIII., et ce nombre donnant un des huit restes suivants, $3$, $4$, $9$, $12$, $13$, $16$, $21$, $22$, lorsqu'il est divisé par $25$, il sera impossible de trouver deux nombres $x$ et $y$ premiers entre eux, et tels que l'on ait $x^5\pm y^5=Az^5$.“

\DRule%
\par\endgroup%
\Needspace{.58\textheight}\bigskip%
\DMarkPage{L0067}{III. Linear forms and prime divisors}%
\begingroup%
\PrintInfo{\DPage{67}{III}{47}\DHead{}{}}%
\PrintInfo{\DPage{68}{III}{48}\DHead{}{}}%
\Folio{L0067}{Volume I\enspace / \enspace III}{contents-a}{\PrintNumber{L0067}{47}--\PrintNumber{L0068}{48}}%
\begin{center}
DE\\[.6em]
{\Large\textls{FORMIS LINEARIBUS},}\\[.6em]
IN QUIBUS CONTINENTUR DIVISORES PRIMI QUARUMDAM\\
FORMULARUM GRADUUM SUPERIORUM\\[.8em]
{\large\textls{COMMENTATIO},}\\[.65em]
QUAM\\
AD VENIAM DOCENDI\\
AB AMPLISSIMO PHILOSOPHORUM ORDINE IN REGIA UNIVERSITATE\\
LITTERARUM VRATISLAVIENSI IMPETRANDAM\\[.75em]
CONSCRIPSIT\\[.8em]
{\large GUSTAVUS LEJEUNE DIRICHLET,}\\
{\footnotesize PHILOSOPHIAE DOCTOR.}
\end{center}

\DBand{Vratislaviae, Typis Kupferianis.}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{69}{III}{49}\DHead{}{}\DSig{G. Lejeune Dirichlet’s Werke.}{7}}%
\Folio{L0069}{Volume I\enspace / \enspace III}{contents-a}{\PrintNumber{L0069}{49}}%
\begin{center}
{\normalsize DE FORMIS LINEARIBUS, IN QUIBUS CONTINENTUR DIVISORES\\PRIMI QUARUNDAM FORMULARUM GRADUUM SUPERIORUM.}
\end{center}

\DRule[.12\linewidth]

Constat e doctrina de residuis quadraticis seu theoria divisorum formularum secundi gradus, divisores primos talium formularum in certis formis linearibus contineri, et esse formas lineares ab illis diversas, in quibus non-divisores sint comprehensi, ita ut ad absolvendam quaestionem, utrum primus datus formulam datam metiatur necne, sufficiat examinare, num primus in aliqua priorum an posteriorum formarum contineatur. Longe aliter res sese habet in formulis gradus superioris, quarum divisores a non-divisoribus simili modo discerni non possunt, et quibus adhibenda sunt criteria ab illis, quae in doctrina de residuis quadraticis proponuntur, longe diversa. Ratio divisores formularum gradus superioris a non-divisoribus distinguendi ut exemplo illustretur, contemplemur formulam quarti gradus $x^4-3$. Ex simplicissimis arithmeticae superioris principiis deducitur, hac formula proposita, solos primos formae $12n+1$ criterium altioris generis requirere, de reliquis autem ope notae doctrinae de residuis quadraticis rem diiudicari posse. Talis formae si proponitur primus, et quaeritur, utrum formulae $x^4-3$ sit divisor necne, hoc criterio erit utendum. Redigatur primus sub formam $t^2+3u^2$, quod semper et unico quidem modo fieri posse constat. Tum numerus $t$, quem nec per $2$ nec per $3$ divisibilem fore est perspicuum, erit formae $12n\pm 1$, vel formae $12n\pm 5$. Si prior casus locum habet, primus erit divisor formulae $x^4-3$, sin posterior, non erit. Est aliud criterium ad eandem quaestionem decidendam idoneum, quod tamen, ut elegantiorem habeat formam, non referendum est ad formulam $x^4-3$, sed ad hanc $x^4+3$, quae posterior priori tam arcte est coniuncta, ut, si numerum aliquem posterioris divisorem esse vel non esse scimus, inde statim concludi possit, utrum idem numerus priorem metiatur necne. Quod alterum criterium si adhibere velis, numerus primus propositus in duo quadrata est resolvendus. Quadratorum, quae haec decompositio suppeditat, alterum manifesto erit par, alterum%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{70}{III}{50}\DHead{50}{\footnotesize DE FORMIS LINEARIBUS, IN QUIBUS CONTINENTUR DIVISORES PRIMI}}%
\Folio{L0070}{Volume I\enspace / \enspace III}{contents-a}{\PrintNumber{L0070}{50}}%
impar, nec minus facile est perspectu, alterum horum quadratorum idque unum tantum per $3$ fore divisibile. Quibus ita praeparatis, criterium hoc modo exhiberi licet:

„Si quadratum par per $3$ est divisibile, primus metietur formulam $x^4+3$, sin impar, non metietur.“

Demonstrationes theorematum modo propositorum invenies in commentationibus nonnullis, in quibus theoriam generalem divisorum formulae $\alpha x^4+\beta x^2+\gamma$ struere conabor et quarum prima nuper lucem vidit in cel. \textsc{Crellii} ephemeridibus mathematicis (Recherches sur les diviseurs premiers d'une classe de formules du quatrième degré. Premier Mémoire). Theoremata praecedentia hoc loco nonnisi in hunc finem sunt prolata, ut exemplo aliquo appareat, quantum formulae gradus superioris a formulis quadraticis differre inveniantur, si in divisorum primorum indolem inquiritur. Quae diversitas quamquam in genere valere videtur, sunt tamen formulae particulares cuiusvis fere gradus, quae respectu divisorum simili se habent modo, quo formulae secundi gradus, eoque ut ex forma lineari, in qua continetur primus, cognosci possit, num formulam huius generis metiatur. Ad hoc genus referendae sunt formulae in expressione $x^n\pm1$ comprehensae, de quibus ill. \textsc{Euler} instituit disquisitiones non minus insignes, quod ratiocinandi methodus, qua vir summus est usus, eximia simplicitate gaudet, quam quod theoremata, quae eius ope stabiliuntur, latissime patent. Quibus ill. \textsc{Euleri} disquisitionibus incumbens, incidi in novam quandam formularum speciem, quae, quod ad divisores attinet, similes habent proprietates, ut in sequentibus sum expositurus.

Cum pars disquisitionum sequentium nonnullis theorematum Eulerianorum modo laudatorum sit superstruenda, utile duximus, theoremata, quibus nobis opus erit, hoc loco in conspectum producere. Demonstrationes brevitatis causa omittimus, lectorem ad ill. \textsc{Euleri} dissertationes vel ill. \textsc{Legendre} opus egregium ablegantes, qui et haec et reliqua \textsc{Euleri} inventa arithmetica summa cum perspicuitate exposuit.

\textls{Theorema} I. Si $p$ est primus impar, omnes divisores primi formulae $\dfrac{x^p-1}{x-1}$ in forma lineari $2mp+1$ continentur, et vice versa quivis primus in hac forma comprehensus formulae est divisor.

\textls{Theorema} II. Si $\alpha$ est potestas numeri $2$, divisores formulae $x^\alpha+1$ continentur in forma $2m\alpha+1$, et vice versa quivis primus huius formae formulam metitur.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{71}{III}{51}\DHead{51}{\footnotesize QUARUNDAM FORMULARUM GRADUUM SUPERIORUM.}\DSig{}{7\textsuperscript{*}}}%
\Folio{L0071}{Volume I\enspace / \enspace III}{contents-a}{\PrintNumber{L0071}{51}}%
Formulae, de quarum divisoribus in sequentibus disquisitionem instituemus, originem trahunt ex evolutione potestatis $(x+\sqrt b)^n$, ubi $n$ et $b$ sunt integri dati (posterior non-quadratus), $x$ autem designat integrum indeterminatum. Ponamus, evolutione perfecta, prodire $U+V\sqrt b$, ubi tam $U$ quam $V$ a quantitate irrationali $\sqrt b$ liberi supponuntur, ita ut habeamus:
\begin{equation*}
\begin{gathered}
(x+\sqrt b)^n=U+V\sqrt b,\qquad (x-\sqrt b)^n=U-V\sqrt b, \\
V=nx^{n-1}+\frac{n(n-1)(n-2)}{1\pdot2\pdot3}x^{n-3}b+
\frac{n(n-1)(n-2)(n-3)(n-4)}{1\pdot2\pdot3\pdot4\pdot5}x^{n-5}b^2+\Dcdots{3}
\end{gathered}
\tag*{(1)}
\end{equation*}

Propositum est nobis, definire numeros primos, per quos $V$ fit divisibilis, si ipsi $x$ omnes valores integri tam positivi quam negativi successive tribuuntur. Excipiuntur tantum valores ad ipsum $b$ non primi, quippe qui theorematum concinnitatem turbent. Caeterum facillime perspicitur, casum, ubi $x$ cum ipso $b$ divisorem communem habere statuitur, ad casum, ubi $x$ et $b$ inter se sunt primi, reduci posse.

Ut initium huius disquisitionis faciamus, demonstremus, ipsos $U$ et $V$ nullum divisorem communem (numero $2$ excepto) habere posse, quotiescunque $x$ valorem ad ipsum $b$ primum nanciscitur. Ad hanc rem probandam, a suppositione contrarii proficiscimur. Sit igitur $\delta$ primus utrumque ipsorum $U$ et $V$ metiens. Si prima aequationum (1) in secundam multiplicatur, prodibit haec:
\[
(x^2-b)^n=U^2-bV^2,
\]
ex cuius inspectione concluditur, primum $\delta$ ipsius $x^2-b$ esse divisorem, quod, si signo ab ill. \textsc{Gauss} introducto utimur, hoc modo designabimus:
\[
x^2\equiv b\Dmod{\delta},
\]
ex qua congruentia hae novae deducuntur:
\[
x^4\equiv b^2,\quad x^6\equiv b^3,\quad x^8\equiv b^4,\ \Ddots{3}\Dmod{\delta}.
\]
Si iam in expressione (1) ipsius $V$ loco ipsorum $b,b^2,b^3,\Ddots{3}$ valores secundum modulum $\delta$ illis resp. congruos $x^2,x^4,x^6,\Ddots{3}$ substituerimus, obtinebimus congruentiam:
\[
V\equiv x^{n-1}\left(
n+\frac{n(n-1)(n-2)}{1\pdot2\pdot3}
+\frac{n(n-1)(n-2)(n-3)(n-4)}{1\pdot2\pdot3\pdot4\pdot5}+\Dcdots{3}
\right)\Dmod{\delta},
\]
quam, cum expressionem uncinis inclusam esse $\frac12\big((1+1)^n-(1-1)^n\big)$ sive $2^{n-1}$, facillime perspiciatur, hoc quoque modo exhibere possumus:
\[
V\equiv 2^{\,n-1}x^{\,n-1}\Dmod{\delta}.
\]
Sequitur ex hac congruentia, primum imparem $\delta$, quem ipsius $V$ divisorem esse supposuimus, etiam esse divisorem ipsius $x$. Supra autem vidimus, numerum%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{72}{III}{52}\DHead{52}{\footnotesize DE FORMIS LINEARIBUS, IN QUIBUS CONTINENTUR DIVISORES PRIMI}}%
\Folio{L0072}{Volume I\enspace / \enspace III}{contents-a}{\PrintNumber{L0072}{52}}%
$x^2-b$ per $\delta$ esse divisibilem, $\delta$ metietur igitur utrumque ipsorum $x$ et $b$, quod est contra suppositionem, numeros $x$ et $b$ inter se esse primos. Concludendum est igitur, suppositionem, ipsos $U$ et $V$ habere divisorem communem imparem, constare non posse.

His praemissis, in indolem divisorum primorum formulae $V$ inquiramus. Quamquam methodus, qua in hac disquisitione utemur, pro quovis valore ipsius $n$ applicari potest, hoc loco, ne haec dissertatio nimis longa fiat, duos tantum casus examini subiciemus, quorum prior locum habet, quando $n$ est primus impar, posterior, quando $n$ est potestas numeri $2$.

Sit igitur primo $n$ numerus primus impar, quem per litteram $p$ designabimus, et $k$ primus impar ab ipso $p$ diversus formulam $V$ metiens. Iam duo casus sunt distinguendi, prout $b$ ipsius $k$ est residuum aut non-residuum quadraticum.

Casu priore datur numerus $\mu$ huic congruentiae $\mu^2\equiv b\Dmod{k}$ satisfaciens. Primus $k$, quem formulae $V$ divisorem esse statuimus, eandem metietur, si loco ipsius $b$ valorem secundum modulum $k$ congruum $\mu^2$ substituerimus.

Formula $V$, quae primam et secundam aequationum (1) comparando hoc modo exhiberi posse invenitur:
\[
\frac{(x+\sqrt b)^p-(x-\sqrt b)^p}{2\sqrt b},
\]
substitutione, quam diximus, perfecta, in hanc abibit:
\[
\frac{(x+\mu)^p-(x-\mu)^p}{2\mu},
\]
in qua expressione neutrum numerorum $x+\mu$ et $x-\mu$ per $k$ divisibilem esse dico. Si enim alter esset, alter non esset, $(x+\mu)^p-(x-\mu)^p$ per $k$ non foret divisibilis. Utrumque autem per $k$ divisibilem esse non posse hoc modo demonstratur. Tum enim $k$ metiretur etiam utrumque ipsorum:
\[
\tfrac12\big((x+\mu)+(x-\mu)\big)
\quad\text{et}\quad
\tfrac12\big((x+\mu)-(x-\mu)\big),
\]
id est utrumque numerorum $x$ et $\mu$, et quoniam $\mu^2\equiv b\Dmod{k}$ est, $k$ foret quoque divisor ipsius $b$. Numeri $x$ et $b$ haberent igitur divisorem communem $k$ contra ea quae supposuimus.

Cum neuter ipsorum $x+\mu$ et $x-\mu$ per $k$ sit divisibilis, congruentiae:
\[
(x-\mu)y\equiv x+\mu\Dmod{k}
\]
satisfieri poterit per numerum $y$.

Quodsi iam in valore ipsius $2\mu V$ loco ipsius $x+\mu$ numerum congruum $y(x-\mu)$ substituerimus, habebimus hanc expressionem per $k$ divisibilem:%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{73}{III}{53}\DHead{53}{\footnotesize QUARUNDAM FORMULARUM GRADUUM SUPERIORUM.}}%
\Folio{L0073}{Volume I\enspace / \enspace III}{contents-a}{\PrintNumber{L0073}{53}}%
\[
(x-\mu)^p(y^p-1),
\]
et cum $x-\mu$, ut supra vidimus, per $k$ non sit divisibilis, $y^p-1$ ipsius $k$ multiplum esse concluditur. Iam dico, numerum $y-1$ per $k$ divisibilem non esse; si enim $k$ ipsum $y-1$ metiretur, haberemus $y\equiv1\Dmod{k}$ et congruentia $(x-\mu)y\equiv x+\mu\Dmod{k}$ in hanc transiret $2\mu\equiv0\Dmod{k}$, id est, $\mu$ seu $b$ per $k$ foret divisibilis. Sequitur autem ex inspectione formulae $V$, $k$ ipsius $b$ divisorem esse non posse, nisi vel $k$ ipsi $p$ sit aequalis, vel ipsum $x$ metiatur; quorum casuum utrumque supra exclusimus. Concluditur iam ope theorematis I, primum $k$ esse formae $2mp+1$.

Habemus igitur theorema: „Nullus primus, cuius residuum est $b$, formulam $V$ metiri potest, nisi in forma $2mp+1$ contineatur.“ Haec propositio etiam inversa valet et demonstrari potest, quemvis primum formae $2mp+1$ formulae $V$ esse divisorem. Cuius propositionis demonstrationem, cum nulli difficultati sit obnoxia, brevitatis causa omittimus.

Pergimus iam ad primos, quorum non-residuum est $b$, quorumque relatio ad formulam $V$ (quatenus formulae sunt divisores aut non-divisores) per theoremata sequentia definitur:

„Si primus, cuius non-residuum est $b$, simul est formae $2mp-1$, formulae $V$ erit divisor.“

„Nullus primus $k$, cuius non-residuum est $b$, formulam $V$ metiri potest, nisi in forma $2mp-1$ contineatur.“

Prius horum theorematum iam olim ab ill. \textsc{Lagrange} propositum et demonstratum est in commentatione in collectione academica (Nouveaux Mémoires de Berlin, année 1775) conservata, ubi eius ope propositiones nonnullae particulares ad doctrinam de residuis quadraticis pertinentes stabiliuntur. Theorema et demonstratio, qua a viro summo munitum est, exstant etiam in opere egregio „Disquisitiones arithmeticae“, quod cum in manibus omnium versetur, qui analysi Diophantaeae operam navant, demonstrationem hoc loco adicere opus non esse duximus. ---

Theorema posterius, quod est prius inversum, a nemine hucusque, quantum scio, est prolatum. Demonstratio minus obvia absolvitur per ratiocinia iis simillima, quibus iam alio loco (Mémoire sur l'impossibilité de quelques équations du cinquième degré) in argumento longe diverso usus sum.

Contemplemur formulam $(x+\sqrt b)^{k+1}$ et ponamus ex eius evolutione oriri $M+N\sqrt b$, ubi $M$ et $N$ a quantitate irrationali $\sqrt b$ sunt liberi. Valorem ipsius%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{74}{III}{54}\DHead{54}{\footnotesize DE FORMIS LINEARIBUS, IN QUIBUS CONTINENTUR DIVISORES PRIMI}}%
\Folio{L0074}{Volume I\enspace / \enspace III}{contents-a}{\PrintNumber{L0074}{54}}%
$N$, qui obtinetur, si $k+1$ loco ipsius $n$ in expressione (1) ipsius $V$ substituitur, brevitatis causa non apponimus. Perspicuum est, coefficientes omnium terminorum ipsius $N$ per $k$ esse divisibiles, coefficientibus primi et ultimi termini exceptis.

Qui termini quum sint $(k+1)x^k$ et $(k+1)xb^{\frac{k-1}{2}}$, invenitur:
\[
N\equiv (k+1)\big(x^k+xb^{\frac{k-1}{2}}\big)\Dmod{k}.
\]
Constat, numerum $b$, quem ipsius $k$ non-residuum esse supposuimus, satisfacturum esse congruentiae $b^{\frac{k-1}{2}}\equiv -1\Dmod{k}$, et cum habeamus quoque $x^k\equiv x\Dmod{k}$, concluditur:
\[
x^k+xb^{\frac{k-1}{2}}\equiv0\Dmod{k}.
\]
$N$ igitur per $k$ erit divisibilis, quicunque valor ipsi $x$ tribuatur.

Ponamus iam, formulam $V$ pro valore determinato ipsius $x$ divisibilem fieri per primum $k$, cuius non-residuum est $b$, talemque primum esse formae $2mp-1$ demonstrare conemur.

Cum $V$ per $k$ sit divisibilis, formula $U$ non erit divisibilis, quippe quam formulam ad $V$ primam esse vidimus, dummodo ipsi $x$ valor ad valorem ipsius $b$ primus tribuatur, quod semper fieri supposimus. Demonstrandum iam est, primum $k$ esse formae $2mp-1$ seu $k+1$ per $p$ esse divisibilem.

Numerus $k+1$ si per $p$ non esset divisibilis, darentur numeri integri $g$ et $h$ positivi ita comparati, ut esset $g(k+1)-hp=1$.

Revertamur nunc ad contemplationem formulae $M+N\sqrt b$, in qua $N$ per $k$ divisibilem esse vidimus, eamque ad potestatem $g^{\mathrm{mi}}$ gradus elevemus. Quae potestas si per $M'+N'\sqrt b$ designatur, facillime perspicitur $N'$ per $N$ ideoque per $k$ esse divisibilem; $M'$ autem per $k$ non divisibilem esse sequitur ex eo, quod $M'+N'\sqrt b$ est potestas ipsius $x+\sqrt b$ (cuius potestatis exponens est $g(k+1)$), quam ob rem $M'$ et $N'$ divisorem communem habere non possunt. Eodem modo probatur, si ponatur $(U+V\sqrt b)^h=U'+V'\sqrt b$, $V'$ per $k$ divisibilem fore, $U'$ autem non fore. Ex comparatione aequationum:
\[
(x+\sqrt b)^{g(k+1)}=M'+N'\sqrt b,\quad
(x+\sqrt b)^{hp}=U'+V'\sqrt b,\quad
g(k+1)-hp=1
\]
deducitur haec:
\[
(x+\sqrt b)(U'+V'\sqrt b)=M'+N'\sqrt b,
\]
quae, multiplicatione perfecta et partibus rationalibus et coefficientibus ipsius $\sqrt b$ separatim aequatis, has novas suppeditat:
\[
M'=U'x+bV',\qquad N'=V'x+U'.
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{75}{III}{55}\DHead{55}{\footnotesize QUARUNDAM FORMULARUM GRADUUM SUPERIORUM.}}%
\Folio{L0075}{Volume I\enspace / \enspace III}{contents-a}{\PrintNumber{L0075}{55}}%
\noindent Manifestum est, posteriorem harum aequationum locum habere non posse, cum $N'$ et $V'$ ipsius $k$ sint multipla, $U'$ autem per $k$ non sit divisibilis. Concludendum igitur est, suppositionem, a qua profecti sumus, constare non posse, et $k+1$ re vera per $p$ esse divisibilem, seu quod est idem, $k$ esse formae $2mp-1$, q.~e.~d.

Si ea, quae hucusque docuimus, cum doctrina nota de residuis quadraticis iunguntur, assignari poterunt formae lineares, in quibus divisores primi formulae $V$ includuntur.

Quod ut exemplis illustretur, sit $p=5$ et $b=-1$; quo casu $V$ invenitur esse $5x^4-10x^2+1$.

Sequitur ex iis, quae supra demonstravimus, primos, quorum residuum est $-1$, ipsius $V$ divisores esse non posse, nisi sint formae $10m+1$, constatque e doctrina de residuis quadraticis primos, quorum residuum est $-1$, in forma $4n+1$ contineri. Numeri autem simul in utraque formarum $10m+1,4n+1$ inclusi sunt formae $20h+1$, in qua igitur continetur quisque primus, cuius residuum est $-1$, et qui simul formulam $V$ metitur.

Ad divisores primos ipsius $V$, quorum non-residuum est $-1$, quod attinet, simili modo invenitur, omnes tales primos in forma $20h-1$ comprehensos esse.

Formula duplex $20h\pm1$ suppeditat igitur omnes primos expressionem $5x^4-10x^2+1$ metientes et vice versa quivis primus in altera formarum $20h+1,20h-1$ inclusus ipsius $V$ erit divisor.

Exemplum secundum praebebunt suppositiones $p=7,b=2$; quo casu erit:
\[
V=7x^6+70x^4+84x^2+8.
\]

Primi, quorum residuum est $2$, continentur in formis $8m+1,8m+7$; huiusmodi autem primi formulam $V$ metiri non possunt, nisi sint formae $14n+1$, quam cum praecedentibus comparando inveniuntur formae $56h+1,56h+15$, in quibus includuntur primi, qui ipsius $V$ sunt divisores et quorum simul residuum est $2$.

Primi expressionis $V$ divisores, quorum non-residuum est $2$, in formis $56h+13,56h+27$ comprehensi esse inveniuntur.

Formulae $56h+1,13,15,27$ suppeditant igitur omnes primos, quadrinomium $7x^6+70x^4+84x^2+8$ metientes, et vice versa quivis primus in una harum formarum contentus quadrinomii erit divisor.

\DRule%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{76}{III}{56}\DHead{56}{\footnotesize DE FORMIS LINEARIBUS, IN QUIBUS CONTINENTUR DIVISORES PRIMI}}%
\Folio{L0076}{Volume I\enspace / \enspace III}{contents-a}{\PrintNumber{L0076}{56}}%
Sunt casus particulares ob theorematum elegantiam attentionem peculiarem merentes. Hos casus, qui locum habent, quoties $b$ ipsi $p$ positive vel negative sumpto aequatur, iam fusius tractabimus.

Sit primo $b=p$; et primus $p$ formae $4n+1$ esse supponatur. Notum est, primos, quorum residuum est $b=p$, in $\tfrac12(p-1)$ huiusmodi formis linearibus contineri:
\begin{equation*}
mp+1,\quad mp+\alpha,\quad mp+\alpha',\quad mp+\alpha'',\ \Ddots{3},
\tag*{(2)}
\end{equation*}
ubi numeri $1,\alpha,\alpha',\alpha'',\Ddots{3}$, quos positivos ipsoque $p$ minores supponere licet, omnes inter se erunt diversi et e divisione quadratorum $1,\ 2^2,\ 3^2,\ \Ddots{3}\ \left(\tfrac12(p-1)\right)^2$ per primum $p$ oriuntur, inter quos numeros constat numerum $p-1$ occurrere, quoties $p$ est formae $4n+1$. Primi autem, quorum non-residuum est $b$, continentur in $\tfrac12(p-1)$ aliis formis linearibus:
\begin{equation*}
mp+\beta,\quad mp+\beta',\quad mp+\beta'',\ \Ddots{3},
\tag*{(3)}
\end{equation*}
ubi numeri $\beta,\beta',\beta'',\Ddots{3}$, qui ipso $p$ minores supponuntur, tam inter se quam ab illis $1,\alpha,\alpha',\alpha'',\ \Ddots{3}$ erunt diversi, ita ut numerus $p-1$ inter ipsos $\beta,\beta',\beta'',\ \Ddots{3}$ occurrere non possit.

Supra demonstravimus, primum, cuius residuum est $b$, et qui igitur in aliqua formarum (2) continetur, ipsius $V$ divisorem esse non posse, nisi sit formae $mp+1$, quae est eadem ac prima formarum (2) et cum nulla reliquarum constare potest. Sequitur inde, primos, quorum residuum est $b=p$, et qui simul formulam $V$ metiuntur, in forma $mp+1$ comprehensos esse, et vice versa etc.

Quod ad primos attinet, quorum non-residuum est $b=p$, et qui igitur in aliqua formarum (3) continentur, sequitur ex iis, quae supra stabilivimus, tales primos formulae $V$ divisores esse non posse, nisi simul in forma $mp-1$ seu, quod est idem, in forma $mp+p-1$ includantur. Haec autem forma cum nulla formarum (3) constare potest, quia nullus numerorum $\beta,\beta',\beta'',\Ddots{3}$ ipsi $p-1$ est aequalis.

Probatum igitur est, nullum primum, cuius non-residuum sit $b=p$, ipsius $V$ esse divisorem, omnesque primos formulam $V$ metientes in forma $mp+1$ esse comprehensos.

Si casus, ubi $b=-p$, $p$ designante primum formae $4m+1$, simili modo examinatur, invenitur, nullum primum, nisi in altera formarum $4mp\pm1$ contineatur, formulae $V$ divisorem esse posse, et vice versa quemvis primum in altera harum formarum inclusum re vera formulam $V$ metiri.

Casus tertius locum habet, quando $b=p$, et $p$ est formae $4m+3$. Hoc%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{77}{III}{57}\DHead{57}{\footnotesize QUARUNDAM FORMULARUM GRADUUM SUPERIORUM.}\DSig{G. Lejeune Dirichlet’s Werke.}{8}}%
\Folio{L0077}{Volume I\enspace / \enspace III}{contents-a}{\PrintNumber{L0077}{57}}%
casu primi formulam $V$ metientes in formis $4mp+1,4mp+2p-1$ comprehensi esse inveniuntur.

Superest, ut casum quartum examini subiciamus. Primus $p$ hoc casu est formae $4m+3$, et $b$ ipsi $p$ negative sumpto est aequalis. Si considerationes, quibus in casibus praecedentibus usi sumus, ad casum praesentem applicaverimus, perveniemus ad hoc theorema:

„Nullus primus formulam $V$, in qua $b=-p$ et $p$ primum formae $4m+3$ designat, metiri potest, nisi in altera formarum $mp+1,mp-1$ contineatur et vice versa omnes primi in his formis comprehensi formulae $V$ erunt divisores.“

Quoties casus quartus locum habet, formula $V$ duorum factorum rationalium productum esse invenitur, in quorum indolem iam profundius est inquirendum, ut decidatur, utrius eorum primus formulam metiens sit divisor.

Constat e theoria divisionis circuli, quae ill. \textsc{Gauss} debetur, expressionem $4\,\dfrac{t^p-u^p}{t-u}$, quoties $p$ sit primus formae $4n+3$, redigi posse sub formam $R^2+pS^2$, ubi $R$ et $S$ sunt functiones rationales integrae ipsius $x$. Formula $4\,\dfrac{t^p-u^p}{t-u}$ manifesto est functio symmetrica ipsorum $t$ et $u$, atque e demonstratione, qua vir summus theorema modo memoratum munivit, facillime deducitur, $R$ esse functionem, quae valorem oppositum nanciscitur, ipsis $t$ et $u$ inter se mutatis. Cum $S$ sit functio symmetrica gradus $\dfrac{p-1}{2}$, erit summa plurium aggregatorum huius formae:
\[
\alpha t^m u^{k-m}+\alpha t^{k-m}u^m,
\]
ubi $k=\dfrac{p-1}{2}$ et $m<\dfrac{k}{2}$ supponere licet; tale aggregatum etiam hoc modo exhiberi potest:
\[
\alpha t^m u^m\big(t^{k-2m}+u^{k-2m}\big).
\]

Quodsi in hac expressione loco ipsorum $t$ et $u$ resp. $x+\sqrt{-p}$ et $x-\sqrt{-p}$ substituuntur, $t^m u^m$ obtinebit valorem $(x^2+p)^m$, qui est functio par ipsius $x$ (quo verbo brevitatis causa functionem designamus, in qua singuli exponentes sunt numeri pares). Alter factor $t^{k-2m}+u^{k-2m}$, cum exponens $k-2m$ sit impar, per eandem substitutionem mutabitur in functionem integram imparem ipsius $x$, id est, in functionem, in qua singuli exponentes sunt numeri impares. Aggregati illius valor post substitutionem erit igitur functio impar ipsius $x$.

Quoniam ea, quae modo diximus, valent de quovis aggregatorum, e quibus constat $S$, sequitur, $S$ per eandem substitutionem mutatum iri in%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{78}{III}{58}\DHead{58}{\footnotesize DE FORMIS LINEARIBUS, IN QUIBUS CONTINENTUR DIVISORES PRIMI}}%
\Folio{L0078}{Volume I\enspace / \enspace III}{contents-a}{\PrintNumber{L0078}{58}}%
functionem imparem ipsius $x$. Hanc functionem, cuius coefficientes singulos pares esse facillime perspicitur, per $2S'$ designabimus.

Simili modo invenitur, formulam $R$, si loco ipsorum $t$ et $u$ resp. $x+\sqrt{-p}$ et $x-\sqrt{-p}$ substituantur, nacturam esse valorem, e duobus factoribus constantem, quorum prior est $\sqrt{-p}$, posterior functio rationalis par ipsius $x$. Posteriorem si per $2R'$ denotamus, $2R'\sqrt{-p}$ erit valor, quem $R$ per substitutionem obtinet.

Si iam in formula $R^2+pS^2$ loco ipsorum $R$ et $S$ resp. $2R'\sqrt{-p}$ et $2S'$ substituuntur, prodibit idem valor, quem nanciscitur $4\,\dfrac{t^p-u^p}{t-u}$, loco ipsorum $t$ et $u$ resp. $x+\sqrt{-p}$ et $x-\sqrt{-p}$ substitutis. Habemus igitur:
\[
2\,\frac{(x+\sqrt{-p})^p-(x-\sqrt{-p})^p}{\sqrt{-p}}
=4pS'^2-4pR'^2,
\]
et cum etiam sit:
\[
V=\frac{(x+\sqrt{-p})^p-(x-\sqrt{-p})^p}{2\sqrt{-p}},
\]
concluditur esse:
\[
V=p(S'+R')(S'-R').
\]
Demonstratum est igitur, formulam $\dfrac{V}{p}$ in duos factores rationales decomponi posse, quoties $b=-p$ et primus $p$ sit formae $4n+3$.

Cum $R'$ sit functio par, $S'$ autem functio impar ipsius $x$, manifestum est, signo ipsius $x$ mutato, factorem priorem $S'+R'$ transiturum esse in $R'-S'$, id est, in posteriorem negative sumptum, et vice versa posteriorem $S'-R'$, eadem mutatione perfecta, fore $-S'-R'$, id est, priori negative sumpto aequalem.

His ita stabilitis, sit $k$ primus formulae $V$ divisor et $\alpha$ valor ipsi $x$ tribuendus, ut $V$ per $k$ fiat divisibilis. Iam dico, $R'+S'$ per $k$ fore divisibilem, si $x$ valorem idoneum obtineat. Cum enim $k$ metiatur formulam $V=p(R'+S')(R'-S')$, ubi $x=\alpha$ supponitur, aut $R'+S'$ aut $R'-S'$ per $k$ erit divisibilis.

Si casus prior locum habet, $\alpha$ erit valor quaesitus; sin posterior, sequitur e praecedentibus $R'+S'$ per $k$ fore divisibilem, si $x$ ipsi $-\alpha$ aequetur; hoc igitur casu valor idoneus erit $-\alpha$.

Simili modo demonstratur, valorem ipsius $x$ ita assumi posse, ut $R'-S'$ per $k$ fiat divisibilis.

Quivis igitur primus formulam $V$ metiens erit divisor utriusque factorum $R'+S'$, $R'-S'$, ubi vix est monendum, hos factores non pro eodem valore%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{79}{III}{59}\DHead{59}{\footnotesize QUARUNDAM FORMULARUM GRADUUM SUPERIORUM.}\DSig{}{8\textsuperscript{*}}}%
\Folio{L0079}{Volume I\enspace / \enspace III}{contents-a}{\PrintNumber{L0079}{59}}%
ipsius $x$ per $k$ fore divisibiles, sed pro valoribus oppositis, id est, pro valoribus signo tantum discrepantibus.

Ut praecedentia exemplis nonnullis illustrentur, ponamus primo $p=7$.

Factores ipsius $V$ hoc casu inveniuntur esse:
\[
x^3-7x^2+7x+7,\qquad x^3+7x^2+7x-7,
\]
qui manifesto respectu divisorum inter se non sunt diversi. Divisores primi harum formularum omnes in forma $7n\pm1$ continentur, et vice versa quivis primus in hac forma comprehensus formularum erit divisor.

Sit secundo $p=11$. Factores quinti gradus, quorum productum hoc casu est $V$, sunt hi:
\[
\begin{gathered}
x^5+11x^4-2\pdot 11\pdot{}x^3-2\pdot 11^2\pdot{}x^2-3\pdot 11^2\pdot{}x-11^2, \\
x^5-11x^4-2\pdot 11\pdot{}x^3+2\pdot 11^2\pdot{}x^2-3\pdot 11^2\pdot{}x+11^2,
\end{gathered}
\]
quarum formularum neutra per primum erit divisibilis, nisi in forma $11n\pm1$ contineatur, et vice versa quivis primus etc.

\DRule

Hucusque supposuimus, numerum $n$ in formulis (1) esse primum imparem. Considerabimus iam casum, ubi $n$ numeri $2$ est potestas. Theoremata ad hunc casum pertinentia non ad formulam $V$, sed ad formulam $U$ sunt referenda. --- Numerum $n$ in sequentibus per $\alpha$ designabimus, et $k$ erit primus impar formulam $U$ metiens. Iam duo casus sunt distinguendi, prout $b$ ipsius $k$ est residuum vel non-residuum quadraticum. Si $b$ ipsius $k$ est residuum, datur numerus $\mu$ ita comparatus, ut sit $\mu^2\equiv b\Dmod{k}$. Primus $k$, quem formulae $U$ divisorem esse statuimus, eandem metietur, si $\mu^2$ loco ipsius $b$ substituerimus. Formula $2U$, quae, ut comparatio primae et secundae aequationum (1) docet, hoc quoque modo exhiberi potest:
\[
2U=(x+\sqrt b)^\alpha+(x-\sqrt b)^\alpha,
\]
substitutione modo indicata transibit in hanc $(x+\mu)^\alpha+(x-\mu)^\alpha$, quae manifesto per $k$ divisibilis esse non potest, nisi $k$ aut utrumque aut neutrum ipsorum $x+\mu$ et $x-\mu$ metiatur. Casum priorem locum habere non posse hoc modo demonstratur. Tum enim uterque numerorum:
\[
\tfrac12(x+\mu)+\tfrac12(x-\mu),\qquad
\tfrac12(x+\mu)-\tfrac12(x-\mu),
\]
seu uterque ipsorum $x$ et $\mu$ per $k$ esset divisibilis et quoniam est $b\equiv\mu^2\Dmod{k}$, $k$ metiretur quoque ipsum $b$ contra suppositionem, valores ipsi $x$ tribuendos ad ipsum $b$ esse primos.

Cum neuter ipsorum $x+\mu,x-\mu$ per $k$ sit divisibilis, assignari potest numerus $y$ huic congruentiae satisfaciens:%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{80}{III}{60}\DHead{60}{\footnotesize DE FORMIS LINEARIBUS, IN QUIBUS CONTINENTUR DIVISORES PRIMI}}%
\Folio{L0080}{Volume I\enspace / \enspace III}{contents-a}{\PrintNumber{L0080}{60}}%
\[
(x+\mu)y\equiv x-\mu\Dmod{k}.
\]
Quodsi iam in formula $2U$ loco ipsius $x-\mu$ valorem secundum mod. $k$ congruum $y(x+\mu)$ substituerimus, obtinebimus hanc expressionem per $k$ divisibilem $(x+\mu)^\alpha(y^\alpha+1)$, cuius factorem $y^\alpha+1$ igitur primus $k$ metiri debet, unde ope theorematis II concluditur, $k$ esse formae $2m\alpha+1$. Habemus itaque theorema:

„Omnes primi, quorum residuum est $b$, formulam $U$, in qua $n=\alpha$ est potestas numeri $2$, metientes continentur in forma $2m\alpha+1$.“

Haec propositio etiam inversa valet et simili modo demonstrari potest.

Progredimur ad considerationem primorum, quorum non-residuum quadraticum est $b$, et de quibus hoc theorema valet:

„Si primus, cuius non-residuum est $b$, est formae $2m\alpha-1$, formulae $U$ erit divisor, et vice versa nullus primus, cuius non-residuum est $b$, formulam metitur, nisi in forma $2m\alpha-1$ contineatur.“

Demonstrationem partis prioris huius theorematis, cum iis, quae supra exposuimus, satis sit similis, lectori evolvendam relinquimus. Posterioris autem demonstrationem, quae nova artificia requirit, fusius explicabimus. Sit $k$ primus, cuius non-residuum est $b$, formulam $U$ pro valore determinato ipsius $x$ metiens; demonstrandum est nobis, $k$ esse formae $2m\alpha-1$, seu $k+1$ per $2\alpha$ esse divisibilem. Ponamus $k+1$ per $2\alpha$ non esse divisibilem, et quid inde sequatur, videamus. Si per $\beta$ summam potestatem numeri $2$ ipsum $k+1$ metientem designamus, $\dfrac{k+1}{\beta}$ erit numerus impar et $\dfrac{2\alpha}{\beta}$ vel $2$ vel potestas ipsius $2$. Numeri $\dfrac{k+1}{\beta}$, $\dfrac{2\alpha}{\beta}$ igitur divisorem communem non habent, unde sequitur, numeros integros positivos assignari posse ita comparatos, ut sit:
\[
g\frac{k+1}{\beta}-\frac{2\alpha}{\beta}h=1,
\]
quae aequatio hoc quoque modo exhiberi potest: $g(k+1)-2h\alpha=\beta$.

Supra vidimus, $N$ in aequatione $M+N\sqrt b=(x+\sqrt b)^{k+1}$ pro quovis valore ipsius $x$ per $k$ esse divisibilem. Expressionem $M+N\sqrt b$ ad potestatem $g$ elevatam si per $M'+N'\sqrt b$ designamus, $N'$ per $N$ ideoque per $k$ divisibilis erit, $M'$ autem per $k$ non divisibilem esse sequitur ex eo, quod $M'+N'\sqrt b$ manifesto est potestas ipsius $x+\sqrt b$, quam ob rem $M'$ et $N'$ divisorem communem imparem habere non possunt.

Habemus aequationem:
\[
(x+\sqrt b)^\alpha=U+V\sqrt b,
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{81}{III}{61}\DHead{61}{\footnotesize QUARUNDAM FORMULARUM GRADUUM SUPERIORUM.}}%
\Folio{L0081}{Volume I\enspace / \enspace III}{contents-a}{\PrintNumber{L0081}{61}}%
\noindent in qua, cum $U$ per $k$ sit divisibilis, formula $V$ non erit, quippe quae ad formulam $U$ est prima. Ex aequatione praecedenti deducitur haec:
\[
(x+\sqrt b)^{2\alpha}=U^2+bV^2+2UV\sqrt b
\]
seu, quod est idem, si brevitatis causa ponimus $U^2+bV^2=P,\,2UV=Q$:
\[
(x+\sqrt b)^{2\alpha}=P+Q\sqrt b.
\]

Cum $k$ ipsum $b$ non metiatur, et $U$ ipsius $k$ sit multiplum, $V$ autem non sit, concluditur, $k$ ipsius $Q$ esse divisorem, ipsius $P$ autem non esse.

Iam si ponimus:
\[
(P+Q\sqrt b)^h=P'+Q'\sqrt b,
\]
ut supra demonstrari poterit, $Q'$ ipsius $k$ fore multiplum, $P'$ autem non fore. ---

E comparatione aequationum:
\[
(x+\sqrt b)^{g(k+1)}=M'+N'\sqrt b,\quad
(x+\sqrt b)^{2h\alpha}=P'+Q'\sqrt b,\quad
g(k+1)-2h\alpha=\beta,
\]
deducitur haec:
\[
M'+N'\sqrt b=(P'+Q'\sqrt b)(x+\sqrt b)^\beta,
\]
quae, si brevitatis causa ponimus $(x+\sqrt b)^\beta=R+S\sqrt b$, hoc quoque modo exhiberi potest:
\[
M'+N'\sqrt b=(P'+Q'\sqrt b)(R+S\sqrt b).
\]

Concluditur inde, multiplicando et partes rationales et coefficientes ipsius $\sqrt b$ separatim aequando, esse:
\[
M'=P'R+bQ'S,\qquad N'=P'S+Q'R.
\]

Cum $Q'$ et $N'$ ipsius $k$ sint multipla, $k$ autem expressionem $P'$ non metiatur, manifesto posterior aequationum praecedentium locum habere non potest, nisi $S$ per $k$ sit divisibilis.

Habemus aequationes:
\[
(x+\sqrt b)^\alpha=U+V\sqrt b,\qquad (x+\sqrt b)^\beta=R+S\sqrt b,
\]
quarum comparatio hanc novam suppeditat:
\[
U+V\sqrt b=(R+S\sqrt b)^{\frac{\alpha}{\beta}},
\]
ubi $\dfrac{\alpha}{\beta}$ est integer, quia $\dfrac{2\alpha}{\beta}$ est vel $2$ vel potestas ipsius $2$. Sequitur ex aequatione praecedenti, in qua exponens $\dfrac{\alpha}{\beta}$ est integer, $V$ per $S$ esse divisibilem; et cum $k$, ut supra vidimus, formulam $S$ metiatur, concludendum est, $k$ esse divisorem formulae $V$, quod est contra ea, quae supra stabilivimus. Demonstravimus enim, formulas $U$ et $V$ divisorem communem imparem habere non posse, unde sequitur, primum $k$, quem formulae $U$ divisorem esse statuimus, formulam $V$ metiri non posse. Probatum est igitur, suppositionem, a qua%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{82}{III}{62}\DHead{62}{\footnotesize DE FORMIS LINEARIBUS, IN QUIBUS CONTINENTUR DIVISORES PRIMI ETC.}}%
\Folio{L0082}{Volume I\enspace / \enspace III}{contents-a}{\PrintNumber{L0082}{62}}%
profecti sumus, constare non posse, sed $k+1$ re vera per $2\alpha$ esse divisibilem seu $k$ esse formae $2m\alpha-1$.

Ecce quaedam exempla ad theoremata modo demonstrata referenda.

Sit $\alpha=4$, quo casu $U$ invenitur $x^4+6bx^2+b^2$, quae formula per nullum primum, cuius residuum quadraticum est $b$, erit divisibilis, nisi in forma $8m+1$ contentum, et per nullum primum, cuius non-residuum est $b$, nisi in forma $8m-1$ sit inclusus.

Ponamus $b=-3$, qua suppositione $U$ erit $x^4-18x^2+9$. Constat autem e doctrina de residuis quadraticis, primos, quorum residuum sit $-3$, esse formae $3m+1$, primos, quorum non-residuum $-3$, esse formae $3m-1$. Quae si cum praecedentibus comparaveris, invenies: „formulam $x^4-18x^2+9$ per nullum primum esse divisibilem, nisi in altera formarum $24m\pm1$ contineatur, et vice versa, quemvis primum etc.“

Aliud exemplum praebebunt suppositiones $\alpha=8, b=5$, quo casu valor formulae $U$ erit $x^8+140x^6+1750x^4+3500x^2+625$, cuius expressionis divisores primi erunt formae $16m+1$ vel formae $16m-1$, prout $5$ eorum est residuum vel non-residuum quadraticum. Quod si cum propositione nota: „primos, quorum residuum sit $5$, esse formae $5m\pm1$, primos autem, quorum non-residuum sit $5$, esse formae $5m\pm2$“ rite iunxeris, prodibit hoc theorema:

„Primi formulam $x^8+140x^6+1750x^4+3500x^2+625$ metientes continentur in formis $80m+1,47,49,63$, et vice versa quivis primus in aliqua harum formarum comprehensus formulae erit divisor.“

\DRule%
\par\endgroup%
\Needspace{.49\textheight}\bigskip%
\DMarkPage{L0083}{IV. Prime divisors of quartic expressions}%
\begingroup%
\PrintInfo{\DPage{83}{IV}{63}\DHead{}{}}%
\PrintInfo{\DPage{84}{IV}{64}\DHead{}{}}%
\Folio{L0083}{Volume I\enspace / \enspace IV}{contents-a}{\PrintNumber{L0083}{63}--\PrintNumber{L0084}{64}}%
\begin{center}
{\Large RECHERCHES SUR LES DIVISEURS PREMIERS\\[4pt]
D’UNE CLASSE DE FORMULES DU QUATRIÈME\\[4pt]
DEGRÉ.\par}
\smallskip{}
{\small PAR\par}
\smallskip{}
{\large M. G. LEJEUNE DIRICHLET,\par}
{\footnotesize PROF. DE MATH. A BRESLAU.\par}
\end{center}
\smallskip{}
\DBand{\textls{Crelle}, Journal für die reine und angewandte Mathematik, Bd.~3 p.~35---69.}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{85}{IV}{65}\DHead{}{}\DSig{G. Lejeune Dirichlet’s Werke.}{9}}%
\Folio{L0085}{Volume I\enspace / \enspace IV}{contents-a}{\PrintNumber{L0085}{65}}%
\begin{center}
{\large RECHERCHES SUR LES DIVISEURS PREMIERS D'UNE CLASSE\\
DE FORMULES DU QUATRIÈME DEGRÉ.}\par
\DRule[.10\linewidth]
1\textsuperscript{er} \textls{Mémoire.}
\end{center}

On trouve, dans les annonces littéraires de Gottingue (11 avril 1825),
l'extrait d'un mémoire d'analyse indéterminée que M. \textsc{Gauss} a présenté à la
Société Royale des Sciences de cette ville, mais qui n'a pas encore été imprimé.
Ce mémoire est le premier d'une suite de mémoires que l'illustre auteur
des \emph{Disquisitiones arithmeticae} se propose de donner sur la théorie des résidus
biquadratiques, et a pour objet de déterminer les caractères distinctifs des
nombres premiers diviseurs de la formule $x^4-2$. L'auteur y établit deux théorèmes
extrêmement élégants qui peuvent servir à décider, si un nombre premier,
diviseur de $x^2-2$, divise ou ne divise pas la formule précédente. Ayant eu
connaissance, dans le courant de l'année qui vient de finir, de l'extrait cité
qui ne contient que les énoncés des deux théorèmes dont il vient d'être question,
et de quelques propositions auxiliaires, j'eus le désir de démontrer de mon côté
les beaux théorèmes découverts par M. \textsc{Gauss}. Les recherches que je fis dans
cette vue me firent trouver une démonstration fondée sur des considérations
extrêmement simples et probablement tout-à-fait différente de celle de M. \textsc{Gauss},
qui paraît exiger des recherches préliminaires très délicates et assez étendues.
J'appliquai ensuite des considérations analogues à d'autres questions et particulièrement
à la recherche des propriétés qui distinguent les diviseurs premiers
de la formule $\alpha x^4+\beta x^2+\gamma$; et je parvins ainsi à un grand nombre de théorèmes
intéressants. L'exposition rapide d'une partie des résultats auxquels ces
recherches m'ont conduit, est l'objet du présent mémoire. Je commence par
poser quelques définitions et par énoncer quelques théorèmes très faciles à
établir et sur lesquels nous aurons à nous appuyer dans la suite.
\DRule%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{86}{IV}{66}\DHead{66}{\footnotesize RECHERCHES SUR LES DIVISEURS PREMIERS}}%
\Folio{L0086}{Volume I\enspace / \enspace IV}{contents-a}{\PrintNumber{L0086}{66}}%
\begin{center}
1.
\end{center}

„Si l'on peut attribuer à l'indéterminée $x$ une valeur telle que $x^4-A$
devienne divisible par $B$, $A$ sera dit résidu biquadratique par rapport à $B$.“

Il est facile de voir que, si un nombre $A$ est résidu biquadratique par
rapport à un nombre $B$, ou en d'autres termes, si $B$ est diviseur de $x^4-A$,
chaque facteur premier de $B$ sera pareillement diviseur de $x^4-A$, et réciproquement,
que si cette condition a lieu par rapport à tout facteur premier
du nombre $B$, $B$ sera lui-même diviseur de $x^4-A$. On peut donc se borner,
lorsqu'il s'agit d'assigner tous les nombres qui divisent la formule $x^4-A$, à ne
considérer que les nombres premiers.

Il n'est pas moins évident que, pour qu'un nombre divise la formule
$x^4-A$, il est nécessaire que ce nombre soit diviseur de $x^2-A$. Il n'y a donc
à examiner que les nombres premiers diviseurs de cette dernière formule,
c'est-à-dire les nombres premiers par rapport auxquels $A$ est résidu quadratique.
On peut ajouter que, relativement à ceux de ces derniers qui sont de la forme
$4n+3$, la question ne présente aucune difficulté; car on s'assure par un raisonnement
très simple que tout nombre premier $4n+3$, diviseur de $x^2-A$, divise
aussi la formule $x^4-A$.

Soit $p$ un nombre premier $4n+1$, diviseur de $x^2-A$, $A$ désignant
un nombre positif ou négatif, non-divisible par $p$; on a, comme l'on sait,
$A^{\frac{p-1}{2}}\equiv1\Dmod{p}$. On conclut de là, $A^{\frac{p-1}{4}}\equiv\pm1\Dmod{p}$ et l'on prouve facilement
que le signe supérieur ou inférieur aura lieu, selon que $p$ divise ou ne
divise pas la formule $x^4-A$. On peut donc énoncer ce théorème:

„$A$ désignant un nombre résidu quadratique par rapport au nombre
premier $p=4n+1$, on aura $A^{\frac{p-1}{4}}\equiv1$ ou $A^{\frac{p-1}{4}}\equiv-1\Dmod{p}$. Dans le premier
cas, $A$ sera résidu biquadratique par rapport à $p$, dans le second, $A$ sera non-résidu
biquadratique par rapport à $p$.“

Si l'on applique ce théorème au cas où $A=-1$, on trouvera que $-1$
est résidu biquadratique par rapport aux nombres premiers $8n+1$, et au contraire
non-résidu relativement à ceux de la forme $8n+5$. Du théorème précédent
on déduit facilement cet autre, dans l'énoncé duquel on suppose, comme
dans tout ce qui suivra, que $p$ soit un nombre premier $4n+1$, et que $A$ et $A'$
désignent des nombres non-divisibles par $p$ et qui sont l'un et l'autre des résidus
quadratiques par rapport à $p$.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{87}{IV}{67}\DHead{67}{\footnotesize D’UNE CLASSE DE FORMULES DU QUATRIÈME DEGRÉ.}\DSig{}{9\textsuperscript{*}}}%
\Folio{L0087}{Volume I\enspace / \enspace IV}{contents-a}{\PrintNumber{L0087}{67}}%
„Si les nombres $A$ et $A'$ sont tous les deux des résidus biquadratiques
ou tous les deux des non-résidus biquadratiques par rapport à $p$, le produit
$AA'$ sera résidu biquadratique par rapport à $p$; si, au contraire, l'un des nombres
$A$ et $A'$ est résidu, l'autre non-résidu biquadratique relativement à $p$, $AA'$ sera
non-résidu biquadratique par rapport à $p$.“

En faisant $A'=-1$, et en ayant égard à ce qui précède, on verra que,
si $p$ est de la forme $8n+1$, $A$ sera en même temps que $-A$ résidu ou
non-résidu biquadratique, et qu'au contraire, si $p$ est de la forme $8n+5$,
l'un des nombres $A$ et $-A$ sera résidu, l'autre non-résidu biquadratique par
rapport à $p$.

\begin{center}
2.
\end{center}

Après avoir établi ces préliminaires, nous allons nous occuper de la recherche
des caractères qui distinguent les diviseurs premiers de la formule $x^4-2$.
On sait que les diviseurs premiers de $x^2-2$ sont de l'une de ces deux formes:
$8n+1$, $8n+7$, et que réciproquement tout nombre premier de l'une de ces
formes divise la formule $x^2-2$. D'après ce que nous avons dit dans le paragraphe
précédent, nous n'avons pas besoin d'avoir égard à la dernière de ces
deux formes, et il suffira de considérer les nombres premiers $8n+1$. Soit $p$
un nombre premier de cette espèce, et posons, comme il est permis de le faire,
$p=t^2+2u^2$, où $u$ sera pair, $t$ impair. Faisons $u=2^\nu kk'k''\Ddots{3}$, $2^\nu$ étant la
puissance la plus élevée de $2$ qui divise $u$, et $k$, $k'$, $k''$, $\Ddots{3}$ désignant des
nombres premiers impairs, dont plusieurs peuvent être égaux entre eux.
L'équation $t^2+2u^2=p$ donne immédiatement $t^2\equiv p\Dmod{k}$. Le nombre $p$
est donc résidu quadratique par rapport à $k$, ce que nous écrirons ainsi:
$\Dleg{p}{k}=1$, en adoptant la notation employée par M. \textsc{Legendre}. On se rappelle
que, si $c$ désigne un nombre premier et $M$ un nombre quelconque, non divisible
par $c$, cet illustre géomètre se sert du signe $\Dleg{M}{c}$, pour désigner le reste
que l'on obtient, en divisant par $c$ la puissance $M^{\frac{c-1}{2}}$, reste que l'on sait être
égal à $1$ ou $-1$, selon que $M$ est ou n'est pas résidu quadratique par rapport
à $c$. En appliquant à la relation $\Dleg{p}{k}=1$, le théorème connu sous le nom
de loi de réciprocité (\emph{theorema fundamentale} de M. \textsc{Gauss}), on aura, $p$ étant%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{88}{IV}{68}\DHead{68}{\footnotesize RECHERCHES SUR LES DIVISEURS PREMIERS}}%
\Folio{L0088}{Volume I\enspace / \enspace IV}{contents-a}{\PrintNumber{L0088}{68}}%
de la forme $4n+1$, $\Dleg{k}{p}=1$. On trouve de la même manière:
\[
\Dleg{k'}{p}=1,\quad \Dleg{k''}{p}=1,\quad\text{etc.}
\]
D'un autre côté, comme $p$ est de la forme $8n+1$, on a aussi $\Dleg{2}{p}=1$, et par
conséquent $\Dleg{2^\nu}{p}=1$. Multipliant cette dernière relation par toutes les précédentes,
il viendra:
\[
\Dleg{2^\nu kk'k''\Ddots{3}}{p}=\Dleg{u}{p}=1.
\]
Considérons maintenant les facteurs simples du nombre impair $t$, que nous partagerons
en deux classes. La première classe comprendra les diviseurs premiers
de l'une de ces deux formes: $8n+1$, $8n+7$, et les nombres qui en font partie
seront désignés par $g$, $g'$, $g''$, $\Ddots{3}$; la seconde classe se composera de nombres
$h$, $h'$, $h''$, $\Ddots{3}$, contenus dans ces deux formes: $8n+3$, $8n+5$. On a d'abord:
\[
t=gg'g''\Ddots{3}\times hh'h''\Ddots{3},
\]
et l'on conclura ensuite de l'équation $p=t^2+2u^2$:
\[
\begin{aligned}
\Dleg{2p}{g}&=1, &\Dleg{2p}{g'}&=1, &\Dleg{2p}{g''}&=1, &\text{etc.}\\
\Dleg{2p}{h}&=1, &\Dleg{2p}{h'}&=1, &\Dleg{2p}{h''}&=1, &\text{etc.}
\end{aligned}
\]
D'un autre côté, on a en vertu de théorèmes connus:
\[
\begin{aligned}
\Dleg{2}{g}&=1, &\Dleg{2}{g'}&=1, &\Dleg{2}{g''}&=1, &\text{etc.}\\
\Dleg{2}{h}&=-1, &\Dleg{2}{h'}&=-1, &\Dleg{2}{h''}&=-1, &\text{etc.}
\end{aligned}
\]
Si l'on compare maintenant ces relations aux précédentes, on trouvera:
\[
\begin{aligned}
\Dleg{p}{g}&=1, &\Dleg{p}{g'}&=1, &\Dleg{p}{g''}&=1, &\text{etc.}\\
\Dleg{p}{h}&=-1, &\Dleg{p}{h'}&=-1, &\Dleg{p}{h''}&=-1, &\text{etc.}
\end{aligned}
\]
L'application de la loi de réciprocité à ces dernières relations donnera celles-ci:
\[
\begin{aligned}
\Dleg{g}{p}&=1, &\Dleg{g'}{p}&=1, &\Dleg{g''}{p}&=1, &\text{etc.}\\
\Dleg{h}{p}&=-1, &\Dleg{h'}{p}&=-1, &\Dleg{h''}{p}&=-1, &\text{etc.}
\end{aligned}
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{89}{IV}{69}\DHead{69}{\footnotesize D’UNE CLASSE DE FORMULES DU QUATRIÈME DEGRÉ.}}%
\Folio{L0089}{Volume I\enspace / \enspace IV}{contents-a}{\PrintNumber{L0089}{69}}%
\noindent d'où il suit, en multipliant:
\[
\Dleg{gg'g''\Ddots{3}\times hh'h''\Ddots{3}}{p}=\Dleg{t}{p}=\pm1,
\]
où il faudra prendre le signe supérieur ou inférieur, selon que les nombres $h$,
$h'$, $h''$, $\Ddots{3}$ sont en nombre pair ou impair. Or, il est facile de voir, par
l'équation $t=gg'g''\Ddots{3}\times hh'h''\Ddots{3}$, que le premier cas aura lieu, lorsque $t$ est de
l'une de ces formes: $8n+1$, $8n+7$, le second, lorsque $t$ est contenu dans l'une
de celles-ci: $8n+3$, $8n+5$. On a donc:
\[
\begin{aligned}
\Dleg{t}{p}&=1, &&\text{lorsque }t=8n+1\quad\text{ou}\quad8n+7,\\
\Dleg{t}{p}&=-1, &&\text{lorsque }t=8n+3\quad\text{ou}\quad8n+5.
\end{aligned}
\]
Reprenons l'équation $t^2+2u^2=p$ et mettons-la sous la forme d'une congruence:
\[
t^2\equiv-2u^2\Dmod{p}.
\]
En élevant les deux membres à la puissance $\dfrac{p-1}{4}$, on aura $\left(\dfrac{p-1}{4}\text{ étant pair}\right)$:
\[
t^{\frac{p-1}{2}}\equiv2^{\frac{p-1}{4}}u^{\frac{p-1}{2}}\Dmod{p},
\]
ou, ce qui revient au même, ayant prouvé que $\Dleg{u}{p}=1$:
\[
t^{\frac{p-1}{2}}\equiv2^{\frac{p-1}{4}}\Dmod{p}.
\]
On voit donc que $\pm2$ (on peut mettre le double signe attendu que $p=8n+1$)
est ou n'est pas résidu biquadratique par rapport à $p$, selon que l'on a $\Dleg{t}{p}=1$
ou $\Dleg{t}{p}=-1$. En comparant ce résultat à ce qui précède, on aura ce théorème:

„$p$ désignant un nombre premier $8n+1$, si l'on fait $p=t^2+2u^2$, je dis
que $\pm2$ sera ou ne sera pas résidu biquadratique par rapport à $p$, selon que
$t$ est de l'une de ces formes: $8n+1$, $8n+7$ ou de l'une de celles-ci: $8n+3$,
$8n+5$.“

C'est le premier des deux théorèmes de M. \textsc{Gauss}, dont il a été question
dans le préambule de ce mémoire. Le second de ces théorèmes est relatif à
la décomposition du nombre $p$ en deux carrés, et peut être facilement déduit
de celui qui vient d'être établi.

Faisons $p=\varphi^2+\psi^2$ (où $\psi$ est supposé divisible par $4$) et égalons cette
valeur de $p$ à celle que nous venons de considérer.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{90}{IV}{70}\DHead{70}{\footnotesize RECHERCHES SUR LES DIVISEURS PREMIERS}}%
\Folio{L0090}{Volume I\enspace / \enspace IV}{contents-a}{\PrintNumber{L0090}{70}}%
Nous aurons ainsi:
\[
p=t^2+2u^2=\varphi^2+\psi^2,
\]
et en transposant:
\[
t^2-\psi^2=(t+\psi)(t-\psi)=\varphi^2-2u^2.
\]

Comme $\varphi$ est impair, le plus grand diviseur commun de $\varphi$ et $u$ sera
impair; désignons-le par $m$ et faisons $\varphi=m\varphi'$, $u=mu'$. La substitution de
ces valeurs dans l'équation précédente la changera en celle-ci:
\[
(t+\psi)(t-\psi)=m^2(\varphi'^2-2u'^2).
\]
On voit que le nombre impair $t+\psi$ est composé de deux facteurs $E$ et $K$,
dont le premier divise $m^2$, le second $\varphi'^2-2u'^2$, et qu'il en est de même de
$t-\psi$ dont nous désignerons les facteurs par $F$ et $L$, $L$ pouvant être négatif.
Nous avons donc les équations:
\[
\begin{aligned}
t+\psi&=EK, &t-\psi&=FL,\\
m^2&=EF, &\varphi'^2-2u'^2&=KL.
\end{aligned}
\]
Il est facile de s'assurer que les nombres $E$ et $F$ sont premiers entre eux. En
effet, soit $\delta$ un diviseur premier de $E$, et supposons que $\delta$ divise en même
temps $F$. Le nombre $\delta$ serait diviseur commun de $t+\psi$ et $t-\psi$, et diviserait
par conséquent le nombre $t$, qui est la demi-somme des précédents. D'un autre
côté, de ce que $\delta$ est diviseur premier de $E$, il suit successivement, en ayant
égard aux équations $EF=m^2$, $u=mu'$, que $m^2$, $m$ et $u$ sont multiples de $\delta$.
Les nombres $t$ et $u$ auraient donc le diviseur commun $\delta$, et $p=t^2+2u^2$ ne
serait pas un nombre premier.

Le produit des nombres $E$ et $F$, qui sont premiers entre eux, étant un
carré, chacun d'eux est aussi un carré. Faisons $E=e^2$, et nous aurons
$t+\psi=e^2K$. Le carré impair $e^2$ est de la forme $8n+1$, et $K$, comme diviseur
impair de $\varphi'^2+2u'^2$ (où $\varphi'$ et $u'$ sont premiers entre eux), de l'une de celles-ci:
$8n+1$, $8n+7$. Le nombre $t+\psi$ sera donc lui-même de l'une des formes
$8n+1$, $8n+7$. Le nombre $\psi$ que nous savons être divisible par $4$, sera de
la forme $8n$ ou de celle-ci: $8n+4$. Il suit, de ce qui précède, que, dans le
premier cas, $t$ sera de l'une de ces deux formes: $8n+1$, $8n+7$, dans le second
de l'une de celles-ci: $8n+3$, $8n+5$. En comparant ce résultat au théorème
précédent, on aura cet autre théorème:

„$p$ désignant un nombre premier $8n+1$, et ayant fait $p=\varphi^2+\psi^2$ (où
$\psi$ est supposé divisible par $4$), $\pm2$ sera ou ne sera pas résidu biquadratique
par rapport à $p$, selon que $\psi$ est de la forme $8n$ ou de celle-ci: $8n+4$.“%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{91}{IV}{71}\DHead{71}{\footnotesize D’UNE CLASSE DE FORMULES DU QUATRIÈME DEGRÉ.}}%
\Folio{L0091}{Volume I\enspace / \enspace IV}{contents-a}{\PrintNumber{L0091}{71}}%
Il y a un troisième théorème propre à décider si $\pm2$ est ou n'est pas
résidu biquadratique relativement à un nombre premier $p=8n+1$, et qui peut
s'énoncer comme il suit:

„Ayant fait d'une manière quelconque $p=t^2-2u^2$, $\pm2$ sera ou ne sera
pas résidu biquadratique par rapport à $p$, selon que $t$ est de l'une des formes
$8n+1$, $8n+3$, ou de l'une de celles-ci: $8n+5$, $8n+7$.“

Nous ne nous arrêterons pas à démontrer ce théorème que l'on peut
établir d'une manière directe et par des considérations analogues à celles sur
lesquelles est fondée la démonstration du premier des deux théorèmes précédents.
On peut aussi le déduire de chacun des précédents à-peu-près comme on vient
de passer du premier au second.

\begin{center}
3.
\end{center}

Nous allons maintenant passer à des considérations plus générales. Soit
$b$ un nombre premier $4n+3$, $p$ un nombre premier $4n+1$ susceptible d'être
mis sous la forme $t^2-bu^2$, et proposons-nous de décider si $-b$ est ou n'est
pas résidu biquadratique par rapport à $p$. Il est facile de voir que, si $p$ peut
être mis sous la forme $t^2-bu^2$, on peut toujours le faire de manière que $u$
soit pair, et par conséquent $t$ impair\DMark{*)}\PrintNote{L0091-1}{71}{\DMark{*)}\, Pour prouver que cela est toujours possible, nous allons faire voir que, si l'on a $t^2-bu^2=p$, $t$ étant pair, il est facile de déduire des valeurs de $t$ et de $u$, d'autres nombres $t'$ (impair) et $u'$ qui satisfassent également à l'équation $t'^2-bu'^2=p$. Soient $r$ et $s$ les moindres nombres tels que $r^2-bs^2=1$, je dis que $r$ sera pair. En effet, on sait que, si $b$ désigne un nombre premier $4n+3$, l'équation $\varrho^2-b\sigma^2=\pm2$ est toujours possible, et que, $\varrho$ et $\sigma$ étant supposés les plus petits nombres qui y satisfassent, on a $r=b\sigma^2\pm1$, $s=\varrho\sigma$ (\emph{Théorie des Nombres}, no.~44.~45). Il suit de là et de ce que les nombres $\varrho$ et $\sigma$ sont évidemment impairs l'un et l'autre, que $r$ est un nombre pair. Cela posé, si l'on multiplie entre elles les équations $r^2-bs^2=1$, $t^2-bu^2=p$, il viendra $(rt\pm bsu)^2-b(ru\pm st)^2=p$, et l'on verra facilement que $rt\pm bsu$ est un nombre impair.}.
Faisons donc $p=t^2-bu^2$, et posons
$u=2^\nu kk'k''\Ddots{3}$, $k$, $k'$, $k''$, $\Ddots{3}$ étant les facteurs impairs simples de $u$. On
conclut immédiatement de l'équation précédente:
\[
\Dleg{p}{k}=1,\quad \Dleg{p}{k'}=1,\quad \Dleg{p}{k''}=1,\quad\text{etc.}
\]
L'application de la loi de réciprocité donne ensuite, $p$ étant de la forme $4n+1$:
\[
\Dleg{k}{p}=1,\quad \Dleg{k'}{p}=1,\quad \Dleg{k''}{p}=1,\quad\text{etc.}
\]
Multipliant ces relations entre elles et avec la relation identique $\Dleg{2^\nu}{p}=\Dleg{2^\nu}{p}$,%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{92}{IV}{72}\DHead{72}{\footnotesize RECHERCHES SUR LES DIVISEURS PREMIERS}}%
\Folio{L0092}{Volume I\enspace / \enspace IV}{contents-a}{\PrintNumber{L0092}{72}}%
on aura ce résultat:
\begin{equation*}
\Dleg{u}{p}=\Dleg{2^\nu}{p}.\tag*{($\alpha$)}
\end{equation*}
Décomposons actuellement le nombre impair $t$ en ses facteurs simples et partageons
ces facteurs en deux classes. Ceux de la première classe seront désignés
par $g$, $g'$, $g''$, $\Ddots{3}$, et sont tels que:
\begin{equation*}
\Dleg{-b}{g}=1,\quad\Dleg{-b}{g'}=1,\quad\Dleg{-b}{g''}=1,\quad\text{etc.}\tag*{($\beta$)}
\end{equation*}
Quant à ceux qui forment la seconde classe et que nous désignerons par $h$,
$h'$, $h''$, $\Ddots{3}$, ils sont tels que:
\begin{equation*}
\Dleg{-b}{h}=-1,\quad\Dleg{-b}{h'}=-1,\quad\Dleg{-b}{h''}=-1,\quad\text{etc.}\tag*{($\beta'$)}
\end{equation*}
Le produit de tous ces nombres est égal à $t$, c'est-à-dire que:
\[
t=gg'g''\Ddots{3}\times hh'h''\Ddots{3}.
\]
L'inspection de l'équation $t^2-bu^2=p$ donne ces résultats:
\[
\begin{aligned}
\Dleg{-bp}{g}&=1, &\Dleg{-bp}{g'}&=1, &\Dleg{-bp}{g''}&=1, &\text{etc.}\\
\Dleg{-bp}{h}&=1, &\Dleg{-bp}{h'}&=1, &\Dleg{-bp}{h''}&=1, &\text{etc.}
\end{aligned}
\]
La comparaison de ces relations avec les précédentes donnera ensuite:
\[
\begin{aligned}
\Dleg{p}{g}&=1, &\Dleg{p}{g'}&=1, &\Dleg{p}{g''}&=1, &\text{etc.}\\
\Dleg{p}{h}&=-1, &\Dleg{p}{h'}&=-1, &\Dleg{p}{h''}&=-1, &\text{etc.}
\end{aligned}
\]
Appliquant maintenant la loi de réciprocité, il viendra:
\[
\begin{aligned}
\Dleg{g}{p}&=1, &\Dleg{g'}{p}&=1, &\Dleg{g''}{p}&=1, &\text{etc.}\\
\Dleg{h}{p}&=-1, &\Dleg{h'}{p}&=-1, &\Dleg{h''}{p}&=-1, &\text{etc.}
\end{aligned}
\]
Multipliant ces relations entre elles, on aura:
\[
\Dleg{gg'g''\Ddots{3}\times hh'h''}{p}=\Dleg{t}{p}=\pm1,
\]
le signe supérieur ou inférieur ayant lieu, selon que les nombres $h$, $h'$, $h''$, $\Ddots{3}$
sont en nombre pair ou impair. D'un autre côté, si l'on applique la loi de
réciprocité aux relations $(\beta)$ et $(\beta')$, il viendra, $b$ étant de la forme $4n+3$:%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{93}{IV}{73}\DHead{73}{\footnotesize D’UNE CLASSE DE FORMULES DU QUATRIÈME DEGRÉ.}\DSig{G. Lejeune Dirichlet’s Werke.}{10}}%
\Folio{L0093}{Volume I\enspace / \enspace IV}{contents-a}{\PrintNumber{L0093}{73}}%
\[
\begin{aligned}
\Dleg{g}{b}&=1, &\Dleg{g'}{b}&=1, &\Dleg{g''}{b}&=1, &\text{etc.}\\
\Dleg{h}{b}&=-1, &\Dleg{h'}{b}&=-1, &\Dleg{h''}{b}&=-1, &\text{etc.}
\end{aligned}
\]
égalités qui, étant multipliées entre elles, donneront celle-ci:
\[
\Dleg{gg'g''\Ddots{3}\times hh'h''}{b}=\Dleg{t}{b}=\pm1,
\]
où il faut prendre le signe supérieur ou inférieur, selon que les nombres $h$,
$h'$, $h''$, $\Ddots{3}$ sont en nombre pair ou impair.

La comparaison de ce résultat avec celui que nous avons obtenu, il n'y
a qu'un instant, fait voir qu'on a toujours:
\begin{equation*}
\Dleg{t}{p}=\Dleg{t}{b}.\tag*{($\gamma$)}
\end{equation*}
Reprenons maintenant l'équation $p=t^2-bu^2$, et mettons-la sous la forme d'une
congruence:
\[
t^2\equiv bu^2\Dmod{p}.
\]
On tire de là, en élevant les deux membres à la puissance $\dfrac{p-1}{4}$:
\[
t^{\frac{p-1}{2}}\equiv b^{\frac{p-1}{4}}u^{\frac{p-1}{2}}\Dmod{p}.
\]
La formule $(\alpha)$, qui est celle-ci: $\Dleg{u}{p}=\Dleg{2^\nu}{p}$, $2^\nu$ désignant la puissance la plus
élevée qui divise $u$, peut être présentée d'une autre manière. Il faut pour cela
distinguer deux cas, selon que $p$ est de la forme $8n+1$ ou de celle-ci: $8n+5$.
Si $p$ est un nombre premier $8n+1$, on a, comme on sait, $\Dleg{2}{p}=1$, et par
conséquent $\Dleg{2^\nu}{p}=1$; la formule dont il s'agit se change donc dans ce cas en
celle-ci: $\Dleg{u}{p}=1$. Si $p$ est un nombre premier $8n+5$, le nombre $\nu$ est $=1$;
car si $\nu$ était plus grand que l'unité, $u^2$ serait divisible par $8$, et $p=t^2-bu^2$
serait de la forme $8n+1$. Comme d'ailleurs dans ce cas $\Dleg{2}{p}=-1$, la formule
$(\alpha)$ se changera en celle-ci: $\Dleg{u}{p}=-1$. Les deux cas que nous venons
d'examiner sont compris dans la formule $\Dleg{u}{p}=(-1)^{\frac{p-1}{4}}$, qui équivaut à cette
congruence: $u^{\frac{p-1}{2}}\equiv(-1)^{\frac{p-1}{4}}\Dmod{p}$. En substituant la valeur qu'elle donne%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{94}{IV}{74}\DHead{74}{\footnotesize RECHERCHES SUR LES DIVISEURS PREMIERS}}%
\Folio{L0094}{Volume I\enspace / \enspace IV}{contents-a}{\PrintNumber{L0094}{74}}%
pour $u^{\frac{p-1}{2}}$ dans la congruence obtenue plus haut, on aura:
\[
t^{\frac{p-1}{2}}\equiv(-b)^{\frac{p-1}{4}}\Dmod{p},
\]
résultat qui montre que $-b$ sera ou ne sera pas résidu biquadratique par
rapport à $p$, selon que $t$ est ou n'est pas résidu quadratique par rapport à $p$.
Si l'on compare maintenant ce résultat avec celui qui est contenu dans la formule
$(\gamma)$, on arrivera au théorème que nous allons énoncer:

„Désignons par $b$ un nombre premier $4n+3$, et par $p$ un nombre
premier $4n+1$, susceptible d'être mis sous la forme $t^2-bu^2$. Ayant fait
$p=t^2-bu^2$ (où $t$ est supposé impair), je dis que $-b$ sera ou ne sera pas
résidu biquadratique par rapport à $p$, selon que $t$ est ou n'est pas résidu quadratique
par rapport à $b$.“

\begin{center}
4.
\end{center}

Nous allons maintenant déduire de ce théorème un autre, au moyen
duquel on peut décider plus promptement encore, si $-b$ est ou n'est pas résidu
biquadratique par rapport à $p$. Conservons les notations précédentes et
faisons $p=\varphi^2+\psi^2$ (où $\psi$ est supposé pair). En égalant cette valeur de $p$
à celle que nous avons considérée précédemment, on aura:
\[
p=t^2-bu^2=\varphi^2+\psi^2,
\]
et en transposant:
\[
t^2-\psi^2=(t+\psi)(t-\psi)=\varphi^2+bu^2.
\]
Il y a maintenant deux cas à distinguer, selon que $\varphi$ est ou n'est pas divisible
par $b$. Nous commençons par l'examen du dernier de ces deux cas. Soit
$m$ le plus grand commun diviseur de $\varphi$ et $u$ qui sera impair ($\varphi$ étant impair)
et non-divisible par $b$, et posons $\varphi=m\varphi'$, $u=mu'$. La substitution de ces
valeurs dans la dernière équation, la changera en celle-ci:
\[
(t+\psi)(t-\psi)=m^2(\varphi'^2+bu'^2).
\]
Il est évident, par cette équation, que $t+\psi$ est composé de deux facteurs $E$
et $K$ dont le premier divise $m^2$, le second $\varphi'^2+bu'^2$, et qu'il en est de même
de $t-\psi$. Désignant les facteurs de ce dernier nombre par $F$ et $L$, nous
aurons ces équations:
\[
\begin{aligned}
t+\psi&=EK, &t-\psi&=FL,\\
m^2&=EF, &\varphi'^2+bu'^2&=KL.
\end{aligned}
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{95}{IV}{75}\DHead{75}{\footnotesize D’UNE CLASSE DE FORMULES DU QUATRIÈME DEGRÉ.}\DSig{}{10\textsuperscript{*}}}%
\Folio{L0095}{Volume I\enspace / \enspace IV}{contents-a}{\PrintNumber{L0095}{75}}%
\noindent Il est très facile de s'assurer que les nombres $E$ et $F$ sont premiers entre eux. En effet, soit
$\delta$ un facteur simple quelconque de $E$ (qui sera nécessairement impair, $E$ étant lui même
impair) et supposons que $\delta$ divise aussi $F$. L'inspection des équations précédentes fait
voir que $\delta$ serait, dans cette supposition, diviseur commun de $t+\psi$ et $t-\psi$, et
diviserait par conséquent le nombre $t$, qui est la demi-somme des précédents. Mais on voit d'un
autre côté que $\delta$, comme diviseur premier de $E$, divise $m^2$, et par conséquent $m$ et $u$
($u$ étant $=mu'$). Les nombres $t$ et $u$ auraient donc, dans cette supposition, le facteur
commun $\delta$, ce qui est absurde, $p=t^2-bu^2$ étant un nombre premier. Il est donc prouvé que
$E$ et $F$ ne sauraient avoir de diviseur commun, et comme le produit de ces nombres est un carré,
chacun d'eux est pareillement un carré. On a donc:
\[
\Dleg{E}{b}=1,\qquad \Dleg{F}{b}=1.
\]
Quant aux nombres $K$ et $L$, ils sont de même tels qu'on ait:
\[
\Dleg{K}{b}=1,\qquad \Dleg{L}{b}=1.
\]
En effet, on voit par la dernière équation (p. 74) que ces nombres divisent l'un et l'autre la
formule $\varphi'^2+bu'^2$ (où $\varphi'$ et $bu'$ sont premiers entre eux) et l'on sait par un
théorème connu qui se déduit facilement de la loi de réciprocité (\emph{Théorie des Nombres}, no.
197) que tout diviseur impair $R$ d'une pareille formule est tel que $\Dleg{R}{b}=1$. Multipliant
la première des dernières relations par la troisième, la seconde par la quatrième, il viendra:
\[
\Dleg{EK}{b}=1,\qquad \Dleg{FL}{b}=1,
\]
ou, ce qui est la même chose:
\begin{equation*}\tag*{($\delta$)}
\Dleg{t+\psi}{b}=1,\qquad \Dleg{t-\psi}{b}=1.
\end{equation*}
En examinant d'une manière semblable le cas de $\varphi$ divisible par $b$, on trouvera que, dans
ce cas, l'un des nombres $t+\psi$ et $t-\psi$ est divisible par $b$, et que l'autre est, comme
dans le cas dont nous venons de nous occuper, résidu quadratique par rapport à $b$, de sorte qu'en
désignant par $t\pm\psi$ celui de ces nombres qui est divisible par $b$, on a:
\begin{equation*}\tag*{($\delta'$)}
t\pm\psi\equiv0\Dmod{b},\qquad
\Dleg{t\mp\psi}{b}=1.
\end{equation*}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{96}{IV}{76}\DHead{76}{\footnotesize RECHERCHES SUR LES DIVISEURS PREMIERS}}%
\Folio{L0096}{Volume I\enspace / \enspace IV}{contents-a}{\PrintNumber{L0096}{76}}%
\noindent Il résulte du théorème énoncé à la fin du paragraphe précédent que, pour décider si $-b$ est ou
n'est pas résidu biquadratique par rapport à $p$, tout se réduit à la question de savoir si $t$
est ou n'est pas résidu quadratique par rapport à $b$. Nous pouvons maintenant faire voir, au
moyen des résultats que nous venons d'obtenir, que cette dernière question peut être décidée sans
connaître $t$, c'est-à-dire sans qu'il soit nécessaire de mettre $p$ sous la forme $t^2-bu^2$.
Supposons d'abord $\varphi$ non-divisible par $b$. Les relations $(\delta)$, qui ont lieu dans ce
cas, peuvent être présentées de cette manière, en observant que $b$ est un nombre premier $4n+3$:
\[
\Dleg{\psi+t}{b}=1,\qquad \Dleg{\psi-t}{b}=-1.
\]
On tire immédiatement de l'équation $p=t^2-bu^2$: $t^2\equiv p\Dmod{b}$, résultat qui fait voir
qu'en résolvant la congruence $\chi^2\equiv p\Dmod{b}$, et désignant par $\chi$ l'une de ses racines
prise au hasard, on aura $t\equiv\chi$, ou $t\equiv-\chi\Dmod{b}$. Dans le premier cas, on a:
\[
\Dleg{t}{l}=\Dleg{\chi}{b},\qquad \Dleg{\chi+\psi}{b}=1,
\]
car il est évident que les expressions $\Dleg{t}{b}$ et $\Dleg{t+\psi}{b}$ ne changent pas en
mettant à la place de $t$ un autre nombre $\chi$ qui ne diffère de $t$ que par un multiple de $b$.
En multipliant les dernières relations entre elles, il viendra:
\[
\Dleg{t}{b}=\Dleg{\chi(\chi+\psi)}{b}.
\]
Considérons maintenant l'autre cas dans lequel $t\equiv-\chi\Dmod{b}$. On aura alors:
\[
\Dleg{t}{b}=-\Dleg{\chi}{b},\qquad \Dleg{\psi+\chi}{b}=-1,
\]
la dernière de ces relations résultant de la formule $\Dleg{\psi-t}{b}=-1$, si l'on met à la place
de $-t$ le nombre $\chi$ qui n'en diffère que par un multiple de $b$. En multipliant les relations
précédentes entre elles, on trouvera, comme plus haut:
\[
\Dleg{t}{b}=\Dleg{\chi(\chi+\psi)}{b}.
\]
Nous sommes donc arrivés à ce résultat remarquable: Si $\varphi$ n'est pas divisible par $b$, on
pourra décider très simplement si l'on a:
\[
\Dleg{t}{b}=1\quad\text{ou}\quad \Dleg{t}{b}=-1.
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{97}{IV}{77}\DHead{77}{\footnotesize D’UNE CLASSE DE FORMULES DU QUATRIÈME DEGRÉ.}}%
\Folio{L0097}{Volume I\enspace / \enspace IV}{contents-a}{\PrintNumber{L0097}{77}}%
\noindent Il suffira de chercher un nombre qui satisfasse à la congruence $\chi^2\equiv p\Dmod{b}$; ayant
trouvé un pareil nombre $\chi$, on aura toujours:
\[
\Dleg{t}{b}=\Dleg{\chi(\chi+\psi)}{b}.
\]

Venons maintenant au cas où $\varphi$ est divisible par $b$. Les relations $(\delta')$ qui ont
lieu alors, sont:
\[
t\pm\psi\equiv0\Dmod{b},\qquad
\Dleg{t\mp\psi}{b}=1.
\]
On peut dans la dernière de ces relations ajouter à $t\mp\psi$ un multiple quelconque de $b$. Si
l'on y ajoute le nombre $t\pm\psi$ qui, en vertu de la première, est divisible par $b$, il viendra
$\Dleg{2t}{b}=1$, résultat qui entraîne cet autre: $\Dleg{t}{b}=\Dleg{2}{b}$.

En combinant ce résultat avec un théorème connu, on verra que, dans le cas de $\varphi$ divisible
par $b$, on a $\Dleg{t}{b}=1$ ou $\Dleg{t}{b}=-1$, selon que $t$ est de la forme $8n+7$ ou de
celle-ci: $8n+3$.

En comparant ce qui vient d'être prouvé au théorème établi à la fin du dernier paragraphe, on
verra qu'on peut décider, indépendamment de la connaissance du nombre $t$, si $-b$ est ou n'est
pas résidu biquadratique par rapport à $p$. Le résultat auquel on parvient ainsi ne contenant plus
aucune trace du nombre $t$, on est porté à croire qu'il ne suppose pas la possibilité de
l'équation $t^2-bu^2=p$, d'où le nombre $t$ tire son origine, et qu'il est généralement vrai pour
toutes les valeurs de $b$ et $p$, telles que $\Dleg{b}{p}=1$. C'est en effet ce qui a lieu, comme
on peut le prouver, en examinant, au lieu de l'équation $t^2-bu^2=p$, l'équation plus générale
$t^2\pm Mu^2=p$, où $M$ désigne le produit d'un nombre quelconque de nombres premiers différents,
et en combinant ensuite les résultats de cet examen avec le théorème suivant, de la vérité duquel
on ne saurait douter, mais dont la démonstration rigoureuse ne laisse pas que de présenter des
difficultés:

„$c$ désignant un nombre premier quelconque et $p$ un nombre premier $4n+1$, tel que
$\Dleg{c}{p}=1$, on pourra toujours déterminer un nombre $\delta$, composé de facteurs simples tous
moindres que $c$ et tel que l'équation $t^2\pm c\delta u^2=p$, soit résoluble.“

Quoi qu'il en soit, on peut remarquer que le théorème que nous allons énoncer est rigoureusement
prouvé, par ce qui précède, pour toutes les valeurs%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{98}{IV}{78}\DHead{78}{\footnotesize RECHERCHES SUR LES DIVISEURS PREMIERS}}%
\Folio{L0098}{Volume I\enspace / \enspace IV}{contents-a}{\PrintNumber{L0098}{78}}%
de $b$, telles que la formule $t^2-bu^2$ n'ait que le seul diviseur quadratique $\pm(t^2-bu^2)$.
En jetant les yeux sur la première des tables ajoutées à la \emph{Théorie des Nombres}, on voit
que tous les nombres premiers $4n+3$, moindres que 136 (limite de la table) se trouvent dans ce
cas, en exceptant le seul nombre 79. Il serait facile, en suivant la marche que nous venons
d'indiquer, de prouver la vérité du théorème pour cette valeur ou pour toute autre valeur
particulière de $b$, quel que soit $p$; mais pour l'établir dans toute sa généralité, il faut
d'abord prouver, comme nous l'avons déjà dit, qu'on peut toujours satisfaire à la condition que
nous avons énoncée, il n'y a qu'un instant.

\begin{center}
\textls{Théorème I.}
\end{center}

„$b$ désignant un nombre premier $4n+3$, et $p$ un nombre premier $4n+1$ tel que $\Dleg{b}{p}=1$,
si l'on fait $p=\varphi^2+\psi^2$ (où $\psi$ est supposé pair) on aura cette règle pour décider si
$-b$ est ou n'est pas résidu biquadratique par rapport à $p$: Si $\varphi$ est divisible par $b$,
$-b$ sera ou ne sera pas résidu biquadratique, selon que $b$ est de la forme $8n+7$ ou de
celle-ci: $8n+3$. Si $\varphi$ n'est pas divisible par $b$, on cherchera un nombre $\chi$ tel
qu'on ait $\chi^2\equiv p\Dmod{b}$. Cela posé, $-b$ sera ou ne sera pas résidu biquadratique par
rapport à $p$, selon que l'on a $\Dleg{\chi(\chi+\psi)}{b}=1$ ou $\Dleg{\chi(\chi+\psi)}{b}=-1$.“

En faisant successivement $b=3$, $b=7$ etc., on obtiendra les théorèmes particuliers suivants qui
sont analogues au second des théorèmes de M. \textsc{Gauss} et que l'on doit regarder comme
rigoureusement prouvés par les considérations que nous avons exposées dans ce paragraphe et dans
le précédent.

„$p$ désignant un nombre premier $12n+1$, si l'on fait $p=\varphi^2+\psi^2$ (où $\psi$ est supposé
pair) l'un des nombres $\varphi$ et $\psi$ sera nécessairement divisible par 3. Cela posé, je dis
que $-3$ sera ou ne sera pas résidu biquadratique par rapport à $p$, selon que c'est $\psi$ ou
$\varphi$ qui est divisible par 3.“

„$p$ désignant un nombre premier de l'une de ces formes: $28n+1$, $28n+9$, $28n+25$, si l'on fait
$p=\varphi^2+\psi^2$, je dis que $-7$ sera résidu biquadratique par rapport à $p$, si l'un des
nombres $\varphi$ et $\psi$ est divisible par 7, et que $-7$ sera non-résidu biquadratique par
rapport à $p$, si ni l'un ni l'autre de ces nombres n'est divisible par 7.“

etc.%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{99}{IV}{79}\DHead{79}{\footnotesize D’UNE CLASSE DE FORMULES DU QUATRIÈME DEGRÉ.}}%
\Folio{L0099}{Volume I\enspace / \enspace IV}{contents-a}{\PrintNumber{L0099}{79}}%
\begin{center}
5.
\end{center}

Désignons par $a$ un nombre premier $4n+1$, et par $p$ un nombre premier également $4n+1$, et de
plus susceptible d'être mis sous la forme $t^2-au^2$. Nous pouvons donc faire $p=t^2-au^2$ où le
nombre $t$, comme il est facile de le voir, est nécessairement impair. On trouvera, comme dans le
paragraphe 3. que, si l'on désigne par $2^\nu$ la puissance la plus élevée de 2 qui divise $u$, on
a $\Dleg{u}{p}=\Dleg{2^\nu}{p}$, relation que l'on changera ensuite, comme à l'endroit cité, en
celle-ci: $\Dleg{u}{p}=(-1)^{\frac{p-1}{4}}$.

Décomposons actuellement le nombre impair $t$ en ses facteurs simples, en posant
$t=gg'g''\Ddots{3}\times hh'h''\Ddots{3}$, où les nombres premiers $g$, $g'$, $g''$, etc., $h$, $h'$,
$h''$, etc. sont tels que:
\begin{equation*}\tag*{($\varepsilon$)}
\left\{
\begin{array}{llll}
\Dleg{-a}{g}=1,& \Dleg{-a}{g'}=1,& \Dleg{-a}{g''}=1,& \text{etc.}\\[0.3em]
\Dleg{-a}{h}=-1,& \Dleg{-a}{h'}=-1,& \Dleg{-a}{h''}=-1,& \text{etc.}
\end{array}
\right.
\end{equation*}
L'équation $t^2-au^2=p$ donne immédiatement:
\[
\begin{array}{llll}
\Dleg{-ap}{g}=1,& \Dleg{-ap}{g'}=1,& \Dleg{-ap}{g''}=1,& \text{etc.}\\[0.3em]
\Dleg{-ap}{h}=1,& \Dleg{-ap}{h'}=1,& \Dleg{-ap}{h''}=1,& \text{etc.}
\end{array}
\]
Comparant ces relations aux précédentes il viendra:
\[
\begin{array}{llll}
\Dleg{p}{g}=1,& \Dleg{p}{g'}=1,& \Dleg{p}{g''}=1,& \text{etc.}\\[0.3em]
\Dleg{p}{h}=-1,& \Dleg{p}{h'}=-1,& \Dleg{p}{h''}=-1,& \text{etc.}
\end{array}
\]
L'application de la loi de réciprocité donnera ensuite, $p$ étant de la forme $4n+1$:
\[
\begin{array}{llll}
\Dleg{g}{p}=1,& \Dleg{g'}{p}=1,& \Dleg{g''}{p}=1,& \text{etc.}\\[0.3em]
\Dleg{h}{p}=-1,& \Dleg{h'}{p}=-1,& \Dleg{h''}{p}=-1,& \text{etc.}
\end{array}
\]
d'où l'on conclut en multipliant:
\[
\Dleg{gg'g''\Ddots{3}\times hh'h''\Ddots{3}}{p}=\Dleg{t}{p}=\pm1,
\]
le signe supérieur ou inférieur ayant lieu selon que les nombres premiers $h$,%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{100}{IV}{80}\DHead{80}{\footnotesize RECHERCHES SUR LES DIVISEURS PREMIERS}}%
\Folio{L0100}{Volume I\enspace / \enspace IV}{contents-a}{\PrintNumber{L0100}{80}}%
$h'$, $h''$, \Ddots{3} sont en nombre pair ou impair. On peut énoncer ce résultat d'une manière un
peu différente, en disant que $\Dleg{t}{p}$ est égal au produit des seconds membres des relations
$(\varepsilon)$.

On peut, dans les relations $(\varepsilon)$, changer partout $-a$ en $a$, pourvu qu'en même temps
on change le signe des seconds membres de celles de ces relations où il se trouve un nombre
premier $g$, $g'$, $g''$, \Ddots{3}, $h$, $h'$, $h''$, \Ddots{3} de la forme $4n+3$. On aura ainsi:
\begin{equation*}\tag*{($\zeta$)}
\left\{
\begin{array}{llll}
\Dleg{a}{g}=\pm1,& \Dleg{a}{g'}=\pm1,& \Dleg{a}{g''}=\pm1,& \text{etc.}\\[0.3em]
\Dleg{a}{h}=\pm1,& \Dleg{a}{h'}=\pm1,& \Dleg{a}{h''}=\pm1,& \text{etc.}
\end{array}
\right.
\end{equation*}

En comparant le second membre de chacune de ces relations avec le second membre de la relation
correspondante du tableau $(\varepsilon)$, on trouvera autant de changements de signe qu'il y a de
nombres premiers $4n+3$ parmi les nombres $g$, $g'$, $g''$, \Ddots{3}, $h$, $h'$, $h''$, \Ddots{3}.

Le nombre des changements sera donc pair, lorsque parmi les nombres $g$, $g'$, $g''$, \Ddots{3},
$h$, $h'$, $h''$, \Ddots{3} il s'en trouve un nombre pair de la forme $4n+3$. Dans ce cas qui aura
lieu toutes les fois que $t=gg'g''\Ddots{3}\times hh'h''\Ddots{3}$ est de la forme $4n+1$, le produit
des seconds membres des relations $(\zeta)$ sera donc le même que le produit des seconds membres
des relations $(\varepsilon)$.

D'un autre côté, on peut, en vertu de la loi de réciprocité, renverser les premiers membres des
relations $(\zeta)$, sans qu'il soit nécessaire de changer le signe d'aucun des seconds membres de
ces relations. Le produit de toutes les expressions renversées, c'est-à-dire
$\Dleg{gg'g''\Ddots{3}\times hh'h''\Ddots{3}}{a}$ ou $\Dleg{t}{a}$, est donc égal au produit des seconds
membres des relations $(\zeta)$ et par conséquent aussi, d'après ce qu'on a vu précédemment, égal
au produit des seconds membres des relations $(\varepsilon)$. Or, ayant prouvé plus haut que ce
dernier produit est égal à $\Dleg{t}{p}$, on a:
\[
\Dleg{t}{p}=\Dleg{t}{a}.
\]

Ce résultat est relatif au cas où $t$ est de la forme $4n+1$; si l'on examine d'une manière
semblable le cas de $t=4n+3$, on trouvera qu'on a alors:
\[
\Dleg{t}{p}=-\Dleg{t}{a}.
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{101}{IV}{81}\DHead{81}{\footnotesize D’UNE CLASSE DE FORMULES DU QUATRIÈME DEGRÉ.}\DSig{G. Lejeune Dirichlet’s Werke.}{11}}%
\Folio{L0101}{Volume I\enspace / \enspace IV}{contents-a}{\PrintNumber{L0101}{81}}%
Ces deux cas sont compris dans la formule suivante à laquelle nous
réunissons un résultat obtenu plus haut:
\begin{equation*}\tag*{($\eta$)}
\Dleg{t}{p}=(-1)^{\frac{t-1}{2}}\Dleg{t}{a},\quad
\Dleg{u}{p}=(-1)^{\frac{p-1}{4}}.
\end{equation*}

L'équation $t^2-au^2=p$ donne successivement:
\[
t^2\equiv au^2,\quad t^{\frac{p-1}{2}}\equiv a^{\frac{p-1}{4}}u^{\frac{p-1}{2}}\Dmod{p},
\]
d'où l'on voit que $a$ sera ou ne sera pas résidu biquadratique relativement à
$p$, selon que l'on a $\Dleg{t}{p}=\Dleg{u}{p}$ ou $\Dleg{t}{p}=-\Dleg{u}{p}$.
En mettant à la place de $\Dleg{t}{p}$ et $\Dleg{u}{p}$ les valeurs données par les
expressions $(\eta)$, on pourra remplacer les conditions précédentes par celles qui suivent:
\begin{equation*}
\begin{gathered}
\parbox{.81\linewidth}{$a$ sera ou ne sera pas résidu biquadratique par rapport à $p$, selon que l'on a:}\\[.4em]
\Dleg{t}{a}=(-1)^{\frac{t-1}{2}+\frac{p-1}{4}}\quad\text{ou}\quad
\Dleg{t}{a}=-(-1)^{\frac{t-1}{2}+\frac{p-1}{4}},
\end{gathered}
\tag*{($\theta$)}
\end{equation*}
résultat que nous ne nous arrêterons pas à démontrer.

Posons maintenant $p=\varphi^2+\psi^2$ (où $\psi$ est supposé pair) et égalons cette
valeur de $p$ à celle que nous avons considérée précédemment. Nous aurons
ainsi $p=t^2-au^2=\varphi^2+\psi^2$ d'où l'on conclut en transposant:
\[
t^2-\psi^2=(t+\psi)(t-\psi)=\varphi^2+au^2.
\]

Il y a maintenant deux cas à distinguer, selon que $\varphi$ est ou n'est pas
divisible par $a$. Commençons par celui où $\varphi$ n'est pas divisible par $a$. Soit
$m$ le plus grand commun diviseur de $\varphi$ et de $u$, qui sera nécessairement
impair et non divisible par $a$, et faisons $\varphi=m\varphi'$, $u=mu'$, valeurs dont la
substitution dans l'équation obtenue plus haut la change en celle-ci:
\[
(t+\psi)(t-\psi)=m^2(\varphi'^2+au'^2).
\]
Cette équation fait voir que $t+\psi$ est composé de deux facteurs dont l'un
divise $m^2$, l'autre $\varphi'^2+au'^2$, et qu'il en est de même de $t-\psi$. Si nous désignons
les facteurs de $t+\psi$ par $E$ et $K$ et ceux de $t-\psi$ par $F$ et $L$, nous aurons:
\[
\begin{aligned}
t+\psi&=EK, &t-\psi&=FL,\\
m^2&=EF, &\varphi'^2+au'^2&=KL.
\end{aligned}
\]
On s'assurera, comme dans le paragraphe 4, que les nombres $E$ et $F$ sont
premiers entre eux. Il suit de là et de l'équation $m^2=EF$ que chacun de
ces nombres est un carré, de sorte que:
\[
\Dleg{E}{a}=1,\quad\Dleg{F}{a}=1.
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{102}{IV}{82}\DHead{82}{\footnotesize RECHERCHES SUR LES DIVISEURS PREMIERS}}%
\Folio{L0102}{Volume I\enspace / \enspace IV}{contents-a}{\PrintNumber{L0102}{82}}%
La différence des nombres impairs $t+\psi$ et $t-\psi$ étant $2\psi$ et par
conséquent divisible par 4, on voit que ces deux nombres sont ou l'un et l'autre
de la forme $4n+1$, ou l'un et l'autre de la forme $4n+3$. Comme, d'un autre
côté, les nombres $E$ et $F$ sont l'un et l'autre de la forme $4n+1$ (ces nombres
étant des carrés impairs), il suit des équations $t+\psi=EK$, $t-\psi=FL$, que
les nombres $K$ et $L$ sont ou l'un et l'autre de la forme $4n+1$ ou l'un et l'autre
de la forme $4n+3$ et que le premier ou le second de ces cas a lieu, selon
que les nombres $t+\psi$ et $t-\psi$ sont l'un et l'autre de la forme $4n+1$, ou l'un
et l'autre de la forme $4n+3$. Distinguons maintenant deux cas, selon que $p$
est de la forme $8n+1$ ou de celle-ci: $8n+5$. On voit, par l'équation
$p^2=\varphi^2+\psi^2$, que, dans le premier cas, $\psi$ est divisible par 4, d'où il suit que
$t+\psi$ et $t-\psi$ sont alors l'un et l'autre de la forme $4n+1$ ou l'un et l'autre
de la forme $4n+3$, selon que $t$ est de la forme $4n+1$, ou de celle-ci: $4n+3$.
Le contraire a lieu dans le cas de $p=8n+5$ et les résultats relatifs à ces
deux cas peuvent être compris dans cet énoncé:

Les nombres $t+\psi$ et $t-\psi$, et par conséquent aussi les nombres $K$ et
$L$, sont l'un et l'autre de la forme $4n+1$ ou de celle-ci: $4n+3$, selon que
$(-1)^{\frac{p-1}{4}+\frac{t-1}{2}}$ est égal à 1 ou à $-1$.

Il résulte de l'équation $\varphi'^2+au'^2=KL$ que les nombres $K$ et $L$ sont
diviseurs de la formule $\varphi'^2+au'^2$ (où $\varphi'$ et $au'$ sont premiers entre eux et où
$a$ désigne un nombre premier $4n+1$). Or, on sait que, si $R$ désigne un
diviseur impair d'une telle formule, on a:
\[
\Dleg{R}{a}=1,\quad\text{ou}\quad\Dleg{R}{a}=-1,
\]
selon que $R$ est de la forme $4n+1$ ou de la forme $4n+3$. (\emph{Théorie des
Nombres}, no. 196.)

Appliquant ce théorème aux nombres $K$ et $L$, il viendra:
\[
\Dleg{K}{a}=\Dleg{L}{a}=(-1)^{\frac{p-1}{4}+\frac{t-1}{2}},
\]
d'où l'on conclura ensuite, en multipliant par les expressions $\Dleg{E}{a}=1$,
$\Dleg{F}{a}=1$, trouvées plus haut:
\[
\Dleg{t+\psi}{a}=\Dleg{t-\psi}{a}=(-1)^{\frac{p-1}{4}+\frac{t-1}{2}},
\]
ou, ce qui revient au même, $a$ étant un nombre premier $4n+1$:
\[
\Dleg{\psi+t}{a}=\Dleg{\psi-t}{a}=(-1)^{\frac{p-1}{4}+\frac{t-1}{2}}.
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{103}{IV}{83}\DHead{83}{\footnotesize D’UNE CLASSE DE FORMULES DU QUATRIÈME DEGRÉ.}\DSig{}{11\textsuperscript{*}}}%
\Folio{L0103}{Volume I\enspace / \enspace IV}{contents-a}{\PrintNumber{L0103}{83}}%
\noindent Si l'on compare ce qui vient d'être prouvé au résultat $(\theta)$, obtenu plus haut,
on verra que $a$ est ou n'est pas résidu biquadratique relativement à $p$, selon
que l'on a:
\[
\Dleg{\psi+t}{a}=\Dleg{\psi-t}{a}=\Dleg{t}{a},
\]
ou:
\[
\Dleg{\psi+t}{a}=\Dleg{\psi-t}{a}=-\Dleg{t}{a}.
\]
L'équation $p=t^2-au^2$ fait voir que, si l'on désigne par $\chi$ l'une quelconque
des deux racines de la congruence $\chi^2\equiv p\Dmod{a}$, on a $t\equiv\chi$ ou $t\equiv-\chi\Dmod{a}$. Il suit de là, $a$ étant de la forme $4n+1$, $\Dleg{t}{a}=\Dleg{\chi}{a}$.
D'un autre côté, comme en vertu de ce qui précède $\Dleg{\psi+t}{a}=\Dleg{\psi-t}{a}$, on voit qu'on
a toujours:
\[
\Dleg{\psi+\chi}{a}=\Dleg{\psi+t}{a}=\Dleg{\psi-t}{a}.
\]
On conclut de là, en ayant égard à ce qui a été dit il n'y a qu'un instant,
que le nombre $a$ sera résidu biquadratique par rapport à $p$, lorsqu'on a
$\Dleg{\chi+\psi}{a}=\Dleg{\chi}{a}$ ou, ce qui est la même chose, lorsque
$\Dleg{\chi(\chi+\psi)}{a}=1$, et que
$a$ sera non-résidu biquadratique relativement à $p$, lorsqu'on a $\Dleg{\chi+\psi}{a}=-\Dleg{\chi}{a}$,
ou, ce qui revient au même, lorsque $\Dleg{\chi(\chi+\psi)}{a}=-1$.

Ce résultat est relatif au cas où $\varphi$ n'est pas divisible par $a$. Reste à
examiner le cas de $\varphi$ divisible par $a$. En traitant ce cas d'une manière
semblable, on trouve que, lorsqu'il a lieu, l'un des nombres $t+\psi$, $t-\psi$ (nous le
désignerons par $t\pm\psi$) est divisible par $a$ et que, comme dans le premier cas,
l'autre $t\mp\psi$ est tel que:
\[
\Dleg{t\mp\psi}{a}=(-1)^{\frac{p-1}{4}+\frac{t-1}{2}},
\]
ou, ce qui revient au même, en ajoutant à $t\mp\psi$ le nombre $t\pm\psi$, multiple de $a$:
\[
\Dleg{2t}{a}=(-1)^{\frac{p-1}{4}+\frac{t-1}{2}}.
\]

En comparant ceci à ce qui a été prouvé plus haut $(\theta)$, on trouvera
que, dans le cas de $\varphi$ divisible par $a$, $a$ est ou n'est pas résidu biquadratique
relativement à $p$, selon que l'on a $\Dleg{2}{a}=1$, ou $\Dleg{2}{a}=-1$, ou, ce qui est la%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{104}{IV}{84}\DHead{84}{\footnotesize RECHERCHES SUR LES DIVISEURS PREMIERS}}%
\Folio{L0104}{Volume I\enspace / \enspace IV}{contents-a}{\PrintNumber{L0104}{84}}%
même chose, d'après un théorème connu, selon que $a$ est de la forme $8n+1$
ou de la forme $8n+5$.

Il en est des résultats que nous venons d'obtenir comme de ceux que
nous avons établis dans le paragraphe 4; ils ont encore lieu quand même $p$
ne pourrait être mis sous la forme $t^2-au^2$, et supposent uniquement que les
nombres premiers $a=4n+1$, et $p=4n+1$, soient tels que $\Dleg{a}{p}=1$. Pour
les démontrer dans cette extension, il suffira de suivre la marche qui a été
indiquée vers la fin du paragraphe 4, et de s'appuyer sur la proposition
auxiliaire, dont il y est question et à l'énoncé de laquelle on a donné la généralité
nécessaire pour qu'elle puisse servir de base, en même temps, à la
démonstration du théorème général à la fin du paragraphe 4 et à celle du théorème que
nous allons énoncer. Ces deux théorèmes n'en forment proprement qu'un, et
en procédant, comme on l'a dit à l'endroit cité, c'est-à-dire en appliquant à
l'équation $t^2\pm Mu^2=p$, où $M$ désigne le produit d'un nombre quelconque de
nombres premiers différents, des considérations analogues à celles qu'on a
employées dans ce paragraphe et dans les précédents, on démontrera
simultanément ces deux théorèmes, ou plutôt on arrivera à un théorème dans l'énoncé
duquel ils se trouvent réunis.

\begin{center}
\textls{Théorème II.}
\end{center}

„$a$ désignant un nombre premier $4n+1$, et $p$ un autre nombre premier
$4n+1$, tel que $\Dleg{a}{p}=1$, si l'on fait $p=\varphi^2+\psi^2$ (où $\psi$ est supposé pair), on
pourra décider de la manière suivante, si $a$ est ou n'est pas résidu
biquadratique par rapport à $p$. Si $\varphi$ est divisible par $a$, $a$ sera ou ne sera pas résidu
biquadratique relativement à $p$, selon que $a$ est de la forme $8n+1$ ou de
celle-ci: $8n+5$. Si $\varphi$ n'est pas divisible par $a$, on cherchera un nombre $\chi$ tel
qu'on ait $\chi^2\equiv p\Dmod{a}$. Cela posé, $a$ sera ou ne sera pas résidu
biquadratique par rapport à $p$, selon que l'on a $\Dleg{\chi(\chi+\psi)}{a}=1$ ou
$\Dleg{\chi(\chi+\psi)}{a}=-1$.“

En faisant successivement $a=5$, $a=13$, on aura les théorèmes
particuliers suivants qu'on doit regarder comme rigoureusement prouvés par ce qui
précède, la formule $t^2-au^2$ n'ayant, pour ces valeurs de $a$, d'autre diviseur
quadratique que celui-ci: $t^2-au^2$, ou en d'autres termes, tout diviseur de $t^2-au^2$
étant lui-même de la forme $t^2-au^2$.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{105}{IV}{85}\DHead{85}{\footnotesize D’UNE CLASSE DE FORMULES DU QUATRIÈME DEGRÉ.}}%
\Folio{L0105}{Volume I\enspace / \enspace IV}{contents-a}{\PrintNumber{L0105}{85}}%
„$p$ désignant un nombre premier de l'une des formes $20n+1$, $20n+9$,
si l'on fait $p=\varphi^2+\psi^2$ (où $\psi$ est supposé pair) on s'assure facilement que l'un
des nombres $\varphi$, $\psi$ est multiple de 5. Cela posé, je dis que 5 sera ou ne sera
pas résidu biquadratique relativement à $p$, selon que c'est $\psi$ ou $\varphi$ qui est
divisible par 5.“

etc.

En indiquant plus haut une méthode qui pourrait servir à établir dans
toute leur généralité les théorèmes I et II, nous avons dit qu'en suivant cette
méthode on se trouvait dans la nécessité de s'appuyer sur une proposition
subsidiaire qu'il paraît assez difficile de démontrer en toute rigueur. En
réfléchissant à cet inconvénient, j'ai reconnu qu'il était très facile d'y remédier en
modifiant un peu la marche tracée plus haut. Cette modification est
extrêmement légère et consiste en ce qu'au lieu de considérer les équations $t^2-bu^2=p$,
$t^2-au^2=p$, qui peuvent n'être pas possibles quoiqu'on ait $\Dleg{b}{p}=1$, $\Dleg{a}{p}=1$,
il faut appliquer des considérations du genre des précédentes aux équations plus
générales $t^2-bu^2=ps^2$, $t^2-au^2=ps^2$ (on remplace avec avantage la dernière
par celle-ci: $t^2+au^2=ps$, qui peut être traitée plus simplement), auxquelles
on peut toujours satisfaire, lorsque les conditions $\Dleg{b}{p}=1$, $\Dleg{a}{p}=1$ ont lieu,
comme il résulte du beau théorème que M. \textsc{Legendre} a donné pour juger de
la possibilité ou de l'impossibilité de l'équation $\alpha x^2+\beta y^2=\gamma z^2$ (\emph{Théorie des
Nombres}, no. 27).

La démonstration ainsi modifiée, outre qu'elle est entièrement rigoureuse,
a encore l'avantage d'une plus grande simplicité, comme tout lecteur qui a bien
saisi l'esprit des considérations précédentes pourra en juger, en développant
cette démonstration d'après l'indication qu'on vient d'en donner.
\DRule

\par\Needspace{9\baselineskip}%
\begin{center}
\textls{Addition au mémoire précédent.}
\end{center}

\DRule[.10\linewidth]

Quoique l'indication que nous avons donnée à la fin du mémoire
précédent sur la marche à suivre pour établir d'une manière entièrement
rigoureuse les théorèmes I et II de notre mémoire, puisse suffire à tout lecteur
familiarisé avec l'analyse indéterminée, nous croyons ne pas faire une chose
inutile, en développant avec détail, dans cette addition, les démonstrations des
théorèmes dont il s'agit, ces démonstrations étant susceptibles d'être beaucoup%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{106}{IV}{86}\DHead{86}{\footnotesize RECHERCHES SUR LES DIVISEURS PREMIERS}}%
\Folio{L0106}{Volume I\enspace / \enspace IV}{contents-a}{\PrintNumber{L0106}{86}}%
simplifiées au moyen de quelques considérations qui peuvent ne pas se
présenter de suite à l'esprit. Nous commençons par la démonstration du premier
des théorèmes cités.

Désignons par $p$ un nombre premier $4n+1$, par $b$ un nombre premier
$4n+3$, tel que $\Dleg{b}{p}=1$, et considérons l'équation:
\begin{equation*}\tag*{($\alpha'$)}
t^2-bu^2=ps^2.
\end{equation*}
D'après le théorème déjà cité (\emph{Théorie des Nombres}, no. 27), les conditions
nécessaires pour que cette équation soit possible sont celles-ci: $\Dleg{b}{p}=1$ et
$\Dleg{p}{b}=1$. Or, de ces conditions la première a lieu par hypothèse et quant
à la seconde, il suit du théorème connu sous le nom de loi de réciprocité,
qu'elle a toujours lieu lorsque la première est satisfaite. L'équation est donc
résoluble. Il est évident qu'on peut supposer que les nombres $t$, $u$, $s$, qui y
satisfont, sont premiers entre eux, comparés deux à deux. L'équation étant
dans cet état, ces trois nombres seront l'un pair, les deux autres impairs, et
on s'assure facilement que $s$ ne saurait être pair. Le nombre $s$ étant impair,
les nombres $t$, $u$ seront l'un pair, l'autre impair et il y aurait deux cas à
examiner selon que $t$ est pair ou impair. Mais quoique ces deux cas soient
susceptibles d'être traités par la même analyse, il est plus simple de n'en
considérer qu'un seul, celui de $t$ impair par exemple, et de montrer que l'autre
peut y être facilement ramené. Faisons donc voir qu'il est toujours permis de
supposer $t$ impair dans l'équation $t^2-bu^2=ps^2$. Si $t$ était pair dans
l'équation $(\alpha')$, on déduirait des nombres $t$, $u$, par le moyen indiqué dans la note
relative au commencement du paragraphe 3 du mémoire précédent, d'autres
nombres $t'$ (impair), $u'$ (pair) tels que $t'^2-bu'^2=ps^2$. Nous pourrons donc
considérer $t$ comme impair dans tout ce qui va suivre.

Décomposons les nombres $t$ et $u$ en leurs facteurs simples, en faisant:
\[
t=ll'l''\Ddots{3},\quad u=2^\nu kk'k''\Ddots{3},
\]
$l$, $l'$, $l''$, $\Ddots{3}$ et $k$, $k'$, $k''$, $\Ddots{3}$ désignant des nombres premiers impairs. La seule
inspection de l'équation $(\alpha')$ donne:
\[
\Dleg{p}{k}=1,\quad\Dleg{p}{k'}=1,\quad\Dleg{p}{k''}=1,\quad\Ddots{3}.
\]
On aura ensuite, en appliquant la loi de réciprocité, $p$ étant un nombre
premier $4n+1$:
\[
\Dleg{k}{p}=1,\quad\Dleg{k'}{p}=1,\quad\Dleg{k''}{p}=1,\quad\Ddots{3}.
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{107}{IV}{87}\DHead{87}{\footnotesize D’UNE CLASSE DE FORMULES DU QUATRIÈME DEGRÉ.}}%
\Folio{L0107}{Volume I\enspace / \enspace IV}{contents-a}{\PrintNumber{L0107}{87}}%
\noindent Faisant le produit de toutes ces expressions et de la formule identique
$\Dleg{2^\nu}{p}=\Dleg{2^\nu}{p}$, il viendra:
\[
\Dleg{2^\nu kk'k''\Ddots{3}}{p}=\Dleg{u}{p}=\Dleg{2^\nu}{p}.
\]
Le nombre $p$ est de l'une des deux formes $8n+1$, $8n+5$. Si $p$ est de la
première forme, on a, en vertu d'un théorème connu, $\Dleg{2}{p}=1$, et par conséquent
 aussi $\Dleg{2^\nu}{p}=1$. Donc $\Dleg{u}{p}=1$. Si $p$ est de la forme $8n+5$, le
nombre $u$ sera impairement pair, de sorte que $\nu=1$, et comme on a, d'un
autre côté, pour les nombres premiers $p=8n+5$, $\Dleg{2}{p}=-1$, il viendra
$\Dleg{u}{p}=-1$. Les deux cas dont il vient d'être question sont compris dans
la formule:
\begin{equation*}\tag*{($\beta'$)}
\Dleg{u}{p}=(-1)^{\frac{p-1}{4}}.
\end{equation*}
Reprenons l'équation $(\alpha')$ de laquelle nous tirons immédiatement:
\[
\Dleg{-b}{l}=\Dleg{p}{l},\quad\Dleg{-b}{l'}=\Dleg{p}{l'},\quad
\Dleg{-b}{l''}=\Dleg{p}{l''},\quad\Ddots{3}.
\]
Comme $p$ est un nombre premier $4n+1$, et $b$ un nombre premier $4n+3$, on
trouvera en appliquant la loi de réciprocité:
\[
\Dleg{l}{b}=\Dleg{l}{p},\quad\Dleg{l'}{b}=\Dleg{l'}{p},\quad
\Dleg{l''}{b}=\Dleg{l''}{p},\quad\Ddots{3}.
\]
La multiplication donnera ensuite:
\[
\Dleg{ll'l''\Ddots{3}}{b}=\Dleg{ll'l''\Ddots{3}}{p},
\]
ou, ce qui revient au même:
\begin{equation*}\tag*{($\gamma'$)}
\Dleg{t}{b}=\Dleg{t}{p}.
\end{equation*}
En mettant l'équation $(\alpha')$ sous la forme d'une congruence, on aura:
\[
t^2\equiv bu^2\Dmod{p}.
\]
On conclut de là, en élevant les deux membres à la puissance $\dfrac{p-1}{4}$:
\[
t^{\frac{p-1}{2}}\equiv b^{\frac{p-1}{4}}u^{\frac{p-1}{2}}\Dmod{p},
\]
ou, ce qui revient au même, en remplaçant $u^{\frac{p-1}{2}}$ par sa valeur $(-1)^{\frac{p-1}{4}}$ donnée
par la formule $(\beta')$:
\[
t^{\frac{p-1}{2}}\equiv(-b)^{\frac{p-1}{4}}\Dmod{p}.
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{108}{IV}{88}\DHead{88}{\footnotesize RECHERCHES SUR LES DIVISEURS PREMIERS}}%
\Folio{L0108}{Volume I\enspace / \enspace IV}{contents-a}{\PrintNumber{L0108}{88}}%
\noindent Cette dernière congruence fait voir que $-b$ est ou n'est pas résidu biquadratique
relativement à $p$, selon que l'on a $\Dleg{t}{p}=1$, ou $\Dleg{t}{p}=-1$. Si l'on compare
ce résultat à la formule $(\gamma')$, on obtiendra cet énoncé:
\begin{equation*}\tag*{($\delta'$)}
\begin{minipage}{.79\linewidth}
$-b$ est ou n'est pas résidu biquadratique par rapport à $p$, selon
que l'on a $\Dleg{t}{b}=1$ ou $\Dleg{t}{b}=-1$.
\end{minipage}
\end{equation*}

Décomposons actuellement le nombre premier $p$ en deux carrés, en posant
$p=\varphi^2+\psi^2$ (où $\psi$ est supposé pair) et mettons cette valeur de $p$ dans
l'équation $(\alpha')$. Il viendra ainsi:
\[
t^2-bu^2=s^2\varphi^2+s^2\psi^2,
\]
et l'on aura ensuite en transposant:
\[
t^2-\psi^2s^2=(t+\psi s)(t-\psi s)=s^2\varphi^2+bu^2.
\]

Les nombres $s$, $t$, $u$ étant deux à deux premiers entre eux, on voit
par l'équation $(\alpha')$ que $s$ ne saurait être divisible par $b$. Nous distinguerons
maintenant deux cas selon que $\varphi$ est ou n'est pas divisible par $b$, et nous
examinerons d'abord le dernier de ces deux cas. Si nous désignons par
$m$ le plus grand diviseur commun de $\varphi$ et $u$, $m$ sera impair et non-divisible
par $b$ comme $\varphi$. Posons $\varphi=m\varphi'$, $u=mu'$ et substituons ces valeurs dans
la dernière équation. Il viendra ainsi:
\[
(t+\psi s)(t-\psi s)=m^2(s^2\varphi'^2+bu'^2).
\]
Comme $s\varphi'$ et $bu'$ sont premiers entre eux, d'après ce qui précède, il suit
d'un théorème connu, conséquence très simple de la loi de réciprocité (\emph{Théorie
des Nombres} no. 197), que tout diviseur $R$ du facteur binôme du second membre
qui est évidemment impair, est tel que $\Dleg{R}{b}=1$.

La dernière équation fait voir que chacun des nombres $t+\psi s$, $t-\psi s$
est composé de deux facteurs, l'un diviseur de $m^2$, l'autre diviseur de $s^2\varphi'^2+bu'^2$.
Si nous désignons ces 4 facteurs par $E$, $F$, $K$ et $L$, nous aurons les équations:
\[
\begin{array}{ll}
t+\psi s=EK,&m^2=EF,\\
t-\psi s=FL,&\varphi^2s'^2+bu'^2=KL.
\end{array}
\]

Il est facile de s'assurer que les nombres $E$ et $F$, qui sont impairs l'un
et l'autre, comme diviseurs de $m^2$, sont premiers entre eux. En effet, si ces
nombres étaient divisibles l'un et l'autre par un même nombre premier $\delta$, $\delta$
diviserait chacun des nombres $t+\psi s$, $t-\psi s$ et par conséquent aussi leur demi-somme
et leur demi-différence, c'est-à-dire les nombres $t$ et $\psi s$. D'un autre%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{109}{IV}{89}\DHead{89}{\footnotesize D’UNE CLASSE DE FORMULES DU QUATRIÈME DEGRÉ.}\DSig{G. Lejeune Dirichlet’s Werke.}{12}}%
\Folio{L0109}{Volume I\enspace / \enspace IV}{contents-a}{\PrintNumber{L0109}{89}}%
côté, comme $\delta$ divise $m^2$, il divisera aussi le nombre $\varphi$, $\varphi$ étant égal à $m\varphi'$;
il suit de là et de ce que $\varphi^2+\psi^2$ est égal au nombre premier $p$, que $\psi$ n'est
pas divisible par $b$. Il faudrait donc, d'après ce qui précède, que $\delta$ fût diviseur
commun de $t$ et $s$, ce qui est impossible, ces nombres étant premiers entre
eux. Donc les nombres $E$ et $F$ sont premiers entre eux, et comme leur produit
est un carré, chacun d'eux sera pareillement un carré. On a donc:
\[
\Dleg{E}{b}=1,\quad\Dleg{F}{b}=1.
\]
On a aussi:
\[
\Dleg{K}{b}=1,\quad\Dleg{L}{b}=1,
\]
$K$ et $L$ étant des diviseurs de $s^2\varphi'^2+bu'^2$. On conclut de là, en multipliant:
\[
\Dleg{EK}{b}=1,\quad\Dleg{FL}{b}=1,
\]
ou, ce qui est la même chose:
\[
\Dleg{t+\psi s}{b}=1,\quad\Dleg{t-\psi s}{b}=1.
\]
Si l'on fait attention que $b$ est un nombre premier $4n+3$, on pourra présenter
de cette autre manière la dernière de ces relations:
\[
\Dleg{\psi s-t}{b}=-1.
\]
Cela étant, on voit qu'on peut les comprendre l'une et l'autre dans cette formule:
\begin{equation*}\tag*{($\varepsilon'$)}
\Dleg{\psi s\pm t}{b}=\pm1,
\end{equation*}
où les signes sont à volonté, mais les mêmes dans les deux membres.

Comme on a $\Dleg{p}{b}=1$, la congruence $\chi^2\equiv p\Dmod{b}$ est possible et
a, comme l'on sait, deux racines entre les limites $-\frac12b$ et $\frac12b$. Désignons par
$\chi$ l'une de ces racines prise au hasard. L'équation $(\alpha')$ donne cette congruence:
$t^2\equiv ps^2\Dmod{b}$. Si l'on compare celle-ci à la précédente, on aura $t^2\equiv\chi^2s^2\Dmod{b}$. On conclut de là $\pm t\equiv\chi s\Dmod{b}$, le signe étant tantôt positif,
tantôt négatif et dépendant du choix que l'on aura fait entre les deux racines
de la congruence $\chi^2\equiv p\Dmod{b}$. Les signes étant à volonté dans la formule
$(\varepsilon')$, on peut supposer qu'ils y sont les mêmes que dans celle-ci: $\pm t\equiv\chi s\Dmod{b}$. Remplaçant $\pm t$ par le nombre $\chi s$ qui ne diffère de $\pm t$ que par un
multiple de $b$, il viendra:
\[
\Dleg{\psi s+\chi s}{b}=\pm1.
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{110}{IV}{90}\DHead{90}{\footnotesize RECHERCHES SUR LES DIVISEURS PREMIERS}}%
\Folio{L0110}{Volume I\enspace / \enspace IV}{contents-a}{\PrintNumber{L0110}{90}}%
\noindent D'un autre côté, si l'on se rappelle que $b$ est de la forme $4n+3$, on tirera
de la formule $\pm t\equiv\chi s\Dmod{b}$: $\pm\Dleg{t}{b}=\Dleg{\chi s}{b}$. Si l'on multiplie cette égalité
par la précédente, on aura, les signes étant les mêmes dans ces deux
formules:
\[
\Dleg{\chi(\chi+\psi)}{b}\Dleg{s^2}{b}=\Dleg{t}{b}
\]
ou, ce qui revient au même:
\[
\Dleg{\chi(\chi+\psi)}{b}=\Dleg{t}{b}.
\]
Si l'on compare cette formule avec ce qui a été prouvé plus haut $(\delta')$, on obtiendra
ce résultat:
\begin{equation*}\tag*{($\zeta'$)}
\begin{minipage}{.79\linewidth}
$-b$ est ou n'est pas résidu biquadratique par rapport à $p$,\par
selon que l'on a $\Dleg{\chi(\chi+\psi)}{b}=1$ ou $\Dleg{\chi(\chi+\psi)}{b}=-1$.
\end{minipage}
\end{equation*}
Cette proposition est relative au cas où $\varphi$ n'est pas divisible par $b$. Examinons
maintenant le cas de $\varphi$ divisible par $b$. Soient $b^{1+k}$ et $b^h$ respectivement
les puissances les plus élevées de $b$ qui divisent $\varphi$ et $u$ ($k$ et $h$ pouvant être
nuls), soit de plus $m$ le plus grand commun diviseur de $\dfrac{\varphi}{b^{1+k}}$ et $\dfrac{u}{b^h}$. Si nous
faisons $\varphi=b^{1+k}m\varphi'$, $u=b^hmu'$, les nombres $\varphi'$ et $u'$, dont le premier est
impair, le second pair, seront premiers entre eux, et non-divisibles par $b$, et $m$
sera impair et non-divisible par $b$. La substitution des valeurs précédentes
donne cette équation:
\[
(t+\psi s)(t-\psi s)=m^2[b^{2k+2}(s\varphi')^2+b^{2h+1}u'^2].
\]
Il faut maintenant distinguer deux cas selon que l'on a $k\geqq h$ ou $k<h$.
Dans le premier, le facteur binôme du second membre peut être mis sous cette
forme:
\[
b^{2h+1}[u'^2+b(b^{k-h}s\varphi')^2],
\]
où il faut remarquer que les nombres $u'$ et $b^{k-h}s\varphi'$ sont premiers entre eux.
Dans le cas de $k<h$, on mettra le facteur binôme sous la forme suivante:
\[
b^{2k+2}[(s\varphi')^2+b(b^{h-k-1}u')^2],
\]
où les nombres $s\varphi'$ et $b^{h-k-1}u'$ sont premiers entre eux. On voit donc que le
facteur binôme est toujours le produit d'une puissance de $b$ et d'une expression
impaire telle que $g^2+bh^2$, dans laquelle $g$ et $bh$ sont premiers entre eux. Désignant
par $b^r$ la puissance de $b$ dont il s'agit, on pourra donc écrire la%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{111}{IV}{91}\DHead{91}{\footnotesize D’UNE CLASSE DE FORMULES DU QUATRIÈME DEGRÉ.}\DSig{}{12\textsuperscript{*}}}%
\Folio{L0111}{Volume I\enspace / \enspace IV}{contents-a}{\PrintNumber{L0111}{91}}%
dernière équation de cette manière:
\[
(t+\psi s)(t-\psi s)=m^2b^r(g^2+bh^2).
\]
Les nombres $t+\psi s$, $t-\psi s$ ne sauraient être divisibles l'un et l'autre par $b$,
puisqu'alors leur demi-somme qui est $t$, le serait aussi, ce qu'on a vu plus haut
être impossible. Si l'on désigne par $t\pm\psi s$ celui de ces deux nombres qui est
divisible par $b$, on aura $t\pm\psi s\equiv0\Dmod{b}$ et je dis que l'autre $t\mp\psi s$ est tel
que $\Dleg{t\mp\psi s}{b}=1$. En effet $t\mp\psi s$ est composé de deux facteurs $E$ et $K$ dont
le premier $E$ divise $m^2$, le second $g^2+bh^2$.

Or, on s'assure, comme dans le cas de $\varphi$ non-divisible par $b$, que $E$
est un carré, de sorte qu'on a $\Dleg{E}{b}=1$. On a aussi $\Dleg{K}{b}=1$, $K$ étant diviseur
de $g^2+bh^2$. On conclut de là en multipliant:
\[
\Dleg{EK}{b}=\Dleg{t\mp\psi s}{b}=1.
\]
Il est permis d'augmenter $t\mp\psi s$ dans cette formule d'un multiple quelconque
de $b$. Ajoutant le nombre $t\pm\psi s$ qu'on a vu être un tel multiple, il viendra
$\Dleg{2t}{b}=1$ ou, ce qui revient au même: $\Dleg{t}{b}=\Dleg{2}{b}$, résultat dont la comparaison
avec un théorème connu fait voir que dans le cas de $\varphi$ divisible par $b$,
on a $\Dleg{t}{b}=1$ ou $\Dleg{t}{b}=-1$, selon que $b$ est de la forme $8n+7$ ou de
celle-ci: $8n+3$. Si l'on combine ceci avec le résultat obtenu plus haut $(\delta')$,
on trouve que, lorsque $\varphi$ est multiple de $b$:

\begin{quote}
$-b$ est ou n'est pas résidu biquadratique par rapport à $p$, selon que $b$
est de la forme $8n+7$ ou de celle-ci: $8n+3$.
\end{quote}

En réunissant ce dernier résultat à celui auquel nous sommes parvenu
plus haut $(\zeta')$, on aura le théorème I énoncé à la fin du paragraphe 4 du mémoire
précédent, théorème qui se trouve ainsi établi d'une manière très simple
et entièrement rigoureuse.

Occupons-nous maintenant de la démonstration du théorème II. Désignons,
comme dans tout ce qui précède, par $a$ un nombre premier $4n+1$ et
par $p$ un autre nombre premier également de la forme $4n+1$ et tel que
$\Dleg{a}{p}=1$. On conclut de là, en appliquant la loi de réciprocité, qu'on a aussi
$\Dleg{p}{a}=1$. Ces conditions ayant lieu, il suit du théorème déjà cité plusieurs%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{112}{IV}{92}\DHead{92}{\footnotesize RECHERCHES SUR LES DIVISEURS PREMIERS}}%
\Folio{L0112}{Volume I\enspace / \enspace IV}{contents-a}{\PrintNumber{L0112}{92}}%
fois, que l'équation:
\begin{equation*}\tag*{($\eta'$)}
t^2+au^2=ps^2,
\end{equation*}
peut être résolue. Si l'on suppose que les nombres $t$, $u$, $s$, comparés deux à
deux, n'ont pas de diviseur commun, $s$ sera impair et les deux autres seront l'un
pair, l'autre impair, comme il est très facile de le voir. Il est évident en outre
que, si l'équation est dans cet état, $u$ n'est pas divisible par $p$, $s$ ne l'est pas
par $a$, et $t$ n'est divisible ni par $a$ ni par $p$.

Décomposons les nombres $t$ et $u$ en leurs facteurs simples, en faisant
$u=2^\nu kk'k''\Ddots{3}$, $t=2^\mu ll'l''\Ddots{3}$, $k$, $k'$, $k''\Ddots{3}$ et $l$, $l'$, $l''\Ddots{3}$ désignant des nombres
premiers impairs, et l'un des nombres $\mu$, $\nu$ étant égal à zéro.

L'équation $(\eta')$ donne d'abord:
\[
\Dleg{p}{k}=1,\quad\Dleg{p}{k'}=1,\quad\Dleg{p}{k''}=1,\quad\Ddots{3}
\]
d'où l'on conclut ensuite en appliquant la loi de réciprocité:
\[
\Dleg{k}{p}=1,\quad\Dleg{k'}{p}=1,\quad\Dleg{k''}{p}=1,\quad\Ddots{3}.
\]
Faisant le produit des équations précédentes et de l'équation identique $\Dleg{2^\nu}{p}=\Dleg{2^\nu}{p}$,
il viendra:
\[
\Dleg{2^\nu kk'k''\Ddots{3}}{p}=\Dleg{u}{p}=\Dleg{2^\nu}{p}.
\]
Il résulte encore de l'équation $(\eta')$, qu'on a:
\[
\Dleg{a}{l}=\Dleg{p}{l},\quad\Dleg{a}{l'}=\Dleg{p}{l'},\quad
\Dleg{a}{l''}=\Dleg{p}{l''},\quad\Ddots{3}.
\]
Comme les nombres premiers $a$ et $p$ sont l'un et l'autre de la forme $4n+1$,
on conclut de là, en vertu de la loi de réciprocité:
\[
\Dleg{l}{a}=\Dleg{l}{p},\quad\Dleg{l'}{a}=\Dleg{l'}{p},\quad
\Dleg{l''}{a}=\Dleg{l''}{p},\quad\Ddots{3}.
\]
Multipliant entre elles toutes ces relations, il viendra l'équation:
\[
\Dleg{ll'l''\Ddots{3}}{a}=\Dleg{ll'l''\Ddots{3}}{p},
\]
qui, si l'on multiplie ses deux membres par $\Dleg{2^\mu}{a}\Dleg{2^\mu}{p}$, se change en celle-ci:
\[
\Dleg{t}{a}\Dleg{2^\mu}{p}=\Dleg{t}{p}\Dleg{2^\mu}{a}.
\]

Distinguons actuellement deux cas, selon que $u$ est pair ou impair. Si%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{113}{IV}{93}\DHead{93}{\footnotesize D’UNE CLASSE DE FORMULES DU QUATRIÈME DEGRÉ.}}%
\Folio{L0113}{Volume I\enspace / \enspace IV}{contents-a}{\PrintNumber{L0113}{93}}%
$u$ est pair, $t$ est impair; on a donc alors $\mu=0$, et la dernière égalité se réduit
à celle-ci:
\[
\Dleg{t}{a}=\Dleg{t}{p}.
\]
Quant à la relation $\Dleg{u}{p}=\Dleg{2^\nu}{p}$, il est facile de voir qu'elle équivaut, dans
ce cas, à celle-ci:
\[
\Dleg{u}{p}=(-1)^{\frac{p-1}{4}}.
\]
Pour s'en convaincre, il suffit de remarquer que, si $p$ est de la forme $8n+1$,
on a $\Dleg{2}{p}=1$, et par conséquent aussi $\Dleg{2^\nu}{p}=1$, et que, si $p$ a la forme
$8n+5$, $\nu$ est égal à l'unité et qu'on a pour tout nombre premier $p=8n+5$,
$\Dleg{2}{p}=-1$.

Passons à l'autre cas qui est celui de $t$ pair et $u$ impair. On a alors
$\nu=0$, ce qui réduit l'équation $\Dleg{u}{p}=\Dleg{2^\nu}{p}$ à $\Dleg{u}{p}=1$.

Si les nombres $p$ et $a$ sont l'un et l'autre de la forme $8n+1$, ou l'un
et l'autre de la forme $8n+5$, on a $\Dleg{2}{a}=\Dleg{2}{p}$ et par conséquent aussi
$\Dleg{2^\mu}{a}=\Dleg{2^\mu}{p}$, et l'égalité $\Dleg{t}{p}\Dleg{2^\mu}{a}=\Dleg{t}{a}\Dleg{2^\mu}{p}$ se change en celle-ci:
$\Dleg{t}{p}=\Dleg{t}{a}$. Si, au contraire, les nombres $a$, $p$ sont l'un de la forme $8n+1$,
l'autre de la forme $8n+5$, on a $\Dleg{2}{a}=-\Dleg{2}{p}$. D'un autre côté, l'équation
$(\eta')$ fait voir que, dans ce cas, le nombre $t$ est impairement pair, de sorte que
$\mu=1$. On a donc alors $\Dleg{t}{p}=-\Dleg{t}{a}$. Ces deux résultats sont compris
dans la formule:
\[
\Dleg{t}{p}=\Dleg{t}{a}(-1)^{\frac{a-1}{4}+\frac{p-1}{4}}.
\]
Si nous réunissons tout ce que nous venons de prouver, nous aurons cet énoncé:

\begin{quote}
Si $u$ est pair, on a $\Dleg{t}{p}=\Dleg{t}{a}$, $\Dleg{u}{p}=(-1)^{\frac{p-1}{4}}$; si $u$ est impair,
on a $\Dleg{t}{p}=\Dleg{t}{a}(-1)^{\frac{p-1}{4}+\frac{a-1}{4}}$, $\Dleg{u}{p}=1$.
\end{quote}

En comparant ce résultat avec la congruence $t^{\frac{p-1}{2}}\equiv(-a)^{\frac{p-1}{4}}u^{\frac{p-1}{2}}\Dmod{p}$,
qui se déduit immédiatement de l'équation $(\eta')$, on trouvera ce théorème:%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{114}{IV}{94}\DHead{94}{\footnotesize RECHERCHES SUR LES DIVISEURS PREMIERS}}%
\Folio{L0114}{Volume I\enspace / \enspace IV}{contents-a}{\PrintNumber{L0114}{94}}%
\begin{equation*}\tag*{($\vartheta'$)}
\begin{minipage}{.79\linewidth}
Si $u$ est pair, $a$ est ou n'est pas résidu biquadratique par rapport
à $p$, selon que l'on a:
\[
\Dleg{t}{a}=1\quad\text{ou}\quad\Dleg{t}{a}=-1;
\]
si $u$ est impair, $a$ est ou n'est pas résidu biquadratique relativement
à $p$, selon que l'on a:
\[
\Dleg{t}{a}=(-1)^{\frac{a-1}{4}}\quad\text{ou}\quad\Dleg{t}{a}=-(-1)^{\frac{a-1}{4}}.
\]
\end{minipage}
\end{equation*}

Décomposons $p$ en deux carrés, en posant $p=\varphi^2+\psi^2$ ($\psi$ étant supposé
pair). La substitution de cette valeur dans l'équation $(\eta')$ donnera:
\[
(t+\psi s)(t-\psi s)=\varphi^2s^2-au^2.
\]
Nous distinguerons maintenant deux cas selon que $\varphi$ est ou n'est pas divisible par $a$.

Premier cas: $\varphi$ n'est pas divisible par $a$.

Comme $\varphi$ est impair et non-divisible par $a$, le plus grand commun diviseur
de $\varphi$ et de $u$, que nous désignerons par $m$, sera aussi impair et non-divisible
par $a$. Si nous faisons $\varphi=m\varphi'$, $u=mu'$, l'équation précédente se
changera en celle-ci:
\[
(t+\psi s)(t-\psi s)=m^2(\varphi'^2s^2-au'^2);
\]
$s$ est premier à $au$ et par conséquent aussi à $au'$, $\varphi'$ est également premier
à $au'$; donc $\varphi's$ et $au'$ n'ont pas de diviseur commun. Cela étant, il suit
d'un théorème connu (\emph{Théorie des Nombres} no. 197) que tout diviseur impair
$R$ de $s^2\varphi'^2-au'^2$ est tel qu'on a $\Dleg{R}{a}=1$.

Désignant par $E$, $K$, $F$ et $L$ quatre indéterminées, nous pourrons remplacer
la dernière équation par celles que je vais écrire:
\[
\begin{array}{ll}
t+\psi s=EK,&m^2=EF,\\
t-\psi s=FL,&(s\varphi')^2-au'^2=KL.
\end{array}
\]
On s'assure facilement que les nombres impairs $E$ et $F$ sont premiers entre
eux. Il suit de là que chacun d'eux est un carré, de sorte qu'on a:
\[
\Dleg{E}{a}=1,\quad\Dleg{F}{a}=1.
\]
Il faut maintenant considérer successivement le cas de $u$ pair et celui de $u$
impair. Si $u$ est pair, $u'=\dfrac{u}{m}$ le sera pareillement, et comme $s\varphi'$ est toujours
impair, $(s\varphi')^2-au'^2$ sera également impair. Les nombres $K$ et $L$ seront donc%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{115}{IV}{95}\DHead{95}{\footnotesize D’UNE CLASSE DE FORMULES DU QUATRIÈME DEGRÉ.}}%
\Folio{L0115}{Volume I\enspace / \enspace IV}{contents-a}{\PrintNumber{L0115}{95}}%
dans ce cas impairs l'un et l'autre, et comme ils divisent le binôme précédent,
on aura:
\[
\Dleg{K}{a}=1,\quad\Dleg{L}{a}=1.
\]
Multipliant ces relations par celles que nous venons d'écrire, il viendra:
\[
\Dleg{EK}{a}=\Dleg{t+\psi s}{a}=1,\quad\Dleg{FL}{a}=\Dleg{t-\psi s}{a}=1.
\]
Comme $a$ est un nombre premier $4n+1$, il est permis d'écrire la formule
$\Dleg{t-\psi s}{a}=1$ de cette autre manière: $\Dleg{\psi s-t}{a}=1$. On a donc, dans le cas
de $u$ pair, $\Dleg{\psi s\pm t}{a}=1$, le double signe étant à volonté.

Passons au cas où $u$ est impair. Le nombre $u'=\dfrac{u}{m}$ sera également
impair dans ce cas, et comme les carrés impairs $(s\varphi')^2$, $u'^2$ sont de la forme
$8n+1$, on voit que le binôme $(s\varphi')^2-au'^2$ sera de la forme $8n$ ou de la forme
$8n+4$, selon que $a$ est de la forme $8n+1$ ou de celle-ci: $8n+5$. Il est facile
de s'assurer que, si $a$ est de la forme $8n+1$, on a $\Dleg{K}{a}=1$, $\Dleg{L}{a}=1$.
En effet, si l'on fait $K=2^\beta K'$, $2^\beta$ étant la puissance la plus élevée de 2 qui
divise $K$, $K'$ sera un diviseur impair de $(s\varphi')^2-au'^2$ et l'on aura $\Dleg{K'}{a}=1$.
D'un autre côté, on sait, par un théorème connu, que tout nombre premier
$a=8n+1$, est tel que $\Dleg{2}{a}=1$. On conclut de là $\Dleg{2^\beta}{a}=1$, et multipliant
ensuite par $\Dleg{K'}{a}=1$, il viendra $\Dleg{K}{a}=1$. On prouve d'une manière toute
semblable qu'on a aussi $\Dleg{L}{a}=1$. Multipliant ces relations par les suivantes:
$\Dleg{E}{a}=1$, $\Dleg{F}{a}=1$, obtenues plus haut, il viendra:
\[
\Dleg{EK}{a}=\Dleg{t+\psi s}{a}=1,\quad\Dleg{FL}{a}=\Dleg{t-\psi s}{a}=1.
\]
Il est facile de voir que ces résultats, qui ont lieu lorsque $u$ est impair et
qu'en même temps $a$ est de la forme $8n+1$, peuvent être réunis dans la formule
$\Dleg{\psi s\pm t}{a}=1$, où le double signe est à volonté.

Le nombre $u$ étant toujours impair, supposons $a$ de la forme $8n+5$.
Le produit $KL$, qui équivaut au binôme $(s\varphi')^2-au'^2$, étant alors de la forme
$8n+4$, et les nombres $K$ et $L$ étant évidemment pairs l'un et l'autre, chacun%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{116}{IV}{96}\DHead{96}{\footnotesize RECHERCHES SUR LES DIVISEURS PREMIERS}}%
\Folio{L0116}{Volume I\enspace / \enspace IV}{contents-a}{\PrintNumber{L0116}{96}}%
d'eux sera de la forme $4n+2$, de sorte qu'en faisant $K=2K'$, $L=2L'$, $K'$
et $L'$ seront impairs; et comme ces derniers nombres sont en outre diviseurs
de $(s\varphi')^2-au'^2$, il suit de ce qui a été dit plus haut, qu'on a $\Dleg{K'}{a}=1$,
$\Dleg{L'}{a}=1$. Mais on a, d'un autre côté, $a$ étant de la forme $8n+5$,
$\Dleg{2}{a}=-1$. Multipliant par les égalités précédentes, il viendra d'abord
$\Dleg{K}{a}=-1$, $\Dleg{L}{a}=-1$, et si l'on multiplie ensuite avec les égalités
$\Dleg{E}{a}=1$, $\Dleg{F}{a}=1$, trouvées plus haut, on aura:
\[
\Dleg{EK}{a}=\Dleg{t+\psi s}{a}=-1,\quad\Dleg{FL}{a}=\Dleg{t-\psi s}{a}=-1.
\]
Ces résultats, qui sont relatifs au cas où $u$ est impair et où le nombre $a$ est
de la forme $8n+5$, sont compris dans la double formule:
\[
\Dleg{\psi s\pm t}{a}=-1.
\]
En résumant tout ce qui précède, on aura cet énoncé:

„Si $u$ est pair, on a $\Dleg{\psi s\pm t}{a}=1$; si, au contraire, $u$ est impair, on a
$\Dleg{\psi s\pm t}{a}=(-1)^{\frac{a-1}{4}}$, le double signe étant à volonté dans l'un et l'autre cas.“

On a vu plus haut $(\vartheta')$ que, lorsque $u$ est pair, $a$ est ou n'est pas résidu
biquadratique par rapport à $p$, selon que l'on a $\Dleg{t}{a}=1$, ou $\Dleg{t}{a}=-1$.
D'un autre côté, il résulte de ce qui précède, qu'on a, dans ce même cas,
$\Dleg{\psi s\pm t}{a}=1$. On conclut de là que, si $u$ est pair, $a$ est ou n'est pas résidu
biquadratique relativement à $p$, selon que l'on a:
\[
\Dleg{t}{a}=\Dleg{\psi s\pm t}{a}\quad\text{ou}\quad
\Dleg{t}{a}=-\Dleg{\psi s\pm t}{a}.
\]
On a également vu plus haut $(\vartheta')$ que, lorsque $u$ est impair, $a$ est ou n'est
pas résidu biquadratique par rapport à $p$, selon que l'on a:
\[
\Dleg{t}{a}=(-1)^{\frac{a-1}{4}}\quad\text{ou}\quad
\Dleg{t}{a}=-(-1)^{\frac{a-1}{4}}.
\]
D'un autre côté, l'énoncé précédent fait voir, qu'on a, dans le cas de $u$ impair,
$\Dleg{\psi s\pm t}{a}=(-1)^{\frac{a-1}{4}}$. En comparant ces deux résultats, on conclut que, lorsque%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{117}{IV}{97}\DHead{97}{\footnotesize D’UNE CLASSE DE FORMULES DU QUATRIÈME DEGRÉ.}\DSig{G. Lejeune Dirichlet’s Werke.}{13}}%
\Folio{L0117}{Volume I\enspace / \enspace IV}{contents-a}{\PrintNumber{L0117}{97}}%
$u$ est impair, $a$ est ou n'est pas résidu biquadratique relativement à $p$, selon
que l'on a:
\[
\Dleg{t}{a}=\Dleg{\psi s\pm t}{a}\quad\text{ou}\quad
\Dleg{t}{a}=-\Dleg{\psi s\pm t}{a}.
\]
La conclusion étant la même dans le cas de $u$ pair et dans celui de $u$ impair,
on peut énoncer ce théorème:

„Si $a$ est résidu biquadratique relativement à $p$, on a $\Dleg{t}{a}=\Dleg{\psi s\pm t}{a}$;
si, au contraire, $a$ n'est pas résidu biquadratique par rapport à $p$, on a
$\Dleg{t}{a}=-\Dleg{\psi s\pm t}{a}$, le double signe étant à volonté dans l'un et l'autre cas.“

Comme on a $\Dleg{p}{a}=1$, la congruence $\chi^2\equiv p\Dmod{a}$ sera possible et
aura, comme on sait, deux racines entre les limites $-\frac12a$ et $\frac12a$. Supposons
que $\chi$ désigne indistinctement l'une ou l'autre de ces racines. On tire immédiatement
de l'équation $(\eta')$: $t^2\equiv ps^2\Dmod{a}$, congruence dont la comparaison
avec la précédente donne $t^2\equiv\chi^2s^2$, $\pm t\equiv\chi s\Dmod{a}$, le signe supérieur ayant
lieu pour l'une et le signe inférieur pour l'autre des deux racines de la congruence
$\chi^2\equiv p\Dmod{a}$. Si $a$ est résidu biquadratique relativement à $p$, on
a, comme on l'a vu il n'y a qu'un instant, $\Dleg{t}{a}=\Dleg{\psi s\pm t}{a}$. Le double signe
étant à volonté dans cette formule, nous pouvons le supposer égal à celui qui
se trouve dans la congruence $\pm t\equiv\chi s\Dmod{a}$. Si nous remplaçons $\pm t$ par
$\chi s$, il viendra:
\[
\Dleg{t}{a}=\Dleg{\psi s+\chi s}{a}=\Dleg{\psi+\chi}{a}\Dleg{s}{a}.
\]
D'un autre côté, on tire de la congruence $\pm t\equiv\chi s\Dmod{a}$ en se rappelant
que $a$ est de la forme $4n+1$: $\Dleg{t}{a}=\Dleg{\chi}{a}\Dleg{s}{a}$. Si l'on multiplie maintenant
membre par membre cette équation et la précédente, on aura $\Dleg{t^2}{a}=\Dleg{\chi}{a}\Dleg{\chi+\psi}{a}\Dleg{s^2}{a}$
ou ce qui revient au même: $\Dleg{\chi(\chi+\psi)}{a}=1$, résultat qui a lieu lorsque $a$ est
résidu biquadratique relativement à $p$. On trouverait de la même manière
que, si $a$ n'est pas résidu biquadratique par rapport à $p$, on a $\Dleg{\chi(\chi+\psi)}{a}=-1$.

Ces résultats sont relatifs au cas où $\varphi$ n'est pas divisible par $a$. Resterait
à traiter le cas où $\varphi$ est divisible par $a$. L'analyse qu'il faut appliquer%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{118}{IV}{98}\DHead{98}{\footnotesize RECHERCHES SUR LES DIVISEURS PREMIERS D’UNE CLASSE DE FORMULES ETC.}}%
\Folio{L0118}{Volume I\enspace / \enspace IV}{contents-a}{\PrintNumber{L0118}{98}}%
à ce second cas, étant entièrement semblable à celle que nous avons exposée
avec détail dans ce qui précède, nous nous dispenserons de la développer ici,
et nous nous bornerons à énoncer la conclusion à laquelle elle conduit:

„Si $\varphi$ est divisible par $a$, $a$ est ou n'est pas résidu biquadratique par
rapport à $p$, selon que $a$ est de la forme $8n+1$ ou de celle-ci: $8n+5$.“

Ce résultat et celui qui précède constituent le théorème II énoncé dans
le dernier paragraphe du mémoire précédent.

On a sans doute remarqué que les énoncés des théorèmes I et II sont
tels qu'il n'y entre que la racine $\psi$ du carré pair $\psi^2$ que l'on obtient en décomposant
$p$ en deux carrés. Il serait facile de modifier ces énoncés de manière
à ce qu'ils ne renfermassent plus que la racine $\varphi$ du carré impair. On
y parviendrait en suivant une marche entièrement semblable à celle que nous
avons exposée dans ce qui précède.

Les résultats $(\delta')$ et $(\vartheta')$, sur lesquels nous nous sommes appuyé pour
établir les théorèmes I et II, renferment eux-mêmes une infinité de théorèmes
intéressants analogues au premier des théorèmes de M. \textsc{Gauss}. On déduit, par
exemple, de l'énoncé $(\vartheta')$, en y supposant $a=5$:

„$p$ désignant un nombre premier $20n+1$, si l'on fait $p=t^2+5u^2$,
5 sera ou ne sera pas résidu biquadratique relativement à $p$, selon que $u$ est
pair ou impair; au contraire, si $p$ désigne un nombre premier $20n+9$ et qu'on
fasse de même $p=t^2+5u^2$, 5 sera ou ne sera pas résidu biquadratique par
rapport à $p$, selon que $u$ est impair ou pair.“

Les théorèmes $(\delta')$ et $(\vartheta')$ se rapportent aux équations:
\[
t^2-bu^2=ps^2,\quad t^2+au^2=ps^2.
\]
On trouverait par des considérations du même genre des résultats analogues
relatifs aux équations $t^2+bu^2=ps^2$, $t^2-au^2=ps^2$.

En traitant la première de ces équations et faisant ensuite, pour donner
un exemple, $b=3$, on aurait ce théorème particulier:

„$p$ désignant un nombre premier $12n+1$, si l'on fait $p=t^2+3u^2$, $t$
sera un nombre impair. Cela posé, je dis que 3 sera ou ne sera pas résidu
biquadratique par rapport à $p$, selon que $t$ est de la forme $12n\pm1$ ou de
celle-ci: $12n\pm5$.“
\DRule%
\par\endgroup%
\Needspace{.49\textheight}\bigskip%
\DMarkPage{L0119}{V. New proofs in number theory}%
\begingroup%
\PrintInfo{\DPage{119}{V}{99}\DHead{}{}\DSig{}{13\textsuperscript{*}}}%
\PrintInfo{\DPage{120}{V}{100}\DHead{}{}}%
\Folio{L0119}{Volume I\enspace / \enspace V}{contents-a}{\PrintNumber{L0119}{99}--\PrintNumber{L0120}{100}}%
\begin{center}
{\LARGE DÉMONSTRATIONS NOUVELLES DE QUELQUES\\
THÉORÈMES RELATIFS AUX NOMBRES.\par}

\smallskip{}
{\footnotesize PAR\par}

\smallskip{}
M. G. LEJEUNE DIRICHLET,\\
{\scriptsize PROF. DE MATH.\par}
\end{center}

\smallskip{}
\DBand{\textls{Crelle}, Journal für die reine und angewandte Mathematik, Bd. 3 p. 390---393.}

\vspace{6\baselineskip}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{121}{V}{101}\DHead{}{}}%
\Folio{L0121}{Volume I\enspace / \enspace V}{contents-a}{\PrintNumber{L0121}{101}}%
\begin{center}
{\Large DÉMONSTRATIONS NOUVELLES DE QUELQUES THÉORÈMES\\
RELATIFS AUX NOMBRES.\par}
\end{center}
\DRule

Parmi les différentes démonstrations que les géomètres ont successivement données du théorème de \textsc{Wilson}, celle que M. \textsc{Gauss} a exposée dans ses „\textit{Disquisitiones arithmeticae, art.} 77“ et qui est fondée sur la considération des nombres correspondants (\textit{numeri socii}), est sans contredit la plus simple. En généralisant un peu la définition des nombres correspondants et en suivant ensuite une marche analogue à celle de M. \textsc{Gauss}, on peut démontrer simultanément le théorème de \textsc{Wilson} et deux autres propositions qui sont d’un grand usage dans la théorie des nombres. C’est ce que nous allons faire voir en peu de mots.

La lettre $p$ désignant un nombre premier, \textsc{Euler} qui le premier s’est servi de cette considération, nomme \textls{correspondants} deux nombres $m$ et $n$, l’un et l’autre moindres que $p$ et tels que leur produit $mn$ donne l’unité pour reste lorsqu’il est divisé par $p$.

Généralisons cette définition et appelons correspondants deux nombres $m$ et $n$ moindres que $p$ et dont le produit $mn$ donne le même reste qu’un nombre déterminé $a$ que nous supposons n’être pas divisible par $p$. Cela posé, considérons la suite:
\begin{equation*}
\tag*{(1)}
1,\quad 2,\quad 3,\quad \Ddots{3},\quad p-1.
\end{equation*}

Il est facile de voir que, si $m$ désigne l’un quelconque des nombres qui composent cette suite, ce nombre $m$ aura son correspondant $n$ et n’en aura qu’un. Cela résulte immédiatement de ce que la congruence $my\equiv a\Dmod{p}$, dans laquelle ni $m$ ni $a$ ne sont divisibles par $p$, a toujours une racine $y$ moindre que $p$ et n’en a qu’une.

Il peut arriver que $n$ soit égal à $m$. On a alors $m^2\equiv a\Dmod{p}$, ce qui fait voir que ce cas ne peut avoir lieu qu’autant qu’il existe un carré%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{122}{V}{102}\DHead{102}{\footnotesize DÉMONSTRATIONS NOUVELLES}}%
\Folio{L0122}{Volume I\enspace / \enspace V}{contents-a}{\PrintNumber{L0122}{102}}%
donnant le même reste que $a$, ou, en d’autres termes, qu’autant que $a$ est résidu quadratique par rapport à $p$. Distinguons actuellement deux cas selon que $a$ est ou n’est pas résidu quadratique par rapport à $p$ et commençons par le dernier de ces deux cas.

Soit, dans ce cas, $m$ l’un quelconque des nombres (1) et $n$ son correspondant. On aura $mn\equiv a\Dmod{p}$ et $n$ sera différent de $m$. Après avoir ôté les nombres $m$, $n$ de la suite (1), il restera $p-3$ nombres. Désignons par $m'$ l’un quelconque de ces $p-3$ nombres restants et par $n'$ son correspondant; $n'$ sera différent de $m'$ et l’on aura $m'n'\equiv a\Dmod{p}$. En continuant de procéder ainsi, on épuisera la suite (1) et l’on formera $\frac{1}{2}(p-1)$ groupes composés chacun de deux nombres correspondants; car chaque nombre n’ayant qu’un correspondant qui est mis de côté en même temps que lui, on ne peut jamais, pour former un nouveau groupe, avoir besoin d’un des nombres déjà mis de côté.

Le produit de deux nombres composant un groupe donnant le même reste que $a$, et les groupes étant au nombre de $\frac{1}{2}(p-1)$, on voit que le produit des nombres dont l’ensemble des groupes est formé, c’est-à-dire le produit des nombres compris dans la série (1), donne le même reste que le nombre $a$ élevé à la puissance $\frac{1}{2}(p-1)$. On a donc dans le cas que nous venons d’examiner:
\begin{equation*}
\tag*{(2)}
1\pdot2\pdot3\Ddots{3}(p-1)\equiv a^{\frac{1}{2}(p-1)}\Dmod{p}.
\end{equation*}

Passons au second cas qui a lieu lorsque $a$ est résidu quadratique de $p$. Il existe dans ce cas un carré $k^2$ (dont la racine $k$ peut être supposée $<p$) tel que $k^2\equiv a\Dmod{p}$. Le carré du nombre $p-k$, qui est également moindre que $p$, donne aussi le même reste que $a$ lorsqu’il est divisé par $p$. Les nombres $k$ et $p-k$ étant ôtés de la suite (1), il n’y restera aucun nombre $x$ tel que $x^2\equiv a\Dmod{p}$. Car si parmi les nombres restants il y en avait un satisfaisant à cette condition, $x^2-k^2=(x+k)(x-k)$ serait divisible par $p$; il faudrait donc qu’un des facteurs $x+k$, $x-k$ le fût pareillement; or c’est ce qui est manifestement impossible, $x$ étant plus petit que $p$ et différent de $k$ et $p-k$. --- Cela posé, on voit, comme dans le cas déjà examiné, que les $p-3$ nombres qui restent dans la suite (1) après en avoir ôté $k$ et $p-k$, se correspondent deux à deux, d’où l’on conclut comme précédemment que le produit de ces nombres donne le même reste que $a^{\frac{1}{2}(p-3)}$. Il suit de là que le produit de tous les nombres qui composent la suite (1) donne le même reste%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{123}{V}{103}\DHead{103}{\footnotesize DE QUELQUES THÉORÈMES RELATIFS AUX NOMBRES.}}%
\Folio{L0123}{Volume I\enspace / \enspace V}{contents-a}{\PrintNumber{L0123}{103}}%
que $a^{\frac{1}{2}(p-3)}k(p-k)$, et comme, d’après ce qu’on a vu plus haut, on a $k(p-k)\equiv-k^2\equiv-a\Dmod{p}$, il vient ce résultat:
\[
1\pdot2\pdot3\Ddots{3}(p-1)\equiv-a^{\frac{1}{2}(p-1)}\Dmod{p}.
\]
Ce résultat et celui que nous avons obtenu plus haut, peuvent être réunis dans la formule suivante:
\begin{equation*}
\tag*{(3)}
1\pdot2\pdot3\Ddots{3}(p-1)\equiv\mp a^{\frac{1}{2}(p-1)}\Dmod{p},
\end{equation*}
dans laquelle il faut prendre le signe supérieur ou inférieur, selon que le nombre $a$ est ou n’est pas résidu quadratique de $p$. Si nous posons $a=1$, le signe supérieur aura lieu, l’unité étant un carré et par conséquent résidu quadratique de tout nombre. Nous avons donc:
\[
1\pdot2\pdot3\Ddots{3}(p-1)\equiv-1\Dmod{p},
\]
congruence qui constitue le théorème de \textsc{Wilson}.

Remplaçons le premier membre de la formule (3) par le nombre $-1$ qui n’en diffère, comme nous venons de le voir, que d’un multiple de $p$, et changeons ensuite les signes des deux membres; il viendra ainsi:
\[
a^{\frac{1}{2}(p-1)}\equiv\pm1\Dmod{p},
\]
congruence dans laquelle il faudra choisir le signe $+$ ou le signe $-$, selon que $a$ est ou n’est pas résidu quadratique de $p$. Le théorème que cette formule renferme, et qui a été découvert par \textsc{Euler}, est d’une grande importance dans la théorie des résidus. --- On fera disparaître le double signe dans la dernière congruence en élevant ses deux membres au carré. On trouve ainsi:
\[
a^{p-1}\equiv1\Dmod{p},
\]
ce qui est le théorème de \textsc{Fermat}.

Ce dernier théorème peut être démontré très simplement de la manière suivante, sans qu’il soit nécessaire de rien supposer de ce qui précède.

Les nombres $a$ et $p$ conservant leur signification, considérons les $p-1$ multiples de $a$ que voici:
\[
a,\quad 2a,\quad 3a,\quad \Ddots{3},\quad (p-1)a.
\]

Il est facile de voir que deux de ces nombres ne sauraient donner le même reste quand on les divise par $p$; car si les restes provenant des multiples $ma$ et $na$ étaient égaux, $ma-na=(m-n)a$ serait divisible par $p$, ce qui est impossible, $a$ n’étant pas divisible par $p$, et $m-n$ étant $<p$ sans%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{124}{V}{104}\DHead{104}{\footnotesize DÉMONSTRATIONS NOUVELLES DE QUELQUES THÉORÈMES RELATIFS AUX NOMBRES.}}%
\Folio{L0124}{Volume I\enspace / \enspace V}{contents-a}{\PrintNumber{L0124}{104}}%
pouvoir être zéro. Les restes que l’on obtient en divisant par $p$ les $p-1$ multiples de $a$, étant tous différents entre eux et aucun de ces restes ne pouvant être nul, comme on le voit facilement, ces restes doivent coïncider avec les nombres de la série $1,\ 2,\ 3,\ \Ddots{3},\ p-1$, quand on fait abstraction de l’ordre dans lequel ils se suivent. Il suit de là que le produit des $p-1$ multiples de $a$, doit donner le même reste que le produit $1\pdot2\pdot3\Ddots{3}(p-1)$.

La différence de ces produits est donc un multiple de $p$. Or cette différence pouvant facilement se mettre sous la forme:
\[
(a^{p-1}-1)(1\pdot2\pdot3\Ddots{3}(p-1))
\]
et $1\pdot2\pdot3\Ddots{3}(p-1)$ n’étant pas divisible par $p$, on en conclut que $a^{p-1}-1$ est multiple de $p$, ou, ce qui est la même chose, que $a^{p-1}$ étant divisé par $p$ donne l’unité pour reste.

\DRule%
\par\endgroup%
\Needspace{.49\textheight}\bigskip%
\DMarkPage{L0125}{VI. Indeterminate analysis}%
\begingroup%
\PrintInfo{\DPage{125}{VI}{105}\DHead{}{}\DSig{G. Lejeune Dirichlet’s Werke.}{14}}%
\PrintInfo{\DPage{126}{VI}{106}\DHead{}{}}%
\Folio{L0125}{Volume I\enspace / \enspace VI}{contents-a}{\PrintNumber{L0125}{105}--\PrintNumber{L0126}{106}}%
\begin{center}
{\LARGE QUESTION D’ANALYSE INDÉTERMINÉE.}

\smallskip{}
{\footnotesize PAR}

\smallskip{}
{\large M. G. LEJEUNE DIRICHLET,}\\
{\scriptsize PROF. DE MATH.}
\end{center}

\smallskip{}
\DBand{\textls{Crelle}, Journal für die reine und angewandte Mathematik, Bd.~3 p.~407---408.}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{127}{VI}{107}\DHead{}{}\DSig{}{14\textsuperscript{*}}}%
\Folio{L0127}{Volume I\enspace / \enspace VI}{contents-a}{\PrintNumber{L0127}{107}}%
\begin{center}
{\large QUESTION D’ANALYSE INDÉTERMINÉE.}
\end{center}
\DRule

La lettre $p$ désignant un nombre premier impair, on sait, par le théorème de \textsc{Wilson}, que le produit $1\pdot2\pdot3\Ddots{3}(p-1)$, augmenté de l’unité, est divisible par $p$. On peut substituer au produit précédent celui que l’on obtient en remplaçant ses $\frac{1}{2}(p-1)$ derniers facteurs qui sont:
\[p-1,\quad p-2,\quad \Ddots{3},\quad \tfrac{1}{2}(p+1),\]
par les nombres:
\[-1,\quad -2,\quad \Ddots{3},\quad -\tfrac{1}{2}(p-1),\]
qui en diffèrent respectivement de $p$. On voit ainsi que l’expression:
\[\pm[1\pdot2\pdot3\Ddots{3}\tfrac{1}{2}(p-1)]^2+1,\]
dans laquelle il faut prendre le signe supérieur ou inférieur, selon que $\frac{1}{2}(p-1)$ est pair ou impair, est toujours un multiple de $p$. Or $\frac{1}{2}(p-1)$ est pair ou impair, selon que $p$ est de la forme $4n+1$ ou de celle-ci: $4n+3$. On a donc pour tout nombre premier $p=4n+1$:
\[[1\pdot2\pdot3\Ddots{3}\tfrac{1}{2}(p-1)]^2+1\]
égal à un multiple de $p$, et pour tout nombre premier $p=4n+3$:
\[-[1\pdot2\pdot3\Ddots{3}\tfrac{1}{2}(p-1)]^2+1,\]
ou ce qui revient au même:
\[[1\pdot2\pdot3\Ddots{3}\tfrac{1}{2}(p-1)]^2-1\]
égal à un multiple de $p$.

Ces deux corollaires du théorème de \textsc{Wilson} sont dus à \textsc{Lagrange}, qui les a énoncés dans le beau mémoire où il a le premier démontré le théorème qu’on vient de nommer. Le dernier de ces corollaires donne lieu à une question que nous croyons pouvoir proposer à l’attention des géomètres qui s’occupent de la théorie des nombres.

La différence:
\[[1\pdot2\pdot3\Ddots{3}\tfrac{1}{2}(p-1)]^2-1\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{128}{VI}{108}\DHead{108}{\footnotesize QUESTION D’ANALYSE INDÉTERMINÉE.}}%
\Folio{L0128}{Volume I\enspace / \enspace VI}{contents-a}{\PrintNumber{L0128}{108}}%
\noindent étant divisible par $p$ ($p$ désignant un nombre premier $4n+3$) et cette différence pouvant se décomposer dans les deux facteurs:
\[1\pdot2\pdot3\Ddots{3}\tfrac{1}{2}(p-1)+1,\qquad 1\pdot2\pdot3\Ddots{3}\tfrac{1}{2}(p-1)-1,\]
il s’ensuit que l’expression:
\[1\pdot2\pdot3\Ddots{3}\tfrac{1}{2}(p-1)\pm1\]
avec le signe convenable est un multiple de $p$. On demande une règle qui fasse connaître le signe convenable, sans qu’il soit nécessaire de chercher, par des multiplications successives, le reste que l’on obtient en divisant le produit $1\pdot2\pdot3\Ddots{3}\frac{1}{2}(p-1)$ par $p$. Il est facile de voir que la question proposée revient à celle de savoir si $1\pdot2\pdot3\Ddots{3}\frac{1}{2}(p-1)$ est ou n’est pas résidu quadratique de $p$.

\DRule%
\par\endgroup%
\Needspace{.49\textheight}\bigskip%
\DMarkPage{L0129}{VII. Definite integrals}%
\begingroup%
\PrintInfo{\DPage{129}{VII}{109}\DHead{}{}}%
\PrintInfo{\DPage{130}{VII}{110}\DHead{}{}}%
\Folio{L0129}{Volume I\enspace / \enspace VII}{contents-a}{\PrintNumber{L0129}{109}--\PrintNumber{L0130}{110}}%
\begin{center}
{\LARGE NOTE SUR LES INTÉGRALES DÉFINIES.}

\smallskip{}
{\small PAR}

\smallskip{}
{\large M. G. LEJEUNE DIRICHLET,}\\
{\scriptsize PROF. DE MATH.}
\end{center}

\smallskip{}
\DBand{\textls{Crelle}, Journal für die reine und angewandte Mathematik, Bd.~4 p.~94---98.}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{131}{VII}{111}\DHead{}{}}%
\Folio{L0131}{Volume I\enspace / \enspace VII}{contents-a}{\PrintNumber{L0131}{111}}%
\begin{center}
\large NOTE SUR LES INTÉGRALES DÉFINIES.
\end{center}
\DRule[.12\linewidth]

Quoique les intégrales qui font l’objet de cette note, soient comprises en grande partie parmi celles dont MM. \textsc{Poisson} et \textsc{Cauchy} et d’autres savants ont déterminé les valeurs dans ces derniers temps, je me flatte que cette nouvelle manière d’y parvenir pourra intéresser les géomètres par son extrême simplicité. Le procédé dont je fais usage, est fondé sur la propriété connue des intégrales doubles, d’être indépendantes de l’ordre dans lequel les deux intégrations sont effectuées. C’est une extension de la méthode dont MM. \textsc{Laplace} et \textsc{Poisson} ont fait un emploi si heureux dans la théorie des intégrales définies. Mais si l’on doit convenir que la méthode dont il s’agit a acquis son importance principale par les applications ingénieuses que les géomètres cités en ont faites, la justice exige aussi d’attribuer à \textsc{Euler} la première idée de faire servir la propriété énoncée des intégrales doubles à l’évaluation des intégrales définies simples\DMark{*)}\PrintNote{L0131-1}{111}{\DMark{*)}\, \textit{Novi Comment. acad. Petrop. tom. XVI.}}.

\DRule

Si l’on désigne par $k$ et $m$ deux constantes positives, et que l’on adopte la notation de M. \textsc{Legendre}, on aura par le simple changement de $ky$ en $y$:
\begin{equation*}
\tag*{(1)}
\int e^{-ky}y^{m-1}dy=\frac{\int e^{-y}y^{m-1}dy}{k^m}=\frac{\varGamma(m)}{k^m},
\end{equation*}
les limites étant zéro et l’infini positif. \textsc{Euler} a été conduit par l’induction à remplacer la constante réelle $k$ par une quantité de la forme $k+\theta\sqrt{-1}$, la partie réelle étant toujours positive, sans quoi l’intégrale deviendrait infinie. Il a obtenu de cette manière l’équation suivante:
\[
\int_0^\infty e^{-(k+\theta\sqrt{-1})y}y^{m-1}dy=\frac{\varGamma(m)}{(k+\theta\sqrt{-1})^m},
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{132}{VII}{112}\DHead{112}{\footnotesize NOTE SUR LES INTÉGRALES DÉFINIES.}}%
\Folio{L0132}{Volume I\enspace / \enspace VII}{contents-a}{\PrintNumber{L0132}{112}}%
\noindent qui a été verifiée depuis par M. \textsc{Poisson}\DMark{*)}\PrintNote{L0132-1}{112}{\DMark{*)}\, Pour éviter toute ambiguïté, il convient de fixer le sens de quelques signes. Les lettres $k$ et $\theta$ désignent deux quantités réelles et la première de plus positive, la notation $l(k+\theta\sqrt{-1})$ servira à remplacer l’expression $l(r)+\varphi\sqrt{-1}$, $r$ étant la quantité positive $\sqrt{(k^2+\theta^2)}$ et $\varphi$ l’arc compris entre $-\frac{\pi}{2}$ et $\frac{\pi}{2}$ déterminé par l’équation $\mathrm{tg}\,\varphi=\frac{\theta}{k}$. Les suppositions précédentes étant conservées, et $q$ désignant une quantité quelconque réelle ou imaginaire, $(k+\theta\sqrt{-1})^q$ indiquera la quantité $e^{ql(k+\theta\sqrt{-1})}=e^{ql(r)+q\varphi\sqrt{-1}}$. En vérifiant l’équation (2), on trouve que cette équation n’a lieu qu’autant qu’on attache à la notation $(k+\theta\sqrt{-1})^{-p}$ le sens que je viens de définir.}. L’équation précédente a non seulement lieu pour des valeurs réelles et positives de $m$, mais elle subsiste encore quand même $m$ serait imaginaire, pourvu qu’alors la partie réelle de $m$ fût toujours positive. C’est ce qu’on peut démontrer facilement par le même procédé qui a servi à la vérifier dans le cas de $m$ réelle. Si donc nous désignons par $p$ une quantité soumise à la seule restriction d’avoir sa partie réelle positive, nous avons:
\begin{equation*}
\tag*{(2)}
\int_0^\infty e^{-(k+\theta\sqrt{-1})y}y^{p-1}dy=\frac{\varGamma(p)}{(k+\theta\sqrt{-1})^p}.
\end{equation*}
Si l’on remplace dans cette dernière formule la quantité réelle quelconque $\theta$ par $x+l$, $x$ et $l$ étant des quantités réelles quelconques, et qu’on écrive ensuite simplement $k$ à la place de $k+l\sqrt{-1}$, il viendra celle-ci:
\begin{equation*}
\tag*{(3)}
\int_0^\infty e^{-(k+x\sqrt{-1})y}y^{p-1}dy=\frac{\varGamma(p)}{(k+x\sqrt{-1})^p},
\end{equation*}
où $x$ désigne une quantité réelle et $k$ et $p$ sont deux quantités soumises à la restriction d’avoir leurs parties réelles positives.

Outre la formule précédente, nous aurons encore besoin d’une autre formule dont on est redevable à M. \textsc{Laplace}. La constante $\alpha$ étant réelle et positive et $b$ désignant une quantité soumise à la restriction d’avoir sa partie réelle positive, la formule dont nous parlons, est celle-ci:
\[
\int_{-\infty}^{\infty}\frac{b^2+x^2}{\cos\alpha x}dx=\frac{\pi}{b}e^{-\alpha b}.
\]
Nous l’écrirons d’une manière un peu différente, en remplaçant $\cos\alpha x$ par $e^{-\alpha x\sqrt{-1}}$, ce qui est permis, l’intégrale $\int_{-\infty}^{\infty}\frac{b^2+x^2}{\sin\alpha x}dx$, qui est composée d’éléments égaux deux à deux, mais de signes opposés, étant évidemment nulle. Nous%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{133}{VII}{113}\DHead{113}{\footnotesize NOTE SUR LES INTÉGRALES DÉFINIES.}\DSig{G. Lejeune Dirichlet’s Werke.}{15}}%
\Folio{L0133}{Volume I\enspace / \enspace VII}{contents-a}{\PrintNumber{L0133}{113}}%
avons donc:
\begin{equation*}
\tag*{(4)}
\int_{-\infty}^{\infty}\frac{e^{-\alpha x\sqrt{-1}}}{b^2+x^2}dx=\frac{\pi}{b}e^{-b\alpha}.
\end{equation*}

L’équation (3) subsistant pour toutes les valeurs réelles de $x$, on peut intégrer ses deux membres par rapport à cette quantité entre des limites quelconques, après les avoir multipliés par $dx$ et par une fonction quelconque de $x$. Si l’on multiplie les deux membres par $\frac{e^{-cx\sqrt{-1}}}{b^2+x^2}dx$ ($c$ étant réelle et positive et $b$ conservant sa signification précédente) et qu’on intègre ensuite depuis $x=-\infty$ jusqu’à $x=\infty$, on aura:
\[
\int_0^\infty e^{-ky}y^{p-1}\left(\int_{-\infty}^{\infty}\frac{e^{-(c+y)x\sqrt{-1}}}{b^2+x^2}dx\right)dy=\varGamma(p)\int_{-\infty}^{\infty}\frac{e^{-cx\sqrt{-1}}}{(k+x\sqrt{-1})^p}\cdot\frac{dx}{b^2+x^2}.
\]
Comme $c+y$ est positive ($y$ ne devant recevoir que des valeurs positives dans l’intégration relative à cette variable), on aura en vertu de la formule (4):
\[
\int_{-\infty}^{\infty}\frac{e^{-(c+y)x\sqrt{-1}}}{b^2+x^2}dx=\frac{\pi}{b}e^{-bc}e^{-by}.
\]
La substitution de cette valeur dans le premier membre le réduira à la quantité:
\[
\frac{\pi e^{-bc}}{b}\int_0^\infty e^{-(b+k)y}y^{p-1}dy,
\]
ou ce qui est la même chose d’après l’équation (2), la partie réelle de $b+k$ étant évidemment positive:
\[
\frac{\pi\varGamma(p)e^{-bc}}{b(b+k)^p}.
\]
Égalant cette quantité au second membre et effaçant le facteur $\varGamma(p)$ qui se trouvera commun aux deux membres, on aura définitivement:
\begin{equation*}
\tag*{(5)}
\int_{-\infty}^{\infty}\frac{e^{-cx\sqrt{-1}}}{(k+x\sqrt{-1})^p}\cdot\frac{dx}{b^2+x^2}=\frac{\pi e^{-bc}}{b(b+k)^p}.
\end{equation*}
En particularisant les constantes de cette formule, on obtiendra toutes celles dont il est question dans le Mémoire sur les intégrales définies que M. \textsc{Poisson} a inséré dans le 18\textsuperscript{ième} cahier du Journal de l’École Polytechnique.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{134}{VII}{114}\DHead{114}{\footnotesize NOTE SUR LES INTÉGRALES DEFINIES.}}%
\Folio{L0134}{Volume I\enspace / \enspace VII}{contents-a}{\PrintNumber{L0134}{114}}%
J’accentue maintenant les lettres $k$ et $p$ dans l’équation (3), je multiplie ses deux membres par la quantité qui se trouve sous le signe $\int$ dans la formule (5) et je les intègre ensuite depuis $x=-\infty$ jusqu’à $x=\infty$.

On effectuera la double intégration comme on l’a fait pour obtenir l’équation (5) avec la seule différence qu’au lieu de s’appuyer sur la formule (4), il faudra s’appuyer sur l’équation (5).

Tout calcul fait, on trouvera:
\[
\int_{-\infty}^{\infty}\frac{e^{-cx\sqrt{-1}}}{b^2+x^2}\cdot\frac{1}{(k+x\sqrt{-1})^p}\cdot\frac{1}{(k'+x\sqrt{-1})^{p'}}\,dx=\frac{\pi e^{-bc}}{b}\cdot\frac{1}{(b+k)^p}\cdot\frac{1}{(b+k')^{p'}}.
\]
En continuant de procéder ainsi, on arrivera à cette formule:
\begin{equation*}
\tag*{(6)}
\left\{
\begin{aligned}
&\int_{-\infty}^{\infty}\frac{e^{-cx\sqrt{-1}}}{b^2+x^2}\cdot\frac{1}{(k+x\sqrt{-1})^p}\cdot\frac{1}{(k'+x\sqrt{-1})^{p'}}\cdot\frac{1}{(k''+x\sqrt{-1})^{p''}}\Dcdots{3}\,dx\\
&\qquad\qquad=\frac{\pi e^{-bc}}{b}\cdot\frac{1}{(b+k)^p}\cdot\frac{1}{(b+k')^{p'}}\cdot\frac{1}{(b+k'')^{p''}}\Dcdots{3}
\end{aligned}
\right.
\end{equation*}
dans laquelle les facteurs:
\[
\frac{1}{(k+x\sqrt{-1})^p},\quad\frac{1}{(k'+x\sqrt{-1})^{p'}},\quad\frac{1}{(k''+x\sqrt{-1})^{p''}},\quad\Ddots{3}
\]
sont en nombre quelconque. Il faut se rappeler que $c$ désigne une quantité positive et que $b$, $k$, $p$, $k'$, $p'$, $k''$, $p''$, \Ddots{3} ou du moins les parties réelles de ces quantités sont également positives.

La formule (6) fournit un grand nombre de conséquences; je me contenterai d’en indiquer une seule.

Si l’on désigne par $h$ une quantité positive supérieure à l’unité, ou une quantité imaginaire ayant pour partie réelle une telle quantité, et par $x$ une quantité réelle quelconque, la partie réelle de la quantité $l(h+x\sqrt{-1})$ sera positive\DMark{*)}\PrintNote{L0134-1}{114}{\DMark{*)}\, Soit $h=m+n\sqrt{-1}$, $m$ et $n$ étant réelles et $m$ de plus positive et ${}>1$, la partie réelle de $l(h+x\sqrt{-1})$ ou ce qui revient au même, de $l[m+(n+x)\sqrt{-1}]$ sera $\frac{1}{2}l[m^2+(n+x)^2]$, valeur qui sera toujours positive, attendu que la quantité $m^2+(n+x)^2$ ne pourra jamais s’abaisser au-dessous de la quantité positive $m^2$, et à fortiori pas au dessous de l’unité, $m$ étant ${}>1$.}. On pourra par conséquent la mettre à la place de $k+\theta\sqrt{-1}$ dans la formule (2). On aura ainsi, en remplaçant de plus $p$ par $q$ ($q$ étant une quantité du même genre, c’est-à-dire soumise aux mêmes restrictions que $p$):%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{135}{VII}{115}\DHead{115}{\footnotesize NOTE SUR LES INTÉGRALES DÉFINIES.}\DSig{}{15\textsuperscript{*}}}%
\Folio{L0135}{Volume I\enspace / \enspace VII}{contents-a}{\PrintNumber{L0135}{115}}%
\begin{equation*}
\tag*{(7)}
\int_0^{\infty}e^{-yl(h+x\sqrt{-1})}y^{q-1}\,dy=\frac{\varGamma(q)}{[l(h+x\sqrt{-1})]^q},
\end{equation*}
ou si l’on écrit simplement $\dfrac{1}{(h+x\sqrt{-1})^y}$ à la place de $e^{-yl(h+x\sqrt{-1})}$:
\[
\int_0^{\infty}\frac{y^{q-1}}{(h+x\sqrt{-1})^y}\,dy=\frac{\varGamma(q)}{[l(h+x\sqrt{-1})]^q}.
\]
Je multiplie les deux membres de cette dernière équation par la quantité qui se trouve sous le signe $\int$ dans l’équation (6) et je les intègre ensuite depuis $x=-\infty$ jusqu’à $x=\infty$:
\begin{align*}
&\int_0^{\infty}y^{q-1}dy\left(\int_{-\infty}^{\infty}\frac{e^{-cx\sqrt{-1}}}{b^2+x^2}\cdot\frac{1}{(h+x\sqrt{-1})^y}\cdot\frac{1}{(k+x\sqrt{-1})^p}\cdot\frac{1}{(k'+x\sqrt{-1})^{p'}}\Dcdots{3}dx\right)\\
&\qquad=\varGamma(q)\int_{-\infty}^{\infty}\frac{e^{-cx\sqrt{-1}}}{b^2+x^2}\left(\frac{1}{(k+x\sqrt{-1})^p}\cdot\frac{1}{(k'+x\sqrt{-1})^{p'}}\Dcdots{3}\right)\frac{dx}{[l(h+x\sqrt{-1})]^q}.
\end{align*}
L’intégrale relative à $x$ du premier membre s’obtient au moyen de la formule (6), $y$ étant positive. En l’effectuant, le premier membre se réduira à:
\[
\frac{\pi e^{-bc}}{b}\cdot\frac{1}{(b+k)^p}\cdot\frac{1}{(b+k')^{p'}}\cdot\frac{1}{(b+k'')^{p''}}\Dcdots{3}\int_0^{\infty}\frac{y^{q-1}}{(b+h)^y}\,dy.
\]
Si l’on met dans cette quantité à la place de l’intégrale sa valeur:
\[
\frac{\varGamma(q)}{[l(b+h)]^q},
\]
qu’on l’égale au second membre de l’équation précédente et qu’on efface le facteur commun $\varGamma(q)$, on aura:
\begin{equation*}
\tag*{(8)}
\left\{
\begin{aligned}
&\int_{-\infty}^{\infty}\frac{e^{-cx\sqrt{-1}}}{b^2+x^2}\left(\frac{1}{(k+x\sqrt{-1})^p}\cdot\frac{1}{(k'+x\sqrt{-1})^{p'}}\Dcdots{3}\right)\frac{dx}{[l(h+x\sqrt{-1})]^q}\\
&\qquad\qquad=\frac{\pi e^{-bc}}{b}\left(\frac{1}{(b+k)^p}\cdot\frac{1}{(b+k')^{p'}}\Dcdots{3}\right)\frac{1}{[l(b+h)]^q}.
\end{aligned}
\right.
\end{equation*}
Si l’on accentue les lettres $h$ et $q$ dans la formule (7), qu’on multiplie les deux membres par la quantité qui se trouve sous le signe $\int$ dans l’équation (8) et qu’on les intègre ensuite depuis $x=-\infty$ jusqu’à $x=\infty$, on arrivera à une formule semblable à la formule (8), dans laquelle il y aura sous le signe $\int$ deux facteurs de la forme:
\[
\frac{1}{[l(h+x\sqrt{-1})]^q},\quad\frac{1}{[l(h'+x\sqrt{-1})]^{q'}}.
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{136}{VII}{116}\DHead{116}{\footnotesize NOTE SUR LES INTÉGRALES DÉFINIES.}}%
\Folio{L0136}{Volume I\enspace / \enspace VII}{contents-a}{\PrintNumber{L0136}{116}}%
\noindent On pourra introduire de cette manière un nombre quelconque de ces facteurs, ce qui donnera la formule
\begingroup\small
\begin{equation*}
\tag*{(9)}
\left\{
\begin{aligned}
&\int_{-\infty}^{\infty}\frac{e^{-cx\sqrt{-1}}}{b^2+x^2}\left(\frac{1}{(k+x\sqrt{-1})^p}\cdot\frac{1}{(k'+x\sqrt{-1})^{p'}}\Dcdots{3}\right)\left(\frac{1}{[l(h+x\sqrt{-1})]^q}\cdot\frac{1}{[l(h'+x\sqrt{-1})]^{q'}}\Dcdots{3}\right)dx\\
&\qquad\qquad=\frac{\pi e^{-bc}}{b}\left(\frac{1}{(b+k)^p}\cdot\frac{1}{(b+k')^{p'}}\Dcdots{3}\right)\left(\frac{1}{[l(b+h)]^q}\cdot\frac{1}{[l(b+h')]^{q'}}\Dcdots{3}\right)
\end{aligned}
\right.
\end{equation*}
\endgroup
dans laquelle on suppose $c$ positive, les parties réelles des quantités $b$; $k$, $k'$, $k''$, \Ddots{3}; $p$, $p'$, $p''$, \Ddots{3}; $q$, $q'$, $q''$, \Ddots{3}; $h$, $h'$, $h''$, \Ddots{3} également positives, et en outre les parties réelles des quantités de la dernière série $h$, $h'$, $h''$, \Ddots{3} supérieures à l’unité.

\DRule%
\par\endgroup%
\Needspace{.49\textheight}\bigskip%
\DMarkPage{L0137}{VIII. Convergence of trigonometric series}%
\begingroup%
\PrintInfo{\DPage{137}{VIII}{117}\DHead{}{}}%
\PrintInfo{\DPage{138}{VIII}{118}\DHead{}{}}%
\Folio{L0137}{Volume I\enspace / \enspace VIII}{contents-a}{\PrintNumber{L0137}{117}--\PrintNumber{L0138}{118}}%
\begin{center}
{\Large\textbf{SUR LA CONVERGENCE DES SÉRIES TRIGONOMÉTRIQUES QUI SERVENT A REPRÉSENTER UNE FONCTION ARBITRAIRE ENTRE DES LIMITES DONNÉES.}}
\end{center}

\begin{center}
{\small PAR}
\end{center}

\begin{center}
{\large M. G. LEJEUNE DIRICHLET,}\\
{\scriptsize PROF. DE MATH.}
\end{center}

\DBand{\textls{Crelle}, Journal für die reine und angewandte Mathematik, Bd. 4 p. 157---169.}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{139}{VIII}{119}\DHead{}{}}%
\Folio{L0139}{Volume I\enspace / \enspace VIII}{contents-a}{\PrintNumber{L0139}{119}}%
\begin{center}
\textbf{SUR LA CONVERGENCE DES SÉRIES TRIGONOMÉTRIQUES QUI SERVENT A REPRÉSENTER UNE FONCTION ARBITRAIRE ENTRE DES LIMITES DONNÉES.}
\end{center}

\DRule

Les séries de sinus et de cosinus, au moyen desquelles on peut représenter une fonction arbitraire dans un intervalle donné, jouissent entre autres propriétés remarquables de celle d’être convergentes. Cette propriété n’avait pas échappé au géomètre illustre qui a ouvert une nouvelle carrière aux applications de l’analyse, en y introduisant la manière d’exprimer les fonctions arbitraires dont il est question; elle se trouve énoncée dans le Mémoire qui contient ses premières recherches sur la chaleur. Mais personne, que je sache, n’en a donné jusqu’à présent une démonstration générale. Je ne connais sur cet objet qu’un travail dû à M. \textsc{Cauchy} et qui fait partie des Mémoires de l’Académie des sciences de Paris pour l’année 1823. L’auteur de ce travail avoue lui-même que sa démonstration se trouve en défaut pour certaines fonctions pour lesquelles la convergence est pourtant incontestable. Un examen attentif du Mémoire cité m’a porté à croire que la démonstration qui y est exposée n’est pas même suffisante pour les cas auxquels l’auteur la croit applicable. Je vais, avant d’entrer en matière, énoncer en peu de mots les objections auxquelles la démonstration de M. \textsc{Cauchy} me paraît sujette. La marche que ce géomètre célèbre suit dans cette recherche, exige que l’on considère les valeurs que la fonction $\varphi(x)$ qu’il s’agit de développer, obtient, lorsqu’on y remplace la variable $x$ par une quantité de la forme $u+v\sqrt{-1}$. La considération de ces valeurs semble étrangère à la question et l’on ne voit d’ailleurs pas bien ce que l’on doit entendre par le résultat d’une pareille substitution lorsque la fonction dans laquelle elle a lieu, ne peut pas être exprimée par une formule analytique. Je présente cette objection avec d’autant plus de confiance, que l’auteur me semble partager mon opinion sur ce point. Il insiste en effet dans plusieurs de ses ouvrages sur la nécessité de définir%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{140}{VIII}{120}\DHead{120}{\footnotesize SUR LA CONVERGENCE DES SÉRIES TRIGONOMÉTRIQUES.}}%
\Folio{L0140}{Volume I\enspace / \enspace VIII}{contents-a}{\PrintNumber{L0140}{120}}%
d’une manière précise le sens que l’on attache à une pareille substitution même lorsqu’elle est faite dans une fonction d’une loi analytique régulière; on trouve surtout dans le Mémoire qu’il a inséré dans le 19\textsuperscript{ième} cahier du Journal de l’École Polytechnique pag. 567 et suiv., des remarques sur les difficultés que font naître les quantités imaginaires placées sous des signes de fonctions arbitraires. Quoi qu’il en soit de cette première observation, la démonstration de M. \textsc{Cauchy} donne encore lieu à une autre objection qui paraît ne laisser aucun doute sur son insuffisance. La considération des quantités imaginaires conduit l’auteur à un résultat sur le décroissement des termes de la série, qui est loin de prouver que ces termes forment une suite convergente. Le résultat dont il s’agit peut être énoncé comme il suit, en supposant que l’intervalle considéré s’étend depuis zéro jusqu’à $2\pi$.

„Le rapport du terme dont le rang est $n$, à la quantité $A\frac{\sin nx}{n}$ ($A$ désignant une constante determinée, dépendante des valeurs extrêmes de la fonction) diffère de l’unité prise positivement d’une quantité qui diminue indéfiniment, à mesure que $n$ devient plus grand.“

De ce résultat et de ce que la série qui a $A\frac{\sin nx}{n}$ pour terme général, est convergente, l’auteur conclut que la série trigonométrique générale l’est également. Mais cette conclusion n’est pas permise, car il est facile de s’assurer que deux séries (du moins lorsque, comme il arrive ici, les termes n’ont pas tous le même signe) peuvent être l’une convergente, l’autre divergente, quoique le rapport de deux termes de même rang diffère aussi peu que l’on veut de l’unité prise positivement lorsque les termes sont d’un rang très avancé.

On en voit un exemple très simple dans les deux séries, ayant l’une pour terme général $\frac{(-1)^n}{\sqrt{n}}$, et l’autre $\frac{(-1)^n}{\sqrt{n}}\left(1+\frac{(-1)^n}{\sqrt{n}}\right)\cdot$ La première de ces séries est convergente, la seconde au contraire est divergente, car en la soustrayant de la première on obtient la série divergente:
\[
-1-\tfrac{1}{2}-\tfrac{1}{3}-\tfrac{1}{4}-\tfrac{1}{5}-\text{ etc.}
\]
et cependant le rapport de deux termes correspondants, qui est $1\pm\frac{1}{\sqrt{n}}$, converge vers l’unité à mesure que $n$ croît.

Je vais maintenant entrer en matière, en commençant par l’examen des cas les plus simples, auxquels tous les autres peuvent être ramenés. Désignons%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{141}{VIII}{121}\DHead{121}{\footnotesize SUR LA CONVERGENCE DES SÉRIES TRIGONOMÉTRIQUES.}\DSig{G. Lejeune Dirichlet’s Werke.}{16}}%
\Folio{L0141}{Volume I\enspace / \enspace VIII}{contents-a}{\PrintNumber{L0141}{121}}%
par $h$ un nombre positif inférieur ou tout au plus égal à $\frac{\pi}{2}$ et par $f(\beta)$ une fonction de $\beta$ qui reste continue entre les limites 0 et $h$; j’entends par là une fonction qui a une valeur finie et déterminée pour toute valeur de $\beta$ comprise entre 0 et $h$, et en outre telle que la différence $f(\beta+\varepsilon)-f(\beta)$ diminue sans limite lorsque $\varepsilon$ devient de plus en plus petit. Supposons encore que la fonction reste toujours positive entre les limites 0 et $h$ et qu’elle décroisse constamment depuis 0 jusqu’à $h$, en sorte que si $p$ et $q$ désignent deux nombres compris entre 0 et $h$, $f(p)-f(q)$ ait toujours un signe opposé à celui de $p-q$. Cela posé, considérons l’intégrale:
\begin{equation*}
\tag*{(1)}
\int_0^h\frac{\sin i\beta}{\sin\beta}f(\beta)d\beta
\end{equation*}
dans laquelle $\imath$ est une quantité positive, et voyons ce que cette intégrale deviendra à mesure que $\imath$ croît. Pour cela partageons-la en plusieurs autres prises la première depuis $\beta=0$ jusqu’à $\beta=\frac{\pi}{i}$, la seconde depuis $\beta=\frac{\pi}{i}$ jusqu’à $\beta=\frac{2\pi}{i}$, et ainsi de suite, l’avant-dernière ayant pour limites $(r-1)\frac{\pi}{i}$ et $\frac{r\pi}{i}$, et la dernière $\frac{r\pi}{i}$ et $h$, $\frac{r\pi}{i}$ désignant le plus grand multiple de $\frac{\pi}{i}$ qui soit contenu dans $h$. Il est facile de voir que ces intégrales nouvelles, dont le nombre est $r+1$, sont alternativement positives et négatives, la fonction placée sous le signe d’intégration étant évidemment toujours positive entre les limites de la première, négative entre les limites de la seconde et ainsi de suite. Il n’est pas moins facile de se convaincre que chacune d’elles est plus petite que la précédente, abstraction faite du signe. En effet $\nu$ désignant un entier $<r$, les expressions:
\[
\int_{(\nu-1)\frac{\pi}{i}}^{\frac{\nu\pi}{i}}\frac{\sin i\beta}{\sin\beta}f(\beta)d\beta\quad\text{et}\quad\int_{\frac{\nu\pi}{i}}^{(\nu+1)\frac{\pi}{i}}\frac{\sin i\beta}{\sin\beta}f(\beta)d\beta
\]
représentent deux intégrales consécutives. Remplaçons dans la seconde $\beta$ par $\frac{\pi}{i}+\beta$; elle se changera ainsi en celle-ci:
\[
\int_{(\nu-1)\frac{\pi}{i}}^{\frac{\nu\pi}{i}}\frac{\sin(i\beta+\pi)}{\sin\left(\beta+\frac{\pi}{i}\right)}f\left(\beta+\frac{\pi}{i}\right)d\beta
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{142}{VIII}{122}\DHead{122}{\footnotesize SUR LA CONVERGENCE DES SÉRIES TRIGONOMÉTRIQUES.}}%
\Folio{L0142}{Volume I\enspace / \enspace VIII}{contents-a}{\PrintNumber{L0142}{122}}%
\noindent ou ce qui revient au même:
\[
-\int_{(\nu-1)\frac{\pi}{i}}^{\frac{\nu\pi}{i}}\frac{\sin i\beta}{\sin\left(\beta+\frac{\pi}{i}\right)}f\left(\beta+\frac{\pi}{i}\right)d\beta.
\]
Les deux intégrales qu’il s’agit de comparer ayant ainsi les mêmes limites, on voit sans peine que la seconde a une valeur numérique inférieure à celle de la première. Il suffit pour cela de remarquer qu’il suit de la supposition faite sur la fonction $f(\beta)$:
\[
f\left(\frac{\pi}{i}+\beta\right)<f(\beta),
\]
et que d’un autre côté:
\[
\sin\left(\frac{\pi}{i}+\beta\right)>\sin\beta,
\]
les arcs $\beta$ et $\frac{\pi}{i}+\beta$ étant l’un et l’autre moindres que $\frac{\pi}{2}$, car il en résulte l’inégalité:
\[
\frac{f(\beta)}{\sin\beta}>\frac{f\left(\beta+\frac{\pi}{i}\right)}{\sin\left(\beta+\frac{\pi}{i}\right)},
\]
qui ayant lieu pour toutes les valeurs de $\beta$ intermédiaires entre les limites $(\nu-1)\frac{\pi}{i}$ et $\frac{\nu\pi}{i}$, fait voir, comme nous l’avons dit, que chaque intégrale est plus grande que celle qui la suit, abstraction faite du signe. Cette circonstance a lieu à fortiori, lorsqu’on compare l’avant-dernière à la dernière, attendu que la différence des limites $\frac{r\pi}{i}$ et $h$ de la dernière est inférieure à $\frac{\pi}{i}$, différence commune des limites de toutes les autres.

Examinons actuellement un peu plus en détail l’intégrale du rang $\nu$, qui est:
\[
\int_{(\nu-1)\frac{\pi}{i}}^{\frac{\nu\pi}{i}}\frac{\sin i\beta}{\sin\beta}f(\beta)d\beta.
\]

Comme la fonction de $\beta$ qui se trouve sous le signe $\int$ est le produit des facteurs $\frac{\sin i\beta}{\sin\beta}$ et $f(\beta)$, qui sont l’un et l’autre des fonctions continues de%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{143}{VIII}{123}\DHead{123}{\footnotesize SUR LA CONVERGENCE DES SÉRIES TRIGONOMÉTRIQUES.}\DSig{}{16\textsuperscript{*}}}%
\Folio{L0143}{Volume I\enspace / \enspace VIII}{contents-a}{\PrintNumber{L0143}{123}}%
$\beta$ entre les limites de l’intégration, et comme d’un autre côté le premier de ces facteurs conserve toujours le même signe entre ces mêmes limites, on conclura, en vertu d’un théorème connu, que l’intégrale considérée est égale à l’intégrale du premier facteur multipliée par une quantité comprise entre la valeur la plus grande et la valeur la plus petite de l’autre facteur. Le second facteur décroissant depuis la première limite jusqu’à la seconde, la quantité dont il s’agit est comprise entre $f\left(\frac{(\nu-1)\pi}{i}\right)$ et $f\left(\frac{\nu\pi}{i}\right)\cdot$ En la désignant par $\varrho_\nu$, notre intégrale sera équivalente à:
\[\varrho_\nu\int_{(\nu-1)\frac{\pi}{i}}^{\frac{\nu\pi}{i}}\frac{\sin i\beta}{\sin\beta}\,d\beta.\]

L’intégrale que renferme encore cette expression, dépend à la fois de $\nu$ et de $i$. Elle est positive ou négative selon que $\nu-1$ est pair ou impair; nous la désignerons désormais par $K_\nu$, abstraction faite du signe. Nous aurons bientôt besoin de connaître la limite vers laquelle elle converge, lorsque, $\nu$ restant invariable, $i$ devient de plus en plus grand. Pour découvrir cette limite, remplaçons $\beta$ par $\frac{\gamma}{i}$, $\gamma$ étant une nouvelle variable. Nous aurons ainsi:
\[\int_{(\nu-1)\pi}^{\nu\pi}\frac{\sin\gamma}{i\sin\left(\frac{\gamma}{i}\right)}\,d\gamma.\]
Sous cette forme, il est évident qu’elle converge vers la limite:
\[\int_{(\nu-1)\pi}^{\nu\pi}\frac{\sin\gamma}{\gamma}\,d\gamma,\]
que pour abréger nous désignerons par $k_\nu$, abstraction faite du signe.

On sait que l’intégrale $\int_0^\infty\frac{\sin\gamma}{\gamma}\,d\gamma$ a une valeur finie et égale à $\frac{\pi}{2}\cdot$ Cette intégrale peut être partagée en une infinité d’autres, prises la première depuis $\gamma=0$ jusqu’à $\gamma=\pi$, la seconde depuis $\gamma=\pi$ jusqu’à $\gamma=2\pi$, et ainsi de suite. Ces nouvelles intégrales sont alternativement positives et négatives, chacune d’elles a une valeur numérique inférieure à celle de la précédente, et celle du rang $\nu$ est $k_\nu$, abstraction faite du signe. La proposition qu’on vient de citer, revient donc à dire que la suite infinie:%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{144}{VIII}{124}\DHead{124}{\footnotesize SUR LA CONVERGENCE DES SÉRIES TRIGONOMÉTRIQUES.}}%
\Folio{L0144}{Volume I\enspace / \enspace VIII}{contents-a}{\PrintNumber{L0144}{124}}%
\begin{equation*}\tag*{(2)}
k_1-k_2+k_3-k_4+k_5-\text{ etc.}
\end{equation*}
\noindent est convergente et a une somme égale à $\frac{\pi}{2}\cdot$

Les termes de cette suite allant toujours en décroissant, il suit d’une proposition connue que la somme des $n$ premiers termes est supérieure ou inférieure à $\frac{\pi}{2}$, selon que $n$ est impair ou pair, et que cette somme qu’on peut désigner par $S_n$, diffère de $\frac{\pi}{2}$ d’une quantité moindre que le terme suivant $k_{n+1}$.

Reprenons actuellement l’intégrale (1) et cherchons à déterminer la limite vers laquelle elle converge lorsque $i$ croît indéfiniment. En faisant ainsi croître le nombre $i$, les intégrales dans lesquelles nous avons décomposé l’intégrale (1), changeront sans cesse de valeur en même temps que leur nombre augmentera; il s’agit de connaître le résultat de ce double changement lorsqu’il continue indéfiniment. Pour cela, prenons un nombre entier $m$ (qu’il soit supposé pair pour plus de simplicité) et supposons que le nombre $m$ reste invariable pendant que $i$ croît. Le nombre $r$, qui croît sans cesse avec $i$, finira bientôt par surpasser le nombre invariable $m$, quelque grand qu’on l’ait choisi.

Cela posé, partageons en deux groupes les intégrales dont la somme est équivalente à l’intégrale (1). Le premier groupe comprendra les $m$ premières de ces intégrales, et le second sera composé de toutes les suivantes. On aura pour la somme du premier groupe:
\begin{equation*}\tag*{(3)}
K_1\varrho_1-K_2\varrho_2+K_3\varrho_3-K_4\varrho_4+\Dcdots{3}-K_m\varrho_m
\end{equation*}
et le second, dont le nombre des termes croît sans cesse avec $i$, a pour premiers termes:
\begin{equation*}\tag*{(4)}
K_{m+1}\varrho_{m+1}-K_{m+2}\varrho_{m+2}+\Dcdots{4}
\end{equation*}

Considérons séparément ces deux groupes. Le nombre $i$ croissant indéfiniment, la somme (3) convergera vers une limite qu’il est facile de déterminer. En effet, les quantités $\varrho_1$, $\varrho_2$, $\Ddots{3}$, $\varrho_m$ qui sont comprises la première entre $f(0)$ et $f\left(\frac{\pi}{i}\right)$, la seconde entre $f\left(\frac{\pi}{i}\right)$ et $f\left(\frac{2\pi}{i}\right)$, et la dernière entre $f\left(\frac{(m-1)\pi}{i}\right)$ et $f\left(\frac{m\pi}{i}\right)$ convergent chacune vers la limite $f(0)$, lorsque, $m$ restant invariable, $i$ croît sans cesse. D’un autre côté nous avons vu que les quantités:
\[K_1,\quad K_2,\quad \Ddots{3},\quad K_m\]
convergent dans les mêmes circonstances respectivement vers les limites:
\[k_1,\quad k_2,\quad \Ddots{3},\quad k_m.\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{145}{VIII}{125}\DHead{125}{\footnotesize SUR LA CONVERGENCE DES SÉRIES TRIGONOMÉTRIQUES.}}%
\Folio{L0145}{Volume I\enspace / \enspace VIII}{contents-a}{\PrintNumber{L0145}{125}}%
\noindent Donc la somme (3) converge vers la limite:
\[(k_1-k_2+k_3-\Dcdots{3}-k_m)f(0)=S_m f(0),\]
ce qui veut dire que la différence entre la somme (3) et $S_m f(0)$ finira toujours, abstraction faite du signe, par être constamment inférieure à $\omega$, $\omega$ désignant une quantité positive aussi petite que l’on veut.

Considérons pareillement la somme (4), dont le nombre des termes augmente sans cesse. Ses termes étant alternativement positifs et negatifs, et chacun d’eux ayant une valeur numérique inférieure à celle du terme précédent, comme nous l’avons vu plus haut, en considérant les intégrales que ces termes représentent, il suit d’un principe connu\DMark{*)}\PrintNote{L0145-1}{125}{\DMark{*)}\, Le principe sur lequel nous nous appuyons peut être énoncé de cette manière.\par Les lettres $A$, $A'$, $A''$, \Ddots{3} désignant des quantités positives en nombre quelconque et telles que:
\[A>A'>A''>\text{ etc.},\]
la quantité:
\[A-A'+A''-A'''+\text{ etc.}\]
est positive et inférieure à $A$. Cela résulte immédiatement de ce que la quantité précédente peut être mise sous l’une et l’autre de ces deux formes:
\begin{gather*}
(A-A')+(A''-A''')+\text{ etc.},\\
A-(A'-A'')-(A'''-A^{\mathrm{IV}})-\text{ etc.}
\end{gather*}} que cette somme, quel que soit le nombre de ses termes, est positive comme son premier terme $K_{m+1}\varrho_{m+1}$ et a une valeur inférieure à celle de ce terme. Or ce premier terme convergeant vers la limite $k_{m+1}f(0)$, il s’ensuit que la somme (4) finira toujours par être inférieure à $k_{m+1}f(0)$ augmenté d’une quantité positive $\omega'$ aussi petite que l’on veut. En combinant ce résultat avec celui que nous avons obtenu sur la somme (3), il n’y a qu’un instant, on verra que l’intégrale (1) qui est la somme des expressions (3) et (4) finira toujours par différer de $S_m f(0)$ d’une quantité moindre, abstraction faite du signe, que $\omega+\omega'+k_{m+1}f(0)$, $\omega$ et $\omega'$ étant deux nombres d’une petitesse arbitraire. D’un autre côté $S_m$ diffère de $\frac{\pi}{2}$ d’une quantité numériquement inférieure à $k_{m+1}$; donc l’intégrale finira toujours par différer de $\frac{\pi}{2}f(0)$ d’une quantité moindre que $\omega+\omega'+2k_{m+1}f(0)$, abstraction faite du signe.

Comme $m$ peut être choisi tellement grand que $k_{m+1}$ soit moindre que toute grandeur donnée, il s’ensuit que l’intégrale (1) finira toujours, lorsque $i$ croît sans limite, par différer constamment de $\frac{\pi}{2}f(0)$ d’une quantité moindre, abstraction faite du signe, qu’un nombre aussi petit que l’on veut. Il est ainsi%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{146}{VIII}{126}\DHead{126}{\footnotesize SUR LA CONVERGENCE DES SÉRIES TRIGONOMÉTRIQUES.}}%
\Folio{L0146}{Volume I\enspace / \enspace VIII}{contents-a}{\PrintNumber{L0146}{126}}%
prouvé, que l’intégrale (1) converge vers la limite $\frac{\pi}{2}f(0)$ pour des valeurs croissantes de $i$.

Supposons maintenant que la fonction $f(\beta)$, au lieu d’être toujours décroissante depuis $0$ jusqu’à $h$, soit constante et égale à l’unité. On pourra dans ce cas déterminer la limite vers laquelle converge l’intégrale (1) par les mêmes considérations que nous venons d’employer; c’est ce qu’on voit tout de suite, en se rappelant que la démonstration précédente est fondée sur ce que les intégrales, dans lesquelles nous avons décomposé l’intégrale (1), forment une suite décroissante. Or ce décroissement tient à deux choses, au décroissement du facteur $f(\beta)$ et à l’accroissement du diviseur $\sin\beta$. Si $f(\beta)$ devient un nombre constant, l’accroissement de $\sin\beta$ suffira toujours pour rendre chaque intégrale de la série plus petite que la précédente. On trouvera ainsi, en supposant toujours $h$ positive et tout au plus égale à $\frac{\pi}{2}$, que l’intégrale $\int_0^h\frac{\sin i\beta}{\sin\beta}\,d\beta$ converge vers la limite $\frac{\pi}{2}\cdot$ Il suit de là que l’intégrale $\int_0^h c\,\frac{\sin i\beta}{\sin\beta}\,d\beta$, dans laquelle $c$ est une constante positive ou négative, converge vers la limite $c\,\frac{\pi}{2}\cdot$

Nous avons supposé que la fonction $f(\beta)$ était décroissante et positive entre les limites $0$ et $h$. La première circonstance ayant toujours lieu, c’est-à-dire la fonction étant telle que $f(p)-f(q)$ ait un signe contraire à celui de $p-q$ pour des valeurs $p$ et $q$ comprises entre $0$ et $h$, supposons que $f(\beta)$ ne soit pas toujours positive. On prendra alors une constante positive $c$ assez grande pour que $c+f(\beta)$ conserve toujours un signe positif depuis $\beta=0$ jusqu’à $\beta=h$. L’intégrale $\int_0^h f(\beta)\frac{\sin i\beta}{\sin\beta}\,d\beta$ étant égale à la différence de celles-ci:
\[\int_0^h[c+f(\beta)]\frac{\sin i\beta}{\sin\beta}\,d\beta\quad\text{et}\quad\int_0^h c\,\frac{\sin i\beta}{\sin\beta}\,d\beta,\]
sa limite sera la différence des limites vers lesquelles convergent ces dernières. Or ces dernières rentrent dans les cas précédemment examinés ($c+f(\beta)$ étant une fonction décroissante et positive) et convergent vers les limites $[c+f(0)]\frac{\pi}{2}$ et $c\,\frac{\pi}{2}$, d’où il suit que la première converge vers la limite $\frac{\pi}{2}f(0)$.

Considérons actuellement une fonction $f(\beta)$ croissante depuis $0$ jusqu’à $h$. Dans ce cas $-f(\beta)$ sera une fonction décroissante. L’intégrale%
\endgroup\ifhmode\space\fi%
\begingroup%
\begingroup\emergencystretch=5em%
\PrintInfo{\DPage{147}{VIII}{127}\DHead{127}{\footnotesize SUR LA CONVERGENCE DES SÉRIES TRIGONOMÉTRIQUES.}}%
\Folio{L0147}{Volume I\enspace / \enspace VIII}{contents-a}{\PrintNumber{L0147}{127}}%
$\int_0^h-f(\beta)\frac{\sin i\beta}{\sin\beta}\,d\beta$ convergera donc vers la limite $-\frac{\pi}{2}f(0)$, et par conséquent l’intégrale $\int_0^h f(\beta)\frac{\sin i\beta}{\sin\beta}\,d\beta$ vers la limite $\frac{\pi}{2}f(0)$.\par\endgroup

En réunissant ces résultats, on aura cet énoncé:
\begin{equation*}\tag*{(5)}
\left\{\begin{array}{@{}p{.78\linewidth}@{}}
„Quelle que soit la fonction $f(\beta)$, pourvu qu’elle reste continue entre les limites $0$ et $h$ $\left(h\text{ étant positive et tout au plus égale à }\frac{\pi}{2}\right)$, et qu’elle croisse ou qu’elle décroisse depuis la première de ces limites jusqu’à la seconde, l’intégrale $\int_0^h f(\beta)\frac{\sin i\beta}{\sin\beta}\,d\beta$ finira par différer constamment de $\frac{\pi}{2}f(0)$ d’une quantité moindre que tout nombre assignable, lorsqu’on y fait croître $i$ au delà de toute limite positive.“
\end{array}\right.
\end{equation*}

Désignons par $g$ un nombre positif différent de zéro et inférieur à $h$, et supposons que la fonction reste continue et croisse ou décroisse depuis $g$ jusqu’à $h$. L’intégrale $\int_g^h f(\beta)\frac{\sin i\beta}{\sin\beta}\,d\beta$ convergera alors vers une limite qu’il est facile de découvrir. On pourrait y parvenir par des considérations analogues à celles que nous avons appliquées à l’intégrale (1); mais il est plus simple de ramener ce nouveau cas à ceux que nous avons considérés dans ce qui précède. La fonction n’étant donnée que depuis $g$ jusqu’à $h$, reste entièrement arbitraire pour les valeurs de $\beta$ comprises entre $0$ et $g$. Supposons que l’on entende par $f(\beta)$, pour les valeurs de $\beta$ comprises entre $0$ et $g$, une fonction continue et croissante ou décroissante depuis $0$ jusqu’à $g$, selon que $f(\beta)$ croît ou décroît depuis $g$ jusqu’à $h$; supposons encore que $f(g-\varepsilon)$ diffère infiniment peu de $f(g+\varepsilon)$, si $\varepsilon$ décroît sans limite; ayant satisfait d’une manière quelconque à ces conditions, ce qu’on peut toujours faire d’une infinité de manières, la fonction $f(\beta)$ remplira depuis $0$ jusqu’à $h$ les conditions exprimées dans l’énoncé (5). Les intégrales:
\[\int_0^g f(\beta)\frac{\sin i\beta}{\sin\beta}\,d\beta\quad\text{et}\quad\int_0^h f(\beta)\frac{\sin i\beta}{\sin\beta}\,d\beta\]
convergeront donc l’une et l’autre vers la limite $\frac{\pi}{2}f(0)$. D’où l’on conclut que l’intégrale $\int_g^h f(\beta)\frac{\sin i\beta}{\sin\beta}\,d\beta$, qui est la différence des précédentes, a zéro pour limite.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{148}{VIII}{128}\DHead{128}{\footnotesize SUR LA CONVERGENCE DES SÉRIES TRIGONOMÉTRIQUES.}}%
\Folio{L0148}{Volume I\enspace / \enspace VIII}{contents-a}{\PrintNumber{L0148}{128}}%
Ce nouveau résultat peut être réuni en un seul énoncé avec celui que nous avons obtenu plus haut. On aura ainsi:
\begin{equation*}
\left\{\parbox{.84\linewidth}{„La lettre $h$ désignant une quantité positive tout au plus égale à $\frac{\pi}{2}$, et $g$ une quantité également positive et en outre inférieure à $h$, l’intégrale:
\par\smallskip\noindent\makebox[\linewidth][c]{$\displaystyle \int_{g}^{h}f(\beta)\frac{\sin i\beta}{\sin\beta}d\beta$}\par\smallskip\noindent 
dans laquelle la fonction $f(\beta)$ est continue entre les limites de l’intégration et a une marche toujours croissante ou toujours décroissante depuis $\beta=g$ jusqu’à $\beta=h$, convergera vers une certaine limite, lorsque le nombre $i$ devient de plus en plus grand. Cette limite est égale à zéro, le seul cas excepté où $g$ a une valeur nulle, dans ce cas elle a la valeur $\frac{\pi}{2}f(0)$.“}\right.
\tag*{(6)}
\end{equation*}

Il est évident que ce résultat ne serait que légèrement modifié, si la fonction $f(\beta)$ présentait une solution de continuité pour $\beta=g$ et $\beta=h$, c’est-à-dire si $f(g)$ était différent de $f(g+\varepsilon)$ et $f(h)$ de $f(h-\varepsilon)$, $\varepsilon$ désignant une quantité infiniment petite et positive, pourvu qu’alors les valeurs $f(g)$ et $f(h)$ ne fussent pas infinies. Il faudrait seulement dans ce cas remplacer $f(0)$ par $f(\varepsilon)$ dans l’énoncé précédent, ce qu’on peut faire encore même quand il n’y a pas de solution de continuité, attendu qu’alors $f(\varepsilon)$ est égale à $f(0)$.

Nous sommes maintenant en état de prouver la convergence des séries périodiques qui expriment des fonctions arbitraires entre des limites données. La marche que nous allons suivre nous conduira à établir la convergence de ces séries et à déterminer en même temps leurs valeurs. Soit $\varphi(x)$ une fonction de $x$, ayant une valeur finie et déterminée pour chaque valeur de $x$ comprise entre $-\pi$ et $\pi$, et supposons qu’il s’agisse de développer cette fonction en une série de sinus et de cosinus d’arcs multiples de $x$. La série qui résout cette question, est, comme l’on sait:
\begin{equation*}
\frac{1}{2\pi}\int\varphi(\alpha)d\alpha+\frac{1}{\pi}\left\{\begin{array}{l}
\displaystyle\cos x\int\varphi(\alpha)\cos\alpha\,d\alpha+\cos2x\int\varphi(\alpha)\cos2\alpha\,d\alpha+\Dcdots{3}\\
\displaystyle\sin x\int\varphi(\alpha)\sin\alpha\,d\alpha+\sin2x\int\varphi(\alpha)\sin2\alpha\,d\alpha+\Dcdots{3}
\end{array}\right\},
\tag*{(7)}
\end{equation*}
les intégrales qui déterminent les coefficients constants, étant prises depuis%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{149}{VIII}{129}\DHead{129}{\footnotesize SUR LA CONVERGENCE DES SÉRIES TRIGONOMÉTRIQUES.}\DSig{G. Lejeune Dirichlet’s Werke.}{17}}%
\Folio{L0149}{Volume I\enspace / \enspace VIII}{contents-a}{\PrintNumber{L0149}{129}}%
$\alpha=-\pi$ jusqu’à $\alpha=\pi$, et $x$ désignant une quantité quelconque comprise entre $-\pi$ et $\pi$ (\textit{Théorie de la Chaleur}, No.\ 232 et suiv.).

Considérons les $2n+1$ premiers termes de cette série ($n$ étant un nombre entier) et voyons vers quelle limite converge la somme de ces termes, lorsque $n$ devient de plus en plus grand. Cette somme peut être mise sous la forme suivante:
\[\frac{1}{\pi}\int_{-\pi}^{+\pi}\varphi(\alpha)d\alpha[\tfrac{1}{2}+\cos(\alpha-x)+\cos2(\alpha-x)+\Dcdots{3}+\cos n(\alpha-x)],\]
ou en sommant la suite de cosinus:
\begin{equation*}
\frac{1}{\pi}\int_{-\pi}^{+\pi}\varphi(\alpha)\frac{\sin(n+\frac{1}{2})(\alpha-x)}{2\sin\frac{1}{2}(\alpha-x)}d\alpha.
\tag*{(8)}
\end{equation*}

Tout se réduit maintenant à déterminer la limite dont cette intégrale approche sans cesse, lorsque $n$ croît indéfiniment. Pour cela nous la partagerons en deux autres prises l’une depuis $-\pi$ jusqu’à $x$, l’autre depuis $x$ jusqu’à $\pi$. Si l’on remplace dans la première $\alpha$ par $x-2\beta$, et dans la seconde $\alpha$ par $x+2\beta$, $\beta$ étant une nouvelle variable, ces deux intégrales se changeront en celles-ci, abstraction faite du facteur $\frac{1}{\pi}$:
\begin{equation*}
\int_{0}^{\frac{1}{2}(\pi+x)}\frac{\sin(2n+1)\beta}{\sin\beta}\varphi(x-2\beta)d\beta\quad\text{et}\quad\int_{0}^{\frac{1}{2}(\pi-x)}\frac{\sin(2n+1)\beta}{\sin\beta}\varphi(x+2\beta)d\beta.
\tag*{(9)}
\end{equation*}

Considérons la seconde de ces deux intégrales. La quantité $x$ étant inférieure ou tout au plus égale à $\pi$, abstraction faite du signe, $\frac{1}{2}(\pi-x)$ ne pourra tomber hors des limites 0 et $\pi$. Si $\frac{1}{2}(\pi-x)=0$, ce qui a lieu lorsque $x=\pi$, l’intégrale est nulle quel que soit $n$; dans tous les autres cas elle convergera pour des valeurs croissantes de $n$ vers une limite que nous allons déterminer. Supposons d’abord $\frac{1}{2}(\pi-x)$ inférieure ou tout au plus égale à $\frac{\pi}{2}$, et remarquons que la fonction $\varphi(x+2\beta)$ peut présenter plusieurs solutions de continuité depuis $\beta=0$ jusqu’à $\beta=\frac{1}{2}(\pi-x)$, et qu’elle peut aussi avoir plusieurs maxima et minima dans ce même intervalle. Désignons par $l$, $l'$, $l''$, \Ddots{3}, $l^{(\nu)}$, rangées selon l’ordre de leur grandeur, les différentes valeurs de $\beta$ qui présentent l’une ou l’autre de ces circonstances, et décomposons notre intégrale en plusieurs autres prises respectivement entre les limites:
\[0\text{ et }l,\quad l\text{ et }l',\quad l'\text{ et }l'',\quad\Ddots{3},\quad l^{(\nu)}\text{ et }\tfrac{1}{2}(\pi-x).\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{150}{VIII}{130}\DHead{130}{\footnotesize SUR LA CONVERGENCE DES SÉRIES TRIGONOMÉTRIQUES.}}%
\Folio{L0150}{Volume I\enspace / \enspace VIII}{contents-a}{\PrintNumber{L0150}{130}}%
\noindent Toutes ces intégrales se trouveront dans le cas de l’énoncé (6). Elles convergeront donc toutes vers la limite zéro à mesure que $n$ croît, à l’exception de la première qui converge vers la limite $\frac{\pi}{2}\varphi(x+\varepsilon)$, $\varepsilon$ étant un nombre infiniment petit et positif. Si $\frac{1}{2}(\pi-x)$ était supérieure à $\frac{1}{2}\pi$, ce qui arrivera lorsque $x$ a une valeur négative, on partagerait l’intégrale en deux autres, l’une prise depuis $\beta=0$ jusqu’à $\beta=\frac{1}{2}\pi$, l’autre depuis $\beta=\frac{1}{2}\pi$ jusqu’à $\beta=\frac{1}{2}(\pi-x)$. La première de ces nouvelles intégrales se trouvera dans le même cas que celle que nous venons de considérer, elle convergera donc vers la limite $\frac{\pi}{2}\varphi(x+\varepsilon)$. Quant à la seconde, on peut la changer en celle-ci, en y remplaçant $\beta$ par $\pi-\gamma$, $\gamma$ étant une nouvelle variable:
\[\int_{\frac{1}{2}(\pi+x)}^{\frac{1}{2}\pi}\varphi(x+2\pi-2\gamma)\frac{\sin(2n+1)(\pi-\gamma)}{\sin(\pi-\gamma)}d\gamma,\]
ou ce qui revient au même, $n$ étant un entier:
\[\int_{\frac{1}{2}(\pi+x)}^{\frac{1}{2}\pi}\varphi(x+2\pi-2\gamma)\frac{\sin(2n+1)\gamma}{\sin\gamma}d\gamma.\]
Elle a ainsi une forme analogue à celle de la précédente; en la décomposant comme précédemment en plusieurs autres, on verra qu’elle converge vers la limite zéro, le seul cas excepté, où $\frac{1}{2}(\pi+x)$ a une valeur nulle, c’est-à-dire lorsque $x=-\pi$; dans ce cas elle approche continuellement de la limite $\varphi(\pi-\varepsilon)$, $\varepsilon$ ayant toujours la même signification. En résumant tout ce qui précède, on trouvera que la seconde des intégrales (9) est nulle lorsque $x=\pi$, qu’elle converge vers la limite $\frac{\pi}{2}[\varphi(\pi-\varepsilon)+\varphi(-\pi+\varepsilon)]$ lorsque $x=-\pi$, et que dans tous les autres cas elle approche continuellement de la limite $\frac{\pi}{2}\varphi(x+\varepsilon)$.

La première des intégrales (9) est entièrement analogue à la seconde; en y appliquant des considérations semblables, on trouvera qu’elle est nulle lorsque $x=-\pi$, qu’elle converge vers la limite $\frac{\pi}{2}[\varphi(\pi-\varepsilon)+\varphi(-\pi+\varepsilon)]$ lorsque $x=\pi$ et que dans tous les autres cas elle a pour limite $\frac{\pi}{2}\varphi(x-\varepsilon)$. Connaissant ainsi les limites de chacune des intégrales (9), il est facile de%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{151}{VIII}{131}\DHead{131}{\footnotesize SUR LA CONVERGENCE DES SÉRIES TRIGONOMÉTRIQUES.}\DSig{}{17\textsuperscript{*}}}%
\Folio{L0151}{Volume I\enspace / \enspace VIII}{contents-a}{\PrintNumber{L0151}{131}}%
trouver la limite dont l’intégrale (8) approche sans cesse, lorsque $n$ devient de plus en plus grand; il suffit pour cela de se rappeler que cette intégrale est égale à la somme des intégrales (9) divisée par $\pi$. Or, l’intégrale (8) étant équivalente à la somme des $2n+1$ premiers termes de la série (7), il est prouvé que cette série est convergente, et l’on trouve au moyen des résultats précédents qu’elle est égale à:
\[\tfrac{1}{2}[\varphi(x+\varepsilon)+\varphi(x-\varepsilon)]\]
pour toute valeur de $x$ comprise entre $-\pi$ et $\pi$, et que pour chacune des valeurs extrêmes $\pi$ et $-\pi$, elle est égale à:
\[\tfrac{1}{2}[\varphi(\pi-\varepsilon)+\varphi(-\pi+\varepsilon)].\]

L’exposé précédent embrasse tous les cas; il se simplifie lorsque la valeur de $x$ qu’on considère n’est pas une de celles qui présentent une solution de continuité. En effet les quantités $\varphi(x+\varepsilon)$ et $\varphi(x-\varepsilon)$ étant alors l’une et l’autre équivalentes à $\varphi(x)$, on voit que la série a pour valeur $\varphi(x)$.

Les considérations précédentes prouvent d’une manière rigoureuse que, si la fonction $\varphi(x)$, dont toutes les valeurs sont supposées finies et déterminées, ne présente qu’un nombre fini de solutions de continuité entre les limites $-\pi$ et $\pi$, et si en outre elle n’a qu’un nombre déterminé de maxima et de minima entre ces mêmes limites, la série (7), dont les coefficients sont des intégrales définies dépendantes de la fonction $\varphi(x)$, est convergente et a une valeur généralement exprimée par:
\[\tfrac{1}{2}[\varphi(x+\varepsilon)+\varphi(x-\varepsilon)],\]
où $\varepsilon$ désigne un nombre infiniment petit. Il nous resterait à considérer les cas où les suppositions que nous avons faites sur le nombre des solutions de continuité et sur celui des valeurs maxima et minima cessent d’avoir lieu. Ces cas singuliers peuvent être ramenés à ceux que nous venons de considérer. Il faut seulement, pour que la série (8) présente un sens lorsque les solutions de continuité sont en nombre infini, que la fonction $\varphi(x)$ remplisse la condition suivante.

Il est nécessaire qu’alors la fonction $\varphi(x)$ soit telle que, si l’on désigne par $a$ et $b$ deux quantités quelconques comprises entre $-\pi$ et $\pi$, on puisse toujours placer entre $a$ et $b$ d’autres quantités $r$ et $s$ assez rapprochées pour que la fonction reste continue dans l’intervalle de $r$ à $s$. On sentira%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{152}{VIII}{132}\DHead{132}{\footnotesize SUR LA CONVERGENCE DES SÉRIES TRIGONOMÉTRIQUES.}}%
\Folio{L0152}{Volume I\enspace / \enspace VIII}{contents-a}{\PrintNumber{L0152}{132}}%
facilement la nécessité de cette restriction en considérant que les différents termes de la série sont des intégrales définies et en remontant à la notion fondamentale des intégrales. On verra alors que l’intégrale d’une fonction ne signifie quelque chose qu’autant que la fonction satisfait à la condition précédemment énoncée. On aurait un exemple d’une fonction qui ne remplit pas cette condition, si l’on supposait $\varphi(x)$ égale à une constante déterminée $c$ lorsque la variable $x$ obtient une valeur rationnelle, et égale à une autre constante $d$, lorsque cette variable est irrationnelle. La fonction ainsi définie a des valeurs finies et déterminées pour toute valeur de $x$, et cependant on ne saurait la substituer dans la série, attendu que les différentes intégrales qui entrent dans cette série, perdraient toute signification dans ce cas. La restriction que je viens de préciser, et celle de ne pas devenir infinie, sont les seules auxquelles la fonction $\varphi(x)$ soit sujette et tous les cas qu’elles n’excluent pas peuvent être ramenés à ceux que nous avons considérés dans ce qui précède. Mais la chose, pour être faite avec toute la clarté qu’on peut désirer, exige quelques détails liés aux principes fondamentaux de l’analyse infinitésimale et qui seront exposés dans une autre note, où je m’occuperai aussi de quelques autres propriétés assez remarquables de la série (7).

Berlin, Janvier 1829.

\DRule%
\par\endgroup%
\Needspace{.49\textheight}\bigskip%
\DMarkPage{L0153}{IX. Sine and cosine series}%
\begingroup%
\PrintInfo{\DPage{153}{IX}{133}\DHead{}{}}%
\PrintInfo{\DPage{154}{IX}{134}\DHead{}{}}%
\Folio{L0153}{Volume I\enspace / \enspace IX}{contents-a}{\PrintNumber{L0153}{133}--\PrintNumber{L0154}{134}}%
\begin{center}
{\Large ÜBER DIE DARSTELLUNG GANZ WILLKÜRLICHER FUNCTIONEN DURCH SINUS- UND COSINUSREIHEN.\par}

\smallskip

{\footnotesize VON\par}

\smallskip

G. LEJEUNE DIRICHLET.
\end{center}

\DBand{Repertorium der Physik, unter Mitwirkung der Herren \textls{Lejeune Dirichlet}, \textls{Jacobi}, \textls{Neumann}, \textls{Riess}, \textls{Strehlke}, herausgegeben von \textls{Heinrich Wilhelm Dove} und \textls{Ludwig Moser}.\\ Bd. I, 1837, S. 152---174.}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{155}{IX}{135}\DHead{}{}}%
\Folio{L0155}{Volume I\enspace / \enspace IX}{contents-a}{\PrintNumber{L0155}{135}}%
\begin{center}
{\large ÜBER DIE DARSTELLUNG GANZ WILLKÜRLICHER\\
FUNCTIONEN DURCH SINUS- UND COSINUSREIHEN.\par}
\end{center}
\DRule

Die merkwürdigen Reihen, welche in einem bestimmten Intervalle Functionen darstellen, welche ganz gesetzlos sind oder in verschiedenen Theilen dieses Intervalls ganz verschiedenen Gesetzen folgen, haben seit der Begründung der mathematischen Wärmelehre durch \textsc{Fourier} so zahlreiche Anwendungen in der analytischen Behandlung physikalischer Probleme gefunden, dass es zweckmässig erscheint, die für die folgenden Bände dieses Werkes bestimmten Auszüge aus den neuesten Arbeiten über einige Theile der mathematischen Physik durch die Entwickelung einiger der wichtigsten dieser Reihen einzuleiten.

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 1.
\end{center}

Man denke sich unter $a$ und $b$ zwei feste Werthe und unter $x$ eine veränderliche Grösse, welche nach und nach alle zwischen $a$ und $b$ liegenden Werthe annehmen soll. Entspricht nun jedem $x$ ein einziges, endliches $y$, und zwar so, dass, während $x$ das Intervall von $a$ bis $b$ stetig durchläuft, $y=f(x)$ sich ebenfalls allmählich verändert, so heisst $y$ eine stetige oder continuirliche\DMark{*)}\PrintNote{L0155-1}{135}{\DMark{*)}\, Da im Folgenden nur von stetigen Functionen die Rede sein wird, so kann der Zusatz ohne Nachtheil wegbleiben.} Function von $x$ für dieses Intervall. Es ist dabei gar nicht nöthig, dass $y$ in diesem ganzen Intervalle nach demselben Gesetze von $x$ abhängig sei, ja man braucht nicht einmal an eine durch mathematische Operationen ausdrückbare Abhängigkeit zu denken. Geometrisch dargestellt, d. h. $x$ und $y$ als Abscisse und Ordinate gedacht, erscheint eine stetige Function als eine zusammenhängende Curve, von der jeder zwischen $a$ und $b$ enthaltenen Abscisse nur ein Punkt entspricht. Diese Definition schreibt den einzelnen Theilen der Curve kein gemeinsames Gesetz vor; man kann sich dieselbe aus den verschiedenartigsten Theilen zusammengesetzt oder ganz gesetzlos gezeichnet denken. Es%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{156}{IX}{136}\DHead{136}{\footnotesize ÜBER DIE DARSTELLUNG GANZ WILLKÜRLICHER FUNCTIONEN}}%
\Folio{L0156}{Volume I\enspace / \enspace IX}{contents-a}{\PrintNumber{L0156}{136}}%
geht hieraus hervor, dass eine solche Function für ein Intervall als vollständig bestimmt nur dann anzusehen ist, wenn sie entweder für den ganzen Umfang desselben graphisch gegeben ist, oder mathematischen, für die einzelnen Theile desselben geltenden Gesetzen unterworfen wird. So lange man über eine Function nur für einen Theil des Intervalls bestimmt hat, bleibt die Art ihrer Fortsetzung für das übrige Intervall ganz der Willkür überlassen.

Es seien $A$ und $B$ die Endpunkte von $a$ und $b$, und $\alpha\gamma\beta$ die der Function $f(x)$ entsprechende Curve, so ist klar, dass mit dieser Function auch der Flächenraum $A\alpha\gamma\beta B$ bestimmt ist, welcher von den Ordinaten $A\alpha$, $B\beta$, dem Stück $AB$ der Abscissenachse und der Curve $\alpha\gamma\beta$ begrenzt wird, wenn er sich gleich nicht immer genau angeben lässt. Dieser Raum heisst bekanntlich auch das bestimmte Integral der Function $f(x)$, von $a$ bis $b$ oder zwischen den Grenzen $a$ und $b$ genommen, und wird durch $\int\limits_a^b f(x)\,dx$ bezeichnet. Der Ursprung dieses Zeichens liegt in der Art, wie die Infinitesimalrechnung einen Flächenraum oder ein solches Integral betrachtet. Wird die Linie $AB=b-a$, in eine Anzahl $n$ gleicher Theile zerlegt, deren gemeinschaftlicher Werth $=\dfrac{b-a}{n}=\delta$, und werden durch $\alpha$ und die Endpunkte der den Theilungspunkten 1, 2, 3, \Ddots{3} entsprechenden Ordinaten, Parallelen mit der Abscissenachse gezogen, so entstehen $n$ Rechtecke, deren Summe:
\begin{equation*}\tag*{(1)}
\delta f(a)+\delta f(a+\delta)+\delta f(a+2\delta)+\Dcdots{3}+\delta f(a+(n-1)\delta),
\end{equation*}
wie sich leicht streng beweisen lässt, und wie es auch schon die blosse Anschauung ergiebt, bei unaufhörlichem Wachsen der Anzahl $n$ zuletzt in den Flächenraum $A\alpha\gamma\beta B$ übergeht, d. h. man kann $n$ immer so gross wählen, dass die Summe (1) von diesem Raum um weniger verschieden sein wird, als eine noch so kleine, vorher bestimmte Grösse. Nimmt man $b-a$ und also auch $\delta$ als positiv an, so erscheinen offenbar die in (1) enthaltenen Rechtecke als positiv oder negativ, je nachdem sie auf der Seite der positiven oder der negativen $y$ liegen. Umgekehrt verhält es sich, wenn $b-a$ negativ ist. Es geht also hieraus hervor, dass ein bestimmtes Integral $\int\limits_a^b f(x)\,dx$ (wenn man dieses als den Grenzwerth betrachtet, welchen (1) für ein unendliches $n$ annimmt) nur insofern als Flächenraum angesehen werden kann, als man bei letzterem die Theile, welche auf entgegengesetzten Seiten der Abscissenachse liegen,%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{157}{IX}{137}\DHead{137}{\footnotesize DURCH SINUS- UND COSINUSREIHEN.}\DSig{G. Lejeune Dirichlet’s Werke.}{18}}%
\Folio{L0157}{Volume I\enspace / \enspace IX}{contents-a}{\PrintNumber{L0157}{137}}%
entgegengesetzt und zwar die auf der Seite der positiven $y$ liegenden als positiv oder negativ nimmt, je nachdem $b$ grösser oder kleiner als $a$ ist.

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 2.
\end{center}

Aus der Definition des bestimmten Integrals als Grenzwerth von (1) oder als Flächenraum mit der eben angegebenen Modification folgen fast unmittelbar mehrere Eigenschaften, die ich hier zusammenstelle, um mich im Folgenden leichter darauf berufen zu können; $c$ bezeichnet, wie $a$ und $b$, eine Constante.
\begin{gather*}
\tag*{(2)}\int\limits_a^b f(x)\,dx=-\int\limits_b^a f(x)\,dx,\\
\tag*{(3)}\int\limits_a^b cf(x)\,dx=c\int\limits_a^b f(x)\,dx,\\
\tag*{(4)}\int\limits_a^b f(x)\,dx=\int\limits_{a+c}^{b+c} f(x-c)\,dx,\\
\tag*{(5)}\int\limits_a^b f(x)\,dx=\frac{1}{c}\int\limits_{ac}^{bc} f\left(\frac{x}{c}\right)dx,\\
\tag*{(6)}\int\limits_a^b [f(x)\pm F(x)]\,dx=\int\limits_a^b f(x)\,dx\pm\int\limits_a^b F(x)\,dx,
\end{gather*}
\begin{equation*}\tag*{(7)}
\left\{\begin{array}{@{}p{.82\linewidth}@{}}
Hat $f(x)$ zwischen $x=a$ und $x=b$ immer dasselbe Zeichen, so ist $\int\limits_a^b f(x)\,dx$ positiv oder negativ, je nachdem jenes Zeichen dem von $b-a$ gleich oder entgegengesetzt ist.
\end{array}\right.
\end{equation*}
\begin{equation*}\tag*{(8)}
\left\{\begin{array}{@{}p{.82\linewidth}@{}}
Das Integral $\int\limits_a^b\varphi(x)F(x)\,dx$ liegt immer zwischen $M\int\limits_a^b F(x)\,dx$ und $N\int\limits_a^b F(x)\,dx$, wenn $F(x)$ innerhalb der Grenzen $a$ und $b$ sein Zeichen nicht ändert und $M$ und $N$ respective den grössten und kleinsten Werth\DMark{*)} bezeichnen, den $\varphi(x)$ in dem genannten Intervall erhält.
\end{array}\right.
\end{equation*}\PrintNote{L0157-1}{137}{\DMark{*)}\, Es ist wohl zu bemerken, dass hier bei der Vergleichung zweier Werthe hinsichtlich ihrer Grösse auf die Zeichen Rücksicht genommen wird; $r$ heisst grösser als $s$, oder geschrieben: $r>s$, wenn die algebraische Differenz $r-s$ positiv ist.}

Dieser Satz, welcher im Folgenden häufig Anwendung findet, ist leicht aus den vorhergehenden abzuleiten. Nach den über $M$ und $N$ gemachten%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{158}{IX}{138}\DHead{138}{\footnotesize ÜBER DIE DARSTELLUNG GANZ WILLKÜRLICHER FUNCTIONEN}}%
\Folio{L0158}{Volume I\enspace / \enspace IX}{contents-a}{\PrintNumber{L0158}{138}}%
Voraussetzungen bleiben:
\[
M-\varphi(x),\quad \varphi(x)-N
\]
zwischen $x=a$ und $x=b$ stets positiv;
\[
[M-\varphi(x)]F(x),\quad [\varphi(x)-N]F(x)
\]
sind daher in diesem Intervall entweder beide immer positiv oder beide immer negativ, woraus vermöge (7) folgt, dass die Integrale:
\[
\int\limits_a^b [M-\varphi(x)]F(x)\,dx,\quad \int\limits_a^b [\varphi(x)-N]F(x)\,dx
\]
gleiche Zeichen haben. Werden diese Integrale nach (6) und (3) in die Form:
\[
M\int\limits_a^b F(x)\,dx-\int\limits_a^b \varphi(x)F(x)\,dx,\quad \int\limits_a^b \varphi(x)F(x)\,dx-N\int\limits_a^b F(x)\,dx
\]
gebracht, so ist die Behauptung bewiesen.
\begin{equation*}\tag*{(9)}
\left\{\begin{array}{l}
\text{Liegt $c$ zwischen $a$ und $b$, so ist:}\\[1ex]
\qquad\qquad\displaystyle\int\limits_a^b f(x)\,dx=\int\limits_a^c f(x)\,dx+\int\limits_c^b f(x)\,dx.
\end{array}\right.
\end{equation*}
Dieser Satz sagt nichts anderes, als dass der Flächenraum $\int\limits_a^b f(x)\,dx$ durch die der Abscisse $c$ entsprechende Ordinate in zwei andere Flächenräume zerlegt wird. Man kann durch wiederholte Anwendung desselben jedes Integral in eine beliebige Anzahl anderer Integrale zerlegen.

Es geht z. B. daraus hervor,
\begin{equation*}\tag*{(10)}
\left\{\begin{array}{@{}p{.82\linewidth}@{}}
dass $\int\limits_0^{\frac{\pi}{2}}\cos2mx\,dx=0$, wenn $m$ irgend eine von 0 verschiedene ganze Zahl bezeichnet.
\end{array}\right.
\end{equation*}
Zerlegt man nämlich diesen Flächenraum in $2m$ andere zwischen den Grenzen:
\[
0\ \text{und}\ \frac{\pi}{4m},\quad \frac{\pi}{4m}\ \text{und}\ \frac{2\pi}{4m},\quad \frac{2\pi}{4m}\ \text{und}\ \frac{3\pi}{4m},\quad \Ddots{3},\quad \frac{(2m-1)\pi}{4m}\ \text{und}\ \frac{2m\pi}{4m},
\]
so sieht man leicht, dass der erste dem zweiten, der dritte dem vierten u. s. w. gleich und entgegengesetzt ist.

Endlich ist für das Folgende noch die Kenntniss der Summe $z$ der endlichen Reihe:
\[
z=\cos\vartheta+\cos2\vartheta+\Dcdots{3}+\cos n\vartheta
\]
erforderlich. Um zur Bestimmung derselben zu gelangen, multiplicire man die%
\endgroup\ifhmode\space\fi%
\begingroup%
\begingroup\emergencystretch=5em%
\PrintInfo{\DPage{159}{IX}{139}\DHead{139}{\footnotesize DURCH SINUS- UND COSINUSREIHEN.}\DSig{}{18\textsuperscript{*}}}%
\Folio{L0159}{Volume I\enspace / \enspace IX}{contents-a}{\PrintNumber{L0159}{139}}%
Gleichung mit $2\cos\vartheta$ und verwandle die Cosinusproducte nach der bekannten Formel $2\cos\beta\cos\gamma=\cos(\beta-\gamma)+\cos(\beta+\gamma)$ in Summen. Man erhält so:\par\endgroup
\begin{align*}
2z\cos\vartheta={}&\qquad1+\cos\vartheta+\cos2\vartheta+\Dcdots{3}+\cos(n-1)\vartheta\\
&+\cos2\vartheta+\cos3\vartheta+\cos4\vartheta+\Dcdots{3}+\cos(n+1)\vartheta.
\end{align*}
Die Vergleichung der oberen Horizontalreihe mit der durch $z$ bezeichneten Reihe ergiebt für dieselbe:
\[z+1-\cos n\vartheta;\]
eben so findet man für die untere:
\[z-\cos\vartheta+\cos(n+1)\vartheta.\]
Werden beide Werthe eingesetzt, so kommt:
\[2z\cos\vartheta=2z+1-\cos\vartheta+\cos(n+1)\vartheta-\cos n\vartheta:\]
Bringt man $2z$ auf die andere Seite und dividirt durch $2(\cos\vartheta-1)$, so folgt:
\[z=-\frac{1}{2}+\frac{\cos n\vartheta-\cos(n+1)\vartheta}{2(1-\cos\vartheta)}.\]
Dieser Ausdruck für $z$ wird vereinfacht, wenn man $2\sin^2\frac{1}{2}\vartheta$ für $1-\cos\vartheta$ und $2\sin\frac{1}{2}\vartheta\sin(n+\frac{1}{2})\vartheta$ für $\cos n\vartheta-\cos(n+1)\vartheta$ einführt und den gemeinschaftlichen Factor $2\sin\frac{1}{2}\vartheta$ weglässt. Man findet so:
\begin{equation*}\tag*{(11)}
\cos\vartheta+\cos2\vartheta+\Dcdots{3}+\cos n\vartheta=-\frac{1}{2}+\frac{\sin(n+\frac{1}{2})\vartheta}{2\sin\frac{1}{2}\vartheta}.
\end{equation*}

\par\Needspace{6\baselineskip}%
\begin{center}
\S.~3.
\end{center}

Verschiedene Aufgaben der mathematischen Physik erfordern die Darstellung einer für das Intervall von 0 bis $\pi$ ganz willkürlich gegebenen Function $f(x)$ durch eine unendliche Reihe von folgender Form:
\[a_1\sin x+a_2\sin2x+a_3\sin3x+\Dcdots{3},\]
wo $a_1$, $a_2$, $a_3$, \Ddots{3} von $x$ unabhängige Grössen bezeichnen. Der natürlichste Weg zu der verlangten Reihenentwicklung scheint der sogenannte Uebergang vom Endlichen zum Unendlichen zu sein. Man denke sich nämlich zunächst die Reihe aus einer endlichen Anzahl $(n-1)$ von Gliedern bestehend, d.~h. man betrachte den Ausdruck:
\[a_1\sin x+a_2\sin2x+\Dcdots{3}+a_{n-1}\sin(n-1)x.\]

Die darin enthaltenen willkürlichen $n-1$ Coefficienten $a_1$, $a_2$, \Ddots{3}, $a_{n-1}$ lassen sich so bestimmen, dass dieser Ausdruck für eben so viele besondere Werthe von $x$, nämlich $\frac{\pi}{n}$, $\frac{2\pi}{n}$, \Ddots{3}, $(n-1)\frac{\pi}{n}$, der gegebenen Function $f(x)$%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{160}{IX}{140}\DHead{140}{\footnotesize ÜBER DIE DARSTELLUNG GANZ WILLKÜRLICHER FUNCTIONEN}}%
\Folio{L0160}{Volume I\enspace / \enspace IX}{contents-a}{\PrintNumber{L0160}{140}}%
gleich wird. Lässt man, nachdem die Werthe der Coefficienten gefunden worden sind, $n$ ohne Grenzen wachsen, so geht die endliche Reihe in eine unendliche über, die Werthe $\frac{\pi}{n}$, $\frac{2\pi}{n}$, \Ddots{3}, $(n-1)\frac{\pi}{n}$ rücken einander immer näher und erfüllen zuletzt das ganze Intervall von 0 bis $\pi$, so dass die Gleichheit der Function und der unendlichen Reihe für den ganzen Umfang desselben Statt findet.

Die Gleichsetzung der gegebenen Function $f(x)$ und der endlichen Reihe für die vorher angeführten besondern Werthe ergiebt folgende Bedingungen:
\begin{align*}
a_1\sin\frac{\pi}{n}+a_2\sin\frac{2\pi}{n}+\Dcdots{3}+a_m\sin\frac{m\pi}{n}+\Dcdots{3}+a_{n-1}\sin\,(n-1)\frac{\pi}{n}&=f\Bigl(\frac{\pi}{n}\Bigr),\\
a_1\sin\frac{2\pi}{n}+a_2\sin\frac{4\pi}{n}+\Dcdots{3}+a_m\sin\frac{2m\pi}{n}+\Dcdots{3}+a_{n-1}\sin2(n-1)\frac{\pi}{n}&=f\Bigl(\frac{2\pi}{n}\Bigr),\\
a_1\sin\frac{3\pi}{n}+\alpha_2\sin\frac{6\pi}{n}+\Dcdots{3}+a_m\sin\frac{3m\pi}{n}+\Dcdots{3}+a_{n-1}\sin3(n-1)\frac{\pi}{n}&=f\Bigl(\frac{3\pi}{n}\Bigr),\\
\intertext{\hspace*{.04\linewidth}\Drowdots{28}{.84\linewidth}}
a_1\sin(n-1)\frac{\pi}{n}+\Dcdots{3}+a_m\sin(n-1)\frac{m\pi}{n}+\Dcdots{3}+a_{n-1}\sin(n-1)^2\frac{\pi}{n}&=f\Bigl((n-1)\frac{\pi}{n}\Bigr).
\end{align*}

Um aus diesen $n-1$ Gleichungen irgend einen der darin enthaltenen Coefficienten, z.~B. $a_m$ (wo $m$ eine der Zahlen 1, 2, 3, \Ddots{3}, $n-1$) zu erhalten, multiplicire man diese Gleichungen der Reihe nach mit $2\sin\frac{m\pi}{n}$, $2\sin\frac{2m\pi}{n}$, $2\sin\frac{3m\pi}{n}$, \Ddots{3}, $2\sin(n-1)\frac{m\pi}{n}$ und addire nachher alle zusammen. Die so entstehende neue Gleichung wird $a_m$ allein enthalten und zur Bestimmung dieser Grösse führen. Um sich hiervon zu überzeugen, betrachte man den Inbegriff aller Glieder, die in dieser Gleichung irgend einen Coefficienten $a_h$ enthalten, wo $h$ wie $m$ eine in der Reihe 1, 2, 3, \Ddots{3}, $n-1$ enthaltene Zahl bezeichnet. Setzt man $a_h$ als gemeinschaftlichen Factor heraus, so erhält man als Vereinigung aller dieser Glieder:
\[a_h\Bigl(2\sin\frac{m\pi}{n}\sin\frac{h\pi}{n}+2\sin\frac{2m\pi}{n}\sin\frac{2h\pi}{n}+\Dcdots{3}+2\sin(n-1)\frac{m\pi}{n}\sin(n-1)h\frac{\pi}{n}\Bigr),\]
und man beweist leicht, dass der Ausdruck zwischen den Klammern der Null gleich ist, wenn $h$ von $m$ verschieden ist. Schreibt man nämlich statt der Sinusproducte Cosinusdifferenzen, so geht derselbe in folgende Differenz über:
\begin{equation*}\tag*{(12)}
\left\{\begin{aligned}
&\phantom{-\Bigl(}\cos(m-h)\frac{\pi}{n}+\cos2(m-h)\frac{\pi}{n}+\Dcdots{3}+\cos(n-1)(m-h)\frac{\pi}{n}\\
&-\Bigl(\cos(m+h)\frac{\pi}{n}+\cos2(m+h)\frac{\pi}{n}+\Dcdots{3}+\cos(n-1)(m+h)\frac{\pi}{n}\Bigr).
\end{aligned}\right.
\end{equation*}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{161}{IX}{141}\DHead{141}{\footnotesize DURCH SINUS- UND COSINUSREIHEN.}}%
\Folio{L0161}{Volume I\enspace / \enspace IX}{contents-a}{\PrintNumber{L0161}{141}}%
Jede dieser Reihen lässt sich nach Formel (11) summiren. Wenn man dort $\vartheta=(m-h)\frac{\pi}{n}$ setzt und $n$ in $n-1$ verwandelt, so findet man für die erste:
\[-\frac{1}{2}+\frac{\sin(n-\frac{1}{2})(m-h)\frac{\pi}{n}}{2\sin(m-h)\frac{\pi}{2n}}.\]

Erinnert man sich, dass für irgend eine ganze Zahl $l$:
\[\sin(l\pi-\gamma)=\mp\sin\gamma,\]
wo das obere oder das untere Zeichen gilt, je nachdem $l$ gerade oder ungerade ist, so sieht man gleich, dass:
\[\sin(n-\tfrac{1}{2})(m-h)\frac{\pi}{n}=\sin\Bigl((m-h)\pi-(m-h)\frac{\pi}{2n}\Bigr)=\mp\sin(m-h)\frac{\pi}{2n},\]
und dass also die erste der Reihen (12):
\[\cos(m-h)\frac{\pi}{n}+\cos2(m-h)\frac{\pi}{n}+\Dcdots{3}+\cos(n-1)(m-h)\frac{\pi}{n}\]
den Werth $-1$ oder 0 hat, je nachdem $m-h$ gerade oder ungerade ist. Aehnlicherweise ergiebt sich für die zweite Reihe (12):
\[-\Bigl(\cos(m+h)\frac{\pi}{n}+\cos2(m+h)\frac{\pi}{n}+\Dcdots{3}+\cos(n-1)(m+h)\frac{\pi}{n}\Bigr)\]
der Werth $+1$ oder 0, je nachdem $m+h$ gerade oder ungerade ist. Bemerkt man nun, dass $m-h$ und $m+h$ entweder zugleich gerade oder zugleich ungerade sind, da ihre Summe $2m$ gerade ist, so sieht man auf der Stelle, dass der Ausdruck (12) verschwindet, wie es früher behauptet wurde.

Es ist nicht zu übersehen, dass das oben gefundene Resultat wesentlich voraussetzt, dass $h$ von $m$ verschieden ist. Für den Fall, wo $h=m$, erscheint der Ausdruck für die Summe der ersten der Reihen (12) in der Form $\frac{0}{0}$, und die vorige Bestimmung verliert ihre Gültigkeit. Man erhält aber in diesem Falle, da alle Glieder dieser Reihe der Einheit gleich werden, sogleich für ihre Summe $n-1$, während die zweite den Werth 1 annimmt, indem $m+h=2m$ in diesem Falle gerade ist. Der Ausdruck (12) verschwindet also für jedes $h$, welches von $m$ verschieden ist, für $h=m$ hingegen erhält er den Werth $n$. Es geht daraus hervor, dass die Gleichung, deren Entstehung man oben näher angegeben hat, in der That nur den einzigen Coefficienten $a_m$ enthält und von folgender sehr einfachen Form ist:
\[na_m=2\sin\frac{m\pi}{n}f\Bigl(\frac{\pi}{n}\Bigr)+2\sin\frac{2m\pi}{n}f\Bigl(\frac{2\pi}{n}\Bigr)+\Dcdots{3}+2\sin(n-1)\frac{m\pi}{n}f\Bigl(\frac{(n-1)\pi}{n}\Bigr)\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{162}{IX}{142}\DHead{142}{\footnotesize ÜBER DIE DARSTELLUNG GANZ WILLKÜRLICHER FUNCTIONEN}}%
\Folio{L0162}{Volume I\enspace / \enspace IX}{contents-a}{\PrintNumber{L0162}{142}}%
\noindent und folglich:
\[a_m=\frac{2}{n}\Bigl[\sin\frac{m\pi}{n}f\Bigl(\frac{\pi}{n}\Bigr)+\sin\frac{2m\pi}{n}f\Bigl(\frac{2\pi}{n}\Bigr)+\Dcdots{3}+\sin(n-1)\frac{m\pi}{n}f\Bigl(\frac{(n-1)\pi}{n}\Bigr)\Bigr].\]

Nachdem die Coefficienten der endlichen Reihe gefunden worden sind, bleibt zu untersuchen, wie sich der Coefficient, welcher eine beliebige, aber bestimmte Stelle einnimmt, bei unaufhörlich wachsender Gliederzahl verändert, d.~h. es bleibt der Werth auszumitteln, den der vorhergehende Ausdruck für $a_m$ annimmt, wenn man $n$ unendlich gross werden lässt, während $m$ constant gedacht wird. Schreibt man den Ausdruck wie folgt:
\begin{align*}
a_m=\frac{2}{\pi}\Bigl[&\frac{\pi}{n}\sin\Bigl(\frac{0m\pi}{n}\Bigr)f\Bigl(\frac{0\pi}{n}\Bigr)+\frac{\pi}{n}\sin\Bigl(\frac{m\pi}{n}\Bigr)f\Bigl(\frac{\pi}{n}\Bigr)+\frac{\pi}{n}\sin\frac{2m\pi}{n}f\Bigl(\frac{2\pi}{n}\Bigr)+\Dcdots{3}\\
&\hspace{9em}\Dcdots{3}+\frac{\pi}{n}\sin(n-1)\frac{m\pi}{n}f\Bigl((n-1)\frac{\pi}{n}\Bigr)\Bigr],
\end{align*}
so erhellt sogleich aus der Vergleichung der Summe zwischen den Klammern mit der Gleichung (1), dass für $n=\infty$ die Summe in das bestimmte Integral $\int_0^\pi\sin mx\,f(x)dx$ übergeht.

Die alsdann zu einer unendlichen gewordene Reihe stellt aber, wie früher bemerkt worden, die Function $f(x)$ für alle zwischen 0 und $\pi$ gelegenen Werthe von $x$ dar, und wir haben also für den ganzen Umfang des genannten Intervalls:
\begin{equation*}\tag*{(13)}
f(x)=a_1\sin x+a_2\sin2x+\Dcdots{3}+a_m\sin mx+\Dcdots{3},
\end{equation*}
in welcher Reihe die Coefficienten nach der allgemeinen Gleichung:
\[a_m=\frac{2}{\pi}\int_0^\pi\sin mx\,f(x)dx\]
zu bestimmen sind.

Man kann durch ähnliche Betrachtungen zu einer Reihe gelangen, welche nur die Cosinus von $x$ und dessen Vielfachen enthält, und die Function $f(x)$, wie die gefundene Sinusreihe, für dasselbe Intervall von 0 bis $\pi$ darstellt. Kürzer erreicht man jedoch diesen Zweck, wenn man das schon gefundene Resultat (13) benutzt. Setzt man in demselben statt $f(x)$ das Product $2f(x)\sin x$, so erhält man:
\[2\sin x\,f(x)=a_1\sin x+a_2\sin2x+\Dcdots{3}+a_m\sin mx+\Dcdots{3},\]
wo:
\[a_m=\frac{2}{\pi}\int_0^\pi2\sin mx\sin x\,f(x)dx.\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{163}{IX}{143}\DHead{143}{\footnotesize DURCH SINUS- UND COSINUSREIHEN.}}%
\Folio{L0163}{Volume I\enspace / \enspace IX}{contents-a}{\PrintNumber{L0163}{143}}%
\noindent Dieser Werth für $a_m$ lässt sich auch so schreiben:
\[a_m=\frac{2}{\pi}\int_0^\pi\cos(m-1)x\,f(x)dx-\frac{2}{\pi}\int_0^\pi\cos(m+1)x\,f(x)dx,\]
oder, wenn man zur Abkürzung setzt:
\[\frac{2}{\pi}\int_0^\pi\cos hx\,f(x)dx=b_h,\]
wo $h$ eine ganze positive Zahl mit Einschluss der Null bezeichnet:
\[a_m=b_{m-1}-b_{m+1}.\]

Nimmt man successive $m=1$, 2, 3, \Ddots{3} und substituirt in obige Reihe, so kommt:
\[2\sin x\,f(x)=(b_0-b_2)\sin x+(b_1-b_3)\sin2x+(b_2-b_4)\sin3x+\Dcdots{3},\]
oder wenn man nach $b_0$, $b_1$, $b_2$, \Ddots{3} ordnet:
\[2\sin x\,f(x)=b_0\sin x+b_1\sin2x+b_2(\sin3x-\sin x)+b_3(\sin4x-\sin2x)+\ \text{etc.}\]
Durch Einführung der Producte $2\sin x\cos x$, $2\sin x\cos2x$, \Ddots{3} an die Stelle von $\sin2x$, $\sin3x-\sin x$, \Ddots{3} wird die ganze Gleichung durch $2\sin x$ theilbar, und man erhält nach Entfernung dieses gemeinschaftlichen Factors:
\begin{equation*}\tag*{(14)}
f(x)=\tfrac{1}{2}b_0+b_1\cos x+b_2\cos2x+\Dcdots{3}+b_m\cos mx+\Dcdots{3}
\end{equation*}
Diese Gleichung gilt wie die Gleichung (13), aus der sie abgeleitet ist, für alle Werthe zwischen 0 und $\pi$, und der allgemeine Coefficient $b_m$ ist:
\[\frac{2}{\pi}\int_0^\pi\cos mx\,f(x)dx.\]

Obgleich die Reihen (13) und (14) beide eine ganz beliebige Function $f(x)$ für das Intervall von 0 bis $\pi$ darstellen, so sind sie doch wesentlich von einander verschieden. Während die letztere wegen der bekannten Eigenschaft des Cosinus, für entgegengesetzte Werthe des Bogens gleich zu sein, durch die Verwandlung von $x$ in $-x$ unverändert bleibt, nimmt die erstere in demselben Falle den entgegengesetzten Werth an, wie eben so leicht aus der Natur des Sinus erhellt. Man sieht hieraus leicht, dass man unter gewissen Umständen eine Function von $x$ für das Intervall von $-\pi$ bis $\pi$ durch die Reihe (14) oder (13) darstellen kann. Denkt man sich nämlich unter $f(x)$ eine von $x=0$ bis $x=\pi$ ganz beliebig gegebene Function von $x$, und setzt diese Function oder Curve von $x=0$ bis $x=-\pi$ so fort, dass immer:
\[f(-x)=f(x),\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{164}{IX}{144}\DHead{144}{\footnotesize ÜBER DIE DARSTELLUNG GANZ WILLKÜRLICHER FUNCTIONEN}}%
\Folio{L0164}{Volume I\enspace / \enspace IX}{contents-a}{\PrintNumber{L0164}{144}}%
\noindent so wird diese Function von $x=\pi$ bis $x=-\pi$, durch die Reihe (14) ausgedrückt werden können, denn diese Reihe gilt immer von 0 bis $\pi$, und da sie bei der Verwandlung von $x$ in $-x$ unverändert bleibt, welches nach der angegebenen Art der Fortsetzung auch bei der Function der Fall ist, so stellt sie diese auch von 0 bis $-\pi$ dar. Ganz auf dieselbe Weise überzeugt man sich, dass wenn man eine von 0 bis $\pi$ beliebig gegebene Function so fortsetzt, dass:
\[
f(-x)=-f(x),
\]
für eine solche Function zwischen $x=-\pi$ und $x=\pi$ die Reihe (13) gilt. Auf diese einfache Bemerkung kann man eine Reihe gründen, welche die Reihen (13) und (14) als besondere Fälle in sich begreift und eine von $x=-\pi$ bis $x=\pi$ ganz willkürlich gegebene Function $\varphi(x)$ darzustellen geeignet ist. --- Bringt man nämlich $\varphi(x)$ in die Form:
\[
\frac{\varphi(x)+\varphi(-x)}{2}+\frac{\varphi(x)-\varphi(-x)}{2},
\]
so hat der erste Theil $\frac{\varphi(x)+\varphi(-x)}{2}$ die Eigenschaft, durch Verwandlung von $x$ in $-x$ unverändert zu bleiben, und ist also nach dem Vorhergehenden von $x=-\pi$ bis $x=\pi$ durch (14) ausdrückbar. Eben so lässt sich offenbar der zweite Theil $\frac{\varphi(x)-\varphi(-x)}{2}$ durch die Reihe (13) darstellen, und man hat also für den ganzen Umfang des Intervalls von $-\pi$ bis $\pi$, wenn man beide Theile vereinigt:
\begin{equation*}\tag*{(15)}
\left\{\begin{aligned}
\varphi(x)&=\tfrac{1}{2}b_0+b_1\cos x+b_2\cos 2x+\Dcdots{3}+b_m\cos mx+\Dcdots{3}\\
&\phantom{=\tfrac{1}{2}b_0}+a_1\sin x+a_2\sin 2x+\Dcdots{3}+a_m\sin mx+\Dcdots{3},
\end{aligned}\right.
\end{equation*}
wo die Coefficienten durch die Gleichungen:
\begin{align*}
b_m&=\frac{1}{\pi}\int_0^\pi\cos mx[(\varphi x)+\varphi(-x)]dx,\\
a_m&=\frac{1}{\pi}\int_0^\pi\sin mx[\varphi(x)-\varphi(-x)]dx
\end{align*}
zu bestimmen sind. Man kann diesen Ausdrücken eine einfachere Form geben. Es ist nämlich:
\[
\int_0^\pi\cos mx[\varphi(x)+\varphi(-x)]dx=\int_0^\pi\cos mx\,\varphi(x)dx+\int_0^\pi\cos mx\,\varphi(-x)dx
\]
und nach (5):
\[
\int_0^\pi\cos mx\,\varphi(-x)dx=-\int_0^{-\pi}\cos mx\,\varphi(x)dx,
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{165}{IX}{145}\DHead{145}{\footnotesize DURCH SINUS- UND COSINUSREIHEN.}\DSig{G. Lejeune Dirichlet’s Werke.}{19}}%
\Folio{L0165}{Volume I\enspace / \enspace IX}{contents-a}{\PrintNumber{L0165}{145}}%
\noindent oder nach (2), $=\int_{-\pi}^0\cos mx\,\varphi(x)dx$, folglich:
\[
b_m=\frac{1}{\pi}\left(\int_{-\pi}^0\cos mx\,\varphi(x)dx+\int_0^\pi\cos mx\,\varphi(x)dx\right)
\]
oder nach (9):
\[
b_m=\frac{1}{\pi}\int_{-\pi}^{+\pi}\cos mx\,\varphi(x)dx.
\]
Ebenso ergiebt sich:
\[
a_m=\frac{1}{\pi}\int_{-\pi}^{+\pi}\sin mx\,\varphi(x)dx.
\]

\par\Needspace{6\baselineskip}%
\begin{center}
\S.~4.
\end{center}

Wie natürlich und wie befriedigend auch auf den ersten Blick der Gang erscheinen mag, welcher uns zu den Reihen des vorigen Paragraphen geführt hat, so findet man doch bald bei genauerer Erwägung, dass derselbe als strenger Beweis für die Gültigkeit dieser Reihen etwas zu wünschen übrig lässt. Es geht aus dem Begriff des bestimmten Integrals, wie dieser in (1) festgestellt wurde, unbestreitbar hervor, dass irgend ein Coefficient $a_m$, welcher in der endlichen Reihe eine \textls{bestimmte} Stelle $m$ einnimmt, bei unaufhörlichem Wachsen von $n$ in das Integral $\frac{2}{\pi}\int_0^\pi\sin mx\,f(x)dx$ übergeht, allein man darf nicht vergessen, dass durch das Zunehmen von $n$ zugleich immer mehr neue Glieder hinzukommen. Um die Richtigkeit der Reihe (13) zu beweisen, müsste man sich die Glieder der endlichen Reihe in zwei Gruppen zerfällt denken; die erste würde alle Glieder bis zu einer bestimmten unveränderlich gedachten Stellenzahl $m$, die zweite alle übrigen enthalten. Könnte man nun zeigen, dass, während die Coefficienten der Glieder der ersten Gruppe sich ins Unendliche den durch bestimmte Integrale ausgedrückten Werthen nähern, der Inbegriff aller Glieder der zweiten, deren Anzahl mit $n$ unaufhörlich wächst, nie eine gewisse von $m$ abhängige und zwar beliebig klein ausfallende Grenze überschreitet, wenn man das $m$ gehörig gross wählte, so würde man die Gewissheit erlangen, dass die Reihe (13) convergirend ist und die Function $f(x)$ für das Intervall von 0 bis $\pi$ wirklich darstellt. --- Die Nothwendigkeit der eben angedeuteten Nachweisung, wenn man den Uebergang vom Endlichen zum Unendlichen zu einem ganz strengen Verfahren erheben will, wird im höchsten%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{166}{IX}{146}\DHead{146}{\footnotesize ÜBER DIE DARSTELLUNG GANZ WILLKÜRLICHER FUNCTIONEN}}%
\Folio{L0166}{Volume I\enspace / \enspace IX}{contents-a}{\PrintNumber{L0166}{146}}%
Grade einleuchtend, wenn man der endlichen Reihe, von der man ausgeht, eine andere Form giebt. Betrachtet man eine Reihe von der Form:
\[
a_0+a_1x+a_2x^2+\Dcdots{3}+a_{n-1}x^{n-1},
\]
so lassen sich die Coefficienten ebenfalls leicht so bestimmen, dass die Reihe für $n$ Werthe von $x$ innerhalb eines beliebigen Intervalls einer ganz willkürlichen Function $f(x)$ gleich wird. Lässt man nach erlangter Bestimmung irgend eines Coefficienten $n$ unendlich wachsen, während die Stellenzahl $m$ der Coefficienten constant bleibt, so nähert sich der Coefficient unaufhörlich einem gewissen Endwerth, und man würde also durch das im vorigen Paragraphen befolgte Verfahren zu der falschen Folgerung verleitet, eine ganz gesetzlose oder stellenweise ganz anderen Gesetzen gehorchende Function lasse sich durch eine nach Potenzen der Veränderlichen $x$ geordnete Reihe darstellen.

Die Betrachtungen, die dem Verfahren, welches uns die Reihe (13) geliefert hat, die gehörige Strenge geben würden, sind so zusammengesetzter Art, dass wir lieber einen andern Weg der Beweisführung einschlagen. Wir werden die Reihe (15), welche die beiden andern (13) und (14) als besondere Fälle in sich begreift, an und für sich untersuchen und, ohne etwas von dem Früheren vorauszusetzen, direct nachweisen, dass diese Reihe:
\[
\begin{aligned}
&\tfrac{1}{2}b_0+b_1\cos x+b_2\cos 2x+\Dcdots{3}+b_m\cos mx+\Dcdots{3}\\
&\phantom{\tfrac{1}{2}b_0}+a_1\sin x+a_2\sin 2x+\Dcdots{3}+a_m\sin mx+\Dcdots{3},
\end{aligned}
\]
wenn man ihre Coefficienten durch die Gleichungen:
\[
b_m=\frac{1}{\pi}\int_{-\pi}^{+\pi}\cos mx\,\varphi(x)dx,\qquad a_m=\frac{1}{\pi}\int_{-\pi}^{+\pi}\sin mx\,\varphi(x)dx
\]
bestimmt, immer convergirt und für alle zwischen $-\pi$ und $\pi$ enthaltenen Werthe von $x$ der Function $\varphi(x)$ gleich ist.

Schreibt man in den vorhergehenden Integralen statt $x$ einen andern Buchstaben $\alpha$, was offenbar erlaubt ist, da ein bestimmtes Integral nur von der Natur der Function und den Werthen der Grenzen abhängig ist, und setzt die Werthe für die $2n+1$ ersten Coefficienten ein, so erhält man als Summe der $2n+1$ ersten Glieder der Reihe:
\[
\begin{aligned}
&\frac{1}{2\pi}\int_{-\pi}^{+\pi}d\alpha\,\varphi(\alpha)+\frac{1}{\pi}\cos x\int_{-\pi}^{+\pi}d\alpha\cos\alpha\,\varphi(\alpha)+\Dcdots{3}+\frac{1}{\pi}\cos nx\int_{-\pi}^{+\pi}d\alpha\cos n\alpha\,\varphi(\alpha)\\
&\phantom{\frac{1}{2\pi}\int_{-\pi}^{+\pi}d\alpha\,\varphi(\alpha)}+\frac{1}{\pi}\sin x\int_{-\pi}^{+\pi}d\alpha\sin\alpha\,\varphi(\alpha)+\Dcdots{3}+\frac{1}{\pi}\sin nx\int_{-\pi}^{+\pi}d\alpha\sin n\alpha\,\varphi(\alpha)
\end{aligned}
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{167}{IX}{147}\DHead{147}{\footnotesize DURCH SINUS- UND COSINUSREIHEN.}\DSig{}{19\textsuperscript{*}}}%
\Folio{L0167}{Volume I\enspace / \enspace IX}{contents-a}{\PrintNumber{L0167}{147}}%
\noindent oder nach (3) und (6):
\[
\frac{1}{\pi}\int_{-\pi}^{+\pi}d\alpha\,\varphi(\alpha)[\tfrac{1}{2}+\cos(\alpha-x)+\cos 2(\alpha-x)+\Dcdots{3}+\cos n(\alpha-x)]
\]
oder endlich, wenn man die Cosinusreihe vermittelst der Formel (11) summirt:
\[
\frac{1}{\pi}\int_{-\pi}^{+\pi}d\alpha\,\varphi(\alpha)\frac{\sin(2n+1)\dfrac{\alpha-x}{2}}{2\sin\dfrac{\alpha-x}{2}}.
\]
Soll also die Reihe convergiren und den Werth $\varphi(x)$ haben, so muss der Unterschied zwischen $\varphi(x)$ und diesem Integral, welches die Summe ihrer $2n+1$ ersten Glieder ausdrückt, bei unaufhörlichem Zunehmen von $n$ zuletzt kleiner werden als jede noch so klein gedachte Grösse. Es ist nöthig, der Untersuchung dieses Integrals in seiner ganzen Allgemeinheit die Behandlung einiger einfachen Fälle vorauszuschicken, auf welche sich alle übrigen zurückführen lassen.

\par\Needspace{6\baselineskip}%
\begin{center}
\S.~5.
\end{center}

Man betrachte zunächst das Integral:
\[
\int_0^{\frac{\pi}{2}}\frac{\sin(2n+1)\beta}{\sin\beta}d\beta,
\]
in welchem $n$ wie vorher eine positive ganze Zahl bezeichnet. Setzt man statt $\dfrac{\sin(2n+1)\beta}{\sin\beta}$ den nach (11) äquivalenten Ausdruck:
\[
1+2\cos 2\beta+2\cos 4\beta+\Dcdots{3}+2\cos 2n\beta,
\]
so erhellt nach (10), dass alle Glieder mit Ausnahme des ersten zwischen den angegebenen Grenzen integrirt verschwinden, und man findet:
\[
\int_0^{\frac{\pi}{2}}\frac{\sin(2n+1)\beta}{\sin\beta}d\beta=\frac{\pi}{2}.
\]
Setzt man zur Abkürzung $2n+1=k$ und zerlegt das Integral in $n+1$ andere zwischen den Grenzen 0 und $\frac{\pi}{k}$, $\frac{\pi}{k}$ und $\frac{2\pi}{k}$, \Ddots{3}, $\frac{n\pi}{k}$ und $\frac{\pi}{2}$, so folgt nach (7), dass von diesen Integralen das erste positiv, das zweite negativ, das dritte positiv u. s. w. sein wird, da $\frac{\sin k\beta}{\sin\beta}$ innerhalb der Grenzen des ersten positiv, des zweiten negativ u. s. w. ist. Bezeichnet man das Integral des Ranges $\nu$,%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{168}{IX}{148}\DHead{148}{\footnotesize ÜBER DIE DARSTELLUNG GANZ WILLKÜRLICHER FUNCTIONEN}}%
\Folio{L0168}{Volume I\enspace / \enspace IX}{contents-a}{\PrintNumber{L0168}{148}}%
d. h. das von $\dfrac{(\nu-1)\pi}{k}$ bis $\dfrac{\nu\pi}{k}$ genommene, abgesehen von seinem Zeichen, mit $\varrho_\nu$, so dass also:
\[
\varrho_\nu=\mp\int_{\frac{(\nu-1)\pi}{k}}^{\frac{\nu\pi}{k}}\frac{\sin k\beta}{\sin\beta}d\beta,
\]
wo das obere oder untere Zeichen gilt, je nachdem $\nu$ gerade oder ungerade ist, so folgt leicht aus (8), da $\mp\sin k\beta$ von $\dfrac{(\nu-1)\pi}{k}$ bis $\dfrac{\nu\pi}{k}$ stets positiv bleibt, dass $\varrho_\nu$ zwischen den beiden Producten liegt, welche man erhält, wenn man:
\[
\int_{\frac{(\nu-1)\pi}{k}}^{\frac{\nu\pi}{k}}\mp\sin k\beta\,d\beta=\frac{2}{k}
\]
mit dem grössten und kleinsten Werth multiplicirt, den der Factor $\dfrac{1}{\sin\beta}$ in dem genannten Intervall annimmt.

Das vorhergehende Integral ist nach (4):
\[
=\int_0^{\frac{\pi}{k}}\mp\sin((\nu-1)\pi+k\beta)d\beta=\int_0^{\frac{\pi}{k}}\sin k\beta\,d\beta,
\]
oder nach (5):
\[
=\frac{1}{k}\int_0^\pi\sin\beta\,d\beta=\frac{\varDelta}{k},
\]
wenn man zur Abkürzung den von $k$ unabhängigen Werth $\int_0^\pi\sin\beta\,d\beta$ mit $\varDelta$ bezeichnet.

Was den Factor $\dfrac{1}{\sin\beta}$ betrifft, so ist dieser um so kleiner, als $\beta$ grösser ist. Sein grösster Werth ist daher $\dfrac{1}{\sin\dfrac{(\nu-1)\pi}{k}}$ und der kleinste $\dfrac{1}{\sin\dfrac{\nu\pi}{k}}$, so dass also:
\[
\varrho_\nu>\frac{\varDelta}{k}\,\frac{1}{\sin\dfrac{\nu\pi}{k}}\quad\text{und}\quad\varrho_\nu<\frac{\varDelta}{k}\,\frac{1}{\sin\dfrac{(\nu-1)\pi}{k}}.
\]
Für das letzte Integral $\varrho_{n+1}$ gelten die Grenzen $\dfrac{\varDelta}{k}$ und $\dfrac{\varDelta}{k}\,\dfrac{1}{\sin\dfrac{n\pi}{k}}$, die sich auf dieselbe Weise ergeben. Vergleicht man die Grenzen, zwischen welchen%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{169}{IX}{149}\DHead{149}{\footnotesize DURCH SINUS- UND COSINUSREIHEN.}}%
\Folio{L0169}{Volume I\enspace / \enspace IX}{contents-a}{\PrintNumber{L0169}{149}}%
je zwei auf einander folgende Integrale liegen, so ergiebt sich auf der Stelle, dass $\varrho_1$, $\varrho_2$, $\varrho_3$, \Ddots{3}, $\varrho_{n+1}$ eine abnehmende Reihe bilden, d.~h.:
\[
\varrho_1>\varrho_2>\varrho_3>\Dcdots{3}>\varrho_{n+1}.
\]
Das ursprüngliche, später in $n+1{\cdot}$ andre Integrale zerlegte Integral hatte den Werth $\frac{\pi}{2}$. Es findet also folgende Gleichung statt:
\[
\frac{\pi}{2}=\varrho_1-\varrho_2+\varrho_3-\varrho_4+\Dcdots{3}\pm\varrho_{n+1}.
\]
Aus der Abnahme der Glieder $\varrho_1$, $\varrho_2$, \Ddots{2} folgt leicht, wenn man die Reihe bei ihrem $2m^{\text{ten}}$ und $(2m+1)^{\text{ten}}$ Gliede abbricht (wo natürlich $2m<n$):
\begin{equation*}
\tag*{(16)}
\left\{\begin{aligned}
&\frac{\pi}{2}>\varrho_1-\varrho_2+\varrho_3-\Dcdots{3}-\varrho_{2m},\\
&\frac{\pi}{2}<\varrho_1-\varrho_2+\varrho_3-\Dcdots{3}-\varrho_{2m}+\varrho_{2m+1}.
\end{aligned}\right.
\end{equation*}

Um sich zu überzeugen, dass diese Ungleichheiten stattfinden, darf man nur bemerken, dass im ersten Falle die weggebrachten Glieder, wenn man sie paarweise vereinigt, $\varrho_{2m+1}-\varrho_{2m+2}$, $\varrho_{2m+3}-\varrho_{2m+4}$, \Ddots{3}, positive Differenzen geben, und dass man also etwas positives weglässt, und das Umgekehrte für den zweiten gilt.

Wir wenden uns jetzt zu der Betrachtung des Integrals:
\[
\int\limits_0^h\frac{\sin k\beta}{\sin\beta}f(\beta)\,d\beta=S,
\]
wo $h$ eine positive $\frac{\pi}{2}$ nicht übersteigende Constante und $f(\beta)$ eine stetige Function von $\beta$ bezeichnet, welche, während $\beta$ von 0 bis $h$ wächst, immer positiv bleibt und nie zunimmt. Ich sage absichtlich, nie zunimmt, um den Fall nicht auszuschliessen, wo $f(\beta)$ stellenweise oder für das ganze Intervall constant bliebe. Der Buchstabe $k$ ist nur zur Abkürzung für $2n+1$ eingeführt, und wir wollen untersuchen, wie sich $S$ verändert, wenn $n$ ohne Grenze wächst. Es sei $r\frac{\pi}{k}$ das grösste in $h$ enthaltene Vielfache von $\frac{\pi}{k}$, wo offenbar die ganze Zahl $r$ nicht grösser als $n$ sein kann, und man zerlege das Integral in $r+1$ andere, zwischen den Grenzen 0 und $\frac{\pi}{k}$, $\frac{\pi}{k}$ und $\frac{2\pi}{k}$, \Ddots{3}, $\frac{r\pi}{k}$ und $h$, so sind diese Integrale wieder abwechselnd positiv und negativ. Bezeichnet man dasjenige, welches die $\nu^{\text{te}}$ Stelle einnimmt, abgesehen von seinem Zeichen,%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{170}{IX}{150}\DHead{150}{\footnotesize ÜBER DIE DARSTELLUNG GANZ WILLKÜRLICHER FUNCTIONEN}}%
\Folio{L0170}{Volume I\enspace / \enspace IX}{contents-a}{\PrintNumber{L0170}{150}}%
mit $R_\nu$, so dass also:
\[
R_\nu=\mp\int\limits_{\frac{(\nu-1)\pi}{k}}^{\frac{\nu\pi}{k}}\frac{\sin k\beta}{\sin\beta}f(\beta)\,d\beta,
\]
wo wieder das obere oder das untere Zeichen gilt, je nachdem $\nu$ gerade oder ungerade ist, so hat man:
\[
S=R_1-R_2+R_3-\Dcdots{3}\pm R_{r+1}.
\]
Die positiven Werthe $R_1$, $R_2$, $R_3$, \Ddots{3} bilden eine abnehmende Reihe, wie man sich leicht überzeugt, wenn man auf $R_\nu$ den Satz (8) anwendet. Man findet unter Berücksichtigung der über $f(\beta)$ gemachten Voraussetzung, dass:
\[
R_\nu=\int\limits_{\frac{(\nu-1)\pi}{k}}^{\frac{\nu\pi}{k}}\mp\frac{\sin k\beta}{\sin\beta}f(\beta)\,d\beta
\]
zwischen den beiden Producten:
\[
f\left(\frac{\nu\pi}{k}\right)\int\limits_{\frac{(\nu-1)\pi}{k}}^{\frac{\nu\pi}{k}}\mp\frac{\sin k\beta}{\sin\beta}\,d\beta\quad\text{und}\quad f\left(\frac{(\nu-1)\pi}{k}\right)\int\limits_{\frac{(\nu-1)\pi}{k}}^{\frac{\nu\pi}{k}}\mp\frac{\sin k\beta}{\sin\beta}\,d\beta\quad.
\]
liegt, d.~h. also:
\[
R_\nu>\varrho_\nu f\left(\frac{\nu\pi}{k}\right),\quad R_\nu<\varrho_\nu f\left(\frac{(\nu-1)\pi}{k}\right)\DMark{*)}.
\]\PrintNote{L0170-1}{150}{\DMark{*)}\, Wäre $f\left(\frac{\nu\pi}{k}\right)=f\left(\frac{(\nu-1)\pi}{k}\right)$, so würden die beiden Grenzen zusammenfallen, und man muss um alle Fälle zu umfassen, mit dem Zeichen $t>w$ den Sinn verbinden, dass $t$ nicht kleiner als $w$ ist.}
Vergleicht man die untere Grenze $\varrho_\nu f\left(\frac{\nu\pi}{k}\right)$ für $R_\nu$ mit der obern für $R_{\nu+1}$, welche $\varrho_{\nu+1}f\left(\frac{\nu\pi}{k}\right)$ ist, so folgt wegen $\varrho_\nu>\varrho_{\nu+1}$, dass auch $R_\nu>R_{\nu+1}$, wie vorher behauptet wurde. Bricht man die Reihe $S$ bei $R_{2m}$ und $R_{2m+1}$ ab (wo $2m<r$), so ergeben sich die Ungleichheiten:
\begin{align*}
&S>R_1-R_2+R_3-\Dcdots{3}-R_{2m},\\
&S<R_1-R_2+R_3-\Dcdots{3}-R_{2m}+R_{2m+1}.
\end{align*}

Die erste dieser Ungleichheiten wird nicht aufhören, richtig zu bleiben, wenn man statt der zu addirenden Glieder $R_1$, $R_3$, \Ddots{3} ihre unteren Grenzen $\varrho_1 f\left(\frac{\pi}{k}\right)$, $\varrho_3 f\left(\frac{3\pi}{k}\right)$, \Ddots{3} und statt der zu subtrahirenden $R_2$, $R_4$, \Ddots{3} ihre oberen%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{171}{IX}{151}\DHead{151}{\footnotesize DURCH SINUS- UND COSINUSREIHEN.}}%
\Folio{L0171}{Volume I\enspace / \enspace IX}{contents-a}{\PrintNumber{L0171}{151}}%
Grenzen $\varrho_2 f\left(\frac{\pi}{k}\right)$, $\varrho_4 f\left(\frac{3\pi}{k}\right)$, \Ddots{3} setzt. Hierdurch und durch Anwendung des umgekehrten Verfahrens auf die untere Ungleichheit erhält man:
\begin{align*}
&S>(\varrho_1-\varrho_2)f\left(\frac{\pi}{k}\right)+(\varrho_3-\varrho_4)f\left(\frac{3\pi}{k}\right)+\Dcdots{3}+(\varrho_{2m-1}-\varrho_{2m})f\left(\frac{(2m-1)\pi}{k}\right),\\
&S<\varrho_1 f(0)-(\varrho_2-\varrho_3)f\left(\frac{2\pi}{k}\right)-(\varrho_4-\varrho_5)f\left(\frac{4\pi}{k}\right)-\Dcdots{3}-(\varrho_{2m}-\varrho_{2m+1})f\left(\frac{2m\pi}{k}\right).
\end{align*}
Da die Differenzen $\varrho_1-\varrho_2$, $\varrho_2-\varrho_3$, $\varrho_3-\varrho_4$, \Ddots{3} positiv sind und die Function $f(\beta)$ nie zunimmt, so darf man offenbar in der ersten Ungleichheit $f\left(\frac{\pi}{k}\right)$, $f\left(\frac{3\pi}{k}\right)$, \Ddots{3} und in der zweiten $f\left(\frac{2\pi}{k}\right)$, $f\left(\frac{4\pi}{k}\right)$, \Ddots{3} mit $f\left(\frac{2m\pi}{k}\right)$ vertauschen. Es ist also:
\begin{gather*}
S>(\varrho_1-\varrho_2+\varrho_3-\Dcdots{3}-\varrho_{2m})f\left(\frac{2m\pi}{k}\right),\\
S<\varrho_1 f(0)-(\varrho_2-\varrho_3+\varrho_4-\Dcdots{3}-\varrho_{2m+1})f\left(\frac{2m\pi}{k}\right).
\end{gather*}
Die Zahl $2m$ ist kleiner als $r$, und also um so mehr kleiner als $n$, so dass die Resultate (16) stattfinden.

Die dort gefundenen Ungleichheiten lassen sich in die Form bringen:
\[
\varrho_2-\varrho_3+\Dcdots{3}+\varrho_{2m}>\varrho_1-\frac{\pi}{2},\quad\varrho_1-\varrho_2+\Dcdots{3}-\varrho_{2m}>\frac{\pi}{2}-\varrho_{2m+1}.
\]
Vergleicht man diese, nachdem man von beiden Seiten der ersten $\varrho_{2m+1}$ abgezogen hat, mit den vorher erhaltenen Grenzen für $S$, so ergeben sich folgende höchst einfache Resultate:
\begin{gather*}
S>\frac{\pi}{2}f\left(\frac{2m\pi}{k}\right)-\varrho_{2m+1}f\left(\frac{2m\pi}{k}\right),\\
S<\frac{\pi}{2}f\left(\frac{2m\pi}{k}\right)+\varrho_{2m+1}f\left(\frac{2m\pi}{k}\right)+\varrho_1\left[f(0)-f\left(\frac{2m\pi}{k}\right)\right].
\end{gather*}
Unser Zweck war, die allmähliche Veränderung des Integrals:
\[
S=\int\limits_0^h\frac{\sin k\beta}{\sin\beta}f(\beta)\,d\beta
\]
zu untersuchen, wenn man in demselben $k=2n+1$ nimmt und die ganze Zahl $n$ über jede Grenze hinaus wachsen lässt. Diese Frage wird auf der Stelle durch die eben gefundenen Ausdrücke beantwortet. Nach dem Früheren ist die darin enthaltene gerade Zahl $2m$ für ein bestimmtes $n$ insofern noch willkürlich, als sie%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{172}{IX}{152}\DHead{152}{\footnotesize ÜBER DIE DARSTELLUNG GANZ WILLKÜRLICHER FUNCTIONEN}}%
\Folio{L0172}{Volume I\enspace / \enspace IX}{contents-a}{\PrintNumber{L0172}{152}}%
jeden $r$ nicht übersteigenden Werth haben kann, wo $r$ wie früher das grösste in $\frac{h}{\pi}k=\frac{h}{\pi}(2n+1)$ enthaltene Ganze bezeichnet. Da hiernach $r$ offenbar gleichzeitig mit $n$ über jede Grenze hinaus wächst, so darf auch $2m$ jede Grenze überschreiten.

Denkt man sich nun das gleichzeitige Wachsen von $2m$ und $n$ so, dass dabei $\frac{2m}{k}$ successive jeden Grad von Kleinheit erreicht, so werden die für $S$ gefundenen Grenzen zuletzt zusammenfallen. Betrachtet man zunächst die untere Grenze:
\[
\frac{\pi}{2}f\left(\frac{2m\pi}{k}\right)-\varrho_{2m+1}f\left(\frac{2m\pi}{k}\right),
\]
so wird unter der angegebenen Voraussetzung ihr erstes Glied zuletzt in $\frac{\pi}{2}f(0)$ übergehen; was das zweite betrifft, so liegt der Factor $\varrho_{2m+1}$ nach Obigem zwischen:
\[
\frac{\varDelta}{k}\,\frac{1}{\sin\frac{2m\pi}{k}}\quad\text{und}\quad\frac{\varDelta}{k}\,\frac{1}{\sin\frac{(2m+1)\pi}{k}}.
\]
Schreibt man diese in folgender Form:
\[
\frac{\varDelta}{2m\pi}\,\frac{\frac{2m\pi}{k}}{\sin\frac{2m\pi}{k}}\quad\text{und}\quad\frac{\varDelta}{(2m+1)\pi}\,\frac{(2m+1)\frac{\pi}{k}}{\sin(2m+1)\frac{\pi}{k}},
\]
so ist leicht zu sehen, dass beide zuletzt verschwinden. Durch das unaufhörliche Wachsen von $m$ nähert sich $\frac{\varDelta}{2m\pi}$ der Null, während $\frac{\frac{2m\pi}{k}}{\sin\frac{2m\pi}{k}}$ wegen des Abnehmens von $\frac{2m\pi}{k}$ sich der Einheit nähert. Das Product wird also Null, und dasselbe gilt von dem zweiten. Es geht hieraus hervor, dass die untere Grenze für $S$ zuletzt mit $\frac{\pi}{2}f(0)$ zusammenfällt. Die beiden ersten Glieder in der oberen Grenze sind den schon untersuchten ganz ähnlich, und es bleibt uns nur noch das dritte $\varrho_1\left[f(0)-f\left(\frac{2m\pi}{k}\right)\right]$ zu betrachten. Der zweite Factor nähert sich offenbar der Null, und dieses Glied wird also verschwinden, wenn der erste nicht über jede Grenze hinaus wächst. Dass dieses%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{173}{IX}{153}\DHead{153}{\footnotesize DURCH SINUS- UND COSINUSREIHEN.}\DSig{G. Lejeune Dirichlet’s Werke.}{20}}%
\Folio{L0173}{Volume I\enspace / \enspace IX}{contents-a}{\PrintNumber{L0173}{153}}%
aber nicht der Fall ist, folgt sogleich aus den beiden Ungleichheiten:
\[
\varrho_1<\frac{\pi}{2}+\varrho_2,\quad \varrho_2<\frac{\varDelta}{k}\frac{1}{\sin\frac{\pi}{k}},
\]
von denen die erste aus (16) hervorgeht, wenn man dort $m=1$ setzt. Beide mit einander verglichen ergeben:
\[
\varrho_1<\frac{\pi}{2}+\frac{\varDelta}{k}\frac{1}{\sin\frac{\pi}{k}},
\]
und der Werth von:
\[
\frac{\varDelta}{k}\frac{1}{\sin\frac{\pi}{k}}\quad\text{oder}\quad\frac{\varDelta}{\pi}\frac{\frac{\pi}{k}}{\sin\frac{\pi}{k}}
\]
nähert sich durch das Wachsen von $k$ dem Werthe $\frac{\varDelta}{\pi}$.

Es ist somit streng bewiesen, dass die beiden Grenzen, zwischen denen $S$ eingeschlossen ist, bei unaufhörlichem Wachsen von $n$ zuletzt mit $\frac{\pi}{2}f(0)$ zusammenfallen, welcher Werth also auch der des Integrals:
\[
\int_0^h\frac{\sin k\beta}{\sin\beta}f(\beta)d\beta
\]
für ein unendlich grosses $n$ ist.

Wir haben bisher vorausgesetzt, dass die Function $f(\beta)$, während $\beta$ von 0 bis $h$ wächst, nie zunimmt und ausserdem stets positiv bleibt. Behält man die erste Bedingung bei, d. h. setzt man voraus, dass für irgend zwei zwischen 0 und $h$ fallende Werthe $p$ und $q$ die Differenz $f(p)-f(q)$ immer negativ oder Null ist, wenn $p-q$ positiv ist, ohne damit die zweite Annahme zu verbinden, dass $f(\beta)$ nicht negativ wird, so findet der vorige Satz ebenfalls noch statt. Nimmt man nämlich eine positive Constante $c$, welche so gross ist, dass $f(\beta)+c$ nicht negativ wird, so ist der Satz auf $f(\beta)+c$ anwendbar, d. h. das Integral:
\[
\int_0^h[f(\beta)+c]\frac{\sin k\beta}{\sin\beta}d\beta
\]
wird für ein unendlich grosses $n$:
\[
\frac{\pi}{2}[f(0)+c].
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{174}{IX}{154}\DHead{154}{\footnotesize ÜBER DIE DARSTELLUNG GANZ WILLKÜRLICHER FUNCTIONEN}}%
\Folio{L0174}{Volume I\enspace / \enspace IX}{contents-a}{\PrintNumber{L0174}{154}}%
\noindent Zugleich ist klar, dass dieses Integral die Summe von folgenden ist:
\[
\int_0^h f(\beta)\frac{\sin k\beta}{\sin\beta}d\beta,\quad \int_0^h c\frac{\sin k\beta}{\sin\beta}d\beta,
\]
von denen das zweite in demselben Falle $\frac{\pi}{2}c$ wird. (Es ist nämlich bei der vorigen Behandlung der Fall mit eingeschlossen worden, wo die positive Function im ganzen Intervall constant war). Also muss das erste durch unaufhörliches Wachsen von $n$ zuletzt den Werth $\frac{\pi}{2}f(0)$ annehmen.

Denkt man sich jetzt eine Function $f(\beta)$, die, während $\beta$ von 0 bis $h$ wächst, nie abnimmt, so wird $-f(\beta)$ nie zunehmen. Man hat also, wenn $n$ unendlich wächst:
\[
\int_0^h-f(\beta)\frac{\sin k\beta}{\sin\beta}d\beta=-\frac{\pi}{2}f(0)
\]
und folglich:
\[
\int_0^h f(\beta)\frac{\sin k\beta}{\sin\beta}d\beta=\frac{\pi}{2}f(0).
\]
Die vorhergehenden Resultate lassen sich in folgenden Satz zusammenfassen:
\begin{equation*}
\left\{\begin{minipage}{.82\linewidth}
Ist $f(\beta)$ eine stetige Function von $\beta$, die, während $\beta$ von 0 bis $h$ wächst $\left(\text{wo die Constante } h>0 \text{ und } \leqq\frac{\pi}{2}\right)$, nie vom Abnehmen ins Zunehmen oder umgekehrt übergeht, so wird das Integral:
\par\smallskip\noindent\makebox[\linewidth][c]{$\displaystyle 
\int_0^h\frac{\sin(2n+1)\beta}{\sin\beta}f(\beta)d\beta,
$}\par\smallskip\noindent 
wenn man darin der ganzen Zahl $n$ immer grössere positive Werthe beilegt, zuletzt immerfort weniger als jede angebbare Grösse von $\frac{\pi}{2}f(0)$ verschieden sein.
\end{minipage}\right.
\tag*{(17)}
\end{equation*}

Die Constante $h$ bleibe den vorigen Bestimmungen unterworfen und man denke sich unter $g$ eine zweite Constante, welche kleiner als $h$ und zugleich positiv und von Null verschieden sei. Ist $f(\beta)$ eine für das Intervall von $g$ bis $h$ gegebene stetige Function von $\beta$, die, wenn $\beta$ von $g$ bis $h$ wächst, nie vom Abnehmen ins Zunehmen oder umgekehrt übergeht, so lässt sich nach dem vorigen Satz leicht ermitteln, was aus dem Integral:
\[
\int_g^h\frac{\sin(2n+1)\beta}{\sin\beta}f(\beta)d\beta
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{175}{IX}{155}\DHead{155}{\footnotesize DURCH SINUS- UND COSINUSREIHEN.}\DSig{}{20\textsuperscript{*}}}%
\Folio{L0175}{Volume I\enspace / \enspace IX}{contents-a}{\PrintNumber{L0175}{155}}%
\noindent wird, wenn man $n$ unendlich werden lässt. Da nämlich $f(\beta)$ bloss von $\beta=g$ bis $\beta=h$ gegeben ist, so bleibt die Art der Fortsetzung dieser Function über das genannte Intervall hinaus ganz willkürlich. Denkt man sich $f(\beta)$ für alle Werthe von $\beta$ zwischen 0 und $g$ incl. constant, und zwar $=f(g)$, so hat man eine von $\beta=0$ bis $\beta=h$ stetige Function, welche in diesem ganzen Intervall nie vom Abnehmen ins Zunehmen oder umgekehrt übergeht, und auf welche daher der vorige Satz anwendbar ist. Es wird daher das Integral:
\[
\int_0^h\frac{\sin(2n+1)\beta}{\sin\beta}f(\beta)d\beta,
\]
wenn man $n=\infty$ setzt, $=\frac{\pi}{2}f(0)=\frac{\pi}{2}f(g)$ sein. Zerlegt man dasselbe Integral in die folgenden:
\[
\int_0^g\frac{\sin(2n+1)\beta}{\sin\beta}f(\beta)d\beta+\int_g^h\frac{\sin(2n+1)\beta}{\sin\beta}f(\beta)d\beta
\]
so wird auch das erste $=\frac{\pi}{2}f(0)=\frac{\pi}{2}f(g)$ nach dem vorigen Satz, also muss das zweite für ein unendliches $n$ verschwinden. Es gilt also der Satz:
\begin{equation*}
\left\{\begin{minipage}{.82\linewidth}
Sind $g$ und $h$ Constanten, welche den Bedingungen genügen $g>0$, $\frac{\pi}{2}\geqq h>g$, und geht die Function $f(\beta)$, wenn $\beta$ von $g$ bis $h$ wächst, nie vom Abnehmen ins Zunehmen oder umgekehrt über, so wird das Integral:
\par\smallskip\noindent\makebox[\linewidth][c]{$\displaystyle 
\int_g^h\frac{\sin(2n+1)\beta}{\sin\beta}f(\beta)d\beta
$}\par\smallskip\noindent 
für ein unendlich grosses $n$ der Null gleich.
\end{minipage}\right.
\tag*{(18)}
\end{equation*}

Vermittelst der Sätze (17) und (18) ist es nun leicht, die zu Ende des \S. 4. aufgestellte Behauptung zu beweisen.

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 6.
\end{center}

Die Summe der $2n+1$ ersten Glieder der zu untersuchenden Reihe war durch das Integral:
\[
\frac{1}{\pi}\int_{-\pi}^{+\pi}d\beta\,\varphi(\beta)\frac{\sin(2n+1)\frac{\beta-x}{2}}{2\sin\frac{\beta-x}{2}}
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{176}{IX}{156}\DHead{156}{\footnotesize ÜBER DIE DARSTELLUNG GANZ WILLKÜRLICHER FUNCTIONEN}}%
\Folio{L0176}{Volume I\enspace / \enspace IX}{contents-a}{\PrintNumber{L0176}{156}}%
\noindent ausgedrückt. Wir haben früher vorausgesetzt, dass die Function $\varphi(\beta)$ für das ganze Intervall von $\beta=-\pi$ bis $\beta=\pi$ stetig ist; wir können aber, ohne die folgende Untersuchung im Geringsten zu erschweren, die Annahme machen, dass $\varphi(\beta)$ für einzelne Werthe von $\beta$ eine plötzliche Veränderung erleidet, ohne jedoch unendlich zu werden. Die Curve, deren Abscisse $\beta$ und deren Ordinate $\varphi(\beta)$ ist, besteht alsdann aus mehreren Stücken, deren Zusammenhang über den Punkten der Abscissenaxe, die jenen besonderen Werthen von $\beta$ entsprechen, unterbrochen ist, und für jede solche Abscisse finden eigentlich zwei Ordinaten statt, wovon die eine dem dort endenden und die andere dem dort beginnenden Curvenstück angehört. Es wird im Folgenden nöthig sein, diese beiden Werthe von $\varphi(\beta)$ zu unterscheiden, und wir werden sie durch $\varphi(\beta-0)$ und $\varphi(\beta+0)$ bezeichnen. Um unnütze, die folgende Darstellung verlängernde Unterscheidungen zu vermeiden, bemerke man, dass dieselbe Bezeichnung auch für die Werthe von $\beta$ gelten kann, für welche keine Unterbrechung der Stetigkeit stattfindet, wo dann natürlich $\varphi(\beta-0)$ und $\varphi(\beta+0)$ beide mit $\varphi(\beta)$ gleichbedeutend sind.

Das obige Integral lässt sich nach (9) in die folgenden zerlegen:
\[
\frac{1}{\pi}\int_{-\pi}^{x}d\beta\,\varphi(\beta)\frac{\sin(2n+1)\frac{\beta-x}{2}}{2\sin\frac{\beta-x}{2}},\quad \frac{1}{\pi}\int_{x}^{\pi}d\beta\,\varphi(\beta)\frac{\sin(2n+1)\frac{\beta-x}{2}}{2\sin\frac{\beta-x}{2}}
\]
oder nach (4):
\[
\frac{1}{\pi}\int_{-(\pi+x)}^{0}d\beta\,\varphi(x+\beta)\frac{\sin(2n+1)\frac{\beta}{2}}{2\sin\frac{\beta}{2}},\quad \frac{1}{\pi}\int_{0}^{\pi-x}d\beta\,\varphi(x+\beta)\frac{\sin(2n+1)\frac{\beta}{2}}{2\sin\frac{\beta}{2}}.
\]
Wendet man (3) auf beide an und nachher noch (2) und (5) auf das erste, so kommt:
\begin{equation*}
\frac{1}{\pi}\int_0^{\frac{\pi+x}{2}}d\beta\,\varphi(x-2\beta)\frac{\sin(2n+1)\beta}{\sin\beta},\quad \frac{1}{\pi}\int_0^{\frac{\pi-x}{2}}d\beta\,\varphi(x+2\beta)\frac{\sin(2n+1)\beta}{\sin\beta}.
\tag*{(19)}
\end{equation*}

Wir betrachten jetzt das zweite dieser Integrale, abgesehen von dem constanten Factor $\frac{1}{\pi}$. Da $x$ zwischen $-\pi$ und $+\pi$ liegt, so liegt $\frac{\pi-x}{2}$ zwischen 0 und $\pi$. Ist $\frac{\pi-x}{2}=0$, was für $x=\pi$ der Fall ist, so ist das%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{177}{IX}{157}\DHead{157}{\footnotesize DURCH SINUS- UND COSINUSREIHEN.}}%
\Folio{L0177}{Volume I\enspace / \enspace IX}{contents-a}{\PrintNumber{L0177}{157}}%
Integral für jedes $n$ Null und erfordert keine weitere Untersuchung. Nehmen wir zunächst an, $\frac{\pi-x}{2}$ sei nicht grösser als $\frac{\pi}{2}\cdot$ Man bezeichne mit $e_1$, $e_2$, $\Ddots{3}$, $e_\nu$, wie sie der Grösse nach auf einander folgen, die Werthe von $\beta$, für welche \textit{erstens} $\varphi(x+2\beta)$ innerhalb des Intervalls von $\beta=0$ bis $\beta=\frac{\pi-x}{2}$ eine Unterbrechung der Stetigkeit erleidet und \textit{zweitens} vom Zunehmen ins Abnehmen oder vom Abnehmen ins Zunehmen übergeht, und zerlege das Integral in andere zwischen den Grenzen 0 und $e_1$, $e_1$ und $e_2$, $\Ddots{3}$, $e_\nu$ und $\frac{\pi-x}{2}$ genommen. Auf alle diese neuen Integrale, mit Ausnahme des ersten, ist der Satz (18) offenbar anwendbar, da innerhalb der Grenze eines jeden die Function keine Unterbrechung der Stetigkeit erleidet und nicht vom Abnehmen ins Zunehmen oder umgekehrt übergeht; alle nähern sich daher ins Unendliche der Null, wenn man $n$ über alle Grenzen hinaus wachsen lässt. Das erste hingegen erfüllt die Bedingungen (17) und geht bei unaufhörlichem Wachsen von $n$ zuletzt in den Werth $\frac{\pi}{2}\varphi(x+0)$ über. Also wird das Integral:
\[\int_0^{\frac{\pi-x}{2}}d\beta\,\varphi(x+2\beta)\,\frac{\sin(2n+1)\beta}{\sin\beta}\]
für $n=\infty$ den Werth $\frac{\pi}{2}\varphi(x+0)$ annehmen.

Liegt $\frac{\pi-x}{2}$ über $\frac{\pi}{2}$ oder ist $x$ negativ, so zerlege man das vorige Integral in zwei andere zwischen den Grenzen 0 und $\frac{\pi}{2}$, $\frac{\pi}{2}$ und $\frac{\pi-x}{2}\cdot$ Auf das erste dieser neuen Integrale bleibt das vorige Verfahren anwendbar, und dasselbe wird also $\frac{\pi}{2}\varphi(x+0)$, wenn man $n$ unendlich gross werden lässt. Das andere:
\[\int_{\frac{\pi}{2}}^{\frac{\pi-x}{2}}d\beta\,\varphi(x+2\beta)\,\frac{\sin(2n+1)\beta}{\sin\beta}\]
kann nach (4) und (5) in die Form gebracht werden:
\[-\int_{\frac{\pi}{2}}^{\frac{(\pi+x)}{2}}d\beta\,\varphi(x+2\pi-2\beta)\,\frac{\sin(2n+1)(\pi-\beta)}{\sin(\pi-\beta)}\mathpunct{\cdot}\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{178}{IX}{158}\DHead{158}{\footnotesize ÜBER DIE DARSTELLUNG GANZ WILLKÜRLICHER FUNCTIONEN}}%
\Folio{L0178}{Volume I\enspace / \enspace IX}{contents-a}{\PrintNumber{L0178}{158}}%
Wendet man (2) an, und setzt $\sin\beta$ statt $\sin(\pi-\beta)$ und $\sin(2n+1)\beta$ statt $\sin(2n+1)(\pi-\beta)$ (da $n$ eine ganze Zahl ist), so geht das Integral über in:
\[\int_{\frac{\pi+x}{2}}^{\frac{\pi}{2}}\varphi(x+2\pi-2\beta)\,\frac{\sin(2n+1)\beta}{\sin\beta}\,d\beta.\]
Da $x$, wie vorher gesagt wurde, in diesem Falle negativ ist und also zwischen 0 und $-\pi$ liegt, so ist $\frac{\pi+x}{2}$ positiv und von Null verschieden, den einzigen Fall ausgenommen, wo $x=-\pi$. Zerlegt man das Integral in andere, zwischen deren Grenzen $\varphi(x+2\pi-2\beta)$ weder eine Unterbrechung der Continuität erleidet noch aus dem Zunehmen ins Abnehmen oder umgekehrt übergeht, so werden alle diese Integrale nach (18) für $n=\infty$ der Null gleich. Dieses Resultat gilt nicht, wenn $\frac{\pi+x}{2}=0$ und also $x=-\pi$, da alsdann auf das erste der durch Zerlegung entstehenden Integrale nicht der Satz (18) sondern der Satz (17) angewendet werden muss. Dieses erste Integral ist alsdann (wegen $x=-\pi$):
\[\int_0^{e_1}d\beta\,\varphi(x+2\pi-2\beta)\,\frac{\sin(2n+1)\beta}{\sin\beta}=\int_0^{e_1}d\beta\,\varphi(\pi-2\beta)\,\frac{\sin(2n+1)\beta}{\sin\beta}\]
und wird also für $n=\infty$ den Werth $\frac{\pi}{2}\varphi(\pi-0)$ erhalten, während alle übrigen verschwinden.

Vereinigt man die verschiedenen für das zweite Integral (19) gefundenen Resultate, so ergiebt sich, dass dieses Integral durch unaufhörliches Wachsen der darin enthaltenen ganzen Zahl $n$ für jedes zwischen $-\pi$ und $+\pi$ gelegene $x$ in den Werth $\frac{1}{2}\varphi(x+0)$ übergeht. Für $x=\pi$ und $x=-\pi$ erleidet das Resultat eine Ausnahme: in dem erstern Falle ist das Integral Null, im andern wird es $\frac{1}{2}[\varphi(\pi-0)+\varphi(-\pi+0)]$. Aus einer ganz ähnlichen Untersuchung des ersten Integrals (19) folgt, dass dasselbe für $n=\infty$ im Allgemeinen $\frac{1}{2}\varphi(x-0)$ wird, aber in den besondern Fällen, $x=-\pi$ und $x=\pi$, respective Null und $\frac{1}{2}[\varphi(\pi-0)+\varphi(-\pi+0)]$.

Erinnert man sich nun, dass die beiden Integrale (19) zusammengenommen die Summe der $2n+1$ ersten Glieder der Reihe darstellen:
\begin{equation*}
\tag*{(20)}
\left\{\begin{aligned}
&\tfrac{1}{2}b_0+b_1\cos x+b_2\cos 2x+\Dcdots{3}+b_m\cos mx+\Dcdots{3}\\
&\qquad+a_1\sin x+a_2\sin 2x+\Dcdots{3}+a_m\sin mx+\Dcdots{3},
\end{aligned}\right.
\end{equation*}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{179}{IX}{159}\DHead{159}{\footnotesize DURCH SINUS- UND COSINUSREIHEN.}}%
\Folio{L0179}{Volume I\enspace / \enspace IX}{contents-a}{\PrintNumber{L0179}{159}}%
\noindent wo die Coefficienten durch die Gleichungen:
\[b_m=\frac{1}{\pi}\int_{-\pi}^{+\pi}d\beta\,\varphi(\beta)\cos m\beta,\quad a_m=\frac{1}{\pi}\int_{-\pi}^{+\pi}d\beta\,\varphi(\beta)\sin m\beta\]
zu bestimmen sind, so geht aus dem Vorhergehenden ganz streng hervor, dass diese Reihe immer convergirt, d. h. dass es immer einen gewissen Werth giebt, von dem die Summe der $2n+1$ ersten Glieder der Reihe, wenn $n$ über alle Grenzen hinaus wachsend gedacht wird, zuletzt immerfort um weniger als jede angebbare Grösse verschieden sein wird, und dass dieser Werth oder die Summe der unendlichen Reihe, wenn $x$ zwischen $-\pi$ und $\pi$ liegt, durch $\frac{1}{2}[\varphi(x+0)+\varphi(x-0)]$, für $x=\pi$ und $x=-\pi$ aber durch $\frac{1}{2}[\varphi(\pi-0)+\varphi(-\pi+0)]$ dargestellt wird.

Dieses Resultat umfasst alle Fälle; ist $x$ keiner von den besondern Werthen, für welche die Stetigkeit von $\varphi(x)$ unterbrochen wird, so sind $\varphi(x+0)$ und $\varphi(x-0)$ einander gleich, und der Werth der Reihe wird also $\varphi(x)$. Wo eine Unterbrechung der Stetigkeit eintritt und also die Function $\varphi(x)$ eigentlich zwei Werthe hat, stellt die Reihe, welche ihrer Natur nach für jedes $x$ einwerthig ist, die halbe Summe dieser Werthe dar. An den Grenzen des Intervalls von $-\pi$ bis $+\pi$, d. h. für diese Werthe selbst, ist die Summe der unendlichen Reihe gleich der halben Summe der beiden Werthe $\varphi(\pi)$ und $\varphi(-\pi)$. Man sieht daraus, dass die Reihe die Function $\varphi(x)$ an den Grenzen des Intervalls nur dann richtig darstellt, wenn $\varphi(\pi)=\varphi(-\pi)$ ist.

Wir haben schon früher bemerkt, dass die eben untersuchte Reihe (20) oder (15) die Reihen (13) und (14) als specielle Fälle in sich begreift. Man braucht sich nur die Function $\varphi(x)$ für den halben Umfang des Intervalls, nämlich $x=0$ bis $x=\pi$, als ganz beliebig gegeben zu denken und für die Werthe zwischen 0 und $-\pi$ fortgesetzt zu denken, wie es die Gleichungen $\varphi(-x)=\varphi(x)$ oder $\varphi(-x)=-\varphi(x)$ vorschreiben, um respective zu (14) und (13) zu gelangen. Ich will dies noch mit zwei Worten für den ersten Fall zeigen, weil sich aus dieser Ableitung eine Eigenschaft der Reihe (14) ergiebt, welche bei der frühern Behandlung nicht hervortrat.

Setzt man die von 0 bis $\pi$ beliebige Function $\varphi(x)$ nach der Gleichung $\varphi(-x)=\varphi(x)$ fort, so ist klar, dass für $x=0$ keine Unterbrechung der Stetigkeit eintreten und dass $\varphi(-\pi)=\varphi(\pi)$ sein wird. Die Reihe (20) wird also $\varphi(0)$ für $x=0$, und $\varphi(\pi)$ für $x=\pi$. Die Gleichungen für die Coefficienten%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{180}{IX}{160}\DHead{160}{\footnotesize DARSTELLUNG WILLKÜRLICHER FUNCTIONEN DURCH SINUS- UND COSINUSREIHEN.}}%
\Folio{L0180}{Volume I\enspace / \enspace IX}{contents-a}{\PrintNumber{L0180}{160}}%
werden durch Zerlegung der darin enthaltenen Integrale:
\begin{align*}
b_m&=\frac{1}{\pi}\int_{-\pi}^{0}d\beta\,\varphi(\beta)\cos m\beta+\frac{1}{\pi}\int_0^{\pi}d\beta\,\varphi(\beta)\cos m\beta,\\
a_m&=\frac{1}{\pi}\int_{-\pi}^{0}d\beta\,\varphi(\beta)\sin m\beta+\frac{1}{\pi}\int_0^{\pi}d\beta\,\varphi(\beta)\sin m\beta.
\end{align*}
Wendet man auf die beiden von $-\pi$ bis 0 genommenen Integrale nach einander (5) und (2) an und berücksichtigt, dass:
\[\varphi(-\beta)=\varphi(\beta),\quad\cos(-m\beta)=\cos m\beta,\quad\sin(-m\beta)=-\sin m\beta,\]
so erhält man:
\[b_m=\frac{2}{\pi}\int_0^{\pi}d\beta\,\varphi(\beta)\cos m\beta,\quad a_m=0.\]
Die von $x=0$ bis $x=\pi$ ganz beliebig gegebene Function $\varphi(x)$ wird also durch die Reihe:
\[\tfrac{1}{2}b_0+b_1\cos x+b_2\cos 2x+\Dcdots{3}+b_m\cos mx+\Dcdots{3}\]
dargestellt, welche auch für die das Intervall begrenzenden Werthe 0 und $\pi$ noch gültig ist. Es versteht sich dabei von selbst, dass, wenn $\varphi(x)$ zwischen 0 und $\pi$ eine Unterbrechung der Stetigkeit erleidet, die Reihe für jeden solchen Werth von $x$ die halbe Summe der entsprechenden Werthe von $\varphi(x)$ ausdrückt. Auf ganz ähnliche Weise gelangt man zu der Reihe (13) und findet, dass diese im Allgemeinen für $x=0$ und $x=\pi$ nicht mehr richtig ist, was sich aber in diesem Fall ganz von selbst versteht, da die Reihe, wie auch ihre Coefficienten beschaffen sein mögen, für die genannten Werthe verschwindet.

\DRule%
\par\endgroup%
\Needspace{.49\textheight}\bigskip%
\DMarkPage{L0181}{X. Heat}%
\begingroup%
\PrintInfo{\DPage{181}{X}{161}\DHead{}{}\DSig{G. Lejeune Dirichlet’s Werke.}{21}}%
\PrintInfo{\DPage{182}{X}{162}\DHead{}{}}%
\Folio{L0181}{Volume I\enspace / \enspace X}{contents-a}{\PrintNumber{L0181}{161}--\PrintNumber{L0182}{162}}%
\begin{center}
{\Large SOLUTION D’UNE QUESTION RELATIVE A LA\\
THÉORIE MATHÉMATIQUE DE LA CHALEUR.\par}

\smallskip{}
{\footnotesize PAR}

\smallskip{}
M. G. LEJEUNE DIRICHLET,\\
{\scriptsize PROF. DE MATH.}
\end{center}

\smallskip{}
\DBand{\textls{Crelle}, Journal für die reine und angewandte Mathematik, Bd. 5 p. 287---295.}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{183}{X}{163}\DHead{}{}\DSig{}{21\textsuperscript{*}}}%
\Folio{L0183}{Volume I\enspace / \enspace X}{contents-a}{\PrintNumber{L0183}{163}}%
\begin{center}
{\large SOLUTION D’UNE QUESTION RELATIVE A LA THÉORIE\\
MATHÉMATIQUE DE LA CHALEUR.\par}
\end{center}

\DRule[.09\linewidth]

La question qui va nous occuper et qui a pour objet de déterminer les états successifs d’une barre primitivement échauffée d’une manière quelconque et dont les deux extrémités sont entretenues à des températures données en fonction du temps, a déjà été résolue par M. \textsc{Fourier} dans un Mémoire inséré dans le Vol. VIII de la collection de l’Académie Royale des Sciences de Paris. La méthode dont cet illustre géomètre a fait usage dans cette recherche est une espèce singulière de passage du fini à l’infini, et offre un nouvel exemple de la fécondité de ce procédé analytique qui avait déjà conduit l’auteur à tant de résultats remarquables dans son grand ouvrage sur la théorie de la chaleur. J’ai traité la même question par une analyse dont la marche diffère beaucoup de celle de M. \textsc{Fourier} et qui donne lieu à l’emploi de quelques artifices de calcul, qui paraissent pouvoir être utiles dans d’autres recherches.

\DRule

Pour simplifier les calculs, nous supposerons l’unité linéaire qui est arbitraire, tellement choisie que la longueur de la barre soit égale à $\pi$, cette lettre désignant à l’ordinaire le rapport du diamètre à la circonférence. Soit $x$ la distance d’un point quelconque de la barre à l’une de ses extrémités, que nous nommerons la première extrémité. La température du point $x$ à l’instant $t$ est une fonction $u$ de $x$ et de $t$, et c’est cette fonction qui fait l’objet de la question. Soit $F(t)$ la fonction donnée de $t$ qui exprime la température à laquelle la première extrémité est entretenue, et soit de même $f(t)$ la température de la sesonde extrémité, $F(t)$ et $f(t)$ étant des fonctions arbitraires dont les valeurs sont données pour toute valeur positive de $t$, et désignons enfin par $\varphi(x)$ la température initiale du point dont l’abscisse est $x$.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{184}{X}{164}\DHead{164}{\footnotesize SOLUTION D’UNE QUESTION}}%
\Folio{L0184}{Volume I\enspace / \enspace X}{contents-a}{\PrintNumber{L0184}{164}}%
En faisant abstraction du rayonnement latéral, la fonction $u$ doit satisfaire à cette équation aux différences partielles $\frac{\partial u}{\partial t}=k\frac{\partial^2u}{\partial x^2}$ dans laquelle $k$ désigne un coefficient dépendant des propriétés spécifiques de la substance dont la barre est formée.

Pour plus de simplicité, nous supposerons égal à l’unité le coefficient $k$ qu’il sera facile de rétablir à la fin du calcul, de sorte que l’équation précédente se changera en celle-ci:
\begin{equation*}\tag*{(1)}
\frac{\partial u}{\partial t}=\frac{\partial^2u}{\partial x^2}.
\end{equation*}

\noindent Cela posé, la fonction cherchée doit évidemment remplir les quatre conditions suivantes:
\begin{equation*}\tag*{(2)}
\left\{\begin{array}{@{}l@{\quad}p{.74\linewidth}@{}}
\text{1\textsuperscript{o}.} & Elle doit satisfaire à l’équation (1) quels que soient $x$ et $t$.\\
\text{2\textsuperscript{o}.} & Pour $x=0$, elle doit se réduire à la fonction donnée $F(t)$.\\
\text{3\textsuperscript{o}.} & Pour $x=\pi$, elle doit se réduire à la fonction $f(t)$ également donnée.\\
\text{4\textsuperscript{o}.} & Lorsque $t$ est nul, elle doit coïncider dans toute l’étendue de la barre, c’est-à-dire tant que $x$ est inférieur à $\pi$, avec la fonction $\varphi(x)$ qui exprime les températures initiales.
\end{array}\right.
\end{equation*}

La question que nous avons à résoudre se partage naturellement en deux autres. On fera d’abord abstraction de la quatrième condition et l’on cherchera une fonction $v$ de $x$ et de $t$ uniquement assujettie à remplir les 3 premières. Il y a une infinité de fonctions qui satisfont à ces 3 conditions, et qui diffèrent entre elles en ce qu’elles se réduisent à des fonctions de $x$ différentes entre elles par la supposition de $t=0$; mais il suffit d’en obtenir une seule. Une pareille fonction $v$ étant trouvée, on y fera $t=0$, ce qui la réduira à une fonction $\chi(x)$ de $x$. On formera ensuite la différence $\varphi(x)-\chi(x)$ et l’on cherchera la fonction entièrement déterminée $w$ de $x$ et de $t$, qui satisfait à l’équation (1), s’évanouit pour $x=0$ et $x=\pi$ quel que soit $t$, et se réduit à $\varphi(x)-\chi(x)$ lorsqu’on y fait $t=0$.

Cette seconde question est résolue depuis longtemps, c’est celle de la détermination du mouvement de la chaleur dans une barre dont l’état initial est exprimé par $\varphi(x)-\chi(x)$ et dont les extrémités sont entretenues à la température zéro. Les deux fonctions $v$ et $w$ dont il vient d’être question, étant%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{185}{X}{165}\DHead{165}{\footnotesize RELATIVE A LA THÉORIE MATHÉMATIQUE DE LA CHALEUR.}}%
\Folio{L0185}{Volume I\enspace / \enspace X}{contents-a}{\PrintNumber{L0185}{165}}%
ajoutées, formeront une nouvelle fonction de $x$ et de $t$, qui remplit l’ensemble des conditions (2). En effet, chacune d’elles satisfaisant à l’équation (1), leur somme y satisfera également. La première se réduisant à $F(t)$ pour $x=0$, et la seconde s’évanouissant dans cette même supposition, leur somme remplira évidemment la seconde des conditions (2). Il en est de même de la troisième de ces conditions. Quant à la quatrième, il est également manifeste qu’elle est satisfaite par la somme $v+w$ que nous venons de former, $v$ se réduisant à $\chi(x)$ et $w$ à $\varphi(x)-\chi(x)$, lorsqu’on y suppose le temps nul. La somme $v+w$ est donc la fonction cherchée $u$.

La marche que nous venons d’indiquer revient à assujettir les deux extrémités d’une barre, l’une à la température $F(t)$, l’autre à la température $f(t)$, sans supposer arbitraire l’état initial de cette barre, à considérer une seconde barre dont les extrémités sont entretenues à la température zéro et dont l’état initial est la différence entre l’état initial arbitraire $\varphi(x)$ et celui de la première barre, et à ajouter ensuite les expressions qui expriment les états variables de ces deux barres.

La recherche de la fonction $v$ peut à son tour se décomposer en deux autres questions plus simples; car il est évident que pour obtenir une fonction qui remplisse les 3 premières des conditions (2), il suffit de chercher d’abord une expression $v'$ qui soit assujettie à la première et à la troisième de ces conditions et qui s’évanouisse pour $x=0$, et de déterminer ensuite une seconde expression $v''$ qui remplisse la première et la seconde, et devienne égale à zéro lorsqu’on y suppose $x=\pi$; la somme $v'+v''$ de ces expressions satisfera manifestement aux 3 premières des conditions (2), et pourra par conséquent être prise pour $v$.

Quant à ces nouvelles fonctions $v'$ et $v''$, il est facile de voir qu’elles peuvent être obtenues de la même manière, c’est-à-dire que l’une d’elles, la première $v'$ par exemple, étant trouvée, l’autre $v''$ s’en déduira immédiatement. Il suffira pour cela, de changer en $F(t)$ la fonction arbitraire $f(t)$ que renferme cette expression $v'$ et d’y remplacer en même temps $x$ par $\pi-x$. Il est évident que l’expression $v'$ ainsi modifiée satisfera toujours à l’équation (1) et que pour $x=0$, $x=\pi$ elle se réduira respectivement à $F(t)$ et à zéro; elle pourra donc être prise pour $v''$.

Toute la difficulté du problème que nous nous sommes proposé de résoudre, se réduit donc à la recherche d’une fonction $v'$ de $x$ et de $t$, qui%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{186}{X}{166}\DHead{166}{\footnotesize SOLUTION D’UNE QUESTION}}%
\Folio{L0186}{Volume I\enspace / \enspace X}{contents-a}{\PrintNumber{L0186}{166}}%
remplisse les 3 conditions de satisfaire à l’équation (1), de s’évanouir pour $x=0$, et de se réduire à $f(t)$ lorsqu’on y fait $x=\pi$.

On satisfait à l’équation:
\[
\frac{\partial u}{\partial t}=\frac{\partial^2u}{\partial x^2}
\]
par une solution particulière de cette forme:
\begin{equation*}
r\cos\alpha t+s\sin\alpha t,\tag*{(3)}
\end{equation*}
$\alpha$ désignant une quantité constante mais arbitraire, et $r$ et $s$ étant des fonctions de $x$ et de $\alpha$ sans $t$. En effet, différentiant l’expression précédente une fois par rapport à $t$, et deux fois par rapport à $x$, et égalant les deux résultats, il viendra:
\[
\frac{\partial^2r}{\partial x^2}\cos\alpha t+\frac{\partial^2s}{\partial x^2}\sin\alpha t=\alpha s\cos\alpha t-\alpha r\sin\alpha t,
\]
équation qui aura évidemment lieu quels que soient $x$ et $t$, si les fonctions $r$ et $s$ sont telles que l’on ait:
\begin{equation*}
\frac{\partial^2r}{\partial x^2}=\alpha s,\quad\frac{\partial^2s}{\partial x^2}=-\alpha r.\tag*{(4)}
\end{equation*}
Ces équations différentielles simultanées étant linéaires et a coefficients constants, il sera facile d’en trouver les intégrales complètes, et comme ces équations sont l’une et l’autre du second ordre, les valeurs générales de $r$ et de $s$ renfermeront chacune deux constantes arbitraires. Ces 4 constantes peuvent servir à assujettir chacune des fonctions $r$ et $s$ à deux conditions. Supposons qu’on les choisisse de manière à avoir $r=0$, $s=0$ lorsque $x=0$, et $r=1$, $s=0$ lorsqu’on fait $x=\pi$. Désignant par $R$ et $S$ les valeurs de $r$ et $s$ ainsi particularisées, nous aurons l’expression:
\begin{equation*}
R\cos\alpha t+S\sin\alpha t\tag*{(5)}
\end{equation*}
qui, outre qu’elle satisfait à l’équation:
\[
\frac{\partial u}{\partial t}=\frac{\partial^2u}{\partial x^2}
\]
jouit encore de la double propriété de s’évanouir pour $x=0$, et de se réduire à $\cos\alpha t$, lorsqu’on y fait $x=\pi$. L’expression précédente étant multipliée par $\psi(\alpha)d\alpha$, $\psi(\alpha)$ désignant une fonction entièrement arbitraire de $\alpha$, et intégrée%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{187}{X}{167}\DHead{167}{\footnotesize RELATIVE A LA THÉORIE MATHÉMATIQUE DE LA CHALEUR.}}%
\Folio{L0187}{Volume I\enspace / \enspace X}{contents-a}{\PrintNumber{L0187}{167}}%
depuis $\alpha=0$ jusqu’à $\alpha=\infty$, donnera cette nouvelle fonction de $x$ et de $t$:
\[
\int_0^\infty(R\cos\alpha t+S\sin\alpha t)\psi(\alpha)d\alpha,
\]
qui satisfera également à l’équation:
\[
\frac{\partial u}{\partial t}=\frac{\partial^2u}{\partial x^2},
\]
s’évanouira pour $x=0$, et deviendra:
\[
\int_0^\infty\psi(\alpha)\cos\alpha t\,d\alpha,
\]
lorsqu’on y fait $x=\pi$. La fonction $\psi(\alpha)$ étant arbitraire, on peut la choisir de manière que l’intégrale précédente devienne égale à la fonction donnée $f(t)$, pour toute valeur positive de $t$. La fonction $\psi(\alpha)$ qui remplit cette condition, est d’après le théorème connu de M. \textsc{Fourier} (\textit{Théorie de la chaleur}, art. 346, pag. 431) celle que donne l’équation:
\[
\psi(\alpha)=\frac{2}{\pi}\int_0^\infty\cos\alpha\mu f(\mu)d\mu,
\]
dans laquelle $\mu$ est une variable auxiliaire qui disparaît par l’intégration définie. Si l’on substitue cette valeur de $\psi(\alpha)$ dans l’expression obtenue plus haut, on aura cette nouvelle expression:
\begin{equation*}
\frac{2}{\pi}\int_0^\infty\int_0^\infty(R\cos\alpha t+S\sin\alpha t)f(\mu)\cos\alpha\mu\,d\alpha\,d\mu,\tag*{(6)}
\end{equation*}
qui remplit les 3 conditions de satisfaire à l’équation:
\[
\frac{\partial u}{\partial t}=\frac{\partial^2u}{\partial x^2},
\]
de s’évanouir pour $x=0$, et de devenir $f(t)$ pour $x=\pi$. Cette expression peut donc être prise pour $v'$. Si l’on change ensuite $x$ en $\pi-x$, et $f(\mu)$ en $F(\mu)$ dans l’expression précédente, on aura une nouvelle expression, que l’on pourra prendre pour $v''$, et il ne restera plus qu’à former la troisième partie $w$ de la solution.

Cette troisième partie exprime, comme nous l’avons vu plus haut, les états successifs d’une barre dont les deux extrémités sont entretenues à la température zéro et dont l’état initial est $\varphi(x)-\chi(x)$, $\varphi(x)$ étant une fonction%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{188}{X}{168}\DHead{168}{\footnotesize SOLUTION D’UNE QUESTION}}%
\Folio{L0188}{Volume I\enspace / \enspace X}{contents-a}{\PrintNumber{L0188}{168}}%
primitivement donnée et $\chi(x)$ désignant la fonction de $x$, à laquelle se réduit la somme $v'+v''=v$, lorsqu’on y fait $t=0$. Quoique, d’après ce que nous avons dit plus haut, il suffise pour la solution de notre problème, d’obtenir une quelconque des fonctions en nombre infini qui remplissent les 3 premières des conditions (2), le choix de cette fonction n’est pas indifférent. Le calcul se simplifie d’une manière remarquable, lorsque l’on prend pour $v$ une fonction telle que l’on puisse prévoir, quelle est la fonction $\chi(x)$ à laquelle elle se réduit pour $t=0$; car alors on pourra former immédiatement la troisième partie $w$, dans la composition de laquelle entre cette fonction $\chi(x)$. La valeur de $v$ précédemment obtenue ne présente pas cette facilité, mais il est facile d’en obtenir une qui remplisse cet objet, en modifiant un peu l’analyse que nous venons d’employer. C’est ce que nous allons faire voir en reprenant ce que nous avons dit depuis que nous sommes parvenu à l’expression (5).

La variable $t$ étant remplacée dans cette expression par $t-\mu$, $\mu$ désignant une nouvelle arbitraire indépendante de $\alpha$, $x$ et $t$, elle ne cessera pas de satisfaire à l’équation:
\[
\frac{\partial u}{\partial t}=\frac{\partial^2u}{\partial x^2}
\]
et de s’évanouir pour $x=0$, quelle que soit la valeur positive ou négative de $t$, mais pour $x=\pi$ elle se réduira à $\cos\alpha(t-\mu)$.

Multipliant l’expression ainsi modifiée par $\frac{1}{\pi}f(\mu)\,d\alpha\,d\mu$ et intégrant depuis $\mu=0$, $\alpha=0$, jusqu’à $\mu=\infty$, $\alpha=\infty$, on aura cette nouvelle fonction de $x$ et de $t$:
\begin{equation*}
\frac{1}{\pi}\int_0^\infty\int_0^\infty(R\cos\alpha(t-\mu)+S\sin\alpha(t-\mu))f(\mu)\,d\alpha\,d\mu,\tag*{(7)}
\end{equation*}
qui satisfait encore à l’équation:
\[
\frac{\partial u}{\partial t}=\frac{\partial^2u}{\partial x^2},
\]
s’évanouit pour $x=0$, et se réduit à:
\[
\frac{1}{\pi}\int_0^\infty\int_0^\infty\cos\alpha(t-\mu)f(\mu)\,d\alpha\,d\mu,
\]
lorsqu’on y fait $x=\pi$. La valeur de cette intégrale double est connue par le%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{189}{X}{169}\DHead{169}{\footnotesize RELATIVE A LA THÉORIE MATHÉMATIQUE DE LA CHALEUR.}\DSig{G. Lejeune Dirichlet’s Werke.}{22}}%
\Folio{L0189}{Volume I\enspace / \enspace X}{contents-a}{\PrintNumber{L0189}{169}}%
théorème de M. \textsc{Fourier} et l’intégration relative à $\mu$ ne s’étendant que depuis $\mu=0$ jusqu’à $\mu=\infty$, cette valeur est $f(t)$ lorsque $t$ est positif, et égale à zéro lorsque le temps $t$ devient négatif. La formule (7) exprime donc les états variables d’une barre dont les deux extrémités ont été entretenues à la température zéro pendant tout le temps infini antérieur à l’instant qui répond à $t=0$, et dont la seconde extrémité est entretenue à la température $f(t)$ à partir de cette époque, la première conservant toujours la température zéro. Or il est évident qu’une barre dont les deux extrémités ont été assujetties à la température zéro pendant un temps infini, a acquis dans tous ses points cette même température zéro. Donc, l’expression (7) doit s’évanouir pour toute valeur de $x$ inférieure à $\pi$, lorsqu’on y fait $t=0$. Il serait d’ailleurs facile d’obtenir cette même conséquence par le seul examen de l’expression (7) et sans aucune considération physique.

Prenant l’expression (7) pour $v'$ et l’expression qui s’en déduit par le changement de $f(\mu)$ en $F(\mu)$ et de $x$ en $\pi-x$, pour $v''$, la somme $v'+v''$ s’évanouira pour $t=0$; la fonction $\chi(x)$ sera nulle et la troisième partie $w$ sera l’expression des états variables d’une barre dont les deux extrémités sont assujetties à la température zéro et dont l’état initial est exprimé par la fonction connue $\varphi(x)$. Cette troisième partie $w$ est donnée par la formule suivante, dans laquelle le signe $\Dsum$ se rapporte à toutes les valeurs positives et entières de $i$:
\[
\frac{2}{\pi}\Dsum e^{-i^2\pdot t}\sin ix\int_0^\pi\varphi(\mu)\sin i\mu\,d\mu,
\]
(\textit{Théorie de la chaleur}, art. 252, pag. 436).

La valeur de $v'$ (7) est sous une forme assez compliquée. Il en est de même de la seconde partie $v''$. Ces deux expressions se simplifient beaucoup lorsqu’on leur donne une forme analogue à celle de la troisième, c’est-à-dire, lorsqu’on les développe en séries de sinus des arcs multiples de $x$. Ce développement est évidemment permis, la variable $x$ ne devant recevoir que des valeurs inférieures à $\pi$ dans l’expression $v'$ (7) et dans l’expression analogue $v''$. Pour transformer la fonction (7) en une pareille série, il suffira de développer $R$ et $S$ qui renferment seules la variable $x$. Faisons donc:
\begin{equation*}
R=\Dsum b_i\sin ix,\quad S=\Dsum c_i\sin ix\tag*{(8)}
\end{equation*}
le signe $\Dsum$ se rapportant comme précédemment aux valeurs positives et entières%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{190}{X}{170}\DHead{170}{\footnotesize SOLUTION D’UNE QUESTION}}%
\Folio{L0190}{Volume I\enspace / \enspace X}{contents-a}{\PrintNumber{L0190}{170}}%
de $i$. Les coefficients $b_i$ et $c_i$ qui ne peuvent dépendre que de $\alpha$, seront donnés par ces intégrales définies, d’après la théorie connue des séries de sinus:
\begin{equation*}\tag*{(9)}
b_i=\frac{2}{\pi}\int_0^\pi R\sin ix\,dx,\quad c_i=\frac{2}{\pi}\int_0^\pi S\sin ix\,dx.
\end{equation*}

\noindent On peut obtenir les valeurs de ces deux intégrales définies sans être obligé de résoudre les équations différentielles (4).

Pour y parvenir, nous remplacerons dans les expressions précédentes de $b_i$ et $c_i$, $R$ et $S$ par les différentielles secondes $-\frac{1}{\alpha}\cdot\frac{\partial^2S}{\partial x^2}$, $\frac{1}{\alpha}\cdot\frac{\partial^2R}{\partial x^2}$ qui leur sont respectivement égales en vertu des équations (4) dont $R$ et $S$ sont des intégrales particulières. Intégrant ensuite deux fois par parties les expressions de $b_i$ et $c_i$, et observant qu’à la première limite $x=0$, $\sin ix$, $R$ et $S$ sont nulles, et qu’à la seconde limite $x=\pi$, on a $\sin i\pi=0$, $R=1$, $S=0$, il viendra:
\begin{align*}
b_i&=\frac{2}{\pi}\cdot\frac{i^2}{\alpha}\int_0^\pi S\sin ix\,dx,\\
c_i&=-\frac{2}{\pi}\cdot\frac{i\cos i\pi}{\alpha}-\frac{2i^2}{\pi\alpha}\int_0^\pi R\sin ix\,dx.
\end{align*}

\noindent Mais d’après les équations (9) les deux intégrales précédentes sont respectivement équivalentes à $\frac{\pi}{2}b_i$, $\frac{\pi}{2}c_i$. La substitution de ces valeurs donne ces deux relations entre $b_i$ et $c_i$:
\[
b_i=\frac{i^2}{\alpha}c_i,\quad c_i=-\frac{2}{\pi}\cdot\frac{i\cos i\pi}{\alpha}-\frac{i^2}{\alpha}b_i,
\]

\noindent d’où l’on tire:
\[
b_i=-\frac{2}{\pi}\cdot\frac{i^3\cos i\pi}{\alpha^2+i^4},\quad c_i=-\frac{2}{\pi}\cdot\frac{i\alpha\cos i\pi}{\alpha^2+i^4}.
\]

\noindent Mettant ces valeurs des coefficients $b_i$ et $c_i$ dans $R$ et $S$ (8), substituant ensuite $R$ et $S$ ainsi transformées dans l’expression (7) et intervertissant l’ordre des signes $\Dsum$ et $\int$, l’expression (7) deviendra:
\begin{equation*}\tag*{(10)}
-\frac{1}{\pi}\int_0^\infty f(\mu)\,d\mu\,\Dsum\frac{2i\cos i\pi\sin ix}{\pi}\left(\int_0^\infty\frac{i^2\cos\alpha(t-\mu)}{\alpha^2+i^4}\,d\alpha+\int_0^\infty\frac{\alpha\sin\alpha(t-\mu)}{\alpha^2+i^4}\,d\alpha\right).
\end{equation*}

\noindent Les deux intégrales relatives à $\alpha$ que renferme cette expression sont faciles à%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{191}{X}{171}\DHead{171}{\footnotesize RELATIVE A LA THÉORIE MATHÉMATIQUE DE LA CHALEUR.}\DSig{}{22\textsuperscript{*}}}%
\Folio{L0191}{Volume I\enspace / \enspace X}{contents-a}{\PrintNumber{L0191}{171}}%
obtenir par les formules connues. On a, comme l’on sait:
\[
\int_0^\infty\frac{b\cos\alpha l}{b^2+\alpha^2}\,d\alpha=\frac{\pi}{2}e^{\mp bl},\quad\int_0^\infty\frac{\alpha\sin\alpha l}{\alpha^2+b^2}\,d\alpha=\pm\frac{\pi}{2}e^{\mp bl},
\]

\noindent $b$ désignant une quantité positive, et le signe supérieur ou le signe inférieur ayant lieu selon que $l$ est positif ou négatif. En comparant ces résultats avec les intégrales précédentes, on voit que ces deux intégrales ont l’une et l’autre la valeur $\frac{\pi}{2}e^{-i^2(t-\mu)}$ lorsque $t-\mu$ est positif, et que lorsque $t-\mu$ est négatif, elles ont respectivement les valeurs:
\[
\frac{\pi}{2}e^{i^2(t-\mu)},\quad-\frac{\pi}{2}e^{i^2(t-\mu)},
\]

\noindent qui ne diffèrent que par les signes. Donc, la somme de ces intégrales est $\pi e^{-i^2(t-\mu)}$ ou nulle, selon que $t-\mu$ est positif ou négatif. Il suit de là que la série contenue dans la formule (10) peut être remplacée par:
\begin{equation*}\tag*{(11)}
2\Dsum ie^{-i^2(t-\mu)}\cos i\pi\sin ix,
\end{equation*}

\noindent lorsque $t-\mu$ est positif, c’est-à-dire tant que $\mu$ est inférieur à $t$, et qu’elle se réduit à zéro, lorsque $\mu$ surpasse $t$. La fonction de $\mu$ qui doit être intégrée depuis $\mu=0$ jusqu’à $\mu=\infty$, et dont la série en question est facteur, s’évanouit donc aussi pour toutes les valeurs de $\mu$ supérieures à $t$.

On pourra donc n’intégrer que depuis $\mu=0$ jusqu’à $\mu=t$; changeant ainsi la limite supérieure de l’intégrale (10) et remplaçant la série qui y entre par l’expression (11), qui lui est équivalente tant que $\mu<t$, c’est-à-dire dans toute l’étendue de l’intégration, l’expression (10) prendra cette forme très simple:
\[
-\frac{2}{\pi}\int_0^t f(\mu)\,d\mu\,\Dsum ie^{-i^2(t-\mu)}\cos i\pi\sin ix,
\]

\noindent ou ce qui revient au même, en intervertissant l’ordre des signes $\int$ et $\Dsum$:
\[
-\frac{2}{\pi}\Dsum ie^{-i^2t}\cos i\pi\sin ix\int_0^t e^{i^2\mu}f(\mu)\,d\mu.
\]

Ayant ainsi obtenu la première partie $v'$ de la solution, on en déduira la seconde $v''$ en changeant $x$ en $\pi-x$ et $f(\mu)$ en $F(\mu)$. Si l’on ajoute ensuite $v'$ et $v''$ à la troisième partie $w$ déjà formée plus haut, on obtiendra l’expression suivante de la température variable $u$ du point dont l’abscisse est $x$:%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{192}{X}{172}\DHead{172}{\footnotesize QUESTION RELATIVE A LA THÉORIE DE LA CHALEUR.}}%
\Folio{L0192}{Volume I\enspace / \enspace X}{contents-a}{\PrintNumber{L0192}{172}}%
\begin{align*}
u={}&-\frac{2}{\pi}\Dsum ie^{-i^2t}\cos i\pi\sin ix\int_0^t e^{i^2\mu}f(\mu)\,d\mu\\
&-\frac{2}{\pi}\Dsum ie^{-i^2t}\sin ix\int_0^t e^{i^2\mu}F(\mu)\,d\mu\\
&+\frac{2}{\pi}\Dsum e^{-i^2t}\sin ix\int_0^\pi\varphi(\mu)\sin i\mu\,d\mu.
\end{align*}

\noindent Cette expression diffère un peu par la forme du résultat que M. \textsc{Fourier} a donné. Pour la faire coïncider avec la formule que l’on trouve dans le Mémoire déjà cité, il faut remplacer l’intégrale qui entre dans la première partie $v'$ de $u$ par cette expression que donne l’intégration par parties:
\[
\frac{e^{i^2t}f(t)-f(0)}{i^2}-\frac{1}{i^2}\int_0^t e^{i^2\mu}f'(\mu)\,d\mu,
\]

\noindent $f'(\mu)$ désignant la fonction dérivée de $f(\mu)$.

La première partie $v'$ se change ainsi en:
\[
-\frac{2}{\pi}f(t)\Dsum\frac{\cos i\pi\sin ix}{i}+\frac{2}{\pi}\Dsum e^{-i^2t}\cos i\pi\frac{\sin ix}{i}\left(f(0)+\int_0^t e^{i^2\mu}f'(\mu)\,d\mu\right).
\]

\noindent Mettant maintenant à la place de $\Dsum\frac{\cos i\pi\sin ix}{i}$ sa valeur connue $-\frac{1}{2}x$, $v'$ prendra cette forme:
\[
\frac{x}{\pi}f(t)+\frac{2}{\pi}\Dsum e^{-i^2t}\cos i\pi\frac{\sin ix}{i}\left(f(0)+\int_0^t e^{i^2\mu}f'(\mu)\,d\mu\right).
\]

Si l’on transforme $v''$ d’une manière analogue et que l’on ajoute ensuite les 3 parties $v'$, $v''$ et $w$, on aura l’expression de la température $u$, telle que M. \textsc{Fourier} l’a donnée.

\DRule%
\par\endgroup%
\Needspace{.49\textheight}\bigskip%
\DMarkPage{L0193}{XI. Reciprocity}%
\begingroup%
\PrintInfo{\DPage{193}{XI}{173}\DHead{}{}}%
\PrintInfo{\DPage{194}{XI}{174}\DHead{}{}}%
\Folio{L0193}{Volume I\enspace / \enspace XI}{contents-a}{\PrintNumber{L0193}{173}--\PrintNumber{L0194}{174}}%
\begin{center}
{\Large DÉMONSTRATION D’UNE PROPRIÉTÉ\\
ANALOGUE A LA LOI DE RÉCIPROCITÉ QUI\\
EXISTE ENTRE DEUX NOMBRES PREMIERS\\
QUELCONQUES.\par}

\smallskip

\textsc{par}

\smallskip

{\large M. G. LEJEUNE DIRICHLET,\par}

\textsc{prof. de math.}
\end{center}

\smallskip

\DBand{\textls{Crelle}, Journal für die reine und angewandte Mathematik, Bd. 9 p. 379---389.}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{195}{XI}{175}\DHead{}{}}%
\Folio{L0195}{Volume I\enspace / \enspace XI}{contents-a}{\PrintNumber{L0195}{175}}%
\begin{center}
{\large DÉMONSTRATION D’UNE PROPRIÉTÉ ANALOGUE A LA LOI DE\\
RÉCIPROCITÉ QUI EXISTE ENTRE DEUX NOMBRES PREMIERS\\
QUELCONQUES.\par}
\end{center}
\DRule

Dans un mémoire qui vient d’être publié dans le recueil de la Société Royale de Gottingue, M. \textsc{Gauss} a étendu le domaine de l’analyse indéterminée aux expressions de la forme $t+u\sqrt{-1}$, $t$ et $u$ désignant des nombres entiers positifs ou négatifs. Ce grand géomètre a reconnu que les expressions de cette espèce se rapprochent entièrement par leurs propriétés des nombres entiers réels qu’elles comprennent d’ailleurs comme cas particulier. L’analogie qui existe à cet égard est telle que les énoncés des théorèmes connus relatifs aux entiers réels peuvent être transportés pour la plupart presque littéralement dans la théorie des nombres ainsi généralisée. Il n’en est pas de même des démonstrations qui paraissent présenter de nouvelles difficultés si l’on excepte les théorèmes très simples qui dérivent immédiatement des notions fondamentales. L’induction appliquée à des questions d’un ordre plus élevé, a fait connaître à M. \textsc{Gauss} une proposition qui ne le cède, ni en simplicité ni en élégance, au théorème si célèbre sous le nom de loi de réciprocité. Quant à la démonstration de ce nouveau théorème, que l’illustre auteur juge sujette à de grandes difficultés, il la renvoie à un autre mémoire où elle sera exposée avec celle d’une autre proposition plus générale. Je me propose de démontrer dans ce mémoire le théorème dont il s’agit par des considérations fort simples et qui mériteront peut-être de fixer un instant l’attention parce qu’elles sont également applicables à d’autres questions\DMark{*)}\PrintNote{L0195-1}{175}{\DMark{*)}\, On peut, au lieu des expressions de la forme $t+u\sqrt{-1}$, considérer celles de la forme plus générale $t+u\sqrt{a}$, $a$ étant sans diviseur carré. Les expressions de ce genre, considérées sous le même point de vue, donnent lieu à des théorèmes analogues à celui qui fait l’objet de ce mémoire et susceptibles d’une démonstration toute semblable.}.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{196}{XI}{176}\DHead{176}{\footnotesize DÉMONSTRATION D’UNE PROPRIÉTÉ ANALOGUE A LA LOI DE RÉCIPROCITÉ}}%
\Folio{L0196}{Volume I\enspace / \enspace XI}{contents-a}{\PrintNumber{L0196}{176}}%
J’entre en matière en énonçant quelques définitions et en démontrant plusieurs propositions préliminaires, qui se trouvent déjà pour la plupart dans le mémoire cité plus haut.

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 1.
\end{center}

Une expression de la forme $g+h\sqrt{-1}$, $g$ et $h$ désignant des entiers réels, sans excepter zéro, sera dite un nombre entier complexe. Il résulte de là que les entiers réels sont des cas particuliers des entiers complexes. Cette définition posée, il n’est besoin d’aucune explication pour indiquer le sens que l’on doit attacher aux mots divisibilité et congruence. De même que tout nombre réel est divisible par $\pm1$, tout nombre complexe doit être considéré comme contenant les facteurs $\pm1$, $\pm\sqrt{-1}$. Un nombre complexe sera dit premier lorsqu’il ne peut être décomposé en deux facteurs différents l’un et l’autre de $\pm1$ et $\pm\sqrt{-1}$. Voyons d’après cela comment on peut reconnaître si un nombre complexe $g+h\sqrt{-1}$ est premier ou non. Pour cela nous distinguerons deux cas selon que les deux termes $g$, $h$ du nombre complexe sont ou ne sont pas l’un et l’autre différents de zéro. Le second de ces deux cas semble se subdiviser; le terme subsistant pouvant être réel ou le produit de $\sqrt{-1}$ et d’un nombre réel. Mais il est facile de voir que cela revient au même, car si $h\sqrt{-1}$ est premier, $h$ l’est pareillement et réciproquement. Or, pour qu’un nombre réel $q$, considéré comme complexe, soit premier, il faut d’abord qu’il le soit aussi sous le point de vue ordinaire. Mais cela ne suffit pas; il doit en outre, abstraction faite du signe, être de la forme $4n+3$; car s’il avait la forme $4n+1$ qui entraîne toujours celle-ci: $c^2+d^2$, il serait décomposable dans les facteurs $c+d\sqrt{-1}$ et $c-d\sqrt{-1}$. Réciproquement, tout nombre premier réel $q$ qui, abstraction faite du signe, est de la forme $4n+3$, doit être aussi considéré comme premier dans la théorie des nombres complexes; car si l’on avait:
\[q=(c+d\sqrt{-1})(e+f\sqrt{-1}),\]
on aurait aussi:
\[q=(c-d\sqrt{-1})(e-f\sqrt{-1})\]
et par conséquent, en multipliant:
\[q^2=(c^2+d^2)(e^2+f^2),\]
équation impossible, $q$ ne pouvant être diviseur de la somme de deux carrés.%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{197}{XI}{177}\DHead{177}{\footnotesize QUI EXISTE ENTRE DEUX NOMBRES PREMIERS QUELCONQUES.}\DSig{G. Lejeune Dirichlet’s Werke.}{23}}%
\Folio{L0197}{Volume I\enspace / \enspace XI}{contents-a}{\PrintNumber{L0197}{177}}%
Considérons, en second lieu, le cas où aucun des deux termes de l’expression $g+h\sqrt{-1}$ ne s’évanouit. Pour qu’elle représente alors un nombre premier complexe, il est nécessaire et suffisant que $g^2+h^2$ soit un nombre premier réel. Pour le faire voir, supposons $g+h\sqrt{-1}$ décomposable dans les deux facteurs $c+d\sqrt{-1}$ et $e+f\sqrt{-1}$, $g-h\sqrt{-1}$ sera le produit de $c-d\sqrt{-1}$ et de $e-f\sqrt{-1}$, et l’on trouve:
\[g^2+h^2=(c^2+d^2)(e^2+f^2),\]
c’est-à-dire $g^2+h^2$ égal à un nombre composé. Réciproquement si $g^2+h^2$ est un nombre réel composé, $g+h\sqrt{-1}$ est un nombre complexe également composé. La chose est évidente lorsque $g$, $h$ ont un facteur commun; si un pareil facteur n’existe pas, $g^2+h^2$ n’a que des diviseurs premiers réels $4n+1$. Soit $p=c^2+d^2$ un de ces diviseurs, on aura:
\[g^2\equiv-h^2,\quad c^2\equiv-d^2\Dmod{p}\]
et par suite, en multipliant et transposant:
\[(cg+dh)(cg-dh)\equiv0\Dmod{p},\]
d’où l’on conclut que $\frac{cg\pm dh}{p}$, avec le signe convenable, est entier. On a d’un autre côté:
\[p(g^2+h^2)=(cg\pm dh)^2+(ch\mp dg)^2,\]
équation qui exige évidemment que $\frac{ch\mp dg}{p}$ soit entier en même temps que $\frac{cg\pm dh}{p}$, les signes supérieurs et inférieurs se correspondant. Cela posé, il est évident que le quotient:
\[\frac{g+h\sqrt{-1}}{c\pm d\sqrt{-1}}=\frac{cg\pm dh}{p}+\frac{ch\mp dg}{p}\sqrt{-1}\]
est un entier complexe et $g+h\sqrt{-1}$ par conséquent un nombre composé. Il est donc prouvé que, si $g^2+h^2$ est un nombre premier réel, $g+h\sqrt{-1}$ est un nombre premier complexe, et réciproquement.

Il résulte de cette discussion qu’il y a des nombres premiers de deux espèces différentes. Ceux de la première espèce se réduisent à un seul terme, et ne sont autre chose, abstraction faite du signe ou du facteur $\pm\sqrt{-1}$, que%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{198}{XI}{178}\DHead{178}{\footnotesize DÉMONSTRATION D’UNE PROPRIÉTÉ ANALOGUE A LA LOI DE RÉCIPROCITÉ}}%
\Folio{L0198}{Volume I\enspace / \enspace XI}{contents-a}{\PrintNumber{L0198}{178}}%
des nombres premiers réels de la forme $4n+3$. Pour plus de simplicité, nous les supposerons toujours débarrassés du facteur $\sqrt{-1}$.

Ceux de la seconde espèce tirent leur origine des nombres premiers réels composés de deux carrés qui, à l’exception de 2, sont tous de la forme $4n+1$. Si l’on désigne par $c+d\sqrt{-1}$ un nombre premier de cette espèce (à l’exception de $\pm(1+\sqrt{-1})$, $\pm(1-\sqrt{-1})$ qui proviennent du nombre 2), il est évident que les entiers réels $c$, $d$ sont l’un pair, l’autre impair. Cela posé, nous considérerons, pour plus d’uniformité, dans ce qui va suivre, $d$ comme pair, ce qui est permis, car si $d$ est impair, on n’a qu’à multiplier par $\sqrt{-1}$, ce qui donne le nombre $-d+c\sqrt{-1}$, qui est également premier et tellement lié au précédent que la connaissance des propriétés de l’un suffit pour juger de celles de l’autre.

Nous terminons ces préliminaires par la démonstration d’un théorème, dont nous aurons besoin dans la suite. Les termes réels $A$ et $B$ du nombre complexe $A+B\sqrt{-1}$ étant supposés premiers entre eux (ce qui exclut le cas où l’un d’eux serait nul) et $g+h\sqrt{-1}$ étant un nombre complexe quelconque, je dis qu’il existe toujours un nombre $s$ entier réel et tel qu’on ait:
\[s\equiv g+h\sqrt{-1}\Dmod{A+B\sqrt{-1}}.\]
En effet, la congruence en question revient à cette équation:
\[s-g-h\sqrt{-1}=(\varphi+\psi\sqrt{-1})(A+B\sqrt{-1})\]
ou à celles-ci:
\[s-g=A\varphi-B\psi,\quad -h=A\psi+B\varphi.\]
La dernière est évidemment possible, $A$ et $B$ n’ayant pas de diviseur commun, et il est également manifeste que la première donnera ensuite une valeur entière pour $s$.

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 2.
\end{center}

Ces préliminaires posés, nous arrivons au véritable objet de ce mémoire, qui est de considérer les nombres complexes, en tant qu’ils sont ou ne sont pas résidus quadratiques les uns des autres. D’après la définition connue on dit que le nombre $\alpha+\beta\sqrt{-1}$ est ou n’est pas résidu quadratique de $A+B\sqrt{-1}$, selon qu’il existe ou qu’il n’existe pas d’expression $x+y\sqrt{-1}$, telle que $(x+y\sqrt{-1})^2-\alpha-\beta\sqrt{-1}$ soit divisible par $A+B\sqrt{-1}$. Pour décider si un%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{199}{XI}{179}\DHead{179}{\footnotesize QUI EXISTE ENTRE DEUX NOMBRES PREMIERS QUELCONQUES.}\DSig{}{23\textsuperscript{*}}}%
\Folio{L0199}{Volume I\enspace / \enspace XI}{contents-a}{\PrintNumber{L0199}{179}}%
nombre complexe est ou n’est pas résidu quadratique d’un nombre complexe composé, il suffit, comme lorsqu’il s’agit de nombres réels, de considérer les différents facteurs simples du diviseur. Nous supposerons donc, dans ce qui va suivre, que le diviseur ou module $A+B\sqrt{-1}$ est un nombre premier. Pour commencer par le cas le plus simple, considérons un nombre premier $q$ de première espèce, et proposons-nous de déterminer si $\alpha+\beta\sqrt{-1}$, expression que nous supposons non-divisible par $q$ et dans laquelle $\beta$ peut être nul, est ou n’est pas résidu quadratique de $q$. Attribuant dans l’expression $t+u\sqrt{-1}$, à chacune des lettres $t$ et $u$, les valeurs $0$, $1$, $2$, $3$, $\Ddots{3}$, $q-1$, et excluant la combinaison $0$, $0$, on aura $q^2-1$ nombres dont nous désignerons l’ensemble par $(k)$. Cela posé, distinguons deux cas, selon que $\alpha+\beta\sqrt{-1}$ est ou n’est pas résidu\DMark{*)}\PrintNote{L0199-1}{179}{\DMark{*)}\, Comme les résidus quadratiques ou du second degré sont les seuls dont il soit question dans ce mémoire, nous supprimerons, pour abréger, le mot quadratique.} de $q$, et commençons par l’examen du dernier. L’ensemble $(k)$ peut être partagé, dans ce cas, en groupes composés chacun de deux nombres tels que leur produit soit $\equiv\alpha+\beta\sqrt{-1}\Dmod{q}$. En effet, soit $r+s\sqrt{-1}$ l’un quelconque des nombres $(k)$ et $r'+s'\sqrt{-1}$ celui qui doit former un groupe avec lui. Il faut donc qu’on ait:
\[(r+s\sqrt{-1})(r'+s'\sqrt{-1})\equiv\alpha+\beta\sqrt{-1}\Dmod{q},\]
c’est-à-dire:
\[rr'-ss'\equiv\alpha,\quad rs'+sr'\equiv\beta\Dmod{q}.\]
On peut remplacer ces congruences par celles-ci:
\[(r^2+s^2)r'\equiv\alpha r+\beta s,\quad(r^2+s^2)s'\equiv\beta r-\alpha s\Dmod{q}.\]
Comme $r^2+s^2$ ne peut être divisible par $q$, qui est un nombre premier $4n+3$, ces congruences sont possibles et leur résolution donnera pour $r'$ et $s'$ un système unique de valeurs positives et moindres que $q$. Il est évident d’ailleurs, par ce qu’on a supposé, qu’on ne saurait avoir à la fois $r'=0$, $s'=0$, ni $r'=r$, $s'=s$, ce qui suffit pour montrer la possibilité de distribuer la suite $(k)$ en groupes tels que nous les avons définis. Or ces groupes dont chacun est composé de deux nombres tels que leur produit soit $\equiv\alpha+\beta\sqrt{-1}\Dmod{q}$, étant évidemment au nombre de $\frac{1}{2}(q^2-1)$, il s’ensuit que le produit des nombres $(k)$, que nous désignerons par $K$, satisfait à la congruence:
\[(\alpha+\beta\sqrt{-1})^{\frac{1}{2}(q^2-1)}\equiv K\Dmod{q}.\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{200}{XI}{180}\DHead{180}{\footnotesize DÉMONSTRATION D’UNE PROPRIÉTÉ ANALOGUE A LA LOI DE RÉCIPROCITÉ}}%
\Folio{L0200}{Volume I\enspace / \enspace XI}{contents-a}{\PrintNumber{L0200}{180}}%
Venons maintenant au cas où $\alpha+\beta\sqrt{-1}$ est résidu de $q$. Il existe alors dans la suite $(k)$ deux nombres tels que le carré de chacun d’eux soit $\equiv\alpha+\beta\sqrt{-1}\Dmod{q}$. Si l’on désigne l’un d’eux par $r+s\sqrt{-1}$, l’autre sera $q-r+(q-s)\sqrt{-1}$. Ayant ôté ces deux nombres de la suite $(k)$, les nombres restants pourront se partager en groupes, d’où l’on conclut que leur produit est $\equiv(\alpha+\beta\sqrt{-1})^{\frac{1}{2}(q^2-3)}\Dmod{q}$. Comme on a, d’un autre côté:
\[(r+s\sqrt{-1})(q-r+(q-s)\sqrt{-1})\equiv-(r+s\sqrt{-1})^2\equiv-(\alpha+\beta\sqrt{-1})\Dmod{q},\]
il viendra en multipliant:
\[(\alpha+\beta\sqrt{-1})^{\frac{1}{2}(q^2-1)}\equiv-K\Dmod{q}.\]
Les deux cas que nous venons de considérer, sont compris dans cet énoncé:

„On a:
\[(\alpha+\beta\sqrt{-1})^{\frac{1}{2}(q^2-1)}\equiv\mp K\Dmod{q},\]
le signe supérieur ou inférieur ayant lieu selon que $\alpha+\beta\sqrt{-1}$ est ou n’est pas résidu de $q$.“

Le signe supérieur devant évidemment être choisi lorsque $\alpha=1$, $\beta=0$, il s’ensuit qu’on a:
\[K\equiv-1\Dmod{q},\]
ce qui est analogue au théorème de \textsc{Wilson}. On peut, d’après cela, remplacer $K$ par $-1$ dans l’avant-dernière congruence ce qui donne cet énoncé très simple:

I.\quad „On a:
\[(\alpha+\beta\sqrt{-1})^{\frac{1}{2}(q^2-1)}\equiv+1\quad\text{ou}\quad(\alpha+\beta\sqrt{-1})^{\frac{1}{2}(q^2-1)}\equiv-1\Dmod{q}\]
selon que $\alpha+\beta\sqrt{-1}$ est ou n’est pas résidu de $q$.“

Si l’on désigne par $\alpha'+\beta'\sqrt{-1}$ une seconde expression non-divisible par $q$, on conclut immédiatement de ce théorème que le produit:
\[(\alpha+\beta\sqrt{-1})(\alpha'+\beta'\sqrt{-1})\]
est résidu de $q$, lorsque chacun de ses deux facteurs est résidu ou non-résidu, et qu’au contraire, ce produit est non-résidu, lorsque ses facteurs sont l’un résidu, l’autre non-résidu de $q$. En étendant ce résultat à un plus grand nombre de facteurs, on trouve cette proposition:

II.\quad „Le produit d’un nombre quelconque de facteurs est ou n’est pas résidu du nombre premier $q$, selon que parmi ces facteurs il y a un nombre pair ou impair de non-résidus de $q$.“%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{201}{XI}{181}\DHead{181}{\footnotesize QUI EXISTE ENTRE DEUX NOMBRES PREMIERS QUELCONQUES.}}%
\Folio{L0201}{Volume I\enspace / \enspace XI}{contents-a}{\PrintNumber{L0201}{181}}%
Ce théorème a également lieu pour les nombres premiers de seconde espèce, comme on le verra plus loin.

Il y a un théorème plus simple que le théorème I et qui remplit le même objet. Pour l’établir, considérons successivement les deux cas où $\alpha+\beta\sqrt{-1}$ est et où ce nombre n’est pas résidu de $q$. Dans le premier de ces cas, on a:
\[\alpha+\beta\sqrt{-1}\equiv(t+u\sqrt{-1})^2\Dmod{q}\]
et par conséquent aussi:
\[\alpha-\beta\sqrt{-1}\equiv(t-u\sqrt{-1})^2\Dmod{q}\]
d’où l’on conclut en multipliant et en élevant ensuite à la puissance $\frac{1}{2}(q-1)$:
\[(\alpha^2+\beta^2)^{\frac{1}{2}(q-1)}\equiv(t^2+u^2)^{q-1}\equiv1\Dmod{q}\]
ou ce qui revient au même, en se servant du signe très commode employé par M. \textsc{Legendre}:
\[\Dleg{\alpha^2+\beta^2}{q}=1.\]

Supposons en second lieu que $\alpha+\beta\sqrt{-1}$ soit non-résidu de $q$. On prendra alors deux nombres (réels) $\alpha'$ et $\beta'$ tels que $\alpha'^2+\beta'^2+1$ soit divisible par $q$. (L’existence de pareils nombres résulte d’un théorème connu d’\textsc{Euler}. \textit{Théorie des nombres}. 3\textsuperscript{ième} édit. vol. I. pag. 213.)

Cela posé, on aura:
\[\alpha'^2+\beta'^2\equiv-1\Dmod{q},\]
et par conséquent:
\[\Dleg{\alpha'^2+\beta'^2}{q}=-1.\]
On conclut de là que $\alpha'+\beta'\sqrt{-1}$ est non-résidu de $q$; car pour qu’il fût résidu, il faudrait, d’après ce qu’on a vu dans le premier cas, qu’on eût:
\[\Dleg{\alpha'^2+\beta'^2}{q}=1.\]
Le produit:
\[(\alpha+\beta\sqrt{-1})(\alpha'+\beta'\sqrt{-1})=\alpha\alpha'-\beta\beta'+(\alpha\beta'+\beta\alpha')\sqrt{-1}\]
sera donc résidu, et l’on aura:
\[\Dleg{(\alpha\alpha'-\beta\beta')^2+(\alpha\beta'+\beta\alpha')^2}{q}=1.\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{202}{XI}{182}\DHead{182}{\footnotesize DÉMONSTRATION D’UNE PROPRIÉTÉ ANALOGUE A LA LOI DE RÉCIPROCITÉ}}%
\Folio{L0202}{Volume I\enspace / \enspace XI}{contents-a}{\PrintNumber{L0202}{182}}%
\noindent Or cette expression pouvant être mise sous la forme:
\[\Dleg{\alpha^2+\beta^2}{q}\Dleg{\alpha'^2+\beta'^2}{q}=1,\]
on en conclut, en faisant attention à l’équation:
\[\Dleg{\alpha'^2+\beta'^2}{q}=-1,\]
qu’on a:
\[\Dleg{\alpha^2+\beta^2}{q}=-1.\]
Les deux résultats que nous venons d’obtenir, peuvent se réunir dans cet énoncé:

III.\quad „L’expression $\alpha+\beta\sqrt{-1}$, qui est supposée n’être pas divisible par le nombre premier $q$ (de première espèce), est ou n’est pas résidu de $q$, selon que l’on a:
\[\Dleg{\alpha^2+\beta^2}{q}=+1\quad\text{ou}\quad\Dleg{\alpha^2+\beta^2}{q}=-1.\text{“}\]
Il résulte de là comme corollaire, en faisant successivement $\beta=0$, $\alpha=0$, que tout nombre réel $\alpha$ est résidu de $q$, et qu’il en est de même de toute expression imaginaire de la forme $\beta\sqrt{-1}$.

\par\Needspace{6\baselineskip}%
\begin{center}\S. 3.\end{center}

Nous passons aux modules qui sont des nombres premiers de seconde espèce. Désignons par $A+B\sqrt{-1}$ un pareil nombre ($B$ étant pair), par $\alpha+\beta\sqrt{-1}$ un nombre quelconque non-divisible par $A+B\sqrt{-1}$, et faisons pour abréger:
\[A^2+B^2=P,\]
$P$ désignant un nombre premier réel $4n+1$.

Comme d’après la définition même du résidu quadratique, $\alpha+\beta\sqrt{-1}$ est dit résidu ou non-résidu de $A+B\sqrt{-1}$, selon qu’il existe ou qu’il n’existe pas d’expression $t+u\sqrt{-1}$ telle que:
\[(t+u\sqrt{-1})^2\equiv\alpha+\beta\sqrt{-1}\Dmod{A+B\sqrt{-1}},\]
et comme, d’un autre côté, on peut toujours trouver un nombre réel $s$ qui satisfasse à la congruence:
\[s\equiv t+u\sqrt{-1}\Dmod{A+B\sqrt{-1}},\]
on voit que, pour décider si $\alpha+\beta\sqrt{-1}$ est ou n’est pas résidu de $A+B\sqrt{-1}$,%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{203}{XI}{183}\DHead{183}{\footnotesize QUI EXISTE ENTRE DEUX NOMBRES PREMIERS QUELCONQUES.}}%
\Folio{L0203}{Volume I\enspace / \enspace XI}{contents-a}{\PrintNumber{L0203}{183}}%
tout se réduit à savoir si la congruence:
\[s^2\equiv\alpha+\beta\sqrt{-1}\Dmod{A+B\sqrt{-1}},\]
admet ou n’admet pas de solution. Pour voir de quoi dépend sa possibilité, remplaçons-la par cette équation équivalente:
\[s^2-\alpha-\beta\sqrt{-1}=(A+B\sqrt{-1})(\varphi+\psi\sqrt{-1}),\]
ou ce qui revient au même, par celles-ci:
\[s^2-\alpha=A\varphi-B\psi,\quad-\beta=A\psi+B\varphi.\]
Multipliant ces dernières par $A$ et $B$ et ajoutant, il viendra:
\[As^2-A\alpha-B\beta=P\varphi\]
d’où l’on conclut:
\[\Dleg{A\alpha+B\beta}{P}=\Dleg{A}{P}.\]

On peut démontrer réciproquement que, si la condition:
\[\Dleg{A\alpha+B\beta}{P}=\Dleg{A}{P}\]
a lieu, $\alpha+\beta\sqrt{-1}$ est nécessairement résidu de $A+B\sqrt{-1}$. En effet, il est facile de voir que la condition supposée entraîne cette équation:
\[As^2-A\alpha-B\beta=P\varphi=(A^2+B^2)\varphi\DMark{*)}.\]\PrintNote{L0203-1}{183}{\DMark{*)}\, \textit{Théorie des nombres} vol. I. pag. 240.}
Or cette équation pouvant être mise sous la forme:
\[A(s^2-A\varphi-\alpha)=B(B\varphi+\beta),\]
et les nombres $A$, $B$ n’ayant pas de diviseur commun, il faut que $B\varphi+\beta$ soit divisible par $A$. Faisons donc:
\[B\varphi+\beta=-A\psi.\]
Mettant ensuite cette expression dans la dernière équation, il viendra:
\[s^2-\alpha=A\varphi-B\psi.\]
On voit par là que les deux équations nécessaires et suffisantes pour que $\alpha+\beta\sqrt{-1}$ soit résidu de $A+B\sqrt{-1}$, résultent de la condition:
\[\Dleg{A\alpha+B\beta}{P}=\Dleg{A}{P}.\]

Ayant ainsi prouvé que, si $\alpha+\beta\sqrt{-1}$ est résidu de $A+B\sqrt{-1}$, on a:
\[\Dleg{A\alpha+B\beta}{P}=\Dleg{A}{P},\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{204}{XI}{184}\DHead{184}{\footnotesize DÉMONSTRATION D’UNE PROPRIÉTÉ ANALOGUE A LA LOI DE RÉCIPROCITÉ}}%
\Folio{L0204}{Volume I\enspace / \enspace XI}{contents-a}{\PrintNumber{L0204}{184}}%
\noindent et que la réciproque a également lieu, nous pouvons en conclure que l’on a:
\[\Dleg{A\alpha+B\beta}{P}=+\Dleg{A}{P}\quad\text{ou}\quad\Dleg{A\alpha+B\beta}{P}=-\Dleg{A}{P}\]
selon que $\alpha+\beta\sqrt{-1}$ est ou n’est pas résidu de $A+B\sqrt{-1}$.

Ce résultat peut se simplifier, si l’on remarque que l’on a toujours:
\[\Dleg{A}{P}=1.\]
Pour s’en convaincre, on considérera l’équation:
\[P=A^2+B^2,\]
et l’on décomposera $A$ en ses facteurs simples, en posant:
\[A=g\pdot g'\pdot g''\Ddots{3},\]
les lettres $g$, $g'$, $g''$, \Ddots{3} désignant des nombres premiers réels impairs, positifs ou négatifs. Il résulte immédiatement de l’équation précédente qu’on a:
\[\Dleg{P}{g}=1,\]
d’où l’on conclut, en appliquant un théorème connu et en se rappelant que $P$ est de la forme $4n+1$:
\[\Dleg{g}{P}=1.\]
On a pareillement:
\[\Dleg{g'}{P}=1,\quad\Dleg{g''}{P}=1,\quad\Ddots{3},\]
et l’on tire de là en multipliant:
\[\Dleg{g\pdot g'\pdot g''\Ddots{3}}{P}=\Dleg{A}{P}=1,\]
ce qu’il s’agissait de prouver. En profitant de cette remarque, on peut modifier le résultat obtenu plus haut comme il suit:

IV.\quad „Le nombre $\alpha+\beta\sqrt{-1}$ étant supposé n’être pas divisible par le nombre premier de seconde espèce $A+B\sqrt{-1}$, si l’on pose:
\[A^2+B^2=P,\]
je dis que $\alpha+\beta\sqrt{-1}$ sera ou ne sera pas résidu de $A+B\sqrt{-1}$, selon que l’on a:
\[\Dleg{A\alpha+B\beta}{P}=+1\quad\text{ou}\quad\Dleg{A\alpha+B\beta}{P}=-1.\text{“}\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{205}{XI}{185}\DHead{185}{\footnotesize QUI EXISTE ENTRE DEUX NOMBRES PREMIERS QUELCONQUES.}\DSig{G. Lejeune Dirichlet’s Werke.}{24}}%
\Folio{L0205}{Volume I\enspace / \enspace XI}{contents-a}{\PrintNumber{L0205}{185}}%
\noindent Si l’on pose:
\[\Dleg{A\alpha+B\beta}{P}=\varepsilon,\quad\Dleg{A\alpha'+B\beta'}{P}=\varepsilon',\]
$\varepsilon$ sera d’après ce théorème $+1$ ou $-1$, selon que $\alpha+\beta\sqrt{-1}$ est ou n’est pas résidu de $A+B\sqrt{-1}$, et $\varepsilon'$ aura la même signification par rapport à $\alpha'+\beta'\sqrt{-1}$. Multipliant ces expressions entre elles, remplaçant $B^2$ par $P-A^2$ et faisant attention qu’on a:
\[\Dleg{A}{P}=1,\]
il viendra:
\[\varepsilon\varepsilon'=\Dleg{A(\alpha\alpha'-\beta\beta')+B(\alpha\beta'+\beta\alpha')}{P}.\]
Or cette dernière expression correspondant au produit:
\[(\alpha+\beta\sqrt{-1})(\alpha'+\beta'\sqrt{-1})=\alpha\alpha'-\beta\beta'+(\alpha\beta'+\beta\alpha')\sqrt{-1},\]
on voit facilement que le théorème II subsiste également pour les nombres premiers de seconde espèce.

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 4.
\end{center}

Après avoir fixé, dans ce qui précède, les conditions qui doivent avoir lieu pour qu’un nombre complexe soit ou ne soit pas résidu quadratique d’un nombre premier quelconque, nous allons faire voir comment on peut en déduire l’expression la plus simple des caractères distinctifs des nombres premiers dont un nombre complexe donné est résidu. Mais auparavant nous ferons remarquer qu’il est permis de se borner au cas où le nombre donné est premier; car s’il est composé, il résulte du théorème II démontré plus haut que sa relation à un nombre premier quelconque, dépend de celles de ses facteurs simples à ce même nombre premier.

Nous commençons par le nombre premier $1+\sqrt{-1}$. D’après le théorème III, ce nombre sera ou ne sera pas résidu d’un nombre premier de première espèce $q$, selon que l’on a:
\[\Dleg{2}{q}=1\quad\text{ou}\quad\Dleg{2}{q}=-1.\]
On sait d’un autre côté que le premier ou le second de ces cas aura lieu, selon que $q$, pris positivement, a la forme $8n+7$ ou celle-ci: $8n+3$. Donc $1+\sqrt{-1}$%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{206}{XI}{186}\DHead{186}{\footnotesize DÉMONSTRATION D’UNE PROPRIÉTÉ ANALOGUE A LA LOI DE RÉCIPROCITÉ}}%
\Folio{L0206}{Volume I\enspace / \enspace XI}{contents-a}{\PrintNumber{L0206}{186}}%
sera résidu de tout nombre premier de la forme $8n+7$, non-résidu au contraire des nombres premiers de la forme $8n+3$. Passons aux nombres premiers de seconde espèce. Pour décider si $1+\sqrt{-1}$ est ou n’est pas résidu d’un pareil nombre $A+B\sqrt{-1}$, il suffit, d’après le théorème IV, de savoir si l’on a:
\[\Dleg{A+B}{P}=+1\quad\text{ou}\quad\Dleg{A+B}{P}=-1,\]
où l’on a fait, comme plus haut:
\[P=A^2+B^2.\]
Multipliant par 2 les deux membres de cette équation, il viendra celle-ci:
\[2P=(A+B)^2+(A-B)^2.\]
Décomposons le nombre impair $A+B$ en facteurs simples positifs ou négatifs $g$, $g'$, $g''$, \Ddots{3} de sorte que:
\[A+B=g\pdot g'\pdot g''\Ddots{4}\]
On aura évidemment:
\[\Dleg{2}{g}=\Dleg{P}{g}\]
et par suite, en vertu de la loi de réciprocité:
\[\Dleg{2}{g}=\Dleg{g}{P}.\]
D’un autre côté, il résulte d’un théorème connu que le premier membre est $+1$ ou $-1$, selon que $g$ a la forme $8n\pm1$ ou celle-ci: $8n\pm3$. On a pareillement:
\[\Dleg{2}{g'}=\Dleg{g'}{P},\quad\Dleg{2}{g''}=\Dleg{g''}{P},\quad\Ddots{4}\]
Faisant le produit, on obtient l’équation:
\[\Dleg{g\pdot g'\pdot g''\Ddots{3}}{P}=\Dleg{A+B}{P}=\pm1,\]
où le signe supérieur ou inférieur doit être pris selon que parmi les facteurs $g$, $g'$, $g''$, \Ddots{3} il y en a un nombre pair ou impair de la forme $8n\pm3$. Or il est évident que le produit:
\[A+B=g\pdot g'\pdot g''\Ddots{3}\]
aura la forme $8n\pm1$ ou celle-ci: $8n\pm3$, selon que ce nombre est pair ou impair. De là et de ce qu’on a vu plus haut, résulte ce théorème:

„$1+\sqrt{-1}$ est résidu ou non-résidu quadratique du nombre premier $A+B\sqrt{-1}$ selon que l’on a $A+B\equiv\pm1$ ou $A+B\equiv\pm3\Dmod{8}$.“%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{207}{XI}{187}\DHead{187}{\footnotesize QUI EXISTE ENTRE DEUX NOMBRES PREMIERS QUELCONQUES.}\DSig{}{24\textsuperscript{*}}}%
\Folio{L0207}{Volume I\enspace / \enspace XI}{contents-a}{\PrintNumber{L0207}{187}}%
On peut remarquer que cet énoncé comprend ce que nous avons trouvé plus haut sur la relation de $1+\sqrt{-1}$ aux nombres premiers de première espèce. Quant à la relation de $1-\sqrt{-1}$ aux différents nombres premiers, elle se déduit immédiatement du théorème précédent.

Après avoir terminé ce qui regarde le nombre $1\pm\sqrt{-1}$, nous allons nous occuper des autres nombres premiers. Désignons par $\alpha+\beta\sqrt{-1}$ un nombre premier de seconde espèce ($\beta$ étant pair) et par $A+B\sqrt{-1}$ un autre nombre premier de la même espèce ($B$ étant également pair), et proposons-nous de fixer la relation que le premier a au second.

Cette relation se détermine par un théorème très simple et qui consiste en ce que le premier est ou n’est pas résidu du second, selon que le second est ou n’est pas résidu du premier. Pour démontrer ce théorème, faisons pour abréger:
\[\alpha^2+\beta^2=p,\quad A^2+B^2=P.\]
Il résulte du théorème IV que $\alpha+\beta\sqrt{-1}$ est ou n’est pas résidu de $A+B\sqrt{-1}$, selon que l’on a:
\[\Dleg{A\alpha+B\beta}{P}=+1\quad\text{ou}\quad\Dleg{A\alpha+B\beta}{P}=-1.\]
En échangeant les nombres $\alpha+\beta\sqrt{-1}$ et $A+B\sqrt{-1}$ entre eux, ce qui ne change pas l’expression $A\alpha+B\beta$, on conclut de la même proposition que $A+B\sqrt{-1}$ est ou n’est pas résidu de $\alpha+\beta\sqrt{-1}$, selon que l’on a:
\[\Dleg{A\alpha+B\beta}{p}=+1\quad\text{ou}\quad\Dleg{A\alpha+B\beta}{P}=-1.\]
On voit par là que la démonstration du théorème énoncé plus haut se réduit à faire voir que l’équation:
\[\Dleg{A\alpha+B\beta}{P}=\Dleg{A\alpha+B\beta}{p}\]
a toujours lieu. Pour cela on fait le produit de $p$ et de $P$, on trouve ainsi:
\[(A\alpha+B\beta)^2+(A\beta-B\alpha)^2=pP.\]
Comme, par hypothèse, $A$ et $\alpha$ sont impairs, $B$ et $\beta$ pairs, $A\alpha+B\beta$ sera un nombre impair. Désignant par $g$, $g'$, $g''$, \Ddots{3} ses facteurs simples, on a:
\[A\alpha+B\beta=g\pdot g'\pdot g''\Ddots{3}\]
et l’équation précédente donne immédiatement:
\[\Dleg{p}{g}=\Dleg{P}{g},\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{208}{XI}{188}\DHead{188}{\footnotesize DÉMONSTRATION D’UNE PROPRIÉTÉ ANALOGUE A LA LOI DE RÉCIPROCITÉ.}}%
\Folio{L0208}{Volume I\enspace / \enspace XI}{contents-a}{\PrintNumber{L0208}{188}}%
\noindent d’où l’on conclut, en vertu d’un théorème connu:
\[\Dleg{g}{p}=\Dleg{g}{P}.\]
On a pareillement:
\[\Dleg{g'}{p}=\Dleg{g'}{P},\quad\Dleg{g''}{p}=\Dleg{g''}{P},\quad\Ddots{3},\]
d’où l’on tire en multipliant:
\[\Dleg{g\pdot g'\pdot g''\Ddots{3}}{p}=\Dleg{g\pdot g'\pdot g''\Ddots{3}}{P}\quad\text{ou}\quad\Dleg{A\alpha+B\beta}{p}=\Dleg{A\alpha+B\beta}{P},\]
ce qu’il s’agissait de prouver.

Il existe une réciprocité analogue, lorsque les deux nombres premiers n’appartiennent pas l’un et l’autre à la seconde espèce. Pour le faire voir, soient $q$ et $A+B\sqrt{-1}$ deux nombres premiers qui sont respectivement de première et de seconde espèce. D’après le théorème III le second sera ou ne sera pas résidu du premier, selon que l’on a:
\[\Dleg{A^2+B^2}{q}=\Dleg{P}{q}=+1\quad\text{ou}\quad\Dleg{A^2+B^2}{q}=\Dleg{P}{q}=-1.\]
Il résulte, d’un autre côté, du théorème IV que le premier sera ou ne sera pas résidu du second, selon que:
\[\Dleg{qA}{P}=\Dleg{q}{P}=+1\quad\text{ou}\quad\Dleg{qA}{P}=\Dleg{q}{P}=-1.\]
Ces deux résultats combinés avec l’égalité:
\[\Dleg{P}{q}=\Dleg{q}{P}\]
qui dérive d’un théorème connu, suffisent pour établir la réciprocité énoncée plus haut. Il ne reste plus à considérer que le cas de deux nombres premiers de première espèce. Dans ce troisième cas, la réciprocité est évidente puisque nous avons vu plus haut qu’un nombre réel quelconque est toujours résidu de tout nombre premier de première espèce. Les trois cas que nous venons d’examiner conduisant au même résultat, nous pouvons énoncer le théorème suivant qui est celui dont il a été question dans le préambule de ce mémoire.

„Désignant par $\alpha+\beta\sqrt{-1}$ et $A+B\sqrt{-1}$ ($\beta$ et $B$ étant pairs et pouvant se réduire à zéro) deux nombres premiers complexes, le premier sera ou ne sera pas résidu quadratique du second, selon que le second est ou n’est pas résidu quadratique du premier.“

Berlin, au mois de septembre 1832.

\DRule%
\par\endgroup%
\Needspace{.49\textheight}\bigskip%
\DMarkPage{L0209}{XII. Fourteenth powers}%
\begingroup%
\PrintInfo{\DPage{209}{XII}{189}\DHead{}{}}%
\PrintInfo{\DPage{210}{XII}{190}\DHead{}{}}%
\Folio{L0209}{Volume I\enspace / \enspace XII}{contents-a}{\PrintNumber{L0209}{189}--\PrintNumber{L0210}{190}}%
\begin{center}
{\Large\bfseries DÉMONSTRATION DU THÉORÈME DE FERMAT\\
POUR LE CAS DES 14\textsuperscript{IÈMES} PUISSANCES.\par}
\end{center}

\begin{center}
{\small PAR}
\end{center}

\begin{center}
M. G. LEJEUNE DIRICHLET,\\
{\scriptsize PROF. DE MATH. A BERLIN.}
\end{center}

\DBand{\textls{Crelle}, Journal für die reine und angewandte Mathematik, Bd. 9 p. 390---393.}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{211}{XII}{191}\DHead{}{}}%
\Folio{L0211}{Volume I\enspace / \enspace XII}{contents-a}{\PrintNumber{L0211}{191}}%
\begin{center}
{\large\bfseries DÉMONSTRATION DU THÉORÈME DE FERMAT POUR LE CAS\\
DES 14\textsuperscript{IÈMES} PUISSANCES.\par}
\end{center}
\DRule

S’il existe des nombres entiers $t$, $u$, $v$ propres à satisfaire à l’équation:
\begin{equation*}\tag*{(1)}
t^{14}=u^{14}+v^{14},
\end{equation*}
il est manifeste que tout facteur commun $\delta$ de deux d’entre eux, divisera nécessairement aussi le troisième. On pourra donc diviser chacun d’eux par $\delta$, ce qui ne changera en rien la forme de l’équation: d’où l’on conclut, qu’il est permis, pour prouver l’impossibilité de l’équation (1), d’y considérer les entiers $t$, $u$, $v$, pris deux à deux, comme libres de tout facteur commun. Cela posé, ces entiers devront évidemment être supposés l’un pair, les autres impairs, et le nombre pair sera l’un de ceux que renferme le second membre. On voit aussi que si parmi ces nombres il y en a un divisible par $7$, ce ne saurait être $t$, puisque $7$ ne peut jamais diviser la somme de deux carrés premiers entre eux. L’équation étant symétrique par rapport à $u$ et à $v$, nous pourrons supposer que, si parmi ces nombres il y a un multiple de $7$, $v$ se trouve dans ce cas. Transposant le terme en $u$, l’équation se changera en celle-ci:
\begin{equation*}\tag*{(2)}
t^{14}-u^{14}=v^{14}
\end{equation*}
qu’on peut mettre sous cette autre forme:
\begin{equation*}\tag*{(3)}
(t^2-u^2)[(t^2-u^2)^6+7t^2u^2(t^4-t^2u^2+u^4)^2]=v^{14}.
\end{equation*}
Les nombres $t$, $u$ ayant été supposés premiers entre eux, $t^2-u^2$ et $tu$ sont aussi sans diviseur commun; il en est de même de $t^2-u^2$ et $t^4-t^2u^2+u^4$, car tout nombre premier diviseur commun de ceux-ci diviserait:
\[
t^4-t^2u^2+u^4-(t^2-u^2)^2=t^2u^2,
\]
et par conséquent aussi $tu$. Les nombres $tu$ et $t^2-u^2$ auraient donc ce même diviseur commun, ce qui ne s’accorde pas avec ce qu’on vient de prouver. Il résulte de là, si l’on fait pour abréger:
\[
t^2-u^2=\varphi,\quad tu(t^4-t^2u^2+u^4)=\psi,
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{212}{XII}{192}\DHead{192}{\footnotesize DÉMONSTRATION DU THÉORÈME DE FERMAT}}%
\Folio{L0212}{Volume I\enspace / \enspace XII}{contents-a}{\PrintNumber{L0212}{192}}%
\noindent que $\varphi$ et $\psi$, qui sont évidemment l’un pair, l’autre impair, n’ont pas de diviseur commun, et l’on aura:
\begin{equation*}\tag*{(4)}
\varphi((\varphi^3)^2+7\psi^2)=v^{14}.
\end{equation*}
Nous distinguons maintenant deux cas, selon que $v$ est ou n’est pas divisible par $7$. Si l’on suppose en premier lieu $v$ non-divisible par $7$, $\varphi$ ne le sera pas non plus. Il suit de là et de ce que $\varphi$ et $\psi$ sont premiers entre eux, que les deux facteurs du premier membre sont aussi premiers entre eux et par conséquent égaux l’un et l’autre à des 14\textsuperscript{ièmes} puissances. D’un autre côté, l’on conclut d’un théorème connu que la racine de la 14\textsuperscript{ième} puissance impaire $(\varphi^3)^2+7\psi^2$ a la même forme, $g^2+7h^2$, et l’on prouve facilement\DMark{*)}\PrintNote{L0212-1}{192}{\DMark{*)}\, Pour prouver ce dont il s’agit, on peut s’y prendre à peu près de la même manière dont nous avons démontré un théorème analogue (Vol. III de ce Journal, page 359, 360). Les théorèmes I (page 355) et III (page 358) ainsi que leurs démonstrations subsistent également, lorsque $a$ est négatif. Supposant donc $a=-7$, la démonstration s’achève comme à l’endroit cité; elle est même plus simple en ce qu’elle n’est pas compliquée de la considération des solutions, en nombre infini, de l’équation $t^2-au^2=1$ qui n’en a qu’une lorsque $a$ est négatif.\DMark{\textsuperscript{1})}}\PrintNote{L0212-2}{192}{\DMark{\textsuperscript{1})}\, Von den citirten Stellen findet sich die erste auf S. 28, 29, die zweite auf S. 24, die dritte auf S. 27 dieser Ausgabe von G. Lejeune Dirichlet’s Werken.\hfill K.} que les entiers $g$, $h$ satisfont à l’équation:
\[
\varphi^3+\psi\sqrt{-7}=(g+h\sqrt{-7})^{14}
\]
où il faut égaler séparément les parties réelles et les coefficients de $\sqrt{-7}$. Sans développer cette expression, il est évident que la valeur qu’elle donne pour $\psi$ est divisible par $7$. Mais $\psi$ étant égal à:
\[
tu(t^4-t^2u^2+u^4)=tu((t^2-u^2)^2+t^2u^2)
\]
ne peut être divisible par $7$, à moins que $t$ ou $u$ ne le soit, ce qui serait contraire à la supposition faite plus haut. Il est donc prouvé que le cas où l’on suppose $v$ non-divisible par $7$, en même temps que $t$ et $u$, ne saurait avoir lieu. Reste à faire voir que l’équation (2) ne peut pas subsister non plus, si l’on considère $v$ comme un multiple de $7$. En y faisant:
\[
v=7w
\]
elle deviendra:
\[
t^{14}-u^{14}=7^{14}w^{14}.
\]
C’est l’équation dont il s’agit de prouver l’impossibilité. Sans compliquer la marche de la démonstration, nous pouvons, au lieu de l’équation précédente, traiter l’équation plus générale:
\begin{equation*}\tag*{(5)}
t^{14}-u^{14}=2^m7^{1+n}w^{14}
\end{equation*}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{213}{XII}{193}\DHead{193}{\footnotesize POUR LE CAS DES 14\textsuperscript{IÈMES} PUISSANCES.}\DSig{G. Lejeune Dirichlet’s Werke.}{25}}%
\Folio{L0213}{Volume I\enspace / \enspace XII}{contents-a}{\PrintNumber{L0213}{193}}%
\noindent les nombres $t$, $u$ étant toujours supposés sans diviseur commun, et $m$, $n$ désignant des entiers positifs (sans excepter zéro).

En conservant toutes les dénominations précédentes, l’équation pourra être mise sous cette forme:
\[
\varphi((\varphi^3)^2+7\psi^2)=2^m7^{1+n}w^{14}.
\]
Comme elle exige évidemment que $\varphi$ soit divisible par $7$, faisons $\varphi=7\chi$; nous aurons ainsi:
\[
7^2\chi(\psi^2+7(7^2\chi^3)^2)=2^m7^{1+n}w^{14}.
\]
Il est facile de voir que les deux facteurs $7^2\chi$ et $\psi^2+7(7^2\chi^3)^2$, dont le second est impair, n’ont pas de diviseur commun. Il résulte de là que l’équation précédente ne peut subsister à moins que $\psi^2+7(7^2\chi^3)^2$ et $7^2\chi$ ne soient le premier une 14\textsuperscript{ième} puissance, le second le produit d’une pareille puissance par $2^m7^{1+n}$. Quant à la première de ces conditions, elle exige, d’après ce qu’on a vu plus haut, qu’on ait:
\[
\psi+7^2\chi^3\sqrt{-7}=(r+s\sqrt{-7})^{14},
\]
c’est-à-dire:
\[
7^2\chi^3=\frac{(r+s\sqrt{-7})^{14}-(r-s\sqrt{-7})^{14}}{2\sqrt{-7}},
\]
où les entiers $r$, $s$ sont premiers entre eux, l’un pair, l’autre impair et le premier de plus non-divisible par $7$. On peut faire subir à cette expression une transformation semblable à celle que nous avons effectuée sur le premier membre de l’équation (2). Il suffit pour cela de remplacer dans le premier membre de l’équation (3), $t$ et $u$ respectivement par $r+s\sqrt{-7}$ et $r-s\sqrt{-7}$. En opérant ainsi et en faisant pour abréger:
\[
(r^2+7s^2)(r^4-2\pdot7^2r^2s^2+7^2s^4)=R,
\]
on obtient:
\[
7^2\chi^3=2\pdot7\pdot rs[R^2-(7\pdot4^3r^3s^3)^2]
\]
ou, ce qui revient au même, en multipliant les deux membres par $7^4$:
\[
7^6\chi^3=2\pdot7^5rs(R+7(4rs)^3)(R-7(4rs)^3).
\]
Il est facile de faire voir que les trois facteurs $2\pdot7^5rs$, $R+7(4rs)^3$, $R-7(4rs)^3$, pris deux à deux, n’ont pas de diviseur commun. Il est d’abord évident que s’il y a un diviseur commun, ce ne peut être ni $2$ ni $7$, car les deux derniers des nombres en question sont impairs et non-divisibles par $7$. Soit en second lieu $p$ un nombre premier impair différent de $7$, et supposons qu’il soit%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{214}{XII}{194}\DHead{194}{\footnotesize DÉMONSTRATION DU THÉORÈME DE FERMAT POUR LE CAS DES 14\textsuperscript{IÈMES} PUISSANCES.}}%
\Folio{L0214}{Volume I\enspace / \enspace XII}{contents-a}{\PrintNumber{L0214}{194}}%
diviseur commun de deux des expressions dont il s’agit. On s’aperçoit, à leur seule inspection, que $p$ sera facteur commun de $rs$ et $R$, et en faisant ensuite attention à la manière dont l’expression $R$ est composée en $r$ et $s$, il est évident qu’il est nécessaire que $p$ divise à la fois $r$ et $s$, ce qui est absurde, $r$ et $s$ étant premiers entre eux. Nous avons vu plus haut que $7^2\chi$ devait être une 14\textsuperscript{ième} puissance multipliée par $2^m7^{1+n}$; le premier membre $7^6\chi^3$ de la dernière équation sera donc le produit d’une puissance du même degré et de $2^{3m}7^{3+3n}$. Il résulte de là et de ce que les trois facteurs du second membre sont premiers entre eux, que les deux derniers sont des 14\textsuperscript{ièmes} puissances, et que le premier est le produit d’une pareille puissance et de $2^{3m}7^{3+3n}$. On aura donc:
\[
2\pdot7^5rs=2^{3m}7^{3+3n}v'^{14},\quad R+7(4rs)^3=t'^{14},\quad R-7(4rs)^3=u'^{14}.
\]
Il est facile de voir qu’on peut mettre le second membre de la première de ces équations sous la forme $2^{3m}7^{6+n'}v'^{14}$, où $n'$ désigne un entier positif ou zéro. Lorsque $n$ diffère de zéro, la chose est évidente; dans le cas où $n=0$, il faut, pour que le second membre puisse être égal au premier membre, qui est divisible par $7^5$, que $v'$ soit un multiple de $7$. Mettant en conséquence $7v'$ à la place de $v'$, le second membre prendra encore la forme supposée. Nous pouvons donc remplacer la première des équations précédentes par celle-ci:
\[
4rs=2^{3m+1}7^{1+n'}v'^{14}.
\]
Prenant ensuite la différence des deux dernières, comparant et posant pour abréger $v'^3=w'$, il viendra:
\[
t'^{14}-u'^{14}=2^{9m+4}7^{3n'+4}w'^{14}.
\]
Cette équation dans laquelle $t'$ et $u'$ n’ont pas de diviseur commun, est entièrement semblable à l’équation (5) dont elle dérive. Seulement, les entiers $t'$, $u'$ qui y entrent, sont beaucoup plus petits que leurs analogues $t$, $u$ dans l’équation (5). On est en droit de conclure de là, à la manière ordinaire, que l’équation (5), et par conséquent aussi l’équation (1) ne saurait avoir lieu.

Berlin, au mois d’octobre 1832.

\DRule%
\par\endgroup%
\Needspace{.49\textheight}\bigskip%
\DMarkPage{L0215}{XIII. Quadratic forms}%
\begingroup%
\PrintInfo{\DPage{215}{XIII}{195}\DHead{}{}\DSig{}{25\textsuperscript{*}}}%
\PrintInfo{\DPage{216}{XIII}{196}\DHead{}{}}%
\Folio{L0215}{Volume I\enspace / \enspace XIII}{contents-a}{\PrintNumber{L0215}{195}--\PrintNumber{L0216}{196}}%
\begin{center}
{\Large UNTERSUCHUNGEN ÜBER DIE THEORIE DER\\
QUADRATISCHEN FORMEN.}

\smallskip

{\footnotesize VON}

\smallskip

G. LEJEUNE DIRICHLET.
\end{center}

\DBand{Abhandlungen der Königlich Preussischen Akademie der Wissenschaften 1833, S. 101---121.}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{217}{XIII}{197}\DHead{}{}}%
\Folio{L0217}{Volume I\enspace / \enspace XIII}{contents-a}{\PrintNumber{L0217}{197}}%
\begin{center}
{\large UNTERSUCHUNGEN\\
ÜBER DIE THEORIE DER QUADRATISCHEN FORMEN.}\\
{\small [Gelesen in der Akademie der Wissenschaften am 15. August 1833.]}
\end{center}
\DRule

Unter den von \textsc{Fermat} entdeckten, ohne Beweis überlieferten Eigenschaften der Zahlen ist besonders der Zusammenhang gewisser Formen des ersten und des zweiten Grades merkwürdig, indem die darüber von ihm aufgestellten Sätze die hauptsächlichste Veranlassung zu der Ausbildung der Theorie der Zahlen geworden sind. Es scheint eine Eigenthümlichkeit dieses Theils der Mathematik zu sein, dass darin grosse Fortschritte fast immer durch die Bemühungen hervorgerufen werden, wodurch man sich von der Richtigkeit einzelner auf dem Wege der Induction gefundener Sätze zu überzeugen sucht, während in allen andern Zweigen der Analysis bedeutende Resultate eine Folge neuer Gesichtspunkte zu sein pflegen, auf welche die Erfinder weit seltner durch das Bestreben, zerstreute Sätze zu concentriren, als durch das Bedürfniss gestellt werden, welches ihnen bei der Behandlung von Fragen fühlbar wird, die den bekannten Mitteln nicht mehr zugänglich sind. In diesem Sinne ist \textsc{Fermat} durch die zahlreichen von ihm gefundenen Sätze der Schöpfer der Theorie der Zahlen geworden, obgleich von seinen Beweisen fast gar nichts auf die Nachwelt gekommen ist. Die grossen Schwierigkeiten, womit die Mathematiker zu kämpfen hatten, welche die \textsc{Fermat}’schen Sätze zu beweisen versuchten, haben die zuweilen geäusserte Vermuthung veranlasst, \textsc{Fermat} könne sich getäuscht haben, als er wiederholt und ausdrücklich erklärte, dass er für seine Sätze höchst einfache Beweise besitze. Ohne auf eine nähere Untersuchung über den Grad der Wahrscheinlichkeit dieser Vermuthung einzugehn, möchte ich nur darauf aufmerksam machen, dass eine solche Selbsttäuschung bei einem Mathematiker von \textsc{Fermat}’s unbestreitbarer Tiefe in einem Jahrhundert, welches noch ganz an die Strenge gewöhnt war, die sich die Griechen in arithmetischen Untersuchungen eben so sehr als in der Geometrie zur Pflicht gemacht hatten, viel schwerer zu erklären ist als in einer spätern Zeit, wo die Leichtigkeit und Einförmigkeit der neuen analytischen Methoden die Behandlung mathematischer%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{218}{XIII}{198}\DHead{198}{\footnotesize UNTERSUCHUNGEN ÜBER DIE THEORIE DER QUADRATISCHEN FORMEN.}}%
\Folio{L0218}{Volume I\enspace / \enspace XIII}{contents-a}{\PrintNumber{L0218}{198}}%
Gegenstände zuweilen in einen Mechanismus ausarten liess, dem man mit der grössten Zuversicht folgte, ohne auch nur an die Möglichkeit zu denken, dass die erhaltenen Resultate irgend einer Beschränkung unterworfen sein könnten.

In jedem Falle ist es für die Wissenschaft ein Vortheil gewesen, dass \textsc{Fermat} seine Sätze nicht bloss als durch Induction gefunden, sondern als mit strengen Beweisen versehen dargestellt hatte, indem es dadurch für die Mathematiker des vorigen Jahrhunderts zu einer Art von Ehrensache wurde, in diesem Punkte nicht hinter einem Vorgänger zurückzubleiben, seit dessen Auftreten alle übrigen Theile der Wissenschaft einen so grossen Aufschwung genommen hatten. \textsc{Euler}, welcher zuerst nach \textsc{Fermat} seine Aufmerksamkeit auf die Eigenschaften der Zahlen richtete, beschäftigte sich besonders mit dem oben erwähnten Zusammenhang, welcher zwischen Formen des ersten und zweiten Grades stattfindet, und wovon der einfachste Fall in dem Satze ausgesprochen ist, dass jede Primzahl von der Form $4n+1$, d. h. welche bei der Division durch 4 die Einheit zum Reste lässt, die Summe von zwei Quadraten oder, was dasselbe ist, in der Form $t^2+u^2$ enthalten ist. Seinen Bemühungen verdanken wir den Beweis des angeführten schönen Satzes und der demselben hinzugefügten Bestimmung, dass jede Primzahl von der erwähnten Linearform nur auf eine Weise in zwei Quadrate zerlegt werden könne. Aehnlichen Erfolg hatten die unermüdlichen Anstrengungen dieses grossen Forschers für mehrere dem genannten verwandte \textsc{Fermat}’sche Sätze, deren Anzahl er ausserdem auf dem Wege der Induction bedeutend vermehrte.

\textsc{Lagrange}, der sich bald nach \textsc{Euler} mit demselben Gegenstande beschäftigte, wusste der von diesem begonnenen Untersuchung einen neuen eben so einfachen als fruchtbaren Gesichtspunkt abzugewinnen, von wo aus sich bald alles zu einer umfassenden Theorie gestaltete. Das Wesen der von ihm geschaffenen Methode besteht in der Betrachtung der einfachen Divisoren der quadratischen Form $t^2+cu^2$, in welcher $c$ eine gegebene positive oder negative ganze Zahl, $t$ und $u$ aber unbestimmte ganze Zahlen bezeichnen. Jeder Divisor einer solchen Form ist in einer dreigliedrigen Form:
\[gt^2+2htu+ku^2\]
enthalten, deren Coefficienten $g$, $2h$ und $k$ mit $c$ in der durch die Gleichung $gk-h^2=c$ ausgedrückten Beziehung stehen\DMark{*)}\PrintNote{L0218-1}{198}{\DMark{*)}\, \textit{Théorie des Nombres} no. 138. (Troisième édition.)}. Diese Abhängigkeit der%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{219}{XIII}{199}\DHead{199}{\footnotesize UNTERSUCHUNGEN ÜBER DIE THEORIE DER QUADRATISCHEN FORMEN.}}%
\Folio{L0219}{Volume I\enspace / \enspace XIII}{contents-a}{\PrintNumber{L0219}{199}}%
Coefficienten, wie sie sich unmittelbar aus der Voraussetzung ergiebt, dass die eine Form durch die andere numerisch theilbar sei, lässt bei einem bestimmten Werthe von $c$ unendlich viele Formen für den Divisor zu. Diese Formen aber sind nicht alle wesentlich von einander verschieden, sondern gehen durch die Einführung anderer unbestimmter Zahlen, welche an die Stelle von $t$ und $u$ treten, wobei der Grad ihrer Allgemeinheit ganz ungeändert bleibt, theilweise in einander über und reduciren sich solcherweise auf eine endliche Anzahl von Formen, die nicht nur nicht in einander transformirt werden können, sondern von denen auch keine eine Primzahl enthält, die durch eine der andern dargestellt werden kann. Diese Reduction der dreigliedrigen Formen oder quadratischen Divisoren auf eine endliche Anzahl wesentlich von einander verschiedener ist besonders, wenn $c$ eine negative Zahl bedeutet, ein sehr schwieriges Problem, dessen vollständige Lösung die Anwendung einer schon früher von \textsc{Lagrange} bei einem verwandten Gegenstande gebrauchten Analyse erforderte. Eine weitere Untersuchung der reducirten quadratischen Formen zeigte, dass denselben gewisse Ausdrücke des ersten Grades entsprechen, so dass jeder in einer quadratischen Form enthaltenen Primzahl eine der entsprechenden Linearformen zukommt. Dass aber umgekehrt jede in einer der Linearformen enthaltene Primzahl eine der entsprechenden quadratischen Formen annehmen könne, geht aus dieser Betrachtungsweise nicht hervor, und es bedarf zum Beweise dieses umgekehrten Satzes der Nachweisung, dass eine solche Primzahl wirklich ein Divisor der Formel $t^2+cu^2$ ist. Für die Primzahlen von der Form $4n+3$ liess sich die Sache ziemlich leicht erledigen, indem von solchen gezeigt wurde, dass sie immer einer der beiden Formen:
\[t^2+cu^2,\quad t^2-cu^2,\]
aber auch nur einer derselben, als Divisoren angehören, woraus folgt, dass man sich in diesem Falle nur zu überzeugen hat, dass eine solche Primzahl von den Linearformen für die Divisoren der einen ausgeschlossen ist, um daraus folgern zu können, dass sie der andern als Divisor angehört. Für die Primzahlen der Form $4n+1$ bot die Frage bedeutende Schwierigkeiten dar, die es \textsc{Lagrange} nur in speciellen Fällen zu beseitigen gelang. Ich führe seine eignen Worte über diesen Punkt hier an, die für die Geschichte der Wissenschaft interessant sind, weil daraus hervorgeht, dass er den umgekehrten Satz in seinem ganzen Umfang als richtig erkannt hatte, wenngleich seine Methode zu einer vollständigen Beweisführung nicht ausreichte.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{220}{XIII}{200}\DHead{200}{\footnotesize UNTERSUCHUNGEN ÜBER DIE THEORIE DER QUADRATISCHEN FORMEN.}}%
\Folio{L0220}{Volume I\enspace / \enspace XIII}{contents-a}{\PrintNumber{L0220}{200}}%
\begin{quote}
„\textit{Or quoique l’induction paraisse prouver que les nombres premiers des formes qui conviennent aux diviseurs de $t^2\pm au^2$, peuvent toujours être effectivement des diviseurs de pareils nombres, cette proposition ne peut être prouvée rigoureusement par rapport aux nombres premiers $4n+1$ que pour un très petit nombre de cas; du moins toutes les tentatives que j’ai faites pour en venir à bout ont été jusqu’à présent inutiles; de sorte que je me bornerai ici à rapporter les résultats de mes recherches dans quelques cas particuliers où j’ai réussi à trouver la démonstration de la proposition dont il s’agit.}“\DMark{*)}\PrintNote{L0220-1}{200}{\DMark{*)}\, \textit{Mémoires de l’Académie de Berlin.} Année 1775 p. 350.}
\end{quote}

So fehlte also der grossen Entdeckung von \textsc{Lagrange} noch ein wesentliches Moment, um die Reihe der von \textsc{Fermat} aufgestellten Sätze zu vervollständigen oder vielmehr ins Unbestimmte zu verlängern.

\textsc{Legendre}, der einige Jahre später die Untersuchungen von \textsc{Lagrange} wieder aufnahm, zeigte, dass der eben erwähnte Satz von einem andern abhängig sei, der durch seine Einfachheit und Fruchtbarkeit gleich merkwürdig seitdem unter dem Namen des Reciprocitätsgesetzes berühmt geworden ist. Aber trotz seiner Einfachheit standen doch dem Beweise desselben sehr grosse Schwierigkeiten im Wege, die \textsc{Legendre} durch die scharfsinnigsten Betrachtungen nur theilweise zu heben vermochte, bis endlich \textsc{Gauss} in seinen 1801 erschienenen „\textit{disquisitiones arithmeticae}“ zwei Beweise desselben mittheilte. Spätere Abhandlungen dieses grossen Mathematikers enthalten noch mehrere andere, von denen namentlich zwei, die übrigens von demselben Princip ausgehen, so einfach sind, dass jetzt sogar für die Darstellung dieser Theorie wie sie für ein Elementenbuch passt, gar nichts mehr zu wünschen bleibt.

Auf diese Weise vervollständigt und in gewissem Sinne abgeschlossen, bietet die von \textsc{Fermat} und \textsc{Euler} vorbereitete, von \textsc{Lagrange} in ihrem ganzen Umfang erkannte Theorie der quadratischen Formen und der entsprechenden Linearformen der durch sie darstellbaren Zahlen noch mehrere Fragen dar, von denen ich eine in der Abhandlung, welche ich der Akademie vorzulegen die Ehre habe, zu behandeln versuche.

Um den Gegenstand dieser Frage näher zu bezeichnen, ist es nöthig einige specielle Resultate anzugeben, welche aus der Theorie hervorgehen, deren allmähliche geschichtliche Entwickelung ich so eben angedeutet habe. Ich werde%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{221}{XIII}{201}\DHead{201}{\footnotesize UNTERSUCHUNGEN ÜBER DIE THEORIE DER QUADRATISCHEN FORMEN.}\DSig{G. Lejeune Dirichlet’s Werke.}{26}}%
\Folio{L0221}{Volume I\enspace / \enspace XIII}{contents-a}{\PrintNumber{L0221}{201}}%
mich dabei auf den Fall beschränken, wo die vorher $c$ genannte Zahl eine Primzahl ist, weil für diesen Fall die Frage sich in ihrer einfachsten Gestalt darstellt. Unter dieser Voraussetzung bilden die Linearformen, welche den einfachen Divisoren von $t^2+cu^2$ zukommen, eine oder zwei Gruppen, je nachdem $c$ mit seinem Zeichen genommen, bei der Division durch 4 die Einheit negativ oder positiv genommen, zum Reste lässt. Wenn nun im ersteren Falle diesen Linearformen oder im letzteren Falle einer oder jeder der beiden Gruppen derselben, die sich dadurch von einander unterscheiden, dass die eine nur Primzahlen der Form $4n+1$, die andere nur solche der Form $4n+3$ enthält, mehrere quadratische Formen entsprechen, so liegt in der erwähnten Theorie eine Unvollständigkeit, indem sie zwar zeigt, dass eine Primzahl, sobald sie in einer der Linearformen enthalten ist, nothwendig eine der entsprechenden quadratischen Formen annehmen könne, allein durchaus kein Mittel angiebt \textit{a priori} zu entscheiden, welche der quadratischen Formen ihr zukommt. Lässt man sich von der Analogie leiten, so geräth man leicht auf die Vermuthung, es könne die Gesammtheit der Linearformen einer Gruppe, der mehrere quadratische Formen entsprechen, in mehrere Unterabtheilungen zerfallen, von denen jede nur einer quadratischen Form angehöre. Allein diese Vermuthung bestätigt sich nicht, denn man findet bald, dass jede quadratische Form Primzahlen von jeder einzelnen Linearform darstellt. Es erhellt hieraus, dass die charakteristischen Eigenschaften der einzelnen zu einer Gruppe gehörigen quadratischen Formen nicht durch die den Primzahlen, welche sie enthalten, zukommenden Linearformen ausgedrückt werden können, sondern nothwendig von einem andern bisher in dieser Theorie nicht vorhandenen Elemente abhängig sein müssen. Eine schon vor mehreren Jahren unternommene Untersuchung, deren Gegenstand mit der vorher aufgeworfenen Frage in gar keinem Zusammenhange zu stehen scheint, hat mich auf einige Sätze geführt, welche für einzelne Fälle die charakteristischen Eigenschaften der in den verschiedenen quadratischen Formen enthaltenen Primzahlen kennen lehren, und zugleich den Weg bezeichnen, auf welchem sich die Induction zu allgemeineren Sätzen zu erheben hat. Obgleich die von mir gefundenen Resultate sich nicht auf den Fall beschränken, wo die oben mit $c$ bezeichnete Zahl eine Primzahl ist, so soll doch dieser Fall, als der einfachere, in dieser Abhandlung ausschliesslich betrachtet werden.\DMark{*)}\PrintNote{L0221-1}{201}{\DMark{*)}\, Die im Folgenden entwickelte Methode bleibt fast ohne Modification anwendbar, wenn $a$ eine zusammengesetzte Zahl ist.}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{222}{XIII}{202}\DHead{202}{\footnotesize UNTERSUCHUNGEN ÜBER DIE THEORIE DER QUADRATISCHEN FORMEN.}}%
\Folio{L0222}{Volume I\enspace / \enspace XIII}{contents-a}{\PrintNumber{L0222}{202}}%
\par\Needspace{6\baselineskip}%
\begin{center}
\S.~1.
\end{center}

Wir werden uns häufig eines von \textsc{Legendre} eingeführten Zeichens bedienen, dessen Bedeutung also vor allen Dingen festzustellen ist. Ist $p$ eine ungerade Primzahl und $k$ irgend eine nicht durch $p$ theilbare Zahl, so lässt $k^{\frac{p-1}{2}}$ den Rest $+1$ oder $-1$ bei der Division durch $p$, und zwar findet das erstere oder letztere bekanntlich statt, je nachdem $k$ quadratischer Rest oder Nichtrest von $p$ ist. Diesen Rest $\pm1$ nun werden wir mit \textsc{Legendre} durch:
\[\Dleg{k}{p}\]
bezeichnen. Es ist nach der Bedeutung dieses Zeichens klar, dass:
\[\Dleg{k}{p}\Dleg{k}{p}=1\quad\text{und}\quad\Dleg{k}{p}\Dleg{l}{p}=\Dleg{kl}{p}\]
ist, wo $l$ wie $k$ eine nicht durch $p$ theilbare Zahl bezeichnet. Auch folgt aus bekannten Sätzen\DMark{*)}\PrintNote{L0222-1}{202}{\DMark{*)}\, \textit{Théorie des Nombres}, no. 150.}, dass $\Dleg{2}{p}=1$, wenn $p$ von der Form $8n\pm1$, dass hingegen $\Dleg{2}{p}=-1$, wenn $p$ in der Form $8n\pm5$ enthalten ist. Das Reciprocitätsgesetz, welches zwischen irgend zwei ungeraden Primzahlen stattfindet\DMark{**)}\PrintNote{L0222-2}{202}{\DMark{**)}\, \textit{Théorie des Nombres}, no. 166.}, lässt sich vermittelst dieses Zeichens sehr einfach ausdrücken. Denkt man sich nämlich unter $k$ ebenfalls eine ungerade Primzahl, so ist dasselbe in der Gleichung:
\[\Dleg{k}{p}=\pm\Dleg{p}{k}\]
enthalten, in welcher das untere Zeichen zu nehmen ist, wenn die ungeraden Primzahlen beide von der Form $4n+3$ sind, das obere Zeichen dagegen, wenn jede oder auch nur eine die Form $4n+1$ hat. Dies vorausgesetzt wenden wir uns zu den in der Einleitung angekündigten Betrachtungen.

\par\Needspace{6\baselineskip}%
\begin{center}
\S.~2.
\end{center}

Es sei $a$ eine Primzahl der Form $8n+1$ und $p$, $q$ zwei andere Primzahlen von der Form $4n+1$, von solcher Beschaffenheit, dass:
\[\Dleg{a}{p}=1\quad\text{und}\quad\Dleg{a}{q}=1.\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{223}{XIII}{203}\DHead{203}{\footnotesize UNTERSUCHUNGEN ÜBER DIE THEORIE DER QUADRATISCHEN FORMEN.}\DSig{}{26\textsuperscript{*}}}%
\Folio{L0223}{Volume I\enspace / \enspace XIII}{contents-a}{\PrintNumber{L0223}{203}}%
\noindent Die Zahl $p$ ist vermöge dieser Bedingungen in einem der quadratischen Divisoren $4n+1$\DMark{*)}\PrintNote{L0223-1}{203}{\DMark{*)}\, Wir bedienen uns zur Abkürzung dieses Ausdrucks, um einen quadratischen Divisor zu bezeichnen, der keine andern ungeraden Zahlen als solche von der Form $4n+1$ darstellt.} von der Formel $t^2+au^2$, und als Primzahl auch nur in einem derselben enthalten\DMark{**)}\PrintNote{L0223-2}{203}{\DMark{**)}\, \textit{Théorie des Nombres}, no. 234.}. Dasselbe gilt von der Zahl $q$. Wir machen nun die neue Annahme, dass beide Primzahlen $p$, $q$ durch denselben quadratischen Divisor ausgedrückt werden, woraus nach einem bekannten Satze\DMark{***)}\PrintNote{L0223-3}{203}{\DMark{***)}\, \textit{Théorie des Nombres}, no. 233.} folgt, dass das Product $pq$ in der Formel $t^2+au^2$ selbst enthalten ist. Wir haben also folgende Gleichung:
\begin{equation*}\tag*{(1)}
t^2+au^2=pq,
\end{equation*}
in welcher offenbar die Zahlen $t$, $u$ keinen gemeinschaftlichen Factor haben. Auch ist klar, dass von diesen Zahlen die eine gerade, die andere ungerade sein wird. Wir unterscheiden jetzt zwei Fälle, je nachdem $p$, $q$, von denen jede bei der Division durch 8 den Rest 1 oder den Rest 5 lassen kann, gleiche oder verschiedene Reste geben.

{\leftskip=2.6em\parindent=4em \textls{Erster Fall}. Die Primzahlen $p$ und $q$ sind entweder beide von der Form $8n+1$, oder beide von der Form $8n+5$, d.~h. ihr Product $pq$ hat die Form $8n+1$.\par}

Wir wollen bei diesem ersten Falle zwei Unterabtheilungen eintreten lassen, je nachdem $t$ oder $u$ ungerade ist. Ist $t$ ungerade, also $u$ gerade, so setze man:
\[t=gg'g''\Ddots{3},\quad u=2^\beta hh'h''\Ddots{3},\]
wo $g$, $g'$, $g''$, \Ddots{3}, $h$, $h'$, $h''$, \Ddots{3} ungerade Primzahlen bezeichnen. Die Gleichung (1) giebt unmittelbar:
\[\Dleg{a}{g}=\Dleg{pq}{g}=\Dleg{p}{g}\Dleg{q}{g},\]
und wenn man das Reciprocitätsgesetz anwendet, indem $a$, $p$, $g$ Primzahlen der Form $4n+1$ sind:
\[\Dleg{g}{a}=\Dleg{g}{p}\Dleg{g}{q}.\]
Bildet man ähnliche Gleichungen für $g'$, $g''$, \Ddots{3} und multiplicirt, so erhält man:
\[\Dleg{gg'g''\Ddots{3}}{a}=\Dleg{gg'g''\Ddots{3}}{p}\Dleg{gg'g''\Ddots{3}}{q},\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{224}{XIII}{204}\DHead{204}{\footnotesize UNTERSUCHUNGEN ÜBER DIE THEORIE DER QUADRATISCHEN FORMEN.}}%
\Folio{L0224}{Volume I\enspace / \enspace XIII}{contents-a}{\PrintNumber{L0224}{204}}%
\noindent oder:
\begin{equation*}\tag*{(2)}
\Dleg{t}{a}=\Dleg{t}{p}\Dleg{t}{q}.
\end{equation*}
Ebenso folgt aus der Gleichung (1):
\[1=\Dleg{pq}{h}=\Dleg{p}{h}\Dleg{q}{h},\quad\text{oder}\quad\Dleg{h}{p}\Dleg{h}{q}=1.\]
Multiplicirt man diese Gleichung mit den ähnlichen für $h'$, $h''$, \Ddots{3} und mit der Gleichung $\Dleg{2^\beta}{p}\Dleg{2^\beta}{q}=1$, die aus $\Dleg{2}{p}=\Dleg{2}{q}$ folgt, so erhält man:
\begin{equation*}\tag*{(3)}
\Dleg{u}{p}\Dleg{u}{q}=1.
\end{equation*}
Nimmt man, um zu der andern Unterabtheilung überzugehen, $t$ gerade, $u$ ungerade an, und setzt:
\[t=2^{\alpha}gg'g''\Ddots{3},\quad u=hh'h''\Ddots{3},\]
wo $g$, $g'$, $g''$, \Ddots{3} und $h$, $h'$, $h''$, \Ddots{3} wieder ungerade Primzahlen bezeichnen, so erhält man leicht aus (1):
\[\Dleg{g}{a}=\Dleg{g}{p}\Dleg{g}{q}\]
und durch Multiplication dieser Gleichung mit den analogen für $g'$, $g''$, \Ddots{3} und mit der aus den über $a$, $p$, $q$, gemachten Voraussetzungen leicht folgenden $\Dleg{2^{\alpha}}{a}=\Dleg{2^{\alpha}}{p}\Dleg{2^{\alpha}}{q}$:
\[\Dleg{t}{a}=\Dleg{t}{p}\Dleg{t}{q},\]
was mit (2) zusammenfällt. Ebenso findet man, dass die Gleichung (3) ebenfalls stattfindet.

{\leftskip=2.6em\parindent=4em \textls{Zweiter Fall}. Von den Primzahlen $p$, $q$ hat die eine die Form $8n+1$, die andere die Form $8n+5$, d.~h. $pq$ ist von der Form $8n+5$.\par}

Da $a$ und jedes ungerade Quadrat von der Form $8n+1$ ist, so folgt aus der Gleichung (1), deren zweite Seite die Form $8n+5$ hat, dass das auf der ersten Seite vorkommende gerade Glied nicht durch 8 theilbar sein kann. Es ist also diejenige der Zahlen $t$, $u$, welche gerade ist, bloss durch 2, nicht aber durch 4 theilbar. Betrachten wir zunächst $t$ als ungerade, so haben wir:
\[t=gg'g''\Ddots{3},\quad u=2hh'h''\Ddots{3},\]
wo wieder $g$, $g'$, $g''$, \Ddots{3}, $h$, $h'$, $h''$, \Ddots{3} ungerade Primzahlen sind. Die%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{225}{XIII}{205}\DHead{205}{\footnotesize UNTERSUCHUNGEN ÜBER DIE THEORIE DER QUADRATISCHEN FORMEN.}}%
\Folio{L0225}{Volume I\enspace / \enspace XIII}{contents-a}{\PrintNumber{L0225}{205}}%
Gleichung (1) giebt wieder unmittelbar:
\[\Dleg{a}{g}=\Dleg{pq}{g}=\Dleg{p}{g}\Dleg{q}{g},\]
woraus nach dem Reciprocitätsgesetze folgt:
\[\Dleg{g}{a}=\Dleg{g}{p}\Dleg{g}{q}.\]
Diese Gleichung mit den ähnlichen für $g'$, $g''$, \Ddots{3} geltenden multiplicirt giebt wie oben:
\[\Dleg{t}{a}=\Dleg{t}{p}\Dleg{t}{q}.\]

Aehnlicherweise folgt aus (1):
\[1=\Dleg{pq}{h}=\Dleg{p}{h}\Dleg{q}{h},\quad\text{oder}\quad\Dleg{h}{p}\Dleg{h}{q}=1,\]
woraus wieder durch Multiplication in die analogen $h'$, $h''$, \Ddots{3} enthaltenden Gleichungen die Relation:
\[\Dleg{hh'h''\Ddots{3}}{p}\Dleg{hh'h''\Ddots{3}}{q}=1\]
hervorgeht. Berücksichtigt man nun, dass, da von den Primzahlen $p$ und $q$ die eine von der Form $8n+1$, die andere von der Form $8n+5$ ist, von den Ausdrücken $\Dleg{2}{p}$ und $\Dleg{2}{q}$ der eine den Werth $+1$, der andere den Werth $-1$ und also ihr Product $\Dleg{2}{p}\Dleg{2}{q}$ den Werth $-1$ hat, so folgt, wenn man abermals multiplicirt:
\[\Dleg{u}{p}\Dleg{u}{q}=-1.\]
Betrachtet man nun jetzt $t$ als gerade und setzt:
\[t=2gg'g''\Ddots{3},\quad u=hh'h''\Ddots{3},\]
so ergiebt die Gleichung (1) mit Anwendung des Reciprocitätsgesetzes:
\[\Dleg{gg'g''\Ddots{3}}{a}=\Dleg{gg'g''\Ddots{3}}{p}\Dleg{gg'g''\Ddots{3}}{q},\]
woraus unter Berücksichtigung, dass $\Dleg{2}{a}=1$ und $\Dleg{2}{p}\Dleg{2}{q}=-1$ ist, die Gleichung:
\[\Dleg{t}{a}=-\Dleg{t}{p}\Dleg{t}{q}\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{226}{XIII}{206}\DHead{206}{\footnotesize UNTERSUCHUNGEN ÜBER DIE THEORIE DER QUADRATISCHEN FORMEN.}}%
\Folio{L0226}{Volume I\enspace / \enspace XIII}{contents-a}{\PrintNumber{L0226}{206}}%
\noindent folgt. Ebenso erhält man leicht die Relation:
\[\Dleg{u}{p}\Dleg{u}{q}=1.\]

Fasst man das Vorhergehende zusammen, so sieht man, dass, wenn die Primzahlen $p$ und $q$ beide die Form $8n+1$, oder beide die Form $8n+5$ haben, die beiden Gleichungen:
\[\Dleg{t}{a}=\Dleg{t}{p}\Dleg{t}{q},\quad\Dleg{u}{p}\Dleg{u}{q}=1\]
stattfinden, dass hingegen, wenn von diesen Zahlen die eine in der Form $8n+1$, die andere in der Form $8n+5$ enthalten ist, entweder gleichzeitig:
\[\Dleg{t}{a}=\Dleg{t}{p}\Dleg{t}{q}\quad\text{und}\quad\Dleg{u}{p}\Dleg{u}{q}=-1\]
oder gleichzeitig:
\[\Dleg{t}{a}=-\Dleg{t}{p}\Dleg{t}{q}\quad\text{und}\quad\Dleg{u}{p}\Dleg{u}{q}=+1\]
ist. Man erhält ein einfacheres Resultat, wenn man die zusammengehörigen Gleichungen in einander multiplicirt.

Es ist nämlich offenbar:
\[\Dleg{t}{a}\Dleg{u}{p}\Dleg{u}{q}=\Dleg{t}{p}\Dleg{t}{q}\quad\text{oder}\quad\Dleg{t}{a}\Dleg{u}{p}\Dleg{u}{q}=-\Dleg{t}{p}\Dleg{t}{q},\]
je nachdem $p$ und $q$ bei der Division durch 8 gleiche oder verschiedene Reste geben, oder in blossen Zeichen ausgedrückt:
\begin{equation*}\tag*{(4)}
\Dleg{t}{a}\Dleg{u}{p}\Dleg{u}{q}=(-1)^{\frac{p+q-2}{4}}\Dleg{t}{p}\Dleg{t}{q}.
\end{equation*}

\par\Needspace{6\baselineskip}%
\begin{center}\S. 3.\end{center}

Kehren wir jetzt zu der Gleichung (1) zurück, so giebt dieselbe unmittelbar:
\[t^2\equiv-au^2\Dmod{p},\]
und durch Erhebung zur Potenz $\frac{p-1}{4}$:
\[t^{\frac{p-1}{2}}\equiv(-a)^{\frac{p-1}{4}}u^{\frac{p-1}{2}}\Dmod{p}.\]
Man erhält auf ganz gleiche Weise:
\[t^{\frac{q-1}{2}}\equiv(-a)^{\frac{q-1}{4}}u^{\frac{q-1}{2}}\Dmod{q}.\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{227}{XIII}{207}\DHead{207}{\footnotesize UNTERSUCHUNGEN ÜBER DIE THEORIE DER QUADRATISCHEN FORMEN.}}%
\Folio{L0227}{Volume I\enspace / \enspace XIII}{contents-a}{\PrintNumber{L0227}{207}}%
\noindent Setzt man zur Abkürzung:
\[a^{\frac{p-1}{4}}\equiv\varepsilon\Dmod{p},\]
wo $\varepsilon$ den Werth $+1$ oder $-1$ hat, je nachdem $a$ biquadratischer Rest oder Nichtrest von $p$ ist, und eben so:
\[a^{\frac{q-1}{4}}\equiv\varepsilon'\Dmod{q},\]
so lassen sich die beiden vorhergehenden Congruenzen mit folgenden Gleichungen vertauschen:
\[\Dleg{t}{p}=\varepsilon\Dleg{u}{p}(-1)^{\frac{p-1}{4}},\quad\Dleg{t}{q}=\varepsilon'\Dleg{u}{q}(-1)^{\frac{q-1}{4}},\]
woraus durch Multiplication und Vergleichung mit (4) folgt:
\begin{equation*}\tag*{(5)}
\Dleg{t}{a}=\varepsilon\varepsilon'.
\end{equation*}
Auf der andern Seite erhält man auch leicht aus (1):
\[t^{\frac{a-1}{2}}\equiv p^{\frac{a-1}{4}}q^{\frac{a-1}{4}}\Dmod{a}.\]
Setzt man zur Abkürzung:
\[p^{\frac{a-1}{4}}\equiv\delta\Dmod{a},\]
wo wieder $\delta=+1$ oder $=-1$, je nachdem $p$ biquadratischer Rest oder Nichtrest von $a$ ist, und ebenso:
\[q^{\frac{a-1}{4}}\equiv\delta'\Dmod{a},\]
so lässt sich die obige Congruenz in die Form:
\[\Dleg{t}{a}=\delta\delta'\]
bringen, woraus sich endlich durch Vergleichung mit (5) folgendes Resultat ergiebt:
\begin{equation*}\tag*{(6)}
\varepsilon\varepsilon'=\delta\delta'.
\end{equation*}
Erinnert man sich, dass $\varepsilon$, $\varepsilon'$, $\delta$, $\delta'$, abgesehen vom Zeichen, der Einheit gleich sind, so sieht man gleich, dass entweder gleichzeitig:
\[\varepsilon=\delta\quad\text{und}\quad\varepsilon'=\delta',\]
oder gleichzeitig:
\[\varepsilon=-\delta\quad\text{und}\quad\varepsilon'=-\delta'\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{228}{XIII}{208}\DHead{208}{\footnotesize UNTERSUCHUNGEN ÜBER DIE THEORIE DER QUADRATISCHEN FORMEN.}}%
\Folio{L0228}{Volume I\enspace / \enspace XIII}{contents-a}{\PrintNumber{L0228}{208}}%
\noindent ist. Die Gleichung $\varepsilon=\delta$ bedeutet nach Obigem, dass entweder zugleich $a$ biquadratischer Rest von $p$ und $p$ biquadratischer Rest von $a$ ist, oder zugleich $a$ biquadratischer Nichtrest von $p$ und $p$ biquadratischer Nichtrest von $a$ ist. Nennt man ein solches Verhalten der Primzahlen $p$ und $a$ zu einander biquadratische Reciprocität, und das umgekehrte durch die Gleichung $\varepsilon=-\delta$ ausgedrückte Verhältniss, wenn nämlich von den beiden Primzahlen die eine biquadratischer Rest von der andern ist, während diese biquadratischer Nichtrest von jener ist, biquadratische Nichtreciprocität, so lässt sich das Resultat (6) in folgender Art aussprechen:

\begin{quote}
„Die Primzahlen $p$ und $q$ stehen entweder beide zu $a$ in biquadratischer Reciprocität oder beide in biquadratischer Nichtreciprocität.“
\end{quote}

Bedenkt man jetzt, dass nach den im \S. 2 gemachten Voraussetzungen $p$ und $q$ irgend zwei Primzahlen $4n+1$ bezeichnen, die durch denselben quadratischen Divisor von $t^2+au^2$ dargestellt werden können, so ist das eben erhaltene Resultat ganz gleichbedeutend mit folgendem Satze:

\begin{quote}
„Bezeichnet $a$ eine Primzahl der Form $8n+1$, so haben alle in demselben quadratischen Divisor $4n+1$ von $t^2+au^2$ enthaltenen Primzahlen entweder zu $a$ ein biquadratisches Reciprocitätsverhältniss oder alle das entgegengesetzte Verhältniss.“
\end{quote}

Es zerfallen also hiernach die quadratischen Divisoren $4n+1$ der Form $t^2+au^2$ (wo $a$ eine Primzahl $8n+1$) in zwei Klassen, von denen die eine --- wir werden sie in der Folge die erste nennen --- aus lauter quadratischen Formen besteht, die nur Primzahlen darstellen, welche mit $a$ in biquadratischer Reciprocität stehen, während die Formen der zweiten Klasse nur Primzahlen von entgegengesetzter Beschaffenheit ausdrücken.

\par\Needspace{6\baselineskip}%
\begin{center}\S. 4.\end{center}

Nehmen wir als Beispiel den Fall wo $a=17$. Es giebt für diesen Fall folgende zwei quadratische Divisoren $4n+1$\DMark{*)}\PrintNote{L0228-1}{208}{\DMark{*)}\, \textit{Théorie des Nombres}, Tab.~IV.}:
\[t^2+17u^2,\quad 2t^2+2tu+9u^2.\]
Jeder derselben bildet eine Klasse, und man sieht leicht, wenn man besondere Werthe für $t$ und $u$ setzt, z.~B. in der ersten Form $t=6$, $u=1$ und in der zweiten $t=1$, $u=1$, wodurch man die Primzahlen 53 und 13 erhält, die%
\endgroup\ifhmode\space\fi%
\begingroup%
\newcommand{\Deqgtr}{\mathrel{\vcenter{\offinterlineskip\hbox{$=$}\kern.1ex\hbox{$>$}}}}%
\PrintInfo{\DPage{229}{XIII}{209}\DHead{209}{\footnotesize UNTERSUCHUNGEN ÜBER DIE THEORIE DER QUADRATISCHEN FORMEN.}\DSig{G. Lejeune Dirichlet’s Werke.}{27}}%
\Folio{L0229}{Volume I\enspace / \enspace XIII}{contents-a}{\PrintNumber{L0229}{209}}%
respective mit 17 in biquadratischer Reciprocität und Nichtreciprocität stehen, dass in diesem besondern Falle die erste und zweite Klasse sich respective auf die Formen $t^2+17u^2$ und $2t^2+2tu+9u^2$ reduciren. Bemerkt man zugleich, dass:
\[2(2t^2+2tu+9u^2)=(2t+u)^2+17u^2\]
ist, d.~h. dass die zweite Form, mit 2 multiplicirt, mit der ersten zusammenfällt, so kann man das Resultat einfach so aussprechen:

\begin{quote}
„Jede Primzahl von der Form $4n+1$, welche in der Formel $t^2+17u^2$ aufgeht\DMark{*)}\PrintNote{L0229-1}{209}{\DMark{*)}\, Diese doppelte Bedingung ist gleichbedeutend mit der, in einer der Linearformen $68n+1$, 9, 13, 21, 25, 33, 49, 53 enthalten zu sein. \textit{Théorie des Nombres}, Tab.~IV.}, ist einfach oder doppelt genommen in derselben Form $t^2+17u^2$ enthalten, je nachdem sie zu 17 in biquadratischer Reciprocität oder Nichtreciprocität steht.“
\end{quote}

In allen diesem Beispiel ähnlichen Fällen, wo nämlich nur zwei quadratische Divisoren $4n+1$ vorhanden sind, die alsdann jeder eine Klasse für sich bilden, giebt der obige Satz die charakteristischen Eigenschaften der in jedem derselben enthaltenen Primzahlen.

Besteht aber eine Klasse aus zwei oder mehr Formen, so geht aus unserm Satz nicht hervor, wodurch sich die in einer jeden derselben enthaltenen Primzahlen von den Primzahlen unterscheiden, welche durch die übrigen dargestellt werden.

Ohne die Behandlung dieser gewiss sehr schwierigen Frage zu versuchen, wollen wir in den folgenden Paragraphen bloss noch einige Untersuchungen darüber anstellen, wie sich sämmtliche quadratische Divisoren $4n+1$ unter die oben festgestellten zwei Klassen vertheilen.

\par\Needspace{6\baselineskip}%
\begin{center}\S. 5.\end{center}

Die Gesammtheit der quadratischen Divisoren von $t^2+au^2$ (wo $a$ wie vorher eine Primzahl der Form $8n+1$ bezeichnet) lässt sich am übersichtlichsten darstellen, wenn man jeden Divisor in die Form bringt:
\[2\alpha t^2+2\beta tu+\gamma u^2,\]
wo $\alpha$, $\beta$, $\gamma$ ungerade positive Zahlen sind, die der Gleichung:
\[a=2\alpha\gamma-\beta^2\]
und ausserdem den Ungleichheiten:
\[\alpha\Deqgtr\beta\quad\text{und}\quad\gamma\Deqgtr\beta\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{230}{XIII}{210}\DHead{210}{\footnotesize UNTERSUCHUNGEN ÜBER DIE THEORIE DER QUADRATISCHEN FORMEN.}}%
\Folio{L0230}{Volume I\enspace / \enspace XIII}{contents-a}{\PrintNumber{L0230}{210}}%
\noindent genügen\DMark{*)}\PrintNote{L0230-1}{210}{\DMark{*)}\, \textit{Théorie des Nombres}, no.~217, 218.}. Alle Formen, welche diese Bedingungen erfüllen, sind wesentlich von einander verschieden und entsprechen einander vermöge der symmetrischen Art, wie diese Bedingungen $\alpha$ und $\gamma$ enthalten, paarweise wie die folgenden:
\[2\alpha t^2+2\beta tu+\gamma u^2,\quad\alpha t^2+2\beta tu+2\gamma u^2,\]
die wir conjugirte Divisoren nennen wollen, und die offenbar die Eigenschaft haben, dass jede durch eine von ihnen darstellbare ungerade Zahl doppelt genommen in der andern enthalten ist. Da die erste Form die ungerade Zahl $\gamma$, und die zweite $\alpha$ ausdrückt, und da $\alpha$ und $\gamma$ nach der Gleichung:
\[a=2\alpha\gamma-\beta^2,\]
in welcher $a$ und $\beta^2$ von der Form $8n+1$ sind, entweder beide in der Form $4n+1$ oder beide in der Form $4n+3$ enthalten sind, so sieht man, dass beiden conjugirten Divisoren entweder die Form $4n+1$ oder die Form $4n+3$ zukommt. Man kann die Frage aufwerfen, ob ein Divisor sich selbst conjugirt sein könne. Die Bedingungen für die Existenz eines solchen Divisors bestehen nach Obigem darin, dass sowohl $a=2\alpha^2-\beta^2$ als $\alpha>\beta$ sein muss. Bekanntlich lässt diese Gleichung unendlich viele Auflösungen zu, allein man überzeugt sich leicht, dass nur die in den kleinsten Zahlen ausgedrückte die Bedingung $\alpha>\beta$ erfüllt, während für alle übrigen $\beta>\alpha$ ist. Es giebt also immer einen und nur einen sich selbst conjugirten Divisor, dem die Form $4n+1$ oder $4n+3$ zukommen wird, je nachdem die durch ihn darstellbare Zahl $\alpha$ von der einen oder der andern dieser Formen ist.

\par\Needspace{6\baselineskip}%
\begin{center}\S. 6.\end{center}

Unter den quadratischen Divisoren $4n+1$ der Form $t^2+au^2$ befindet sich immer $t^2+au^2$ selbst. Nach der im vorhergehenden Paragraphen festgestellten Art die quadratischen Divisoren darzustellen, müssten wir eigentlich dafür die modificirte Form:
\[t^2+2tu+(a+1)u^2\]
einführen; doch behalten wir der Einfachheit wegen in diesem besondern Falle $t^2+au^2$ bei. Was nun diesen quadratischen Divisor betrifft, so lässt sich leicht zeigen, dass derselbe immer zur ersten Klasse gehört.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{231}{XIII}{211}\DHead{211}{\footnotesize UNTERSUCHUNGEN ÜBER DIE THEORIE DER QUADRATISCHEN FORMEN.}\DSig{}{27\textsuperscript{*}}}%
\Folio{L0231}{Volume I\enspace / \enspace XIII}{contents-a}{\PrintNumber{L0231}{211}}%
Um dies zu beweisen, betrachten wir die Gleichung:
\begin{equation*}
t^2+au^2=p,\tag*{(7)}
\end{equation*}
in der $p$ eine Primzahl $4n+1$ bezeichnet. Nimmt man zuerst $t$ ungerade und folglich $u$ gerade an, und setzt:
\[t=gg'g''\Ddots{3},\quad u=2^\beta hh'h''\Ddots{3},\]
so kommt:
\[\Dleg{a}{g}=\Dleg{p}{g}\quad\text{oder}\quad\Dleg{g}{a}=\Dleg{g}{p},\]
woraus durch Multiplication in die ähnlichen Gleichungen für $g'$, $g''$, \Ddots{3} die Relation:
\begin{equation*}
\Dleg{t}{a}=\Dleg{t}{p}\tag*{(8)}
\end{equation*}
hervorgeht. Ebenso erhält man:
\[\Dleg{p}{h}=1,\quad\text{oder}\quad\Dleg{h}{p}=1,\]
und hieraus folgt:
\begin{equation*}
\Dleg{hh'h''\Ddots{3}}{p}=1.\tag*{(8*)}
\end{equation*}

Ist $p$ von der Form $8n+1$, so hat man bekanntlich $\Dleg{2}{p}=1$ und also auch $\Dleg{2^\beta}{p}=1$. Hat aber $p$ die Form $8n+5$, so folgt aus der Gleichung (7), dass $u$ nur durch die erste Potenz von 2 theilbar ist, d.\,h. dass $\beta=1$ ist. Auf der andern Seite hat man bekanntlich in diesem Falle $\Dleg{2}{p}=-1$, oder was dasselbe ist, $\Dleg{2^\beta}{p}=-1$. Beide Fälle sind in der Formel:
\[\Dleg{2^\beta}{p}=(-1)^{\frac{p-1}{4}}\]
enthalten, die mit der Gleichung (8*) multiplicirt das Resultat giebt:
\begin{equation*}
\Dleg{u}{p}=(-1)^{\frac{p-1}{4}}.\tag*{(9)}
\end{equation*}
Eine ähnliche Untersuchung des Falls, wo $t$ gerade und $u$ ungerade ist, ergiebt statt der Gleichungen (8) und (9) die beiden folgenden:
\[\Dleg{t}{a}=\Dleg{t}{p}(-1)^{\frac{p-1}{4}}\quad\text{und}\quad\Dleg{u}{p}=1.\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{232}{XIII}{212}\DHead{212}{\footnotesize UNTERSUCHUNGEN ÜBER DIE THEORIE DER QUADRATISCHEN FORMEN.}}%
\Folio{L0232}{Volume I\enspace / \enspace XIII}{contents-a}{\PrintNumber{L0232}{212}}%
\noindent Verbindet man diese Gleichungen und ebenso die beiden Gleichungen (8) und (9) mit einander, so erhält man ein beiden Fällen gemeinschaftliches Resultat:
\begin{equation*}
\Dleg{t}{a}=\Dleg{t}{p}\Dleg{u}{p}(-1)^{\frac{p-1}{4}}.\tag*{(10)}
\end{equation*}
Aus (7) folgt leicht:
\[t^{\frac{p-1}{2}}\equiv(-a)^{\frac{p-1}{4}}u^{\frac{p-1}{2}}\Dmod{p},\]
oder:
\[\Dleg{t}{p}=\varepsilon\Dleg{u}{p}(-1)^{\frac{p-1}{4}},\]
wo wieder $\varepsilon$ dieselbe Bedeutung wie oben hat. Ebenso erhält man:
\[t^{\frac{a-1}{2}}\equiv p^{\frac{a-1}{4}}\Dmod{a}\]
oder:
\[\Dleg{t}{a}=\delta.\]
Multiplicirt man diese Ausdrücke für $\Dleg{t}{a}$ und $\Dleg{t}{p}$ in einander und vergleicht mit (10), so ergiebt sich:
\[\delta=\varepsilon,\]
welche Gleichung die aufgestellte Behauptung, dass die Form $t^2+au^2$ zur ersten Klasse gehört, rechtfertigt.

\par\Needspace{6\baselineskip}%
\begin{center}
\S.~7.
\end{center}

Wir wenden uns jetzt zur Betrachtung der conjugirten Divisoren, um zu untersuchen, wann solche zu derselben und wann sie zu entgegengesetzten Klassen gehören. Es seien zu diesem Ende $p$ und $q$ zwei Primzahlen $4n+1$, die respective durch zwei einander conjugirte Divisoren dargestellt werden können.

Nach der oben bemerkten Eigenschaft solcher Divisoren werden $p$ und $2q$ demselben Divisor angehören, und mithin wird ihr Product $2pq$ in der Form $t^2+au^2$ enthalten sein. Wir haben daher folgende Gleichung:
\begin{equation*}
t^2+au^2=2pq,\tag*{(11)}
\end{equation*}
in der $t$ und $u$ ungerade sind.

Zerlegt man $t$ und $u$ in Primzahlen und setzt:
\[t=gg'g''\Ddots{3},\quad u=hh'h''\Ddots{3},\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{233}{XIII}{213}\DHead{213}{\footnotesize UNTERSUCHUNGEN ÜBER DIE THEORIE DER QUADRATISCHEN FORMEN.}}%
\Folio{L0233}{Volume I\enspace / \enspace XIII}{contents-a}{\PrintNumber{L0233}{213}}%
\noindent so hat man leicht aus (11):
\[\Dleg{a}{g}=\Dleg{2pq}{g}=\Dleg{2}{g}\Dleg{p}{g}\Dleg{q}{g}{\cdot}\]

Die Anwendung des Reciprocitätsgesetzes und eines andern bekannten Satzes giebt:
\[\Dleg{g}{a}=\pm\Dleg{g}{p}\Dleg{g}{q},\]
wo das obere oder untere Zeichen zu nehmen ist, je nachdem $g$ die Form $8n\pm1$ oder die Form $8n\pm5$ hat. Multiplicirt man diese Gleichung mit den analogen für $g'$, $g''$, \Ddots{3}, so kommt:
\[\Dleg{t}{a}=\pm\Dleg{t}{p}\Dleg{t}{q},\]
wo das obere oder das untere Zeichen gilt, je nachdem sich unter den einfachen Factoren von $t$ eine gerade oder ungerade Anzahl von solchen befindet, die von der Form $8n\pm5$ sind, oder was dasselbe ist, je nachdem $t$ die Form $8n\pm1$ oder die Form $8n\pm5$ hat. Bemerkt man, dass $8n\pm1$ und $8n\pm5$ quadrirt respective die Form $16n+1$ und $16n+9$ annehmen, so lässt sich das doppelte Zeichen durch $(-1)^{\frac{t^2-1}{8}}$ ausdrücken, und man hat also:
\[\Dleg{t}{a}=\Dleg{t}{p}\Dleg{t}{q}(-1)^{\frac{t^2-1}{8}}.\]
Auf ganz ähnliche Weise erhält man aus (11):
\[\Dleg{u}{p}\Dleg{u}{q}=(-1)^{\frac{u^2-1}{8}}.\]
Verbindet man diese Gleichungen durch Multiplication, so kommt:
\begin{equation*}
\Dleg{t}{a}\Dleg{u}{p}\Dleg{u}{q}=\Dleg{t}{p}\Dleg{t}{q}(-1)^{\frac{t^2+u^2-2}{8}}.\tag*{(12)}
\end{equation*}
Auf der andern Seite folgt aus (11):
\[t^2\equiv-au^2\Dmod{pq},\]
und hieraus:
\[t^{\frac{p-1}{2}}\equiv(-a)^{\frac{p-1}{4}}u^{\frac{p-1}{2}}\Dmod{p},\qquad t^{\frac{q-1}{2}}\equiv(-a)^{\frac{q-1}{4}}u^{\frac{q-1}{2}}\Dmod{q}.\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{234}{XIII}{214}\DHead{214}{\footnotesize UNTERSUCHUNGEN ÜBER DIE THEORIE DER QUADRATISCHEN FORMEN.}}%
\Folio{L0234}{Volume I\enspace / \enspace XIII}{contents-a}{\PrintNumber{L0234}{214}}%
\noindent Führt man wieder $\varepsilon$ und $\varepsilon'$, wie oben, zur Abkürzung ein, so dass:
\[a^{\frac{p-1}{4}}\equiv\varepsilon\Dmod{p},\quad a^{\frac{q-1}{4}}\equiv\varepsilon'\Dmod{q},\]
so lassen sich diese Congruenzen wie folgt als Gleichungen schreiben:
\begin{equation*}
\Dleg{t}{p}=\varepsilon\Dleg{u}{p}(-1)^{\frac{p-1}{4}},\quad\Dleg{t}{q}=\varepsilon'\Dleg{u}{q}(-1)^{\frac{q-1}{4}}.\tag*{(13)}
\end{equation*}
Auch schliesst man leicht aus (11):
\[t^2\equiv2pq,\quad t^{\frac{a-1}{2}}\equiv2^{\frac{a-1}{4}}p^{\frac{a-1}{4}}q^{\frac{a-1}{4}}\Dmod{a}.\]
Setzt man wie früher:
\[p^{\frac{a-1}{4}}\equiv\delta,\quad q^{\frac{a-1}{4}}\equiv\delta'\Dmod{a},\]
und in ähnlichem Sinne:
\[2^{\frac{a-1}{4}}\equiv\varrho\Dmod{a},\]
so wird die vorige Congruenz:
\[\Dleg{t}{a}=\delta\delta'\varrho.\]
Substituirt man diesen Ausdruck für $\Dleg{t}{a}$ und die Ausdrücke (13) für $\Dleg{t}{p}$ und $\Dleg{t}{q}$ in (12), so kommt:
\[\delta\delta'\varrho=\varepsilon\varepsilon'(-1)^{\frac{p-1}{4}+\frac{q-1}{4}+\frac{t^2+u^2-2}{8}}.\]
Zur Vereinfachung dieser Gleichung bemerke man, dass man zum Exponenten die offenbar gerade Zahl:
\[\frac{p-1}{2}\,\frac{q-1}{2}\quad\text{oder}\quad\frac{pq-1}{4}-\frac{p-1}{4}-\frac{q-1}{4}\]
addiren darf. Man hat also auch:
\[\delta\delta'\varrho=\varepsilon\varepsilon'(-1)^{\frac{pq-1}{4}+\frac{t^2+u^2-2}{8}}\]
oder, wenn man nach (11):
\[t^2=2pq-au^2\]
substituirt:
\[\delta\delta'\varrho=\varepsilon\varepsilon'(-1)^{\frac{pq-1}{2}-\frac{a-1}{8}u^2},\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{235}{XIII}{215}\DHead{215}{\footnotesize UNTERSUCHUNGEN ÜBER DIE THEORIE DER QUADRATISCHEN FORMEN.}}%
\Folio{L0235}{Volume I\enspace / \enspace XIII}{contents-a}{\PrintNumber{L0235}{215}}%
\noindent oder endlich, da $\frac{pq-1}{2}$ gerade und $u^2$ ungerade ist:
\[\delta\delta'\varrho=\varepsilon\varepsilon'(-1)^{\frac{a-1}{8}}.\]
Diese Gleichung, aus welcher folgt, dass entweder gleichzeitig:
\[\delta\delta'=\varepsilon\varepsilon'\quad\text{und}\quad\varrho(-1)^{\frac{a-1}{8}}=1,\]
oder gleichzeitig:
\[\delta\delta'=-\varepsilon\varepsilon'\quad\text{und}\quad\varrho(-1)^{\frac{a-1}{8}}=-1\]
ist, zeigt, dass die beiden conjugirten Formen zu derselben oder zu verschiedenen Klassen gehören, je nachdem:
\[\varrho(-1)^{\frac{a-1}{8}}=1\quad\text{oder}\quad\varrho(-1)^{\frac{a-1}{8}}=-1\]
ist. Erinnert man sich, dass $\varrho=+1$ oder $\varrho=-1$, je nachdem 2 biquadratischer Rest oder Nichtrest von $a$ ist, so hängt die Entscheidung hauptsächlich davon ab, ob 2 biquadratischer Rest oder Nichtrest von $a$ ist. Nun gilt aber für jede Primzahl $a$ der Form $8n+1$ folgender Satz:

\begin{quote}
„Setzt man $a=\varphi^2+\psi^2$ (wo $\psi$ als gerade angenommen ist), so ist 2 biquadratischer Rest oder Nichtrest von $a$, je nachdem $\psi$ in der Form $8n$ oder in der Form $8n+4$ enthalten ist.“\DMark{*)}\PrintNote{L0235-1}{215}{\DMark{*)}\, \textit{Theoria residuorum biquadraticorum auct.} C. F. \textsc{Gauss}. \textit{Comment. prima art.} 23. I, oder \textsc{Crelle} Journal Bd. III pag. 41\,\DMark{\textsuperscript{1})}.}\PrintNote{L0235-2}{215}{\DMark{\textsuperscript{1})}\, S. 70 dieser Ausgabe von G. Lejeune Dirichlet’s Werken.\hfill K.}
\end{quote}

Vermöge dieses Satzes hat man also $\varrho=(-1)^{\frac{1}{4}\psi}$ oder auch, da $\varphi$ ungerade ist, $\varrho=(-1)^{\frac{1}{4}\varphi\psi}$. Setzt man diesen Ausdruck und $a=\varphi^2+\psi^2$ in das zuletzt erhaltene Resultat, so findet man, dass conjugirte Formen zu derselben oder zu entgegengesetzten Klassen gehören, je nachdem:
\[(-1)^{\frac{(\varphi+\psi)^2-1}{8}}=+1,\quad\text{oder}\quad(-1)^{\frac{(\varphi+\psi)^2-1}{8}}=-1,\]
oder was dasselbe ist, je nachdem $\frac{(\varphi+\psi)^2-1}{8}$ gerade oder ungerade ist. Bemerkt man jetzt, dass $\varphi+\psi$ als ungerade Zahl in einer der Formen $8n\pm1$ und $8n\pm5$ enthalten ist, die quadrirt respective in $16n+1$ und $16n+9$ übergehen, und substituirt diese successive in den Ausdruck $\frac{(\varphi+\psi)^2-1}{8}$, so gelangt man zu folgendem Satz:%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{236}{XIII}{216}\DHead{216}{\footnotesize UNTERSUCHUNGEN ÜBER DIE THEORIE DER QUADRATISCHEN FORMEN.}}%
\Folio{L0236}{Volume I\enspace / \enspace XIII}{contents-a}{\PrintNumber{L0236}{216}}%
\begin{quote}
„Setzt man $a=\varphi^2+\psi^2$, so gehören irgend zwei conjugirte Divisoren $4n+1$ der Form $t^2+au^2$ zu derselben Klasse oder zu entgegengesetzten Klassen, je nachdem $\varphi+\psi$ in der Form $8n\pm1$ oder in der Form $8n\pm5$ enthalten ist.“
\end{quote}

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 8.
\end{center}

Schliesslich wollen wir noch ein Kriterium dafür aufsuchen, ob der sich selbst conjugirte Divisor:
\[\alpha t^2+2\beta tu+2\alpha u^2\]
der Form $4n+1$ oder der Form $4n+3$ angehört. In dem Falle, wo conjugirte Formen zu verschiedenen Klassen gehören, bietet die Frage nicht die geringste Schwierigkeit dar. Es ist klar, dass alsdann der sich selbst conjugirte Divisor die Form $4n+3$ haben muss, indem derselbe, wenn er in der Form $4n+1$ enthalten sein sollte, widersprechende Eigenschaften in sich vereinigen müsste. Wenn aber conjugirte Divisoren in derselben Klasse vereinigt sind, so erfordert die Sache eine besondere Untersuchung. Um für dieselbe einen Ausgangspunkt zu gewinnen, bemerken wir, dass in jedem Falle nach dem am Ende des \S. 5 Gesagten Alles darauf ankommt, ob $\alpha$ in der Gleichung:
\begin{equation*}
2\alpha^2-\beta^2=a\tag*{(14)}
\end{equation*}
die Form $4n+1$ oder $4n+3$ hat.

Setzt man:
\[\alpha=gg'g''\Ddots{3},\quad\beta=hh'h''\Ddots{3},\]
wo $g$, $g'$, \Ddots{3}, $h$, $h'$, \Ddots{3} ungerade Primzahlen sind, so hat man zunächst:
\[\Dleg{a}{g}=\Dleg{-1}{g}\]
und hieraus nach bekannten Sätzen:
\[\Dleg{g}{a}=\pm1,\]
wo das obere oder das untere Zeichen gilt, je nachdem $g$ die Form $4n+1$ oder $4n+3$ hat. Multiplicirt man alle ähnlichen Gleichungen in einander, so kommt:
\[\Dleg{\alpha}{a}=\pm1,\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{237}{XIII}{217}\DHead{217}{\footnotesize UNTERSUCHUNGEN ÜBER DIE THEORIE DER QUADRATISCHEN FORMEN.}\DSig{G. Lejeune Dirichlet’s Werke.}{28}}%
\Folio{L0237}{Volume I\enspace / \enspace XIII}{contents-a}{\PrintNumber{L0237}{217}}%
\noindent wo das obere oder das untere Zeichen gilt, je nachdem unter den Primfactoren $g$, $g'$, \Ddots{3} von $\alpha$ sich eine gerade oder ungerade Anzahl in der Form $4n+3$ enthaltener befindet, oder je nachdem $\alpha$ selbst die Form $4n+1$ oder $4n+3$ hat. Nach dem vorher Bemerkten läuft also unsere Frage auf die Bestimmung von $\Dleg{\alpha}{a}$ hinaus.

Kehren wir zur Gleichung (14) zurück, so ergiebt dieselbe auch:
\[\Dleg{a}{h}=\Dleg{2}{h}\quad\text{oder}\quad\Dleg{h}{a}=\pm1,\]
wo das obere oder untere Zeichen gilt, je nachdem $h$ in der Form $8n\pm1$ oder $8n\pm5$ enthalten ist. Durch Multiplication erhält man wie in früheren ähnlichen Fällen:
\[\Dleg{\beta}{a}=(-1)^{\frac{\beta^2-1}{8}}.\]
Auch folgt leicht aus (14):
\[2^{\frac{a-1}{4}}\alpha^{\frac{a-1}{2}}\equiv\beta^{\frac{a-1}{2}}\Dmod{a},\]
oder wenn man auf beiden Seiten mit $2^{\frac{a-1}{4}}$ multiplicirt, wie früher $\varrho\equiv2^{\frac{a-1}{4}}\Dmod{a}$ setzt und sich erinnert, dass $\Dleg{2}{a}=1$ ist:
\[\Dleg{\alpha}{a}=\varrho\Dleg{\beta}{a},\]
oder für $\Dleg{\beta}{a}$ seinen Werth gesetzt:
\[\Dleg{\alpha}{a}=\varrho(-1)^{\frac{\beta^2-1}{8}}.\]
Die Substitution von $\beta^2=2\alpha^2-a$ aus (14) giebt:
\[\Dleg{\alpha}{a}=\varrho(-1)^{\frac{\alpha^2-1}{4}-\frac{a-1}{8}},\]
oder was dasselbe ist, da $\frac{\alpha^2-1}{4}$ gerade ist:
\[\Dleg{\alpha}{a}=\varrho(-1)^{\frac{a-1}{8}}.\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{238}{XIII}{218}\DHead{218}{\footnotesize UNTERSUCHUNGEN ÜBER DIE THEORIE DER QUADRATISCHEN FORMEN.}}%
\Folio{L0238}{Volume I\enspace / \enspace XIII}{contents-a}{\PrintNumber{L0238}{218}}%
Dieser Werth für $\Dleg{\alpha}{a}$ fällt ganz mit dem Ausdruck zusammen, von dem im \S. 7 die Entscheidung abhing, ob conjugirte Divisoren derselben oder verschiedenen Klassen angehören. Wir können also das dort aus der weiteren Betrachtung dieses Ausdrucks abgeleitete Kriterium auf unsere jetzige Frage anwenden und erhalten alsdann folgenden neuen Satz:

\begin{quote}
„Setzt man $a=\varphi^2+\psi^2$ (wo $a$ eine Primzahl $8n+1$), so gehört der sich selbst conjugirte quadratische Divisor von $t^2+au^2$ der Form $4n+1$ oder $4n+3$ an, je nachdem $\varphi+\psi$ in der Form $8n\pm1$ oder in der Form $8n\pm5$ enthalten ist.“
\end{quote}

\DRule%
\par\endgroup%
\Needspace{.49\textheight}\bigskip%
\DMarkPage{L0239}{XIV. Indeterminate equations}%
\begingroup%
\PrintInfo{\DPage{239}{XIV}{219}\DHead{}{}\DSig{}{28\textsuperscript{*}}}%
\PrintInfo{\DPage{240}{XIV}{220}\DHead{}{}}%
\Folio{L0239}{Volume I\enspace / \enspace XIV}{contents-a}{\PrintNumber{L0239}{219}--\PrintNumber{L0240}{220}}%
\begin{center}
{\Large EINIGE NEUE SÄTZE\\
ÜBER UNBESTIMMTE GLEICHUNGEN.}
\end{center}

\begin{center}
{\footnotesize VON}
\end{center}

\begin{center}
G. LEJEUNE DIRICHLET.
\end{center}

\DBand{Abhandlungen der Königlich Preussischen Akademie der Wissenschaften von 1834, S.~649---664.}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{241}{XIV}{221}\DHead{}{}}%
\Folio{L0241}{Volume I\enspace / \enspace XIV}{contents-a}{\PrintNumber{L0241}{221}}%
\begin{center}
{\large EINIGE NEUE SÄTZE ÜBER UNBESTIMMTE GLEICHUNGEN.}

[Gelesen in der Akademie der Wissenschaften am 19. Juni 1834.]
\end{center}

\DRule

Obgleich die Methoden zur Auflösung der unbestimmten Gleichungen des zweiten Grades mit zwei Unbekannten, welche man \textsc{Lagrange} verdankt, nichts zu wünschen übrig lassen, wenn eine solche Gleichung mit numerisch gegebenen Coefficienten wirklich aufgelöst werden soll, mag man nun für die Unbekannten bloss Rationalzahlen verlangen oder die beschränkendere Bedingung hinzufügen, dass dieselben ganze Zahlen werden sollen, so findet doch zwischen diesen beiden Fällen ein wesentlicher Unterschied statt, wenn man, ohne die Auflösung wirklich darzustellen, bloss entscheiden will, ob die vorgelegte Gleichung eine solche zulässt oder nicht. Im ersten Falle, wo die Unbekannten nur rationale Werthe zu erhalten brauchen, sind die Transformationen, welche die wirkliche Auflösung der Gleichung erfordert, von so einfacher Art, dass man aus der genauen Betrachtung derselben einen Satz hat ableiten können, welcher die Möglichkeit der Gleichung unmittelbar aus den Coefficienten zu beurtheilen erlaubt. Werden hingegen ganze Zahlen für die Unbekannten verlangt, so ist zur Entscheidung über die Möglichkeit der Gleichung, wenn ihre Coefficienten nicht etwa von solcher Beschaffenheit sind, dass sie nicht einmal einer Auflösung in blossen Rationalzahlen fähig ist, die Ausführung aller Rechnungen nöthig, welche zur wirklichen Auflösung erfordert werden.

Man wird dies wenig befremdend finden, wenn man bedenkt, dass in diesem Falle unter den vorgeschriebenen Operationen die Verwandlung der Wurzel einer quadratischen Gleichung in einen Kettenbruch vorkommt, und dass man über den Zusammenhang der Glieder eines solchen Bruchs mit den Coefficienten der Gleichung, aus der er hervorgegangen, noch ziemlich im Dunkeln ist. Doch hat man für einige Gleichungen von specieller Form Kriterien, um über ihre Möglichkeit zu entscheiden, ohne die ganze Reihe der durch die allgemeine Auflösungsmethode vorgeschriebenen Transformationen zu%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{242}{XIV}{222}\DHead{222}{\footnotesize EINIGE NEUE SÄTZE ÜBER UNBESTIMMTE GLEICHUNGEN.}}%
\Folio{L0242}{Volume I\enspace / \enspace XIV}{contents-a}{\PrintNumber{L0242}{222}}%
durchlaufen. Zu den wenigen bekannten Sätzen, die diese Erleichterung gewähren, habe ich Gelegenheit gehabt, einige hinzuzufügen, welche ich der Akademie in dieser Abhandlung vorzulegen die Ehre habe.

Die eben erwähnten Sätze stehen im innigsten Zusammenhang mit der Gleichung:
\[t^2-Au^2=1,\]
welche in der Theorie der unbestimmten Gleichungen des zweiten Grades eine so wichtige Rolle spielt. Von \textsc{Fermat} nach der damaligen Mode den englischen Mathematikern vorgelegt, beschäftigte dieselbe namentlich \textsc{Pell} und Lord \textsc{Brounker}, deren Auflösungen in die Lehrbücher der Algebra von \textsc{Wallis} und \textsc{Euler} übergingen. Ihre eigentliche Wichtigkeit erhielt jedoch diese Gleichung erst durch die von \textsc{Euler} gemachte Bemerkung, dass mit Hülfe derselben aus einer bekannten Auflösung einer Gleichung des zweiten Grades neue Auflösungen in unendlicher Anzahl abgeleitet werden können. Diese Eigenschaft (die aller Wahrscheinlichkeit nach schon \textsc{Fermat} bekannt war, und durch die er vielleicht auf die Gleichung selbst geführt worden war) machte es für die weitere Ausbildung dieses Theils der Analysis nothwendig, streng nachzuweisen, was man bis dahin stillschweigend vorausgesetzt hatte, dass die obige Gleichung für jeden nicht quadratischen Werth von $A$ eine Auflösung zulässt; denn, wenngleich die \textsc{Brounker}’sche und \textsc{Pell}’sche Methode in jedem besondern Falle zur Auflösung führte, und, wie wir jetzt wissen, nothwendig führen musste (da sie von der jetzt gebräuchlichen Methode nicht wesentlich verschieden ist), so ging doch diese Nothwendigkeit nicht unmittelbar aus der Natur der Methode selbst hervor, und es konnte mit Recht gezweifelt werden, ob die Gleichung unter der oben ausgesprochenen Beschränkung immer möglich sei. \textsc{Lagrange} hob jeden Zweifel, indem er die Theorie der Kettenbrüche auf diese Frage anwandte, und legte so den Grund zu der vollständigen Behandlung der unbestimmten Gleichungen des zweiten Grades.

Was nun die früher erwähnten Kriterien betrifft, welche \textsc{Legendre} aus der für jedes $A$ stattfindenden Lösbarkeit der \textsc{Fermat}’schen Gleichung abgeleitet hat, so geben dieselben unter andern auch über die für einige Untersuchungen wichtige Frage, für welche Werthe von $A$ die Gleichung:
\[t^2-Au^2=-1\]
eine Auflösung zulässt, in mehreren Fällen Aufschluss. \textsc{Lagrange} hatte in%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{243}{XIV}{223}\DHead{223}{\footnotesize EINIGE NEUE SÄTZE ÜBER UNBESTIMMTE GLEICHUNGEN.}}%
\Folio{L0243}{Volume I\enspace / \enspace XIV}{contents-a}{\PrintNumber{L0243}{223}}%
seiner ersten Abhandlung über unbestimmte Gleichungen\DMark{*)}\PrintNote{L0243-1}{223}{\DMark{*)}\, \textit{Mélanges de Turin. Tome IV, seconde partie}, p.~88.}, von einer nicht weit genug fortgesetzten Induction verleitet, die Vermuthung ausgesprochen, dass die vorhergehende Gleichung stets möglich sei, wenn $A$ keine anderen ungeraden Primfactoren enthält als solche von der Form $4n+1$. Diese Bedingung ist nöthig, indem sonst $A$ kein Divisor von $t^2+1$ sein könnte, wie es die Gleichung erfordert, allein sie reicht nicht hin und ist z.~B. für $A=5\pdot41$ erfüllt, ohne dass deshalb die Gleichung eine Auflösung zulässt. Man kann zwar mehrere Bedingungen auffinden, welche die Auflösbarkeit der Gleichung zur Folge haben, aber sie erschöpfen nicht alle Fälle, und es scheint eine sehr schwierige Aufgabe zu sein, das vollständige Merkmal anzugeben, woran sich alle Werthe von $A$ erkennen lassen, für welche die Gleichung möglich ist.

\DRule

\par\Needspace{6\baselineskip}%
\begin{center}
\S.~1.
\end{center}

Wir beginnen mit einer kurzen Darstellung der \textsc{Legendre}’schen Methode\DMark{**)}\PrintNote{L0243-2}{223}{\DMark{**)}\, \textit{Théorie des Nombres, première partie}, \S.~VII.}. Es bezeichne $A$ eine gegebene positive Zahl ohne quadratischen Factor, d.~h. deren Primfactoren alle von einander verschieden sind, und es seien $p$ und $q$ die kleinsten Werthe ($p=1$ und $q=0$ ausgenommen), welche der bekanntlich immer lösbaren Gleichung:
\begin{equation*}
\tag*{(1)} p^2-Aq^2=1
\end{equation*}
genügen. Bringt man dieselbe in die Form $(p+1)(p-1)=Aq^2$, und bemerkt man, dass $p+1$ und $p-1$ relative Primzahlen sind oder bloss den gemeinschaftlichen Factor 2 haben, je nachdem $p$ gerade oder ungerade ist, so sieht man gleich, dass die Gleichung (1) im ersten Falle die folgenden nach sich zieht:
\[p+1=Mr^2,\quad p-1=Ns^2,\quad A=MN,\quad q=rs,\]
und ebenso im zweiten:
\[p+1=2Mr^2,\quad p-1=2Ns^2,\quad A=MN,\quad q=2rs,\]
wo $M$, $N$ und mithin $r$, $s$ durch $p$ völlig bestimmt sind. Es sind nämlich $M$, $N$ im ersten Falle respective die grössten gemeinschaftlichen Theiler von $A$, $p+1$ und $A$, $p-1$, im andern dagegen von $A$, $\frac{p+1}{2}$ und $A$, $\frac{p-1}{2}$. Aus diesen Gleichungen folgt resp. für den ersten und zweiten Fall:
\begin{equation*}
\tag*{(2)} Mr^2-Ns^2=2,\quad Mr^2-Ns^2=1.
\end{equation*}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{244}{XIV}{224}\DHead{224}{\footnotesize EINIGE NEUE SÄTZE ÜBER UNBESTIMMTE GLEICHUNGEN.}}%
\Folio{L0244}{Volume I\enspace / \enspace XIV}{contents-a}{\PrintNumber{L0244}{224}}%
Hat man die Gleichung (1) nicht wirklich aufgelöst, und ist also $p$ nicht bekannt, so weiss man bloss, dass eine dieser Gleichungen stattfinden muss, und da unter dieser Voraussetzung $M$ und $N$ nicht einzeln gegeben sind, so enthält jede der Gleichungen (2) mehrere besondere Gleichungen, die man erhält, indem man successive für $M$ alle Factoren von $A$ (1 und $A$ mit eingeschlossen) nimmt und $N=\frac{A}{M}$ setzt. Das \textsc{Legendre}’sche Verfahren besteht nun darin, eine oder mehrere dieser Gleichungen als unmöglich nachzuweisen. Bleibt nach dieser Ausschliessung nur eine übrig, so ist die Lösbarkeit derselben dargethan; im anderen Falle ist nicht entschieden, welche unter den nicht ausgeschlossenen stattfindet\DMark{*)}\PrintNote{L0244-1}{224}{\DMark{*)}\, Es geht aus dem Gesagten bloss hervor, dass von sämmtlichen Gleichungen (2) (welche man durch alle möglichen Zerfällungen von $A$ in zwei Factoren $M$ und $N$ erhält) immer nur eine aus (1) folgt. Man könnte daher vermuthen, dass von allen diesen Gleichungen, wenn man von ihrem Ursprung aus (1) abstrahirt, d.~h. $r$ und $s$ in denselben als ganz unbestimmte Zahlen betrachtet, mehrere möglich werden können. In diesem Falle müssten diese möglichen Gleichungen nach Anwendung irgend einer Ausschliessungsmethode übrig bleiben, insofern nämlich dabei die Gleichungen ebenfalls an und für sich betrachtet würden. Allein es ist leicht, jede Ungewissheit zu heben, denn man kann beweisen (man sehe das Ende der Abhandlung), dass von den Gleichungen (2), wenn man auch $r$ und $s$ in denselben ganz unbestimmt lässt, ausser der immer darunter befindlichen $r^2-As^2=1$, die nun nicht mehr auszuschliessen ist, nur noch eine einzige möglich ist. Wenn daher das \textsc{Legendre}’sche Verfahren und die im Folgenden entwickelte Methode ausser dieser noch mehr als eine Gleichung übrig lassen, so liegt die dadurch entstehende Unbestimmtheit nicht in der Natur der Sache, und es sind neue Kriterien erforderlich, um unter diesen Gleichungen diejenige zu erkennen, welche allein eine Auflösung zulässt.}. Es lässt sich immer allgemein, d.~h. für jedes $A$, eine Gleichung angeben, welche ausgeschlossen werden muss, diejenige nämlich, welche die zweite Gleichung (2) für den Fall darstellt, wo man $M=1$ setzt; denn, da diese der Form nach mit (1) zusammenfällt, und da $r$ und $s$ offenbar resp. kleiner als $p$ und $q$ sind, so würde aus derselben gegen die gemachte Voraussetzung folgen, dass man nicht von der in den kleinsten Zahlen ausgedrückten Auflösung der Gleichung (1) ausgegangen ist.

\par\Needspace{6\baselineskip}%
\begin{center}
\S.~2.
\end{center}

Es sei nun, um das eben angedeutete Verfahren anzuwenden, $A$ zunächst eine ungerade Primzahl. Die Gleichungen (2) reduciren sich alsdann auf die folgenden:
\[r^2-As^2=2,\quad Ar^2-s^2=2,\quad Ar^2-s^2=1.\]

Hat $A$ die Form $4n+1$, so sind die beiden ersten unmöglich, da in%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{245}{XIV}{225}\DHead{225}{\footnotesize EINIGE NEUE SÄTZE ÜBER UNBESTIMMTE GLEICHUNGEN.}\DSig{G. Lejeune Dirichlet’s Werke.}{29}}%
\Folio{L0245}{Volume I\enspace / \enspace XIV}{contents-a}{\PrintNumber{L0245}{225}}%
beiden die erste Seite offenbar nicht gerade sein kann, ohne durch 4 theilbar zu werden. Die dritte bleibt also allein übrig, und man erhält den Satz:

„Für jede Primzahl $A$ der Form $4n+1$ ist die Gleichung $t^2-Au^2=-1$ möglich.“

Ist $A$ von der Form $4n+3$, welche in die beiden Unterabtheilungen $8n+3$, $8n+7$ zerfällt, so ist die dritte nicht zulässig, da nach derselben $A$ ein Theiler von $s^2+1$ sein müsste, welche Eigenschaft keiner Primzahl dieser Form zukommt. Zugleich ist klar, dass, da in den beiden ersten $r$ und $s$ ungerade vorausgesetzt werden müssen und jedes ungerade Quadrat in der Form $8n+1$ enthalten ist, die ersten Seiten derselben resp.\ die Formen $8n+6$, $8n+2$ oder die Formen $8n+2$, $8n+6$ annehmen werden, je nachdem $A$ in der Form $8n+3$ oder in der Form $8n+7$ enthalten ist. Vergleicht man diese Formen mit dem Werthe der zweiten Seite, so ergiebt sich der Satz:

„Für jede Primzahl $A$ der Form $8n+7$ ist die Gleichung $t^2-Au^2=2$, für jede Primzahl $A$ der Form $8n+3$ hingegen die Gleichung $t^2-Au^2=-2$ möglich.“

Man sieht also, dass man nie ungewiss ist, welche Gleichung stattfindet, wenn $A$ eine Primzahl ist. Anders stellt sich die Sache, wenn $A$ mehrere einfache Factoren enthält. Setzt man $A=2a$, wo $a$ irgend eine ungerade Primzahl bezeichnet, so ist $p$ ungerade, und man erhält aus der zweiten Gleichung (2) die folgenden:
\[2r^2-as^2=1.\quad ar^2-2s^2=1,\quad 2ar^2-s^2=1.\]

Hat $a$ die Form $4n+3$, so ist wieder die letzte auszuschliessen, weil $a$ kein Theiler von $s^2+1$ sein kann. Ist $a=8n+3$, so ist auch die erste nicht möglich, da die erste Seite, wenn sie ungerade sein soll, nur eine der Formen $8n+5$, $8n+7$ annehmen kann. Ganz ähnlicherweise ist für $a=8n+7$ die zweite auszuschliessen. Es folgt also der Satz:

„Die Gleichung $2t^2-au^2=1$ gilt für jede Primzahl $a$ der Form $8n+7$, die Gleichung $2t^2-au^2=-1$ hingegen für jede Primzahl $a$ der Form $8n+3$.“

Untersucht man jetzt den Fall, wo $a=4n+1$, so kann die dritte nicht mehr ausgeschlossen werden. Hat $a$ die speciellere Form $8n+5$, so sind die beiden ersten nicht möglich, denn in jeder derselben kann die erste Seite, wenn sie ungerade bleiben soll, nur eine der Formen $8n+3$, $8n+5$ annehmen. Wir haben also den Satz:%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{246}{XIV}{226}\DHead{226}{\footnotesize EINIGE NEUE SÄTZE ÜBER UNBESTIMMTE GLEICHUNGEN.}}%
\Folio{L0246}{Volume I\enspace / \enspace XIV}{contents-a}{\PrintNumber{L0246}{226}}%
„Ist $a$ eine Primzahl der Form $8n+5$, so findet die Gleichung $t^2-2au^2=-1$ immer statt.“

Für den Fall hingegen, wo man $a$ die Form $8n+1$ beilegt, ergiebt diese Ausschliessungsmethode gar kein Resultat, und es bleibt völlig unentschieden, welche der drei Gleichungen stattfinden muss. Auf diesen Fall wollen wir nun die Methode anwenden, welche den eigentlichen Gegenstand dieser Abhandlung ausmacht. Wir werden zeigen, dass, sobald $a$ gewisse Bedingungen erfüllt, die beiden ersten der zu untersuchenden Gleichungen, welche wir zu leichterer Uebersicht in der Doppelgleichung:
\[2t^2-au^2=\pm1\]
vereinigen, nicht stattfinden können. Wir nehmen zunächst das obere Zeichen und haben also die Gleichung:
\begin{equation*}2t^2-au^2=1\tag*{(3)}\end{equation*}
zu untersuchen. Zerlegt man $u$, welches offenbar ungerade ist, in seine einfachen Factoren $h$, $h'$, $h''$, $\Ddots{3}$, so dass $u=hh'h''\Ddots{3}$, so ergiebt diese Gleichung auf der Stelle, wenn man sich des von \textsc{Legendre} eingeführten Zeichens bedient:
\[\Dleg{2}{h}=1,\quad\Dleg{2}{h'}=1,\quad\Dleg{2}{h''}=1,\quad\Ddots{4}\]
Jede der Primzahlen $h$, $h'$, $h''$, ist also nach bekannten Sätzen in einer der Formen $8n+1$, $8n-1$ enthalten, und dasselbe gilt also auch von ihrem Product $u$.

Aus der für $u$ gefundenen Form $8n\pm1$ folgt für $u^2$ die Form $16n+1$, und da $t$ offenbar ungerade, $2t^2$ mithin in der Form $16n+2$ enthalten ist, so ergiebt sich gleich, dass die erste Seite von (3) entweder die Form $16n+1$ oder $16n+9$ hat, je nachdem $a=16n+1$ oder $=16n+9$. Im letzten Falle ist daher die Gleichung (3) nicht möglich.

Nehmen wir jetzt das untere Zeichen, so haben wir folgende Gleichung zu betrachten:
\begin{equation*}2t^2-au^2=-1,\tag*{(4)}\end{equation*}
in der $t$ gerade angenommen werden muss. Setzt man $t=2^rgg'g''\Ddots{3}$, wo $g$, $g'$, $g''$, $\Ddots{3}$ ungerade Primzahlen bezeichnen, so folgt aus (4):
\[\Dleg{a}{g}=1,\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{247}{XIV}{227}\DHead{227}{\footnotesize EINIGE NEUE SÄTZE ÜBER UNBESTIMMTE GLEICHUNGEN.}\DSig{}{29\textsuperscript{*}}}%
\Folio{L0247}{Volume I\enspace / \enspace XIV}{contents-a}{\PrintNumber{L0247}{227}}%
\noindent und hieraus vermöge des Reciprocitätsgesetzes, da $a=4n+1$:
\[\Dleg{g}{a}=1,\]
und ebenso:
\[\Dleg{g'}{a}=1,\quad\Dleg{g''}{a}=1,\quad\Ddots{4}\]
Zugleich ist, da $a$ die Form $8n+1$ hat, $\Dleg{2^r}{a}=1$. Man erhält also durch Multiplication:
\[\Dleg{t}{a}=1.\]

Aus (4) ergiebt sich, wenn man zur Potenz $\frac{a-1}{4}$ erhebt und berücksichtigt, dass $a$ von der Form $8n+1$ ist, $2^{\frac{a-1}{4}}t^{\frac{a-1}{2}}\equiv1\Dmod{a}$, oder durch Vergleichung mit dem oben gefundenen Resultate:
\[2^{\frac{a-1}{4}}\equiv1\Dmod{a}.\]
Ist daher $2^{\frac{a-1}{4}}\equiv-1\Dmod{a}$, so kann die Gleichung (4) nicht stattfinden.

Sind die beiden Bedingungen, welche respective die Unmöglichkeit von (3) und (4) nach sich ziehen, vereinigt, so bleibt bloss die erste Gleichung übrig, und wir erhalten so den folgenden Satz:

„Ist $a$ eine Primzahl der Form $16n+9$, und ist zugleich $2^{\frac{a-1}{4}}\equiv-1\Dmod{a}$, so ist die Gleichung $t^2-2au^2=-1$ stets auflösbar.“

Die Entscheidung des Zeichens in $2^{\frac{a-1}{4}}\equiv\pm1\Dmod{a}$ kann nach einem bekannten Satz durch Zerlegung von $a$ in zwei Quadrate geschehen. Setzt man $a=\varphi^2+\psi^2$ (wo $\psi$ gerade angenommen wird), so findet das obere oder untere Zeichen statt, je nachdem $\psi$ die Form $8n$ oder die Form $8n+4$ hat.

Es sei z.\,B.:
\[a=761=16\pdot47+9=\overline{19}^2+\overline{20}^2.\]
Die Gleichung $t^2-1522u^2=-1$ ist also möglich.

Die beiden Bedingungen sind jedoch nicht nothwendig zur Möglichkeit der Gleichung $t^2-2au^2=-1$, und diese kann eine Auflösung zulassen, ohne dass auch nur eine derselben erfüllt ist. Es ist z.\,B. $15^2-2\pdot113\pdot1^2=-1$, und doch ist $113$ von der Form $16n+1$ und zugleich $2^{\frac{113-1}{4}}\equiv1\Dmod{113}$. Für die Primzahlen $8n+1$, die nicht beiden Bedingungen zugleich genügen,%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{248}{XIV}{228}\DHead{228}{\footnotesize EINIGE NEUE SÄTZE ÜBER UNBESTIMMTE GLEICHUNGEN.}}%
\Folio{L0248}{Volume I\enspace / \enspace XIV}{contents-a}{\PrintNumber{L0248}{228}}%
sind also neue Kriterien erforderlich, zu deren Entdeckung das hier gebrauchte Verfahren nicht geeignet scheint.

\par\Needspace{6\baselineskip}%
\begin{center}\S. 3.\end{center}

Wir behandeln jetzt den Fall, wo $A$ das Product von zwei ungeraden Primzahlen $a$, $b$ ist, die entweder beide die Form $4n+1$ oder beide die Form $4n+3$ haben; die Gleichungen werden für diesen Fall:
\[
\begin{array}{l@{\quad}l@{\quad}l@{\quad}l}
r^2-abs^2=2, & ar^2-bs^2=2, & br^2-as^2=2, & abr^2-s^2=2,\\
 & ar^2-bs^2=1, & br^2-as^2=1, & abr^2-s^2=1.
\end{array}
\]

Die vier ersten sind nicht zulässig, da nach den gemachten Voraussetzungen in jeder derselben die erste Seite, wenn sie gerade sein soll, durch 4 theilbar wird. Sind $a$ und $b$ beide $4n+3$, so ist auch $abr^2-s^2=1$ auszuschliessen, und es entscheidet sich gleich, welche der beiden anderen stattfindet, denn die Existenz der ersten erfordert die Bedingung $\Dleg{a}{b}=1$, und ebenso die der zweiten $\Dleg{-a}{b}=1$, oder was dasselbe ist, $\Dleg{a}{b}=-1$.

Es gilt also folgender Satz:

„Sind $a$ und $b$ zwei Primzahlen $4n+3$, so ist die Gleichung $at^2-bu^2=\pm1$ immer möglich, wo das Zeichen mit dem des Ausdrucks $\Dleg{a}{b}=\pm1$ übereinstimmt.“

Haben $a$ und $b$ die Form $4n+1$, so ist die letzte Gleichung nicht mehr auszuschliessen. Soll die erste stattfinden, so müssen die Bedingungen $\Dleg{a}{b}=1$ und $\Dleg{-b}{a}=\Dleg{b}{a}=1$ erfüllt sein. Nach dem Reciprocitätsgesetz reduciren sich dieselben auf eine von beiden, da immer für Primzahlen der genannten Form $\Dleg{a}{b}=\Dleg{b}{a}$ ist. Dieselbe Bedingung $\Dleg{a}{b}=\Dleg{b}{a}=1$ ist zur Möglichkeit der zweiten Gleichung erforderlich. Es folgt also hieraus der Satz:

„Sind $a$ und $b$ zwei Primzahlen $4n+1$ und hat man zugleich $\Dleg{a}{b}=-1$, so ist die Gleichung $t^2-abu^2=-1$ immer möglich.“

Ist hingegen $\Dleg{a}{b}=\Dleg{b}{a}=1$, so bleibt es auf diese Weise unentschieden, welche der drei übrig bleibenden Gleichungen eine Auflösung zulässt. Um für%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{249}{XIV}{229}\DHead{229}{\footnotesize EINIGE NEUE SÄTZE ÜBER UNBESTIMMTE GLEICHUNGEN.}}%
\Folio{L0249}{Volume I\enspace / \enspace XIV}{contents-a}{\PrintNumber{L0249}{229}}%
diesen Fall Kriterien zu finden, wenden wir das vorher gebrauchte Verfahren auf die beiden ersten dieser Gleichungen an, und ziehen dieselben zu grösserer Gleichförmigkeit der Bezeichnung in die folgende zusammen:
\[at^2-bu^2=\pm1.\]

Gilt zunächst das obere Zeichen, haben wir also die Gleichung:
\begin{equation*}
\tag*{(5)}
at^2-bu^2=1
\end{equation*}
zu untersuchen, so müssen $t$ und $u$ respective ungerade und gerade angenommen werden. Man setze $u=2^\nu hh'h''\Ddots{3}$, wo $h$, $h'$, $h''$, \Ddots{3} ungerade Primzahlen bezeichnen. Aus (5) folgt leicht:
\[\Dleg{a}{h}=1,\]
und hieraus mit Hülfe des Reciprocitätsgesetzes:
\[\Dleg{h}{a}=1.\]
Multiplicirt man diese Gleichung und die ähnlichen für $h'$, $h''$, \Ddots{3}, so kommt:
\[\Dleg{hh'h''\Ddots{3}}{a}=1.\]
Die Zahl $a$ hat eine der beiden Formen $8n+1$, $8n+5$. Im ersten Falle ist $\Dleg{2}{a}=1$ und also auch $\Dleg{2^\nu}{a}=1$. Für $a=8n+5$ hat $at^2$ dieselbe Form (da $t^2=8n+1$), und man sieht leicht aus (5), dass $u$ nicht durch 4 theilbar ist. Man hat also $\Dleg{2^\nu}{a}=\Dleg{2}{a}=-1$. Beide Resultate sind in der Formel:
\[\Dleg{2^\nu}{a}=(-1)^{\frac{a-1}{4}}\]
enthalten, und man erhält durch Multiplication mit der oben gefundenen:
\begin{equation*}
\tag*{(6)}
\Dleg{u}{a}=(-1)^{\frac{a-1}{4}}.
\end{equation*}

Andrerseits folgt aus (5), wenn man zur Potenz $\frac{a-1}{4}$ erhebt:
\[b^{\frac{a-1}{4}}u^{\frac{a-1}{2}}\equiv(-1)^{\frac{a-1}{4}}\Dmod{a},\]
oder, wenn man hiermit das eben erhaltene Resultat (6) vergleicht:
\[b^{\frac{a-1}{4}}\equiv1\Dmod{a}.\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{250}{XIV}{230}\DHead{230}{\footnotesize EINIGE NEUE SÄTZE ÜBER UNBESTIMMTE GLEICHUNGEN.}}%
\Folio{L0250}{Volume I\enspace / \enspace XIV}{contents-a}{\PrintNumber{L0250}{230}}%
Diese Bedingung muss also erfüllt sein, wenn die Gleichung (5) möglich sein soll. Hat man daher $b^{\frac{a-1}{4}}\equiv-1\Dmod{a}$, so ist diese Gleichung auszuschliessen. Ebenso findet man (ohne alle neue Rechnung durch blosse Vertauschung von $a$ und $b$), dass die Gleichung $at^2-bu^2=-1$ unmöglich ist, wenn $a^{\frac{b-1}{4}}\equiv-1\Dmod{b}$. Man erhält also, wenn man beide Bedingungen als gleichzeitig stattfindend voraussetzt, folgenden Satz\DMark{*)}\PrintNote{L0250-1}{230}{\DMark{*)}\, Zur Abkürzung bediene ich mich hier und im Folgenden eines dem \textsc{Legendre}’schen ganz ähnlichen Zeichens. Es sei $c$ irgend eine Primzahl $4n+1$ und $k$ eine nicht durch $c$ theilbare Zahl, für welche $\Dleg{k}{c}=1$, d. h. $k^{\frac{c-1}{2}}\equiv1\Dmod{c}$, so ist entweder $k^{\frac{c-1}{4}}\equiv+1$ oder $k^{\frac{c-1}{4}}\equiv-1\Dmod{c}$. Diesen Rest $+1$ oder $-1$ werde ich durch $\Dleg{k}{c}_4$ bezeichnen.}:

\begin{quote}
„Sind $a$ und $b$ zwei Primzahlen $4n+1$, für welche $\Dleg{a}{b}=1$, und zugleich $\Dleg{a}{b}_4=-1$, $\Dleg{b}{a}_4=-1$, so ist die Gleichung $t^2-abu^2=-1$ immer auflösbar.“
\end{quote}

Setzt man z. B. $a=5$, $b=89$, so sind alle Bedingungen erfüllt. Die Gleichung $t^2-5\pdot89u^2=-1$ lässt also eine Auflösung zu, und man findet in der That für die kleinsten Werthe von $t$ und $u$:
\[t=4662,\quad u=221.\]

Es gilt übrigens hier wieder die schon früher gemachte Bemerkung, dass die Gleichung sehr wohl möglich sein kann, wenngleich von den Bedingungen $\Dleg{a}{b}_4=-1$ und $\Dleg{b}{a}_4=-1$ keine oder nur eine erfüllt ist.

Es ist z. B. für $a=5$, $b=521$, $\Dleg{a}{b}_4=1$ und $\Dleg{b}{a}_4=1$, und doch ist die Gleichung $t^2-5\pdot521u^2=-1$ auflösbar, denn man findet $t=66402$, $u=1301$. Ein zweites Beispiel liefert die Gleichung:
\[1040^2-617\pdot1753\pdot1^2=-1,\quad\Dleg{1753}{617}_4=1.\]

\par\Needspace{6\baselineskip}%
\begin{center}
\S.\ 4.
\end{center}

Wir überlassen dem Leser die Entwicklung des Falles, wo $A=ab$, und von den Zahlen $a$ und $b$ die eine die Form $4n+1$, die andere die Form $4n+3$ hat, so wie des Falles, wo $A=2ab$, und $a$, $b$ ungerade Primzahlen bezeichnen, und wählen als letztes Beispiel der Anwendung unserer Methode den Fall, wenn%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{251}{XIV}{231}\DHead{231}{\footnotesize EINIGE NEUE SÄTZE ÜBER UNBESTIMMTE GLEICHUNGEN.}}%
\Folio{L0251}{Volume I\enspace / \enspace XIV}{contents-a}{\PrintNumber{L0251}{231}}%
$A$ das Product von drei Primzahlen $a$, $b$, $c$ ist, die alle drei in der Form $4n+1$ enthalten sind. Von den Gleichungen (2) sind alsdann diejenigen, deren zweite Seite 2 ist, auszuschliessen, da in denselben die erste Seite, wenn sie gerade sein soll, offenbar den Factor 4 enthält, und die übrigen lassen sich wie folgt schreiben:
\begin{equation*}
\tag*{(7)}
\left\{\begin{aligned}
at^2-bcu^2&=\pm1, & bt^2-acu^2&=\pm1,\\
ct^2-abu^2&=\pm1, & t^2-abcu^2&=-1.
\end{aligned}\right.
\end{equation*}
Hat von den drei Ausdrücken:
\[\Dleg{a}{b}=\Dleg{b}{a},\quad\Dleg{a}{c}=\Dleg{c}{a},\quad\Dleg{b}{c}=\Dleg{c}{b},\]
keiner oder nur einer den Werth $+1$, so sind alle drei Doppelgleichungen unmöglich. Aus $\Dleg{a}{b}=\Dleg{b}{a}=-1$ z. B. folgt die Unmöglichkeit der ersten und zweiten, ebenso aus $\Dleg{a}{c}=\Dleg{c}{a}=-1$ die der dritten.

\begin{quote}
„Sind $a$, $b$, $c$ Primzahlen der Form $4n+1$, und ist zugleich von den Resten $\Dleg{a}{b}$, $\Dleg{b}{c}$, $\Dleg{c}{a}$, keiner oder nur einer $+1$, so ist die Gleichung $t^2-abcu^2=-1$ immer möglich.“
\end{quote}

Für die beiden anderen Fälle, wo die Reste $\Dleg{a}{b}$, $\Dleg{b}{c}$, $\Dleg{c}{a}$ sämmtlich oder zwei derselben den Werth $+1$ haben, ist also eine neue Untersuchung nöthig. Wir beginnen mit dem zweiten, d. h. wir gehen von folgenden Voraussetzungen aus:
\[\Dleg{a}{b}=1,\quad\Dleg{b}{c}=-1,\quad\Dleg{c}{a}=1.\]
Die zweite und dritte Doppelgleichung kann dann offenbar nicht stattfinden, und es bleibt bloss die erste zu untersuchen. Nimmt man zunächst das obere Zeichen, so dass:
\begin{equation*}
\tag*{(8)}
at^2-bcu^2=1
\end{equation*}
ist, so müssen $t$ und $u$ respective ungerade und gerade angenommen werden.

Setzt man $u=2^\nu hh'h''\Ddots{3}$, wo wieder $h$, $h'$, $h''$, \Ddots{3} ungerade Primzahlen bezeichnen, so folgt aus (8):
\[\Dleg{a}{h}=1\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{252}{XIV}{232}\DHead{232}{\footnotesize EINIGE NEUE SÄTZE ÜBER UNBESTIMMTE GLEICHUNGEN.}}%
\Folio{L0252}{Volume I\enspace / \enspace XIV}{contents-a}{\PrintNumber{L0252}{232}}%
\noindent und mit Hülfe des Reciprocitätsgesetzes:
\[\Dleg{h}{a}=1.\]
Multiplicirt man diese Gleichung in die ähnlichen für $h'$, $h''$, \Ddots{3}, so kommt:
\[\Dleg{hh'h''\Ddots{3}}{a}=1.\]
Hat die Primzahl $a$ die Form $8n+1$, so ist $\Dleg{2}{a}=1$ und also auch $\Dleg{2^\nu}{a}=1$; ist hingegen $a=8n+5$, so hat man $\Dleg{2}{a}=-1$. In diesem Falle erhellt aus (8), dass $u$ nicht durch 4 theilbar sein kann. Es ist also $\boldsymbol{\nu}=1$, d. h. $\Dleg{2^\nu}{a}=\Dleg{2}{a}=-1$. Beide Fälle vereinigt der Ausdruck:
\[\Dleg{2^\nu}{a}=(-1)^{\frac{a-1}{4}},\]
und man erhält, wenn man denselben in das vorhergehende Resultat multiplicirt:
\[\Dleg{u}{a}=(-1)^{\frac{a-1}{4}}.\]

Aus (8) folgt durch Erhebung zur Potenz $\frac{a-1}{4}$:
\[\Dleg{bc}{a}_4\Dleg{u}{a}=(-1)^{\frac{a-1}{4}}\]
und folglich:
\[\Dleg{bc}{a}_4=1.\]

Diese Bedingung muss also nothwendig erfüllt sein, wenn die Gleichung (8) möglich sein soll, und diese Gleichung ist auszuschliessen, sobald $\Dleg{bc}{a}_4=-1$, oder was dasselbe ist, $\Dleg{b}{a}_4=-\Dleg{c}{a}_4$.

Lässt man jetzt das andere Zeichen gelten, so ist die zu untersuchende Gleichung:
\begin{equation*}
\tag*{(9)}
at^2-bcu^2=-1,
\end{equation*}
wo $t$ und $u$ respective gerade und ungerade anzunehmen sind. Man setze:
\[t=2^\mu gg'g''\Ddots{3},\]
so erhält man gleich:
\[\Dleg{bc}{g}=\Dleg{b}{g}\Dleg{c}{g}=1\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{253}{XIV}{233}\DHead{233}{\footnotesize EINIGE NEUE SÄTZE ÜBER UNBESTIMMTE GLEICHUNGEN.}\DSig{G. Lejeune Dirichlet’s Werke.}{30}}%
\Folio{L0253}{Volume I\enspace / \enspace XIV}{contents-a}{\PrintNumber{L0253}{233}}%
\noindent und nach dem Reciprocitätsgesetz:
\[\Dleg{g}{b}\Dleg{g}{c}=1.\]
Diese Gleichung, mit den ähnlichen für $g'$, $g''$, \Ddots{3} multiplicirt, führt zu dem Resultate:
\[\Dleg{gg'g''\Ddots{3}}{b}\Dleg{gg'g''\Ddots{3}}{c}=1.\]

Haben die Zahlen $b$ und $c$ beide die Form $8n+1$ oder beide die Form $8n+5$, so ist $\Dleg{2}{b}\Dleg{2}{c}=1$, und also auch $\Dleg{2^\mu}{b}\Dleg{2^\mu}{c}=1$. Ist aber eine derselben von der Form $8n+1$, während die andere von der Form $8n+5$ ist, so hat man $\Dleg{2}{b}\Dleg{2}{c}=-1$. Zugleich ist aus (9) klar, dass alsdann $\mu=1$ ist. Man hat also für diesen Fall $\Dleg{2^\mu}{b}\Dleg{2^\mu}{c}=-1$. Multiplicirt man die Formel:
\[\Dleg{2^\mu}{b}\Dleg{2^\mu}{c}=(-1)^{\frac{b+c-2}{4}},\]
welche beide Resultate vereinigt, in die vorher gefundene, so findet man:
\[\Dleg{t}{b}\Dleg{t}{c}=(-1)^{\frac{b+c-2}{4}}.\]

Auf der andern Seite folgt leicht aus (9), wenn man zur Potenz $\frac{b-1}{4}$ und $\frac{c-1}{4}$ erhebt:
\[\Dleg{a}{b}_4\Dleg{t}{b}=(-1)^{\frac{b-1}{4}},\qquad\Dleg{a}{c}_4\Dleg{t}{c}=(-1)^{\frac{c-1}{4}}.\]

Vergleicht man das Product dieser Ausdrücke mit dem vorher erhaltenen, so gelangt man zu der für die Möglichkeit der Gleichung (9) nothwendigen Bedingung:
\[\Dleg{a}{b}_4\Dleg{a}{c}_4=1.\]

Man weiss also, dass die Gleichung (9) nicht zulässig ist, sobald $\Dleg{a}{b}_4\Dleg{a}{c}_4=-1$. Combinirt man diese Resultate, so erhält man den Satz:

\hspace*{\parindent}„Sind $a$, $b$, $c$ Primzahlen $4n+1$ von solcher Beschaffenheit, dass:
\[\Dleg{b}{a}=\Dleg{c}{a}=1,\quad\Dleg{b}{c}=-1,\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{254}{XIV}{234}\DHead{234}{\footnotesize EINIGE NEUE SÄTZE ÜBER UNBESTIMMTE GLEICHUNGEN.}}%
\Folio{L0254}{Volume I\enspace / \enspace XIV}{contents-a}{\PrintNumber{L0254}{234}}%
\noindent\hspace*{\parindent}und zugleich:
\[\Dleg{bc}{a}_4=-1\quad\text{und}\quad\Dleg{a}{b}_4\Dleg{a}{c}_4=-1,\]
\hspace*{\parindent}so ist die Gleichung $t^2-abcu^2=-1$ auflösbar.“

Sämmtliche Bedingungen sind erfüllt, wenn man $a=5$, $b=41$, $c=109$ annimmt, denn man hat:
\begin{gather*}
\Dleg{41}{5}=1,\quad\Dleg{109}{5}=1,\quad\Dleg{109}{41}=-1,\\
\Dleg{41}{5}_4=1,\quad\Dleg{109}{5}_4=-1,\quad\Dleg{5}{41}_4=-1,\quad\Dleg{5}{109}_4=1.
\end{gather*}
Die Gleichung $t^2-5\pdot41\pdot109u^2=-1$ ist also auflösbar. Dasselbe gilt von der Gleichung $t^2-5\pdot29\pdot101u^2=-1$.

Der andere Fall, wo nämlich die Reste $\Dleg{a}{b}$, $\Dleg{b}{c}$, $\Dleg{c}{a}$ alle drei $+1$ sind, ist einer ähnlichen Behandlung fähig. Die beiden alsdann hinzutretenden Doppelgleichungen aus (7) sind von derselben Form wie die eben untersuchte, und man erhält, wenn man die vorher gefundenen Resultate durch blosse Vertauschung von $a$, $b$, $c$ auf dieselben überträgt, einen Satz, der sich, wie folgt, aussprechen lässt:

\hspace*{\parindent}„Sind $a$, $b$, $c$ Primzahlen $4n+1$, welche die Bedingungen:
\begin{gather*}
\Dleg{a}{b}=\Dleg{b}{c}=\Dleg{c}{a}=1,\\
\Dleg{bc}{a}_4=\Dleg{ac}{b}_4=\Dleg{ab}{c}_4=\Dleg{a}{b}_4\Dleg{a}{c}_4=\Dleg{b}{a}_4\Dleg{b}{c}_4=\Dleg{c}{a}_4\Dleg{c}{b}_4=-1
\end{gather*}
\hspace*{\parindent}erfüllen, so ist die Gleichung $t^2-abcu^2=-1$ immer möglich.“

\noindent So ist z.~B. die Gleichung $t^2-5\pdot41\pdot409u^2=-1$ auflösbar, denn man hat:
\[\Dleg{41}{5}=\Dleg{409}{5}=\Dleg{409}{41}=1,\]
und:
\begin{gather*}
\Dleg{41}{5}_4=1,\quad\Dleg{409}{5}_4=-1,\quad\Dleg{409}{41}_4=1,\\
\Dleg{5}{41}_4=-1,\quad\Dleg{5}{409}_4=1,\quad\Dleg{41}{409}_4=-1.
\end{gather*}

\par\Needspace{6\baselineskip}%
\begin{center}
\S.~5.
\end{center}

Es bleibt uns die oben in der Note zu \S.~1 ausgesprochene Behauptung zu rechtfertigen. Zu diesem Zwecke bemerke man, dass die Anwendung des in dem genannten Paragraphen gebrauchten Verfahrens nicht auf die in den%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{255}{XIV}{235}\DHead{235}{\footnotesize EINIGE NEUE SÄTZE ÜBER UNBESTIMMTE GLEICHUNGEN.}\DSig{}{30\textsuperscript{*}}}%
\Folio{L0255}{Volume I\enspace / \enspace XIV}{contents-a}{\PrintNumber{L0255}{235}}%
kleinsten Zahlen ausgedrückte Auflösung der Gleichung (1) beschränkt ist, sondern dass man ebenso gut von irgend einer anderen Auflösung ausgehen kann. Es seien $P$, $Q$ irgend zwei Werthe, die der Gleichung genügen, so dass also:
\begin{equation*}
P^2-AQ^2=1, \tag*{(10)}
\end{equation*}
während man $p$, $q$ wie früher zur Bezeichnung der kleinsten Werthe beibehält, so folgt ganz auf dieselbe Weise aus (10) eine der Gleichungen:
\begin{align*}
M'R^2-N'S^2&=2, \tag*{(11)}\\
M'R^2-N'S^2&=1, \tag*{(12)}
\end{align*}
wo $M'$, $N'$ mit Accenten versehen sind, um sie von $M$, $N$ in (2) zu unterscheiden. Es ist immer $M'N'=A$, und die erste oder zweite Gleichung gilt, je nachdem $P$ gerade oder ungerade ist. Die Zahlen $M'$, $N'$ sind im ersten Falle die grössten gemeinschaftlichen Theiler von $P+1$, $A$ und $P-1$, $A$, im andern von $\frac{P+1}{2}$, $A$ und $\frac{P-1}{2}$, $A$. Umgekehrt führt jede Auflösung einer der Gleichungen (11) und (12) zu einer Auflösung von (10); denn findet (11) statt, so darf man nur $P=M'R^2-1$ und $Q=RS$ setzen. Findet hingegen (12) statt, so setze man $P=2M'R^2-1$, und $Q=2RS$.

Es geht hieraus hervor, dass man alle Auflösungen sowohl der Gleichungen von der Form (11) als derjenigen von der Form (12) erhalten wird, wenn man nach einander alle Werthe $P$, $Q$ betrachtet, die (10) genügen. Will man, ohne alle diese Auflösungen darzustellen, bloss entscheiden, welche der in (11) und (12) enthaltenen Gleichungen auflösbar sind, so hat man nur zu untersuchen, ob $P$ gerade oder ungerade ist, und $M'$ zu bestimmen. Je nachdem $P$ gerade oder ungerade ist, gehört die entsprechende Gleichung zu (11) oder (12), und der grösste gemeinschaftliche Divisor von $A$ und $P+1$ im ersten Falle und der von $A$ und $\frac{P+1}{2}$ im zweiten giebt den Werth von $M'$. Um nun sämmtliche Auflösungen von (10) auf einmal zu umfassen, erinnere man sich, dass alle Werthe von $P$ durch die Gleichung:
\[P=\frac{(p+q\sqrt{A})^n+(p-q\sqrt{A})^n}{2}\]
gegeben werden, in der $n$ irgend eine ganze Zahl bezeichnet.

Entwickelt man, so erhalten alle Glieder mit Ausnahme des ersten, $p^n$, den Factor $A$; man hat also:
\begin{equation*}
P\equiv p^n\Dmod{A}. \tag*{(13)}
\end{equation*}

Denkt man sich zunächst $n$ ungerade, so wird, wie leicht zu sehen, $P$%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{256}{XIV}{236}\DHead{236}{\footnotesize EINIGE NEUE SÄTZE ÜBER UNBESTIMMTE GLEICHUNGEN.}}%
\Folio{L0256}{Volume I\enspace / \enspace XIV}{contents-a}{\PrintNumber{L0256}{236}}%
gerade oder ungerade sein, je nachdem $p$ gerade oder ungerade ist. Für ein gerades $p$ folgt aus \S.~1:
\[p\equiv-1\Dmod{M},\qquad p\equiv1\Dmod{N}\]
und also:
\[p^n\equiv-1\Dmod{M},\qquad p^n\equiv1\Dmod{N},\]
oder wenn man die Congruenz (13) und die Gleichung $A=MN$ berücksichtigt:
\[P\equiv-1\Dmod{M},\qquad P\equiv1\Dmod{N},\]
d.~h. $P+1$ ist ein Vielfaches von $M$, und $P-1$ ein Vielfaches von $N$. Es muss also, da $P+1$ und $P-1$ relative Primzahlen sind und ihr Product durch $M'N'=MN$ theilbar ist, $M'=M$ und $N'=N$ sein. Die aus (10) folgende Gleichung ist also für diesen Fall $MR^2-NS^2=2$, d.~h. sie hat dieselben Coefficienten $M$, $-N$, $2$, wie die aus (1) abgeleitete.

Ist $p$ ungerade, so hat man nach \S.~1:
\[p\equiv1\Dmod{2M},\qquad p\equiv1\Dmod{2N}\]
und folglich:
\[p^n\equiv-1\Dmod{2M},\qquad p^n\equiv1\Dmod{2N},\]
woraus sich mit Berücksichtigung der Congruenz (13) ergiebt, dass $\frac{P+1}{2}$ ein Vielfaches von $M$ und $\frac{P-1}{2}$ ein Vielfaches von $N$ ist. Man schliesst dann wie vorher $M'=M$, $N'=N$, so dass die aus (10) abgeleitete Gleichung $MR^2-NS^2=1$ dieselbe Form hat, wie die aus (1) folgende. Man sieht also, dass, wenn man von irgend einer Auflösung von (10) ausgeht, die einem ungeraden $n$ entspricht, die sich ergebende Gleichung (11) oder (12) der Form nach mit der aus (1) abgeleiteten in (2) zusammenfällt. Es bliebe nun noch übrig, die einem geraden $n$ entsprechenden Auflösungen von (10) zu betrachten. Allein, ohne uns bei diesem Falle aufzuhalten, bemerken wir nur, dass sich durch ähnliche Betrachtungen oder noch directer aus dem allgemeinen Ausdruck für $P$ leicht zeigen lässt, dass man alsdann als abgeleitete Gleichung die folgende $R^2-AS^2=1$ erhält, welche dieselbe Form wie (10) hat. Es ist somit bewiesen, dass in dem System von Gleichungen (2), wenn man darin $M$ und $N$ der Bedingung $A=MN$ unterwirft und unter $r$ und $s$ unbestimmte ganze Zahlen versteht, ausser der immer darin vorkommenden, $r^2-As^2=1$, nur noch eine einzige eine Auflösung zulässt.

\DRule%
\par\endgroup%
\Needspace{.49\textheight}\bigskip%
\DMarkPage{L0257}{XV. Summation by definite integrals}%
\begingroup%
\PrintInfo{\DPage{257}{XV}{237}\DHead{}{}}%
\PrintInfo{\DPage{258}{XV}{238}\DHead{}{}}%
\Folio{L0257}{Volume I\enspace / \enspace XV}{contents-a}{\PrintNumber{L0257}{237}--\PrintNumber{L0258}{238}}%
\begin{center}
{\Large ÜBER EINE NEUE ANWENDUNG\\
BESTIMMTER INTEGRALE AUF DIE SUMMATION\\
ENDLICHER ODER UNENDLICHER REIHEN.\par}

\smallskip{}
{\scriptsize VON\par}

\smallskip{}
G. LEJEUNE DIRICHLET.
\end{center}

\smallskip{}
\DBand{Abhandlungen der Königlich Preussischen Akademie der Wissenschaften von 1835, S. 391---407.}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{259}{XV}{239}\DHead{}{}}%
\Folio{L0259}{Volume I\enspace / \enspace XV}{contents-a}{\PrintNumber{L0259}{239}}%
\begin{center}
\textbf{\large ÜBER EINE NEUE ANWENDUNG BESTIMMTER INTEGRALE\\
AUF DIE SUMMATION ENDLICHER ODER UNENDLICHER REIHEN.}

{\small [Gelesen in der Akademie der Wissenschaften am 25. Juni 1835.]\par}
\end{center}
\DRule

Unter den zahlreichen und überraschenden Folgerungen, welche \textsc{Gauss} aus seiner Methode zur Auflösung der zweigliedrigen Gleichungen, oder wie man sie mit Rücksicht auf ihre geometrische Anwendung zu nennen pflegt, seiner Theorie der Kreistheilung gezogen hat, ist besonders die Bestimmung gewisser endlicher Reihen wegen der eigenthümlichen dabei zum Vorschein kommenden Schwierigkeiten merkwürdig. Bezeichnet man mit $p$ irgend eine Primzahl und mit $\pi$ wie gewöhnlich den halben Kreisumfang für den Radius 1, so lässt sich, je nachdem $p$ die Form $4\mu+1$ oder die Form $4\mu+3$ hat, die Summe der Reihe:
\[
\cos0^2\frac{2\pi}{p}+\cos1^2\frac{2\pi}{p}+\cos2^2\frac{2\pi}{p}+\Dcdots{3}+\cos(p-1)^2\frac{2\pi}{p}
\]
oder die der Reihe:
\[
\sin0^2\frac{2\pi}{p}+\sin1^2\frac{2\pi}{p}+\sin2^2\frac{2\pi}{p}+\Dcdots{3}+\sin(p-1)^2\frac{2\pi}{p}
\]
auf eine höchst einfache Weise durch $p$ ausdrücken. Die erwähnte Methode zeigt nämlich, dass diese Summe die Wurzel der reinen quadratischen Gleichung $x^2=p$, und also $+\sqrt{p}$ oder $-\sqrt{p}$ ist. Da die Summe für jede Primzahl $p$ nur einen Werth hat, so bleibt also bloss noch zu entscheiden, mit welchem Zeichen man die Wurzelgrösse zu nehmen habe. Eine Unbestimmtheit, wie die hier sich zeigende, findet sehr häufig statt, lässt sich aber gewöhnlich leicht beseitigen, indem aus der Natur der zu bestimmenden Grösse leicht erhellt, ob ihr das positive oder negative Zeichen zukommt. Im vorliegenden Falle aber treten dieser Entscheidung grosse Schwierigkeiten in den Weg, da die Glieder%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{260}{XV}{240}\DHead{240}{\footnotesize ÜBER EINE NEUE ANWENDUNG BESTIMMTER INTEGRALE}}%
\Folio{L0260}{Volume I\enspace / \enspace XV}{contents-a}{\PrintNumber{L0260}{240}}%
der Reihe zum Theil positiv, zum Theil negativ sind, und sich im Allgemeinen nicht übersehen lässt, ob die einen oder die andern überwiegen. Für besondere Werthe von $p$ ist die Frage natürlich, vermittelst der aus den Tafeln zu entnehmenden Werthe der trigonometrischen Functionen, leicht zu entscheiden, und man findet so, dass jedesmal das positive Zeichen genommen werden muss. Für die allgemeine Frage ist jedoch dadurch wenig gewonnen, und die Theorie der Kreistheilung scheint kein Mittel darzubieten, das auf dem Wege der Induction gefundene Resultat für alle Fälle festzustellen. \textsc{Gauss} ist in seinen \textit{Disquisitiones arithmeticae} auf die Bestimmung des Zeichens nicht eingegangen sondern hat dieselbe später zum Gegenstande einer besondern Abhandlung gemacht\DMark{*)}\PrintNote{L0260-1}{240}{\DMark{*)}\, Summatio quarumdam serierum singularium. Comment. recent. Societ. Gottg. Tom. I.\DMark{\textsuperscript{1})}}\PrintNote{L0260-2}{240}{\DMark{\textsuperscript{1})}\, \textls{Gauss’} Werke, Band II, S. 9.\quad K.}. Das darin befolgte Verfahren, welches der Idee nach ebenso einfach als in der Ausführung scharfsinnig ist, besteht darin, die obigen Reihen oder vielmehr die allgemeinen Ausdrücke von derselben Form, in denen irgend eine ganze Zahl $n$ an die Stelle der Primzahl $p$ getreten ist, in ein Product von Sinus zu verwandeln, deren Bogen in arithmetischer Progression fortschreiten, nach welcher Umformung sich das Zeichen sogleich bestimmen lässt, indem man findet, dass die negativen Factoren in gerader Anzahl vorhanden sind. Die Schwierigkeit, a priori, d.~h. vor Durchführung aller Rechnungen, klar zu übersehen, warum der von dem grossen Geometer eingeschlagene Weg zu einer so merkwürdigen Umformung führt, hat den Wunsch in mir erregt, die Frage auf eine andere vielleicht übersichtlichere Weise zu behandeln, und ich glaube, das Resultat meiner Bemühungen der Akademie vorlegen zu dürfen, da die Erfahrung vielfältig bewiesen hat, dass bei so schwierigen Untersuchungen Gewinn für die Wissenschaft daraus entspringen kann, wenn man dasselbe Problem unter sehr verschiedenen Gesichtspunkten betrachtet.

Eine neue Auflösung der oben erwähnten Aufgabe wird um so eher einiges Interesse darbieten können, als die schöne, von \textsc{Gauss} gegebene Analyse bis jetzt die einzige ist, durch welche die eigenthümliche, durch das doppelte Zeichen hervorgebrachte Unbestimmtheit gehoben wird. Zwar hat sich auch \textsc{Libri} mit der Summation dieser Reihen beschäftigt, allein seine Methode, wie scharfsinnig sie auch sei, scheint nicht geeignet, die eben bezeichnete Schwierigkeit zu heben, indem sie, wie die Kreistheilung, auf eine quadratische%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{261}{XV}{241}\DHead{241}{\footnotesize AUF DIE SUMMATION ENDLICHER ODER UNENDLICHER REIHEN.}\DSig{G. Lejeune Dirichlet’s Werke.}{31}}%
\Folio{L0261}{Volume I\enspace / \enspace XV}{contents-a}{\PrintNumber{L0261}{241}}%
Gleichung führt. Zur Bestimmung des Zeichens ist der Verfasser genöthigt, die in ein Sinusproduct verwandelte Reihe zu Hülfe zu nehmen, ohne jedoch auf irgend eine Weise anzugeben, wie man sich von der Gleichheit dieser beiden Ausdrücke überzeugen könne\DMark{*)}\PrintNote{L0261-1}{241}{\DMark{*)}\, Journal für Mathematik von \textsc{Crelle}, Band IX, S. 187.}. Aber gerade in diesem Uebergange liegt, wie schon bemerkt worden, die eigentliche Schwierigkeit der Frage, und ist derselbe erst bewerkstelligt, so wird jede andere Betrachtung überflüssig, indem das Product, zu welchem man durch die Transformation gelangt, zu den längst bekannten gehört, welche schon \textsc{Euler} in seiner \textit{Introductio in analysin infinitorum} auf eine höchst einfache Weise bestimmt hat.

\DRule

\par\Needspace{6\baselineskip}%
\begin{center}
\S.~1.
\end{center}

Die in dieser Abhandlung enthaltenen Untersuchungen beruhen auf folgenden zwei Sätzen, auf welche man durch die Betrachtung der Reihen geführt wird, die nach den Sinus und Cosinus der Vielfachen einer Veränderlichen fortschreiten und für ein gewisses Intervall eine beliebig gegebene Function dieser Veränderlichen darstellen.

„Bezeichnet $c$ eine Constante, welche die doppelte Bedingung $0<c\mathrel{\overset{=}{<}}\frac{\pi}{2}$ erfüllt, und ist $f(\beta)$ eine von $\beta=0$ bis $\beta=c$ continuirlich bleibende Function von $\beta$, so nähert sich das Integral:
\[
\int_0^c f(\beta)\,\frac{\sin(2k+1)\beta}{\sin\beta}\,d\beta
\]
der Grenze $\frac{\pi}{2}f(0)$, wenn die darin enthaltene positive ganze Zahl $k$ unendlich wird.“

„Sind $b$ und $c$ Constanten von solcher Beschaffenheit, dass $0<b<c\mathrel{\overset{=}{<}}\frac{\pi}{2}$, und bleibt die Function $f(\beta)$ continuirlich von $\beta=b$ bis $\beta=c$, so nähert sich das Integral:
\[
\int_b^c f(\beta)\,\frac{\sin(2k+1)\beta}{\sin\beta}\,d\beta
\]
bei unaufhörlichem Wachsen von $k$ der Grenze Null.“%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{262}{XV}{242}\DHead{242}{\footnotesize ÜBER EINE NEUE ANWENDUNG BESTIMMTER INTEGRALE}}%
\Folio{L0262}{Volume I\enspace / \enspace XV}{contents-a}{\PrintNumber{L0262}{242}}%
In früheren Abhandlungen über die Theorie der vorher erwähnten Reihen\DMark{*)}\PrintNote{L0262-1}{242}{\DMark{*)}\, Journal für Mathematik von \textsc{Crelle}, Band IV, S. 157, oder Repertorium der Physik von \textsc{Dove} und \textsc{Moser}\DMark{\textsuperscript{1})}.}\PrintNote{L0262-2}{242}{\DMark{\textsuperscript{1})}\, S. 117 und 133 dieser Ausgabe von G. Lejeune Dirichlet’s Werken.\quad K.} habe ich gezeigt, wie sich diese beiden Sätze auf eine ebenso einfache als strenge Weise begründen lassen, wenn man zunächst annimmt, dass die Function $f(\beta)$ innerhalb der Grenzen der Integration, welcher sie unterworfen ist, nicht vom Abnehmen ins Zunehmen oder umgekehrt übergeht. Um von diesem besonderen Falle zu dem allgemeineren überzugehen, wo die Function zwischen den Integrationsgrenzen eine beliebige Anzahl Maxima und Minima hat, braucht man nur die Integrale in andere zu zerlegen, deren Grenzen durch die Werthe von $\beta$ gegeben werden, für welche ein Maximum oder Minimum stattfindet.

Um dies für den ersten Satz zu zeigen, so seien $e_1,\ e_2,\ \Ddots{3},\ e_h$ der Grösse nach geordnet die zwischen 0 und $c$ liegenden Werthe von $\beta$, welchen ein Maximum oder Minimum von $f(\beta)$ entspricht. Zerlegt man nun das Integral:
\[
\int_0^c f(\beta)\,\frac{\sin(2k+1)\beta}{\sin\beta}\,d\beta
\]
in $h+1$ andere, deren Grenzen 0 und $e_1$, $e_1$ und $e_2$, $\Ddots{3}$, $e_h$ und $c$ sind, so sind auf diese neuen Integrale die obigen für den erwähnten speciellen Fall als erwiesen vorausgesetzten Sätze anwendbar, und man sieht, dass alle diese Integrale mit Ausnahme des ersten für $k=\infty$ verschwinden, während das erste in demselben Falle den Werth $\frac{\pi}{2}f(0)$ annimmt, welcher Werth also auch die Grenze des Integrals:
\[
\int_0^c f(\beta)\,\frac{\sin(2k+1)\beta}{\sin\beta}\,d\beta
\]
für das unaufhörliche Wachsen von $k$ ist. Auf ganz ähnliche Weise wird der Beweis des zweiten Satzes geführt.

Vermittelst der obigen Sätze ist es leicht, die Grenze des Integrals:
\[
\int_0^c f(\beta)\,\frac{\sin(2k+1)\beta}{\sin\beta}\,d\beta
\]
für $k=\infty$ zu bestimmen, wenn jetzt $c$ irgend eine positive Constante bezeichnet. Bezeichnet $l\pi$ das grösste in $c$ enthaltene Vielfache von $\pi$, so zerlege man das%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{263}{XV}{243}\DHead{243}{\footnotesize AUF DIE SUMMATION ENDLICHER ODER UNENDLICHER REIHEN.}\DSig{}{31\textsuperscript{*}}}%
\Folio{L0263}{Volume I\enspace / \enspace XV}{contents-a}{\PrintNumber{L0263}{243}}%
vorige Integral in die beiden folgenden:
\[
\int\limits_{0}^{l\pi}f(\beta)\,\frac{\sin(2k+1)\beta}{\sin\beta}\,d\beta,\qquad
\int\limits_{l\pi}^{c}f(\beta)\,\frac{\sin(2k+1)\beta}{\sin\beta}\,d\beta.
\]

Das erste kann in $2l$ zwischen den Grenzen:
\[
0\text{ und }\frac{\pi}{2},\quad
\frac{\pi}{2}\text{ und }2\cdot\frac{\pi}{2},\quad
2\cdot\frac{\pi}{2}\text{ und }3\cdot\frac{\pi}{2},\quad
\Ddots{3},\quad
(2l-1)\frac{\pi}{2}\text{ und }2l\cdot\frac{\pi}{2}
\]
genommene Integrale zerlegt werden, welche, wenn man der Reihe nach statt $\beta$ in denselben:
\[
\beta,\quad \pi-\beta,\quad \pi+\beta,\quad 2\pi-\beta,\quad \Ddots{3},\quad (l-1)\pi-\beta,\quad (l-1)\pi+\beta,\quad l\pi-\beta
\]
schreibt und nachher auf das 2\textsuperscript{te}, 4\textsuperscript{te}, 6\textsuperscript{te}, \Ddots{3} die Gleichung
\[
\int\limits_{g}^{h}\psi(\beta)d\beta=-\int\limits_{h}^{g}\psi(\beta)d\beta
\]
anwendet, sich alle von $\beta=0$ bis $\beta=\frac{\pi}{2}$ erstrecken. Sie können daher in ein Integral vereinigt werden, welches, da $k$ eine ganze Zahl ist, offenbar die Form hat:
\[
\int\limits_{0}^{\frac{\pi}{2}}[f(\beta)+f(\pi-\beta)+f(\pi+\beta)+\Dcdots{3}+f((l-1)\pi-\beta)+f((l-1)\pi+\beta)+f(l\pi-\beta)]\,\frac{\sin(2k+1)\beta}{\sin\beta}\,d\beta
\]
und nach dem ersten Satz für $k=\infty$ den Werth:
\[
\pi(\tfrac{1}{2}f(0)+f(\pi))+\Dcdots{3}+f((l-1)\pi)+\tfrac{1}{2}f(l\pi))
\]
annimmt.

Was das andere Integral:
\[
\int\limits_{l\pi}^{c}f(\beta)\,\frac{\sin(2k+1)\beta}{\sin\beta}\,d\beta
\]
betrifft, so ist dasselbe Null, wenn $c=l\pi$ ist. Für alle andern Fälle bringe man dasselbe in die Form:
\[
\int\limits_{0}^{c-l\pi}f(l\pi+\beta)\,\frac{\sin(2k+1)\beta}{\sin\beta}\,d\beta,
\]
indem man $l\pi+\beta$ für $\beta$ setzt. Ist nun $c-l\pi$ nicht grösser als $\frac{\pi}{2}$, so folgt aus dem ersten Satz, dass sich das Integral für $k=\infty$ in $\frac{\pi}{2}f(l\pi)$ verwandelt. Liegt hingegen $c-l\pi$ zwischen $\frac{\pi}{2}$ und $\pi$, so zerlege man es in zwei andere,%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{264}{XV}{244}\DHead{244}{\footnotesize ÜBER EINE NEUE ANWENDUNG BESTIMMTER INTEGRALE}}%
\Folio{L0264}{Volume I\enspace / \enspace XV}{contents-a}{\PrintNumber{L0264}{244}}%
deren Grenzen 0 und $\frac{\pi}{2}$, $\frac{\pi}{2}$ und $c-l\pi$ sind. Das erste nimmt für $k=\infty$ den Werth $\frac{\pi}{2}f(l\pi)$ an, während das andere, welches dadurch, dass man $\pi-\beta$ für $\beta$ schreibt, in:
\[
\int\limits_{(l+1)\pi-c}^{\frac{\pi}{2}}f((l+1)\pi-\beta)\,\frac{\sin(2k+1)\beta}{\sin\beta}\,d\beta
\]
übergeht, nach dem zweiten Satz für $k=\infty$ verschwindet.

Fasst man das Vorhergehende zusammen, so ergiebt sich, dass das Integral:
\[
\int\limits_{0}^{c}f(\beta)\,\frac{\sin(2k+1)\beta}{\sin\beta}\,d\beta,
\]
wenn die darin enthaltene ganze positive Zahl $k$ unaufhörlich wächst, sich immer der Grenze:
\[
\pi(\tfrac{1}{2}f(0)+f(\pi)+\Dcdots{3}+f(l\pi))=\frac{\pi}{2}f(0)+\pi\Dsum\limits_{s=1}^{s=l}f(s\pi)
\]
nähert, wo $l$ das grösste in $\frac{c}{\pi}$ enthaltene Ganze bezeichnet, mit Ausnahme des einzigen Falles, wo $c$ ein Vielfaches von $\pi$ ist, in welchem Falle das letzte Glied $\pi f(l\pi)$ der vorigen Summe nur halb zu nehmen ist.

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 2.
\end{center}

Man betrachte die beiden Integrale:
\[
\int\limits_{-\infty}^{\infty}\cos(\alpha^2)d\alpha=a,\qquad
\int\limits_{-\infty}^{\infty}\sin(\alpha^2)d\alpha=b\DMark{*)}.
\]\PrintNote{L0264-1}{244}{\DMark{*)}\, Man behauptet zuweilen, dass Integrale, welche zwischen den Grenzen $-\infty$ und $\infty$ genommen sind, nothwendig immer unbestimmt werden, wenn die Function unter dem Zeichen an diesen Grenzen nicht verschwindet. Die hier betrachteten Integrale erfüllen diese Bedingung nicht und haben dennoch ganz bestimmte Werthe, wie sogleich erhellt, wenn man sie in die Form:
\[
\int\limits_{0}^{\infty}\frac{\cos\beta}{\sqrt{\beta}}\,d\beta,\qquad
\int\limits_{0}^{\infty}\frac{\sin\beta}{\sqrt{\beta}}\,d\beta
\]
bringt. Jedes der Integrale:
\[
\int\limits_{-p}^{p}\cos(\alpha^2)\,d\alpha,\qquad
\int\limits_{-p}^{p}\sin(\alpha^2)\,d\alpha
\]
nähert sich also einer bestimmten Grenze, wenn man die positive Grösse $p$ ins Unendliche wachsen lässt, mag nun dieses Wachsen continuirlich oder, wie im Folgenden, nach irgend einem beliebigen Gesetze sprungweise geschehen.}%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{265}{XV}{245}\DHead{245}{\footnotesize AUF DIE SUMMATION ENDLICHER ODER UNENDLICHER REIHEN.}}%
\Folio{L0265}{Volume I\enspace / \enspace XV}{contents-a}{\PrintNumber{L0265}{245}}%
Obgleich schon seit \textsc{Euler} bekannt ist, dass die Constanten $a$ und $b$ beide den Werth $\sqrt{\frac{\pi}{2}}$ haben, so brauchen wir dies nicht vorauszusetzen, da sich diese Werthe aus unserer Analyse von selbst ergeben.

Setzt man:
\[
\alpha=\frac{\beta}{2}\sqrt{\frac{n}{2\pi}},
\]
wo $\beta$ eine neue Veränderliche und $n$ eine positive ganze Zahl bezeichnet, so erhält man:
\[
\int\limits_{-\infty}^{\infty}\cos\frac{n\beta^2}{8\pi}\,d\beta=2a\sqrt{\frac{2\pi}{n}},\qquad
\int\limits_{-\infty}^{\infty}\sin\frac{n\beta^2}{8\pi}\,d\beta=2b\sqrt{\frac{2\pi}{n}}.
\]
Wir denken uns diese beiden Integrale zunächst von $-(2k+1)\pi$ bis $(2k+1)\pi$ genommen, wo $k$ eine positive \textls{ganze} Zahl bezeichnet, und setzen nachher $k=\infty$. Zerlegt man jedes der beiden Integrale in $2k+1$ neue, deren Grenzen:
\begin{multline*}
-(2k+1)\pi\text{ und }-(2k-1)\pi,\quad -(2k-1)\pi\text{ und }-(2k-3)\pi,\quad \Ddots{3}\\
\Ddots{3},\quad (2k-3)\pi\text{ und }(2k-1)\pi,\quad (2k-1)\pi\text{ und }(2k+1)\pi
\end{multline*}
sind, und schreibt in diesen neuen Integralen der Reihe nach statt $\beta$:
\[
-2k\pi+\gamma,\quad -2(k-1)\pi+\gamma,\quad \Ddots{3},\quad 2(k-1)\pi+\gamma,\quad 2k\pi+\gamma,
\]
so erhalten alle die Grenzen $-\pi$ und $+\pi$, und man findet:
\[
\int\limits_{-\pi}^{+\pi}d\gamma\Dsum\limits_{h=-k}^{h=k}\cos\frac{n}{8\pi}(\gamma+2h\pi)^2,\qquad
\int\limits_{-\pi}^{+\pi}d\gamma\Dsum\limits_{h=-k}^{h=k}\sin\frac{n}{8\pi}(\gamma+2h\pi)^2.
\]
Die Zahl $n$ kann eine der folgenden vier Formen: $4\mu$, $4\mu+1$, $4\mu+2$, $4\mu+3$ haben. Findet zunächst die erste statt, d. h. ist $n$ durch 4 theilbar, so kann man $\frac{n}{2}h^2\pi$ als ein Vielfaches von $2\pi$ unter dem trigonometrischen Zeichen weglassen, und man hat:
\[
\Dsum\limits_{h=-k}^{h=k}\cos\frac{n}{8\pi}(\gamma+2h\pi)^2=\Dsum\limits_{h=-k}^{h=k}\cos\left(\frac{n\gamma^2}{8\pi}+\frac{hn\gamma}{2}\right),
\]
wofür man auch schreiben kann, indem man die Glieder, die entgegengesetzten Werthen von $h$ entsprechen, vereinigt und sich einer bekannten Summationsformel bedient:%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{266}{XV}{246}\DHead{246}{\footnotesize ÜBER EINE NEUE ANWENDUNG BESTIMMTER INTEGRALE}}%
\Folio{L0266}{Volume I\enspace / \enspace XV}{contents-a}{\PrintNumber{L0266}{246}}%
\begin{multline*}
\cos\frac{n\gamma^2}{8\pi}+\Dsum\limits_{h=1}^{h=k}\left[\cos\left(\frac{n\gamma^2}{8\pi}+\frac{hn\gamma}{2}\right)+\cos\left(\frac{n\gamma^2}{8\pi}-\frac{hn\gamma}{2}\right)\right]\\
=\left(1+2\Dsum\limits_{h=1}^{h=k}\cos\frac{hn\gamma}{2}\right)\cos\frac{n\gamma^2}{8\pi}=\cos\frac{n\gamma^2}{8\pi}\,\frac{\sin(2k+1)\dfrac{n\gamma}{4}}{\sin\dfrac{n\gamma}{4}}.
\end{multline*}
Man findet auf dieselbe Weise für die im zweiten Integral enthaltene Summe:
\[
\sin\frac{n\gamma^2}{8\pi}\,\frac{\sin(2k+1)\dfrac{n\gamma}{4}}{\sin\dfrac{n\gamma}{4}}.
\]
Setzt man diese Werthe ein und führt eine neue durch die Gleichung $\frac{n\gamma}{4}=\beta$ bestimmte Veränderliche $\beta$ ein, so erhalten die Integrale die Form:
\[
\frac{4}{n}\int\limits_{-\frac{n\pi}{4}}^{\frac{n\pi}{4}}\cos\left(\frac{2\beta^2}{n\pi}\right)\frac{\sin(2k+1)\beta}{\sin\beta}\,d\beta,\qquad
\frac{4}{n}\int\limits_{-\frac{n\pi}{4}}^{\frac{n\pi}{4}}\sin\left(\frac{2\beta^2}{n\pi}\right)\frac{\sin(2k+1)\beta}{\sin\beta}\,d\beta.
\]
Da die Functionen unter dem Integralzeichen für $\beta$ und $-\beta$ denselben Werth haben, so kann man auch von $\beta=0$ bis $\beta=\frac{n\pi}{4}$ integriren und die Resultate doppelt nehmen. Man erhält so:
\[
\frac{8}{n}\int\limits_{0}^{\frac{n\pi}{4}}\cos\left(\frac{2\beta^2}{n\pi}\right)\frac{\sin(2k+1)\beta}{\sin\beta}\,d\beta,\qquad
\frac{8}{n}\int\limits_{0}^{\frac{n\pi}{4}}\sin\left(\frac{2\beta^2}{n\pi}\right)\frac{\sin(2k+1)\beta}{\sin\beta}\,d\beta.
\]

Nach Obigem werden diese Ausdrücke für $k=\infty$ respective:
\[
2a\sqrt{\frac{2\pi}{n}},\quad 2b\sqrt{\frac{2\pi}{n}}.
\]
Andrerseits ergeben sich aber auch die der Annahme $k=\infty$ entsprechenden Werthe unmittelbar aus dem am Ende des vorigen Paragraphen aufgestellten Satze, bei dessen Anwendung man nicht übersehen darf, dass der dort erwähnte Ausnahmefall hier stattfindet, indem $\frac{n}{4}$ eine ganze Zahl ist. Man gelangt so durch Vergleichung zu den Resultaten:
\begin{align*}
\tfrac{1}{2}+\cos1^2\frac{2\pi}{n}+\cos2^2\frac{2\pi}{n}+\Dcdots{3}+\cos\left(\frac{n}{4}-1\right)^2\frac{2\pi}{n}+\tfrac{1}{2}\cos\left(\frac{n}{4}\right)^2\frac{2\pi}{n}&=\frac{a}{2}\sqrt{\frac{n}{2\pi}},\\
\sin1^2\frac{2\pi}{n}+\sin2^2\frac{2\pi}{n}+\Dcdots{3}+\sin\left(\frac{n}{4}-1\right)^2\frac{2\pi}{n}+\tfrac{1}{2}\sin\left(\frac{n}{4}\right)^2\frac{2\pi}{n}&=\frac{b}{2}\sqrt{\frac{n}{2\pi}}.
\end{align*}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{267}{XV}{247}\DHead{247}{\footnotesize AUF DIE SUMMATION ENDLICHER ODER UNENDLICHER REIHEN.}}%
\Folio{L0267}{Volume I\enspace / \enspace XV}{contents-a}{\PrintNumber{L0267}{247}}%
\noindent Giebt man, um die Constanten $a$, $b$ zu bestimmen, $n$ einen besondern Werth, z. B. 4, so kommt:
\[
\tfrac{1}{2}+\tfrac{1}{2}\cos\frac{\pi}{2}=\frac{a}{2}\sqrt{\frac{2}{\pi}},\qquad
\tfrac{1}{2}\sin\frac{\pi}{2}=\frac{b}{2}\sqrt{\frac{2}{\pi}}
\]
und folglich:
\[
a=\sqrt{\frac{\pi}{2}},\qquad b=\sqrt{\frac{\pi}{2}}.
\]
Setzt man diesen Werth für $a$ in die erste Gleichung und transformirt die Glieder derselben, mit Ausnahme des ersten und letzten, nach der aus der Voraussetzung $n=4\mu$ evidenten Formel:
\[
\cos s^2\frac{2\pi}{n}=\tfrac{1}{2}\cos s^2\frac{2\pi}{n}+\tfrac{1}{2}\cos\left(\frac{n}{2}-s\right)^2\frac{2\pi}{n},
\]
so wird dieselbe:
\[
1+\cos1^2\frac{2\pi}{n}+\cos2^2\frac{2\pi}{n}+\Dcdots{3}+\cos\left(\frac{n}{2}-1\right)^2\frac{2\pi}{n}=\tfrac{1}{2}\sqrt{n},
\]
oder wenn man $\tfrac{1}{2}+\tfrac{1}{2}\cos\left(\frac{n}{2}\right)^2\frac{2\pi}{n}$ für das erste Glied 1 schreibt und die übrigen mit Hülfe der Gleichung:
\[
\cos s^2\frac{2\pi}{n}=\tfrac{1}{2}\cos s^2\frac{2\pi}{n}+\tfrac{1}{2}\cos(n-s)^2\frac{2\pi}{n}
\]
umformt:
\[
1+\cos1^2\frac{2\pi}{n}+\cos2^2\frac{2\pi}{n}+\Dcdots{3}+\cos(n-1)^2\frac{2\pi}{n}=\sqrt{n}.
\]
Ganz auf dieselbe Weise folgt aus der zweiten der oben erhaltenen Gleichungen:
\[
\sin1^2\frac{2\pi}{n}+\sin2^2\frac{2\pi}{n}+\Dcdots{3}+\sin(n-1)^2\frac{2\pi}{n}=\sqrt{n}.
\]

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 3.
\end{center}

Die Fälle, wo $n$ nicht durch 4 theilbar sondern in einer der Formen $4\mu+1$, $4\mu+2$, $4\mu+3$ enthalten ist, lassen sich in ähnlicher Weise behandeln. Da jedoch die Resultate nicht unmittelbar in ihrer einfachsten Gestalt erscheinen, so wenden wir uns zu einem etwas modificirten Verfahren, welches allgemeinere Resultate liefert.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{268}{XV}{248}\DHead{248}{\footnotesize ÜBER EINE NEUE ANWENDUNG BESTIMMTER INTEGRALE}}%
\Folio{L0268}{Volume I\enspace / \enspace XV}{contents-a}{\PrintNumber{L0268}{248}}%
Setzt man in der vorher erhaltenen Gleichung:
\[\int_{-\infty}^{\infty}\cos(\alpha^2)d\alpha=\sqrt{\frac{\pi}{2}}\]
$\alpha=\beta+g$, wo $\beta$ eine neue Veränderliche und $g$ eine reelle Constante bezeichnet, so erhält man:
\[\int_{-\infty}^{\infty}\cos(\beta+g)^2d\beta=\sqrt{\frac{\pi}{2}},\]
oder wenn man entwickelt:
\[\int_{-\infty}^{\infty}\cos(\beta^2+g^2)\cos2g\beta\,d\beta-\int_{-\infty}^{\infty}\sin(\beta^2+g^2)\sin2g\beta\,d\beta=\sqrt{\frac{\pi}{2}}.\]
Das zweite Integral ist offenbar Null, und die Gleichung lässt sich in folgende Form bringen:
\[\cos(g^2)\int_{-\infty}^{\infty}\cos(\beta^2)\cos2g\beta\,d\beta-\sin(g^2)\int_{-\infty}^{\infty}\sin(\beta^2)\cos2g\beta\,d\beta=\sqrt{\frac{\pi}{2}}.\]
Aus der Gleichung:
\[\int_{-\infty}^{\infty}\sin(\alpha^2)d\alpha=\sqrt{\frac{\pi}{2}}\]
folgt auf dieselbe Weise:
\[\sin(g^2)\int_{-\infty}^{\infty}\cos(\beta^2)\cos2g\beta\,d\beta+\cos(g^2)\int_{-\infty}^{\infty}\sin(\beta^2)\cos2g\beta\,d\beta=\sqrt{\frac{\pi}{2}},\]
und durch Combination mit dem vorigen Resultat erhält man sogleich die bekannten Gleichungen:
\begin{align*}
\int_{-\infty}^{\infty}\cos(\beta^2)\cos2g\beta\,d\beta&=\sqrt{\frac{\pi}{2}}\,(\cos(g^2)+\sin(g^2)),\\
\int_{-\infty}^{\infty}\sin(\beta^2)\cos2g\beta\,d\beta&=\sqrt{\frac{\pi}{2}}\,(\cos(g^2)-\sin(g^2)).
\end{align*}
Setzt man:
\[\beta=\frac{\alpha}{2}\sqrt{\frac{n}{2\pi}}\quad\text{und}\quad g=i\sqrt{\frac{2\pi}{n}},\]
wo $\alpha$ eine neue Veränderliche und $n$, $i$ positive Constanten bezeichnen, die im%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{269}{XV}{249}\DHead{249}{\footnotesize AUF DIE SUMMATION ENDLICHER ODER UNENDLICHER REIHEN.}\DSig{G. Lejeune Dirichlet’s Werke.}{32}}%
\Folio{L0269}{Volume I\enspace / \enspace XV}{contents-a}{\PrintNumber{L0269}{249}}%
Folgenden als ganze Zahlen gelten sollen, so kommt:
\begin{align*}
\int_{-\infty}^{\infty}\cos\left(\frac{n\alpha^2}{8\pi}\right)\cos i\alpha\,d\alpha&=\frac{2\pi}{\sqrt{n}}\left(\cos\frac{2i^2\pi}{n}+\sin\frac{2i^2\pi}{n}\right),\\
\int_{-\infty}^{\infty}\sin\left(\frac{n\alpha^2}{8\pi}\right)\cos i\alpha\,d\alpha&=\frac{2\pi}{\sqrt{n}}\left(\cos\frac{2i^2\pi}{n}-\sin\frac{2i^2\pi}{n}\right).
\end{align*}

Es sei jetzt:
\begin{equation*}
\tag*{(1)}F(\alpha)=b_0+b_1\cos\alpha+b_2\cos2\alpha+\Dcdots{3}=\Dsum b_i\cos i\alpha
\end{equation*}
eine beliebige endliche oder unendliche Reihe, deren Coefficienten von $\alpha$ unabhängig sind. Es soll im letzteren Falle nur vorausgesetzt werden, dass die Reihe convergirt und die Function von $\alpha$, welche sie darstellt, continuirlich ist.

Multiplicirt man die vorigen Gleichungen mit $b_i$ und summirt von $i=0$ bis zu derselben Grenze wie in (1), so erhält man:
\begin{equation*}
\tag*{(2)}\left\{\begin{aligned}
&\int_{-\infty}^{\infty}\cos\frac{n\alpha^2}{8\pi}F(\alpha)d\alpha=\frac{2\pi}{\sqrt{n}}\Dsum b_i\left(\cos\frac{2i^2\pi}{n}+\sin\frac{2i^2\pi}{n}\right)=\frac{2\pi}{\sqrt{n}}(G+H),\\
&\int_{-\infty}^{\infty}\sin\frac{n\alpha^2}{8\pi}F(\alpha)d\alpha=\frac{2\pi}{\sqrt{n}}\Dsum b_i\left(\cos\frac{2i^2\pi}{n}-\sin\frac{2i^2\pi}{n}\right)=\frac{2\pi}{\sqrt{n}}(G-H),
\end{aligned}\right.
\end{equation*}
wenn man zur Abkürzung:
\[\Dsum b_i\cos\frac{2i^2\pi}{n}=G\quad\text{und}\quad\Dsum b_i\sin\frac{2i^2\pi}{n}=H\]
setzt. Um diese beiden Integrale zu finden, denken wir uns dieselben zunächst von $-(4k+1)\pi$ bis $(4k+1)\pi$, wo $k$ eine positive ganze Zahl bezeichnet, genommen, und lassen nachher $k$ unendlich werden. Zerlegt man jedes dieser Integrale in $4k+1$ andere, deren Grenzen durch die beiden Ausdrücke $(2h-1)\pi$ und $(2h+1)\pi$ gegeben werden, wenn man $h$ alle ganzen Werthe von $-2k$ bis $2k$ incl. beilegt, und führt in diese Integrale eine für jedes durch die Gleichung $\alpha=\gamma+2h\pi$ bestimmte neue Veränderliche $\gamma$ ein, so werden die Grenzen für alle $-\pi$ und $+\pi$, und man erhält mit Berücksichtigung, dass nach (1) offenbar $F(\gamma+2h\pi)=F(\gamma)$ ist:
\[\int_{-\pi}^{+\pi}d\gamma\,F(\gamma)\Dsum\cos\frac{n}{8\pi}(\gamma+2h\pi)^2,\qquad\int_{-\pi}^{+\pi}d\gamma\,F(\gamma)\Dsum\sin\frac{n}{8\pi}(\gamma+2h\pi)^2,\]
wo sich die Summationen von $h=-2k$ bis $h=2k$ erstrecken. Vereinigt man die Glieder, welche entgegengesetzten Werthen von $h$ entsprechen, so%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{270}{XV}{250}\DHead{250}{\footnotesize ÜBER EINE NEUE ANWENDUNG BESTIMMTER INTEGRALE}}%
\Folio{L0270}{Volume I\enspace / \enspace XV}{contents-a}{\PrintNumber{L0270}{250}}%
erhält man für die im ersten Integral enthaltene Summe:
\begin{multline*}
\cos\frac{n\gamma^2}{8\pi}+\Dsum\limits_{h=1}^{h=2k}\left(\cos\frac{n}{8\pi}(\gamma+2h\pi)^2+\cos\frac{n}{8\pi}(\gamma-2h\pi)^2\right)\\
=\cos\frac{n\gamma^2}{8\pi}+2\Dsum\limits_{h=1}^{h=2k}\cos\frac{n}{8\pi}(\gamma^2+4h^2\pi^2)\cos\frac{hn\gamma}{2}.
\end{multline*}
Der Factor:
\[\cos\frac{n}{8\pi}(\gamma^2+4h^2\pi^2)\quad\text{oder}\quad\cos\left(nh^2\frac{\pi}{2}+\frac{n\gamma^2}{8\pi}\right)\]
unter dem Summenzeichen hat nur zwei verschiedene Werthe und ist offenbar:
\[\cos\frac{n\gamma^2}{8\pi}\quad\text{oder}\quad\cos\left(\frac{n\pi}{2}+\frac{n\gamma^2}{8\pi}\right),\]
je nachdem $h$ gerade oder ungerade ist. Trennt man daher die Glieder, die einem geraden $h$ entsprechen, von denen, welche zu einem ungeraden $h$ gehören, so findet man:
\begin{gather*}
\cos\frac{n\gamma^2}{8\pi}(1+2\cos n\gamma+2\cos2n\gamma+\Dcdots{3}+2\cos kn\gamma)\\
+\cos\left(\frac{n\pi}{2}+\frac{n\gamma^2}{8\pi}\right)\left(2\cos\frac{n\gamma}{2}+2\cos\frac{3n\gamma}{2}+\Dcdots{3}+2\cos(2k-1)\frac{n\gamma}{2}\right),
\end{gather*}
oder wenn man für die beiden Reihen ihre bekannten Werthe:
\[\frac{\sin(2k+1)\dfrac{n\gamma}{2}}{\sin\dfrac{n\gamma}{2}},\qquad\frac{\sin(4k+1)\dfrac{n\gamma}{4}}{\sin\dfrac{n\gamma}{4}}-\frac{\sin(2k+1)\dfrac{n\gamma}{2}}{\sin\dfrac{n\gamma}{2}}\]
substituirt:
\[\frac{\sin(4k+1)\dfrac{n\gamma}{4}}{\sin\dfrac{n\gamma}{4}}\cos\left(\frac{n\pi}{2}+\frac{n\gamma^2}{8\pi}\right)+\frac{\sin(2k+1)\dfrac{n\gamma}{2}}{\sin\dfrac{n\gamma}{2}}\left(\cos\frac{n\gamma^2}{8\pi}-\cos\left(\frac{n\pi}{2}+\frac{n\gamma^2}{8\pi}\right)\right).\]
Ganz auf dieselbe Weise ergiebt sich für die im zweiten Integrale enthaltene Summe der Werth:
\[\frac{\sin(4k+1)\dfrac{n\gamma}{4}}{\sin\dfrac{n\gamma}{4}}\sin\left(\frac{n\pi}{2}+\frac{n\gamma^2}{8\pi}\right)+\frac{\sin(2k+1)\dfrac{n\gamma}{2}}{\sin\dfrac{n\gamma}{2}}\left(\sin\frac{n\gamma^2}{8\pi}-\sin\left(\frac{n\pi}{2}+\frac{n\gamma^2}{8\pi}\right)\right).\]
Die vorhergehenden Ausdrücke bleiben ungeändert, wenn $\gamma$ in $-\gamma$ verwandelt wird; dasselbe gilt nach (1) von $F(\gamma)$. Man kann daher die Integrale von $\gamma=0$%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{271}{XV}{251}\DHead{251}{\footnotesize AUF DIE SUMMATION ENDLICHER ODER UNENDLICHER REIHEN.}\DSig{}{32\textsuperscript{*}}}%
\Folio{L0271}{Volume I\enspace / \enspace XV}{contents-a}{\PrintNumber{L0271}{251}}%
bis $\gamma=\pi$ nehmen und den Factor 2 vorsetzen. Man erhält so:
\begin{gather*}
\begin{aligned}&2\int_0^{\pi}\frac{\sin(4k+1)\dfrac{n\gamma}{4}}{\sin\dfrac{n\gamma}{4}}\cos\left(\frac{n\pi}{2}+\frac{n\gamma^2}{8\pi}\right)F(\gamma)d\gamma\\
&\qquad{}+2\int_0^{\pi}\frac{\sin(2k+1)\dfrac{n\gamma}{2}}{\sin\dfrac{n\gamma}{2}}\left(\cos\frac{n\gamma^2}{8\pi}-\cos\left(\frac{n\pi}{2}+\frac{n\gamma^2}{8\pi}\right)\right)F(\gamma)d\gamma,\end{aligned}\\[1ex]
\begin{aligned}&2\int_0^{\pi}\frac{\sin(4k+1)\dfrac{n\gamma}{4}}{\sin\dfrac{n\gamma}{4}}\sin\left(\frac{n\pi}{2}+\frac{n\gamma^2}{8\pi}\right)F(\gamma)d\gamma\\
&\qquad{}+2\int_0^{\pi}\frac{\sin(2k+1)\dfrac{n\gamma}{2}}{\sin\dfrac{n\gamma}{2}}\left(\sin\frac{n\gamma^2}{8\pi}-\sin\left(\frac{n\pi}{2}+\frac{n\gamma^2}{8\pi}\right)\right)F(\gamma)d\gamma.\end{aligned}
\end{gather*}
Setzt man im ersten und dritten Integral $\beta=\frac{n\gamma}{4}$, im zweiten und vierten $\beta=\frac{n\gamma}{2}$, so gehen diese beiden Ausdrücke über in:
\begin{gather*}
\begin{aligned}&\frac{8}{n}\int_0^{\frac{n\pi}{4}}\frac{\sin(4k+1)\beta}{\sin\beta}\cos\left(\frac{n\pi}{2}+\frac{2\beta^2}{n\pi}\right)F\left(\frac{4\beta}{n}\right)d\beta\\
&\qquad{}+\frac{4}{n}\int_0^{\frac{n\pi}{2}}\frac{\sin(2k+1)\beta}{\sin\beta}\left(\cos\frac{\beta^2}{2n\pi}-\cos\left(\frac{n\pi}{2}+\frac{\beta^2}{2n\pi}\right)\right)F\left(\frac{2\beta}{n}\right)d\beta,\end{aligned}\\[1ex]
\begin{aligned}&\frac{8}{n}\int_0^{\frac{n\pi}{4}}\frac{\sin(4k+1)\beta}{\sin\beta}\sin\left(\frac{n\pi}{2}+\frac{2\beta^2}{n\pi}\right)F\left(\frac{4\beta}{n}\right)d\beta\\
&\qquad{}+\frac{4}{n}\int_0^{\frac{n\pi}{2}}\frac{\sin(2k+1)\beta}{\sin\beta}\left(\sin\frac{\beta^2}{2n\pi}-\sin\left(\frac{n\pi}{2}+\frac{\beta^2}{2n\pi}\right)\right)F\left(\frac{2\beta}{n}\right)d\beta.\end{aligned}
\end{gather*}
Die Grenzen, welchen sich diese Ausdrücke nähern, wenn die darin enthaltene ganze Zahl $k$ wachsend gedacht wird, ergeben sich auf der Stelle aus dem im ersten Paragraphen bewiesenen Satze. Man hat daher, wenn man, wie früher, die in (2) enthaltenen Reihen zur Abkürzung mit $G$ und $H$ bezeichnet und auf beiden Seiten mit $\frac{\sqrt{n}}{2\pi}$ multiplicirt:
\begin{align*}
G+H&=\frac{1}{\sqrt{n}}\left(1+\cos\frac{n\pi}{2}\right)F(0)+\frac{4}{\sqrt{n}}\Dsum\cos\left(\frac{n\pi}{2}+\frac{2s^2\pi}{n}\right)F\left(\frac{4s\pi}{n}\right)\\
&\qquad+\frac{2}{\sqrt{n}}\Dsum\left(\cos\frac{s^2\pi}{2n}-\cos\left(\frac{n\pi}{2}+\frac{s^2\pi}{2n}\right)\right)F\left(\frac{2s\pi}{n}\right),\\
G-H&=\frac{1}{\sqrt{n}}\sin\frac{n\pi}{2}F(0)+\frac{4}{\sqrt{n}}\Dsum\sin\left(\frac{n\pi}{2}+\frac{2s^2\pi}{n}\right)F\left(\frac{4s\pi}{n}\right)\\
&\qquad+\frac{2}{\sqrt{n}}\Dsum\left(\sin\frac{s^2\pi}{2n}-\sin\left(\frac{n\pi}{2}+\frac{s^2\pi}{2n}\right)\right)F\left(\frac{2s\pi}{n}\right).
\end{align*}

Von den beiden in jeder dieser Gleichungen enthaltenen Summationen erstreckt sich die erste von $s=1$ bis zu der grössten in $\frac{n}{4}$, die zweite von $s=1$ bis zu der grössten in $\frac{n}{2}$ enthaltenen ganzen Zahl, und es ist zugleich%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{272}{XV}{252}\DHead{252}{\footnotesize ÜBER EINE NEUE ANWENDUNG BESTIMMTER INTEGRALE}}%
\Folio{L0272}{Volume I\enspace / \enspace XV}{contents-a}{\PrintNumber{L0272}{252}}%
zu bemerken, dass das letzte Glied der zweiten Summe nur halb zu nehmen ist, wenn $\frac{n}{2}$ ein Ganzes ist, und dasselbe gilt vom letzten Gliede der ersten, wenn auch $\frac{n}{4}$ ein Ganzes ist.

Die eben gefundenen Gleichungen, welche die Bestimmung der endlichen oder unendlichen Reihen $G$ und $H$ auf die von andern endlichen Reihen zurückführen, enthalten als specielle Fälle die in der Einleitung erwähnten Summationen. Reducirt man nämlich die Reihe (1) auf $n$ Glieder und setzt alle ihre Coefficienten der Einheit gleich, so ist:
\[F(\alpha)=1+\cos\alpha+\cos2\alpha+\Dcdots{3}+\cos(n-1)\alpha=\tfrac{1}{2}+\tfrac{1}{2}\frac{\sin(2n-1)\dfrac{\alpha}{2}}{\sin\dfrac{\alpha}{2}},\]
und man hat offenbar $F\left(\frac{2t\pi}{n}\right)=0$, für jede \textls{nicht durch} $n$ \textls{theilbare} ganze Zahl $t$. Alle Glieder der obigen Summen verschwinden daher durch die Factoren $F\left(\frac{4s\pi}{n}\right)$, $F\left(\frac{2s\pi}{n}\right)$, und da $F(0)=n$ ist, so kommt ganz einfach:
\[G+H=\left(1+\cos\frac{n\pi}{2}\right)\sqrt{n},\qquad G-H=\sin\frac{n\pi}{2}\sqrt{n}\]
und folglich:
\[G=\tfrac{1}{2}\left(1+\cos\frac{n\pi}{2}+\sin\frac{n\pi}{2}\right)\sqrt{n},\qquad H=\tfrac{1}{2}\left(1+\cos\frac{n\pi}{2}-\sin\frac{n\pi}{2}\right)\sqrt{n}.\]
Legt man der ganzen Zahl $n$ nach einander die 4 Formen $4\mu$, $4\mu+1$, $4\mu+2$, $4\mu+3$ bei und führt die durch $G$ und $H$ bezeichneten Reihen wieder ein, so erhält man:
\begin{alignat*}{3}
\Dsum\cos\frac{2i^2\pi}{n}&=\sqrt{n},&\quad\Dsum\sin\frac{2i^2\pi}{n}&=\sqrt{n},&\quad n&=4\mu,\\
\Dsum\cos\frac{2i^2\pi}{n}&=\sqrt{n},&\quad\Dsum\sin\frac{2i^2\pi}{n}&=0,&\quad n&=4\mu+1,\\
\Dsum\cos\frac{2i^2\pi}{n}&=0,&\quad\Dsum\sin\frac{2i^2\pi}{n}&=0,&\quad n&=4\mu+2,\\
\Dsum\cos\frac{2i^2\pi}{n}&=0,&\quad\Dsum\sin\frac{2i^2\pi}{n}&=\sqrt{n},&\quad n&=4\mu+3,
\end{alignat*}
wo sich die Summationen von $i=0$ bis $i=n-1$ erstrecken.%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{273}{XV}{253}\DHead{253}{\footnotesize AUF DIE SUMMATION ENDLICHER ODER UNENDLICHER REIHEN.}}%
\Folio{L0273}{Volume I\enspace / \enspace XV}{contents-a}{\PrintNumber{L0273}{253}}%
\par\Needspace{6\baselineskip}%
\begin{center}\S. 4.\end{center}

Zum Schluss wollen wir nach \textsc{Gauss} noch zeigen, wie man aus den eben erhaltenen Summenausdrücken den Fundamentalsatz der Theorie der quadratischen Reste auf eine höchst einfache Weise ableiten kann.

Bezeichnet $p$ eine ungerade Primzahl, so ist der Rest irgend eines nicht durch $p$ theilbaren Quadrats bei der Division durch $p$ offenbar unter denen enthalten, welche die Reihe $1^2$, $2^2$, $3^2$, $\Ddots{3}$, $\left(\frac{p-1}{2}\right)^2$ liefert, und man beweist leicht, dass diese Reste, welche in irgend einer Ordnung mit:
\begin{equation*}
a_1,\ \ a_2,\ \ a_3,\ \ \Ddots{3},\ \ a_{\frac{p-1}{2}}
\tag*{(I.)}
\end{equation*}
bezeichnet werden sollen, alle von einander verschieden sind. Es seien ferner:
\begin{equation*}
b_1,\ \ b_2,\ \ b_3,\ \ \Ddots{3},\ \ b_{\frac{p-1}{2}}
\tag*{(II.)}
\end{equation*}
diejenigen Zahlen der Reihe $1$, $2$, $3$, $\Ddots{3}$, $p-1$, welche in (I.) nicht vorkommen. Dies vorausgesetzt, sagt man bekanntlich von einer durch $p$ nicht theilbaren Zahl $q$, sie sei quadratischer Rest oder Nichtrest von $p$, je nachdem der Rest, den $q$ bei der Division durch $p$ lässt, zu (I.) oder zu (II.) gehört, und man beweist ohne Schwierigkeit, dass, je nachdem der erste oder der zweite Fall stattfindet, die Reste von $1^2q$, $2^2q$, $3^2q$, $\Ddots{3}$, $\left(\frac{p-1}{2}\right)^2q$, wenn man von der Ordnung absieht, mit (I.) oder (II.) zusammenfallen\DMark{*)}\PrintNote{L0273-1}{253}{\DMark{*)}\, Disquisitiones arithmeticae. Sect. IV.}.

Man betrachte die Summe:
\[
M=\Dsum\limits_{s=0}^{s=p-1}e^{s^2\frac{2q\pi}{p}\sqrt{-1}},
\]
wo $e$ wie gewöhnlich die Basis der natürlichen Logarithmen bezeichnet. Trennt man das Glied, welches $s=0$ entspricht, von den übrigen, und vereinigt diese paarweise mit Berücksichtigung der evidenten Gleichung:
\[
e^{s^2\frac{2q\pi}{p}\sqrt{-1}}=e^{(p-s)^2\frac{2q\pi}{p}\sqrt{-1}},
\]
so kommt:
\[
M=1+2\Dsum\limits_{s=1}^{s=\frac{p-1}{2}}e^{s^2\frac{2q\pi}{p}\sqrt{-1}},
\]
oder wenn man statt der Zahlen $1^2q$, $2^2q$, $\Ddots{3}$, $\left(\frac{p-1}{2}\right)^2q$ die Reste setzt,%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{274}{XV}{254}\DHead{254}{\footnotesize ÜBER EINE NEUE ANWENDUNG BESTIMMTER INTEGRALE}}%
\Folio{L0274}{Volume I\enspace / \enspace XV}{contents-a}{\PrintNumber{L0274}{254}}%
welche sie bei der Division durch $p$ lassen, welche Veränderung keine andere Folge hat als die, dass man im Exponenten Vielfache von $2\pi\sqrt{-1}$ weglässt, so erhält man:
\[
M=1+2\Dsum\limits_{s=1}^{s=\frac{p-1}{2}}e^{a_s\frac{2\pi}{p}\sqrt{-1}},\quad\text{oder}\quad M=1+2\Dsum\limits_{s=1}^{s=\frac{p-1}{2}}e^{b_s\frac{2\pi}{p}\sqrt{-1}},
\]
je nachdem nämlich $q$ quadratischer Rest oder Nichtrest von $p$ ist. Da offenbar:
\[
\Dsum\limits_{s=1}^{s=\frac{p-1}{2}}e^{a_s\frac{2\pi}{p}\sqrt{-1}}+\Dsum\limits_{s=1}^{s=\frac{p-1}{2}}e^{b_s\frac{2\pi}{p}\sqrt{-1}}=\Dsum\limits_{s=1}^{s=p-1}e^{s\frac{2\pi}{p}\sqrt{-1}}=-1
\]
ist, so lässt sich die im letztern Falle stattfindende Gleichung auch so schreiben:
\[
M=-1-2\Dsum\limits_{s=1}^{s=\frac{p-1}{2}}e^{a_s\frac{2\pi}{p}\sqrt{-1}}.
\]
Beide Fälle sind daher in der Gleichung:
\[
\Dsum\limits_{s=0}^{s=p-1}e^{s^2\frac{2q\pi}{p}\sqrt{-1}}=\delta(1+2\Dsum\limits_{s=1}^{s=\frac{p-1}{2}}e^{a_s\frac{2\pi}{p}\sqrt{-1}})
\]
vereinigt, wenn man unter $\delta$ die positiv oder negativ genommene Einheit versteht, je nachdem $q$ quadratischer Rest oder Nichtrest von $p$ ist. Die Gleichung gilt für jede nicht durch $p$ theilbare Zahl $q$; um den von $q$ unabhängigen, zwischen den Klammern enthaltenen Ausdruck zu erhalten, setze man $q=1$; es ist alsdann $\delta=1$ und folglich:
\[
\Dsum\limits_{s=0}^{s=p-1}e^{s^2\frac{2\pi}{p}\sqrt{-1}}=1+2\Dsum\limits_{s=1}^{s=\frac{p-1}{2}}e^{a_s\frac{2\pi}{p}\sqrt{-1}}.
\]
Der Werth der ersten Seite ergiebt sich sogleich aus den Ausdrücken des vorigen Paragraphen und ist, da $p$ ungerade, $\sqrt{p}$ oder $\sqrt{p}\sqrt{-1}$, je nachdem $p$ die Form $4\mu+1$ oder die Form $4\mu+3$ hat. Beide Werthe sind in dem Ausdrucke $\sqrt{p}(\sqrt{-1})^{\left(\frac{p-1}{2}\right)^2}$ enthalten, und es ist also:
\[
1+2\Dsum\limits_{s=1}^{s=\frac{p-1}{2}}e^{a_s\frac{2\pi}{p}\sqrt{-1}}=\sqrt{p}(\sqrt{-1})^{\left(\frac{p-1}{2}\right)^2}.
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{275}{XV}{255}\DHead{255}{\footnotesize AUF DIE SUMMATION ENDLICHER ODER UNENDLICHER REIHEN.}}%
\Folio{L0275}{Volume I\enspace / \enspace XV}{contents-a}{\PrintNumber{L0275}{255}}%
\noindent Die obige Gleichung wird so:
\[
\Dsum\limits_{s=0}^{s=p-1}e^{s^2\frac{2q\pi}{p}\sqrt{-1}}=\delta\sqrt{p}(\sqrt{-1})^{\left(\frac{p-1}{2}\right)^2}.
\]
Nimmt man jetzt an, $q$ sei ebenfalls eine ungerade Primzahl, so erhält man durch eine blosse Vertauschung:
\[
\Dsum\limits_{t=0}^{t=q-1}e^{t^2\frac{2p\pi}{q}\sqrt{-1}}=\varepsilon\sqrt{q}(\sqrt{-1})^{\left(\frac{q-1}{2}\right)^2},
\]
wo $\varepsilon=+1$ oder $-1$, je nachdem $p$ quadratischer Rest oder Nichtrest von $q$ ist. Werden beide Gleichungen in einander multiplicirt, so kommt:
\[
\Dsum\limits_{t=0}^{t=q-1}\;\;\Dsum\limits_{t=0}^{s=p-1}e^{(q^2s^2+p^2t^2)\frac{2\pi}{pq}\sqrt{-1}}=\delta\varepsilon\sqrt{pq}(\sqrt{-1})^{\left(\frac{p-1}{2}\right)^2+\left(\frac{q-1}{2}\right)^2},
\]
oder was ganz dasselbe ist, indem man $4st\pi\sqrt{-1}$ zum Exponenten von $e$ addirt:
\[
\Dsum\limits_{t=0}^{t=q-1}\;\;\Dsum\limits_{s=0}^{s=p-1}e^{(qs+pt)^2\frac{2\pi}{pq}\sqrt{-1}}=\delta\varepsilon\sqrt{pq}(\sqrt{-1})^{\left(\frac{p-1}{2}\right)^2+\left(\frac{q-1}{2}\right)^2}.
\]
Der Ausdruck $qs+pt$ lässt offenbar bei der Division durch $pq$ innerhalb der Summationsgrenzen nicht zweimal denselben Rest; wären nämlich die Reste, welche $qs+pt$ und $qs'+pt'$ entsprechen, einander gleich, so wäre $q(s-s')+p(t-t')$ durch $pq$ und folglich, da $p$ und $q$ von einander verschiedene Primzahlen bezeichnen, $s-s'$ durch $p$, und $t-t'$ durch $q$ theilbar, was wegen der Grenzen, in welche $s$, $s'$, sowie $t$, $t'$ eingeschlossen sind, nur stattfinden kann, wenn zugleich $s=s'$ und $t=t'$ ist. Die Reste von $qs+pt$ in Bezug auf den Divisor $pq$ sind also $0$, $1$, $2$, $3$, $\Ddots{3}$, $pq-1$, und man kann diese Reste an die Stelle der Werthe setzen, welche $qs+pt$ bei der doppelten Summation successive annimmt, indem durch diese Veränderung bloss Vielfache von $2\pi\sqrt{-1}$ im Exponenten weggeworfen werden. Man erhält so:
\[
\Dsum\limits_{s=0}^{s=pq-1}e^{s^2\frac{2\pi}{pq}\sqrt{-1}}=\delta\varepsilon\sqrt{pq}(\sqrt{-1})^{\left(\frac{p-1}{2}\right)^2+\left(\frac{q-1}{2}\right)^2},
\]
oder wenn man für die erste Seite ihren aus dem vorigen Paragraphen sich ergebenden Werth $\sqrt{pq}(\sqrt{-1})^{\left(\frac{pq-1}{2}\right)^2}$ setzt und den gemeinschaftlichen Factor $\sqrt{pq}$ weglässt:
\[
\delta\varepsilon=(\sqrt{-1})^{\left(\frac{pq-1}{2}\right)^2-\left(\frac{p-1}{2}\right)^2-\left(\frac{q-1}{2}\right)^2}.
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{276}{XV}{256}\DHead{256}{\footnotesize ÜBER EINE NEUE ANWENDUNG BESTIMMTER INTEGRALE.}}%
\Folio{L0276}{Volume I\enspace / \enspace XV}{contents-a}{\PrintNumber{L0276}{256}}%
\noindent Der Exponent von $\sqrt{-1}$ lässt sich in die Form:
\[
\tfrac{1}{2}(p-1)(q-1)+(p-1)(q-1)\left(\frac{(p+1)}{2}\,\frac{(q+1)}{2}-1\right)
\]
bringen, wo der zweite Theil als durch $4$ theilbar weggelassen werden kann. Es ist also:
\[
\delta\varepsilon=(-1)^{\frac{p-1}{2}\frac{q-1}{2}}.
\]
Diese Gleichung enthält das oben erwähnte Reciprocitätsgesetz; denn es folgt aus derselben, dass, wenn $p$ und $q$ beide die Form $4\mu+3$ haben, $\delta=-\varepsilon$, in allen andern Fällen aber $\delta=\varepsilon$ ist.

\DRule%
\par\endgroup%
\Needspace{.49\textheight}\bigskip%
\DMarkPage{L0277}{XVI. Summation by definite integrals}%
\begingroup%
\PrintInfo{\DPage{277}{XVI}{257}\DHead{}{}\DSig{G. Lejeune Dirichlet’s Werke.}{33}}%
\PrintInfo{\DPage{278}{XVI}{258}\DHead{}{}}%
\Folio{L0277}{Volume I\enspace / \enspace XVI}{contents-a}{\PrintNumber{L0277}{257}--\PrintNumber{L0278}{258}}%
\begin{center}
{\Large SUR L’USAGE DES INTÉGRALES DÉFINIES\\
DANS LA SOMMATION DES SÉRIES\\
FINIES OU INFINIES.\par}

\smallskip

{\footnotesize PAR}

\smallskip

M. G. LEJEUNE DIRICHLET.
\end{center}

\smallskip{}

\DBand{\textls{Crelle}, Journal für die reine und angewandte Mathematik, Bd. 17 p. 57---67.}

\smallskip{}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{279}{XVI}{259}\DHead{}{}\DSig{}{33\textsuperscript{*}}}%
\Folio{L0279}{Volume I\enspace / \enspace XVI}{contents-a}{\PrintNumber{L0279}{259}}%
\begin{center}
{\large SUR L’USAGE DES INTÉGRALES DÉFINIES\\
DANS LA SOMMATION DES SÉRIES FINIES OU INFINIES.\par}

{[}Lu à l’Académie des Sciences de Berlin le 25 Juin 1835.{]}

\textls{(Extrait.)}
\end{center}
\DRule

Parmi les conséquences nombreuses et inattendues que M. \textsc{Gauss} a tirées de sa belle théorie des équations binômes, il y en a une qui présente une singularité très remarquable. La lettre $p$ désignant un nombre premier $4m+1$, et $q$ un nombre premier $4m+3$, il résulte de cette théorie que les deux expressions:
\[
s=\Dsum\limits_{i=0}^{i=p-1}\cos\frac{2i^2\pi}{p},\qquad t=\Dsum\limits_{i=0}^{i=q-1}\sin\frac{2i^2\pi}{q}
\]
sont données par ces deux équations du second degré: $s^2=p$, $t^2=q$. On conclut de là $s=\pm\sqrt{p}$, $t=\pm\sqrt{q}$, où il ne s’agit plus que de fixer le signe qui doit être unique dans l’un et l’autre cas, les sommes précédentes étant complètement déterminées. En attribuant des valeurs particulières aux nombres $p$ et $q$, on trouve toujours que c’est le signe supérieur qui doit avoir lieu, mais il est très difficile de prouver la généralité de ce résultat indiqué par l’induction. Dans ses „\textit{Disquisitiones arithmeticae}“ M. \textsc{Gauss} ne s’était pas attaché à lever cette difficulté singulière, mais il y est revenu dans un Mémoire particulier\DMark{*)}\PrintNote{L0279-1}{259}{\DMark{*)}\, Summatio quarumdam serierum singularium. Comment. recent. societ. Gotting. Tom. I.\DMark{\textsuperscript{1})}}\PrintNote{L0279-2}{259}{\DMark{\textsuperscript{1})}\, Gauss Werke, Band II, S. 9. \quad K.} que les géomètres regardent comme une des plus belles productions de ce profond analyste. La méthode dont il y fait usage, consiste à transformer les sommes précédentes, ou plutôt les expressions plus générales qui s’en déduisent, en y remplaçant les nombres premiers $p$ et $q$ par un entier quelconque $n$, en produits de sinus d’arcs équidifférents, produits qui sont très faciles à évaluer et qui ne présentent plus aucune ambiguïté de signe. La difficulté de se rendre bien compte à quoi tient le succès des considérations délicates par%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{280}{XVI}{260}\DHead{260}{\footnotesize SUR L’USAGE DES INTÉGRALES DÉFINIES}}%
\Folio{L0280}{Volume I\enspace / \enspace XVI}{contents-a}{\PrintNumber{L0280}{260}}%
lesquelles l’illustre auteur opère cette ingénieuse transformation, m’ayant fait rechercher, si on ne pourrait pas résoudre la même question sans y recourir, je suis parvenu au théorème suivant qui comprend les sommations précédentes:

„La somme de la série finie ou infinie:
\[
F(\alpha)=c_0+c_1\cos\alpha+c_2\cos2\alpha+\Dcdots{3}
\]
étant connue, on peut toujours exprimer, au moyen de la fonction $F(\alpha)$, les nouvelles séries:
\begin{gather*}
c_0+c_1\cos1^2\cdot\frac{2\pi}{n}+c_2\cos2^2\cdot\frac{2\pi}{n}+\Dcdots{3},\\
c_1\sin1^2\cdot\frac{2\pi}{n}+c_2\sin2^2\cdot\frac{2\pi}{n}+\Dcdots{3},
\end{gather*}
qui ont les mêmes coefficients que la précédente.“

Je me flatte que cette nouvelle manière de parvenir aux résultats si remarquables de M. \textsc{Gauss} pourra avoir quelque intérêt, l’histoire de la théorie des nombres nous montrant par de nombreux exemples, que c’est surtout dans cette partie de la science qu’il y a de l’avantage à envisager la même question sous des points de vue très différents. La méthode de M. \textsc{Gauss} était jusqu’à présent le seul moyen de vaincre la difficulté indiquée et qui consiste dans l’ambiguïté du signe. Celle que M. \textsc{Libri} a donnée, quoique très ingénieuse, ne paraît pas propre à résoudre cette difficulté puisqu’elle fait dépendre les sommes cherchées d’une équation du second degré. Pour faire disparaître l’ambiguïté que cette circonstance fait naître\DMark{*)}\PrintNote{L0280-1}{260}{\DMark{*)}\, Voyez le tome IX du Journal de \textsc{Crelle}, p. 187.}, le savant auteur a recours à l’expression transformée en produit, sans indiquer aucun moyen de parvenir à cette transformée. Mais ce passage de la somme au produit est à lui seul la question tout entière, puisqu’une fois effectué, il dispense de toute autre analyse, l’expression en produit étant du nombre de ceux qu’\textsc{Euler} a déterminés depuis longtemps par les considérations les plus simples.

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 1.
\end{center}

L’analyse dont nous ferons usage, repose sur ces deux théorèmes:

„La constante $c$ remplissant la double condition $0<c\mathrel{\overset{=}{<}}\frac{1}{2}\pi$, et la fonction $f(\beta)$ étant continue depuis $\beta=0$ jusqu’à $\beta=c$, l’intégrale%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{281}{XVI}{261}\DHead{261}{\footnotesize DANS LA SOMMATION DES SÉRIES FINIES OU INFINIES.}}%
\Folio{L0281}{Volume I\enspace / \enspace XVI}{contents-a}{\PrintNumber{L0281}{261}}%
$\displaystyle\int_0^c\frac{\sin(2k+1)\beta}{\sin\beta}f(\beta)d\beta$ convergera vers la limite $\frac{1}{2}\pi f(0)$ pour des valeurs indéfiniment croissantes de l’entier positif $k$.“

„Les constantes $b$ et $c$ étant telles qu’on ait $0<b<c\mathrel{\overset{=}{<}}\frac{1}{2}\pi$, et la fonction $f(\beta)$ étant supposée continue depuis $\beta=b$ jusqu’à $\beta=c$, l’intégrale $\displaystyle\int_b^c\frac{\sin(2k+1)\beta}{\sin\beta}f(\beta)d\beta$ convergera dans la même circonstance vers la limite zéro.“

Ces théorèmes se démontrent facilement, comme je l’ai fait voir dans un précédent Mémoire\DMark{*)}\PrintNote{L0281-1}{261}{\DMark{*)}\, Voyez le Journal de \textsc{Crelle} tome IV p. 157 ou le „Repertorium der Physik von \textsc{Dove} und \textsc{Moser}“, où la même démonstration est simplifiée à quelques égards.\DMark{\textsuperscript{1})}}\PrintNote{L0281-2}{261}{\DMark{\textsuperscript{1})}\, S. 117 und 133 dieser Ausgabe von G. Lejeune Dirichlet’s Werken. \quad K.}, lorsqu’on suppose d’abord la fonction $f(\beta)$ toujours croissante, ou toujours décroissante entre les limites de l’intégration. Pour passer ensuite au cas général où cette fonction présente plusieurs maxima et minima entre ces limites, il suffit de décomposer les intégrales en d’autres entre les limites desquelles la fonction $f(\beta)$ n’est plus alternativement croissante et décroissante.

Au moyen de ces théorèmes on détermine facilement la limite vers laquelle converge l’intégrale:
\[
\int_0^a\frac{\sin(2k+1)\beta}{\sin\beta}f(\beta)d\beta,
\]
$a$ désignant une constante positive quelconque, et la fonction $f(\beta)$ étant continue depuis $\beta=0$ jusqu’à $\beta=a$. Soit $l\pi$ le plus grand multiple de $\pi$ contenu dans $a$, l’intégrale précédente sera la somme de celles-ci:
\[
\int_0^{l\pi}\frac{\sin(2k+1)\beta}{\sin\beta}f(\beta)d\beta,\quad\int_{l\pi}^a\frac{\sin(2k+1)\beta}{\sin\beta}f(\beta)d\beta.
\]

La première étant décomposée en $2l$ autres prises entre les limites:
\[
0\text{ et }\tfrac{1}{2}\pi,\quad\tfrac{1}{2}\pi\text{ et }2\pdot\tfrac{1}{2}\pi,\quad2\pdot\tfrac{1}{2}\pi\text{ et }3\pdot\tfrac{1}{2}\pi,\quad\Ddots{3},\quad(2l-1)\pdot\tfrac{1}{2}\pi\text{ et }2l\pdot\tfrac{1}{2}\pi,
\]
si dans ces nouvelles intégrales l’on écrit au lieu de $\beta$:
\[
\beta,\quad\pi-\beta,\quad\pi+\beta,\quad2\pi-\beta,\quad\Ddots{3},\quad l\pi-\beta,
\]
et si l’on transforme ensuite les intégrales dont le rang est un nombre pair,%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{282}{XVI}{262}\DHead{262}{\footnotesize SUR L’USAGE DES INTÉGRALES DÉFINIES}}%
\Folio{L0282}{Volume I\enspace / \enspace XVI}{contents-a}{\PrintNumber{L0282}{262}}%
d’après la formule:
\[
\int_g^h\psi(\beta)d\beta=-\int_h^g\psi(\beta)d\beta,
\]
toutes ces intégrales s’étendront depuis $\beta=0$ jusqu’à $\beta=\frac{1}{2}\pi$. En les réunissant donc et ayant égard à ce que $k$ est un entier, il viendra:
\[
\int_0^{\frac{1}{2}\pi}[f(\beta)+f(\pi-\beta)+f(\pi+\beta)+\Dcdots{3}+f((l-1)\pi+\beta)+f(l\pi-\beta)]\,\frac{\sin(2k+1)\beta}{\sin\beta}d\beta,
\]
expression qui, d’après le premier des théorèmes précédents, convergera pour des valeurs croissantes de $k$ vers cette limite:
\[
\pi(\tfrac{1}{2}f(0)+f(\pi)+f(2\pi)+\Dcdots{3}+\tfrac{1}{2}f(l\pi)).
\]

La seconde intégrale:
\[
\int_{l\pi}^a\frac{\sin(2k+1)\beta}{\sin\beta}f(\beta)d\beta,
\]
évidemment nulle lorsque $a=l\pi$, devient généralement:
\[
\int_0^{a-l\pi}\frac{\sin(2k+1)\beta}{\sin\beta}f(l\pi+\beta)d\beta,
\]
en y remplaçant $\beta$ par $l\pi+\beta$. Lorsque $a-l\pi$ ne surpasse pas $\frac{1}{2}\pi$, il résulte du premier théorème qu’elle converge vers la limite $\frac{1}{2}\pi f(l\pi)$; dans le cas où $a-l\pi$ est compris entre $\frac{1}{2}\pi$ et $\pi$, on décomposera l’intégrale précédente en deux autres prises l’une depuis $\beta=0$ jusqu’à $\beta=\frac{1}{2}\pi$, l’autre depuis $\beta=\frac{1}{2}\pi$ jusqu’à $\beta=a-l\pi$. La première deviendra toujours $\frac{1}{2}\pi f(l\pi)$ pour $k=\infty$, tandis que la seconde qui, par le changement de $\beta$ en $\pi-\beta$, prend la forme:
\[
\int_{(l+1)\pi-a}^{\frac{1}{2}\pi}\frac{\sin(2k+1)\beta}{\sin\beta}f((l+1)\pi-\beta)d\beta,
\]
converge vers la limite zéro en vertu du second théorème.

En réunissant ce qui précède, on voit que l’intégrale:
\[
\int_0^a\frac{\sin(2k+1)\beta}{\sin\beta}f(\beta)d\beta,
\]
lorsque l’entier positif $k$ qu’elle renferme devient infini, prend toujours cette valeur:
\[
\pi(\tfrac{1}{2}f(0)+f(\pi)+f(2\pi)+\Dcdots{3}+f(l\pi))=\tfrac{1}{2}\pi f(0)+\pi\Dsum\limits_{s=1}^{s=l}f(s\pi),
\]
$l\pi$ désignant le plus grand multiple de $\pi$ contenu dans $a$. Il n’y a d’exception que lorsque $a$ est un multiple exact de $\pi$, le dernier terme $\pi f(l\pi)$ devant, dans ce cas, être réduit à la moitié de sa valeur.%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{283}{XVI}{263}\DHead{263}{\footnotesize DANS LA SOMMATION DES SÉRIES FINIES OU INFINIES.}}%
\Folio{L0283}{Volume I\enspace / \enspace XVI}{contents-a}{\PrintNumber{L0283}{263}}%
\par\Needspace{6\baselineskip}%
\begin{center}
\S. 2.
\end{center}

Considérons les deux intégrales:
\[
\int_{-\infty}^{\infty}\cos(\alpha^2)d\alpha=a,\qquad\int_{-\infty}^{\infty}\sin(\alpha^2)d\alpha=b\DMark{*)}.
\]\PrintNote{L0283-1}{263}{\DMark{*)}\, Il n’est peut-être pas inutile de prévenir une difficulté que l’emploi de ces deux intégrales pourrait faire naître. Quelques auteurs ont énoncé qu’une intégrale prise entre des limites infinies devient nécessairement indéterminée, lorsque la fonction sous le signe ne s’évanouit pas à ces deux limites. Les intégrales que nous considérons ne satisfont pas à cette condition et sont néanmoins complètement déterminées, comme on le voit sur le champ en les mettant sous cette autre forme:
\[
\int_0^{\infty}\frac{\cos\beta}{\sqrt{\beta}}d\beta,\ \int_0^{\infty}\frac{\sin\beta}{\sqrt{\beta}}d\beta.
\]
Il résulte de là que les intégrales $\int\cos(\alpha^2)\,d\alpha$, $\int\sin(\alpha^2)\,d\alpha$, prises depuis $\alpha=-p$ jusqu’à $\alpha=p$, convergent l’une et l’autre vers une limite fixe, lorsque la quantité positive $p$ croît indéfiniment, soit que cette augmentation se fasse d’une manière continue, soit qu’elle ait lieu, comme dans ce qui va suivre, par sauts et suivant une loi quelconque. Il n’en serait pas de même pour l’intégrale $\int\cos\alpha\,d\alpha$, qu’on suppose quelquefois égale à zéro, et qui est essentiellement indéterminée, du moins tant qu’on la considère en elle-même.}

Quoiqu’on sache qu’on a $a=\sqrt{\tfrac{1}{2}\pi}$, $b=\sqrt{\tfrac{1}{2}\pi}$, nous n’avons pas besoin de supposer connues les valeurs de ces deux constantes qui se présentent d’elles-mêmes dans l’analyse que nous allons développer. Si l’on pose dans la première intégrale $\alpha=\beta+g$, $\beta$ désignant une nouvelle variable et $g$ étant une constante réelle quelconque, il viendra:
\[
\int_{-\infty}^{\infty}\cos(\beta+g)^2d\beta=\int_{-\infty}^{\infty}\cos(\beta^2+g^2)\cos2g\beta\pdot d\beta-\int_{-\infty}^{\infty}\sin(\beta^2+g^2)\sin2g\beta\pdot d\beta=a.
\]
La seconde intégrale étant évidemment nulle, cette équation prendra la forme:
\[
\cos(g^2)\int_{-\infty}^{\infty}\cos(\beta^2)\cos2g\beta\pdot d\beta-\sin(g^2)\int_{-\infty}^{\infty}\sin(\beta^2)\cos2g\beta\pdot d\beta=a.
\]
On trouve d’une manière toute semblable:
\[
\sin(g^2)\int_{-\infty}^{\infty}\cos(\beta^2)\cos2g\beta\pdot d\beta+\cos(g^2)\int_{-\infty}^{\infty}\sin(\beta^2)\cos2g\beta\pdot d\beta=b.
\]
En éliminant successivement chacune de ces deux intégrales, on aura ces équations connues:
\begin{align*}
\int_{-\infty}^{\infty}\cos(\beta^2)\cos2g\beta\pdot d\beta&=a\cos(g^2)+b\sin(g^2),\\
\int_{-\infty}^{\infty}\sin(\beta^2)\cos2g\beta\pdot d\beta&=b\cos(g^2)-a\sin(g^2).
\end{align*}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{284}{XVI}{264}\DHead{264}{\footnotesize SUR L’USAGE DES INTÉGRALES DÉFINIES}}%
\Folio{L0284}{Volume I\enspace / \enspace XVI}{contents-a}{\PrintNumber{L0284}{264}}%
Si l’on pose:
\[
\beta=\tfrac{1}{2}\alpha\sqrt{\frac{n}{2\pi}},\qquad g=i\sqrt{\frac{2\pi}{n}},
\]
$\alpha$ étant une nouvelle variable, et $n$ et $i$ désignant des constantes positives que l’on considérera comme des entiers dans ce qui va suivre, il viendra:
\begin{gather*}
\int_{-\infty}^{\infty}\cos\left(\frac{n\alpha^2}{8\pi}\right)\cos i\alpha\,d\alpha=2\sqrt{\frac{2\pi}{n}}\cdot\left(a\cos\frac{2i^2\pi}{n}+b\sin\frac{2i^2\pi}{n}\right),\\
\int_{-\infty}^{\infty}\sin\left(\frac{n\alpha^2}{8\pi}\right)\cos i\alpha\,d\alpha=2\sqrt{\frac{2\pi}{n}}\cdot\left(b\cos\frac{2i^2\pi}{n}-a\sin\frac{2i^2\pi}{n}\right).
\end{gather*}
Cela posé, soit:
\begin{equation*}
\tag*{(1)}
F(\alpha)=c_0+c_1\cos\alpha+c_2\cos2\alpha+\Dcdots{3}=\Dsum c_i\cos i\alpha
\end{equation*}
une série de cosinus finie ou infinie. On suppose seulement que lorsque la série se prolonge à l’infini, elle est convergente et exprime une fonction continue de $\alpha$. Les équations précédentes étant multipliées par $c_i$, si l’on somme ensuite entre les mêmes limites que dans l’équation (1), on aura:
\begin{equation*}
\tag*{(2)}
\left\{\begin{aligned}
&\int_{-\infty}^{\infty}\cos\frac{n\alpha^2}{8\pi}F(\alpha)d\alpha=2\sqrt{\frac{2\pi}{n}}(aG+bH),\\
&\int_{-\infty}^{\infty}\sin\frac{n\alpha^2}{8\pi}F(\alpha)d\alpha=2\sqrt{\frac{2\pi}{n}}(bG-aH),
\end{aligned}\right.
\end{equation*}
où j’ai fait pour abréger:
\begin{equation*}
\tag*{(3)}
\Dsum c_i\cos\frac{2i^2\pi}{n}=G,\qquad\Dsum c_i\sin\frac{2i^2\pi}{n}=H.
\end{equation*}
Pour obtenir les intégrales précédentes, on les supposera d’abord prises depuis $\alpha=-(4k+1)\pi$ jusqu’à $\alpha=(4k+1)\pi$, $k$ désignant un nombre entier positif quelconque que l’on considérera ensuite comme infini. Chacune de ces deux intégrales étant décomposée en $4k+1$ nouvelles intégrales dont les limites résultent des expressions $(2h-1)\pi$ et $(2h+1)\pi$, en attribuant à $h$ toutes les valeurs entières depuis $h=-2k$ jusqu’à $h=2k$, si l’on pose ensuite $\beta=2h\pi+\gamma$ dans chacune de ces nouvelles intégrales, en observant qu’on a, d’après l’équation (1), $F(2h\pi+\gamma)=F(\gamma)$, il viendra:
\[
\int_{-\pi}^{+\pi}d\gamma F(\gamma)\Dsum\cos\frac{n}{8\pi}(\gamma+2h\pi)^2,\quad\int_{-\pi}^{+\pi}d\gamma F(\gamma)\Dsum\sin\frac{n}{8\pi}(\gamma+2h\pi)^2,
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{285}{XVI}{265}\DHead{265}{\footnotesize DANS LA SOMMATION DES SÉRIES FINIES OU INFINIES.}\DSig{G. Lejeune Dirichlet’s Werke.}{34}}%
\Folio{L0285}{Volume I\enspace / \enspace XVI}{contents-a}{\PrintNumber{L0285}{265}}%
\noindent les sommations s’étendant depuis $h=-2k$ jusqu’à $h=2k$. En réunissant les termes de la première somme qui correspondent à des valeurs opposées de $h$, cette somme prendra cette autre forme:
\begin{gather*}
\cos\frac{n\gamma^2}{8\pi}+\Dsum\limits_{h=1}^{h=2k}\biggl(\cos\frac{n}{8\pi}(\gamma+2h\pi)^2+\cos\frac{n}{8\pi}(\gamma-2h\pi)^2\biggr)\\
=\cos\frac{n\gamma^2}{8\pi}+2\Dsum\limits_{h=1}^{h=2k}\cos\frac{n}{8\pi}(\gamma^2+4h^2\pi^2)\cos\frac{hn\gamma}{2}.
\end{gather*}
Le facteur $\cos\frac{n}{8\pi}(\gamma^2+4h^2\pi^2)$ n’a évidemment que deux valeurs différentes, à savoir:
\[
\cos\left(\frac{n\gamma^2}{8\pi}\right)\quad\text{ou}\quad\cos\left(\frac{n\gamma^2}{8\pi}+\frac{n\pi}{2}\right),
\]
selon que $h$ est pair ou impair, puisque $h^2$, dans le premier cas, a la forme $4\mu$ et, dans le second, celle-ci: $4\mu+1$. Il viendra donc en réunissant séparément les termes pour lesquels $h$ est pair et ceux où $h$ est impair:
\begin{gather*}
\cos\frac{n\gamma^2}{8\pi}(1+2\cos n\gamma+2\cos2n\gamma+\Dcdots{3}+2\cos kn\gamma)\\
+\cos\left(\tfrac{1}{2}n\pi+\frac{n\gamma^2}{8\pi}\right)[2\cos\tfrac{1}{2}n\gamma+2\cos3(\tfrac{1}{2}n\gamma)+\Dcdots{3}+2\cos(2k-1)(\tfrac{1}{2}n\gamma)].
\end{gather*}
En substituant pour ces deux séries les expressions connues:
\[
\frac{\sin(2k+1)\frac{1}{2}n\gamma}{\sin\frac{1}{2}n\gamma},\quad\frac{\sin(4k+1)\frac{1}{4}n\gamma}{\sin\frac{1}{4}n\gamma}-\frac{\sin(2k+1)\frac{1}{2}n\gamma}{\sin\frac{1}{2}n\gamma},
\]
il viendra:
\[
\frac{\sin(4k+1)\frac{1}{4}n\gamma}{\sin\frac{1}{4}n\gamma}\cos\left(\tfrac{1}{2}n\pi+\frac{n\gamma^2}{8\pi}\right)+\frac{\sin(2k+1)\frac{1}{2}n\gamma}{\sin\frac{1}{2}n\gamma}\left[\cos\frac{n\gamma^2}{8\pi}-\cos\left(\tfrac{1}{2}n\pi+\frac{n\gamma^2}{8\pi}\right)\right].
\]
La somme que la seconde intégrale renferme, est pareillement:
\[
\frac{\sin(4k+1)\frac{1}{4}n\gamma}{\sin\frac{1}{4}n\gamma}\sin\left(\tfrac{1}{2}n\pi+\frac{n\gamma^2}{8\pi}\right)+\frac{\sin(2k+1)\frac{1}{2}n\gamma}{\sin\frac{1}{2}n\gamma}\left[\sin\frac{n\gamma^2}{8\pi}-\sin\left(\tfrac{1}{2}n\pi+\frac{n\gamma^2}{8\pi}\right)\right].
\]
Ces expressions ayant la même valeur pour $\gamma$ et pour $-\gamma$, et la même circonstance ayant lieu pour $F(\gamma)$ en vertu de l’équation (1), il est permis de n’étendre les intégrations que depuis $\gamma=0$ jusqu’à $\gamma=\pi$, et de doubler les résultats. On trouve ainsi ces deux expressions:%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{286}{XVI}{266}\DHead{266}{\footnotesize SUR L’USAGE DES INTÉGRALES DÉFINIES}}%
\Folio{L0286}{Volume I\enspace / \enspace XVI}{contents-a}{\PrintNumber{L0286}{266}}%
\begin{gather*}
2\int_0^{\pi}\frac{\sin(4k+1)\frac{1}{4}n\gamma}{\sin\frac{1}{4}n\gamma}\cos\left(\tfrac{1}{2}n\pi+\frac{n\gamma^2}{8\pi}\right)F(\gamma)d\gamma\\
+2\int_0^{\pi}\frac{\sin(2k+1)\frac{1}{2}n\gamma}{\sin\frac{1}{2}n\gamma}\left[\cos\frac{n\gamma^2}{8\pi}-\cos\left(\tfrac{1}{2}n\pi+\frac{n\gamma^2}{8\pi}\right)\right]F(\gamma)d\gamma,\\
2\int_0^{\pi}\frac{\sin(4k+1)\frac{1}{4}n\gamma}{\sin\frac{1}{4}n\gamma}\sin\left(\tfrac{1}{2}n\pi+\frac{n\gamma^2}{8\pi}\right)F(\gamma)d\gamma\\
+2\int_0^{\pi}\frac{\sin(2k+1)\frac{1}{2}n\gamma}{\sin\frac{1}{2}n\gamma}\left[\sin\frac{n\gamma^2}{8\pi}-\sin\left(\tfrac{1}{2}n\pi+\frac{n\gamma^2}{8\pi}\right)\right]F(\gamma)d\gamma.
\end{gather*}
Si l’on pose $\frac{1}{4}n\gamma=\beta$ dans la première et dans la troisième intégrale, et $\frac{1}{2}n\gamma=\beta$ dans la seconde et la quatrième, ces expressions prennent la forme:
\begin{gather*}
\frac{8}{n}\int_0^{\frac{n\pi}{4}}\frac{\sin(4k+1)\beta}{\sin\beta}\cos\left(\tfrac{1}{2}n\pi+\frac{2\beta^2}{n\pi}\right)F\left(\frac{4\beta}{n}\right)d\beta\\
+\frac{4}{n}\int_0^{\frac{n\pi}{2}}\frac{\sin(2k+1)\beta}{\sin\beta}\left[\cos\frac{\beta^2}{2n\pi}-\cos\left(\tfrac{1}{2}n\pi+\frac{\beta^2}{2n\pi}\right)\right]F\left(\frac{2\beta}{n}\right)d\beta,\\
\frac{8}{n}\int_0^{\frac{n\pi}{4}}\frac{\sin(4k+1)\beta}{\sin\beta}\sin\left(\tfrac{1}{2}n\pi+\frac{2\beta^2}{n\pi}\right)F\left(\frac{4\beta}{n}\right)d\beta\\
+\frac{4}{n}\int_0^{\frac{n\pi}{2}}\frac{\sin(2k+1)\beta}{\sin\beta}\left[\sin\frac{\beta^2}{2n\pi}-\sin\left(\tfrac{1}{2}n\pi+\frac{\beta^2}{2n\pi}\right)\right]F\left(\frac{2\beta}{n}\right)d\beta.
\end{gather*}

Les limites de ces expressions correspondant à $k=\infty$ résultent immédiatement du théorème énoncé à la fin du premier paragraphe; en substituant ces valeurs dans les équations (2) et multipliant par $\frac{1}{2}\sqrt{\frac{n}{2\pi}}$, il viendra:
\begin{align*}
aG+bH&=\sqrt{\frac{\pi}{2n}}\cdot\left(1+\cos\frac{n\pi}{2}\right)F(0)+4\sqrt{\frac{\pi}{2n}}\cdot\Dsum\cos\left(\frac{n\pi}{2}+\frac{2s^2\pi}{n}\right)F\left(\frac{4s\pi}{n}\right)\\
&\quad+2\sqrt{\frac{\pi}{2n}}\cdot\Dsum\left[\cos\frac{s^2\pi}{2n}-\cos\left(\frac{n\pi}{2}+\frac{s^2\pi}{2n}\right)\right]F\left(\frac{2s\pi}{n}\right),\\
bG-aH&=\sqrt{\frac{\pi}{2n}}\cdot\sin\frac{n\pi}{2}F(0)+4\sqrt{\frac{\pi}{2n}}\cdot\Dsum\sin\left(\frac{n\pi}{2}+\frac{2s^2\pi}{n}\right)F\left(\frac{4s\pi}{n}\right)\\
&\quad+2\sqrt{\frac{\pi}{2n}}\cdot\Dsum\left[\sin\frac{s^2\pi}{2n}-\sin\left(\frac{n\pi}{2}+\frac{s^2\pi}{2n}\right)\right]F\left(\frac{2s\pi}{n}\right).
\end{align*}
Dans chacune de ces deux équations la première somme s’étend depuis $s=1$ jusqu’au plus grand entier contenu dans $\frac{1}{4}n$, la seconde depuis $s=1$, jusqu’au%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{287}{XVI}{267}\DHead{267}{\footnotesize DANS LA SOMMATION DES SÉRIES FINIES OU INFINIES.}\DSig{}{34\textsuperscript{*}}}%
\Folio{L0287}{Volume I\enspace / \enspace XVI}{contents-a}{\PrintNumber{L0287}{267}}%
plus grand entier contenu dans $\frac{1}{2}n$, le dernier terme de la seconde somme devant être réduit à moitié lorsque $\frac{1}{2}n$ est un nombre entier, et la même chose ayant lieu pour la première lorsque $\frac{1}{4}n$ est aussi un entier.

Pour déduire de ces équations les sommations dont il a été question dans le préambule de ce Mémoire, supposons la série (1) composée de $n$ termes et tous ses coefficients égaux à l’unité. On aura alors:
\[F(\alpha)=1+\cos\alpha+\cos2\alpha+\Dcdots{3}+\cos(n-1)\alpha=\frac{1}{2}+\frac{\sin(n-\frac{1}{2})\alpha}{2\sin\frac{1}{2}\alpha},\]
et la fonction $F\left(\frac{2t\pi}{n}\right)$ sera évidemment nulle, lorsque $t$ est un nombre entier \textit{non-divisible} par $n$. Il résulte de là, en ayant égard aux limites des sommations précédentes, que tous leurs termes disparaissent, et comme on a aussi $F(0)=n$, il viendra simplement:
\[aG+bH=(1+\cos\tfrac{1}{2}n\pi)\cdot\sqrt{\tfrac{1}{2}n\pi},\quad bG-aH=\sin\tfrac{1}{2}n\pi\cdot\sqrt{\tfrac{1}{2}n\pi}.\]
Pour déterminer les deux quantités $a$ et $b$, indépendantes de $n$, il suffira de donner à $n$ une valeur particulière. Posant par exemple $n=1$, on aura $G=1$, $H=0$, et les équations précédentes deviendront $a=\sqrt{\frac{1}{2}\pi}$, $b=\sqrt{\frac{1}{2}\pi}$. On a donc généralement, quel que soit $n$:
\[G+H=(1+\cos\tfrac{1}{2}n\pi)\cdot\sqrt{n},\quad G-H=\sin\tfrac{1}{2}n\pi\cdot\sqrt{n},\]
et par conséquent:
\[G=\tfrac{1}{2}(1+\cos\tfrac{1}{2}n\pi+\sin\tfrac{1}{2}n\pi)\sqrt{n},\quad H=\tfrac{1}{2}(1+\cos\tfrac{1}{2}n\pi-\sin\tfrac{1}{2}n\pi)\sqrt{n}.\]
En attribuant successivement à $n$ ces 4 formes: $4\mu$, $4\mu+1$, $4\mu+2$, $4\mu+3$, et remettant pour $G$ et $H$ les séries que ces lettres représentent d’après les équations (3), on aura:
\begin{align*}
&\Dsum\cos\frac{2i^2\pi}{n}=\sqrt{n}, &&\Dsum\sin\frac{2i^2\pi}{n}=\sqrt{n}, &&n=4\mu,\\
&\Dsum\cos\frac{2i^2\pi}{n}=\sqrt{n}, &&\Dsum\sin\frac{2i^2\pi}{n}=0, &&n=4\mu+1,\\
&\Dsum\cos\frac{2i^2\pi}{n}=0, &&\Dsum\sin\frac{2i^2\pi}{n}=0, &&n=4\mu+2,\\
&\Dsum\cos\frac{2i^2\pi}{n}=0, &&\Dsum\sin\frac{2i^2\pi}{n}=\sqrt{n}, &&n=4\mu+3,
\end{align*}
les sommations s’étendant depuis $i=0$ jusqu’à $i=n-1$.%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{288}{XVI}{268}\DHead{268}{\footnotesize SUR L’USAGE DES INTÉGRALES DÉFINIES}}%
\Folio{L0288}{Volume I\enspace / \enspace XVI}{contents-a}{\PrintNumber{L0288}{268}}%
\par\Needspace{6\baselineskip}%
\begin{center}\S. 3.\end{center}

Je ne terminerai pas cet extrait, sans avoir rappelé les considérations extrêmement simples par lesquelles M. \textsc{Gauss}, dans le Mémoire déjà cité, a déduit des expressions précédentes, la loi de réciprocité qui existe entre deux nombres premiers impairs quelconques.

Le nombre premier impair $p$ étant considéré comme diviseur, le reste provenant d’un carré quelconque non-divisible par $p$, sera évidemment compris parmi ceux que donne la série:
\[1^2,\quad 2^2,\quad 3^2,\quad\Ddots{3},\quad\left(\frac{p-1}{2}\right)^2;\]
et l’on prouve facilement que ces restes que je désignerai par:
\begin{equation*}\tag*{(I)}
a_1,\quad a_2,\quad a_3,\quad\Ddots{3},\quad a_{\frac{p-1}{2}},
\end{equation*}
pris dans un ordre quelconque, sont tous différents entre eux. Soient encore:
\begin{equation*}\tag*{(II)}
b_1,\quad b_2,\quad b_3,\quad\Ddots{3},\quad b_{\frac{p-1}{2}}
\end{equation*}
ceux des nombres $1$, $2$, $3$, \Ddots{3}, $p-1$ que la série (I) ne renferme pas. Cela posé, le nombre quelconque $q$ non-divisible par $p$, est dit résidu ou non-résidu quadratique par rapport au diviseur $p$, selon que le reste de $q$ appartient à la série (I) ou à la série (II), et l’on s’assure facilement que les restes de:
\[1^2\pdot q,\quad 2^2\pdot q,\quad 3^2\pdot q,\quad\Ddots{3},\quad\left(\frac{p-1}{2}\right)^2q,\]
abstraction faite de l’ordre, coïncident avec (I) ou (II), selon que le premier ou le second de ces deux cas a lieu\DMark{*)}\PrintNote{L0288-1}{268}{\DMark{*)}\, Disquisitiones arithmeticae. Sect. IV.}.

Considérons la somme $\Dsum\limits_{s=0}^{s=p-1}e^{s^2\pdot\frac{2\pi}{p}\sqrt{-1}}$, dans laquelle $e$ désigne à l’ordinaire la base des logarithmes népériens. Comme $p$ est impair, il résulte des expressions du paragraphe précédent que cette somme est $\sqrt{p}$ ou $\sqrt{p}\pdot\sqrt{-1}$ selon que $p$ a la forme $4\mu+1$ ou celle-ci: $4\mu+3$. Cette double valeur étant donnée par la formule unique $\sqrt{p}(\sqrt{-1})^{\left(\frac{p-1}{2}\right)^2}$, on aura:
\[\Dsum\limits_{s=0}^{s=p-1}e^{s^2\pdot\frac{2\pi}{p}\sqrt{-1}}=\sqrt{p}(\sqrt{-1})^{\left(\frac{p-1}{2}\right)^2}.\]
Si l’on met à part le premier terme et que l’on réunisse deux à deux les termes correspondant à $s$ et à $p-s$, en ayant égard à l’équation évidente:
\[e^{s^2\pdot\frac{2\pi}{p}\sqrt{-1}}=e^{(p-s)^2\frac{2\pi}{p}\sqrt{-1}},\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{289}{XVI}{269}\DHead{269}{\footnotesize DANS LA SOMMATION DES SÉRIES FINIES OU INFINIES.}}%
\Folio{L0289}{Volume I\enspace / \enspace XVI}{contents-a}{\PrintNumber{L0289}{269}}%
\noindent il viendra:
\[1+2\Dsum\limits_{s=1}^{s=\frac{p-1}{2}}e^{s^2\pdot\frac{2\pi}{p}\sqrt{-1}}=\sqrt{p}(\sqrt{-1})^{\left(\frac{p-1}{2}\right)^2},\]
ou ce qui revient au même, en rejetant les multiples de $2\pi\sqrt{-1}$ dans l’exposant:
\[1+2\Dsum\limits_{s=1}^{s=\frac{p-1}{2}}e^{a_s\cdot\frac{2\pi}{p}\sqrt{-1}}=\sqrt{p}(\sqrt{-1})^{\left(\frac{p-1}{2}\right)^2}.\]
On a pareillement:
\[P=\Dsum\limits_{s=0}^{s=p-1}e^{s^2\cdot\frac{2q\pi}{p}\sqrt{-1}}=1+2\Dsum\limits_{s=1}^{s=\frac{p-1}{2}}e^{s^2\cdot\frac{2q\pi}{p}\sqrt{-1}},\]
et comme les restes de la série $1^2\pdot q$, $2^2\pdot q$, $3^2\pdot q$, \Ddots{3}, $\left(\frac{p-1}{2}\right)^2\cdot q$, coïncident avec (I) ou (II), selon que $q$ est ou n’est pas résidu quadratique par rapport à $p$, on a respectivement dans ces deux cas, en négligeant toujours les multiples de $2\pi\sqrt{-1}$ dans l’exposant:
\[P=1+2\Dsum\limits_{s=1}^{s=\frac{p-1}{2}}e^{a_s\cdot\frac{2\pi}{p}\sqrt{-1}}\quad\text{ou}\quad P=1+2\Dsum\limits_{s=1}^{s=\frac{p-1}{2}}e^{b_s\cdot\frac{2\pi}{p}\sqrt{-1}},\]
expressions dont la seconde, en vertu de l’équation évidente:
\[\Dsum\limits_{s=1}^{s=\frac{p-1}{2}}e^{a_s\cdot\frac{2\pi}{p}\sqrt{-1}}+\Dsum\limits_{s=1}^{s=\frac{p-1}{2}}e^{b_s\cdot\frac{2\pi}{p}\sqrt{-1}}=\Dsum\limits_{s=1}^{s=p-1}e^{s\cdot\frac{2\pi}{p}\sqrt{-1}}=-1,\]
se change en:
\[P=-1-2\Dsum\limits_{s=1}^{s=\frac{p-1}{2}}e^{a_s\cdot\frac{2\pi}{p}\sqrt{-1}}.\]
Si donc l’on désigne par $\delta$ l’unité prise positivement ou négativement selon que $q$ est ou n’est pas résidu quadratique par rapport à $p$, on aura l’équation qui comprend les deux cas:
\[\Dsum\limits_{s=0}^{s=p-1}e^{s^2\cdot\frac{2q\pi}{p}\sqrt{-1}}=\delta\left(1+2\Dsum\limits_{s=1}^{s=\frac{p-1}{2}}e^{a_s\cdot\frac{2\pi}{p}\sqrt{-1}}\right)=\delta\sqrt{p}(\sqrt{-1})^{\left(\frac{p-1}{2}\right)^2}.\]
Si l’on suppose que $q$ est aussi un nombre premier impair, on aura par une simple permutation:
\[\Dsum\limits_{t=0}^{t=q-1}e^{t^2\cdot\frac{2p\pi}{q}\sqrt{-1}}=\varepsilon\sqrt{q}(\sqrt{-1})^{\left(\frac{q-1}{2}\right)^2},\]
où $\varepsilon=+1$ ou $=-1$, selon que $p$ est ou n’est pas résidu quadratique de $q$.%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{290}{XVI}{270}\DHead{270}{\footnotesize SUR L’USAGE DES INTÉGRALES DÉFINIES.}}%
\Folio{L0290}{Volume I\enspace / \enspace XVI}{contents-a}{\PrintNumber{L0290}{270}}%
En multipliant les équations précédentes entre elles, il viendra:
\[\Dsum\limits_{t=0}^{t=q-1}\;\Dsum\limits_{s=0}^{s=p-1}e^{(q^2s^2+p^2t^2)\frac{2\pi}{pq}\sqrt{-1}}=\delta\varepsilon\sqrt{pq}(\sqrt{-1})^{\left(\frac{p-1}{2}\right)^2+\left(\frac{q-1}{2}\right)^2},\]
ou ce qui est la même chose, en ajoutant $4st\pi\sqrt{-1}$ à l’exposant:
\[\Dsum\limits_{t=0}^{t=q-1}\;\Dsum\limits_{s=0}^{s=p-1}e^{(qs+pt)^2\frac{2\pi}{pq}\sqrt{-1}}=\delta\varepsilon\sqrt{pq}(\sqrt{-1})^{\left(\frac{p-1}{2}\right)^2+\left(\frac{q-1}{2}\right)^2}.\]
Il est facile de voir qu’entre les limites de la double sommation $qs+pt$ ne saurait donner deux fois le même reste par rapport au diviseur $pq$; car si les restes provenant de $qs+pt$ et de $qs'+pt'$ étaient égaux, $q(s-s')+p(t-t')$ serait divisible par $pq$, ce qui exige, $s$, $s'$ étant compris entre $0$ et $p-1$, et $t$, $t'$ entre $0$ et $q-1$, qu’on ait à la fois $s=s'$, $t=t'$. Ces restes seront donc $0$, $1$, $2$, \Ddots{3}, $pq-1$, et l’on pourra les mettre à la place de la série de valeurs fournies par l’expression $qs+pt$, ce changement consistant évidemment à négliger des multiples de $2\pi\sqrt{-1}$ dans l’exposant. On aura ainsi:
\[\Dsum\limits_{s=0}^{s=pq-1}e^{s^2\cdot\frac{2\pi}{pq}\sqrt{-1}}=\delta\varepsilon\sqrt{pq}(\sqrt{-1})^{\left(\frac{p-1}{2}\right)^2+\left(\frac{q-1}{2}\right)^2},\]
ou en remplaçant le premier membre par sa valeur qui résulte des expressions du paragraphe précédent:
\[\sqrt{pq}(\sqrt{-1})^{\left(\frac{pq-1}{2}\right)^2}=\delta\varepsilon\sqrt{pq}(\sqrt{-1})^{\left(\frac{p-1}{2}\right)^2+\left(\frac{q-1}{2}\right)^2},\]
et par conséquent:
\[\delta\varepsilon=(\sqrt{-1})^{\left(\frac{pq-1}{2}\right)^2-\left(\frac{p-1}{2}\right)^2-\left(\frac{q-1}{2}\right)^2},\]
et comme l’exposant est équivalent à l’expression:
\[\tfrac{1}{2}(p-1)(q-1)+(p-1)(q-1)\left(\frac{(p+1)(q+1)}{4}-1\right),\]
dont le second terme peut être négligé comme étant divisible par 4, il viendra:
\[\delta\varepsilon=(-1)^{\frac{p-1}{2}\cdot\frac{q-1}{2}}.\]
Cette équation renferme la loi de réciprocité, car il en résulte qu’on a $\delta=\varepsilon$, lorsque $p$ et $q$ sont l’un et l’autre de la forme $4\mu+1$, ou l’un de la forme $4\mu+1$, l’autre de la forme $4\mu+3$, et qu’au contraire on a $\delta=-\varepsilon$, lorsque $p$ et $q$ ont l’un et l’autre la forme $4\mu+3$.

\DRule%
\par\endgroup%
\Needspace{.49\textheight}\bigskip%
\DMarkPage{L0291}{XVII. Eulerian integrals}%
\begingroup%
\PrintInfo{\DPage{291}{XVII}{271}\DHead{}{}}%
\PrintInfo{\DPage{292}{XVII}{272}\DHead{}{}}%
\Folio{L0291}{Volume I\enspace / \enspace XVII}{contents-a}{\PrintNumber{L0291}{271}--\PrintNumber{L0292}{272}}%
\begin{center}
{\LARGE SUR LES INTÉGRALES EULÉRIENNES.}

\smallskip

{\small PAR}

\smallskip

M. G. LEJEUNE DIRICHLET.
\end{center}

\smallskip{}

\DBand{\textls{Crelle}, Journal für die reine und angewandte Mathematik, Bd. 15 p. 258---263.}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{293}{XVII}{273}\DHead{}{}\DSig{G. Lejeune Dirichlet’s Werke.}{35}}%
\Folio{L0293}{Volume I\enspace / \enspace XVII}{contents-a}{\PrintNumber{L0293}{273}}%
\begin{center}
{\Large SUR LES INTÉGRALES EULÉRIENNES.}
\end{center}
\DRule

Les intégrales que \textsc{Legendre} a appelées Eulériennes de première et de seconde espèce, sont celles que renferment les équations:
\begin{align*}
&\int_0^1(1-x)^{a-1}x^{b-1}dx=\int_0^\infty\frac{y^{a-1}dy}{(1+y)^{a+b}}=\Dleg{b}{a},\tag*{(1)}\\
&\int_0^1\left(\log\frac{1}{x}\right)^{a-1}dx=\int_0^\infty e^{-y}y^{a-1}dy=\varGamma(a),\tag*{(2)}
\end{align*}
dans lesquelles les constantes $a$ et $b$, ou du moins leurs parties réelles doivent être supposées positives pour que les intégrales ne deviennent pas infinies. \textsc{Euler} a fait voir qu’il y a entre ces deux transcendantes la relation très simple:
\begin{equation*}
\Dleg{b}{a}=\frac{\varGamma(a)\varGamma(b)}{\varGamma(a+b)}.\tag*{(3)}
\end{equation*}
Cette équation qui fait dépendre une intégrale de première espèce de trois intégrales de seconde espèce, renferme aussi une des principales propriétés de la fonction $\varGamma(a)$. En effet, si l’on y suppose $a+b=1$, on trouve, en ayant égard à l’équation évidente $\varGamma(1)=1$:
\[
\varGamma(a)\varGamma(1-a)=\int_0^\infty\frac{y^{a-1}dy}{1+y}.
\]
Or cette dernière intégrale a la valeur très simple $\frac{\pi}{\sin a\pi}$, comme \textsc{Euler} l’a trouvé par l’intégration d’une fraction rationnelle et comme on l’a vérifié de différentes manières. On a donc définitivement:
\begin{equation*}
\varGamma(a)\varGamma(1-a)=\frac{\pi}{\sin a\pi}.\tag*{(4)}
\end{equation*}
Pour établir l’équation (3) et les autres propriétés des intégrales Eulériennes, les géomètres ont employé des procédés assez différents. M. \textsc{Gauss} part de l’équation:
\begin{equation*}
\varGamma(a)=\frac{1\pdot2\pdot3\Ddots{3}k}{a(a+1)(a+2)\Ddots{3}(a+k-1)}k^{a-1},\quad(k=\infty),\tag*{(5)}
\end{equation*}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{294}{XVII}{274}\DHead{274}{\footnotesize SUR LES INTÉGRALES EULÉRIENNES.}}%
\Folio{L0294}{Volume I\enspace / \enspace XVII}{contents-a}{\PrintNumber{L0294}{274}}%
\noindent qui s’accorde avec la formule que \textsc{Laplace} a donnée pour exprimer la valeur approchée du produit $a(a+1)\Ddots{3}(a+k-1)$, lorsqu’on y suppose $k$ très grand. Après avoir démontré que l’expression (5) converge vers une limite déterminée lorsqu’on y fait croître indéfiniment l’entier positif $k$, M. \textsc{Gauss} pose cette limite comme définition de $\varGamma(a)$ et déduit de là au moyen des séries et des produits infinis tous les théorèmes relatifs aux transcendantes Eulériennes, y compris les équations (1), (2) et (3). Cette marche très naturelle, lorsqu’on prend ce point de départ, ne l’est plus lorsqu’on définit ces transcendantes au moyen des équations (1) et (2), c’est-à-dire comme des intégrales. Il paraît alors plus simple et plus conforme à la définition de ces transcendantes de tout tirer du calcul intégral. L’équation (3) qui comprend la formule (4), ayant déjà été démontrée par MM. \textsc{Poisson} et \textsc{Jacobi}\DMark{*)}\PrintNote{L0294-1}{274}{\DMark{*)}\, Journal de l’École Polyt. 19\textsuperscript{ième} cahier p. 477. Journal de M. \textsc{Crelle}, tome XI. p. 307.}, en transformant les intégrales qui y entrent, il reste pour rendre la théorie des intégrales Eulériennes plus uniforme, à prouver par l’intégration les autres formules qui s’y rapportent et particulièrement l’équation remarquable:
\begin{equation*}
\varGamma(a)\varGamma\left(a+\frac{1}{n}\right)\varGamma\left(a+\frac{2}{n}\right)\Ddots{3}\varGamma\left(a+\frac{n-1}{n}\right)=(2\pi)^{\frac{n-1}{2}}n^{\frac{1}{2}-na}\varGamma(na),\tag*{(6)}
\end{equation*}
qui a été donnée par MM. \textsc{Gauss} et \textsc{Legendre}, mais qu’on n’a pas encore démontrée que je sache sans recourir aux développements infinis\DMark{**)}\PrintNote{L0294-2}{274}{\DMark{**)}\, Voyez sur ce point: Comment. Gottg. rec. vol. II., le Traité des fonctions elliptiques vol. II., les Exercices de M. \textsc{Cauchy} 19\textsuperscript{ième} livraison et un Mémoire de M. \textsc{Crelle} tome VII. p. 375 de son Journal.}. C’est l’objet que je vais remplir en peu de mots.

L’équation (2) donne par un simple changement de variable:
\begin{equation*}
\int_0^\infty e^{-sy}y^{a-1}dy=\frac{\varGamma(a)}{s^a},\tag*{(7)}
\end{equation*}
où $s$ est une constante positive.

Si l’on y suppose $a=1$, et que l’on intègre par rapport à $s$ entre les limites 1 et $s$, on aura la formule connue:
\begin{equation*}
\int_0^\infty(e^{-y}-e^{-sy})\frac{dy}{y}=\log(s).\tag*{(8)}
\end{equation*}
Si l’on différentie maintenant l’équation (2) par rapport à $a$, après y avoir remplacé $y$ par $s$, on aura:
\begin{equation*}
\int_0^\infty e^{-s}s^{a-1}\log(s)ds=\varGamma'(a),\tag*{(9)}
\end{equation*}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{295}{XVII}{275}\DHead{275}{\footnotesize SUR LES INTÉGRALES EULÉRIENNES.}\DSig{}{35\textsuperscript{*}}}%
\Folio{L0295}{Volume I\enspace / \enspace XVII}{contents-a}{\PrintNumber{L0295}{275}}%
\noindent où l’on a fait pour abréger:
\[
\frac{d\varGamma(a)}{da}=\varGamma'(a).
\]

Substituant pour $\log(s)$ l’intégrale (8), et intervertissant l’ordre des intégrations, il vient:
\[
\int_0^\infty\frac{dy}{y}\left(e^{-y}\int_0^\infty e^{-s}s^{a-1}ds-\int_0^\infty e^{-(1+y)s}s^{a-1}ds\right)=\varGamma'(a),
\]
ou, si l’on met en vertu des équations (2) et (7), $\varGamma(a)$, $\frac{\varGamma(a)}{(1+y)^a}$ à la place des deux intégrales relatives à $s$:
\begin{equation*}
\varGamma(a)\int_0^\infty\frac{dy}{y}\left(e^{-y}-\frac{1}{(1+y)^a}\right)=\varGamma'(a),\tag*{(10)}
\end{equation*}
équation qu’on peut mettre sous cette autre forme, en introduisant une nouvelle variable $x$ telle que $x=\frac{1}{1+y}$:
\begin{equation*}
\int_0^1\left(e^{1-\frac{1}{x}}-x^a\right)\frac{dx}{x(1-x)}=\frac{\varGamma'(a)}{\varGamma(a)}=\frac{d\log\varGamma(a)}{da}.\tag*{(11)}
\end{equation*}
Mettant $a$, $a+\frac{1}{n}$, $a+\frac{2}{n}$, $\Ddots{3}$, $a+\frac{n-1}{n}$, où $n$ désigne un entier positif indépendant de $a$, à la place de $a$ et faisant la somme de toutes ces équations, on aura:
\[
\int_0^1\left[ne^{1-\frac{1}{x}}-x^a\left(1+x^{\frac{1}{n}}+x^{\frac{2}{n}}+\Dcdots{3}+x^{\frac{n-1}{n}}\right)\right]\frac{dx}{x(1-x)}=S,
\]
si l’on fait pour abréger:
\[
S=\frac{d\log\varGamma(a)}{da}+\frac{d\log\varGamma\left(a+\frac{1}{n}\right)}{da}+\Dcdots{3}+\frac{d\log\varGamma\left(a+\frac{n-1}{n}\right)}{da},
\]
ou ce qui revient au même:
\[
\int_0^1\left(\frac{ne^{1-\frac{1}{x}}}{1-x}-\frac{x^a}{1-x^{\frac{1}{n}}}\right)\frac{dx}{x}=S.
\]
Remplaçant $x$ par $x^n$, cette équation deviendra:
\[
n\int_0^1\left(\frac{ne^{1-\frac{1}{x^n}}}{1-x^n}-\frac{x^{na}}{1-x}\right)\frac{dx}{x}=S.
\]
Si l’on retranche de cette équation l’équation (11), après avoir multiplié celle-ci par $n$ et y avoir remplacé $a$ par $na$, on trouve, en remettant pour $S$ sa valeur et en remarquant qu’on a $n\frac{\varGamma'(na)}{\varGamma(na)}=\frac{d\log\varGamma(na)}{da}$:%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{296}{XVII}{276}\DHead{276}{\footnotesize SUR LES INTÉGRALES EULÉRIENNES.}}%
\Folio{L0296}{Volume I\enspace / \enspace XVII}{contents-a}{\PrintNumber{L0296}{276}}%
\[
n\int_0^1\left(\frac{ne^{1-\frac{1}{x^n}}}{1-x^n}-\frac{e^{1-\frac{1}{x}}}{1-x}\right)\frac{dx}{x}=\frac{d}{da}\log\left(\frac{\varGamma(a)\varGamma\left(a+\frac{1}{n}\right)\Ddots{3}\varGamma\left(a+\frac{n-1}{n}\right)}{\varGamma(na)}\right).
\]
Désignant par $\log(p)$ le premier membre de cette équation, qui ne dépend pas de $a$, intégrant par rapport à $a$ et passant des logarithmes aux nombres, on aura:
\begin{equation*}
\tag*{(12)}
\varGamma(a)\varGamma\left(a+\frac{1}{n}\right)\Ddots{3}\varGamma\left(a+\frac{n-1}{n}\right)=qp^a\varGamma(na),
\end{equation*}
où $q$ est la constante introduite par l’intégration. Pour déterminer les quantités $p$ et $q$, l’une et l’autre indépendantes de $a$, on changera $a$ en $a+\frac{1}{n}\cdot$ Divisant l’équation qui résulte de ce changement par l’équation (12), on trouve:
\[
\frac{\varGamma(a+1)}{\varGamma(a)}=p^{\frac{1}{n}}\frac{\varGamma(na+1)}{\varGamma(na)},
\]
d’où l’on conclut en vertu de l’équation connue $\varGamma(b+1)=b\varGamma(b)$:
\[
p=n^{-n}.
\]
L’équation (12) devient ainsi:
\[
\varGamma(a)\varGamma\left(a+\frac{1}{n}\right)\Ddots{3}\varGamma\left(a+\frac{n-1}{n}\right)=qn^{-na}\varGamma(na).
\]
Pour déterminer $q$, on fera $a=\frac{1}{n}$, ce qui donne:
\[
\varGamma\left(\frac{1}{n}\right)\varGamma\left(\frac{2}{n}\right)\Ddots{3}\varGamma\left(\frac{n-1}{n}\right)=\frac{1}{n}q.
\]
Si l’on écrit cette équation une seconde fois en renversant l’ordre des facteurs et si l’on forme ensuite le produit des deux équations, en évaluant le produit de deux facteurs de même rang au moyen de la formule (4), on obtient:
\[
\frac{\pi}{\sin\frac{\pi}{n}}\cdot\frac{\pi}{\sin\frac{2\pi}{n}}\Dcdots{3}\frac{\pi}{\sin\frac{(n-1)\pi}{n}}=\frac{1}{n^2}q^2;
\]
substituant pour le premier membre sa valeur connue, on conclut:
\[
q=(2\pi)^{\frac{n-1}{2}}\sqrt{n}.
\]
On a donc définitivement:
\[
\varGamma(a)\varGamma\left(a+\frac{1}{n}\right)\varGamma\left(a+\frac{2}{n}\right)\Ddots{3}\varGamma\left(a+\frac{n-1}{n}\right)=(2\pi)^{\frac{n-1}{2}}n^{\frac{1}{2}-na}\varGamma(na),
\]
ce qui coïncide avec l’équation (6).

L’équation (11) diffère un peu par sa forme de l’équation connue:
\begin{equation*}
\tag*{(13)}
\int_0^1\left(\frac{1}{\log\left(\frac{1}{x}\right)}-\frac{x^{a-1}}{1-x}\right)dx=\frac{d\log\varGamma(a)}{da}\cdot
\end{equation*}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{297}{XVII}{277}\DHead{277}{\footnotesize SUR LES INTÉGRALES EULÉRIENNES.}}%
\Folio{L0297}{Volume I\enspace / \enspace XVII}{contents-a}{\PrintNumber{L0297}{277}}%
\noindent Pour obtenir cette dernière, il faut transformer d’une manière différente les deux parties de l’intégrale (10). En posant, comme plus haut, $x=\frac{1}{1+y}$ dans la seconde, il faut, dans la première qui contient l’exponentielle $e^{-y}$, remplacer $y$ par $\log\left(\frac{1}{x}\right)\cdot$ Mais ce procédé n’est pas exempt de difficulté, car on sait qu’il n’est pas permis en général d’employer des substitutions différentes dans deux parties d’une intégrale, lorsque ces parties sont séparément infinies. Pour se convaincre que dans le cas actuel le résultat auquel on arrive en opérant comme on vient de le dire, est néanmoins exact, on remarquera que, puisque la fonction sous le signe d’intégration dans l’intégrale (10) ne devient pas infinie pour $y=0$, la différence entre cette intégrale et l’expression:
\begin{equation*}
\tag*{(14)}
\int_\varepsilon^\infty\left(e^{-y}-\frac{1}{(1+y)^a}\right)\frac{dy}{y}
\end{equation*}
deviendra moindre que toute quantité assignable, lorsqu’on fait décroître indéfiniment le nombre positif $\varepsilon$. En effectuant dans l’intégrale (14) les deux substitutions indiquées, elle prendra cette forme:
\[
\int_0^{e^{-\varepsilon}}\frac{dx}{\log\left(\frac{1}{x}\right)}-\int_0^{\frac{1}{1+\varepsilon}}\frac{x^{a-1}dx}{1-x},
\]
ou, ce qui est la même chose, en ajoutant et en retranchant en même temps l’intégrale $\displaystyle\int_{e^{-\varepsilon}}^{\frac{1}{1+\varepsilon}}\frac{dx}{\log\left(\frac{1}{x}\right)}$:
\begin{equation*}
\tag*{(15)}
\int_0^{\frac{1}{1+\varepsilon}}\left(\frac{1}{\log\left(\frac{1}{x}\right)}-\frac{x^{a-1}}{1-x}\right)dx-\int_{e^{-\varepsilon}}^{\frac{1}{1+\varepsilon}}\frac{dx}{\log\left(\frac{1}{x}\right)}\cdot
\end{equation*}
La fonction sous le signe d’intégration dans la dernière de ces deux intégrales qui est du genre de celles que M. \textsc{Cauchy} appelle singulières, croissant lorsque $x$ passe de la limite inférieure à la limite supérieure, cette intégrale est évidemment moindre que la quantité:
\[
\left(\frac{1}{1+\varepsilon}-e^{-\varepsilon}\right)\frac{1}{\log(1+\varepsilon)},
\]
qui devient infiniment petite en même temps que $\varepsilon$. Il suit de là et de ce qui précède, que la première des intégrales (15) finira par différer de l’intégrale (10) d’une quantité moindre que toute grandeur assignable. D’un autre côté, comme%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{298}{XVII}{278}\DHead{278}{\footnotesize SUR LES INTÉGRALES EULÉRIENNES.}}%
\Folio{L0298}{Volume I\enspace / \enspace XVII}{contents-a}{\PrintNumber{L0298}{278}}%
la fonction $\displaystyle\frac{1}{\log\left(\frac{1}{x}\right)}-\frac{x^{a-1}}{1-x}$ a une valeur finie pour $x=1$, cette même intégrale (15) converge aussi pour des valeurs décroissantes de $\varepsilon$ vers la limite:
\[
\int_0^1\left(\frac{1}{\log\left(\frac{1}{x}\right)}-\frac{x^{a-1}}{1-x}\right)dx,
\]
qui doit par conséquent coïncider avec l’intégrale (10); ce qui montre l’accord des équations (10) et (13).

Je ferai remarquer encore que l’équation (3), après y avoir remplacé $\left(\frac{b}{a}\right)$ par l’intégrale (1), étant différentiée logarithmiquement par rapport à $b$, donne d’abord:
\[
\int_0^1(1-x)^{a-1}x^{b-1}\log(x)dx=\left(\frac{\varGamma'(b)}{\varGamma(b)}-\frac{\varGamma'(a+b)}{\varGamma(a+b)}\right)\int_0^1(1-x)^{a-1}x^{b-1}dx,
\]
et par suite, en ayant égard à l’équation (11):
\[
\int_0^1(1-x)^{a-1}x^{b-1}\log\left(\frac{1}{x}\right)dx=\int_0^1x^{b-1}\frac{(1-x^a)}{1-x}dx\pdot\int_0^1(1-x)^{a-1}x^{b-1}dx,
\]
théorème connu qu’\textsc{Euler} a déduit de la considération d’un produit composé d’un nombre infini de facteurs.

En terminant je démontrerai une équation qui comprend la formule (3). L’équation (7) donne, en y mettant $c+z$ à la place de $s$:
\[
\int_0^\infty e^{-(c+z)y}y^{a-1}dy=\frac{\varGamma(a)}{(c+z)^a}\mathpunct{\cdot}
\]
Multipliant celle-ci par $e^{-kz}z^{b-1}dz$, $b$ et $k$ désignant ainsi que $a$ et $c$ des constantes positives, et intégrant depuis $z=0$ jusqu’à $z=\infty$, il vient:
\[
\int_0^\infty e^{-cy}y^{a-1}dy\int_0^\infty e^{-(k+y)z}z^{b-1}dz=\varGamma(a)\int_0^\infty\frac{e^{-kz}z^{b-1}}{(c+z)^a}dz,
\]
équation qui prend cette autre forme, si l’on y met pour l’intégrale relative à $z$ dans le premier membre sa valeur donnée par la formule (7):
\[
\varGamma(b)\int_0^\infty\frac{e^{-cy}y^{a-1}}{(k+y)^b}dy=\varGamma(a)\int_0^\infty\frac{e^{-kz}z^{b-1}}{(c+z)^a}dz.
\]
Cette relation entre deux transcendantes de même forme rentre dans l’équation (3) lorsqu’on fait $c=0$, $k=1$. Il faut dans ce cas, pour que les deux membres ne deviennent pas infinis, supposer $b>a$; mettant donc $a+b$ à la place de $b$, on aura précisément l’équation (3).

\DRule%
\par\endgroup%
\Needspace{.49\textheight}\bigskip%
\DMarkPage{L0299}{XVIII. Least squares}%
\begingroup%
\PrintInfo{\DPage{299}{XVIII}{279}\DHead{}{}}%
\PrintInfo{\DPage{300}{XVIII}{280}\DHead{}{}}%
\Folio{L0299}{Volume I\enspace / \enspace XVIII}{contents-a}{\PrintNumber{L0299}{279}--\PrintNumber{L0300}{280}}%
\begin{center}
{\Large UEBER}\\[2pt]
{\Large DIE METHODE DER KLEINSTEN QUADRATE.}

\smallskip\smallskip

{\footnotesize VON}

\smallskip\smallskip

G. LEJEUNE DIRICHLET.
\end{center}

\smallskip\smallskip

\DBand{Bericht über die Verhandlungen der Königl.\ Preuss.\ Akademie der Wissenschaften. Jahrg.\ 1836, S.~67---68.}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{301}{XVIII}{281}\DHead{}{}\DSig{G. Lejeune Dirichlet’s Werke.}{36}}%
\Folio{L0301}{Volume I\enspace / \enspace XVIII}{contents-a}{\PrintNumber{L0301}{281}}%
\begin{center}
{\large UEBER DIE METHODE DER KLEINSTEN QUADRATE.}
\end{center}

{\small\noindent [Auszug aus einer in der Akademie der Wissenschaften am 28. Juli 1836 gelesenen Abhandlung „über die Frage, in wiefern die Methode der kleinsten Quadrate bei sehr zahlreichen Beobachtungen unter allen linearen Verbindungen der Bedingungsgleichungen als das vortheilhafteste Mittel zur Bestimmung unbekannter Elemente zu betrachten sei“.]\par}

\DRule

Der von \textsc{Laplace} in seiner „Théorie analytique des probabilités“ gegebene Beweis beruht wesentlich auf der Voraussetzung, dass die verschiedenen Factorensysteme, zwischen denen man zu wählen hat, von den in den Gleichungen enthaltenen constanten Gliedern nicht abhängen. Hebt man diese Beschränkung auf, so lassen sich Factorensysteme angeben, die von demjenigen, welches der Methode der kleinsten Quadrate entspricht, ganz verschieden sind, und im Allgemeinen eine ebenso grosse Genauigkeit zu erwarten erlauben. Das einfachste Beispiel dieser Art liefert das bekannte Verfahren, den Werth einer Constante, welche unmittelbarer Gegenstand der Beobachtung ist, dadurch zu bestimmen, dass man die von einer grossen ungeraden Anzahl von Beobachtungen gegebenen Werthe ihrer Grösse nach ordnet, und den in der Mitte liegenden für die Unbekannte wählt. Sucht man die Grenzen, innerhalb welcher der Fehler des so bestimmten Werthes mit einer gegebenen Wahrscheinlichkeit liegt, und vergleicht diese Grenzen mit denen, welche dem arithmetischen Mittel entsprechen, in welches für den vorliegenden Fall das Resultat der Methode der kleinsten Quadrate übergeht, so ergiebt sich, dass bei gleicher Wahrscheinlichkeit die Fehlergrenzen für beide Methoden sich wie die Constanten:
\[
\frac{1}{\sqrt{2}f(0)}\qquad\text{und}\qquad2\sqrt{\int_0^a x^2f(x)dx}
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{302}{XVIII}{282}\DHead{282}{\footnotesize UEBER DIE METHODE DER KLEINSTEN QUADRATE.}}%
\Folio{L0302}{Volume I\enspace / \enspace XVIII}{contents-a}{\PrintNumber{L0302}{282}}%
\noindent zu einander verhalten. Die Function $f(x)$, welche der Bedingung $f(-x)=f(x)$ unterworfen ist, drückt das Gesetz der Beobachtungsfehler aus, welche immer zwischen $-a$ und $+a$ liegend angenommen werden. Es ist klar, dass sich im Allgemeinen, d.~h. so lange man keine Voraussetzung über die Function $f(x)$ macht, nicht entscheiden lässt, welche jener Constanten grösser ist, und es bleibt mithin ungewiss, ob das arithmetische Mittel oder das andere Verfahren den Vorzug verdient.

\DRule%
\par\endgroup%
\Needspace{.49\textheight}\bigskip%
\DMarkPage{L0303}{XIX. Series in two angles}%
\begingroup%
\PrintInfo{\DPage{303}{XIX}{283}\DHead{}{}\DSig{}{36\textsuperscript{*}}}%
\PrintInfo{\DPage{304}{XIX}{284}\DHead{}{}}%
\Folio{L0303}{Volume I\enspace / \enspace XIX}{contents-b}{\PrintNumber{L0303}{283}--\PrintNumber{L0304}{284}}%
\begin{center}
{\Large SUR LES SÉRIES DONT LE TERME GÉNÉRAL\\
DÉPEND DE DEUX ANGLES, ET QUI SERVENT\\
A EXPRIMER DES FONCTIONS ARBITRAIRES\\
ENTRE DES LIMITES DONNÉES.\par}
\smallskip\smallskip

{\footnotesize PAR}
\smallskip\smallskip

G. LEJEUNE DIRICHLET,\\
{\scriptsize PROF. A L’UNIVERSITÉ DE BERLIN.}
\end{center}
\smallskip

\DBand{\textls{Crelle}, Journal für die reine und angewandte Mathematik, Bd. 17 p. 35---56.}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{305}{XIX}{285}\DHead{}{}}%
\Folio{L0305}{Volume I\enspace / \enspace XIX}{contents-b}{\PrintNumber{L0305}{285}}%
\begin{center}
{\large SUR LES SÉRIES\\
DONT LE TERME GÉNÉRAL DÉPEND DE DEUX ANGLES,\\
ET QUI SERVENT A EXPRIMER DES FONCTIONS ARBITRAIRES\\
ENTRE DES LIMITES DONNÉES.\par}
\end{center}
\DRule

Les séries que nous nous proposons de considérer, dans ce Mémoire, sont ordonnées suivant des fonctions d’une forme particulière, fonctions dont \textsc{Legendre} a le premier fait usage dans ses belles recherches sur l’attraction des ellipsoïdes de révolution et sur la figure des planètes. Ces fonctions jouissent d’un grand nombre de propriétés remarquables et les séries qui en sont formées, sont propres à représenter des fonctions arbitraires entre certaines limites. La généralité de cette dernière proposition n’ayant pas été jugée suffisamment établie\DMark{*)}\PrintNote{L0305-1}{285}{\DMark{*)}\, Mécanique céleste, tome II. p. 72.} par les considérations qui amènent les développements de ce genre dans la théorie de l’attraction des sphéroïdes, on a cherché à la prouver d’une manière directe et indépendante de cette théorie.

Si l’on désigne par $P_n$ le coefficient de $\alpha^n$ dans la valeur développée du radical:
\[\frac{1}{\sqrt{1-2\alpha(\cos\theta\cos\theta'+\sin\theta\sin\theta'\cos(\varphi'-\varphi))+\alpha^2}},\]
la proposition dont il s’agit, sera exprimée par l’équation:
\begin{equation*}\tag*{($a$)}
f(\theta,\varphi)=\frac{1}{4\pi}\Dsum\limits_{n=0}^{n=\infty}(2n+1)\int_0^\pi d\theta'\sin\theta'\int_0^{2\pi}P_nf(\theta',\varphi')d\varphi',
\end{equation*}
qui a lieu pour toutes les valeurs de $\theta$ et de $\varphi$ comprises entre les limites $\theta=0$ et $\theta=\pi$, $\varphi=0$ et $\varphi=2\pi$, la fonction $f(\theta,\varphi)$ restant entièrement arbitraire entre ces limites et étant seulement assujettie à ne pas devenir infinie. En ayant égard à l’origine de $P_n$, on prouve que ce coefficient considéré comme fonction des deux angles $\theta$ et $\varphi$, est une expression rationnelle et entière du degré $n$ des trois quantités $\cos\theta$, $\sin\theta\cos\varphi$, $\sin\theta\sin\varphi$, qui satisfait à%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{306}{XIX}{286}\DHead{286}{\footnotesize SUR LES SÉRIES DONT LE TERME GÉNÉRAL DÉPEND DE DEUX ANGLES,}}%
\Folio{L0306}{Volume I\enspace / \enspace XIX}{contents-b}{\PrintNumber{L0306}{286}}%
cette équation aux différences partielles:
\begin{equation*}\tag*{($b$)}
\frac{1}{\sin\theta}\cdot\frac{\partial\left(\sin\theta\,\frac{\partial P_n}{\partial\theta}\right)}{\partial\theta}+\frac{1}{\sin^2\theta}\cdot\frac{\partial^2P_n}{\partial\varphi^2}+n(n+1)P_n=0.
\end{equation*}

Comme les intégrations, dans l’équation ($a$), ont lieu entre des limites constantes et sont relatives à des variables indépendantes de $\theta$ et de $\varphi$, il est évident que le terme général:
\[X_n=\frac{2n+1}{4\pi}\int_0^\pi d\theta'\sin\theta'\int_0^{2\pi}P_nf(\theta',\varphi')d\varphi'\]
sera aussi une fonction rationnelle et entière du degré $n$ de $\cos\theta$, $\sin\theta\cos\varphi$, $\sin\theta\sin\varphi$, et qui satisfera pareillement à l’équation:
\begin{equation*}\tag*{($c$)}
\frac{1}{\sin\theta}\cdot\frac{\partial\left(\sin\theta\,\frac{\partial X_n}{\partial\theta}\right)}{\partial\theta}+\frac{1}{\sin^2\theta}\cdot\frac{\partial^2X_n}{\partial\varphi^2}+n(n+1)X_n=0.
\end{equation*}
La proposition citée revient donc à dire qu’une fonction quelconque $f(\theta,\varphi)$ de deux variables peut être exprimée, pour toutes les valeurs de $\theta$ et $\varphi$ comprises entre les limites indiquées, par une série de la forme:
\[f(\theta,\varphi)=X_0+X_1+X_2+\Dcdots{3}+X_n+\Dcdots{3},\]
dans laquelle $X_n$ est une fonction rationnelle et entière du degré $n$ de $\cos\theta$, $\sin\theta\cos\varphi$, $\sin\theta\sin\varphi$, telle que l’équation ($c$) ait lieu. M. \textsc{Poisson} qui a appliqué la série ($a$) à des questions très variées de physique et de mécanique, en a donné une démonstration qui revient à peu près à ce qui suit\DMark{*)}\PrintNote{L0306-1}{286}{\DMark{*)}\, Journal de l’École Polyt., 19\textsuperscript{me} cah. p. 145: Additions à la connaissance des temps pour l’an 1829 et pour l’an 1831. Théorie math. de la chaleur, p. 212.}. Il suppose que les termes de cette série sont multipliés par les puissances successives d’une fraction positive $\alpha$, c’est-à-dire qu’il considère la série:
\[\frac{1}{4\pi}\int\!\int f(\theta',\varphi')\sin\theta'\,d\theta'\,d\varphi'\,\Dsum(2n+1)P_n\alpha^n.\]
L’opération indiquée par le signe $\Dsum$ étant effectuée, il fait voir que l’intégrale double qui exprime la somme de la série ainsi modifiée, converge vers la limite $f(\theta,\varphi)$, lorsque la fraction $\alpha$ converge vers l’unité. De ce résultat que \textsc{Lagrange} avait déjà obtenu d’une autre manière\DMark{**)}\PrintNote{L0306-2}{286}{\DMark{**)}\, Journal de l’École Polyt., 15\textsuperscript{me} cah. p. 66.}, il conclut l’équation ($a$) en posant $\alpha=1$. On voit que cette manière de procéder renferme%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{307}{XIX}{287}\DHead{287}{\footnotesize ET QUI SERVENT A EXPRIMER DES FONCTIONS ARBITRAIRES ENTRE DES LIMITES DONNÉES.}}%
\Folio{L0307}{Volume I\enspace / \enspace XIX}{contents-b}{\PrintNumber{L0307}{287}}%
implicitement deux suppositions. On admet que la série précédente dont la convergence est évidente tant que la quantité $\alpha$ reste inférieure à l’unité, conserve encore cette propriété pour $\alpha=1$. On suppose encore que la valeur de la série correspondante à $\alpha=1$, est en effet la limite de celle qui a lieu pour une fraction qu’on suppose converger vers l’unité. Cette seconde supposition ne doit pas paraître évidente; car il existe des séries dont les termes sont des fonctions continues d’une même variable $\alpha$, et qui changent néanmoins d’une quantité finie lorsque la variable varie infiniment peu. Mais cette circonstance ne saurait avoir lieu dans le cas actuel, car l’on peut prouver généralement que les séries ordonnées suivant les puissances d’une variable $\alpha$, sont nécessairement des fonctions continues de cette variable, tant qu’elles restent convergentes\DMark{*)}\PrintNote{L0307-1}{287}{\DMark{*)}\, Voyez sur ce point un Mémoire de l’illustre \textsc{Abel}. Tome I. p. 314 du Journal de \textsc{Crelle}.\DMark{\textsuperscript{1})}}. Tout se réduit donc à prouver que la série ($a$) est convergente.

Pour établir ce point essentiel, l’illustre auteur transforme le terme général au moyen de l’intégration par parties deux fois appliquée à chacune des variables $\theta'$, $\varphi'$ et en ayant égard à l’équation ($b$). Les termes que cette double opération fait sortir du signe, se détruisant aux limites, il introduit dans l’intégrale transformée l’expression approchée que \textsc{Laplace} a donnée pour $P_n$ lorsque l’indice $n$ est très grand, et il conclut que les termes très éloignés de la série ($a$) finissent par devenir inférieurs à $\dfrac{A}{n\sqrt{n}}$, $A$ désignant une constante\DMark{**)}\PrintNote{L0307-2}{287}{\DMark{**)}\, Connaissance des temps pour 1831.}\PrintNote{L0307-3}{287}{\DMark{\textsuperscript{1})}\, Oeuvres complètes de NIELS HENRIK ABEL, 1881. Tome I. p. 223. \quad K.}. Ce résultat étant supposé avoir lieu, la convergence de la série s’ensuit rigoureusement. Mais pour y parvenir, M. \textsc{Poisson} est obligé de faire plusieurs suppositions qui peuvent n’avoir pas lieu. Il suppose que les coefficients différentiels du premier et du second ordre de $f(\theta',\varphi')$ relatifs à l’une et à l’autre des variables restent finis, il suppose de plus que la fonction $f(\theta',\varphi')$ devient indépendante de $\varphi'$, lorsqu’on y pose $\theta'=0$. Outre ces restrictions que M. \textsc{Poisson} énonce, il y en a d’autres qui sont également nécessaires pour le succès de son analyse. Il faut encore, que $f(\theta',\varphi')$ et ses deux dérivées $\dfrac{\partial f(\theta',\varphi')}{\partial\theta'}$, $\dfrac{\partial f(\theta',\varphi')}{\partial\varphi'}$ soient des fonctions continues, car si cette circonstance n’avait pas lieu, les termes que l’intégration par parties fait sortir du signe, subsisteraient quoiqu’ils disparaissent aux limites des intégrations.%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{308}{XIX}{288}\DHead{288}{\footnotesize SUR LES SÉRIES DONT LE TERME GÉNÉRAL DÉPEND DE DEUX ANGLES,}}%
\Folio{L0308}{Volume I\enspace / \enspace XIX}{contents-b}{\PrintNumber{L0308}{288}}%
Les différentes circonstances dont la transformation qu’on vient d’indiquer exige l’absence, peuvent se trouver réunies dans des cas très simples. Supposons par exemple, que la fonction $f(\theta',\varphi')$ ne renferme que $\theta'$, et soit exprimée par $\cos^k\theta'$ ($k$ désignant une constante positive inférieure à l’unité) tant que $\theta'<\frac{1}{2}\pi$, et égale à zéro lorsque $\theta'>\frac{1}{2}\pi$. Dans cet exemple auquel M. \textsc{Poisson} a appliqué la série ($a$)\DMark{*)}\PrintNote{L0308-1}{288}{\DMark{*)}\, Connaissance des temps pour 1829 p. 348.}, la fonction $f(\theta')$ est continue, mais il n’en est pas de même de son coefficient différentiel, qui devient infini pour $\theta'=\frac{1}{2}\pi$ et passe ensuite brusquement à la valeur zéro, qu’il conserve dans tout l’intervalle compris entre $\theta'=\frac{1}{2}\pi$ et $\theta'=\pi$. Dans ce cas particulier, le terme général transformé se présente comme la différence de deux quantités infinies.

Il y a, au reste, une remarque générale à faire sur la série ($a$), qui s’applique également à toutes les autres formes de développement propres à représenter des fonctions arbitraires, c’est-à-dire des fonctions qui ne sont assujetties à aucune loi analytique. Les séries de ce genre, quoique toujours convergentes lorsque la fonction qu’elles développent, ne devient pas infinie, ne jouissent pas toujours de cette propriété en vertu du seul décroissement de leurs termes. Il existe des cas pour lesquels cette convergence résulte de la manière dont les termes consécutifs se détruisent en partie par l’opposition des signes, en sorte que les termes réduits à leurs valeurs numériques, formeraient une série divergente, et si une démonstration complète de la convergence de ces sortes de développements présente quelque difficulté, elle tient surtout à la possibilité de pareils cas. Quoi qu’il en soit, il résulte du moins de cette remarque très simple et qu’il serait facile de justifier par de nombreux exemples que tout moyen de démonstration qui n’aurait égard qu’au seul décroissement des termes, est nécessairement incomplet et ne saurait embrasser tous les cas.

Il existe un autre procédé qu’on peut appliquer aux questions de ce genre, procédé exempt des difficultés qu’on vient d’indiquer, et qui dérive d’ailleurs naturellement de l’idée que l’on doit se faire de la somme d’une suite infinie. Une pareille somme n’étant autre chose que la limite vers laquelle converge la somme des $n$ premiers termes, lorsque $n$ devient de plus en plus grand, on parviendra à une démonstration complète en déterminant la limite dont il s’agit. C’est ce procédé que j’ai déjà employé pour démontrer la%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{309}{XIX}{289}\DHead{289}{\footnotesize ET QUI SERVENT A EXPRIMER DES FONCTIONS ARBITRAIRES ENTRE DES LIMITES DONNÉES.}\DSig{G. Lejeune Dirichlet’s Werke.}{37}}%
\Folio{L0309}{Volume I\enspace / \enspace XIX}{contents-b}{\PrintNumber{L0309}{289}}%
formule qui exprime une fonction arbitraire par une série ordonnée suivant les sinus et les cosinus des multiples de la variable\DMark{*)}\PrintNote{L0309-1}{289}{\DMark{*)}\, Journal de \textsc{Crelle}, Vol. IV, p. 157.\DMark{\textsuperscript{1})}}\PrintNote{L0309-2}{289}{\DMark{\textsuperscript{1})}\, S. 117 dieser Ausgabe von G. Lejeune Dirichlet’s Werken.\quad K.}.

L’application du même moyen de démonstration à la série $(a)$ est moins facile, non seulement parce que les termes de cette série sont donnés par une double intégration, mais surtout parce que, la fonction $P_n$ étant plus compliquée qu’un simple sinus ou cosinus, il faut introduire une nouvelle expression intégrale pour pouvoir exécuter l’intégration aux différences finies étendue à un nombre indéterminé de termes. Néanmoins, si l’on met $P_n$ d’une manière convenable sous forme d’intégrale définie, la somme des $n$ premiers termes de la série prend une forme assez simple et la limite vers laquelle converge cette somme, pour des valeurs croissantes de $n$, résulte du même théorème dont j’ai déjà fait usage dans le Mémoire cité. Je commence par quelques recherches préliminaires sur le coefficient $P_n$.

\par\Needspace{6\baselineskip}%
\begin{center}\S. 1.\end{center}

Si l’on désigne par $\gamma$ un angle réel que nous supposons compris entre 0 et $\pi$, et par $\alpha$ une fraction positive ou négative, le radical $\dfrac{1}{\sqrt{1-2\alpha\cos\gamma+\alpha^2}}$ peut être développé suivant les puissances positives de $\alpha$:
\begin{equation*}
\tag*{(1)}\frac{1}{\sqrt{1-2\alpha\cos\gamma+\alpha^2}}=P_0+P_1\alpha+P_2\alpha^2+\Dcdots{3}+P_n\alpha^n+\Dcdots{3}.
\end{equation*}
Le coefficient $P_n$ est, comme l’on sait, une fonction rationnelle et entière de $\cos\gamma$, ayant pour expression:
\begin{multline*}
\tag*{(2)}P_n=\frac{1\pdot3\pdot5\Ddots{3}(2n-1)}{1\pdot2\pdot3\Ddots{3}n}\biggl[\cos^n\gamma-\frac{n(n-1)}{2(2n-2)}\cos^{n-2}\gamma\\
+\frac{n(n-1)(n-2)(n-3)}{2\pdot4(2n-1)(2n-3)}\cos^{n-4}\gamma-\Dcdots{3}\biggr].
\end{multline*}
Je ferai observer, en passant, qu’on a aussi:
\begin{multline*}
P_n=1-\frac{(n+1)n}{1^2}\sin^2\frac{\gamma}{2}+\frac{(n+2)(n+1)n(n-1)}{1^2\pdot2^2}\sin^4\frac{\gamma}{2}\\
-\frac{(n+3)(n+2)\Ddots{3}(n-2)}{1^2\pdot2^2\pdot3^2}\sin^6\frac{\gamma}{2}+\Dcdots{3}
\end{multline*}
\begin{multline*}
P_n=(-1)^n\biggl[1-\frac{(n+1)n}{1^2}\cos^2\frac{\gamma}{2}+\frac{(n+2)(n+1)n(n-1)}{1^2\pdot2^2}\cos^4\frac{\gamma}{2}\\
-\frac{(n+3)(n+2)\Ddots{3}(n-2)}{1^2\pdot2^2\pdot3^2}\cos^6\frac{\gamma}{2}+\Dcdots{3}\biggr],
\end{multline*}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{310}{XIX}{290}\DHead{290}{\footnotesize SUR LES SÉRIES DONT LE TERME GÉNÉRAL DÉPEND DE DEUX ANGLES,}}%
\Folio{L0310}{Volume I\enspace / \enspace XIX}{contents-b}{\PrintNumber{L0310}{290}}%
\begin{multline*}
P_n=\cos^{2n}\frac{\gamma}{2}\biggl[1-\Bigl(\frac{n}{1}\Bigr)^2\operatorname{tang}^2\frac{\gamma}{2}+\biggl(\frac{n(n-1)}{1\pdot2}\biggr)^2\operatorname{tang}^4\frac{\gamma}{2}\\
-\biggl(\frac{n(n-1)(n-2)}{1\pdot2\pdot3}\biggr)^2\operatorname{tang}^6\frac{\gamma}{2}+\Dcdots{3}\biggr].
\end{multline*}
Ces expressions très simples et qui sont faciles à démontrer, ne paraissent pas avoir été remarquées.

Le même coefficient peut être développé suivant les cosinus des multiples de $\gamma\DMark{*)}$\PrintNote{L0310-1}{290}{\DMark{*)}\, Exercices de calcul intégral, tome II. p. 248.}:
\begin{align*}
\tfrac{1}{2}P_n=\frac{1\pdot3\Ddots{3}(2n-1)}{2\pdot4\Ddots{3}2n}\cos n\gamma&+\frac{1\pdot3\Ddots{3}(2n-3)}{2\pdot4\Ddots{3}(2n-2)}\cdot\frac{1}{2}\cos(n-2)\gamma\\
&+\frac{1\pdot3\Ddots{3}(2n-5)}{2\pdot4\Ddots{3}(2n-4)}\cdot\frac{1\pdot3}{2\pdot4}\cos(n-4)\gamma+\Dcdots{3},
\end{align*}
expression qui a l’avantage de faire voir que la valeur numérique de $P_n$ ne surpasse jamais l’unité. En effet, les coefficients de $\cos n\gamma$, $\cos(n-2)\gamma$, \Ddots{3} étant tous positifs, il est évident que la valeur numérique de $P_n$ correspondant à une valeur quelconque de $\gamma$ ne saurait surpasser celle qui a lieu pour $\gamma=0$, et il résulte d’un autre côté de l’équation (1), que, dans ce cas particulier, $P_n$ se réduit à l’unité.

\textsc{Laplace} a fait voir que $P_n$ peut être exprimé par cette intégrale définie\DMark{**)}\PrintNote{L0310-2}{290}{\DMark{**)}\, Mécanique céleste, tome V. p. 32.}:
\[
P_n=\frac{1}{\pi}\int_0^\pi[\cos\gamma-\sin\gamma\cos\psi\sqrt{-1}]^n\,d\psi.
\]
C’est de cette expression de $P_n$ que l’illustre géomètre a conclu la valeur approchée dont il a été question plus haut\DMark{***)}\PrintNote{L0310-3}{290}{\DMark{***)}\, Mécanique céleste, tome V. p. 33. Voyez aussi le supplement au tome V. p. 2.}. Il y est parvenu au moyen de la belle méthode dont l’Analyse lui est redevable et qui a pour objet d’obtenir les valeurs finales des intégrales définies où il entre sous le signe d’intégration des exposants qu’on suppose de plus en plus grands.

L’objet de ce Mémoire exige que nous mettions $P_n$ sous forme d’intégrale définie. L’expression précédente ne se prêtant pas bien aux calculs que nous avons à faire, à cause des quantités imaginaires qui y entrent et qu’on ne saurait chasser sans que l’entier $n$ paraisse à la fois comme exposant et comme facteur sous le signe trigonométrique, nous allons chercher une autre intégrale plus appropriée à la recherche qui nous occupe. Pour obtenir cette%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{311}{XIX}{291}\DHead{291}{\footnotesize ET QUI SERVENT A EXPRIMER DES FONCTIONS ARBITRAIRES ENTRE DES LIMITES DONNÉES.}\DSig{}{37\textsuperscript{*}}}%
\Folio{L0311}{Volume I\enspace / \enspace XIX}{contents-b}{\PrintNumber{L0311}{291}}%
nouvelle expression de $P_n$, remplaçons dans l’équation (1), $\alpha$ par $e^{\psi\sqrt{-1}}$, $\psi$ désignant un angle indépendant de $\gamma$ et compris comme ce dernier entre 0 et $\pi$.

Le second membre de cette équation prendra la forme $G+H\sqrt{-1}$, en posant pour abréger:
\begin{align*}
G&=P_0+P_1\cos\psi+P_2\cos2\psi+\Dcdots{3}+P_n\cos n\psi+\Dcdots{3},\\
H&=\phantom{P_0+{}}P_1\sin\psi+P_2\sin2\psi+\Dcdots{3}+P_n\sin n\psi+\Dcdots{3}.
\end{align*}
Quant au premier membre, on trouve que sa partie réelle a une expression différente selon que $\psi$ est inférieur ou supérieur à $\gamma$, et qu’il en est de même du coefficient de $\sqrt{-1}$. Cette partie réelle étant dans le premier cas, $\dfrac{\cos\frac{1}{2}\psi}{\sqrt{2(\cos\psi-\cos\gamma)}}$, et dans le second, $\dfrac{\sin\frac{1}{2}\psi}{\sqrt{2(\cos\gamma-\cos\psi)}}$, on aura aussi:
\[
G=\frac{\cos\frac{1}{2}\psi}{\sqrt{2(\cos\psi-\cos\gamma)}}\quad\text{ou}\quad G=\frac{\sin\frac{1}{2}\psi}{\sqrt{2(\cos\gamma-\cos\psi)}},
\]
selon que $\psi<\gamma$ ou $\psi>\gamma$. On trouve pareillement:
\[
H=\frac{-\sin\frac{1}{2}\psi}{\sqrt{2(\cos\psi-\cos\gamma)}}\quad\text{ou}\quad H=\frac{\cos\frac{1}{2}\psi}{\sqrt{2(\cos\gamma-\cos\psi)}},
\]
selon que $\psi<\gamma$ ou $\psi>\gamma$.

On a d’un autre côté, par la théorie connue des séries de sinus et de cosinus:
\[
P_n=\frac{2}{\pi}\int_0^\pi G\cos n\psi\,d\psi\quad\text{et}\quad P_n=\frac{2}{\pi}\int_0^\pi H\sin n\psi\,d\psi.
\]
Si l’on partage chacune de ces intégrales en deux autres prises entre les limites 0 et $\gamma$, $\gamma$ et $\pi$, et qu’on mette ensuite pour $G$ et $H$ leurs valeurs données plus haut, il viendra:
\begin{align*}
\tag*{(3)}P_n&=\phantom{-}\frac{2}{\pi}\int_0^\gamma\frac{\cos n\psi\cos\frac{1}{2}\psi\,d\psi}{\sqrt{2(\cos\psi-\cos\gamma)}}+\frac{2}{\pi}\int_\gamma^\pi\frac{\cos n\psi\sin\frac{1}{2}\psi\,d\psi}{\sqrt{2(\cos\gamma-\cos\psi)}},\\
\tag*{(4)}P_n&=-\frac{2}{\pi}\int_0^\gamma\frac{\sin n\psi\sin\frac{1}{2}\psi\,d\psi}{\sqrt{2(\cos\psi-\cos\gamma)}}+\frac{2}{\pi}\int_\gamma^\pi\frac{\sin n\psi\cos\frac{1}{2}\psi\,d\psi}{\sqrt{2(\cos\gamma-\cos\psi)}},
\end{align*}
où il est essentiel de remarquer que, d’après la théorie citée, le second membre de l’équation (3) doit être réduit à moitié lorsque $n=0$, et que l’équation (4) ne s’applique pas à ce cas, $P_0$ n’entrant pas dans la série $H$.

Le procédé qui vient de nous conduire à cette double expression de $P_n$, n’est pas rigoureux en ce que nous n’avons pas démontré que les séries $G$ et%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{312}{XIX}{292}\DHead{292}{\footnotesize SUR LES SÉRIES DONT LE TERME GÉNÉRAL DÉPEND DE DEUX ANGLES,}}%
\Folio{L0312}{Volume I\enspace / \enspace XIX}{contents-b}{\PrintNumber{L0312}{292}}%
$H$ sont convergentes. Cette convergence a effectivement lieu, le cas excepté où $\psi=\gamma$, pour lequel les fonctions de $\psi$ que ces séries représentent, deviennent infinies. Mais comme la considération de ces séries exigerait trop de détails, nous ne nous y arrêterons pas et nous allons faire voir, à posteriori, et par un calcul très simple que les intégrales précédentes expriment en effet les coefficients du développement du radical:
\[
\frac{1}{\sqrt{1-2\alpha\cos\gamma+a^2}}.
\]
Si l’on désigne par $Q_n$ la première des deux intégrales contenues dans l’équation (3), on aura:
\[
Q_n=\frac{2}{\pi}\int_0^\gamma\frac{\cos n\psi\cos\frac{1}{2}\psi}{\sqrt{2(\cos\psi-\cos\gamma)}}\,d\psi
\]
et la valeur numérique de $Q_n$ sera évidemment inférieure à:
\[
\frac{2}{\pi}\int_0^\gamma\frac{\cos\frac{1}{2}\psi\,d\psi}{\sqrt{2(\cos\psi-\cos\gamma)}}=1.
\]
La série:
\[
\tfrac{1}{2}Q_0+Q_1\alpha+Q_2\alpha^2+\Dcdots{3}+Q_n\alpha^n+\Dcdots{3}
\]
dans laquelle $\alpha$ désigne une fraction positive ou négative, sera donc convergente. Pour en obtenir la somme, mettons à la place de $Q_0$, $Q_1$, $Q_2$, \Ddots{3} ce que ces lettres représentent. Il viendra ainsi:
\[
\frac{2}{\pi}\int_0^\gamma\frac{\cos\frac{1}{2}\psi\,d\psi}{\sqrt{2(\cos\psi-\cos\gamma)}}\,(\tfrac{1}{2}+\alpha\cos\psi+\alpha^2\cos2\psi+\Dcdots{3})
\]
ou, si l’on remplace dans l’intégrale la série convergente par sa valeur connue $\tfrac{1}{2}\cdot\dfrac{1-\alpha^2}{1-2\alpha\cos\psi+\alpha^2}$:
\[
\frac{1-\alpha^2}{\pi}\int_0^\gamma\frac{\cos\frac{1}{2}\psi\,d\psi}{\sqrt{2(\cos\psi-\cos\gamma)}}\cdot\frac{1}{1-2\alpha\cos\psi+\alpha^2}.
\]
L’introduction d’une nouvelle variable $s$ telle que $s\sin\dfrac{\gamma}{2}=\sin\dfrac{\psi}{2}$, changera l’intégrale en celle-ci:
\[
\frac{1-\alpha^2}{\pi}\int_0^1\frac{ds}{\sqrt{1-s^2}}\cdot\frac{1}{(1-\alpha)^2+4\alpha s^2\sin^2\frac{1}{2}\gamma}.
\]
L’intégration étant effectuée par les méthodes connues, on trouve:
\[
\tfrac{1}{2}\cdot\frac{1+\alpha}{\sqrt{1-2\alpha\cos\gamma+\alpha^2}}=\tfrac{1}{2}Q_0+Q_1\alpha+Q_2\alpha^2+\Dcdots{3}+Q_n\alpha^n+\Dcdots{3}.
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{313}{XIX}{293}\DHead{293}{\footnotesize ET QUI SERVENT A EXPRIMER DES FONCTIONS ARBITRAIRES ENTRE DES LIMITES DONNÉES.}}%
\Folio{L0313}{Volume I\enspace / \enspace XIX}{contents-b}{\PrintNumber{L0313}{293}}%
\noindent On pourrait obtenir d’une manière semblable la somme de la série:
\[
\tfrac{1}{2}R_0+R_1\alpha+R_2\alpha^2+\Dcdots{3}+R_n\alpha^n+\Dcdots{3},
\]
$R_n$ désignant pour abréger la seconde des intégrales (3). Mais on y parvient plus simplement par la considération suivante. Le terme général:
\[
R_n\alpha^n=\frac{2}{\pi}\alpha^n\int_\gamma^\pi\frac{\cos n\psi\sin\frac{1}{2}\psi\,d\psi}{\sqrt{2(\cos\gamma-\cos\psi)}}
\]
prendra cette autre forme, si l’on remplace $\psi$ par $\pi-\psi$, et que l’on observe qu’on a $\cos n(\pi-\psi)=(-1)^n\cos n\psi$:
\[
\frac{2}{\pi}(-\alpha)^n\int_0^{\pi-\gamma}\frac{\cos n\psi\cos\frac{1}{2}\psi\,d\psi}{\sqrt{2(\cos\psi-\cos(\pi-\gamma))}}.
\]
Sous cette forme, il est évident que ce terme général résulte de celui de la série déjà sommée et qui est:
\[
Q_n\alpha^n=\frac{2}{\pi}\alpha^n\int_0^\gamma\frac{\cos n\psi\cos\frac{1}{2}\psi\,d\psi}{\sqrt{2(\cos\psi-\cos\gamma)}}
\]
en changeant simultanément $\alpha$ en $-\alpha$ et $\gamma$ en $\pi-\gamma$. En faisant donc ce double changement dans l’expression de la somme de la première série, on trouve pour celle de la seconde:
\[
\tfrac{1}{2}\cdot\frac{1-\alpha}{\sqrt{1-2\alpha\cos\gamma+\alpha^2}}=\tfrac{1}{2}R_0+R_1\alpha+R_2\alpha^2+\Dcdots{3}+R_n\alpha^n+\Dcdots{3}.
\]
En ajoutant les deux séries, il vient:
\[
\frac{1}{\sqrt{1-2\alpha\cos\gamma+\alpha^2}}=\tfrac{1}{2}P_0+P_1\alpha+P_2\alpha^2+\Dcdots{3}+P_n\alpha^n+\Dcdots{3},
\]
$P_n$ désignant généralement l’expression (3), ce qu’il s’agissait de faire voir.

Pour vérifier l’équation (4), qui n’a pas lieu pour $n=0$, considérons d’abord la série dont le terme général est le produit de $\alpha^n$ et de la première des intégrales qui y entrent. Ce terme général est:
\[
-\frac{2}{\pi}\alpha^n\int_0^\gamma\frac{\sin n\psi\sin\frac{1}{2}\psi\,d\psi}{\sqrt{2(\cos\psi-\cos\gamma)}}.
\]
En attribuant à $n$ toutes les valeurs entières à partir de $n=1$, et faisant la%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{314}{XIX}{294}\DHead{294}{\footnotesize SUR LES SÉRIES DONT LE TERME GÉNÉRAL DÉPEND DE DEUX ANGLES,}}%
\Folio{L0314}{Volume I\enspace / \enspace XIX}{contents-b}{\PrintNumber{L0314}{294}}%
somme, il viendra:
\begin{align*}
&-\frac{2}{\pi}\int_0^\gamma\frac{\sin\tfrac12\psi\,d\psi}{\sqrt{2(\cos\psi-\cos\gamma)}}(\alpha\sin\psi+\alpha^2\sin2\psi+\Dcdots{3})\\
={}&-\frac{2}{\pi}\int_0^\gamma\frac{\sin\tfrac12\psi\,d\psi}{\sqrt{2(\cos\psi-\cos\gamma)}}\cdot\frac{\alpha\sin\psi}{1-2\alpha\cos\psi+\alpha^2}.
\end{align*}

\noindent En remarquant que l’on a:
\[
\frac{\alpha\sin\psi\sin\tfrac12\psi}{1-2\alpha\cos\psi+\alpha^2}=\tfrac12\cos\tfrac12\psi-\tfrac12\cdot\frac{(1-\alpha)^2\cos\tfrac12\psi}{1-2\alpha\cos\psi+\alpha^2},
\]
l’expression précédente devient:
\[
-\frac{1}{\pi}\int_0^\gamma\frac{\cos\tfrac12\psi\,d\psi}{\sqrt{2(\cos\psi-\cos\gamma)}}+\frac{(1-\alpha)^2}{\pi}\int_0^\gamma\frac{\cos\tfrac12\psi\,d\psi}{\sqrt{2(\cos\psi-\cos\gamma)}}\cdot\frac{1}{1-2\alpha\cos\psi+\alpha^2}.
\]
En mettant leurs valeurs pour ces deux intégrales dont la seconde s’est déjà présentée plus haut lorsqu’on a sommé la suite $\tfrac12Q_0+Q_1\alpha+\Dcdots{3}$, il viendra:
\[
-\frac{1}{2}+\frac{1}{2}\,\frac{1-\alpha}{\sqrt{1-2\alpha\cos\gamma+\alpha^2}}.
\]
Si l’on considère en second lieu la série dont le terme général est égal à la seconde des intégrales (4) multipliée par $\alpha^n$, on s’assurera, comme plus haut, que cette série résulte de celle qu’on vient de sommer, en changeant simultanément $\alpha$ en $-\alpha$ et $\gamma$ en $\pi-\gamma$. Cette nouvelle série a donc pour somme:
\[
-\frac{1}{2}+\frac{1}{2}\,\frac{1+\alpha}{\sqrt{1-2\alpha\cos\gamma+\alpha^2}}.
\]
En réunissant les deux résultats, on obtient cette égalité:
\[
\frac{1}{\sqrt{1-2\alpha\cos\gamma+\alpha^2}}-1=P_1\alpha+P_2\alpha^2+\Dcdots{3}+P_n\alpha^n+\Dcdots{3},
\]
$P_n$ étant donné par l’équation (4), qui se trouve ainsi vérifiée.

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 2.
\end{center}

Après ces préliminaires, nous allons considérer la série:
\begin{equation*}\tag*{(5)}
\frac{1}{4\pi}\Dsum(2n+1)\int_0^\pi d\theta'\sin\theta'\int_0^{2\pi}P_nf(\theta',\varphi')d\varphi',
\end{equation*}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{315}{XIX}{295}\DHead{295}{\footnotesize ET QUI SERVENT A EXPRIMER DES FONCTIONS ARBITRAIRES ENTRE DES LIMITES DONNÉES.}}%
\Folio{L0315}{Volume I\enspace / \enspace XIX}{contents-b}{\PrintNumber{L0315}{295}}%
\noindent le signe sommatoire s’étendant à toutes les valeurs entières de $n$ depuis zéro jusqu’à l’infini, et la fonction $f(\theta',\varphi')$ étant donnée d’une manière arbitraire depuis $\theta'=0$, $\varphi'=0$ jusqu’à $\theta'=\pi$, $\varphi'=2\pi$. On suppose seulement que cette fonction ne devient pas infinie entre ces limites. Quant à $P_n$, c’est le coefficient de $\alpha^n$ dans la valeur développée du radical:
\[
\frac{1}{\sqrt{1-2\alpha(\cos\theta\cos\theta'+\sin\theta\sin\theta'\cos(\varphi'-\varphi))+\alpha^2}}.
\]
On obtiendra ce coefficient, si l’on suppose:
\[
\cos\gamma=\cos\theta\cos\theta'+\sin\theta\sin\theta'\cos(\varphi'-\varphi)
\]
dans l’une des expressions de $P_n$ obtenues dans le paragraphe précédent.

Pour sommer la suite (5), nous considérerons la somme de ses $n+1$ premiers termes, et nous montrerons que cette somme converge vers une limite lorsqu’on fait croître indéfiniment le nombre entier $n$. Supposons d’abord $\theta=0$, cas auquel il sera très facile de ramener ensuite celui d’une valeur quelconque de cette variable. Cela étant, on aura $\cos\gamma=\cos\theta'$, et $P_n$ ne contiendra pas la variable $\varphi'$. Si l’on pose pour abréger:
\[
\frac{1}{2\pi}\int_0^{2\pi}f(\theta',\varphi')d\varphi'=F(\theta')
\]
et que l’on écrive $\gamma$ à la place de $\theta'$, la somme des $n+1$ premiers termes de la série deviendra:
\[
S=\tfrac12\int_0^\pi[P_0+3P_1+5P_2+\Dcdots{3}+(2n+1)P_n]F(\gamma)\sin\gamma\,d\gamma.
\]
La lettre $\theta'$ ayant été remplacée par $\gamma$, les expressions de $P_0$, $P_1$, $P_2$, \Ddots{3} seront celles qui résultent des équations (3) et (4), sans y rien changer.

La somme précédente peut être partagée en celles-ci:
\begin{align*}
T&=\tfrac12\int_0^\pi(P_0+P_1+P_2+\Dcdots{3}+P_n)F(\gamma)\sin\gamma\,d\gamma,\\
U&=\phantom{\tfrac12}\int_0^\pi(P_1+2P_2+\Dcdots{3}+nP_n)F(\gamma)\sin\gamma\,d\gamma,
\end{align*}
que nous examinerons l’une après l’autre. En introduisant dans la première les expressions de $P_0$, $P_1$, \Ddots{3}, $P_n$ données par l’équation (3) et ayant égard à%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{316}{XIX}{296}\DHead{296}{\footnotesize SUR LES SÉRIES DONT LE TERME GÉNÉRAL DÉPEND DE DEUX ANGLES,}}%
\Folio{L0316}{Volume I\enspace / \enspace XIX}{contents-b}{\PrintNumber{L0316}{296}}%
la formule connue:
\[
1+2\cos\psi+2\cos2\psi+\Dcdots{3}+2\cos n\psi=\frac{\sin\tfrac12(2n+1)\psi}{\sin\tfrac12\psi},
\]
il viendra:
\begin{align*}
T=\frac{1}{2\pi}\int_0^\pi d\gamma\,F(\gamma)\sin\gamma\biggl(&\int_0^\gamma\frac{\cos\tfrac12\psi}{\sqrt{2(\cos\psi-\cos\gamma)}}\cdot\frac{\sin\tfrac12(2n+1)\psi\,d\psi}{\sin\tfrac12\psi}\\
&+\int_\gamma^\pi\frac{\sin\tfrac12\psi}{\sqrt{2(\cos\gamma-\cos\psi)}}\cdot\frac{\sin\tfrac12(2n+1)\psi\,d\psi}{\sin\tfrac12\psi}\biggr).
\end{align*}
Quoique les intégrations relatives à $\psi$ doivent être effectuées entre des limites dépendant de la variable $\gamma$, à laquelle se rapporte l’autre intégration, on peut facilement intervertir l’ordre des deux intégrations. Il suffit pour cela de faire usage de la formule suivante:
\begin{equation*}\tag*{(6)}
\int_0^a dx\int_0^x\varphi(x,y)dy=\int_0^a dy\int_y^a\varphi(x,y)dx,
\end{equation*}
qu’il est très facile de démontrer et qui devient tout à fait évidente, lorsqu’on l’envisage sous un point de vue géométrique. En effet, si l’on conçoit que $x$, $y$, $\varphi(x,y)$ soient les coordonnées rectangulaires d’un point quelconque d’une surface courbe, on voit sur le champ que les intégrales précédentes représentent l’une et l’autre la partie de l’espace comprise entre cette surface, le plan des $x$, $y$ et les trois plans perpendiculaires à ce dernier et dont les équations sont $y=0$, $x=a$, et $y=x$.

On transformera la première partie de $T$, en l’assimilant au premier membre de l’égalité précédente et en remplaçant ce premier membre par le second, et l’on opérera en sens inverse pour la seconde partie de $T$. On trouve ainsi:
\[
T=\frac{1}{2\pi}\int_0^\pi\frac{\sin\tfrac12(2n+1)\psi}{\sin\tfrac12\psi}\varPi(\psi)d\psi,
\]
en posant pour abréger:
\[
\varPi(\psi)=\cos\tfrac12\psi\int_\psi^\pi\frac{F(\gamma)\sin\gamma\,d\gamma}{\sqrt{2(\cos\psi-\cos\gamma)}}+\sin\tfrac12\psi\int_0^\psi\frac{F(\gamma)\sin\gamma\,d\gamma}{\sqrt{2(\cos\gamma-\cos\psi)}}.
\]
$\varPi(\psi)$ sera une fonction de $\psi$ qui reste finie pour toute valeur de $\psi$ comprise entre 0 et $\pi$. En effet, si l’on désigne par $M$, abstraction faite du signe, la plus grande valeur de $F(\gamma)$ depuis $\gamma=0$ jusqu’à $\gamma=\pi$, il est évident que la%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{317}{XIX}{297}\DHead{297}{\footnotesize ET QUI SERVENT A EXPRIMER DES FONCTIONS ARBITRAIRES ENTRE DES LIMITES DONNÉES.}\DSig{G. Lejeune Dirichlet’s Werke.}{38}}%
\Folio{L0317}{Volume I\enspace / \enspace XIX}{contents-b}{\PrintNumber{L0317}{297}}%
valeur numérique de l’intégrale:
\[
\int_\psi^\pi\frac{F(\gamma)\sin\gamma\,d\gamma}{\sqrt{2(\cos\psi-\cos\gamma)}}
\]
est moindre que:
\[
M\int_\psi^\pi\frac{\sin\gamma\,d\gamma}{\sqrt{2(\cos\psi-\cos\gamma)}}=2M\cos\tfrac12\psi.
\]
L’autre intégrale est inférieure à $2M\sin\tfrac12\psi$ et par conséquent $\varPi(\psi)$ moindre que $2M$.

La fonction $\varPi(\psi)$ ne devenant pas infinie, on déterminera facilement la limite vers laquelle $T$ converge, au moyen d’un théorème qui se présente dans la théorie des séries de sinus et de cosinus. En posant $\psi=2\beta$, il viendra:
\[
T=\frac{1}{\pi}\int_0^{\frac{\pi}{2}}\frac{\sin(2n+1)\beta}{\sin\beta}\varPi(2\beta)d\beta
\]
et l’on conclura immédiatement de ce théorème (Voyez la note à la fin du Mémoire) que la limite de $T$ pour des valeurs de $n$ indéfiniment croissantes est égale à $\tfrac12\varPi(0)$. En ayant égard à ce que $\varPi(\psi)$ représente, on trouve:
\[
\varPi(0)=\int_0^\pi F(\gamma)\cos\tfrac12\gamma\,d\gamma.
\]
La limite vers laquelle $T$ converge, est donc $\tfrac12\int_0^\pi F(\gamma)\cos\tfrac12\gamma\,d\gamma$.

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 3.
\end{center}

Passons maintenant à la considération de $U$. En y mettant pour $P_1$, $P_2$, \Ddots{3}, $P_n$ les expressions que fournit l’équation (4), et intervertissant ensuite l’ordre des intégrations au moyen de la formule (6), on aura:
\begin{equation*}\tag*{(7)}
U=\frac{2}{\pi}\int_0^\pi\varTheta(\psi)(\sin\psi+2\sin2\psi+\Dcdots{3}+n\sin n\psi)d\psi,
\end{equation*}
en posant pour abréger:
\[
\varTheta(\psi)=-\sin\tfrac12\psi\int_\psi^\pi\frac{F(\gamma)\sin\gamma\,d\gamma}{\sqrt{2(\cos\psi-\cos\gamma)}}+\cos\tfrac12\psi\int_0^\psi\frac{F(\gamma)\sin\gamma\,d\gamma}{\sqrt{2(\cos\gamma-\cos\psi)}}.
\]
Les deux intégrales que renferme $\varTheta(\psi)$, étant les mêmes que celles qui entrent dans $\varPi(\psi)$, on conclut comme précédemment que la fonction $\varTheta(\psi)$ ne devient pas infinie. Mais il faut prouver de plus que $\varTheta(\psi)$ est une fonction continue, c’est-à-dire qui change par degrés insensibles lorsqu’on fait croître $\psi$ d’une%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{318}{XIX}{298}\DHead{298}{\footnotesize SUR LES SÉRIES DONT LE TERME GÉNÉRAL DÉPEND DE DEUX ANGLES,}}%
\Folio{L0318}{Volume I\enspace / \enspace XIX}{contents-b}{\PrintNumber{L0318}{298}}%
manière semblable, depuis $\psi=0$ jusqu’à $\psi=\pi$. Cette propriété a lieu quand même la fonction $F(\gamma)$ qui entre dans la composition de $\varTheta(\psi)$, serait discontinue, c’est-à-dire quand même la courbe dont $\gamma$ est l’abscisse et $F(\gamma)$ l’ordonnée, serait composée de parties non contigues. Il est toujours bien entendu que $F(\gamma)$ doit rester finie, condition qui est évidemment remplie dès qu’elle a lieu pour la fonction $f(\theta',\varphi')$ dont $F(\gamma)$ dérive. La même propriété appartient aussi à $\varPi(\psi)$, mais il n’était pas nécessaire d’y avoir égard dans l’examen que nous avons fait de $T$.

Pour prouver la propriété énoncée, il suffit évidemment de faire voir que cette propriété convient à chacune des intégrales que renferme $\varTheta(\psi)$. Si l’on suppose que dans la seconde de ces deux intégrales, $\psi$ augmente de la quantité positive $\varepsilon$, l’intégrale augmentera de:
\[
\int_0^{\psi+\varepsilon}\frac{F(\gamma)\sin\gamma\,d\gamma}{\sqrt{2(\cos\gamma-\cos(\psi+\varepsilon))}}-\int_0^\psi\frac{F(\gamma)\sin\gamma\,d\gamma}{\sqrt{2(\cos\gamma-\cos\psi)}}.
\]
Cette différence peut être mise sous cette forme:
\[
-\int_0^\psi F(\gamma)\biggl[\frac{\sin\gamma}{\sqrt{2(\cos\gamma-\cos\psi)}}-\frac{\sin\gamma}{\sqrt{2(\cos\gamma-\cos(\psi+\varepsilon))}}\biggr]d\gamma+\int_\psi^{\psi+\varepsilon}\frac{F(\gamma)\sin\gamma\,d\gamma}{\sqrt{2(\cos\gamma-\cos(\psi+\varepsilon))}}.
\]
Comme le facteur de $F(\gamma)$, dans la première de ces deux intégrales, reste évidemment toujours positif entre les limites de l’intégration, il est évident que l’intégrale est moindre, abstraction faite du signe, que l’intégrale de ce facteur prise entre les mêmes limites, multipliée par la plus grande valeur de $F(\gamma)$, que nous désignerons par $M$ comme plus haut.

L’intégration étant effectuée, on trouve pour la quantité que la valeur numérique de l’intégrale ne saurait surpasser:
\[
2M[\sin\tfrac12\psi-\sin\tfrac12(\psi-\varepsilon)+\sqrt{\sin\tfrac12\varepsilon\sin(\psi+\tfrac12\varepsilon)}].
\]
On trouve pareillement que la valeur numérique de la seconde intégrale est inférieure à:
\[
2M\sqrt{\sin\tfrac12\varepsilon\sin(\psi+\tfrac12\varepsilon)}.
\]
Les expressions précédentes s’évanouissant avec $\varepsilon$, il en résulte que l’accroissement de l’intégrale:
\[
\int_0^\psi\frac{F(\gamma)\sin\gamma\,d\gamma}{\sqrt{2(\cos\gamma-\cos\psi)}},
\]
correspondant à une augmentation infiniment petite de la variable $\psi$, est%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{319}{XIX}{299}\DHead{299}{\footnotesize ET QUI SERVENT A EXPRIMER DES FONCTIONS ARBITRAIRES ENTRE DES LIMITES DONNÉES.}\DSig{}{38\textsuperscript{*}}}%
\Folio{L0319}{Volume I\enspace / \enspace XIX}{contents-b}{\PrintNumber{L0319}{299}}%
lui-même une quantité infiniment petite. Cette intégrale sera donc une fonction continue de $\psi$.

Le même raisonnement s’appliquant à l’autre intégrale que renferme $\varTheta(\psi)$, la continuité de cette fonction se trouve établie.

Il est évident, à la seule inspection de l’expression de cette fonction, qu’elle s’évanouit aux deux limites $\psi=0$ et $\psi=\pi$, c’est-à-dire que l’on a ces deux équations:
\begin{equation*}
\varTheta(0)=0,\qquad\varTheta(\pi)=0.\tag*{(8)}
\end{equation*}

Posons pour abréger $\frac{d\varTheta(\psi)}{d\psi}=\varTheta'(\psi)$, et voyons quelle est la valeur de $\varTheta'(\psi)$, lorsque $\psi$ obtient la valeur particulière 0. Si l’on désigne, pour un instant, par $r$ et $s$ les deux intégrales contenues dans $\varTheta(\psi)$, on aura:
\[
\varTheta(\psi)=-r\sin\tfrac{1}{2}\psi+s\cos\tfrac{1}{2}\psi,
\]
et en différentiant:
\[
\varTheta'(\psi)=-\tfrac{1}{2}r\cos\tfrac{1}{2}\psi-\tfrac{1}{2}s\sin\tfrac{1}{2}\psi-\frac{dr}{d\psi}\sin\tfrac{1}{2}\psi+\frac{ds}{d\psi}\cos\tfrac{1}{2}\psi.
\]
Pour $\psi=0$, on a évidemment:
\[
r=\int_0^{\pi}F(\gamma)\cos\tfrac{1}{2}\gamma\,d\gamma,\qquad s=0.
\]
Pour déterminer $\frac{ds}{d\psi}$ dans ce même cas, on remarquera qu’à cause de $s=0$, $\frac{ds}{d\psi}$ est évidemment la limite du rapport:
\[
\frac{1}{\varepsilon}\int_0^{\varepsilon}\frac{F(\gamma)\sin\gamma\,d\gamma}{\sqrt{2(\cos\gamma-\cos\varepsilon)}},
\]
la quantité positive $\varepsilon$ décroissant indéfiniment. Ce rapport est compris entre les deux quantités:
\[
\frac{g}{\varepsilon}\int_0^{\varepsilon}\frac{\sin\gamma\,d\gamma}{\sqrt{2(\cos\gamma-\cos\varepsilon)}}\quad\text{et}\quad\frac{h}{\varepsilon}\int_0^{\varepsilon}\frac{\sin\gamma\,d\gamma}{\sqrt{2(\cos\gamma-\cos\varepsilon)}},
\]
ou ce qui revient au même, entre celles-ci:
\[
g\,\frac{\sin\frac{1}{2}\varepsilon}{\frac{1}{2}\varepsilon}\quad\text{et}\quad h\,\frac{\sin\frac{1}{2}\varepsilon}{\frac{1}{2}\varepsilon},
\]
$g$ et $h$ désignant les valeurs extrêmes de $F(\gamma)$ dans l’intervalle de l’intégration. Les expressions précédentes convergeant vers la limite $F(0)$, on aura $\frac{ds}{d\psi}=F(0)$, pour la valeur particulière $\psi=0$. On trouverait d’une manière semblable, la valeur de $\frac{dr}{d\psi}$ correspondant à $\psi=0$, valeur dont on n’a toutefois besoin que pour s’assurer qu’elle ne peut pas être infinie. Au moyen des%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{320}{XIX}{300}\DHead{300}{\footnotesize SUR LES SÉRIES DONT LE TERME GÉNÉRAL DÉPEND DE DEUX ANGLES,}}%
\Folio{L0320}{Volume I\enspace / \enspace XIX}{contents-b}{\PrintNumber{L0320}{300}}%
déterminations précédentes, on conclut:
\begin{equation*}
\varTheta'(0)=F(0)-\tfrac{1}{2}\int_0^{\pi}F(\gamma)\cos\tfrac{1}{2}\gamma\,d\gamma.\tag*{(9)}
\end{equation*}
Cela posé, reprenons l’expression de $U$ (7). La suite:
\[
\sin\psi+2\sin2\psi+\Dcdots{3}+n\sin n\psi
\]
étant mise sous la forme:
\[
-\frac{d}{d\psi}(\tfrac{1}{2}+\cos\psi+\cos2\psi+\Dcdots{3}+\cos n\psi)=-\tfrac{1}{2}\,\frac{d}{d\psi}\,\frac{\sin(2n+1)\frac{1}{2}\psi}{\sin\frac{1}{2}\psi},
\]
on aura:
\[
U=-\frac{1}{\pi}\int_0^{\pi}\varTheta(\psi)\frac{d}{d\psi}\,\frac{\sin(2n+1)\frac{1}{2}\psi}{\sin\frac{1}{2}\psi}\,d\psi.
\]
En intégrant par parties, on trouve:
\[
U=\frac{1}{\pi}\int_0^{\pi}\varTheta'(\psi)\,\frac{\sin(2n+1)\frac{1}{2}\psi}{\sin\frac{1}{2}\psi}\,d\psi,
\]
le terme:
\[
-\varTheta(\psi)\,\frac{\sin(2n+1)\frac{1}{2}\psi}{\sin\frac{1}{2}\psi}
\]
que cette opération fait sortir du signe, disparaissant. Cela résulte 1\textsuperscript{o} des deux équations (8) d’après lesquelles $\varTheta(\psi)$ s’évanouit aux limites, et 2\textsuperscript{o} de ce que cette fonction $\varTheta(\psi)$ reste continue dans toute l’étendue de l’intégration, comme nous l’avons fait voir plus haut.

Sous cette forme il est évident par le théorème déjà cité (Voyez la note à la fin du Mémoire) que $U$ converge vers la limite $\varTheta'(0)$, ou ce qui revient au même d’après l’équation (9), vers la limite:
\[
F(0)-\tfrac{1}{2}\int_0^{\pi}F(\gamma)\cos\tfrac{1}{2}\gamma\,d\gamma.
\]
Il est essentiel de remarquer que ce résultat ne cesse pas d’être exact, quand même la fonction $\varTheta'(\psi)$ deviendrait infinie pour certaines valeurs particulières de $\psi$. Quoique $\varTheta(\psi)$ conserve toujours une valeur finie, la même propriété ne convient pas toujours à la fonction dérivée $\varTheta'(\psi)$. Il serait au contraire facile de s’assurer que $\varTheta'(\psi)$ devient nécessairement infinie pour certaines valeurs particulières de la variable $\psi$, toutes les fois que la fonction $F(\gamma)$, dont $\varTheta(\psi)$ dépend, est une fonction discontinue.

Mais, comme on l’a déjà dit, cette circonstance n’empêchera pas le théorème de la note d’être applicable, la condition que ce théorème exige, et qui consiste en ce que l’intégrale $\int_0^{\psi}\varTheta'(\psi)\,d\psi=\varTheta(\psi)$ doit rester finie, étant évidemment remplie.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{321}{XIX}{301}\DHead{301}{\footnotesize ET QUI SERVENT A EXPRIMER DES FONCTIONS ARBITRAIRES ENTRE DES LIMITES DONNÉES.}}%
\Folio{L0321}{Volume I\enspace / \enspace XIX}{contents-b}{\PrintNumber{L0321}{301}}%
En réunissant les résultats qu’on vient d’obtenir, on conclura que la somme $S=T+U$ converge vers la limite $F(0)$ pour des valeurs croissantes de $n$. Il suit de là que la série (5), lorsqu’on y suppose $\theta=0$, est convergente et a pour somme $F(0)$, et comme l’on a posé plus haut:
\[
F(\theta')=\frac{1}{2\pi}\int_0^{2\pi}f(\theta',\varphi')\,d\varphi',
\]
cette somme sera donnée par l’intégrale $\frac{1}{2\pi}\int_0^{2\pi}f(0,\varphi')\,d\varphi'$.

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 4.
\end{center}

Pour passer plus facilement au cas général, où l’on attribue dans la série (5), à $\theta$ et $\varphi$ des valeurs quelconques, il convient de présenter sous une forme géométrique le résultat auquel on vient de parvenir. Pour cela, concevons une surface sphérique d’un rayon égal à l’unité. Si par un point fixe de cette surface on fait passer un arc de grand cercle, que nous considérons également comme fixe et prolongé d’un seul côté, la position d’un point quelconque de cette surface sera déterminée dès que l’on connaîtra l’arc de grand cercle compris entre ce point et le point fixe, et l’angle sphérique que cet arc forme avec l’arc fixe. Ces deux coordonnées polaires sphériques étant désignées par $\theta'$ et $\varphi'$, on embrassera évidemment la surface entière, en attribuant à $\theta'$ toutes les valeurs comprises entre $\theta'=0$ et $\theta'=\pi$, et à $\varphi'$ toutes celles comprises entre $\varphi'=0$ et $\varphi'=2\pi$, et il est également évident que l’élément de surface relatif à ces coordonnées, sera exprimé par $\sin\theta'\,d\theta'\,d\varphi'$. La fonction $f(\theta',\varphi')$ étant ainsi donnée pour la surface entière, on voit que l’intégrale:
\[
F(\theta')=\frac{1}{2\pi}\int_0^{2\pi}f(\theta',\varphi')\,d\varphi'
\]
est la moyenne de toutes les valeurs de cette fonction correspondant aux différents points de la circonférence d’un petit cercle, décrit de l’origine comme centre et avec un rayon sphérique égal à $\theta'$. Si la fonction $f(\theta',\varphi')$ devient indépendante de l’angle $\varphi'$, lorsqu’on y fait $\theta'=0$, on aura:
\[
F(0)=\frac{1}{2\pi}\int_0^{2\pi}f(0,\varphi')\,d\varphi'=f(0,\varphi'),
\]
et la somme de la série (5) coïncidera avec la valeur de la fonction relative à l’origine des coordonnées. Mais dans le cas général où la supposition de $\theta'=0$ ne fait pas disparaître $\varphi'$, la fonction $f(\theta',\varphi')$ aura une infinité de valeurs différentes à cette origine et sera discontinue dans tous les sens autour%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{322}{XIX}{302}\DHead{302}{\footnotesize SUR LES SÉRIES DONT LE TERME GÉNÉRAL DÉPEND DE DEUX ANGLES,}}%
\Folio{L0322}{Volume I\enspace / \enspace XIX}{contents-b}{\PrintNumber{L0322}{302}}%
de ce point. La somme de la série étant toujours exprimée par $\frac{1}{2\pi}\int_0^{2\pi}f(0,\varphi')\,d\varphi'$, sera alors la moyenne de toutes ces valeurs en nombre infini. On peut donc dire généralement que la série (5), lorsqu’on y pose $\theta=0$, a pour somme la moyenne de toutes les valeurs de $f(\theta',\varphi')$ qui ont lieu sur la circonférence d’un cercle infiniment petit et dont le centre est à l’origine des coordonnées.

Pour passer du cas où $\theta=0$, à celui où $\theta$ et $\varphi$ sont quelconques mais inférieures à $\pi$ et à $2\pi$, on pourrait transporter l’origine au point dont les coordonnées sphériques sont $\theta$ et $\varphi$. Mais on peut se dispenser de ce calcul, en examinant attentivement le terme général dans l’un et dans l’autre cas.

Dans les deux cas le terme général est exprimé par une intégrale double étendue à toute la surface sphérique, et dont l’élément est le produit de deux facteurs. Le premier:
\[
f(\theta',\varphi')\sin\theta'\,d\theta'\,d\varphi'
\]
exprimant l’élément de surface multiplié par la valeur de $f(\theta',\varphi')$ qui s’y rapporte, est le même dans les deux cas et il n’y a de différence que pour l’autre facteur $P_n$. Dans le premier cas, ce facteur $P_n$ est une certaine fonction de la distance sphérique $\theta'$ de l’élément de surface à l’origine des coordonnées, et dans le second cas, $P_n$ est la même fonction de $\gamma$, $\gamma$ étant donnée par l’équation:
\[
\cos\gamma=\cos\theta\cos\theta'+\sin\theta\sin\theta'\cos(\varphi'-\varphi).
\]
Or on sait, par la trigonométrie, que $\gamma$ est la distance des deux points ayant pour coordonnées $\theta$, $\varphi$ et $\theta'$, $\varphi'$, il est donc évident que les deux cas ne se distinguent qu’en ce que l’origine des distances qui coïncide avec celle des coordonnées dans le premier cas, se trouve dans le second au point quelconque $(\theta,\varphi)$. On voit donc que la série est de même nature dans l’un et l’autre cas, et comme on a prouvé la convergence de cette série pour le premier cas, en même temps qu’on en a obtenu la somme, on peut transporter au cas général le résultat trouvé plus haut. On trouve ainsi que la série (5) est une série convergente, et dont la somme est exprimée par la moyenne de toutes les valeurs de la fonction $f(\theta',\varphi')$, relatives aux différents points du contour d’un cercle infiniment petit ayant son centre au point $(\theta,\varphi)$. Cet énoncé embrasse tous les cas.

Lorsque le point $(\theta,\varphi)$ n’est pas du nombre de ceux autour desquels la fonction arbitrairement donnée pour toute l’étendue de la surface sphérique est discontinue, la moyenne précédente coïncidera avec $f(\theta,\varphi)$, qui est alors la somme de la série (5), ce qu’il s’agissait de faire voir.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{323}{XIX}{303}\DHead{303}{\footnotesize ET QUI SERVENT A EXPRIMER DES FONCTIONS ARBITRAIRES ENTRE DES LIMITES DONNÉES.}}%
\Folio{L0323}{Volume I\enspace / \enspace XIX}{contents-b}{\PrintNumber{L0323}{303}}%
Pour éclaircir cet énoncé par un exemple très simple, concevons qu’après avoir tracé un polygone sphérique quelconque, on suppose la fonction arbitraire $f(\theta',\varphi')$ égale à l’unité pour tous les points dans l’intérieur du polygone et égale à zéro pour les points extérieurs. Il faudra donc remplacer, dans la série (5), $f(\theta',\varphi')$ par l’unité et n’étendre ensuite la double intégration qu’à la surface du polygone. Les termes de la série étant ainsi complètement déterminés, si l’on substitue dans cette série des valeurs quelconques $\theta$ et $\varphi$, la valeur correspondante de la série sera l’unité ou zéro, selon que le point dont les coordonnées sont $\theta$, $\varphi$, sera situé en dedans ou en dehors du polygone. Dans le cas intermédiaire où le point $(\theta,\varphi)$ appartiendra au contour du polygone, la moyenne de toutes les valeurs de $f(\theta',\varphi')$ correspondant aux différents points du contour du cercle infiniment petit, sera évidemment $\frac{1}{2}$, valeur qui sera donc aussi celle de la série. Mais ce résultat cesse lui-même d’être exact, lorsque le point $(\theta,\varphi)$ appartient à la fois à deux parties différentes du contour, c’est-à-dire lorsque les coordonnées $\theta$, $\varphi$ sont celles d’un sommet du polygone, et il résulte de l’énoncé général qu’alors la somme de la série est égale à l’angle auquel ce sommet appartient, divisé par quatre droits.

\par\Needspace{6\baselineskip}%
\begin{center}
\S.~5.
\end{center}

Après avoir prouvé qu’une fonction $f(\theta,\varphi)$, arbitrairement donnée depuis $\theta=0$, $\varphi=0$ jusqu’à $\theta=\pi$, $\varphi=2\pi$, peut être exprimée par une série convergente dont le terme général $X_n$ est une expression rationnelle et entière du degré $n$, des quantités $\cos\theta$, $\sin\theta\cos\varphi$, $\sin\theta\sin\varphi$, telle que l’équation ($c$) soit satisfaite, il nous reste à faire voir que la même fonction n’est susceptible que d’un seul développement de cette espèce. Il suffit pour cela de prouver, que, si $Y_m$ est une expression de même nature que $X_n$ et du degré $m$, on a toujours\DMark{*)}\PrintNote{L0323-1}{303}{\DMark{*)}\, Mécanique céleste. Tome II. p. 31.}:
\begin{equation*}
\tag*{($d$)}
\int\!\int X_nY_m\sin\theta\,d\theta\,d\varphi=0,
\end{equation*}
les intégrations s’étendant depuis $\theta=0$, $\varphi=0$ jusqu’à $\theta=\pi$, $\varphi=2\pi$, et les indices $n$ et $m$ étant supposés différents. Si, après avoir remplacé dans l’intégrale précédente $X_n$ par les deux termes qui sont équivalents à cette expression en vertu de l’équation ($c$), on chasse, au moyen de l’intégration par parties, les coefficients différentiels qui sont ainsi introduits, et que l’on ait ensuite égard à l’équation aux différences partielles à laquelle $Y_m$ est supposé%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{324}{XIX}{304}\DHead{304}{\footnotesize SUR LES SÉRIES DONT LE TERME GÉNÉRAL DÉPEND DE DEUX ANGLES,}}%
\Folio{L0324}{Volume I\enspace / \enspace XIX}{contents-b}{\PrintNumber{L0324}{304}}%
satisfaire, il viendra:
\[
[n(n+1)-m(m+1)]\int\!\int X_nY_m\sin\theta\,d\theta\,d\varphi=0,
\]
résultat qui coïncide avec l’équation ($d$).

Cela posé, si la fonction $f(\theta,\varphi)$, qu’on suppose complètement donnée pour toutes les valeurs de $\theta$ et de $\varphi$ comprises entre $\theta=0$, $\varphi=0$ et $\theta=\pi$, $\varphi=2\pi$, était susceptible de deux développements différents, on aurait entre ces limites:
\[
Y_0+Y_1+Y_2+\Dcdots{3}+Y_n+\Dcdots{3}=Z_0+Z_1+Z_2+\Dcdots{3}+Z_n+\Dcdots{3},
\]
$Z_n$ désignant une expression de même nature que $Y_n$. En posant $X_n=Y_n-Z_n$, $X_n$ sera évidemment encore de même nature, et l’on conclut:
\[
X_0+X_1+X_2+\Dcdots{3}+X_n+\Dcdots{3}=0.
\]

Cette égalité ayant lieu entre les limites indiquées, si on l’intègre entre ces mêmes limites après l’avoir multipliée par $X_n\sin\theta\,d\theta\,d\varphi$, tous les termes, à l’exception d’un seul, disparaîtront en vertu de l’équation ($d$), et il viendra:
\[
\int\!\int X_n^2\sin\theta\,d\theta\,d\varphi=0,
\]
d’où suit qu’on a identiquement $X_n=0$, ce qu’il s’agissait de prouver.

Il n’est peut-être pas inutile de faire remarquer que la propriété importante qu’on vient de rappeler, n’est pas particulière aux séries dont les termes généraux satisfont à l’équation ($c$), comme on a paru le croire. Elle convient, au contraire, à toute autre forme de développement propre à exprimer une fonction arbitraire. Les termes d’un pareil développement sont toujours complètement déterminés, lorsque la fonction est donnée dans toute l’étendue de l’intervalle pour lequel elle peut être choisie à volonté. C’est ainsi, par exemple, qu’une fonction $f(x)$ donnée depuis $x=0$ jusqu’à $x=\pi$, n’est susceptible que d’un seul développement de la forme:
\[
a_1\sin x+a_2\sin2x+\Dcdots{3}+a_n\sin nx+\Dcdots{3},
\]
et l’on a nécessairement $a_n=\frac{2}{\pi}\int_0^{\pi}\sin nx\,f(x)\,dx$.

Comme $P_n$ considéré par rapport aux variables $\theta$, $\varphi$, est de même nature que $X_n$, on aura en vertu de l’équation ($d$):
\[
\int\!\int P_nY_m\sin\theta\,d\theta\,d\varphi=0,
\]
$n$ étant toujours supposé différent de $m$. Soit $Y'_m$ ce que $Y_m$ devient lorsqu’on y remplace $\theta$, $\varphi$ par $\theta'$, $\varphi'$; l’équation précédente donnera en y mettant $\theta'$, $\varphi'$%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{325}{XIX}{305}\DHead{305}{\footnotesize ET QUI SERVENT A EXPRIMER DES FONCTIONS ARBITRAIRES ENTRE DES LIMITES DONNÉES.}\DSig{G. Lejeune Dirichlet’s Werke.}{39}}%
\Folio{L0325}{Volume I\enspace / \enspace XIX}{contents-b}{\PrintNumber{L0325}{305}}%
à la place de $\theta$, $\varphi$, et réciproquement, ce qui ne change rien au coefficient $P_n$:
\[
\int\!\int P_nY'_m\sin\theta'\,d\theta'\,d\varphi'=0.
\]
Cela posé, si l’on suppose que, dans l’équation ($a$), la fonction $f(\theta,\varphi)$ se réduise à $Y_m$, tous les termes du second membre, à l’exception de celui dont l’indice est $m$, s’évanouiront en vertu de l’équation précédente et l’on obtient:
\begin{equation*}
\tag*{($e$)}
Y_m=\frac{2m+1}{4\pi}\int_0^{\pi}d\theta'\sin\theta'\int_0^{2\pi}P_mY'_m\,d\varphi',
\end{equation*}
résultat remarquable et qu’on a souvent occasion d’employer.

\par\Needspace{9\baselineskip}%
\begin{center}
\textbf{\Large Addition au Mémoire précédent.}
\end{center}

On a ces deux théorèmes:

„La fonction $f(\beta)$ restant finie depuis $\beta=0$ jusqu’à $\beta=h$ (où $0<h\overset{=}{<}\frac{1}{2}\pi$), l’intégrale $\int_0^h f(\beta)\frac{\sin k\beta}{\sin\beta}\,d\beta$ convergera vers $\frac{1}{2}\pi f(0)$, si la quantité positive $k$ devient infinie.“

„La fonction $f(\beta)$ restant finie depuis $\beta=g$ jusqu’à $\beta=h$, (où $0<g<h\overset{=}{<}\frac{1}{2}\pi$), l’intégrale $\int_g^h f(\beta)\frac{\sin k\beta}{\sin\beta}\,d\beta$ s’évanouira pour $k=\infty$.“

Ces deux théorèmes dont le premier est celui dont nous avons fait usage dans le Mémoire précédent, se démontrent d’une manière très simple lorsqu’on suppose d’abord que la fonction $f(\beta)$ reste continue et toujours croissante ou toujours décroissante entre les limites des intégrations\DMark{*)}\PrintNote{L0325-1}{305}{\DMark{*)}\, Journal de \textsc{Crelle}. Vol. IV, p. 165.\DMark{\textsuperscript{1})}}\PrintNote{L0325-2}{305}{\DMark{\textsuperscript{1})}\, S. 128 dieser Ausgabe von G. Lejeune Dirichlet’s Werken.\qquad K.}, et que l’on passe ensuite au cas général où cette fonction serait discontinue et alternativement croissante et décroissante entre ces limites, en décomposant les intégrales en d’autres entre les limites desquelles ni l’une ni l’autre de ces circonstances n’a plus lieu et dont les valeurs correspondant à $k=\infty$, résulteront par conséquent immédiatement du premier cas.

Pour que l’analyse par laquelle nous avons déterminé la limite de l’expression $U$ (\S.~3), soit complète, il est essentiel de remarquer que le premier des théorèmes précédents ne cesse pas d’être exact quand même la fonction $f(\beta)$ deviendrait infinie pour une ou pour plusieurs valeurs de $\beta$ différentes de zéro et comprises entre $\beta=0$ et $\beta=h$, pourvu qu’alors l’intégrale $\int_0^{\beta}f(\beta)\,d\beta=F(\beta)$ reste finie et continue depuis $\beta=0$ jusqu’à $\beta=h$.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{326}{XIX}{306}\DHead{306}{\footnotesize SUR LES SÉRIES DONT LE TERME GÉNÉRAL DÉPEND DE DEUX ANGLES ETC.}}%
\Folio{L0326}{Volume I\enspace / \enspace XIX}{contents-b}{\PrintNumber{L0326}{306}}%
Pour nous en assurer, supposons que $f(\beta)$ ne devienne infinie que pour $\beta=c$, le même raisonnement s’étendant sans difficulté au cas d’un plus grand nombre de valeurs. Désignons par $\varepsilon$ une quantité positive que nous supposerons invariable tandis que $k$ croît au-delà de toute limite, et décomposons l’intégrale $\int_0^h f(\beta)\frac{\sin k\beta}{\sin\beta}\,d\beta$ en quatre autres, ayant respectivement pour limites:
\[
0\text{ et }c-\varepsilon,\quad c-\varepsilon\text{ et }c,\quad c\text{ et }c+\varepsilon,\quad c+\varepsilon\text{ et }h.
\]

La fonction $f(\beta)$ ne devenant pas infinie entre les limites de la première et de la quatrième de ces nouvelles intégrales, ces intégrales deviendront respectivement $\frac{1}{2}\pi f(0)$ et $0$, pour $k=\infty$. Quant aux deux autres, on remarquera que la quantité arbitraire $\varepsilon$ peut être choisie assez petite pour que $f(\beta)$ conserve toujours le même signe depuis $\beta=c-\varepsilon$ jusqu’à $\beta=c$, et qu’il en soit de même pour l’intervalle compris entre $\beta=c$ et $\beta=c+\varepsilon$, ce dernier signe pouvant d’ailleurs être différent du premier, puisque $f(\beta)$ peut changer de signe en passant par l’infini.

(Cela aurait lieu par exemple si l’on avait $f(\beta)=-\frac{1}{2\sqrt{c-\beta}}$, tant que $\beta<c$, et $f(\beta)=\frac{1}{2\sqrt{\beta-c}}$, lorsque $\beta>c$. Dans ce cas, $F(\beta)$ serait $\sqrt{c-\beta}-\sqrt{c}$ ou $\sqrt{\beta-c}-\sqrt{c}$ selon que $\beta<c$ ou $\beta>c$, et remplirait par conséquent la condition énoncée plus haut, les expressions précédentes étant des fonctions continues de $\beta$ et coïncidant pour $\beta=c$.)

Cela posé, il est évident que la seconde et la troisième intégrale seront, abstraction faite du signe, et \textls{quel que soit} $k$, respectivement inférieures aux quantités:
\[
\frac{F(c)-F(c-\varepsilon)}{\sin(c-\varepsilon)},\quad\frac{F(c+\varepsilon)-F(c)}{\sin c}.
\]

Comme $F(\beta)$ est, par hypothèse, une fonction continue de $\beta$, et comme $c$ diffère de zéro et de tout autre multiple de $\pi$ (puisqu’on a $c<\frac{1}{2}\pi$), on voit que les valeurs précédentes peuvent devenir moindres que toute grandeur donnée, en choisissant $\varepsilon$ suffisamment petit.

Mais on a vu, d’un autre côté, que quelque petit que l’on suppose la quantité invariable $\varepsilon$, la somme des deux autres intégrales convergera toujours pour des valeurs croissantes de $k$, vers la limite $\frac{1}{2}\pi f(0)$, limite qui sera donc aussi celle de l’intégrale $\int_0^h f(\beta)\frac{\sin k\beta}{\sin\beta}\,d\beta$, pour $k=\infty$, ce qu’il s’agissait de prouver.

\DRule%
\par\endgroup%
\Needspace{.49\textheight}\bigskip%
\DMarkPage{L0327}{XX. Arithmetic progression, notice}%
\begingroup%
\PrintInfo{\DPage{327}{XX}{307}\DHead{}{}\DSig{}{39\textsuperscript{*}}}%
\PrintInfo{\DPage{328}{XX}{308}\DHead{}{}}%
\Folio{L0327}{Volume I\enspace / \enspace XX}{contents-b}{\PrintNumber{L0327}{307}--\PrintNumber{L0328}{308}}%
\begin{center}
{\Large BEWEIS EINES SATZES\\
UEBER DIE ARITHMETISCHE PROGRESSION.}

\smallskip

{\footnotesize VON}

\smallskip

G. LEJEUNE DIRICHLET.
\end{center}

\smallskip{}

\DBand{Bericht über die Verhandlungen der Königl. Preuss. Akademie der Wissenschaften.\ \ Jahrg. 1837, S. 108---110.}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{329}{XX}{309}\DHead{}{}}%
\Folio{L0329}{Volume I\enspace / \enspace XX}{contents-b}{\PrintNumber{L0329}{309}}%
\begin{center}
{\large BEWEIS EINES SATZES\\
UEBER DIE ARITHMETISCHE PROGRESSION.}
\end{center}

\begingroup\small\noindent [Auszug aus einer in der Akademie der Wissenschaften am 27. Juli 1837 gelesenen Abhandlung „über den Satz, dass jede arithmetische Progression, deren erstes Glied und Differenz keinen gemeinschaftlichen Factor haben, unendlich viele Primzahlen enthält.“]\par\endgroup

\DRule

Es existirte bisher kein strenger Beweis des Satzes,

\begingroup\leftskip=2.2em\noindent dass jede arithmetische Progression, deren erstes Glied und Differenz keinen gemeinschaftlichen Factor haben, unendlich viele Primzahlen enthält.\par\endgroup

\noindent Dieser Satz ist aber für die höhere Arithmetik nicht ohne Wichtigkeit, nicht nur weil derselbe bei verschiedenen Untersuchungen als Lemma benutzt werden kann, sondern auch weil derselbe als das Complement einer der schönsten Theorieen dieses Theiles der Wissenschaft anzusehen ist, der Lehre nämlich von den Linearformen der einfachen Divisoren der quadratischen Ausdrücke. Wird z. B. aus dem Fundamentalsatze dieser Lehre, dem sogenannten Reciprocitätsgesetze, gefolgert, dass der Ausdruck $x^2+7$ alle Primzahlen der drei Formen $7n+1$, $7n+2$, $7n+4$ und nur diese zu Divisoren hat, so bleibt ganz unentschieden, wie diese einfachen Divisoren unter jene Formen vertheilt sind. So lange der oben erwähnte Satz nicht bewiesen ist, wäre es denkbar, dass eine oder zwei der genannten Formen gar keine Primzahlen enthielten.

Was nun den Beweis des Satzes über die arithmetische Progression betrifft, so kann von demselben hier nur eine kurze Andeutung für den Fall gegeben werden, wo die Differenz der Progression eine ungerade Primzahl $p$ ist. Für diesen Fall gestaltet sich der Beweis, der eine gewisse Analogie mit den%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{330}{XX}{310}\DHead{310}{\footnotesize BEWEIS EINES SATZES UEBER DIE ARITHMETISCHE PROGRESSION.}}%
\Folio{L0330}{Volume I\enspace / \enspace XX}{contents-b}{\PrintNumber{L0330}{310}}%
von \textsc{Euler} in dem Capitel \textit{de seriebus ex evolutione productorum ortis} seiner \textit{Introductio in analysin infinitorum} entwickelten Betrachtungen darbietet\DMark{*)}\PrintNote{L0330-1}{310}{\DMark{*)}\, Band I, Cap. XV.}, dem Wesentlichen nach wie folgt:

Ist $\alpha$ eine primitive Wurzel der Primzahl $p$, so fallen die Reste:
\[
a_0,\quad a_1,\quad a_2,\quad \Ddots{3},\quad a_{p-2}
\]
der Potenzen:
\[
\alpha^0,\quad \alpha^1,\quad \alpha^2,\quad \Ddots{3},\quad \alpha^{p-2},
\]
wenn man von der Ordnung absieht, mit den Zahlen:
\[
1,\quad 2,\quad 3,\quad \Ddots{3},\quad p-1
\]
zusammen, und der Beweis des erwähnten Satzes erfordert für diesen Fall die Nachweisung, dass jede der $p-1$ Formen:
\[
np+a_0,\quad np+a_1,\quad np+a_2,\quad \Ddots{3},\quad np+a_{p-2}
\]
unendlich viele Primzahlen enthält.

Es sei $q$ irgend eine von $p$ verschiedene Primzahl, deren Index $\mu$ heisse, so dass also:
\[
a^\mu\equiv q\Dmod{p},
\]
es sei ferner $\omega$ eine Wurzel der Gleichung:
\begin{equation*}
\tag*{(1)}
\omega^{p-1}-1=0,
\end{equation*}
und man bilde die geometrische Reihe:
\[
\frac{1}{1-\omega^\mu\,\frac{1}{q^s}}=1+\omega^\mu\,\frac{1}{q^s}+\omega^{2\mu}\,\frac{1}{q^{2s}}+\Dcdots{3},
\]
in welcher $s$ positiv und grösser als \textit{Eins} ist. Multiplicirt man die ähnlichen Gleichungen, welche allen $q$, d. h. allen Primzahlen, mit Ausnahme der einzigen $p$ entsprechen, in einander, nimmt dann die natürlichen Logarithmen von beiden Seiten und entwickelt endlich die Logarithmen auf der ersten Seite nach Potenzen von $\omega$, indem man nach (1) die Vielfachen von $p-1$ in den Exponenten dieser Potenzen überall weglässt, so kommt:
\[
G_0+H_0+(G_1+H_1)\omega+\Dcdots{3}+(G_{p-2}+H_{p-2})\omega^{p-2}=\log L,
\]
wo $L$ die unendliche Reihe:%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{331}{XX}{311}\DHead{311}{\footnotesize BEWEIS EINES SATZES UEBER DIE ARITHMETISCHE PROGRESSION.}}%
\Folio{L0331}{Volume I\enspace / \enspace XX}{contents-b}{\PrintNumber{L0331}{311}}%
\[
\Dsum\limits_{n=0}^{n=\infty}\left(\frac{1}{(np+1)^s}+\frac{1}{(np+a_1)^s}\,\omega+\Dcdots{3}+\frac{1}{(np+a_{p-2})^s}\,\omega^{p-2}\right),
\]
\noindent $G_m$ die Summe der zur Potenz $-s$ erhobenen Primzahlen der Form $np+a_m$ bezeichnet, und auch das Bildungsgesetz von $H_m$ leicht zu erkennen ist. Diese Gleichung gilt für alle Wurzeln der Gleichung (1), welche Wurzeln bekanntlich, wenn $\omega$ gehörig gewählt ist, durch:
\[
1,\quad \omega,\quad \omega^2,\quad \Ddots{3},\quad \omega^{p-2}
\]
dargestellt werden können, und repräsentirt also $p-1$ besondere, diesen Wurzeln entsprechende Gleichungen.

Entwickelt man $G_m+H_m$ aus diesen Gleichungen, so erhält man:
\[
G_m+H_m=\frac{1}{p-1}\,(\log L_0+\omega^{-m}\log L_1+\omega^{-2m}\log L_2+\Dcdots{3}+\omega^{-(p-2)m}\log L_{p-2}),
\]
wo:
\[
L_0,\quad L_1,\quad \Ddots{3},\quad L_{p-2}
\]
die den Wurzeln:
\[
1,\quad \omega,\quad \Ddots{3},\quad \omega^{p-2}
\]
entsprechenden Werthe von $L$ bezeichnen.

Lässt man jetzt $s$ abnehmen und sich der Einheit ins Unendliche nähern, so wächst $L_0$ und also auch $\log L_0$ über alle Grenzen, während sich:
\[
L_1,\quad L_2,\quad \Ddots{3},\quad L_{p-2}
\]
endlichen Grenzen nähern. Es werden also auch:
\[
\log L_1,\quad \log L_2,\quad \Ddots{3},\quad \log L_{p-2}
\]
für $s=1$ endlich bleiben, wenn die Werthe, welche:
\[
L_1,\quad L_2,\quad \Ddots{3},\quad L_{p-2}
\]
für $s=1$ annehmen, alle von Null verschieden sind. Dass dieses der Fall ist, lässt sich für alle leicht zeigen, mit Ausnahme von $L_{\frac{p-1}{2}}$, der eine ausführliche Untersuchung erfordert. Man findet durch dieselbe, dass der Grenzwerth von $L_{\frac{p-1}{2}}$, wenn $p$ die Form $4\nu+3$ hat, durch:
\[
\frac{\pi}{p\sqrt{p}}\,(B-A)
\]
ausgedrückt ist, wo $\pi$ die halbe Peripherie für den Radius \textit{Eins} und $A$, $B$ respective die Summe der quadratischen Reste und Nicht-Reste von $p$ bezeichnen,%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{332}{XX}{312}\DHead{312}{\footnotesize BEWEIS EINES SATZES UEBER DIE ARITHMETISCHE PROGRESSION.}}%
\Folio{L0332}{Volume I\enspace / \enspace XX}{contents-b}{\PrintNumber{L0332}{312}}%
welche kleiner als $p$ sind, und man beweist leicht, dass immer $B>A$. Ist $p$ von der Form $4\nu+1$, so wird der Grenzwerth von $L_{\frac{p-1}{2}}$, der auch in diesem Falle von Null verschieden ist, durch einen Logarithmus gegeben, und hängt mit den kleinsten Zahlen $g$, $h$ zusammen, welche der Gleichung $g^2-ph^2=1$ genügen.

Da hiernach, wenn sich $s$ der Einheit nähert, bloss das erste Glied $\log L_0$ der zweiten Seite, und also die ganze zweite Seite der vorigen Gleichung über alle Grenzen hinaus wächst, so wird auch die erste Seite $G_m+H_m$ für $s=1$ unendlich. Man überzeugt sich aber leicht, dass $H_m$ in diesem Falle endlich bleibt, woraus dann sogleich folgt, dass die Summe der reciproken Primzahlen der Form $np+a_m$ unendlich ist, und dass folglich in dieser Form unendlich viele Primzahlen enthalten sind.

\DRule%
\par\endgroup%
\Needspace{.58\textheight}\bigskip%
\DMarkPage{L0333}{XXI. Primes in arithmetic progressions}%
\begingroup%
\PrintInfo{\DPage{333}{XXI}{313}\DHead{}{}\DSig{G. Lejeune Dirichlet’s Werke.}{40}}%
\PrintInfo{\DPage{334}{XXI}{314}\DHead{}{}}%
\Folio{L0333}{Volume I\enspace / \enspace XXI}{contents-b}{\PrintNumber{L0333}{313}--\PrintNumber{L0334}{314}}%
\begin{center}
{\Large\textbf{BEWEIS DES SATZES, DASS JEDE UNBEGRENZTE\\
ARITHMETISCHE PROGRESSION, DEREN ERSTES\\
GLIED UND DIFFERENZ GANZE ZAHLEN\\
OHNE GEMEINSCHAFTLICHEN FACTOR SIND,\\
UNENDLICH VIELE PRIMZAHLEN ENTHÄLT.}\par}

\smallskip

{\small VON\par}

\smallskip

G. LEJEUNE DIRICHLET.
\end{center}

\DBand{Abhandlungen der Königlich Preussischen Akademie der Wissenschaften von 1837, S. 45---81.}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{335}{XXI}{315}\DHead{}{}\DSig{}{40\textsuperscript{*}}}%
\Folio{L0335}{Volume I\enspace / \enspace XXI}{contents-b}{\PrintNumber{L0335}{315}}%
\newcommand{\turnedc}{\leavevmode\hbox{\pdfsave\pdfsetmatrix{-1 0 0 -1}\llap{\lower1ex\hbox{c}}\pdfrestore\phantom{c}}}
\begin{center}
{\large\textbf{BEWEIS DES SATZES,\\
DASS JEDE UNBEGRENZTE ARITHMETISCHE PROGRESSION,\\
DEREN ERSTES GLIED UND DIFFERENZ GANZE ZAHLEN OHNE\\
GEMEINSCHAFTLICHEN FACTOR SIND, UNENDLICH VIELE\\
PRIMZAHLEN ENTHÄLT.}\par}

{\small [Gelesen in der Akademie der Wissenschaften am 27. Juli 1837.]\par}
\end{center}
\DRule

Die aufmerksame Betrachtung der natürlichen Reihe der Primzahlen lässt an derselben eine Menge von Eigenschaften wahrnehmen, deren Allgemeinheit durch fortgesetzte Induction zu jedem beliebigen Grade von Wahrscheinlichkeit erhoben werden kann, während die Auffindung eines Beweises, der allen Anforderungen der Strenge genügen soll, mit den grössten Schwierigkeiten verbunden ist. Eines der merkwürdigsten Resultate dieser Art bietet sich dar, wenn man sämmtliche Glieder der Reihe durch dieselbe übrigens ganz beliebige Zahl dividirt. Nimmt man die Primzahlen aus, die im Divisor aufgehen und mithin unter den ersten Gliedern der Reihe vorkommen, so werden alle übrigen einen Rest lassen, welcher relative Primzahl zum Divisor ist, und das Resultat, welches sich bei fortgesetzter Division herausstellt, besteht darin, dass jeder Rest der genannten Art unaufhörlich wiederkehrt, und zwar so, dass das Verhältniss der Zahlen, welche für irgend zwei sol\turnedc{}he Reste bezeichnen, wie oft sie bis zu einem gewissen Gliede erschienen sind, bei immer weiter fortgesetzter Division die Einheit zur Grenze hat. Abstrahirt man von der zunehmenden Gleichmässigkeit des Vorkommens der einzelnen Reste und beschränkt das Beobachtungsresultat auf die nie aufhörende Wiederkehr eines jeden derselben, so lässt sich dasselbe in dem Satze aussprechen: „dass jede unbegrenzte arithmetische Reihe, deren erstes Glied und Differenz keinen gemeinschaftlichen Factor haben, unendlich viele Primzahlen enthält.“%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{336}{XXI}{316}\DHead{316}{\footnotesize BEWEIS EINES SATZES ÜBER DIE ANZAHL DER PRIMZAHLEN,}}%
\Folio{L0336}{Volume I\enspace / \enspace XXI}{contents-b}{\PrintNumber{L0336}{316}}%
Für diesen einfachen Satz existirte bis jetzt kein genügender Beweis, wie sehr auch ein solcher wegen der zahlreichen Anwendungen zu wünschen war, welche von dem Satze gemacht werden können. Der einzige Mathematiker, welcher die Begründung dieses Theorems versucht hat, ist, so viel ich weiss, \textsc{Legendre}\DMark{*)}\PrintNote{L0336-1}{316}{\DMark{*)}\, Théorie des Nombres. 4\textsuperscript{ième} Partie. \S. IX.}, für den diese Untersuchung ausser dem Reiz, welcher in der Schwierigkeit des Gegenstandes liegt, noch ein ganz besonderes Interesse durch den Umstand haben musste, dass er die erwähnte Eigenschaft der arithmetischen Progression bei früheren Arbeiten als Lemma benutzt hatte. \textsc{Legendre} macht den zu beweisenden Satz von der Aufgabe abhängig, die grösste Anzahl auf einander folgender Glieder einer arithmetischen Reihe zu finden, welche durch gegebene Primzahlen theilbar sein können, löst aber diese Aufgabe nur durch Induction. Versucht man, die auf diese Weise von ihm gefundene, durch die Einfachheit der Form des Resultates höchst merkwürdige Auflösung der Maximumsaufgabe zu beweisen, so stösst man auf grosse Schwierigkeiten, deren Ueberwindung mir nicht hat gelingen wollen. Erst nachdem ich den von \textsc{Legendre} eingeschlagenen Weg ganz verlassen hatte, bin ich auf einen völlig strengen Beweis des Theorems über die arithmetische Progression gekommen. Der von mir gefundene Beweis, welchen ich der Akademie in dieser Abhandlung vorzulegen die Ehre habe, ist nicht rein arithmetisch, sondern beruht zum Theil auf der Betrachtung stetig veränderlicher Grössen. Bei der Neuheit der dabei zur Anwendung kommenden Principien hat es mir zweckmässig geschienen, dem Beweise des Theorems in seiner ganzen Allgemeinheit die Behandlung des besonderen Falles vorauszuschicken, in welchem die Differenz der Progression eine ungerade Primzahl ist.

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 1.
\end{center}

Es sei $p$ eine ungerade Primzahl und $c$ eine primitive Wurzel derselben, so dass also die Reste der Potenzen:
\[c^0,\quad c^1,\quad c^2,\quad \Ddots{3},\quad c^{p-2},\]
bei der Division durch $p$, wenn man von ihrer Ordnung absieht, mit den Zahlen:
\[1,\quad 2,\quad 3,\quad \Ddots{3},\quad p-1\]
zusammenfallen. Ist $n$ eine nicht durch $p$ theilbare Zahl, so werden wir mit \textsc{Gauss} den Exponenten $\gamma<p-1$, welcher der Congruenz $c^\gamma\equiv n\Dmod{p}$%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{337}{XXI}{317}\DHead{317}{\footnotesize WELCHE IN UNBEGRENZTEN ARITHMETISCHEN PROGRESSIONEN ENTHALTEN SIND.}}%
\Folio{L0337}{Volume I\enspace / \enspace XXI}{contents-b}{\PrintNumber{L0337}{317}}%
genügt, den Index von $n$ nennen und, falls es nöthig sein sollte, mit $\gamma_n$ bezeichnen. Die Wahl der primitiven Wurzel $c$ ist gleichgültig, nur soll angenommen werden, dass man die einmal gewählte nicht ändere. In Bezug auf die eben definirten Indices gilt der leicht zu beweisende Satz, dass der Index eines Productes der Summe der Indices der Factoren, um das darin enthaltene Vielfache von $p-1$ vermindert, gleich ist. Ferner bemerke man, dass immer $\gamma_1=0$, $\gamma_{p-1}=\frac{1}{2}(p-1)$, so wie dass $\gamma_n$ gerade oder ungerade sein wird, je nachdem $n$ Quadratrest oder Nichtquadratrest von $p$ ist, oder mit Anwendung des \textsc{Legendre}’schen Zeichens, je nachdem:
\[\Dleg{n}{p}=+1\quad\text{oder}\quad\Dleg{n}{p}=-1\]
ist.

Es sei nun $q$ irgend eine von $p$ verschiedene Primzahl (2 nicht ausgeschlossen), und $s$ eine positive die Einheit übersteigende Grösse. Man bezeichne ferner mit $\omega$ irgend eine Wurzel der Gleichung:
\begin{equation*}\tag*{(1)}
\omega^{p-1}-1=0
\end{equation*}
und bilde die geometrische Reihe:
\begin{equation*}\tag*{(2)}
\frac{1}{1-\omega^\gamma\frac{1}{q^s}}=1+\omega^\gamma\frac{1}{q^s}+\omega^{2\gamma}\frac{1}{q^{2s}}+\omega^{3\gamma}\frac{1}{q^{3s}}+\Dcdots{3},
\end{equation*}
in welcher $\gamma$ den Index von $q$ bedeutet. Denkt man sich für $q$ alle von $p$ verschiedenen Primzahlen gesetzt und multiplicirt die so entstehenden Gleichungen in einander, so erhält man auf der zweiten Seite eine Reihe, deren Gesetz leicht zu erkennen ist. Ist nämlich $n$ irgend eine nicht durch $p$ theilbare ganze Zahl, und setzt man $n=q'^{m'}q''^{m''}\Ddots{3}$, wo $q'$, $q''$, \Ddots{3} verschiedene Primzahlen bezeichnen, so wird das allgemeine Glied die Form haben:
\[\omega^{m'\gamma_{q'}+m''\gamma_{q''}+\Dcdots{3}}\frac{1}{n^s}.\]
Nun ist aber:
\[m'\gamma_{q'}+m''\gamma_{q''}+\Dcdots{3}\equiv\gamma_n\Dmod{p-1},\]
und folglich wegen (1):
\[\omega^{m'\gamma_{q'}+m''\gamma_{q''}+\Dcdots{3}}=\omega^{\gamma_n}.\]

Man hat daher die Gleichung:
\begin{equation*}\tag*{(3)}
\Dprod\frac{1}{1-\omega^\gamma\frac{1}{q^s}}=\Dsum\omega^\gamma\frac{1}{n^s}=L,
\end{equation*}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{338}{XXI}{318}\DHead{318}{\footnotesize BEWEIS EINES SATZES ÜBER DIE ANZAHL DER PRIMZAHLEN,}}%
\Folio{L0338}{Volume I\enspace / \enspace XXI}{contents-b}{\PrintNumber{L0338}{318}}%
\noindent wo sich das Multiplicationszeichen auf die ganze Reihe der Primzahlen, mit alleiniger Ausnahme von $p$, erstreckt, während die Summation sich auf alle ganzen Zahlen von 1 bis $\infty$ bezieht, welche nicht durch $p$ theilbar sind. Der Buchstabe $\gamma$ bedeutet auf der ersten Seite $\gamma_q$, auf der zweiten dagegen $\gamma_n$.

Die eben gefundene Gleichung repräsentirt $p-1$ verschiedene Gleichungen, welche man erhält, wenn man für $\omega$ seine $p-1$ Werthe setzt. Bekanntlich lassen sich diese $p-1$ verschiedenen Werthe durch die Potenzen von einem derselben $\varOmega$ darstellen, wenn dieser gehörig gewählt wird, und sind dann:
\[\varOmega^0,\quad \varOmega^1,\quad \varOmega^2,\quad \Ddots{3},\quad \varOmega^{p-2}.\]

Wir werden, dieser Darstellung entsprechend, die verschiedenen Werthe $L$ der Reihe oder des Productes mit:
\begin{equation*}\tag*{(4)}
L_0,\quad L_1,\quad L_2,\quad \Ddots{3},\quad L_{p-2}
\end{equation*}
bezeichnen, wobei es einleuchtet, dass $L_0$ und $L_{\frac{1}{2}(p-1)}$ eine von der Wahl des Werthes $\varOmega$ unabhängige Bedeutung haben und sich resp. auf $\omega=1$, $\omega=-1$ beziehen.

Ehe wir weiter gehen, ist es nöthig, den Grund der oben gemachten Voraussetzung anzugeben, nach welcher $s>1$ sein sollte. Man überzeugt sich von der Nothwendigkeit dieser Beschränkung, wenn man auf den wesentlichen Unterschied Rücksicht nimmt, welcher zwischen zwei Arten von unendlichen Reihen stattfindet. Betrachtet man statt jedes Gliedes seinen Zahlenwerth oder, wenn es imaginär ist, seinen Modul, so können zwei Fälle eintreten. Es lässt sich nämlich entweder eine endliche Grösse angeben, welche die Summe von irgend welchen und noch so vielen dieser Zahlenwerthe oder Moduln stets übertrifft, oder diese Bedingung wird von keiner noch so grossen aber endlichen Zahl erfüllt. Im ersteren Falle ist die Reihe immer convergirend und hat eine völlig bestimmte Summe, welche von der Anordnung der Glieder ganz unabhängig ist, sei es nun, dass diese nur nach einer Dimension, sei es, dass sie nach zwei oder mehr Dimensionen fortschreiten, und eine sogenannte Doppel- oder vielfache Reihe bilden. Im zweiten der eben unterschiedenen Fälle \textls{kann} zwar die Reihe auch noch convergiren, aber diese Eigenschaft, so wie die Summe der Reihe, werden wesentlich durch die Art der Aufeinanderfolge der Glieder bedingt sein. Findet die Convergenz für eine gewisse Ordnung statt, so kann sie durch Aenderung dieser Ordnung aufhören, oder es kann, wenn dies nicht der Fall ist, die Summe der Reihe eine ganz andere werden. So ist z. B. von%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{339}{XXI}{319}\DHead{319}{\footnotesize WELCHE IN UNBEGRENZTEN ARITHMETISCHEN PROGRESSIONEN ENTHALTEN SIND.}}%
\Folio{L0339}{Volume I\enspace / \enspace XXI}{contents-b}{\PrintNumber{L0339}{319}}%
den beiden aus denselben Gliedern gebildeten Reihen:
\begin{gather*}
1-\frac{1}{\sqrt{2}}+\frac{1}{\sqrt{3}}-\frac{1}{\sqrt{4}}+\frac{1}{\sqrt{5}}-\frac{1}{\sqrt{6}}+\Dcdots{3},\\
1+\frac{1}{\sqrt{3}}-\frac{1}{\sqrt{2}}+\frac{1}{\sqrt{5}}+\frac{1}{\sqrt{7}}-\frac{1}{\sqrt{4}}+\Dcdots{3}
\end{gather*}
nur die erste convergirend, während die folgenden:
\begin{gather*}
1-\frac{1}{2}+\frac{1}{3}-\frac{1}{4}+\frac{1}{5}-\frac{1}{6}+\Dcdots{3},\\
1+\frac{1}{3}-\frac{1}{2}+\frac{1}{5}+\frac{1}{7}-\frac{1}{4}+\Dcdots{3}
\end{gather*}
zwar beide convergiren, aber keineswegs dieselbe Summe haben.

Was nun unsere unendliche Reihe $L$ betrifft, so gehört diese, wie leicht zu sehen ist, nur dann in die erste der beiden eben unterschiedenen Classen, wenn man $s>1$ annimmt, so dass also unter dieser Voraussetzung, wenn man $L=\lambda+\mu\sqrt{-1}$ setzt, $\lambda$ und $\mu$ völlig bestimmte endliche Werthe sind. Bezeichnet man nun mit:
\[
f_m+g_m\sqrt{-1}
\]
das Product der $m$ ersten Factoren der Form:
\[
\frac{1}{1-\omega^{\gamma}\frac{1}{q^s}},
\]
diese Factoren in einer beliebigen Ordnung gedacht, so wird man immer $m$ so gross nehmen können, dass sich unter diesen $m$ ersten Factoren alle diejenigen befinden, in denen $q<h$ ist, wo $h$ irgend eine ganze Zahl bezeichnet. Sobald $m$ diesen Grad von Grösse erreicht hat, wird offenbar jede der beiden Differenzen $f_m-\lambda$, $g_m-\mu$, abgesehen vom Zeichen, immerfort kleiner bleiben als:
\[
\frac{1}{h^s}+\frac{1}{(h+1)^s}+\Dcdots{3},
\]
wie weit man sich auch $m$ noch ferner wachsend denke. Unter der Annahme $s>1$ kann aber:
\[
\frac{1}{h^s}+\frac{1}{(h+1)^s}+\Dcdots{3}
\]
für ein gehörig grosses $h$ beliebig klein werden. Es ist somit bewiesen, dass das unendliche Product in (3) einen von der Ordnung seiner Factoren unabhängigen, der Reihe $L$ gleichen Werth hat. Ist hingegen $s=1$ oder $s<1$,%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{340}{XXI}{320}\DHead{320}{\footnotesize BEWEIS EINES SATZES ÜBER DIE ANZAHL DER PRIMZAHLEN,}}%
\Folio{L0340}{Volume I\enspace / \enspace XXI}{contents-b}{\PrintNumber{L0340}{320}}%
so ist dieser Beweis nicht mehr anwendbar, und in der That hat das unendliche Product in diesem Falle im Allgemeinen und unabhängig von der Ordnung der Factoren keinen bestimmten Werth mehr. Liesse sich bei einer gegebenen Art der Aufeinanderfolge der Factoren die Existenz eines Grenzwerthes für die ins Unendliche fortgesetzte Multiplication nachweisen, so würde zwar die Gleichung (3), gehörig verstanden, noch stattfinden aber zur Feststellung dieses Werthes keinen wesentlichen Nutzen mehr gewähren. Man müsste nämlich, wenn $q'$, $q''$, $q'''$, \Ddots{3} die der angenommenen Ordnung entsprechenden Werthe von $q$ sind, die Reihe $L$ als eine so zu ordnende vielfache Reihe betrachten, dass man zuerst diejenigen Glieder zu nehmen hätte, in denen $n$ nur den Primfactor $q'$ enthält, dann diejenigen der übrigen, in denen $n$ keine anderen Primfactoren als $q'$, $q''$ enthält, u. s. w. Durch die Nothwendigkeit, den Gliedern diese Ordnung zu geben, würde die Summation der Reihe eben so schwierig, als es die Untersuchung des Productes selbst ist, vor welchem die Reihe nur dann hinsichtlich der Einfachheit etwas voraus hat, wenn die Ordnung ihrer Glieder willkürlich ist, oder sich wenigstens nicht nach den Primfactoren in $n$ richtet.

\par\Needspace{6\baselineskip}%
\begin{center}
\S.~2.
\end{center}

Setzt man $s=1+\varrho$, so bleibt die Gleichung (3) gültig, wie klein man auch die positive Grösse $\varrho$ annehme. Wir wollen nun untersuchen, in welcher Art sich die darin enthaltene Reihe $L$ ändert, wenn man $\varrho$ unendlich klein werden lässt. Das Verhalten der Reihe ist in dieser Beziehung ein ganz verschiedenes, je nachdem $\omega$ der positiven Einheit gleich ist oder irgend einen anderen Werth hat. Um mit dem ersten Falle oder mit der Untersuchung von $L_0$ zu beginnen, betrachten wir die Summe:
\[
S=\frac{1}{k^{1+\varrho}}+\frac{1}{(k+1)^{1+\varrho}}+\frac{1}{(k+2)^{1+\varrho}}+\Dcdots{3},
\]
in welcher $k$ eine positive Constante bezeichnet. Schreibt man in der bekannten Formel:
\[
\int_0^1 x^{k-1}\log^{\varrho}\left(\frac{1}{x}\right)dx=\frac{\varGamma(1+\varrho)}{k^{1+\varrho}}
\]
für $k$ der Reihe nach $k$, $k+1$, $k+2$, \Ddots{3} und addirt, so kommt:
\[
S=\frac{1}{\varGamma(1+\varrho)}\int_0^1\log^{\varrho}\left(\frac{1}{x}\right)\frac{x^{k-1}}{1-x}\,dx.
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{341}{XXI}{321}\DHead{321}{\footnotesize WELCHE IN UNBEGRENZTEN ARITHMETISCHEN PROGRESSIONEN ENTHALTEN SIND.}\DSig{G. Lejeune Dirichlet’s Werke.}{41}}%
\Folio{L0341}{Volume I\enspace / \enspace XXI}{contents-b}{\PrintNumber{L0341}{321}}%
\noindent Addirt man $\frac{1}{\varrho}$ und subtrahirt zugleich:
\[
\frac{1}{\varrho}=\frac{\varGamma(\varrho)}{\varGamma(1+\varrho)}=\frac{1}{\varGamma(1+\varrho)}\int_0^1\log^{\varrho-1}\left(\frac{1}{x}\right)dx,
\]
so geht diese Gleichung über in:
\[
S=\frac{1}{\varrho}+\frac{1}{\varGamma(1+\varrho)}\int_0^1\left(\frac{x^{k-1}}{1-x}-\frac{1}{\log\left(\frac{1}{x}\right)}\right)\log^{\varrho}\left(\frac{1}{x}\right)dx,
\]
wo das zweite Glied für ein unendlich kleines $\varrho$ sich der endlichen Grenze:
\[
\int_0^1\left(\frac{x^{k-1}}{1-x}-\frac{1}{\log\left(\frac{1}{x}\right)}\right)dx
\]
nähert.

Betrachtet man statt der Reihe $S$ die allgemeinere, welche zwei positive Constanten $a$, $b$ enthält:
\[
\frac{1}{b^{1+\varrho}}+\frac{1}{(b+a)^{1+\varrho}}+\frac{1}{(b+2a)^{1+\varrho}}+\Dcdots{3},
\]
so braucht man diese nur in die Form:
\[
\frac{1}{a^{1+\varrho}}\left(\frac{1}{\left(\frac{b}{a}\right)^{1+\varrho}}+\frac{1}{\left(\frac{b}{a}+1\right)^{1+\varrho}}+\frac{1}{\left(\frac{b}{a}+2\right)^{1+\varrho}}+\Dcdots{3}\right)
\]
zu bringen und mit $S$ zu vergleichen, um sogleich zu sehen, dass sie einem Ausdrucke von folgender Form gleich ist:
\[
\frac{1}{a}\cdot\frac{1}{\varrho}+\varphi(\varrho),
\]
wo $\varphi(\varrho)$ für ein unendlich klein werdendes $\varrho$ sich einer endlichen Grenze nähert.

Die zu untersuchende Reihe $L_0$ besteht aus $p-1$ Partialreihen, wie:
\[
\frac{1}{m^{1+\varrho}}+\frac{1}{(p+m)^{1+\varrho}}+\frac{1}{(2p+m)^{1+\varrho}}+\Dcdots{3},
\]
wo man successive:
\[
m=1,\quad 2,\quad \Ddots{3},\quad p-1
\]
zu setzen hat. Man hat mithin:
\begin{equation*}
L_0=\frac{p-1}{p}\cdot\frac{1}{\varrho}+\varphi(\varrho),\tag*{(5)}
\end{equation*}
wo wieder $\varphi(\varrho)$ eine Function von $\varrho$ ist, die für ein unendlich kleines $\varrho$ einen%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{342}{XXI}{322}\DHead{322}{\footnotesize BEWEIS EINES SATZES ÜBER DIE ANZAHL DER PRIMZAHLEN,}}%
\Folio{L0342}{Volume I\enspace / \enspace XXI}{contents-b}{\PrintNumber{L0342}{322}}%
endlichen Werth annimmt, welchen man nach dem Vorigen leicht durch ein bestimmtes Integral ausdrücken könnte, was jedoch zu unserm Zwecke nicht erforderlich ist. Die Gleichung (5) zeigt, dass $L_0$ für ein unendlich kleines $\varrho$ den Werth $\infty$ erhält, und zwar so, dass $L_0-\frac{p-1}{p}\cdot\frac{1}{\varrho}$ endlich bleibt.

\par\Needspace{6\baselineskip}%
\begin{center}
\S.~3.
\end{center}

Nachdem wir gefunden haben, nach welchem Gesetze unsere Reihe, wenn darin $\omega=1$ angenommen wird, für abnehmende der Einheit sich nähernde Werthe von $s$ sich ändert, bleibt uns dieselbe Untersuchung auf die übrigen Wurzeln $\omega$ der Gleichung $\omega^{p-1}-1=0$ auszudehnen. Obgleich die Summe der Reihe $L$, so lange $s>1$, von der Ordnung der Glieder unabhängig ist, so wird es doch für diese Untersuchung vortheilhaft sein, sich die Glieder einander so folgend zu denken, dass die Werthe von $n$ wachsend fortschreiten. Es ist nämlich unter dieser Voraussetzung:
\[
\Dsum\omega^{\gamma}\frac{1}{n^s}
\]
eine Function von $s$, welche für alle positiven Werthe von $s$ stetig und endlich bleibt, so dass also namentlich die Grenze, der sich der Werth der Reihe nähert, wenn man darin $s=1+\varrho$ setzt und $\varrho$ unendlich klein werden lässt, und welche von der Ordnung der Glieder unabhängig ist, durch:
\[
\Dsum\omega^{\gamma}\frac{1}{n}
\]
ausgedrückt ist, was bei einer andern Ordnung nicht nothwendig der Fall wäre, indem für eine solche $\Dsum\omega^{\gamma}\frac{1}{n}$ von $\Dsum\omega^{\gamma}\frac{1}{n^{1+\varrho}}$ um eine endliche Grösse verschieden sein oder auch gar keinen Werth haben kann.

Um die eben ausgesprochene Behauptung zu beweisen, bezeichne man mit $h$ irgend eine ganze positive Zahl und drücke die Summe der $h(p-1)$ ersten Glieder der Reihe:
\[
\Dsum\omega^{\gamma}\frac{1}{n^s}
\]
mit Hülfe der schon oben gebrauchten für jedes positive $s$ gültigen Formel:
\[
\int_0^1 x^{n-1}\log^{s-1}\left(\frac{1}{x}\right)dx=\frac{\varGamma(s)}{n^s}
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{343}{XXI}{323}\DHead{323}{\footnotesize WELCHE IN UNBEGRENZTEN ARITHMETISCHEN PROGRESSIONEN ENTHALTEN SIND.}\DSig{}{41\textsuperscript{*}}}%
\Folio{L0343}{Volume I\enspace / \enspace XXI}{contents-b}{\PrintNumber{L0343}{323}}%
\noindent durch ein bestimmtes Integral aus. Man erhält so für diese Summe:
\[
\frac{1}{\varGamma(s)}\int_0^1\frac{\frac{1}{x}f(x)}{1-x^p}\log^{s-1}\left(\frac{1}{x}\right)dx-\frac{1}{\varGamma(s)}\int_0^1\frac{\frac{1}{x}f(x)}{1-x^p}x^{hp}\log^{s-1}\left(\frac{1}{x}\right)dx,
\]
wo man zur Abkürzung:
\[
f(x)=\omega^{\gamma_1}x+\omega^{\gamma_2}x^2+\Dcdots{3}+\omega^{\gamma_{p-1}}x^{p-1}
\]
gesetzt hat. Ist nun, wie wir voraussetzen, $\omega$ nicht $=1$, so ist das Polynom $\frac{1}{x}f(x)$ durch $1-x$ theilbar, denn man hat:
\[
f(1)=\omega^{\gamma_1}+\omega^{\gamma_2}+\Dcdots{3}+\omega^{\gamma_{p-1}}=1+\omega+\Dcdots{3}+\omega^{p-2}=0.
\]
Befreit man daher Zähler und Nenner des Bruches unter dem Integralzeichen von dem gemeinschaftlichen Factor $1-x$, so wird derselbe:
\[
\frac{t+u\sqrt{-1}}{1+x+x^2+\Dcdots{3}+x^{p-1}},
\]
wo $t$ und $u$ Polynome mit reellen Coefficienten bedeuten. Bezeichnen $T$ und $U$ die grössten Zahlenwerthe von $t$ und $u$ zwischen $x=0$ und $x=1$, so sind offenbar der reelle und imaginäre Theil des zweiten Integrals:
\[
\frac{1}{\varGamma(s)}\int_0^1\frac{\frac{1}{x}f(x)}{1-x^p}x^{hp}\log^{s-1}\left(\frac{1}{x}\right)dx
\]
respective kleiner als:
\begin{align*}
\frac{T}{\varGamma(s)}\int_0^1 x^{hp}\log^{s-1}\left(\frac{1}{x}\right)dx&=\frac{T}{(hp+1)^s},\\
\frac{U}{\varGamma(s)}\int_0^1 x^{hp}\log^{s-1}\left(\frac{1}{x}\right)dx&=\frac{U}{(hp+1)^s},
\end{align*}
und das Integral verschwindet demnach für $h=\infty$. Die Reihe:
\[
\Dsum\omega^{\gamma}\frac{1}{n^s}
\]
ist also, bei der angenommenen Ordnung ihrer Glieder, convergirend, und man hat für ihre Summe den Ausdruck:
\[
\Dsum\omega^{\gamma}\frac{1}{n^s}=\frac{1}{\varGamma(s)}\int_0^1\frac{\frac{1}{x}f(x)}{1-x^p}\log^{s-1}\left(\frac{1}{x}\right)dx.
\]
Diese Function von $s$ bleibt nicht nur selbst, so lange $s>0$ ist, stetig und%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{344}{XXI}{324}\DHead{324}{\footnotesize BEWEIS EINES SATZES ÜBER DIE ANZAHL DER PRIMZAHLEN,}}%
\Folio{L0344}{Volume I\enspace / \enspace XXI}{contents-b}{\PrintNumber{L0344}{324}}%
endlich, sondern dieselbe Eigenschaft kommt auch ihrem nach $s$ genommenen Differentialquotienten zu. Es genügt, um sich davon zu überzeugen, nach $s$ zu differentiiren und zu berücksichtigen, dass $\varGamma(s)$, $\frac{d\varGamma(s)}{ds}$, ebenfalls stetig und endlich sind, so wie dass $\varGamma(s)$ nicht Null wird, so lange $s$ positiv bleibt.

Setzen wir daher:
\[
\frac{1}{\varGamma(s)}\int_0^1\frac{\frac{1}{x}f(x)}{1-x^p}\log^{s-1}\left(\frac{1}{x}\right)dx=\psi(s)+\chi(s)\sqrt{-1},
\]
wo $\psi(s)$ und $\chi(s)$ reelle Functionen bedeuten, so haben wir nach einem bekannten Satze für ein positives $\varrho$:
\begin{equation*}
\psi(1+\varrho)=\psi(1)+\varrho\psi'(1+\delta\varrho),\quad\chi(1+\varrho)=\chi(1)+\varrho\chi'(1+\varepsilon\varrho),\tag*{(6)}
\end{equation*}
wo zur Abkürzung:
\[
\psi'(s)=\frac{d\psi(s)}{ds},\quad\chi'(s)=\frac{d\chi(s)}{ds}
\]
gesetzt ist und $\delta$ und $\varepsilon$ positive von $\varrho$ abhängige Brüche bedeuten.

Es versteht sich übrigens von selbst, dass für $\omega=-1$:
\[
\chi(s)=0
\]
ist, und dass, wenn man von einer imaginären Wurzel $\omega$ zu ihrer conjugirten $\frac{1}{\omega}$ übergeht, $\psi(s)$ denselben Werth behält, $\chi(s)$ aber den entgegengesetzten annimmt.

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 4.
\end{center}

Wir haben jetzt nachzuweisen, dass die endliche Grenze, der sich:
\[
\Dsum\omega^\gamma\frac{1}{n^{1+\varrho}},
\]
unter der Voraussetzung; dass $\omega$ nicht die Wurzel 1 bedeutet, nähert, wenn man das positive $\varrho$ unendlich klein werden lässt, von Null verschieden ist. Diese Grenze ist nach dem vorigen Paragraphen:
\[
\Dsum\omega^\gamma\frac{1}{n}
\]
und durch das Integral:
\[
\Dsum\omega^\gamma\frac{1}{n}=-\int_0^1\frac{\frac{1}{x}f(x)}{x^p-1}dx
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{345}{XXI}{325}\DHead{325}{\footnotesize WELCHE IN UNBEGRENZTEN ARITHMETISCHEN PROGRESSIONEN ENTHALTEN SIND.}}%
\Folio{L0345}{Volume I\enspace / \enspace XXI}{contents-b}{\PrintNumber{L0345}{325}}%
\noindent gegeben, welches sich leicht durch Logarithmen und Kreisfunctionen ausdrücken lässt.

Irgend ein Linearfactor des Nenners $x^p-1$ ist:
\[
x-e^{\frac{2m\pi}{p}\sqrt{-1}},
\]
wo $m$ aus der Reihe 0, 1, 2, \Ddots{3}, $p-1$ zu nehmen ist. Zerlegt man:
\[
\frac{\frac{1}{x}f(x)}{x^p-1}
\]
in Partialbrüche, so wird nach den bekannten Formeln der Zähler des Bruches:
\[
\frac{A_m}{x-e^{\frac{2m\pi}{p}\sqrt{-1}}}
\]
durch den Ausdruck:
\[
\frac{\frac{1}{x}f(x)}{px^{p-1}}
\]
gegeben, wo $x=e^{\frac{2m\pi}{p}\sqrt{-1}}$ zu setzen ist. Man hat also:
\[
A_m=\frac{1}{p}f\left(e^{\frac{2m\pi}{p}\sqrt{-1}}\right).
\]
Substituirt man diesen Werth und bemerkt, dass $A_0=0$ ist, so erhält man:
\[
\Dsum\omega^\gamma\frac{1}{n}=-\frac{1}{p}\Dsum f\left(e^{\frac{2m\pi}{p}\sqrt{-1}}\right)\int_0^1\frac{dx}{x-e^{\frac{2m\pi}{p}\sqrt{-1}}},
\]
wo sich die Summe auf der zweiten Seite von $m=1$ bis $m=p-1$ erstreckt.

Die Function:
\[
f\left(e^{\frac{2m\pi}{p}\sqrt{-1}}\right)
\]
ist die bekannte in der Kreistheilung vorkommende und lässt sich leicht auf:
\[
f\left(e^{\frac{2\pi}{p}\sqrt{-1}}\right)
\]
zurückführen. Es ist nämlich:
\[
f\left(e^{\frac{2m\pi}{p}\sqrt{-1}}\right)=\Dsum\omega^{\gamma_g}e^{gm\frac{2\pi}{p}\sqrt{-1}},
\]
wo sich die Summe von $g=1$ bis $g=p-1$ erstreckt. Setzt man statt $gm$ den jedesmaligen Rest $h$ nach dem Modul $p$, so sind 1, 2, \Ddots{3}, $p-1$ die%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{346}{XXI}{326}\DHead{326}{\footnotesize BEWEIS EINES SATZES ÜBER DIE ANZAHL DER PRIMZAHLEN,}}%
\Folio{L0346}{Volume I\enspace / \enspace XXI}{contents-b}{\PrintNumber{L0346}{326}}%
verschiedenen Werthe von $h$, und man hat, wegen $gm\equiv h\Dmod{p}$:
\[
\gamma_g\equiv\gamma_h-\gamma_m\Dmod{p-1}.
\]
Schreibt man also zugleich $\gamma_h-\gamma_m$ für $\gamma_g$, was wegen der Gleichung $\omega^{p-1}-1=0$ erlaubt ist, so kommt:
\[
f\left(e^{\frac{2m\pi}{p}\sqrt{-1}}\right)=\omega^{-\gamma_m}\Dsum\omega^{\gamma_h}e^{h\frac{2\pi}{p}\sqrt{-1}}=\omega^{-\gamma_m}f\left(e^{\frac{2\pi}{p}\sqrt{-1}}\right).
\]
Die obige Gleichung wird so:
\[
\Dsum\omega^\gamma\frac{1}{n}=-\frac{1}{p}f\left(e^{\frac{2\pi}{p}\sqrt{-1}}\right)\Dsum\omega^{-\gamma_m}\int_0^1\frac{dx}{x-e^{\frac{2m\pi}{p}\sqrt{-1}}}.
\]
Nun ist für einen positiven Bruch $\alpha$:
\[
\int_0^1\frac{dx}{x-e^{2\alpha\pi\sqrt{-1}}}=\log(2\sin\alpha\pi)+\frac{\pi}{2}(1-2\alpha)\sqrt{-1},
\]
folglich:
\[
\Dsum\omega^\gamma\frac{1}{n}=-\frac{1}{p}f\left(e^{\frac{2\pi}{p}\sqrt{-1}}\right)\Dsum\omega^{-\gamma_m}\left(\log\left(2\sin\frac{m\pi}{p}\right)+\frac{\pi}{2}\left(1-\frac{2m}{p}\right)\sqrt{-1}\right).
\]

Obgleich dieser Ausdruck für $\Dsum\omega^\gamma\frac{1}{n}$ sehr einfach ist, so kann man doch im Allgemeinen nicht daraus schliessen, dass $\Dsum\omega^\gamma\frac{1}{n}$ einen von Null verschiedenen Werth hat. Es fehlt noch an gehörigen Principien zur Feststellung der Bedingungen, unter denen transcendente Verbindungen, welche unbestimmte ganze Zahlen enthalten, verschwinden können. Die verlangte Nachweisung gelingt jedoch für den besonderen Fall, wo $\omega=-1$ ist. Für die imaginären Werthe von $\omega$ werden wir im folgenden Paragraphen ein anderes Verfahren angeben, welches aber auf den genannten besonderen Fall nicht anwendbar ist.

Unter der Voraussetzung, dass $\omega=-1$ ist, erhält man, mit Berücksichtigung, dass $\gamma_m$ gerade oder ungerade ist, je nachdem:
\[
\Dleg{m}{p}=+1\quad\text{oder}\quad=-1,
\]
und dass folglich:
\[
(-1)^{-\gamma_m}=\Dleg{m}{p}
\]
ist, so wie dass:
\[
(-1)^{\gamma_n}=\Dleg{n}{p},
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{347}{XXI}{327}\DHead{327}{\footnotesize WELCHE IN UNBEGRENZTEN ARITHMETISCHEN PROGRESSIONEN ENTHALTEN SIND.}}%
\Folio{L0347}{Volume I\enspace / \enspace XXI}{contents-b}{\PrintNumber{L0347}{327}}%
\noindent als Grenze von $L_{\frac{1}{2}(p-1)}$ für ein unendlich klein werdendes $\varrho$:
\[
\Dsum\Dleg{n}{p}\frac{1}{n}=-\frac{1}{p}f\left(e^{\frac{2\pi}{p}\sqrt{-1}}\right)\Dsum\Dleg{m}{p}\left(\log\left(2\sin\frac{m\pi}{p}\right)+\frac{\pi}{2}\left(1-\frac{2m}{p}\right)\sqrt{-1}\right),
\]
oder einfacher, da $\Dsum\Dleg{m}{p}=0$ ist, wenn von $m=1$ bis $m=p-1$ summirt wird:
\[
\Dsum\Dleg{n}{p}\frac{1}{n}=-\frac{1}{p}f\left(e^{\frac{2\pi}{p}\sqrt{-1}}\right)\Dsum\Dleg{m}{p}\left(\log\left(2\sin\frac{m\pi}{p}\right)-\frac{\pi}{p}m\sqrt{-1}\right).
\]

Es sind jetzt zwei Fälle zu unterscheiden, je nachdem die Primzahl $p$ die Form $4\mu+3$ oder $4\mu+1$ hat. Im ersteren Falle ist für zwei Werthe, wie $m$ und $p-m$, die sich zu $p$ ergänzen:
\[
\Dleg{m}{p}=-\Dleg{p-m}{p}\quad\text{und}\quad\sin\frac{m\pi}{p}=\sin\frac{(p-m)\pi}{p}.
\]
Mithin verschwindet der reelle Theil der Summe, und man erhält, wenn man mit $a$ die Werthe von $m$ bezeichnet, für welche $\Dleg{m}{p}=1$, und mit $b$ diejenigen, für welche $\Dleg{m}{p}=-1$, oder mit anderen Worten, wenn $a$ und $b$ die Quadratreste und Nichtquadratreste von $p$ bedeuten, welche kleiner als $p$ sind:
\[
\Dsum\Dleg{n}{p}\frac{1}{n}=\frac{\pi}{p^2}f\left(e^{\frac{2\pi}{p}\sqrt{-1}}\right)(\Dsum a-\Dsum b)\sqrt{-1}.
\]
Ist $p=4\mu+1$, so verschwindet der imaginäre Theil der Summe, weil alsdann $\Dleg{m}{p}=\Dleg{p-m}{p}$, und man erhält:
\[
\Dsum\Dleg{n}{p}\frac{1}{n}=\frac{1}{p}f\left(e^{\frac{2\pi}{p}\sqrt{-1}}\right)\log\frac{\Dprod\sin\frac{b\pi}{p}}{\Dprod\sin\frac{a\pi}{p}},
\]
wo sich die durch $\Dprod$ angedeutete Multiplication auf alle $a$ oder $b$ erstreckt.

Bemerkt man jetzt, dass, unter der hier gemachten Annahme: $\omega=-1$, nach bekannten Formeln\DMark{*)}\PrintNote{L0347-1}{327}{\DMark{*)}\, Comment. Gotting. rec. Vol. I oder die Abhandlungen unserer Akademie, Jahrg. 1835\,\DMark{\textsuperscript{1})}.}\PrintNote{L0347-2}{327}{\DMark{\textsuperscript{1})}\, S. 9, Band II von Gauss’ Werken oder S. 254 und S. 268 dieser Ausgabe von G. Lejeune Dirichlet’s Werken.\quad K.}
\[
f\left(e^{\frac{2\pi}{p}\sqrt{-1}}\right)\quad\text{im ersteren Falle}\quad\sqrt{p}\sqrt{-1},\quad\text{im letzteren}\quad\sqrt{p}
\]
ist, so kommt respective:
\[
\Dsum\Dleg{n}{p}\frac{1}{n}=\frac{\pi}{p\sqrt{p}}(\Dsum b-\Dsum a),\quad\Dsum\Dleg{n}{p}\frac{1}{n}=\frac{1}{\sqrt{p}}\log\frac{\Dprod\sin\frac{b\pi}{p}}{\Dprod\sin\frac{a\pi}{p}}.
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{348}{XXI}{328}\DHead{328}{\footnotesize BEWEIS EINES SATZES ÜBER DIE ANZAHL DER PRIMZAHLEN.}}%
\Folio{L0348}{Volume I\enspace / \enspace XXI}{contents-b}{\PrintNumber{L0348}{328}}%
Für den Fall, wo $p=4\mu+3$ ist, sieht man sogleich, dass $\Dsum\Dleg{n}{p}\frac{1}{n}$ von Null verschieden ist, indem $\Dsum a+\Dsum b=\frac{1}{2}p(p-1)$ ungerade ist und mithin nicht $\Dsum a=\Dsum b$ sein kann. Um dasselbe für $p=4\mu+1$ zu beweisen, nehme man die aus der Kreistheilung bekannten Gleichungen\DMark{*)}\PrintNote{L0348-1}{328}{\DMark{*)}\, Disq. arith. art. 357.} zu Hülfe:
\[
2\Dprod\left(x-e^{\frac{2a\pi}{p}\sqrt{-1}}\right)=Y-Z\sqrt{p},\quad2\Dprod\left(x-e^{\frac{2b\pi}{p}\sqrt{-1}}\right)=Y+Z\sqrt{p},
\]
wo $Y$ und $Z$ Polynome mit ganzen Coefficienten bedeuten. Setzt man in diesen Gleichungen und der daraus folgenden:
\[
4\frac{x^p-1}{x-1}=Y^2-pZ^2
\]
$x=1$ und nennt $g$ und $h$ die ganzen Zahlen, welchen $Y$ und $Z$ gleich werden, so kommt, nach einigen leichten Reductionen:
\[
2^{\frac{p+1}{2}}\Dprod\sin\frac{a\pi}{p}=g-h\sqrt{p},\quad2^{\frac{p+1}{2}}\Dprod\sin\frac{b\pi}{p}=g+h\sqrt{p},\quad g^2-ph^2=4p.
\]
Aus der letzten Gleichung folgt, dass $g$ durch $p$ theilbar ist. Setzt man daher $g=pk$, und dividirt die beiden ersten durch einander, so erhält man:
\[
\frac{\Dprod\sin\frac{b\pi}{p}}{\Dprod\sin\frac{a\pi}{p}}=\frac{k\sqrt{p}+h}{k\sqrt{p}-h},\quad h^2-pk^2=-4.
\]

Nach der zweiten dieser Gleichungen kann $h$ nicht Null sein, folglich sind die beiden Seiten der ersten von der Einheit verschieden, woraus sogleich mit Berücksichtigung des oben erhaltenen Ausdruckes folgt, dass $\Dsum\Dleg{n}{p}\frac{1}{n}$ nicht den Werth Null haben kann, w.\ z.\ b.\ w.

Man kann noch hinzufügen, dass die Summe $\Dsum\Dleg{n}{p}\frac{1}{n}$, da sie als Grenzwerth eines Products aus lauter positiven Factoren, nämlich als Grenzwerth von:
\[
\Dprod\frac{1}{1-\Dleg{q}{p}\frac{1}{q^{1+\varrho}}},
\]
für ein unendlich klein werdendes $\varrho$ auch nicht negativ sein kann, nothwendig positiv sein wird.

Aus dieser Bemerkung folgen unmittelbar zwei wichtige und auf anderem%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{349}{XXI}{329}\DHead{329}{\footnotesize WELCHE IN UNBEGRENZTEN ARITHMETISCHEN PROGRESSIONEN ENTHALTEN SIND.}\DSig{G. Lejeune Dirichlet’s Werke.}{42}}%
\Folio{L0349}{Volume I\enspace / \enspace XXI}{contents-b}{\PrintNumber{L0349}{329}}%
Wege wahrscheinlich sehr schwer zu beweisende Sätze, von denen der auf den Fall $p=4\mu+3$ bezügliche darin besteht, dass für eine Primzahl dieser Form immer $\Dsum b>\Dsum a$ ist. Wir wollen uns jedoch bei diesen Folgerungen unserer Methode hier nicht aufhalten, da wir bei einer anderen Untersuchung Gelegenheit finden werden, auf diesen Gegenstand zurückzukommen.

\par\Needspace{6\baselineskip}%
\begin{center}\S.~5.\end{center}

Um für $L_m$, wenn $m$ weder 0 noch $\frac12(p-1)$ ist, nachzuweisen, dass sein einem unendlich kleinen $\varrho$ entsprechender Grenzwerth von Null verschieden ist, nehme man den Logarithmus von:
\[\Dprod\frac{1}{1-\omega^\gamma\frac{1}{q^{1+\varrho}}}\]
und entwickele den Logarithmus jedes Factors mittelst der Formel:
\[-\log(1-x)=x+\tfrac12x^2+\tfrac13x^3+\Dcdots{3}.\]
Man findet so:
\[\Dsum\omega^\gamma\frac{1}{q^{1+\varrho}}+\tfrac12\Dsum\omega^{2\gamma}\frac{1}{(q^2)^{1+\varrho}}+\tfrac13\Dsum\omega^{3\gamma}\frac{1}{(q^3)^{1+\varrho}}+\Dcdots{3}=\log L,\]
wo sich die Summationen auf $q$ beziehen und $\gamma$ den Index von $q$ bedeutet. Setzt man der Reihe nach für $\omega$ seine Werthe:
\[1,\quad\varOmega,\quad\varOmega^2,\quad\Ddots{3},\quad\varOmega^{p-2},\]
addirt und berücksichtigt, dass die Summe:
\[1+\varOmega^{h\gamma}+\varOmega^{2h\gamma}+\Dcdots{3}+\varOmega^{(p-2)h\gamma}\]
immer verschwindet, ausser wenn $h\gamma$ durch $p-1$ theilbar ist, in diesem Falle aber den Werth $p-1$ hat, und dass die Bedingung $h\gamma\equiv0\Dmod{p-1}$ gleichbedeutend mit $q^h\equiv1\Dmod{p}$ ist, so erhält man:
\[(p-1)\left(\Dsum\frac{1}{q^{1+\varrho}}+\tfrac12\Dsum\frac{1}{q^{2+2\varrho}}+\tfrac13\Dsum\frac{1}{q^{3+3\varrho}}+\Dcdots{3}\right)=\log(L_0L_1\Ddots{3}L_{p-2}),\]
wo sich die erste, zweite, \Ddots{3} Summation resp. auf die Werthe von $q$ bezieht, deren erste, zweite, \Ddots{3} Potenzen in der Form $\mu p+1$ enthalten sind. Da die erste Seite reell ist, so folgt, dass das Product unter dem Zeichen log positiv ist, was auch sonst klar ist, und dass für den Logarithmus der arithmetische mit keiner Vieldeutigkeit behaftete Werth zu nehmen ist. Die Reihe auf der ersten Seite bleibt stets positiv, und wir werden nun zeigen, dass die zweite, in Widerspruch hiermit, für ein unendlich kleines $\varrho$ den Werth $-\infty$ haben würde, wenn man die Grenze für $L_m$ als verschwindend annehmen wollte. Die%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{350}{XXI}{330}\DHead{330}{\footnotesize BEWEIS EINES SATZES ÜBER DIE ANZAHL DER PRIMZAHLEN,}}%
\Folio{L0350}{Volume I\enspace / \enspace XXI}{contents-b}{\PrintNumber{L0350}{330}}%
zweite Seite lässt sich in die Form bringen:
\[\log L_0+\log L_{\frac12(p-1)}+\log L_1L_{p-2}+\log L_2L_{p-3}+\Dcdots{3},\]
wo $\log L_0$ nach (5) dem Ausdrucke:
\[\log\left(\frac{p-1}{p}\cdot\frac{1}{\varrho}+\varphi(\varrho)\right)\]
oder:
\[\log\left(\frac{1}{\varrho}\right)+\log\left(\frac{p-1}{p}+\varrho\varphi(\varrho)\right)\]
gleich ist, dessen zweites Glied sich der endlichen Grenze $\log\left(\frac{p-1}{p}\right)$ nähert; ebenso bleibt $\log L_{\frac12(p-1)}$ endlich, da der Grenzwerth von $L_{\frac12(p-1)}$ nach \S.~4 von Null verschieden ist. Irgend einer der übrigen Logarithmen, wie $\log L_mL_{p-1-m}$, ist nach \S.~3:
\[\log(\psi^2(1+\varrho)+\chi^2(1+\varrho)),\]
welcher Ausdruck, wenn $L_m$ und also auch $L_{p-1-m}$ die Null zur Grenze hätte, so dass gleichzeitig $\psi(1)=0$, $\chi(1)=0$ wäre, in:
\[\log(\varrho^2(\psi'^2(1+\delta\varrho)+\chi'^2(1+\varepsilon\varrho)))\]
oder:
\[-2\log\left(\frac{1}{\varrho}\right)+\log(\psi'^2(1+\delta\varrho)+\chi'^2(1+\varepsilon\varrho))\]
übergehen würde. Vereinigt man das Glied $-2\log\left(\frac{1}{\varrho}\right)$ mit dem ersten Gliede von $\log L_0$, so bleibt $-\log\left(\frac{1}{\varrho}\right)$, welcher Werth für ein unendlich kleines $\varrho$ in $-\infty$ übergeht, und es ist klar, dass dieser unendlich grosse negative Werth nicht etwa durch:
\[\log(\psi'^2(1+\delta\varrho)+\chi'^2(1+\varepsilon\varrho))\]
aufgehoben werden kann, denn dieser Ausdruck bleibt entweder endlich oder wird selbst $-\infty$, wenn nämlich gleichzeitig $\psi'(1)=0$, $\chi'(1)=0$ wäre. Ebenso einleuchtend ist, dass, wenn man ausser $L_m$ und $L_{p-1-m}$ noch ein anderes oder mehrere andere Paare zusammengehöriger $L$ als verschwindend betrachten wollte, der Widerspruch nur noch verstärkt würde. Es ist somit bewiesen, dass der einem unendlich klein werdenden $\varrho$ entsprechende Grenzwerth von $L_m$, für $m>0$, endlich und von Null verschieden ist, so wie dass $L_0$ in demselben Falle $\infty$ wird, woraus sogleich folgt, dass die Reihe:
\begin{equation*}\tag*{(7)}\Dsum\omega^\gamma\frac{1}{q^{1+\varrho}}+\tfrac12\Dsum\omega^{2\gamma}\frac{1}{q^{2+2\varrho}}+\tfrac13\Dsum\omega^{3\gamma}\frac{1}{q^{3+3\varrho}}+\Dcdots{3}=\log L\end{equation*}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{351}{XXI}{331}\DHead{331}{\footnotesize WELCHE IN UNBEGRENZTEN ARITHMETISCHEN PROGRESSIONEN ENTHALTEN SIND.}\DSig{}{42\textsuperscript{*}}}%
\Folio{L0351}{Volume I\enspace / \enspace XXI}{contents-b}{\PrintNumber{L0351}{331}}%
\noindent sich immer, wenn nur nicht $\omega=1$ ist, einer endlichen Grenze nähert, für $\omega=1$ aber unendlich gross wird, wenn man $\varrho$ unendlich klein werden lässt.

Wollte man diese endliche Grenze selbst haben, deren Kenntniss jedoch zu unserem Zwecke nicht erforderlich ist, so würde (wenn $\omega$ nicht $-1$ ist) ihre Bestimmung durch den Ausdruck $\log(\psi(1)+\chi(1)\sqrt{-1})$ mit einer Vieldeutigkeit behaftet sein, die man aber in jedem speciellen Falle, d.~h. sobald $p$ und $\omega$ numerisch gegeben sind, leicht heben kann. Setzt man die Reihe (7) gleich $u+v\sqrt{-1}$ und folglich:
\[u+v\sqrt{-1}=\log L=\log(\psi(1+\varrho)+\chi(1+\varrho)\sqrt{-1}),\]
so hat man:
\begin{gather*}
u=\tfrac12\log(\psi^2(1+\varrho)+\chi^2(1+\varrho)),\\
\cos v=\frac{\psi(1+\varrho)}{\sqrt{\psi^2(1+\varrho)+\chi^2(1+\varrho)}},\quad\sin v=\frac{\chi(1+\varrho)}{\sqrt{\psi^2(1+\varrho)+\chi^2(1+\varrho)}},
\end{gather*}
und folglich ist der Grenzwerth von $u$ ohne Vieldeutigkeit:
\[\tfrac12\log(\psi^2(1)+\chi^2(1)).\]
Um den von $v$ ebenso zu erhalten, bemerke man, dass die Reihe, wie klein auch $\varrho$ sei, stetig mit dieser Grösse veränderlich ist, wie man leicht nachweisen kann, und dass mithin auch $v$ eine stetige Function von $\varrho$ sein muss. Nun wird sich, da nicht zugleich $\psi(1)=0$, $\chi(1)=0$ sein kann, aus den oben gegebenen Ausdrücken von $\psi(1+\varrho)$ und $\chi(1+\varrho)$ in Form bestimmter Integrale immer ein positiver endlicher Werth $R$ von solcher Beschaffenheit ableiten lassen, dass wenigstens eine der Functionen $\psi(1+\varrho)$, $\chi(1+\varrho)$ für jedes $\varrho$, welches kleiner als $R$ ist, dasselbe Zeichen behält. Es wird demnach $\cos v$ oder $\sin v$, sobald $\varrho$ abnehmend kleiner als $R$ geworden ist, sein Zeichen nicht mehr ändern und mithin der continuirlich veränderliche Bogen $v$ nicht mehr um $\pi$ zunehmen oder abnehmen können. Bestimmt man also den $\varrho=R$ entsprechenden endlichen Werth von $v$, den wir $V$ nennen wollen, und den man durch numerische Rechnung aus der Reihe (7) selbst leicht finden kann, da diese für jeden endlichen Werth von $\varrho$ in die erste der im \S.~1 unterschiedenen Classen gehört und also eine völlig bestimmte Summe hat, so ist nun der Grenzwerth $v_0$ von $v$ durch die Gleichungen:
\[\cos v_0=\frac{\psi(1)}{\sqrt{\psi^2(1)+\chi^2(1)}},\quad\sin v_0=\frac{\chi(1)}{\sqrt{\psi^2(1)+\chi^2(1)}},\]
mit der Bedingung verbunden, dass die Differenz $V-v_0$, abgesehen vom Zeichen, kleiner als $\pi$ sein muss, vollständig bestimmt.%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{352}{XXI}{332}\DHead{332}{\footnotesize BEWEIS EINES SATZES ÜBER DIE ANZAHL DER PRIMZAHLEN,}}%
\Folio{L0352}{Volume I\enspace / \enspace XXI}{contents-b}{\PrintNumber{L0352}{332}}%
\par\Needspace{6\baselineskip}%
\begin{center}\S.~6.\end{center}

Wir sind jetzt im Stande zu beweisen, dass jede arithmetische Reihe, deren Differenz $p$ ist, und deren erstes Glied nicht durch $p$ theilbar ist, unendlich viele Primzahlen enthält, oder mit anderen Worten, dass es unendlich viele Primzahlen von der Form $\mu p+m$ giebt, wo $\mu$ eine unbestimmte ganze Zahl und $m$ eine der Zahlen 1, 2, 3, \Ddots{3}, $p-1$ bedeutet. Denkt man sich die in der Gleichung (7) enthaltenen Gleichungen, so wie sie der Reihe nach den Wurzeln\DMark{*)}\PrintNote{L0352-1}{332}{\DMark{*)}\, Vergl. S. 318.\qquad K.}:
\[1,\quad\varOmega,\quad\varOmega^2,\quad\Ddots{3},\quad\varOmega^{p-2}\]
entsprechen, mit:
\[1,\quad\varOmega^{-\gamma_m},\quad\varOmega^{-2\gamma_m},\quad\Ddots{3},\quad\varOmega^{-(p-2)\gamma_m}\quad.\]
multiplicirt und addirt, so erhält man auf der ersten Seite:
\begin{align*}
&\Dsum(1+\varOmega^{\gamma-\gamma_m}+\varOmega^{2(\gamma-\gamma_m)}+\Dcdots{3}+\varOmega^{(p-2)(\gamma-\gamma_m)})\frac{1}{q^{1+\varrho}}\\
+\tfrac12&\Dsum(1+\varOmega^{2\gamma-\gamma_m}+\varOmega^{2(2\gamma-\gamma_m)}+\Dcdots{3}+\varOmega^{(p-2)(2\gamma-\gamma_m)})\frac{1}{q^{2+2\varrho}}\\
+\tfrac13&\Dsum(1+\varOmega^{3\gamma-\gamma_m}+\varOmega^{2(3\gamma-\gamma_m)}+\Dcdots{3}+\varOmega^{(p-2)(3\gamma-\gamma_m)})\frac{1}{q^{3+3\varrho}}\\
+\Dcdots{3},&
\end{align*}
wo sich die Summationen auf $q$ beziehen und $\gamma$ den Index von $q$ bezeichnet. Nun ist aber:
\[1+\varOmega^{h\gamma-\gamma_m}+\varOmega^{2(h\gamma-\gamma_m)}+\Dcdots{3}+\varOmega^{(p-2)(h\gamma-\gamma_m)}=0,\]
ausser wenn $h\gamma-\gamma_m\equiv0\Dmod{p-1}$ ist, in welchem Falle diese Summe gleich $p-1$ ist. Diese Congruenz ist aber gleichbedeutend mit: $q^h\equiv m\Dmod{p}$. Man hat daher die Gleichung:
\begin{align*}
&\Dsum\frac{1}{q^{1+\varrho}}+\tfrac12\Dsum\frac{1}{q^{2+2\varrho}}+\tfrac13\Dsum\frac{1}{q^{3+3\varrho}}+\Dcdots{3}\\
&\qquad\qquad=\frac{1}{p-1}(\log L_0+\varOmega^{-\gamma_m}\log L_1+\varOmega^{-2\gamma_m}\log L_2+\Dcdots{3}+\varOmega^{-(p-2)\gamma_m}\log L_{p-2}),
\end{align*}
wo sich die erste Summation auf alle Primzahlen $q$ der Form $\mu p+m$ erstreckt, die zweite auf alle Primzahlen $q$, deren Quadrate, die dritte auf alle Primzahlen $q$, deren Cuben, u.~s.~w. in derselben Form enthalten sind. Denkt man sich nun $\varrho$ unendlich klein werdend, so wird die zweite Seite durch das Glied $\log L_0$%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{353}{XXI}{333}\DHead{333}{\footnotesize WELCHE IN UNBEGRENZTEN ARITHMETISCHEN PROGRESSIONEN ENTHALTEN SIND.}}%
\Folio{L0353}{Volume I\enspace / \enspace XXI}{contents-b}{\PrintNumber{L0353}{333}}%
unendlich gross. Es muss also auch die erste Seite unendlich werden. Auf dieser Seite bleibt aber die Summe aller Glieder, mit Ausschluss des ersten, endlich, da bekanntlich:
\[\tfrac12\Dsum\frac{1}{q^2}+\tfrac13\Dsum\frac{1}{q^3}+\Dcdots{3}\]
noch endlich ist, wenn man unter $q$ nicht, wie hier, gewisse Primzahlen, sondern alle ganzen Zahlen, welche grösser als 1 sind, versteht. Folglich muss die Reihe:
\[\Dsum\frac{1}{q^{1+\varrho}}\]
über jede positive Grenze hinaus wachsen; sie muss mithin unendlich viele Glieder enthalten, d.~h. es giebt unendlich viele Primzahlen $q$ der Form $\mu p+m$, w.~z.~b.~w.

\par\Needspace{6\baselineskip}%
\begin{center}\S.~7.\end{center}

Um den im Vorhergehenden geführten Beweis auf eine arithmetische Reihe auszudehnen, deren Differenz irgend eine zusammengesetzte Zahl ist, sind einige Sätze aus der Theorie der Potenzreste erforderlich, die wir hier kurz zusammenstellen wollen, um uns in der Folge leichter darauf berufen zu können. Die Begründung dieser Resultate kann man in den \textit{Disq. arith. sect. III.} nachsehen, wo dieser Gegenstand ausführlich behandelt ist.

I. Die Existenz von primitiven Wurzeln ist nicht auf ungerade Primzahlen $p$ beschränkt, sondern findet auch noch für irgend eine Potenz $p^\pi$ einer solchen statt. Ist $c$ eine primitive Wurzel für den Modul $p^\pi$, so sind die nach diesem genommenen Reste der Potenzen:
\[c^0,\quad c^1,\quad c^2,\quad\Ddots{3},\quad c^{(p-1)p^{\pi-1}-1}\]
alle von einander verschieden und fallen mit der Reihe derjenigen Zahlen zusammen, welche kleiner als $p^\pi$ und zu $p^\pi$ relative Primzahlen sind. Hat man nun irgend eine nicht durch $p$ theilbare Zahl $n$, so ist der Exponent $\gamma_n<(p-1)p^{\pi-1}$, welcher der Congruenz:
\[c^{\gamma_n}\equiv n\;\Dmod{p^\pi}\]
genügt, völlig bestimmt und soll der Index von $n$ heissen. Von solchen Indices gelten wieder die leicht zu beweisenden Sätze, dass der Index eines Productes der Summe der Indices der Factoren, um das grösste darin enthaltene Vielfache von $(p-1)p^{\pi-1}$ vermindert, gleich, so wie dass $\gamma_n$ gerade oder ungerade ist, je nachdem $\Dleg{n}{p}=+1$ oder $-1$ ist.%
\par\endgroup%
\begingroup%
\providecommand{\Deqgtr}{\mathrel{\vcenter{\offinterlineskip\hbox{$=$}\vskip-.2ex\hbox{$>$}}}}%
\PrintInfo{\DPage{354}{XXI}{334}\DHead{334}{\footnotesize BEWEIS EINES SATZES ÜBER DIE ANZAHL DER PRIMZAHLEN,}}%
\Folio{L0354}{Volume I\enspace / \enspace XXI}{contents-b}{\PrintNumber{L0354}{334}}%
II. Die Primzahl 2 verhält sich in der Theorie der primitiven Wurzeln wesentlich anders als die ungeraden Primzahlen, und es ist über diese Primzahl Folgendes zu bemerken, wenn wir die erste Potenz von 2, welche hier nicht in Betracht kommt, ausser Acht lassen.

1) Für den Modul $2^2$ hat man die primitive Wurzel $-1$. Bezeichnet man den Index für irgend eine ungerade Zahl $n$ mit $\alpha_n$, so dass also:
\[(-1)^{\alpha_n}\equiv n\Dmod{4},\]
so ist $\alpha_n=0$ oder $\alpha_n=1$, je nachdem $n$ die Form $4\mu+1$ oder $4\mu+3$ hat, und man erhält den Index eines Productes, wenn man von der Summe der Indices der Factoren das grösste darin enthaltene Vielfache von 2 abzieht.

2) Hat der Modul die Form $2^\lambda$, wo $\lambda\Deqgtr3$ ist, so giebt es keine primitive Wurzel mehr, d.~h. es existirt keine Zahl, für welche die Periode ihrer Potenzreste nach dem Divisor $2^\lambda$ alle ungeraden Zahlen enthält, welche kleiner als $2^\lambda$ sind. Man kann nur die Hälfte dieser Zahlen als solche Reste darstellen. Wählt man irgend eine Zahl der Form $8\mu+5$ oder speciell 5 zur Basis, so sind die nach dem Modul $2^\lambda$ genommenen Reste der Potenzen:
\[5^0,\quad 5^1,\quad 5^2,\quad \Ddots{3},\quad 5^{2^{\lambda-2}-1}\]
alle von einander verschieden und fallen mit den Zahlen zusammen, welche die Form $4\mu+1$ haben und kleiner als $2^\lambda$ sind. Hat man daher eine Zahl $n$ der Form $4\mu+1$, so lässt sich immer der Congruenz:
\[5^{\beta_n}\equiv n\Dmod{2^\lambda}\]
durch einen und nur durch einen Exponenten oder Index $\beta_n$ genügen, wenn dieser kleiner als $2^{\lambda-2}$ sein soll. Hat $n$ die Form $4\mu+3$, so ist diese Congruenz unmöglich. Da aber unter dieser Voraussetzung $-n$ die Form $4\mu+1$ hat, so wollen wir allgemein unter dem Index einer ungeraden Zahl $n$ den völlig bestimmten Exponenten $\beta_n$ verstehen, welcher kleiner als $2^{\lambda-2}$ ist und der Congruenz:
\[5^{\beta_n}\equiv\pm n\Dmod{2^\lambda}\]
genügt, in welcher das obere oder das untere Zeichen zu nehmen ist, je nachdem $n$ die Form $4\mu+1$ oder $4\mu+3$ hat. Wegen dieses doppelten Zeichens ist also der Rest von $n$ nach dem Modul $2^\lambda$ durch den Index $\beta_n$ nicht mehr völlig bestimmt, indem demselben Index zwei Reste entsprechen, die sich zu $2^\lambda$ ergänzen. Für die so definirten Indices gelten offenbar die Sätze, dass der Index eines Productes der Summe der Indices der Factoren, um das darin%
\endgroup\ifhmode\space\fi%
\begingroup%
\providecommand{\Deqgtr}{\mathrel{\vcenter{\offinterlineskip\hbox{$=$}\vskip-.2ex\hbox{$>$}}}}%
\PrintInfo{\DPage{355}{XXI}{335}\DHead{335}{\footnotesize WELCHE IN UNBEGRENZTEN ARITHMETISCHEN PROGRESSIONEN ENTHALTEN SIND.}}%
\Folio{L0355}{Volume I\enspace / \enspace XXI}{contents-b}{\PrintNumber{L0355}{335}}%
enthaltene grösste Vielfache von $2^{\lambda-2}$ vermindert, gleich ist, so wie dass $\beta_n$ gerade oder ungerade sein wird, je nachdem $n$ die Form $8\mu\pm1$ oder die Form $8\mu\pm5$ haben wird. Um die vorher erwähnte Zweideutigkeit zu heben, wird es genügen, neben dem Index $\beta_n$, welcher sich auf den Modul $2^\lambda$ und die Basis 5 bezieht, noch den Index $\alpha_n$, welcher dem Modul 4 und der Basis $-1$ entspricht, zu betrachten, indem dann, je nachdem $\alpha_n=0$ oder $\alpha_n=1$ ist, das obere oder untere Zeichen in:
\[5^{\beta_n}\equiv\pm n\Dmod{2^\lambda}\]
zu nehmen sein wird. Man kann auch, wenn man will, beide Indices in einer Formel vereinigen und:
\[(-1)^{\alpha_n}5^{\beta_n}\equiv n\Dmod{2^\lambda}\]
schreiben, durch welche Congruenz der Rest von $n$ nach dem Modul $2^\lambda$ vollständig bestimmt ist.

III. Es sei nun:
\[k=2^\lambda p^\pi p'^{\pi'}\Ddots{3},\]
wo, wie in II. 2, $\lambda\Deqgtr3$ ist, und $p$, $p'$, \Ddots{3} von einander verschiedene ungerade Primzahlen bezeichnen. Hat man irgend eine durch keine der Primzahlen 2, $p$, $p'$, \Ddots{3} theilbare Zahl $n$, und kennt man die den Moduln:
\[4,\quad 2^\lambda,\quad p^\pi,\quad p'^{\pi'},\quad \Ddots{3}\]
und ihren primitiven Wurzeln:
\[-1,\quad 5,\quad c,\quad c',\quad \Ddots{3}\]
entsprechenden Indices:
\[\alpha_n,\quad \beta_n,\quad \gamma_n,\quad \gamma'_n,\quad \Ddots{3},\]
so hat man die Congruenzen:
\begin{gather*}
(-1)^{\alpha_n}=n\Dmod{4},\qquad 5^{\beta_n}\equiv\pm n\Dmod{2^\lambda},\\
c^{\gamma_n}\equiv n\Dmod{p^\pi},\quad c'^{\gamma'_n}\equiv n\Dmod{p'^{\pi'}},\quad \Ddots{3},
\end{gather*}
durch deren Inbegriff der Rest von $n$, nach dem Divisor $k$ genommen, vollständig bestimmt ist, wie aus bekannten Sätzen sogleich folgt, wenn man berücksichtigt, dass das doppelte Zeichen in der zweiten dieser Congruenzen durch die erste festgestellt wird. Wir werden die Indices $\alpha_n$, $\beta_n$, $\gamma_n$, $\gamma'_n$, \Ddots{3} oder $\alpha$, $\beta$, $\gamma$, $\gamma'$, \Ddots{3} das System der Indices für die Zahl $n$ nennen. Da die Indices:
\[\alpha,\quad \beta,\quad \gamma,\quad \gamma',\quad \Ddots{3}\]
beziehungsweise:
\[2,\quad 2^{\lambda-2},\quad (p-1)p^{\pi-1},\quad (p'-1)p'^{\pi'-1},\quad \Ddots{3}\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{356}{XXI}{336}\DHead{336}{\footnotesize BEWEIS EINES SATZES ÜBER DIE ANZAHL DER PRIMZAHLEN,}}%
\Folio{L0356}{Volume I\enspace / \enspace XXI}{contents-b}{\PrintNumber{L0356}{336}}%
\noindent verschiedene Werthe erhalten können, so ist:
\begin{equation*}
2\pdot2^{\lambda-2}(p-1)p^{\pi-1}\pdot(p'-1)p'^{\pi'-1}\Dcdots{3}=k\left(1-\frac{1}{2}\right)\left(1-\frac{1}{p}\right)\left(1-\frac{1}{p'}\right)\Dcdots{3}=K \tag*{(8)}
\end{equation*}
die Anzahl aller möglichen Systeme dieser Art, was mit dem bekannten Satze übereinstimmt, nach welchem $K$ die Anzahl derjenigen Zahlen ausdrückt, welche kleiner als $k$ und zu $k$ relative Primzahlen sind.

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 8.
\end{center}

Indem wir nun dazu übergehen, das Theorem über die arithmetische Progression in seiner ganzen Allgemeinheit zu beweisen, bemerken wir, dass man, ohne dieser Allgemeinheit zu schaden, die Differenz $k$ der Progression als durch 8 theilbar und also in der Form des \S. 7, III enthalten annehmen kann. Ist der Satz unter dieser Voraussetzung bewiesen, so wird er offenbar um so mehr gelten, wenn die Differenz ungerade oder nur durch 2 oder 4 theilbar ist. Es seien $\theta$, $\varphi$, $\omega$, $\omega'$, \Ddots{3} irgend welche Wurzeln der Gleichungen:
\begin{equation*}
\theta^2-1=0,\quad \varphi^{2^{\lambda-2}}-1=0,\quad \omega^{(p-1)p^{\pi-1}}-1=0,\quad \omega'^{(p'-1)p'^{\pi'-1}}-1=0,\quad \Ddots{3} \tag*{(9)}
\end{equation*}
und $q$ eine beliebige von 2, $p$, $p'$, \Ddots{3} verschiedene Primzahl. Bildet man nun die Gleichung:
\[\frac{1}{1-\theta^\alpha\varphi^\beta\omega^\gamma\omega'^{\gamma'}\Dcdots{3}\,\dfrac{1}{q^s}}=1+\theta^\alpha\varphi^\beta\omega^\gamma\omega'^{\gamma'}\Dcdots{3}\,\frac{1}{q^s}+\theta^{2\alpha}\varphi^{2\beta}\omega^{2\gamma}\omega'^{2\gamma'}\Dcdots{3}\,\frac{1}{q^{2s}}+\Dcdots{3},\]
in welcher $s>1$ ist, und das System der Indices $\alpha$, $\beta$, $\gamma$, $\gamma'$, \Ddots{3} sich auf $q$ bezieht, und multiplicirt alle Gleichungen dieser Form, welche man erhält, wenn man für $q$ alle von 2, $p$, $p'$, \Ddots{3} verschiedenen Primzahlen setzt, in einander, so kommt, mit Berücksichtigung der oben erwähnten Eigenschaften der Indices und der Gleichungen (9):
\begin{equation*}
\Dprod\frac{1}{1-\theta^\alpha\varphi^\beta\omega^\gamma\omega'^{\gamma'}\Dcdots{3}\,\dfrac{1}{q^s}}=\Dsum\theta^\alpha\varphi^\beta\omega^\gamma\omega'^{\gamma'}\Dcdots{3}\,\frac{1}{n^s}=L, \tag*{(10)}
\end{equation*}
wo sich das Multiplicationszeichen auf die ganze Reihe der Primzahlen, mit Ausschluss von 2, $p$, $p'$, \Ddots{3}, und das Summenzeichen auf alle positiven ganzen Zahlen, welche durch keine der Primzahlen 2, $p$, $p'$, \Ddots{3} theilbar sind, erstreckt. Das System der Indices $\alpha$, $\beta$, $\gamma$, $\gamma'$, \Ddots{3} entspricht auf der ersten Seite der Zahl $q$, auf der zweiten Seite der Zahl $n$. Die allgemeine Gleichung (10), in%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{357}{XXI}{337}\DHead{337}{\footnotesize WELCHE IN UNBEGRENZTEN ARITHMETISCHEN PROGRESSIONEN ENTHALTEN SIND.}\DSig{G. Lejeune Dirichlet’s Werke.}{43}}%
\Folio{L0357}{Volume I\enspace / \enspace XXI}{contents-b}{\PrintNumber{L0357}{337}}%
welcher die verschiedenen Wurzeln $\theta$, $\varphi$, $\omega$, $\omega'$, \Ddots{3} auf irgend eine Weise mit einander combinirt werden können, enthält offenbar eine Anzahl $K$ besonderer Gleichungen. Um die jeder dieser Verbindungen entsprechende Reihe $L$ bequem zu bezeichnen, kann man sich die Wurzeln von jeder der Gleichungen (9) als Potenzen von einer derselben dargestellt denken. Sind $\varTheta=-1$, $\varPhi$, $\varOmega$, $\varOmega'$, \Ddots{3} hierzu geeignete Wurzeln, so kann man setzen:
\[\theta=\varTheta^{\mathfrak{a}},\quad \varphi=\varPhi^{\mathfrak{b}},\quad \omega=\varOmega^{\mathfrak{c}},\quad \omega'=\varOmega'^{\mathfrak{c}'},\quad \Ddots{3},\]
wo:
\[\mathfrak{a}<2,\quad \mathfrak{b}<2^{\lambda-2},\quad \mathfrak{c}<(p-1)p^{\pi-1},\quad \mathfrak{c}'<(p'-1)p'^{\pi'-1},\quad \Ddots{3},\]
und dieser Darstellung entsprechend, die Reihe $L$ mit:
\begin{equation*}
L_{\mathfrak{a},\,\mathfrak{b},\,\mathfrak{c},\,\mathfrak{c}',\,\Dcdots{3}} \tag*{(11)}
\end{equation*}
bezeichnen. Die Nothwendigkeit der Voraussetzung $s>1$ in der Gleichung (10) beruht auf den schon im \S. 1 entwickelten Gründen.

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 9.
\end{center}

Die mit $L_{\mathfrak{a},\,\mathfrak{b},\,\mathfrak{c},\,\mathfrak{c}',\,\Ddots{3}}$ bezeichneten Reihen, deren Anzahl gleich $K$ ist, lassen sich nach den verschiedenen Wurzelcombinationen $\theta$, $\varphi$, $\omega$, $\omega'$, \Ddots{3}, denen sie entsprechen, in folgende drei Classen theilen. Die erste Classe enthält nur eine Reihe, nämlich $L_{0,\,0,\,0,\,0,\,\Ddots{3}}$, d.~h. diejenige, in welcher:
\[\theta=1,\quad \varphi=1,\quad \omega=1,\quad \omega'=1,\quad \Ddots{3}\]
ist. Die zweite Classe soll alle übrigen Reihen umfassen, in welchen nur reelle Wurzeln der Gleichungen (9) vorkommen, so dass also zur Darstellung dieser Reihen die Zeichen in:
\[\theta=\pm1,\quad \varphi=\pm1,\quad \omega=\pm1,\quad \omega'=\pm1,\quad \Ddots{3}\]
auf jede mögliche Weise combinirt werden müssen, wobei nur die eine der ersten Classe entsprechende Zeichenverbindung auszuschliessen ist. Die dritte Classe endlich wird alle Reihen $L$ in sich begreifen, in denen wenigstens eine der Wurzeln $\varphi$, $\omega$, $\omega'$, \Ddots{3} imaginär ist, und es leuchtet ein, dass die Reihen dieser Classe einander paarweise zugeordnet sind, da die beiden Wurzelcombinationen:
\[\theta,\quad \varphi,\quad \omega,\quad \omega',\quad \Ddots{3};\qquad \frac{1}{\theta},\quad \frac{1}{\varphi},\quad \frac{1}{\omega},\quad \frac{1}{\omega'},\quad \Ddots{3}\]
unter der eben ausgesprochenen Voraussetzung offenbar von einander verschieden%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{358}{XXI}{338}\DHead{338}{\footnotesize BEWEIS EINES SATZES ÜBER DIE ANZAHL DER PRIMZAHLEN,}}%
\Folio{L0358}{Volume I\enspace / \enspace XXI}{contents-b}{\PrintNumber{L0358}{338}}%
sind. Wir haben jetzt das Verhalten dieser Reihen zu untersuchen, wenn man darin $s=1+\varrho$ setzt und das positive $\varrho$ unendlich klein werden lässt. Betrachten wir zunächst diejenige Reihe, welche die erste Classe constituirt, so ist klar, dass diese als die Summe von $K$ Partialreihen angesehen werden kann, deren jede die Form hat:
\[\frac{1}{m^{1+\varrho}}+\frac{1}{(k+m)^{1+\varrho}}+\frac{1}{(2k+m)^{1+\varrho}}+\Dcdots{3},\]
wo $m<k$ und zu $k$ relative Primzahl ist. Mithin ist die Reihe dieser Classe nach \S. 2 dem Ausdrucke:
\begin{equation*}
\frac{K}{k}\cdot\frac{1}{\varrho}+\varphi(\varrho) \tag*{(12)}
\end{equation*}
gleich, wo $\varphi(\varrho)$ für ein unendlich kleines $\varrho$ endlich bleibt.

Was die Reihen der zweiten und dritten Classe betrifft, so findet man, wenn man sich darin die Glieder so geordnet denkt, dass die Werthe von $n$ wachsend fortschreiten, und $s>0$ setzt, für diese die Gleichung:
\begin{equation*}
\Dsum\theta^\alpha\varphi^\beta\omega^\gamma\omega'^{\gamma'}\Dcdots{3}\,\frac{1}{n^s}=\frac{1}{\varGamma(s)}\int_0^1\frac{\Dsum\theta^\alpha\varphi^\beta\omega^\gamma\omega'^{\gamma'}\Ddots{3}x^{n-1}}{1-x^k}\log^{s-1}\left(\frac{1}{x}\right)dx, \tag*{(13)}
\end{equation*}
wo sich das Zeichen $\Dsum$ auf der zweiten Seite auf alle positiven ganzen Zahlen $n$ erstreckt, welche kleiner als $k$ und zu $k$ relative Primzahlen sind, und $\alpha$, $\beta$, $\gamma$, $\gamma'$, \Ddots{3} das System der Indices für $n$ bedeutet. Man beweist leicht, dass die zweite Seite einen endlichen Werth hat, denn man darf hierzu nur bemerken, dass das Polynom $\Dsum\theta^\alpha\varphi^\beta\omega^\gamma\omega'^{\gamma'}\Ddots{3}x^{n-1}$ den Factor $1-x$ involvirt, was sogleich erhellt, wenn man $x=1$ setzt, wodurch dieses Polynom in das Product:
\[(1+\theta)(1+\varphi+\Dcdots{3}+\varphi^{2^{\lambda-2}-1})\bigl(1+\omega+\Dcdots{3}+\omega^{(p-1)p^{\pi-1}-1}\bigr)\bigl(1+\omega'+\Dcdots{3}+\omega'^{(p'-1)p'^{\pi'-1}-1}\bigr)\Ddots{3}\]
übergeht, von dessen Factoren wenigstens einer verschwindet, da die Wurzelcombination:
\[\theta=1,\quad \varphi=1,\quad \omega=1,\quad \omega'=1,\quad \Ddots{3},\]
als der ersten Classe entsprechend, ausgeschlossen ist. Ebenso leicht überzeugt man sich, dass die zweite Seite der Gleichung (13), so wie ihr nach $s$ genommener Differentialquotient stetige Functionen von $s$ sind. Es folgt hieraus sogleich, dass jede Reihe der zweiten und dritten Classe sich für ein unendlich klein werdendes $\varrho$ einer endlichen, durch:
\begin{equation*}
\Dsum\theta^\alpha\varphi^\beta\omega^\gamma\omega'^{\gamma'}\Dcdots{3}\,\frac{1}{n}=\int_0^1\frac{\Dsum\theta^\alpha\varphi^\beta\omega^\gamma\omega'^{\gamma'}\Ddots{3}x^{n-1}}{1-x^k}dx \tag*{(14)}
\end{equation*}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{359}{XXI}{339}\DHead{339}{\footnotesize WELCHE IN UNBEGRENZTEN ARITHMETISCHEN PROGRESSIONEN ENTHALTEN SIND.}\DSig{}{43\textsuperscript{*}}}%
\Folio{L0359}{Volume I\enspace / \enspace XXI}{contents-b}{\PrintNumber{L0359}{339}}%
\noindent ausgedrückten Grenze nähert. Es bleibt nun zu beweisen, dass diese Grenze immer von Null verschieden ist.

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 10.
\end{center}

Die Grenze für ein $L$ der zweiten oder dritten Classe lässt sich zwar leicht, wie in \S. 4, durch Logarithmen und Kreisfunctionen ausdrücken, allein diese Darstellung derselben gewährt gar keinen Nutzen für die geforderte Nachweisung, selbst dann nicht, wenn $L$ zur zweiten Classe gehört, obgleich dieser Fall sonst eine grosse Analogie mit dem in der letzten Hälfte des \S. 4 betrachteten darbietet. Wir wollen für jetzt annehmen, die erwähnte Eigenschaft sei für jedes $L$ der zweiten Classe bewiesen, und nun zeigen, wie derselben Forderung für ein $L$ der dritten Classe genügt werden kann. Zu diesem Zwecke nehme man die Logarithmen von beiden Seiten der Gleichung (10) und entwickle; man erhält so:
\[
\Dsum\theta^{\alpha}\varphi^{\beta}\omega^{\gamma}\omega'^{\gamma'}\Dcdots{3}\frac{1}{q^{1+\varrho}}+\tfrac{1}{2}\Dsum\theta^{2\alpha}\varphi^{2\beta}\omega^{2\gamma}\omega'^{2\gamma'}\Dcdots{3}\frac{1}{q^{2+2\varrho}}+\Dcdots{3}=\log L,
\]
wo die Indices $\alpha$, $\beta$, $\gamma$, $\gamma'$, \Ddots{3} zu $q$ gehören, und auch das Zeichen $\Dsum$ sich auf $q$ bezieht. Stellt man die Wurzeln $\theta$, $\varphi$, $\omega$, $\omega'$, \Ddots{3} auf die im \S. 8 angegebene Weise dar und setzt:
\[
\theta=\varTheta^{\mathfrak{a}},\quad \varphi=\varPhi^{\mathfrak{b}},\quad \omega=\varOmega^{\mathfrak{c}},\quad \omega'=\varOmega'^{\mathfrak{c}'},\quad \Ddots{3},
\]
so wird das allgemeine Glied der ersten Seite:
\[
\frac{1}{h}\Dsum\varTheta^{h\alpha\mathfrak{a}}\varPhi^{h\beta\mathfrak{b}}\varOmega^{h\gamma\mathfrak{c}}\varOmega'^{h\gamma'\mathfrak{c}'}\Dcdots{3}\frac{1}{q^{h+h\varrho}},
\]
während nach (11) für die zweite Seite:
\[
\log L_{\mathfrak{a},\,\mathfrak{b},\,\mathfrak{c},\,\mathfrak{c}',\,\Ddots{3}}
\]
zu schreiben ist.

Es sei nun $m$ irgend eine ganze Zahl kleiner als $k$, welche keinen gemeinschaftlichen Factor mit $k$ hat. Multiplicirt man auf beiden Seiten mit:
\[
\varTheta^{-\alpha_m\mathfrak{a}}\varPhi^{-\beta_m\mathfrak{b}}\varOmega^{-\gamma_m\mathfrak{c}}\varOmega'^{-\gamma'_m\mathfrak{c}'}\Ddots{3}
\]
und schreibt zur Abkürzung auf der ersten Seite nur das allgemeine Glied, so kommt:
\begin{multline*}
\Dcdots{3}+\frac{1}{h}\Dsum\varTheta^{(h\alpha-\alpha_m)\mathfrak{a}}\varPhi^{(h\beta-\beta_m)\mathfrak{b}}\varOmega^{(h\gamma-\gamma_m)\mathfrak{c}}\varOmega'^{(h\gamma'-\gamma'_m)\mathfrak{c}'}\Dcdots{3}\frac{1}{q^{h+h\varrho}}+\Dcdots{3}\\
=\varTheta^{-\alpha_m\mathfrak{a}}\varPhi^{-\beta_m\mathfrak{b}}\varOmega^{-\gamma_m\mathfrak{c}}\varOmega'^{-\gamma'_m\mathfrak{c}'}\Ddots{3}\log L_{\mathfrak{a},\,\mathfrak{b},\,\mathfrak{c},\,\mathfrak{c}',\,\Ddots{3}}.
\end{multline*}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{360}{XXI}{340}\DHead{340}{\footnotesize BEWEIS EINES SATZES ÜBER DIE ANZAHL DER PRIMZAHLEN,}}%
\Folio{L0360}{Volume I\enspace / \enspace XXI}{contents-b}{\PrintNumber{L0360}{340}}%
\noindent Summirt man jetzt, um alle Wurzelcombinationen zu umfassen, von:
\[
\mathfrak{a}=0,\quad \mathfrak{b}=0,\quad \mathfrak{c}=0,\quad \mathfrak{c}'=0,\quad \Ddots{3}
\]
bis:
\[
\mathfrak{a}=1,\quad \mathfrak{b}=2^{\lambda-2}-1,\quad \mathfrak{c}=(p-1)p^{\pi-1}-1,\quad \mathfrak{c}'=(p'-1)p'^{\pi'-1}-1,\quad \Ddots{3},
\]
so kommt auf der ersten Seite als allgemeines Glied:
\[
\frac{1}{h}\Dsum W\frac{1}{q^{h+h\varrho}},
\]
wo sich das Zeichen $\Dsum$ auf die Primzahlen $q$ erstreckt und $W$ das Product der nach $\mathfrak{a}$, $\mathfrak{b}$, $\mathfrak{c}$, $\mathfrak{c}'$, \Ddots{3} resp. zwischen den angegebenen Grenzen zu nehmenden Summen:
\[
\Dsum\varTheta^{(h\alpha-\alpha_m)\mathfrak{a}},\quad \Dsum\varPhi^{(h\beta-\beta_m)\mathfrak{b}},\quad \Dsum\varOmega^{(h\gamma-\gamma_m)\mathfrak{c}},\quad \Dsum\varOmega'^{(h\gamma'-\gamma'_m)\mathfrak{c}'},\quad \Ddots{3}
\]
bedeutet. Nun ersieht man leicht aus \S. 7, dass die erste dieser Summen 2 oder 0 ist, je nachdem die Congruenz $h\alpha-\alpha_m\equiv0\Dmod{2}$, oder was dasselbe ist, die Congruenz $q^h\equiv m\Dmod{4}$ stattfindet oder nicht stattfindet, dass die zweite $2^{\lambda-2}$ oder 0 ist, je nachdem die Congruenz $h\beta-\beta_m\equiv0\Dmod{2^{\lambda-2}}$, oder was dasselbe ist, die Congruenz $q^h\equiv\pm m\Dmod{2^{\lambda}}$ stattfindet oder nicht stattfindet, dass die dritte $(p-1)p^{\pi-1}$ oder 0 ist, je nachdem die Congruenz $h\gamma-\gamma_m\equiv0\Dmod{(p-1)p^{\pi-1}}$, oder was dasselbe ist, die Congruenz $q^h\equiv m\Dmod{p^{\pi}}$ stattfindet oder nicht stattfindet, u. s. w. dass also $W$ immer verschwindet, ausser wenn die Congruenz $q^h\equiv m$ nach jedem der Moduln $2^{\lambda}$, $p^{\pi}$, $p'^{\pi'}$, \Ddots{3} stattfindet, d. h. wenn $q^h\equiv m\Dmod{k}$ ist, in welchem Falle $W=K$ wird. Unsere Gleichung wird daher:
\begin{equation*}
\tag*{(15)}
\left\{\begin{aligned}
&\Dsum\frac{1}{q^{1+\varrho}}+\tfrac{1}{2}\Dsum\frac{1}{q^{2+2\varrho}}+\tfrac{1}{3}\Dsum\frac{1}{q^{3+3\varrho}}+\Dcdots{3}\\
&\hspace{6em}=\frac{1}{K}\Dsum\varTheta^{-\alpha_m\mathfrak{a}}\varPhi^{-\beta_m\mathfrak{b}}\varOmega^{-\gamma_m\mathfrak{c}}\varOmega'^{-\gamma'_m\mathfrak{c}'}\Ddots{3}\log L_{\mathfrak{a},\,\mathfrak{b},\,\mathfrak{c},\,\mathfrak{c}',\,\Ddots{3}},
\end{aligned}\right.
\end{equation*}
wo sich die Summationen auf der ersten Seite resp. auf alle Primzahlen $q$ beziehen, deren erste, zweite, dritte Potenzen in der Form $\mu k+m$ enthalten sind, während die Summation auf der zweiten Seite über $\mathfrak{a}$, $\mathfrak{b}$, $\mathfrak{c}$, $\mathfrak{c}'$, \Ddots{3} zwischen den schon angegebenen Grenzen zu erstrecken ist. Im Falle $m=1$, wird $\alpha_m=0$, $\beta_m=0$, $\gamma_m=0$, $\gamma'_m=0$, \Ddots{3}, und die zweite Seite reducirt sich auf:
\[
\frac{1}{K}\Dsum\log L_{\mathfrak{a},\,\mathfrak{b},\,\mathfrak{c},\,\mathfrak{c}',\,\Ddots{3}}.
\]
Unter den Gliedern dieser Summe wird dasjenige, welches dem $L$ der ersten Classe, $L_{0,\,0,\,0,\,0,\,\Ddots{3}}$, entspricht, vermöge des mit (12) bezeichneten Ausdruckes, $\log\left(\frac{1}{\varrho}\right)$ enthalten. Diejenigen Glieder, welche den verschiedenen $L$ der zweiten%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{361}{XXI}{341}\DHead{341}{\footnotesize WELCHE IN UNBEGRENZTEN ARITHMETISCHEN PROGRESSIONEN ENTHALTEN SIND.}}%
\Folio{L0361}{Volume I\enspace / \enspace XXI}{contents-b}{\PrintNumber{L0361}{341}}%
Classe entsprechen, werden, unter Voraussetzung der oben geforderten Nachweisung, für ein unendlich kleines $\varrho$ endlich bleiben. Wäre nun der Grenzwerth für irgend ein $L$ der dritten Classe der Null gleich, so würde, wie in \S. 5, die Betrachtung der Continuität des Ausdruckes (13) für den Logarithmus dieses $L$, mit dem des ihm zugeordneten $L$ verbunden, das Glied:
\[
-2\log\left(\frac{1}{\varrho}\right)
\]
ergeben, aus dessen Vereinigung mit $\log\left(\frac{1}{\varrho}\right)$ in $\log L_{0,\,0,\,0,\,0,\,\Ddots{3}}$ noch $-\log\left(\frac{1}{\varrho}\right)$ bliebe, welches für ein unendlich klein werdendes $\varrho$ den Werth $-\infty$ annimmt, während die erste Seite aus lauter positiven Gliedern besteht. Kein $L$ der dritten Classe kann also den Grenzwerth Null haben, und es folgt daher (unter Vorbehalt des noch zu gebenden Beweises für die Reihen der zweiten Classe), dass:
\[
\log L_{\mathfrak{a},\,\mathfrak{b},\,\mathfrak{c},\,\mathfrak{c}',\,\Ddots{3}}
\]
sich für ein unendlich klein werdendes $\varrho$ immer einer endlichen Grenze nähert, ausgenommen, wenn gleichzeitig $\mathfrak{a}=0$, $\mathfrak{b}=0$, $\mathfrak{c}=0$, $\mathfrak{c}'=0$, \Ddots{3} ist, in welchem Falle dieser Logarithmus einen unendlich grossen Werth erhält.

Wendet man dieses Resultat auf die allgemeine Gleichung (15) an, so sieht man sogleich, dass die zweite Seite derselben für ein unendlich kleines $\varrho$ unendlich wird, und zwar durch das Glied $\frac{1}{K}\log L_{0,\,0,\,0,\,0,\,\Ddots{3}}$, welches über jede Grenze hinaus wächst, während alle übrigen endlich bleiben. Es muss also auch die erste Seite jede endliche Grenze überschreiten, woraus wie in \S. 6 folgt, dass die Reihe $\Dsum\frac{1}{q^{1+\varrho}}$ unendlich viele Glieder enthält, oder mit anderen Worten, dass die Anzahl derjenigen Primzahlen $q$, welche die Form $k\mu+m$ haben, in welcher $\mu$ eine unbestimmte ganze Zahl und $m$ eine gegebene Zahl bezeichnet, die keinen gemeinschaftlichen Factor mit $k$ hat, unendlich ist, w. z. b. w.

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 11.
\end{center}

Was nun die zur Vervollständigung des eben entwickelten Beweises noch erforderliche Nachweisung betrifft, so reducirt sich diese nach dem unter (14) gegebenen Ausdrucke für den Grenzwerth eines $L$ der zweiten oder dritten Classe darauf, dass man zeige, dass für irgend eine Wurzelcombination der Form:
\[
\pm1,\quad \pm1,\quad \pm1,\quad \pm1,\quad \Ddots{3},
\]
mit alleiniger Ausnahme der folgenden:
\[
+1,\quad +1,\quad +1,\quad +1,\quad \Ddots{3},
\]%
\par\endgroup%
\begingroup%
\newcommand{\Deqgtr}{\mathrel{\vcenter{\offinterlineskip\hbox{$=$}\kern.15ex\hbox{$>$}}}}%
\PrintInfo{\DPage{362}{XXI}{342}\DHead{342}{\footnotesize BEWEIS EINES SATZES ÜBER DIE ANZAHL DER PRIMZAHLEN.}}%
\Folio{L0362}{Volume I\enspace / \enspace XXI}{contents-b}{\PrintNumber{L0362}{342}}%
\noindent die Summe:
\begin{equation*}
\tag*{(16)}
\Dsum(\pm1)^{\alpha}(\pm1)^{\beta}(\pm1)^{\gamma}(\pm1)^{\gamma'}\Dcdots{3}\frac{1}{n},
\end{equation*}
worin $\alpha$, $\beta$, $\gamma$, $\gamma'$, \Ddots{3} das System der Indices für $n$ bedeutet, und für $n$ alle positiven ganzen, durch keine der Primzahlen 2, $p$, $p'$, $p''$, \Ddots{3} theilbaren Zahlen, so wie sie ihrer Grösse nach auf einander folgen, zu setzen sind, einen von der Null verschiedenen Werth hat. In der Abhandlung, so wie sie der Akademie ursprünglich vorgelegt wurde, hatte ich diese Eigenschaft durch indirecte und ziemlich complicirte Betrachtungen bewiesen. Ich habe mich aber später überzeugt, dass man denselben Zweck auf einem andern Wege weit kürzer erreicht. Die Principien, von welchen wir hier ausgegangen sind, lassen sich auf mehrere andere Probleme anwenden, zwischen denen und dem hier behandelten Gegenstande man zunächst keinen Zusammenhang vermuthen sollte. Namentlich kann man mit Hülfe dieser Principien die sehr interessante Aufgabe lösen, die Anzahl der verschiedenen quadratischen Formen zu bestimmen, welche einer beliebigen positiven oder negativen Determinante entsprechen, und man findet, dass diese Anzahl (was jedoch nicht die Endform des Resultates dieser Untersuchung ist) als Product von zwei Factoren dargestellt werden kann, wovon der erste eine sehr einfache Function der Determinante ist, welche für jede Determinante einen endlichen Werth hat, während der andere Factor durch eine Reihe ausgedrückt ist, die mit der obigen (16) zusammenfällt. Aus diesem Resultat folgt dann unmittelbar, dass die Summe (16) nie Null sein kann, da sonst für die entsprechende Determinante die Anzahl der quadratischen Formen sich auf Null reduciren würde, während diese Anzahl wirklich immer $\Deqgtr1$ ist.

Aus diesem Grunde werde ich meinen früheren Beweis für die genannte Eigenschaft der Reihe (16) hier weglassen, und wegen dieses Punktes auf die erwähnten Untersuchungen über die Anzahl der quadratischen Formen verweisen\DMark{*)}\PrintNote{L0362-1}{342}{\DMark{*)}\, Eine vorläufige Notiz über diesen Gegenstand findet man im \textsc{Crelle}’schen Journal Band XVIII. unter dem Titel: Sur l’usage des séries infinies dans la théorie des nombres.\DMark{\textsuperscript{1})}}\PrintNote{L0362-2}{342}{\DMark{\textsuperscript{1})}\, S. 357 dieser Ausgabe von G. Lejeune Dirichlet’s Werken.\qquad K.}, welche nächstens erscheinen werden, und aus welchen der zur Vervollständigung der gegenwärtigen Abhandlung erforderliche Satz, wie schon bemerkt worden, als ein blosses Corollar hervorgeht.
\DRule%
\par\endgroup%
\Needspace{.49\textheight}\bigskip%
\DMarkPage{L0363}{XXII. Indeterminate equation and circular functions}%
\begingroup%
\PrintInfo{\DPage{363}{XXII}{343}\DHead{}{}}%
\PrintInfo{\DPage{364}{XXII}{344}\DHead{}{}}%
\Folio{L0363}{Volume I\enspace / \enspace XXII}{contents-b}{\PrintNumber{L0363}{343}--\PrintNumber{L0364}{344}}%
\begin{center}
{\Large\textbf{SUR LA MANIÈRE\\
DE RÉSOUDRE L’ÉQUATION $\boldsymbol{t^2-pu^2=1}$\\
AU MOYEN DES FONCTIONS CIRCULAIRES.}}

\smallskip

{\footnotesize PAR}

\smallskip

M. G. LEJEUNE DIRICHLET.
\end{center}

\DBand{\textls{Crelle}, Journal für die reine und angewandte Mathematik, Bd.~17 p.~286---290.}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{365}{XXII}{345}\DHead{}{}\DSig{G. Lejeune Dirichlet’s Werke.}{44}}%
\Folio{L0365}{Volume I\enspace / \enspace XXII}{contents-b}{\PrintNumber{L0365}{345}}%
\begin{center}
\textbf{SUR LA MANIÈRE DE RÉSOUDRE L’ÉQUATION $t^2-pu^2=1$\\
AU MOYEN DES FONCTIONS CIRCULAIRES.}
\end{center}

\DRule

Dans un Mémoire que j’ai lu à l’Académie des sciences de Berlin, et dont on trouve un extrait dans le compte rendu pour le mois de juillet dernier, je me suis proposé de prouver rigoureusement que toute progression arithmétique indéfinie dont le premier terme et la différence sont des entiers sans diviseur commun, renferme nécessairement une infinité de nombres premiers. Les recherches que j’ai eu à faire pour arriver à une démonstration complète de cette proposition qui peut être employée avec succès dans différentes questions relatives aux nombres, m’ont donné lieu de remarquer un rapport assez singulier entre deux théories qui ne présentaient jusqu’à présent aucun point de contact.

On sait que l’équation $t^2-pu^2=1$, dans laquelle $p$ désigne un entier positif non-carré, est toujours résoluble en nombres entiers, et que cette proposition fondamentale dans la théorie des équations indéterminées du second degré, a été déduite par \textsc{Lagrange} de la considération de la fraction continue périodique qui résulte du développement du radical $\sqrt{p}$. Il est remarquable que la résolution de l’équation précédente puisse aussi se rattacher à la théorie des équations binômes dont la science est redevable à M. \textsc{Gauss}. Il résulte non seulement de cette théorie que l’équation $t^2-pu^2=1$ est toujours résoluble, mais on peut même en déduire des formules générales qui expriment les inconnues $t$ et $u$ en fonctions circulaires.

Quoique cette manière de traiter l’équation dont il s’agit soit applicable à tous les cas, je me bornerai dans cette note à développer celui où $p$ est un nombre premier, ce cas suffisant pour faire connaître l’esprit de la méthode. Il est sans doute inutile d’ajouter que le mode de solution que nous allons%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{366}{XXII}{346}\DHead{346}{\footnotesize SUR LA MANIÈRE DE RÉSOUDRE L’ÉQUATION $t^2-pu^2=1$}}%
\Folio{L0366}{Volume I\enspace / \enspace XXII}{contents-b}{\PrintNumber{L0366}{346}}%
indiquer, est beaucoup moins propre au calcul numérique que celui qui dérive de l’emploi des fractions continues, cette nouvelle manière de résoudre l’équation $t^2-pu^2=1$ devant être envisagée seulement sous le rapport théorique et comme un rapprochement entre deux branches de la science des nombres.

Soit $p$ un nombre premier impair et considérons l’équation:
\begin{equation*}
\frac{x^p-1}{x-1}=X=0. \tag*{(1)}
\end{equation*}
Les racines de cette équation sont données par l’expression $e^{m\frac{2\pi}{p}\sqrt{-1}}$, dans laquelle $e$ et $\pi$ ont la signification ordinaire et $m$ désigne un entier compris dans la suite:
\[1,\quad 2,\quad 3,\quad \Ddots{3},\quad p-1.\]
Parmi ces entiers il y a $\frac{1}{2}(p-1)$ résidus et autant de non-résidus quadratiques de $p$, que nous désignerons respectivement en les prenant dans un ordre quelconque par:
\[a_1,\quad a_2,\quad \Ddots{3},\quad a_{\frac{1}{2}(p-1)}\qquad\text{et}\qquad b_1,\quad b_2,\quad \Ddots{3},\quad b_{\frac{1}{2}(p-1)}.\]
Cela posé, il résulte de la théorie de M. \textsc{Gauss}\DMark{*)}\PrintNote{L0366-1}{346}{\DMark{*)}\, Disquisitiones arithmeticae. Art. 357.} qu’on a ces deux équations:
\begin{equation*}
\left\{
\begin{aligned}
Y+Z\sqrt{\pm p} &= 2\left(x-e^{a_1\frac{2\pi}{p}\sqrt{-1}}\right)\left(x-e^{a_2\frac{2\pi}{p}\sqrt{-1}}\right)\Ddots{3}\left(x-e^{a_{\frac{1}{2}(p-1)}\frac{2\pi}{p}\sqrt{-1}}\right),\\
Y-Z\sqrt{\pm p} &= 2\left(x-e^{b_1\frac{2\pi}{p}\sqrt{-1}}\right)\left(x-e^{b_2\frac{2\pi}{p}\sqrt{-1}}\right)\Ddots{3}\left(x-e^{b_{\frac{1}{2}(p-1)}\frac{2\pi}{p}\sqrt{-1}}\right),
\end{aligned}
\right.
\tag*{(2)}
\end{equation*}
les signes supérieurs ou inférieurs ayant lieu suivant que $p$ a la forme $4\mu+1$ ou $4\mu+3$, et $Y$, $Z$ étant des polynômes en $x$ dont les coefficients sont entiers. Les équations précédentes étant multipliées entre elles donnent:
\begin{equation*}
4X = Y^2\mp pZ^2. \tag*{(3)}
\end{equation*}
Comme les nombres:
\[a_1,\quad a_2,\quad \Ddots{3},\quad a_{\frac{1}{2}(p-1)},\]
abstraction faite de l’ordre, sont les restes qui proviennent des carrés:
\[1^2,\quad 2^2,\quad \Ddots{3},\quad (\tfrac{1}{2}(p-1))^2\]
lorsqu’on les divise par $p$, la première des équations (2) peut évidemment être remplacée par celle-ci:
\begin{equation*}
Y+Z\sqrt{\pm p} = 2\left(x-e^{1^2\frac{2\pi}{p}\sqrt{-1}}\right)\left(x-e^{2^2\frac{2\pi}{p}\sqrt{-1}}\right)\Ddots{3}\left(x-e^{\left(\frac{p-1}{2}\right)^2\frac{2\pi}{p}\sqrt{-1}}\right). \tag*{(4)}
\end{equation*}

Distinguons actuellement les deux cas que $p$ peut présenter, et supposons en premier lieu $p$ de la forme $4\mu+1$. Faisant $x=1$ dans les équations (3) et (4) et désignant par $g$ et $h$ les valeurs entières de $Y$ et $Z$ correspondant à%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{367}{XXII}{347}\DHead{347}{\footnotesize AU MOYEN DES FONCTIONS CIRCULAIRES.}\DSig{}{44\textsuperscript{*}}}%
\Folio{L0367}{Volume I\enspace / \enspace XXII}{contents-b}{\PrintNumber{L0367}{347}}%
cette supposition, il viendra:
\begin{gather*}
g^2-ph^2 = 4p, \tag*{(5)}\\
g+h\sqrt{p} = 2\left(1-e^{1^2\cdot\frac{2\pi}{p}\sqrt{-1}}\right)\left(1-e^{2^2\cdot\frac{2\pi}{p}\sqrt{-1}}\right)\Ddots{3}\left(1-e^{\left(\frac{p-1}{2}\right)^2\frac{2\pi}{p}\sqrt{-1}}\right).
\end{gather*}
Comme on peut écrire:
\[1-e^{s^2\cdot\frac{2\pi}{p}\sqrt{-1}} = -2\sqrt{-1}\pdot\sin s^2\frac{\pi}{p}\cdot e^{s^2\cdot\frac{\pi}{p}\sqrt{-1}},\]
la dernière équation prendra la forme:
\[g+h\sqrt{p} = 2^{\frac{1}{2}(p+1)}(-1)^{\frac{1}{4}(p-1)}\sin 1^2\frac{\pi}{p}\cdot\sin 2^2\frac{\pi}{p}\Dcdots{3}\sin(\tfrac{1}{2}(p-1))^2\frac{\pi}{p}\cdot e^{[1^2+2^2+\Ddots{3}(\frac{1}{2}(p-1))^2]\frac{\pi}{p}\sqrt{-1}}.\]
On a d’un autre côté:
\[1+2^2+\Dcdots{3}+(\tfrac{1}{2}(p-1))^2 = p\,\frac{p^2-1}{24},\]
où $\dfrac{p^2-1}{24}$ est évidemment un entier pair ou impair suivant que $p$ a la forme $8\mu+1$ ou $8\mu+5$. Le facteur exponentiel est donc suivant ces deux cas $+1$ ou $-1$ et peut par conséquent être exprimé par $(-1)^{\frac{1}{4}(p-1)}$. Substituant cette expression dans l’équation précédente et se rappelant que $\frac{1}{2}(p-1)$ est pair, il viendra:
\[g+h\sqrt{p} = 2^{\frac{1}{2}(p+1)}\sin 1^2\frac{\pi}{p}\cdot\sin 2^2\frac{\pi}{p}\Dcdots{3}\sin(\tfrac{1}{2}(p-1))^2\frac{\pi}{p}\mathpunct{\cdot}\]
Il résulte de l’équation (5) que l’entier $g$ est divisible par $p$; en mettant donc $pk$ à la place de $g$, on aura:
\begin{gather*}
h^2-pk^2 = -4, \tag*{(6)}\\
h+k\sqrt{p} = \frac{2^{\frac{1}{2}(p+1)}}{\sqrt{p}}\sin 1^2\frac{\pi}{p}\cdot\sin 2^2\frac{\pi}{p}\Dcdots{3}\sin(\tfrac{1}{2}(p-1))^2\frac{\pi}{p} = \alpha.
\end{gather*}
On voit donc qu’il existe des entiers $h$ et $k$ tels que:
\[h^2-pk^2 = -4,\]
et que ces entiers peuvent généralement être exprimés par les fonctions circulaires, car l’on conclut facilement des équations précédentes:
\[h=\frac{\alpha}{2}-\frac{2}{\alpha},\qquad k=\frac{1}{\sqrt{p}}\left(\frac{\alpha}{2}+\frac{2}{\alpha}\right)\mathpunct{\cdot}\]
Pour passer à l’équation:
\[t^2-pu^2 = 1,\]
il faudra distinguer le cas où $p$ a la forme $8\mu+1$ et celui où $p=8\mu+5$.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{368}{XXII}{348}\DHead{348}{\footnotesize SUR LA MANIÈRE DE RÉSOUDRE L’ÉQUATION $t^2-pu^2=1$}}%
\Folio{L0368}{Volume I\enspace / \enspace XXII}{contents-b}{\PrintNumber{L0368}{348}}%
Dans le premier de ces deux cas, $h$ et $k$ seront évidemment pairs l’un et l’autre et l’on aura:
\[\left(\frac{h}{2}\right)^2-p\left(\frac{k}{2}\right)^2=-1,\]
d’où l’on conclut:
\[\left(\frac{h}{2}+\frac{k}{2}\sqrt{p}\right)^2=t+u\sqrt{p},\]
les parties rationnelles et les coefficients de $\sqrt{p}$ étant égalés séparément.

Lorsque $p$ est de la forme $8\mu+5$, $h$ et $k$ seront impairs l’un et l’autre. En posant alors:
\[(h+k\sqrt{p})^3=h'+k'\sqrt{p}\]
et par conséquent:
\[h'=h^3+3phk^2,\quad k'=3h^2k+pk^3,\]
on aura l’équation:
\[h'^2-pk'^2=-4^3.\]
Il est facile de voir que les nombres $h'$ et $k'$ sont l’un et l’autre divisibles par 8. Il suffit, pour s’en assurer, de les mettre, en ayant égard à l’équation (6) sous cette autre forme:
\[h'=4h(pk^2-1),\qquad k'=4k(h^2+1).\]
L’équation précédente deviendra donc:
\[\left(\frac{h'}{8}\right)^2-p\left(\frac{k'}{8}\right)^2=-1,\]
d’où l’on déduit la solution de l’équation $t^2-pu^2=1$, en posant, comme plus haut:
\[\left(\frac{h'}{8}+\frac{k'}{8}\sqrt{p}\right)^2=t+u\sqrt{p}.\]

Considérons en second lieu le cas où $p$ est de la forme $4\mu+3$. Dans ce cas, les coefficients des termes à égale distance des extrêmes $2x^{\frac{1}{2}(p-1)}$ et $-2$ du polynôme $Y$ ont les mêmes valeurs numériques avec des signes opposés, de sorte qu’on peut mettre ce polynôme sous la forme:
\[Y=2(x^m-1)+ax(x^{m-2}-1)+bx^2(x^{m-4}-1)+\Dcdots{3},\]
en posant pour abréger $m=\frac{1}{2}(p-1)$.

Et comme, en attribuant à l’indéterminée $x$ la valeur particulière $\sqrt{-1}$, on a:
\begin{align*}
x^m-1&=-(1+\sqrt{-1}), & x(x^{m-2}-1)&=-(1+\sqrt{-1}),\\
x^2(x^{m-4}-1)&=1+\sqrt{-1}, & x^3(x^{m-6}-1)&=1+\sqrt{-1},\quad\text{etc.}
\end{align*}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{369}{XXII}{349}\DHead{349}{\footnotesize AU MOYEN DES FONCTIONS CIRCULAIRES.}}%
\Folio{L0369}{Volume I\enspace / \enspace XXII}{contents-b}{\PrintNumber{L0369}{349}}%
\noindent ou:
\begin{align*}
x^m-1&=-(1-\sqrt{-1}), & x(x^{m-2}-1)&=1-\sqrt{-1},\\
x^2(x^{m-4}-1)&=1-\sqrt{-1}, & x^3(x^{m-6}-1)&=-(1-\sqrt{-1}),\quad\text{etc.}
\end{align*}
suivant que $m$ a la forme $4\mu+3$ ou $4\mu+1$, c’est-à-dire, suivant que $p$ a la forme $8\mu+7$ ou $8\mu+3$, on voit que le polynôme $Y$ deviendra selon ces deux cas:
\[g(1+\sqrt{-1})\quad\text{ou}\quad g(1-\sqrt{-1}),\]
$g$ désignant un entier réel. Quant à l’autre polynôme $Z$ dont les coefficients également distants du commencement et de la fin sont égaux, on trouve d’une manière toute semblable qu’il se réduit, pour $x=\sqrt{-1}$, à la forme $h(1-\sqrt{-1})$ ou à celle-ci: $h(1+\sqrt{-1})$, suivant qu’on a $p=8\mu+7$ ou $p=8\mu+3$, $h$ désignant pareillement un entier réel.

Il résulte de là et de ce que l’on a évidemment $X=\sqrt{-1}$ pour $x=\sqrt{-1}$, que l’équation:
\[4X=Y^2+pZ^2\]
deviendra dans cette même supposition:
\[g^2(1\pm\sqrt{-1})^2+ph^2(1\mp\sqrt{-1})^2=4\sqrt{-1},\]
les signes supérieurs ou inférieurs ayant lieu suivant que $p$ a la forme $8\mu+7$ ou $8\mu+3$.

L’équation précédente est équivalente à celle-ci:
\begin{equation*}
g^2-ph^2=\pm2,\tag*{(7)}
\end{equation*}
qui est donc toujours résoluble et de laquelle on passe facilement à l’équation $t^2-pu^2=1$ en posant:
\[(g+h\sqrt{p})^2=2t+2u\sqrt{p},\]
où $t$ et $u$ seront des entiers, $g$ et $h$ étant évidemment impairs. Pour exprimer ensuite $g$ et $h$ par des fonctions circulaires, l’on posera $x=\sqrt{-1}$ dans l’équation (4) et l’on combinera le résultat de cette substitution avec l’équation (7).

On voit que la solution que l’on vient d’indiquer, n’est qu’un corollaire très simple du théorème dû à M. \textsc{Gauss} et d’après lequel le polynôme $4X$ peut toujours être mis sous la forme $Y^2\mp pZ^2$, $p$ étant un nombre premier. Pour étendre la même solution au cas général où $p$ est un nombre composé, il faut donner une plus grande étendue au théorème cité. Cette généralisation ne présente aucune difficulté et peut se déduire des principes sur lesquels%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{370}{XXII}{350}\DHead{350}{\footnotesize SUR LA MANIÈRE DE RÉSOUDRE L’ÉQUATION $t^2-pu^2=1$ ETC.}}%
\Folio{L0370}{Volume I\enspace / \enspace XXII}{contents-b}{\PrintNumber{L0370}{350}}%
repose l’analyse de M. \textsc{Gauss}. C’est pourquoi je me contenterai d’indiquer le résultat pour le cas d’un nombre composé de deux facteurs premiers.

Les lettres $p$ et $q$ désignant deux nombres premiers impairs différents, on trouve que la fonction entière:
\begin{equation*}
4\,\frac{(x^{pq}-1)(x-1)}{(x^p-1)(x^q-1)}\tag*{(8)}
\end{equation*}
peut encore se mettre sous la forme:
\[Y^2\mp pqZ^2,\]
$Y$ et $Z$ désignant toujours des polynômes, dont tous les coefficients sont des entiers, et le signe supérieur ou le signe inférieur ayant lieu suivant que le produit $pq$ a la forme $4\mu+1$ ou $4\mu+3$. Cette décomposition résulte, comme dans le cas particulier d’un seul nombre premier, de la distribution en deux groupes des racines de l’équation que l’on obtient en égalant l’expression (8) à zéro.

Voici un exemple de cette décomposition. Faisant $p=3$, $q=11$, on aura:
\begin{gather*}
4\,\frac{(x^{33}-1)(x-1)}{(x^3-1)(x^{11}-1)}=Y^2-33Z^2,\\
\begin{aligned}
Y&=2x^{10}-x^9+8x^8+5x^7+2x^6+14x^5+2x^4+5x^3+8x^2-x+2,\\
Z&=x^9+x^7+2x^6+2x^4+x^3+x.
\end{aligned}
\end{gather*}

\DRule%
\par\endgroup%
\Needspace{.49\textheight}\bigskip%
\DMarkPage{L0371}{XXIII. Asymptotic laws}%
\begingroup%
\PrintInfo{\DPage{371}{XXIII}{351}\DHead{}{}}%
\PrintInfo{\DPage{372}{XXIII}{352}\DHead{}{}}%
\Folio{L0371}{Volume I\enspace / \enspace XXIII}{contents-b}{\PrintNumber{L0371}{351}--\PrintNumber{L0372}{352}}%
\begin{center}
ÜBER\\
DIE BESTIMMUNG ASYMPTOTISCHER GESETZE\\
IN DER ZAHLENTHEORIE.

\smallskip

{\small VON}

\smallskip

G. LEJEUNE DIRICHLET.
\end{center}

\smallskip

\DBand{Bericht über die Verhandlungen der Königl. Preuss. Akademie der Wissenschaften.\quad Jahrg. 1838, S. 13---15.}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{373}{XXIII}{353}\DHead{}{}\DSig{G. Lejeune Dirichlet’s Werke.}{45}}%
\Folio{L0373}{Volume I\enspace / \enspace XXIII}{contents-b}{\PrintNumber{L0373}{353}}%
\begin{center}
\textbf{ÜBER DIE BESTIMMUNG ASYMPTOTISCHER GESETZE}\\
\textbf{IN DER ZAHLENTHEORIE.}

{\small [Auszug aus einer in der Akademie der Wissenschaften\\
am 8. Februar 1838 gelesenen Abhandlung.]}
\end{center}

\DRule

Es ist eine bekannte analytische Erscheinung, dass Functionen, deren Form um so zusammengesetzter wird, je grösser die Werthe sind, welche die unabhängige Veränderliche erhält, in vielen Fällen ungeachtet dieser scheinbar unaufhörlich steigenden Complication mit stets wachsender Regelmässigkeit sich ändern, so dass es einen einfachen Ausdruck giebt, der sich einer solchen Function immer inniger anschliesst und ihren Gang ungefähr so bezeichnet, wie eine Curve den Lauf einer andern darstellt, deren Asymptote sie ist. Man kann, auf die Analogie mit der Geometrie gestützt, eine solche einfache leicht zu übersehende Function das asymptotische Gesetz der complicirteren nennen, nur muss man das Wort „asymptotisch“ im allgemeineren Sinne nehmen und auf den Quotienten beider beziehen, welcher als der Einheit unaufhörlich sich nähernd anzusehen ist, während ihre Differenz nicht nothwendig ins Unendliche abnimmt.

Das älteste Beispiel eines solchen asymptotischen Gesetzes bietet der merkwürdige Ausdruck:
\[\frac{2^{2n}}{\sqrt{n\pi}}\]
dar, welchen \textsc{Stirling} zur genäherten Bestimmung des mittleren Binomialcoefficienten einer sehr hohen geraden Potenz aus dem früher von \textsc{Wallis} gefundenen unendlichen Product für $\pi$ abgeleitet hat. Spätere Untersuchungen haben eine Menge ähnlicher Resultate ergeben, die besonders für die Wahrscheinlichkeitsrechnung sehr wichtig geworden sind.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{374}{XXIII}{354}\DHead{354}{\footnotesize ÜBER DIE BESTIMMUNG ASYMPTOTISCHER GESETZE IN DER ZAHLENTHEORIE.}}%
\Folio{L0374}{Volume I\enspace / \enspace XXIII}{contents-b}{\PrintNumber{L0374}{354}}%
Die Existenz asymptotischer Gesetze ist nicht auf analytische Functionen beschränkt, sondern kann auch noch stattfinden, wo ein analytischer Ausdruck ganz fehlt, wie dies gewöhnlich bei den Functionen der Fall ist, welche sich auf Eigenschaften der Zahlen beziehen. So hat namentlich \textsc{Legendre} durch Induction eine sehr merkwürdige Formel gefunden, welche auf eine sehr genäherte Weise die Anzahl der Primzahlen ausdrückt, die eine gegebene Grenze nicht übersteigen. Die \textit{Disquisitiones arithmeticae} enthalten ebenfalls mehrere höchst interessante Ausdrücke ähnlicher Art, welche der Theorie der quadratischen Formen angehören und die mittlere Anzahl der Classen und Ordnungen solcher Formen in Function der Determinante darstellen. Für diese Ausdrücke ist aber bisher ebenso wenig als für die \textsc{Legendre}sche Formel ein Beweis bekannt geworden.

Die der Akademie vorgelegte Abhandlung hat den Zweck, mehrere Methoden zu entwickeln, welche bei Untersuchungen dieser Art in vielen Fällen mit Erfolg benutzt werden können, und deren Anwendung ausser verschiedenen andern Resultaten auch die \textsc{Legendre}sche Formel und einige der von \textsc{Gauss} mitgetheilten ergiebt. Wir müssen uns in diesem Auszuge darauf beschränken, von einer dieser Methoden ein Beispiel an einem Problem zu zeigen, welches bisher nicht behandelt worden ist und sich auf die Theorie der Theiler bezieht.

Bezeichnet $b_n$ die Anzahl der Divisoren von $n$ (1 und $n$ selbst mitgerechnet), so ist $b_n$ eine sehr unregelmässig fortschreitende Function von $n$, die, obgleich im Ganzen mit $n$ über alle Grenzen hinaus wachsend, dennoch unendlich oft sehr kleine Werthe wie 2, 3, \Ddots{3} annimmt. Betrachtet man aber statt dieser Function ihren mittleren Werth, diesen Ausdruck in dem Sinne genommen, wie derselbe in den \textit{Disq. arith.} pag. 515\DMark{\textsuperscript{1})}\PrintNote{L0374-1}{354}{\DMark{\textsuperscript{1})}\, Gauss’ Werke, Band I, S. 363.\quad K.} definirt ist, so verschwindet die Unregelmässigkeit, und dieser mittlere Werth wird eines asymptotischen Gesetzes fähig.

Zur Bestimmung desselben betrachte man die unendliche Reihe:
\[b_1\varrho+b_2\varrho^2+\Dcdots{3}+b_n\varrho^n+\Dcdots{3}=f(\varrho),\]
welche, wie schon \textsc{Lambert} bemerkt hat, auch in folgender Form dargestellt werden kann:
\[\frac{\varrho}{1-\varrho}+\frac{\varrho^2}{1-\varrho^2}+\Dcdots{3}+\frac{\varrho^m}{1-\varrho^m}+\Dcdots{3}=f(\varrho).\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{375}{XXIII}{355}\DHead{355}{\footnotesize ÜBER DIE BESTIMMUNG ASYMPTOTISCHER GESETZE IN DER ZAHLENTHEORIE.}\DSig{}{45\textsuperscript{*}}}%
\Folio{L0375}{Volume I\enspace / \enspace XXIII}{contents-b}{\PrintNumber{L0375}{355}}%
Die Summe dieser Reihe bleibt endlich, so lange $\varrho$ ein echter Bruch ist, und wächst über jede Grenze hinaus, während sich $\varrho$ (welches als positiv betrachtet wird) der Einheit nähert. Setzt man:
\[\varrho=e^{-\alpha}\]
und drückt die Reihe durch ein bestimmtes Integral aus, so findet man leicht, dass dieselbe für unendlich kleine positive Werthe von $\alpha$ durch den einfachen Ausdruck:
\[\frac{1}{\alpha}\log\left(\frac{1}{\alpha}\right)+\frac{C}{\alpha}\]
dargestellt wird, in welchem $C$ die bekannte \textsc{Euler}’sche Constante bezeichnet, deren Werth:
\[0{,}5772156649\Ddots{5}\]
ist.\DMark{*)}\PrintNote{L0375-1}{355}{\DMark{*)}\, Institutiones calculi differentialis, Caput VI, 143, p. 444.}

Man übersieht bald, dass zwischen dem vorhergehenden Ausdruck, der den Grad der Schnelligkeit des Wachsens der Function:
\[b_1e^{-\alpha}+b_2e^{-2\alpha}+\Dcdots{3}+b_ne^{-n\alpha}+\Dcdots{3}\]
ausspricht und als ihr asymptotisches Gesetz für abnehmende Werthe von $\alpha$ anzusehen ist, und dem mittleren Werthe des allgemeinen Coefficienten $b_n$ ein nothwendiger Zusammenhang stattfindet. Eine genauere auf die Eigenschaften der bekannten Integrale:
\[\varGamma(k)=\int\limits_0^{\infty}e^{-x}x^{k-1}dx,\quad\varGamma'(k)=\int\limits_0^{\infty}e^{-x}x^{k-1}\log x\,dx\]
gegründete Untersuchung ergiebt dann für das asymptotische Gesetz von $b_n$ den Ausdruck:
\[\log n+2C.\]
Summirt man diesen von $n=1$ bis $n=n$, so erhält man für das asymptotische Gesetz der Summe:
\[b_1+b_2+\Dcdots{3}+b_n\]
die Formel:
\[(n+\tfrac{1}{2})\log n+n+2Cn,\]
welche eine sehr grosse Annäherung gewährt.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{376}{XXIII}{356}\DHead{356}{\footnotesize ÜBER DIE BESTIMMUNG ASYMPTOTISCHER GESETZE IN DER ZAHLENTHEORIE.}}%
\Folio{L0376}{Volume I\enspace / \enspace XXIII}{contents-b}{\PrintNumber{L0376}{356}}%
Man erhält z. B. für $n=100$:
\[b_1+b_2+\Dcdots{3}+b_n=482\]
und:
\[(n+\tfrac{1}{2})\log n+n+2Cn=478{,}2,\]
für $n=200$:
\[b_1+b_2+\Dcdots{3}+b_n=1098\]
und:
\[(n+\tfrac{1}{2})\log n+n+2Cn=1093{,}2.\]

Wollte man statt der mittleren Anzahl die mittlere Summe der Divisoren von $n$ bestimmen, so müsste man statt der \textsc{Lambert}’schen Reihe die folgende betrachten:
\[\frac{\varrho}{(1-\varrho)^2}+\frac{\varrho^2}{(1-\varrho^2)^2}+\Dcdots{3}+\frac{\varrho^m}{(1-\varrho^m)^2}+\Dcdots{3}\]
welche, wenn man sie nach Potenzen von $\varrho$ entwickelt, in ihrem allgemeinen Gliede:
\[c_n\varrho^n\]
die Summe der Divisoren von $n$ zum Coefficienten hat. Aehnliche Betrachtungen ergeben für den mittleren Werth dieses Coefficienten den asymptotischen Ausdruck:
\[\tfrac{1}{6}\pi^2n-\tfrac{1}{2}.\]

\DRule%
\par\endgroup%
\Needspace{.49\textheight}\bigskip%
\DMarkPage{L0377}{XXIV. Infinite series in number theory}%
\begingroup%
\PrintInfo{\DPage{377}{XXIV}{357}\DHead{}{}}%
\PrintInfo{\DPage{378}{XXIV}{358}\DHead{}{}}%
\Folio{L0377}{Volume I\enspace / \enspace XXIV}{contents-b}{\PrintNumber{L0377}{357}--\PrintNumber{L0378}{358}}%
\begin{center}
\Large SUR L’USAGE DES SÉRIES INFINIES\\
DANS LA THÉORIE DES NOMBRES.
\end{center}

\begin{center}
\footnotesize PAR
\end{center}

\begin{center}
M. G. LEJEUNE DIRICHLET,\\
{\scriptsize PROF. A L’UNIVERSITÉ DE BERLIN.}
\end{center}

\DBand{\textls{Crelle}, Journal für die reine und angewandte Mathematik, Bd. 18 p. 259---274.}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{379}{XXIV}{359}\DHead{}{}}%
\Folio{L0379}{Volume I\enspace / \enspace XXIV}{contents-b}{\PrintNumber{L0379}{359}}%
\begin{center}
\large SUR L’USAGE DES SÉRIES INFINIES DANS LA THÉORIE\\
DES NOMBRES.
\end{center}
\DRule

Que toute progression arithmétique dont le premier terme et la raison sont des entiers sans diviseur commun, renferme une infinité de nombres premiers, c’est une proposition qui se présente, pour ainsi dire, d’elle-même, mais dont la démonstration rigoureuse n’en est pas moins sujette à de grandes difficultés. L’illustre \textsc{Legendre} qui l’a employée comme lemme dans différentes recherches et particulièrement pour établir la belle loi de réciprocité qu’il avait découverte entre deux nombres premiers impairs quelconques, s’est aussi attaché à en donner la démonstration qui était en effet à désirer, à cause des nombreuses applications dont la proposition est susceptible. Cette démonstration dont le principe est très ingénieux, ne semble pas complète; en la considérant avec beaucoup d’attention, on reconnaît que l’auteur y fait usage d’un théorème qu’il ne fonde que sur l’induction, et qui n’est peut-être pas moins difficile à prouver que la proposition que l’auteur en déduit. Du moins les tentatives que j’ai faites pour compléter les recherches de \textsc{Legendre}, ne m’ont pas réussi et j’ai été obligé de recourir à des moyens tout à fait différents. Je suis parvenu à établir la proposition dont il s’agit, en m’appuyant sur les propriétés d’une classe de séries infinies, qui ont beaucoup d’analogie avec celles qu’\textsc{Euler} considère dans le chap. XV. de son Introd. à l’Anal. de l’inf. Depuis que j’ai écrit le Mémoire qui contient cette démonstration\DMark{*)}\PrintNote{L0379-1}{359}{\DMark{*)}\, S. 313 dieser Ausgabe von G. Lejeune Dirichlet’s Werken.\qquad K.}, et qui paraîtra dans le volume de l’Académie de Berlin, actuellement sous presse, j’ai continué à approfondir les propriétés des séries dont j’y ai fait usage. Ces nouvelles recherches m’ont fait reconnaître que la considération des séries de cette espèce constitue une méthode très féconde d’analyse indéterminée, et qui s’applique à des questions très variées. En attendant que je puisse achever un travail étendu sur cette matière, je vais indiquer rapidement quelques applications%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{380}{XXIV}{360}\DHead{360}{\footnotesize SUR L’USAGE DES SÉRIES INFINIES DANS LA THÉORIE DES NOMBRES.}}%
\Folio{L0380}{Volume I\enspace / \enspace XXIV}{contents-b}{\PrintNumber{L0380}{360}}%
nouvelles de ce genre d’analyse. La méthode que j’emploie, me paraît surtout mériter quelque attention par la liaison qu’elle établit entre l’Analyse infinitésimale et l’Arithmétique transcendante, et j’espère que sous ce rapport elle pourra même intéresser les géomètres qui ne s’occupent pas spécialement des questions relatives aux propriétés des nombres.

\DRule

La lettre $q$ désignant un nombre premier positif $4\nu+3$, les nombres premiers positifs impairs et différents de $q$ seront de deux espèces. Pour ceux de la première espèce que nous désignerons généralement par $f$, on a suivant la notation et un théorème connus:
\[\Dleg{-q}{f}=\Dleg{f}{q}=1,\]
tandis que ceux de la seconde espèce, désignés par $g$, sont tels que:
\[\Dleg{-q}{g}=\Dleg{g}{q}=-1.\]
Soit de plus $s$ une variable continue et positive, assujettie à rester supérieure à l’unité. Cela posé, on a évidemment ces trois équations:
\begin{equation*}
\left\{\begin{aligned}
&\Dprod\frac{1}{1-\dfrac{1}{f^s}}\cdot\Dprod\frac{1}{1-\dfrac{1}{g^s}}=\Dsum\frac{1}{n^s},\\
&\Dprod\frac{1}{1-\dfrac{1}{f^s}}\cdot\Dprod\frac{1}{1+\dfrac{1}{g^s}}=\Dsum\Dleg{n}{q}\frac{1}{n^s},\\
&\Dprod\frac{1}{1-\dfrac{1}{f^{2s}}}\cdot\Dprod\frac{1}{1-\dfrac{1}{g^{2s}}}=\Dsum\frac{1}{n^{2s}},
\end{aligned}\right.
\tag*{(1)}
\end{equation*}
le signe de multiplication se rapportant à toutes les valeurs de $f$ ou de $g$, et le signe sommatoire à toutes les valeurs de $n$ positives, impaires et non-divisibles par $q$. On conclut des équations précédentes:
\begin{equation*}
\Dprod\frac{1+\dfrac{1}{f^s}}{1-\dfrac{1}{f^s}}=\frac{\Dsum\dfrac{1}{n^s}\cdot\Dsum\Dleg{n}{q}\dfrac{1}{n^s}}{\Dsum\dfrac{1}{n^{2s}}}.
\tag*{(2)}
\end{equation*}
Comme l’on a:
\[\frac{1+\dfrac{1}{f^s}}{1-\dfrac{1}{f^s}}=1+\frac{2}{f^s}+\frac{2}{f^{2s}}+\frac{2}{f^{3s}}+\Dcdots{3},\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{381}{XXIV}{361}\DHead{361}{\footnotesize SUR L’USAGE DES SÉRIES INFINIES DANS LA THÉORIE DES NOMBRES.}\DSig{G. Lejeune Dirichlet’s Werke.}{46}}%
\Folio{L0381}{Volume I\enspace / \enspace XXIV}{contents-b}{\PrintNumber{L0381}{361}}%
\noindent on voit facilement que le premier membre de l’équation (2) peut être développé en une série de la forme:
\begin{equation*}
\Dsum\frac{2^\mu}{m^s},
\tag*{(3)}
\end{equation*}
le signe $\Dsum$ se rapportant à toutes les valeurs positives et impaires de $m$ qui n’ont que des facteurs premiers de l’espèce $f$, et $\mu$ étant le nombre des diviseurs premiers inégaux de $m$.

Considérons maintenant les différentes formes quadratiques dont $-q$ est le déterminant. Soient:
\begin{equation*}
ax^2+2bxy+cy^2,\quad a'x^2+2b'xy+c'y^2,\quad \Ddots{3}
\tag*{(4)}
\end{equation*}
ces formes, les coefficients extrêmes étant positifs et jamais pairs à la fois, c’est-à-dire les formes qui constituent ce que M. \textsc{Gauss} appelle \textit{genus positivum proprie primitivum}.

Dans cette énumération des formes quadratiques, nous adoptons la classification de M. \textsc{Gauss}, c’est-à-dire que nous regardons comme différentes deux formes qui ne présentent que ce que l’illustre auteur des \textit{Disquisitiones arithmeticae} appelle l’équivalence impropre. \textsc{Lagrange}, qui le premier a fait voir que, pour un déterminant donné, il n’y a qu’un nombre fini de formes différentes, considère comme équivalentes deux expressions telles que:
\[ax^2+2bxy+cy^2,\quad a'x'^2+2b'x'y'+c'y'^2,\]
lorsqu’on peut passer de l’une à l’autre par une substitution de la forme:
\[x=\alpha x'+\beta y',\quad y=\gamma x'+\delta y',\]
les entiers $\alpha$, $\beta$, $\gamma$, $\delta$ étant tels que $\alpha\delta-\beta\gamma=\pm1$. Cette condition est en effet suffisante pour que les deux formes représentent les mêmes nombres. Néanmoins, il y a de l’avantage à ne regarder les deux formes comme complètement équivalentes que dans le cas, où il y a une transformation de l’une dans l’autre pour laquelle on a $\alpha\delta-\beta\gamma=+1$. En adoptant cette notion de l’équivalence propre, on simplifie singulièrement un grand nombre de recherches et l’on conserve la concision dans beaucoup d’énoncés qui, faute d’y avoir égard, se trouveraient surchargés de restrictions. Il y a même des théorèmes qui paraissent isolés et restreints aux déterminants qui remplissent certaines conditions, dans la manière ordinaire de considérer les formes quadratiques, tandis qu’ils ne se présentent que comme des cas particuliers de propriétés générales communes aux formes de même déterminant quelconque, lorsqu’on envisage les choses sous le point de vue de M. \textsc{Gauss}. On en voit un exemple%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{382}{XXIV}{362}\DHead{362}{\footnotesize SUR L’USAGE DES SÉRIES INFINIES DANS LA THÉORIE DES NOMBRES.}}%
\Folio{L0382}{Volume I\enspace / \enspace XXIV}{contents-b}{\PrintNumber{L0382}{362}}%
remarquable, si l’on rapproche le théorème, démontré dans la Théorie des nombres 4. part. \S. VI, de celui qui fait l’objet de l’art. 252 des \textit{Disq. arith.}

Il est d’ailleurs facile de passer de la classification de \textsc{Legendre} à celle de M. \textsc{Gauss}. Ce passage consiste simplement à attribuer l’un et l’autre signe aux coefficients moyens, en exceptant toutefois quelques formes particulières qui ne se doublent pas et qui sont précisément celles qui troublent la concision des propositions.

Supposons que, dans l’une quelconque des formes (4), on attribue aux indéterminées $x$ et $y$ des valeurs positives ou négatives, premières entre elles et telles que la valeur correspondante $m$ du trinôme soit impaire et non-divisible par $q$. Il résulte des théorèmes connus que $m$ n’aura que des diviseurs premiers de l’espèce $f$. Réciproquement, un nombre quelconque $m$ qui n’a que de pareils diviseurs, peut toujours être exprimé par une ou par plusieurs des formes (4), $x$ et $y$ recevant des valeurs sans diviseur commun, et pourra l’être autant de fois par la totalité de ces formes qu’il y a d’unités dans la puissance $2^{\mu+1}$, $\mu$ désignant, comme plus haut, le nombre des diviseurs simples inégaux de $m$. Il suffit pour s’en assurer, de rapprocher les art. 180 I., 155, 156 et 105 des \textit{Disq. arithm.} On conclut de là cette équation:
\[2\Dsum\frac{2^\mu}{m^s}=\Dsum\frac{1}{(ax^2+2bxy+cy^2)^s}+\Dsum\frac{1}{(a'x^2+2b'xy+c'y^2)^s}+\Dcdots{3},\]
chacune des sommations indiquées dans le second membre s’étendant à tous les systèmes de valeurs positives ou négatives de $x$ et $y$, premières entre elles et qui rendent le trinôme où elles sont substituées, impair et non-divisible par $q$. En comparant l’équation précédente aux équations (2) et (3), on aura:
\begin{equation*}
2\Dsum\frac{1}{n^s}\cdot\Dsum\Dleg{n}{q}\frac{1}{n^s}=\Dsum\frac{1}{n^{2s}}\cdot\Dsum\frac{1}{(ax^2+2bxy+cy^2)^s}+\Dcdots{4}
\tag*{(5)}
\end{equation*}
Les termes du second membre peuvent prendre une forme plus simple. Le premier de ces termes, par exemple, est évidemment équivalent à l’expression:
\[\Dsum\nolimits'\frac{1}{(ax^2+2bxy+cy^2)^s},\]
la double sommation indiquée par $\Dsum\nolimits'$, se rapportant à tous les systèmes de valeurs positives ou négatives de $x$ et $y$, qui remplissent la seule condition de rendre le trinôme impair et non-divisible par $q$.

Cette double sommation ne saurait être effectuée tant que la variable $s$ reste indéterminée, mais le résultat devient extrêmement simple lorsque cette%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{383}{XXIV}{363}\DHead{363}{\footnotesize SUR L’USAGE DES SÉRIES INFINIES DANS LA THÉORIE DES NOMBRES.}\DSig{}{46\textsuperscript{*}}}%
\Folio{L0383}{Volume I\enspace / \enspace XXIV}{contents-b}{\PrintNumber{L0383}{363}}%
variable surpasse infiniment peu l’unité. En posant $s=1+\varrho$, $\varrho$ étant positif et infiniment petit, et exprimant la série double par une intégrale définie, on trouve assez facilement, surtout si l’on s’aide de considérations géométriques, que la valeur de la série est:
\[\frac{(q-1)}{2q\sqrt{q}}\cdot\frac{\pi}{\varrho},\]
c’est-à-dire que le rapport de la série à l’expression précédente converge vers l’unité, lorsque $\varrho$ converge vers zéro. Ce résultat étant indépendant des coefficients $a$, $b$, $c$, et ne renfermant que le déterminant commun à toutes les formes (4), dont nous désignerons le nombre par $h$, on conclut que le second membre de l’équation (5) est équivalent à:
\[h\,\frac{(q-1)}{2q\sqrt{q}}\cdot\frac{\pi}{\varrho},\]
$\varrho$ étant toujours considéré comme infiniment petit. D’un autre côté, on s’assure facilement que le facteur $\Dsum\frac{1}{n^s}$ du premier membre a pour valeur:
\[\frac{q-1}{2q}\cdot\frac{1}{\varrho},\]
tandis que l’autre facteur converge vers la limite finie $\Dsum\Dleg{n}{q}\frac{1}{n}$. On a donc l’égalité:
\[h=\frac{2\sqrt{q}}{\pi}\Dsum\Dleg{n}{q}\frac{1}{n}=\frac{2\sqrt{q}}{\pi}S.\]
Pour obtenir le nombre $h$, tout se réduit donc à déterminer $S$; à cet effet multiplions par $\dfrac{1}{1-\Dleg{2}{q}\frac{1}{2}}$, il viendra ainsi:
\[\frac{1}{1-\Dleg{2}{q}\dfrac{1}{2}}S=\Dsum\Dleg{n}{q}\frac{1}{n},\]
le signe se rapportant maintenant à toutes les valeurs entières de $n$, paires ou impaires, à partir de $n=1$, à l’exception de celles qui sont divisibles par $q$. Pour effectuer cette sommation, nous aurons recours aux belles formules de M. \textsc{Gauss}. Désignant généralement par $a$ et $b$ (il est sans doute inutile d’avertir qu’il ne faut pas confondre cette signification des lettres $a$ et $b$ avec celle que nous leur avions donnée plus haut) les résidus et les non-résidus quadratiques de $q$ moindres que ce nombre, et par $n$ un entier quelconque non-divisible par $q$, on a:%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{384}{XXIV}{364}\DHead{364}{\footnotesize SUR L’USAGE DES SÉRIES INFINIES DANS LA THÉORIE DES NOMBRES.}}%
\Folio{L0384}{Volume I\enspace / \enspace XXIV}{contents-b}{\PrintNumber{L0384}{364}}%
\[\Dsum\sin\frac{2an\pi}{q}-\Dsum\sin\frac{2bn\pi}{q}=\Dleg{n}{q}\sqrt{q}\DMark{*)},\]\PrintNote{L0384-1}{364}{\DMark{*)}\, Ce théorème et les théorèmes analogues que nous emploierons plus bas, ont été énoncés dans les \textit{Disq. arithm.} art. 356, mais la démonstration complète qui présentait de grandes difficultés à cause de l’ambiguïté de signe du radical, n’a été donnée que postérieurement par l’illustre auteur dans un mémoire spécial. Comment. societ. Gotting. recentiores. Vol. I\DMark{\textsuperscript{1})}. J’en ai donné une autre, fondée sur des principes entièrement différents. Voyez les Mémoires de Berlin, année 1835, ou le Journal de \textsc{Crelle}, tome XVII.\DMark{\textsuperscript{2})} On pourra se convaincre par les nombreuses applications que nous ferons de ces formules, combien il importait de faire cesser l’ambiguïté du signe, qui affecterait également tous les résultats que ces formules concourent à faire obtenir.}\PrintNote{L0384-2}{364}{\DMark{\textsuperscript{1})}\, Gauss’ Werke, Band II, S. 9.\qquad\DMark{\textsuperscript{2})}\,S. 237 und S. 257 dieser Ausgabe von G. Lejeune Dirichlet’s Werke.\qquad K.}
les sommations se rapportant à toutes les valeurs de $a$ ou de $b$. En introduisant cette expression de $\Dleg{n}{q}$ dans l’équation précédente, il viendra:
\[\frac{\sqrt{q}}{1-\Dleg{2}{q}\dfrac{1}{2}}S=\Dsum\Dsum\frac{1}{n}\sin\frac{2an\pi}{q}-\Dsum\Dsum\frac{1}{n}\sin\frac{2bn\pi}{q}.\]
Les sommations se rapportent l’une à $a$ ou $b$, l’autre à $n$, et il n’est plus nécessaire maintenant d’exclure les valeurs de $n$ divisibles par $q$, le sinus s’évanouissant pour ces valeurs particulières de $n$. En commençant par la sommation relative à $n$, qui peut s’effectuer au moyen de l’équation connue:
\[\frac{\pi-z}{2}=\Dsum\frac{1}{n}\sin nz,\]
qui a lieu tant que $z$ reste compris entre $0$ et $2\pi$, on aura:
\[\frac{\sqrt{q}}{1-\Dleg{2}{q}\dfrac{1}{2}}S=\Dsum\left(\frac{\pi}{2}-\frac{a\pi}{q}\right)-\Dsum\left(\frac{\pi}{2}-\frac{b\pi}{q}\right)\]
et par suite, en remarquant qu’il y a autant de valeurs de $a$ que de $b$:
\[S=\left[1-\Dleg{2}{q}\frac{1}{2}\right]\frac{\pi}{q\sqrt{q}}(\Dsum b-\Dsum a).\]
L’expression de $h$ deviendra donc:
\[h=2\left[1-\Dleg{2}{q}\frac{1}{2}\right]\frac{\Dsum b-\Dsum a}{q}.\]
Le nombre premier $q$ peut présenter deux cas. S’il est de la forme $8\nu+3$, on a $\Dleg{2}{q}=-1$, et s’il est compris dans la forme $8\nu+7$, $\Dleg{2}{q}=+1$. On a donc pour le nombre $h$ des formes quadratiques différentes dont le déterminant est $-q$:
\[h=3\,\frac{\Dsum b-\Dsum a}{q},\quad q=8v+3\quad\text{ou}\quad h=\frac{\Dsum b-\Dsum a}{q},\quad q=8v+7.\]

Ce double résultat s’accorde avec l’élégant théorème que M. \textsc{Jacobi} a%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{385}{XXIV}{365}\DHead{365}{\footnotesize SUR L’USAGE DES SÉRIES INFINIES DANS LA THÉORIE DES NOMBRES.}}%
\Folio{L0385}{Volume I\enspace / \enspace XXIV}{contents-b}{\PrintNumber{L0385}{365}}%
énoncé, il y déjà plusieurs années\DMark{*)}\PrintNote{L0385-1}{365}{\DMark{*)}\, Observatio arithmetica etc. Vol. IX. du Journal de \textsc{Crelle}. Voyez aussi le compte rendu des séances de l’Académie de Berlin, Oct. 1837, ainsi que les \textit{Disq. arithm.} art. 306, X et surtout la note relative à cet art., à la fin de l’ouvrage, où M. \textsc{Gauss} annonce des recherches sur le même sujet, mais qui n’ont pas été publiées jusqu’à présent.}. Pour faire coïncider les deux résultats, il faut remarquer d’abord que l’illustre géomètre a adopté la classification de \textsc{Legendre}, de sorte que le nombre des formes qu’il désigne par $N$, est tel qu’on a $h=2N-1$. En effet, parmi les formes du déterminant $-q$, il n’y a qu’une seule forme ambiguë qui est $x^2+qy^2$, et qui ne se double pas en passant de la classification de \textsc{Legendre} à celle de M. \textsc{Gauss}. En second lieu, il faut faire attention que dans le cas où $q$ est de la forme $8\nu+3$, M. \textsc{Jacobi} considère des formes à coefficient moyen impair, comme \textsc{Legendre} l’avait déjà fait dans sa Table, ce qui réduit le nombre des formes au tiers.

Si l’on somme la série $S$ sans introduire le facteur $\dfrac{1}{1-\Dleg{2}{q}\frac{1}{2}}$, on arrive à cet autre résultat plus simple que le précédent:
\[h=A-B=2A-\tfrac{1}{2}(q-1),\]
où $A$ et $B$ désignent respectivement combien il y a de résidus et de non-résidus quadratiques de $q$ moindres que $\frac{1}{2}q$.

Soit $p$ un nombre premier $4\nu+1$, l’unité exceptée, et partageons en deux classes les nombres premiers impairs et différents de $p$. Désignons généralement par $f$ ceux pour lesquels on a:
\[\Dleg{-p}{f}=\Dleg{f}{p}(-1)^{\frac{f-1}{2}}=1,\]
et par $g$ ceux qui satisfont à la condition:
\[\Dleg{-p}{g}=\Dleg{g}{p}(-1)^{\frac{g-1}{2}}=-1.\]
On aura alors, comme dans le cas déjà considéré:
\begin{align*}
\Dprod\frac{1}{1-\dfrac{1}{f^s}}\cdot\Dprod\frac{1}{1-\dfrac{1}{g^s}}&=\Dsum\frac{1}{n^s},\\
\Dprod\frac{1}{1-\dfrac{1}{f^s}}:\Dprod\frac{1}{1+\dfrac{1}{g^s}}&=\Dsum(-1)^{\frac{n-1}{2}}\Dleg{n}{p}\frac{1}{n^s},\\
\Dprod\frac{1}{1-\dfrac{1}{f^{2s}}}\cdot\Dprod\frac{1}{1-\dfrac{1}{g^{2s}}}&=\Dsum\frac{1}{n^{2s}},
\end{align*}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{386}{XXIV}{366}\DHead{366}{\footnotesize SUR L’USAGE DES SÉRIES INFINIES DANS LA THÉORIE DES NOMBRES.}}%
\Folio{L0386}{Volume I\enspace / \enspace XXIV}{contents-b}{\PrintNumber{L0386}{366}}%
\noindent et par suite:
\[\Dsum\frac{1}{n^{2s}}\cdot\Dprod\frac{1+\dfrac{1}{f^s}}{1-\dfrac{1}{f^s}}=\Dsum\frac{1}{n^s}\cdot\Dsum(-1)^{\frac{n-1}{2}}\Dleg{n}{p}\frac{1}{n^s},\]
le signe $\Dsum$ se rapportant aux valeurs de $n$ impaires et non-divisibles par $p$, à partir de $n=1$. Cette équation prendra comme précédemment cette autre forme:
\begin{equation*}
\tag*{(6)}\Dsum\frac{1}{n^{2s}}\cdot\Dsum\frac{2^{\mu}}{m^s}=\Dsum\frac{1}{n^s}\cdot\Dsum(-1)^{\frac{n-1}{2}}\Dleg{n}{p}\frac{1}{n^s},
\end{equation*}
$m$ désignant tous les nombres impairs qui n’ont que des diviseurs premiers de l’espèce $f$, et $\mu$ le nombre de ces diviseurs premiers inégaux. On a par suite:
\begin{equation*}
\tag*{(7)}\Dsum\nolimits'\frac{1}{(ax^2+2bxy+cy^2)^s}+\Dsum\nolimits'\frac{1}{(a'x^2+2b'xy+c'y^2)^s}+\Dcdots{3}=2\Dsum\frac{1}{n^s}\cdot\Dsum(-1)^{\frac{n-1}{2}}\Dleg{n}{p}\frac{1}{n^s},
\end{equation*}
où le premier membre a autant de termes qu’il y a de formes pour le déterminant $-p$, et les sommations indiquées par $\Dsum\nolimits'$ s’étendant à tous les systèmes de valeurs positives ou négatives de $x$ et $y$, qui rendent le trinôme sous le signe de sommation premier à $2p$. En faisant $s=1+\varrho$, et désignant par $h$ le nombre des formes, le premier membre deviendra:
\[\frac{h(p-1)}{2p\sqrt{p}}\cdot\frac{\pi}{\varrho}\]
et l’on aura en même temps:
\[\Dsum\frac{1}{n^s}=\frac{p-1}{2p}\cdot\frac{1}{\varrho}.\]
On conclut de là:
\[h=\frac{2\sqrt{p}}{\pi}\Dsum(-1)^{\frac{n-1}{2}}\Dleg{n}{p}\frac{1}{n}=\frac{2\sqrt{p}}{\pi}S.\]
Pour obtenir la série qui entre dans cette expression de $h$, nous aurons recours à la formule de M. \textsc{Gauss}:
\[\Dsum\cos\frac{2an\pi}{p}-\Dsum\cos\frac{2bn\pi}{p}=\Dleg{n}{p}\sqrt{p},\]
dans laquelle $n$ est un nombre quelconque non-divisible par $p$, et les sommations s’étendant à tous les résidus quadratiques $a$ ou à tous les non-résidus quadratiques $b$ de $p$ qui sont moindres que ce nombre premier. Au moyen de ce théorème, il viendra:
\[\sqrt{p}\pdot S=\Dsum\Dsum(-1)^{\frac{n-1}{2}}\frac{1}{n}\cos\frac{2an\pi}{p}-\Dsum\Dsum(-1)^{\frac{n-1}{2}}\frac{1}{n}\cos\frac{2bn\pi}{p},\]
où il est permis de ne plus exclure les valeurs de $n$ divisibles par $p$, car il est%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{387}{XXIV}{367}\DHead{367}{\footnotesize SUR L’USAGE DES SÉRIES INFINIES DANS LA THÉORIE DES NOMBRES.}}%
\Folio{L0387}{Volume I\enspace / \enspace XXIV}{contents-b}{\PrintNumber{L0387}{367}}%
facile de voir qu’on introduit ainsi les mêmes termes étrangers dans chacune des deux séries doubles qui sont précédées de signes opposés. La sommation relative à $n$ peut être effectuée au moyen de la formule connue:
\[
\varphi(z)=\Dsum(-1)^{\frac{n-1}{2}}\frac{\cos nz}{n}\DMark{*)},
\]\PrintNote{L0387-1}{367}{\DMark{*)}\, Théorie analytique de la chaleur, p. 175.}
dont le premier membre est une fonction discontinue de $z$, et qui a respectivement pour valeur $\frac{1}{4}\pi$, $-\frac{1}{4}\pi$, ou $\frac{1}{4}\pi$ selon que $z$ est compris entre $0$ et $\frac{1}{2}\pi$, entre $\frac{1}{2}\pi$ et $\frac{3}{2}\pi$, ou enfin entre $\frac{3}{2}\pi$ et $2\pi$. Si donc on désigne par $A$, $A'$, $A''$ les nombres des valeurs de $a$ comprises entre $0$ et $\frac{1}{4}p$, $\frac{1}{4}p$ et $\frac{3}{4}p$, $\frac{3}{4}p$ et $p$, et par $B$, $B'$, $B''$ les nombres analogues relatifs aux valeurs de $b$, l’expression de $S$ deviendra:
\[
S=\frac{\pi}{4\sqrt{p}}(A-A'+A''-B+B'-B''),
\]
et comme l’on a en vertu de propriétés connues du nombre premier $p$:
\[
A=A'',\quad B=B'',\quad A+A'+A''=B+B'+B''=\tfrac{1}{2}(p-1),
\]
on conclut:
\[
S=\frac{\pi}{\sqrt{p}}(A-B).
\]
On a donc cette formule très simple pour déterminer le nombre $h$ des formes quadratiques dont le déterminant est $-p$:
\[
h=2(A-B)=4A-\tfrac{1}{2}(p-1).
\]
On sait que ces formes sont de deux espèces, les unes ne représentant que des nombres impairs $4\nu+1$, et les autres que des nombres impairs $4\nu+3$. Désignons par $k$ et $l$ les nombres des formes qui appartiennent respectivement au premier et au second de ces deux genres. Pour déterminer $k$ et $l$, on remarquera que l’égalité (6) reste exacte, en y modifiant les signes comme il suit:
\[
\Dsum\frac{1}{n^{2s}}\cdot\Dsum(-1)^{\frac{m-1}{2}}\frac{2^{\mu}}{m^{s}}=\Dsum(-1)^{\frac{n-1}{2}}\frac{1}{n^{s}}\cdot\Dsum\Dleg{n}{p}\frac{1}{n^{s}}\mathpunct{\cdot}
\]
L’équation qui en dérive et qui est analogue à l’équation (7), ne diffère de cette dernière qu’en ce que les séries doubles désignées par $\Dsum'$, sont précédées du signe ---, lorsque la forme quadratique qui s’y trouve sous le signe $\Dsum'$, appartient au second genre. On aura donc, en posant toujours $s=1+\varrho$:
\[
(k-l)\frac{(p-1)}{2p\sqrt{p}}\cdot\frac{\pi}{\varrho}
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{388}{XXIV}{368}\DHead{368}{\footnotesize SUR L’USAGE DES SÉRIES INFINIES DANS LA THÉORIE DES NOMBRES.}}%
\Folio{L0388}{Volume I\enspace / \enspace XXIV}{contents-b}{\PrintNumber{L0388}{368}}%
\noindent pour la valeur du premier membre, et comme le second membre reste évidemment fini, on conclut:
\[
k-l=0,
\]
ce qui donne:
\[
k=l=A-B=2A-\tfrac{1}{4}(p-1).
\]
Les deux genres contiennent donc chacun le même nombre de formes.

Ce résultat renferme le théorème déjà cité de la Théorie des Nombres. En effet, lorsque $p$ est de la forme $8\nu+1$, les deux formes ambiguës:
\[
x^2+py^2,\quad 2x^2+2xy+\tfrac{1}{2}(p+1)y^2,
\]
qui ne se doublent pas en passant à la classification de M. \textsc{Gauss}, appartiennent l’une et l’autre au premier genre. On a donc, entre les signes de \textsc{Legendre} et ceux que nous venons d’employer, ces relations:
\[
k=2(M-2)+2,\quad l=2N,
\]
d’où l’on conclut $M=N+1$.

Par une analyse entièrement semblable à celle que nous avons appliquée, dans ce qui précède, aux déterminants $-q$ et $-p$, on peut obtenir le nombre des formes quadratiques dont le déterminant est un nombre quelconque, positif ou négatif, premier ou composé. On trouve ainsi les théorèmes suivants:

„$q$ étant toujours un nombre premier $4\nu+3$, désignons par $A$ et par $B$ respectivement combien il y a de résidus et de non-résidus quadratiques de $q$ entre les limites $\frac{1}{8}q$ et $\frac{3}{8}q$. Cela posé, le nombre des formes dont le déterminant est $-2q$, sera exprimé par:
\[
2(A-B),
\]
ces formes étant d’ailleurs également réparties entre les deux genres qui existent pour ce cas.“

„$p$ étant un nombre premier $4\nu+1$, soient $A$ et $B$ respectivement les nombres des résidus et des non-résidus quadratiques compris entre $0$ et $\frac{1}{8}p$; soient de même $A'$ et $B'$ les nombres des résidus et des non-résidus qui tombent entre $\frac{3}{8}p$ et $\frac{1}{2}p$. Cela posé, le nombre des formes quadratiques, ayant $-2p$ pour déterminant, sera exprimé par:
\[
2(A-B-A'+B'),
\]
ces formes étant d’ailleurs également réparties entre les deux genres.“

„Les lettres $p$ et $q$ conservant la signification précédente, désignons généralement par $a$ les nombres inférieurs et premiers à $pq$, qui sont tels que $\Dleg{a}{p}=\Dleg{a}{q}$, et par $b$ les nombres analogues qui remplissent la condition%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{389}{XXIV}{369}\DHead{369}{\footnotesize SUR L’USAGE DES SÉRIES INFINIES DANS LA THÉORIE DES NOMBRES.}\DSig{G. Lejeune Dirichlet’s Werke.}{47}}%
\Folio{L0389}{Volume I\enspace / \enspace XXIV}{contents-b}{\PrintNumber{L0389}{369}}%
$\Dleg{b}{p}=-\Dleg{b}{q}\mathpunct{\cdot}$ Cela posé, l’expression du nombre des formes quadratiques dont le déterminant est $-pq$, sera:
\[
\frac{\Dsum b-\Dsum a}{pq}\quad\text{ou}\quad 3\,\frac{\Dsum b-\Dsum a}{pq}\,,
\]
selon que l’on aura $pq\equiv7$ ou $\equiv3\Dmod{8}$, ces formes étant toujours également partagées entre les deux genres.“ (Ce théorème est susceptible d’un autre énoncé plus simple, comme celui donné ci-dessus pour le déterminant $-q$.)

Et ainsi de suite.

Lorsque le déterminant est un nombre positif $D$, l’analyse qui fait connaître le nombre des formes quadratiques différentes, exige une attention toute particulière à cause des nouvelles conditions auxquelles il faut avoir égard dans les sommations doubles que nous avons désignées par $\Dsum'$. Ces conditions qui s’ajoutent à celles qui ont lieu pour les déterminants négatifs, consistent 1\textsuperscript{o}, en ce que les valeurs de $x$ et de $y$ doivent être choisies de manière à rendre le trinôme $ax^2+2bxy+cy^2$ positif, et 2\textsuperscript{o}, en ce qu’il ne faut employer qu’un seul des systèmes de valeurs de $x$ et de $y$, en nombre infini, qui se déduisent les uns des autres, au moyen des formules:
\[
x'=xt-(bx+cy)u,\quad y'=yt+(ax+by)u,
\]
$t$ et $u$ désignant tous les nombres positifs ou négatifs satisfaisant à l’équation:
\begin{equation*}\tag*{(8)}
t^2-Du^2=1.
\end{equation*}

Cette circonstance introduit dans l’expression de la série double le facteur:
\[
\log(T+U\sqrt{D}),
\]
$T$ et $U$ désignant les plus petits nombres (à l’exception de 1 et 0) qui résolvent l’équation précédente, en sorte que ce logarithme joue ici le même rôle que le nombre $\pi$ dans le cas des déterminants négatifs. D’un autre côté, la série analogue à celles que nous avons désignées par:
\[
\Dsum\Dleg{n}{q}\frac{1}{n}\quad\text{et}\quad\Dsum(-1)^{\frac{1}{2}(n-1)}\Dleg{n}{p}\frac{1}{n},
\]
et que renferme l’autre membre de l’équation, sera également exprimée par un logarithme tel que $\log(T'+U'\sqrt{D})$, $T'$ et $U'$ étant la solution de l’équation (8), qui se déduit de l’application des fonctions circulaires.\DMark{*)}\PrintNote{L0389-1}{369}{\DMark{*)}\, S. 343 dieser Ausgabe von Lejeune Dirichlet’s Werken. \quad K.} Or, on a en vertu d’un%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{390}{XXIV}{370}\DHead{370}{\footnotesize SUR L’USAGE DES SÉRIES INFINIES DANS LA THÉORIE DES NOMBRES.}}%
\Folio{L0390}{Volume I\enspace / \enspace XXIV}{contents-b}{\PrintNumber{L0390}{370}}%
théorème connu:
\[
T'+U'\sqrt{D}=(T+U\sqrt{D})^{\lambda},
\]
$\lambda$ étant un entier et par conséquent:
\[
\lambda=\frac{\log(T'+U'\sqrt{D})}{\log(T+U\sqrt{D})}.
\]

C’est donc de cet entier $\lambda$ que dépend le nombre des formes, mais l’expression de cette dépendance présente quelque légère différence selon les différentes formes dont le déterminant $D$ est susceptible.

L’analyse que nous venons d’indiquer d’une manière rapide, en même temps qu’elle détermine le nombre des formes, a l’avantage de simplifier singulièrement plusieurs théories très importantes déjà connues, mais qui n’avaient été établies que par des méthodes très compliquées. De ce genre sont celles qui se résument dans les beaux théorèmes démontrés par M. \textsc{Gauss} dans les art. 252, 261 et 287, III. des Disq. arith., et dont le dernier surtout exigeait jusqu’à présent le concours d’un grand nombre de recherches très étendues. (Voyez la fin de l’art. 287.) Ce même théorème résulte aussi d’une combinaison très simple de la loi de réciprocité avec la proposition sur la progression arithmétique, mais ce moyen de démonstration ne diffère pas au fond de celui que nous venons d’indiquer, du moins lorsque, pour établir que toute progression arithmétique renferme une infinité de nombres premiers, on a recours aux séries, comme nous l’avons fait dans le mémoire cité plus haut.

Les théorèmes qui déterminent le nombre des formes quadratiques, renferment implicitement un grand nombre de propositions qui peuvent s’énoncer indépendamment de la théorie de ces formes, et qui seraient peut-être très difficiles à démontrer sans le secours combiné de nos séries et des formules de M. \textsc{Gauss}. Il résulte, par exemple, de ce qu’on a vu plus haut que pour un nombre premier $q=4\nu+3$, la somme des non-résidus quadratiques surpasse toujours celle des résidus\DMark{*)}\PrintNote{L0390-1}{370}{\DMark{*)}\, On a encore $A>B$, $A$ et $B$ désignant comme ci-dessus combien il y a de résidus et de non-résidus de $q$, au-dessous de $\frac{1}{2}q$. Dans un article du Bulletin de M. \textsc{de Férussac} (Mars 1831, p. 137), où M. \textsc{Cauchy} énonce un théorème très remarquable sur les nombres premiers $4\nu+3$, ce célèbre analyste distingue deux cas selon que $A>B$ ou $A<B$. Ce qu’on a prouvé plus haut, montre que le second cas ne saurait avoir lieu et fait cesser l’indétermination que le théorème de M. \textsc{Cauchy} semblait présenter.}, que pour un nombre premier $p=4\nu+1$, il y a toujours un plus grand nombre de résidus que de non-résidus moindres que $\frac{1}{4}p$, etc. On peut encore augmenter le nombre de ces propositions, les séries%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{391}{XXIV}{371}\DHead{371}{\footnotesize SUR L’USAGE DES SÉRIES INFINIES DANS LA THÉORIE DES NOMBRES.}\DSig{}{47\textsuperscript{*}}}%
\Folio{L0391}{Volume I\enspace / \enspace XXIV}{contents-b}{\PrintNumber{L0391}{371}}%
que nous avons considérées étant susceptibles d’être sommées dans plusieurs cas sans que l’on y suppose $s=1$. C’est ce qui arrive, par exemple, pour la série $\Dsum\Dleg{n}{p}\frac{1}{n^2}$, le signe $\Dsum$ se rapportant à toutes les valeurs entières de $n$, à partir de $n=1$, à l’exclusion de celles qui sont divisibles par $p$. En effectuant cette sommation, on arrive à la conclusion que pour un nombre premier $p=4\nu+1$, on a toujours $\Dsum a^2>\Dsum b^2$.

Des considérations du même genre peuvent aussi servir à faire cesser l’indétermination que présentent les formules qui donnent une solution de l’équation $t^2-Du^2=1$, au moyen des fonctions circulaires, et qui ont été publiées par M. \textsc{Jacobi} et par moi\DMark{*)}\PrintNote{L0391-1}{371}{\DMark{*)}\, Compte rendu de l’Académie de Berlin, Octobre 1837. Tome XVII du Journal de \textsc{Crelle}.\DMark{\textsuperscript{1})}}\PrintNote{L0391-2}{371}{\DMark{\textsuperscript{3})}\, S. 343 dieser Ausgabe von G. Lejeune Dirichlet’s Werken.\quad K.}. Pour en donner un exemple, supposons $D=p$. On a alors:
\begin{align*}
k\sqrt{p}+h&=\frac{2}{\sqrt{p}}\Dprod\left(1-e^{\frac{2a\pi}{p}\sqrt{-1}}\right)=\frac{2^{\frac{1}{2}(p+1)}}{\sqrt{p}}\Dprod\sin\frac{a\pi}{p},\\
k\sqrt{p}-h&=\frac{2}{\sqrt{p}}\Dprod\left(1-e^{\frac{2b\pi}{p}\sqrt{-1}}\right)=\frac{2^{\frac{1}{2}(p+1)}}{\sqrt{p}}\Dprod\sin\frac{b\pi}{p},
\end{align*}
le signe $\Dprod$ se rapportant à toutes les valeurs de $a$ ou de $b$, et les entiers $h$ et $k$ satisfaisant à l’équation:
\[h^2-pk^2=-4.\]
Il y a des questions qui exigent qu’on connaisse les signes dont les valeurs de $k$ et $h$, tirées des équations précédentes, sont affectées.

Il est évident que la valeur de $k$ est positive, mais la détermination du signe de $h$ présente des difficultés. Pour y parvenir, on remarquera que $h$ sera positif ou négatif, selon que le rapport:
\[\frac{k\sqrt{p}+h}{k\sqrt{p}-h}\]
sera supérieur ou inférieur à l’unité. Tout se réduit donc à voir si
\[\log\left(\frac{k\sqrt{p}+h}{k\sqrt{p}-h}\right)\]
est positif ou négatif. Le développement en série donne:
\[\log\left(\frac{k\sqrt{p}+h}{k\sqrt{p}-h}\right)=-\Dsum\frac{1}{n}\left(\Dsum e^{\frac{2an\pi}{p}\sqrt{-1}}-\Dsum e^{\frac{2bn\pi}{p}\sqrt{-1}}\right),\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{392}{XXIV}{372}\DHead{372}{\footnotesize SUR L’USAGE DES SÉRIES INFINIES DANS LA THÉORIE DES NOMBRES.}}%
\Folio{L0392}{Volume I\enspace / \enspace XXIV}{contents-b}{\PrintNumber{L0392}{372}}%
\noindent la sommation relative à $n$ s’étendant à toutes les valeurs entières et positives. Or, la différence:
\[\Dsum e^{\frac{2an\pi}{p}\sqrt{-1}}-\Dsum e^{\frac{2bn\pi}{p}\sqrt{-1}}\]
s’évanouit lorsque $n$ est divisible par $p$; dans les autres cas elle devient, par les formules de M. \textsc{Gauss}, $\Dleg{n}{p}\sqrt{p}$. On a donc simplement:
\[\log\left(\frac{k\sqrt{p}+h}{k\sqrt{p}-h}\right)=-\sqrt{p}\Dsum\Dleg{n}{p}\frac{1}{n},\]
où il faut exclure les valeurs de $n$ divisibles par $p$.

La série renfermée dans le second membre étant la limite de $\Dsum\Dleg{n}{p}\frac{1}{n^s}$, lorsque $s$ converge vers l’unité, et cette dernière pouvant se décomposer en une infinité de facteurs tous positifs, comme il suit:
\[\frac{1}{1-\Dleg{2}{p}\frac{1}{2^s}}\cdot\frac{1}{1-\Dleg{3}{p}\frac{1}{3^s}}\cdot\frac{1}{1-\Dleg{5}{p}\frac{1}{5^s}}\Dcdots{3}\]
où entre toute la série des nombres premiers, le seul nombre $p$ excepté, on conclut que $\Dsum\Dleg{n}{p}\frac{1}{n}$ a une valeur positive, et partant que le signe de $h$ qu’il s’agissait de déterminer, est négatif.

Je terminerai cette note, en montrant le parti qu’on peut tirer des séries précédentes, pour déterminer les expressions-limites des valeurs moyennes de certaines fonctions très irrégulières, relatives aux propriétés des nombres. (Voyez pour la définition des valeurs moyennes des fonctions de ce genre, les Disq. arithm. art. 301.) Dans un Mémoire récemment lu à l’Académie de Berlin\DMark{*)}\PrintNote{L0392-1}{372}{\DMark{*)}\, Compte rendu pour le mois de Février 1838.\DMark{\textsuperscript{1})}}, je me suis attaché à établir quelques principes desquels on peut déduire ces expressions-limites ou lois finales, dont la connaissance est très utile dans différentes recherches. J’ai fait l’application de ces principes à la démonstration de la formule remarquable\DMark{**)}\PrintNote{L0392-2}{372}{\DMark{**)}\, qui n’est exacte que dans son premier terme, la véritable expression-limite étant $\Dsum\frac{1}{\log(n)}$\,\DMark{\textsuperscript{2})}.}\PrintNote{L0392-3}{372}{\DMark{\textsuperscript{1})}\, S. 351 dieser Ausgabe von G. Lejeune Dirichlet’s Werken.\qquad\textsuperscript{2}) Anmerkung von Lejeune Dirichlet’s Hand in dem an Gauss geschickten Exemplar.\quad K.} que \textsc{Legendre} a donnée pour exprimer d’une manière très approchée combien il y a de nombres premiers au-dessous d’une limite quelconque, mais très grande, et à d’autres questions du même genre. J’ai trouvé, par exemple, que la formule très-simple:
\[\log n+2C,\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{393}{XXIV}{373}\DHead{373}{\footnotesize SUR L’USAGE DES SÉRIES INFINIES DANS LA THÉORIE DES NOMBRES.}}%
\Folio{L0393}{Volume I\enspace / \enspace XXIV}{contents-b}{\PrintNumber{L0393}{373}}%
\noindent $C$ désignant une constante connue (\textsc{Euleri} Calc. diff. p. 444), exprime avec d’autant plus d’exactitude que $n$ est plus grand, la valeur moyenne du nombre des diviseurs de l’entier $n$, et qu’on a pareillement pour la somme moyenne de ces mêmes diviseurs:
\[\tfrac{1}{6}\pi^2n-\tfrac{1}{2}.\]

Ces résultats ont été conclus de la série connue de \textsc{Lambert} et d’une autre série analogue. Ils pourraient aussi se déduire des séries considérées plus haut. Voici maintenant un nouveau résultat qu’on tire de ces dernières séries. Soit $f(n)$ la fonction de $n$, qui indique de combien de manières le nombre $n$ peut se décomposer en deux facteurs premiers entre eux. On a, comme l’on sait, $f(n)=2^\lambda$, $\lambda$ désignant le nombre des diviseurs premiers inégaux de $n$. Cela posé, on trouve facilement:
\[\Dsum\frac{f(n)}{n^s}=\frac{\varphi^2(s)}{\varphi(2s)},\]
où l’on a fait $\varphi(s)=1+\frac{1}{2^s}+\frac{1}{3^s}+\Dcdots{3}$, et la sommation devant s’étendre à toutes les valeurs entières de $n$, à partir de $n=1$. En posant, comme plus haut, $s=1+\varrho$, et développant le second membre suivant les puissances ascendantes de $\varrho$, il viendra:
\[\Dsum\frac{f(n)}{n^{1+\varrho}}=\frac{6}{\pi^2}\left[\frac{1}{\varrho^2}+\left(\frac{12C'}{\pi^2}+2C\right)\frac{1}{\varrho}+\Dcdots{3}\right].\]
La constante $C$ est la même que ci-dessus, et $C'$ désigne la série:
\[\frac{\log2}{2^2}+\frac{\log3}{3^2}+\frac{\log4}{4^2}+\Dcdots{3}.\]
Au moyen de la méthode développée dans le mémoire cité, on trouve sur le champ que l’expression-limite de la valeur moyenne de $f(n)$ est celle-ci:
\[\frac{6}{\pi^2}\left(\log n+\frac{12C'}{\pi^2}+2C\right).\]

Les formules remarquables que M. \textsc{Gauss} a indiquées dans les art. 301 et suiv. de son bel ouvrage, peuvent être obtenues par une analyse du même genre. Supposons, par exemple, qu’il s’agisse d’obtenir la valeur moyenne du nombre des genres pour le déterminant $-n$, nombre que nous désignerons par $F(n)$. Si l’on compare l’art. 231, où tous les caractères complets assignables \textit{a priori} sont énumérés, avec les art. 261 et 287, où l’illustre auteur fait voir qu’il n’y a que la moitié de ces caractères qui correspondent à des genres réellement existants, on trouvera facilement les cinq équations qui%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{394}{XXIV}{374}\DHead{374}{\footnotesize SUR L’USAGE DES SÉRIES INFINIES DANS LA THÉORIE DES NOMBRES.}}%
\Folio{L0394}{Volume I\enspace / \enspace XXIV}{contents-b}{\PrintNumber{L0394}{374}}%
suivent et dans lesquelles on a posé, pour abréger:
\[\psi(s)=1+\frac{1}{3^s}+\frac{1}{5^s}+\Dcdots{3},\quad\chi(s)=1-\frac{1}{3^s}+\frac{1}{5^s}-\frac{1}{7^s}+\Dcdots{3}:\]
\[\left\{\begin{aligned}
\frac{2}{8^s-4^s}\cdot\frac{\psi^2(s)}{\psi(2s)}&=\Dsum\frac{F(n)}{n^s},&\quad n&=8v,\\
\frac{1}{4^s}\cdot\frac{\psi^2(s)}{\psi(2s)}&=\Dsum\frac{F(n)}{n^s},&\quad n&=8v+4,\\
\frac{1}{2^s}\cdot\frac{\psi^2(s)}{\psi(2s)}&=\Dsum\frac{F(n)}{n^s},&\quad n&=4v+2,\\
\frac{1}{2}\cdot\frac{\psi^2(s)+\chi^2(s)}{\psi(2s)}&=\Dsum\frac{F(n)}{n^s},&\quad n&=4v+1,\\
\frac{1}{4}\cdot\frac{\psi^2(s)-\chi^2(s)}{\psi(2s)}&=\Dsum\frac{F(n)}{n^s},&\quad n&=4v+3,
\end{aligned}\right.\]
les sommations se rapportant à toutes les valeurs positives et entières de $n$ comprises dans la forme linéaire indiquée à côté. En faisant comme plus haut $s=1+\varrho$, on trouve que l’expression-limite de la valeur moyenne de $F(n)$, est, suivant les cinq formes qu’on vient d’énumérer:
\begin{gather*}
\frac{8}{\pi^2}\left(\log n+\frac{12C'}{\pi^2}+2C-\tfrac{8}{3}\log2\right),\\
\frac{4}{\pi^2}\left(\log n+\frac{12C'}{\pi^2}+2C-\tfrac{2}{3}\log2\right),\\
\frac{4}{\pi^2}\left(\log n+\frac{12C'}{\pi^2}+2C+\tfrac{1}{3}\log2\right),\\
\frac{4}{\pi^2}\left(\log n+\frac{12C'}{\pi^2}+2C+\tfrac{4}{3}\log2\right),\\
\frac{2}{\pi^2}\left(\log n+\frac{12C'}{\pi^2}+2C+\tfrac{4}{3}\log2\right),
\end{gather*}
et comme sur huit entiers consécutifs quelconques il y en a respectivement
\[1,\ \ 1,\ \ 2,\ \ 2,\ \ 2,\]
qui sont compris dans ces cinq formes:
\[8v,\ \ 8v+4,\ \ 4v+2,\ \ 4v+1,\ \ 4v+3,\]
on conclut que l’expression-limite de la valeur moyenne du nombre des genres pour un déterminant $-n$, dont on ne désigne pas la forme linéaire, est la somme des expressions précédentes respectivement multipliées par les fractions $\tfrac{1}{8}$, $\tfrac{1}{8}$, $\tfrac{2}{8}$, $\tfrac{2}{8}$, $\tfrac{2}{8}$. On trouve ainsi:
\[\frac{4}{\pi^2}\left(\log n+\frac{12C'}{\pi^2}+2C-\tfrac{1}{6}\log2\right),\]
ce qui coïncide avec le résultat de M. \textsc{Gauss}.

Berlin, au mois de mai 1838.

\DRule%
\par\endgroup%
\Needspace{.49\textheight}\bigskip%
\DMarkPage{L0395}{XXV. Multiple integrals, French account}%
\begingroup%
\PrintInfo{\DPage{395}{XXV}{375}\DHead{}{}}%
\PrintInfo{\DPage{396}{XXV}{376}\DHead{}{}}%
\Folio{L0395}{Volume I\enspace / \enspace XXV}{contents-b}{\PrintNumber{L0395}{375}--\PrintNumber{L0396}{376}}%
\begin{center}
{\Large SUR UNE NOUVELLE MÉTHODE\\
POUR LA DÉTERMINATION DES INTÉGRALES\\
MULTIPLES.\par}

\smallskip

{\footnotesize PAR}

\smallskip

{\large G. LEJEUNE DIRICHLET.\par}
\end{center}

\DBand{Comptes rendus hebdomadaires des séances de l’Académie des Sciences, Tome VIII, p. 156---160.}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{397}{XXV}{377}\DHead{}{}\DSig{G. Lejeune Dirichlet’s Werke.}{48}}%
\Folio{L0397}{Volume I\enspace / \enspace XXV}{contents-b}{\PrintNumber{L0397}{377}}%
\begin{center}
SUR UNE NOUVELLE MÉTHODE\\
POUR LA DÉTERMINATION DES INTÉGRALES MULTIPLES.\\
{\small [Communication faite dans la séance du lundi 4 février 1839.]}
\end{center}

\DRule

On sait que l’évaluation ou même la réduction des intégrales multiples présente généralement de très grandes difficultés, lorsque les inégalités de condition qui définissent l’étendue des intégrations, renferment à la fois plusieurs des variables. En m’occupant de quelques questions de physique mathématique qui dépendent, en dernière analyse, de l’évaluation d’une classe d’intégrales multiples d’un ordre indéfini, j’ai été conduit à une méthode qui paraît diminuer, dans beaucoup de cas, les difficultés dont je viens de parler. Cette méthode consiste simplement à multiplier l’expression qu’il s’agit d’intégrer par un facteur dont la valeur est égale à l’unité dans l’étendue que les intégrations doivent embrasser, et qui s’évanouit en dehors de cette étendue. L’expression différentielle ainsi modifiée, pouvant être intégrée entre des limites constantes et très simples, telles que 0 et $\infty$, ou $-\infty$ et $\infty$, la question sera le plus souvent beaucoup plus facile à traiter. C’est ce procédé que je vais appliquer à quelques problèmes particuliers. Pour premier exemple, je choisirai la question si célèbre de l’attraction des ellipsoïdes homogènes. La méthode appliquée à ce problème présente cela de remarquable, que la solution pour les deux cas d’un point extérieur et d’un point intérieur, qu’on avait toujours ramenés du premier au second, ou traités par des moyens tout-à-fait différents, résulte d’une analyse uniforme, qui s’étend généralement à toute loi d’attraction proportionnelle à une puissance quelconque entière ou fractionnaire de la distance. La même analyse ramène ce problème aux quadratures, lorsque la densité, au lieu d’être constante, est une fonction quelconque rationnelle et entière des trois coordonnées rectangulaires; mais, pour plus de simplicité, je supposerai la densité constante et égale à l’unité.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{398}{XXV}{378}\DHead{378}{\footnotesize SUR UNE NOUVELLE MÉTHODE}}%
\Folio{L0398}{Volume I\enspace / \enspace XXV}{contents-b}{\PrintNumber{L0398}{378}}%
Soient $x$, $y$, $z$, les coordonnées d’un point quelconque de la masse attirante, $a$, $b$, $c$ celles du point attiré. Posons: $\varrho^2=(x-a)^2+(y-b)^2+(z-c)^2$ et soit $\frac{1}{\varrho^p}$ la loi de l’attraction, la constante $p$ étant supposée comprise entre 2 et 3, cas auquel il est facile de ramener tous les autres. Cela posé, la question se réduit à déterminer l’intégrale triple:
\begin{equation*}
-\frac{1}{p-1}\int\!\int\!\int\frac{dx\,dy\,dz}{\varrho^{p-1}}\qquad\Bigl(\bigl(\tfrac{x}{\alpha}\bigr)^2+\bigl(\tfrac{y}{\beta}\bigr)^2+\bigl(\tfrac{z}{\gamma}\bigr)^2<1\Bigr)\tag*{(1)}
\end{equation*}

\noindent dont le coefficient différentiel pris par rapport à $a$, donne la composante de l’attraction parallèle à l’axe des $x$, que je désignerai par $A$. Or, comme l’intégrale:
\[
\frac{2}{\pi}\int_0^\infty\frac{\sin\varphi}{\varphi}\cos g\varphi\,d\varphi
\]

\noindent est égale à l’unité ou à zéro, suivant que la constante positive $g$ est inférieure ou supérieure à l’unité, on conclut que l’intégrale (1) est la partie réelle de celle-ci:
\[
-\frac{2}{\pi(p-1)}\int_0^\infty\frac{\sin\varphi}{\varphi}\,d\varphi\int\!\int\!\int e^{\left[\left(\frac{x}{\alpha}\right)^2+\left(\frac{y}{\beta}\right)^2+\left(\frac{z}{\gamma}\right)^2\right]\varphi\sqrt{-1}}\,\frac{dx\,dy\,dz}{\varrho^{p-1}},
\]

\noindent les intégrations par rapport aux variables $x$, $y$, $z$ pouvant maintenant s’étendre depuis $-\infty$ jusqu’à $\infty$. Pour obtenir l’intégrale triple relative à ces variables, on exprimera la fraction $\frac{1}{\varrho^{p-1}}$ ou $\frac{1}{(\varrho^2)^{\frac{1}{2}(p-1)}}$ par une intégrale définie, au moyen de la formule connue d’\textsc{Euler}:
\begin{equation*}
\int_0^\infty e^{q\psi\sqrt{-1}}\,\psi^{r-1}\,d\psi=\frac{\varGamma(q)e^{\frac{1}{2}r\pi\sqrt{-1}}}{q^r}\tag*{(2)}
\end{equation*}

\noindent que M. \textsc{Poisson} a démontrée et qui suppose les constantes $q$ et $r$ positives, et de plus $r<1$. Il viendra ainsi, en remplaçant $\varrho^2$ par sa valeur:
\[
-\frac{2}{\pi}\,\frac{e^{-\frac{1}{4}(p-1)\pi\sqrt{-1}}}{(p-1)\varGamma(\tfrac{1}{2}(p-1))}\int_0^\infty\frac{\sin\varphi}{\varphi}\,d\varphi\int_0^\infty\psi^{\frac{1}{2}(p-1)-1}\,e^{(a^2+b^2+c^2)\psi}\,d\psi\pdot U,
\]

\noindent $U$ designant, pour abréger, le produit de trois intégrales simples, dont celle relative à $x$ est, en vertu d’une formule connue qui dérive de l’équation (2):
\[
\int_{-\infty}^{+\infty}e^{\left[\left(\psi+\frac{\varphi}{\alpha^2}\right)x^2-2a\psi x\right]\sqrt{-1}}\,dx=\frac{1+\sqrt{-1}}{\sqrt{2}}\cdot\sqrt{\frac{\alpha^2\pi}{\alpha^2\psi+\varphi}}\,e^{-\frac{\alpha^2a^2\psi^2}{\alpha^2\psi+\varphi}\sqrt{-1}}.
\]

\noindent En substituant cette valeur et celles des deux autres intégrales de forme analogue, remplaçant ensuite la variable $\psi$ par une autre $s$ telle que $\psi=\frac{\varphi}{s}$, différentiant par rapport à $a$, et observant qu’on a:%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{399}{XXV}{379}\DHead{379}{\footnotesize POUR LA DÉTERMINATION DES INTÉGRALES MULTIPLES.}\DSig{}{48\textsuperscript{*}}}%
\Folio{L0399}{Volume I\enspace / \enspace XXV}{contents-b}{\PrintNumber{L0399}{379}}%
\[
\left(\frac{1+\sqrt{-1}}{\sqrt{2}}\right)^3=\sqrt{-1}\,e^{\frac{1}{4}\pi\sqrt{-1}},
\]

\noindent on trouvera:
\[
\begin{aligned}&\frac{4a}{\alpha^2}\,\frac{\sqrt{\pi}}{\varGamma(\tfrac{1}{2}(p-1))}\,\frac{e^{-\frac{1}{4}(p-2)\pi\sqrt{-1}}}{p-1}\int_0^\infty\frac{s^{1-\frac{1}{2}p}\,ds}{\sqrt{\left(1+\frac{s}{\alpha^2}\right)^3\left(1+\frac{s}{\beta^2}\right)\left(1+\frac{s}{\gamma^2}\right)}}\\
&\qquad{}\int_0^\infty\frac{\sin\varphi}{\varphi^{2-\frac{1}{2}p}}\,e^{\varphi\left(\frac{a^2}{\alpha^2+s}+\frac{b^2}{\beta^2+s}+\frac{c^2}{\gamma^2+s}\right)\sqrt{-1}}\,d\varphi.\end{aligned}
\]

\noindent Cette expression devant être réduite à sa partie réelle, tout revient à avoir celle de:
\[
e^{-\frac{1}{4}(p-2)\pi\sqrt{-1}}\int_0^\infty\frac{\sin\varphi}{\varphi^{2-\frac{1}{2}p}}\,e^{\sigma\varphi\sqrt{-1}}\,d\varphi,
\]

\noindent en posant, pour abréger:
\[
\sigma=\frac{a^2}{\alpha^2+s}+\frac{b^2}{\beta^2+s}+\frac{c^2}{\gamma^2+s}.
\]

\noindent Or, cette intégrale en y remplaçant $\sin\varphi$ par des exponentielles imaginaires, sera immédiatement donnée par l’équation (2), en ayant soin d’observer que le second membre de cette équation doit être remplacé par:
\[
\frac{\varGamma(r)e^{-\frac{1}{2}r\pi\sqrt{-1}}}{(-q)^r},
\]

\noindent lorsque $q$ a une valeur négative. On trouve ainsi que la partie réelle qu’il s’agit d’obtenir est zéro, ou:
\[
-\frac{\varGamma(\tfrac{1}{2}p-1)\sin\tfrac{1}{2}p\pi}{2(1-\sigma)^{\frac{1}{2}p-1}}=\frac{\pi}{2\varGamma(2-\tfrac{1}{2}p)}\cdot\frac{1}{(1-\sigma)^{\frac{1}{2}p-1}},
\]

\noindent suivant que $\sigma>1$ ou $\sigma<1$.

I. Si le point est intérieur, on aura:
\[
\frac{a^2}{\alpha^2}+\frac{b^2}{\beta^2}+\frac{c^2}{\gamma^2}<1,
\]

\noindent et par conséquent aussi $\sigma<1$, la variable $s$ étant positive. Il viendra donc:
\[
\begin{aligned}&A=\frac{2a\pi^{\frac{3}{2}}}{(p-1)\alpha^2\varGamma(\tfrac{1}{2}(p-1))\varGamma(2-\tfrac{1}{2}p)}\int_0^\infty\frac{s^{1-\frac{1}{2}p}\,ds}{\sqrt{\left(1+\frac{s}{\alpha^2}\right)^3\left(1+\frac{s}{\beta^2}\right)\left(1+\frac{s}{\gamma^2}\right)}}\\
&\qquad{}\left(1-\frac{a^2}{\alpha^2+s}-\frac{b^2}{\beta^2+s}-\frac{c^2}{\gamma^2+s}\right)^{1-\frac{1}{2}p}.\end{aligned}
\]

II. Si le point est extérieur, on déterminera la racine positive unique $\lambda$ de l’équation $\sigma=1$, et l’on aura évidemment $\sigma>1$ ou $\sigma<1$, suivant que $s<\lambda$ ou $s>\lambda$. L’expression de $A$ sera donc, dans ce cas:
\[
\begin{aligned}&A=\frac{2a\pi^{\frac{3}{2}}}{(p-1)\alpha^2\varGamma(\tfrac{1}{2}(p-1))\varGamma(2-\tfrac{1}{2}p)}\int_\lambda^\infty\frac{s^{1-\frac{1}{2}p}\,ds}{\sqrt{\left(1+\frac{s}{\alpha^2}\right)^3\left(1+\frac{s}{\beta^2}\right)\left(1+\frac{s}{\gamma^2}\right)}}\\
&\qquad{}\left(1-\frac{a^2}{\alpha^2+s}-\frac{b^2}{\beta^2+s}-\frac{c^2}{\gamma^2+s}\right)^{1-\frac{1}{2}p}.\end{aligned}
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{400}{XXV}{380}\DHead{380}{\footnotesize SUR UNE NOUVELLE MÉTHODE POUR LA DÉTERMINATION DES INTÉGRALES MULTIPLES.}}%
\Folio{L0400}{Volume I\enspace / \enspace XXV}{contents-b}{\PrintNumber{L0400}{380}}%
\noindent Si dans cette dernière expression on écrit $\lambda+s$ au lieu de $s$, et qu’on fasse:
\[
\alpha^2+\lambda=\alpha'^2,\quad a'=\frac{a\alpha}{\alpha'},\quad \beta^2+\lambda=\beta'^2,\quad b'=\frac{b\beta}{\beta'},\quad \gamma^2+\lambda=\gamma'^2,\quad c'=\frac{c\gamma}{\gamma'},
\]

\noindent elle prendra la même forme que dans le cas du point intérieur, comme cela doit être en vertu du théorème des points correspondants, dû à M. \textsc{Ivory}, et qui, comme M. \textsc{Poisson} en a déjà fait la remarque, s’étend à toutes les lois d’attraction en fonction de la distance. Il est sans doute inutile d’ajouter que l’analyse que nous venons de développer, s’applique à toute intégrale dont la forme est semblable à celle de l’intégrale (1), et quel que soit le nombre des variables qu’elle puisse renfermer.

Comme second exemple j’indiquerai l’intégrale:
\[
V=\int x^{a-1}y^{b-1}z^{c-1}\Ddots{3}\,dx\,dy\,dz\Ddots{3},
\]

\noindent qui doit être étendue à toutes les valeurs positives de $x$, $y$, $z$, \Ddots{3} telles qu’on ait:
\[
\left(\frac{x}{\alpha}\right)^p+\left(\frac{y}{\beta}\right)^q+\left(\frac{z}{\gamma}\right)^r+\Dcdots{3}<1,
\]

\noindent les constantes $a$, $b$, $c$, \Ddots{3} $p$, $q$, $r$, \Ddots{3} $\alpha$, $\beta$, $\gamma$, \Ddots{3} étant également positives. Par une analyse toute semblable, on parvient à cette expression très simple, qu’on peut aussi obtenir par d’autres moyens, et qui renferme un grand nombre de résultats relatifs aux volumes, aux centres de gravité, moments d’inertie, etc.:
\[
V=\frac{\alpha^a\beta^b\gamma^c\Ddots{3}}{pqr\Ddots{3}}\,\frac{\varGamma\left(\frac{a}{p}\right)\varGamma\left(\frac{b}{q}\right)\varGamma\left(\frac{c}{r}\right)\Dcdots{3}}{\varGamma\left(1+\frac{a}{p}+\frac{b}{q}+\frac{c}{r}+\Dcdots{3}\right)}.
\]

En terminant, je ferai observer que l’intégrale transformée que l’on obtient au moyen du procédé indiqué, peut, dans beaucoup de cas, devenir indéterminée, à cause des limites infinies. Pour éviter les difficultés et même les inexactitudes que cette circonstance pourrait faire naître, on aura recours à l’artifice ingénieux dont MM. \textsc{Poisson} et \textsc{Cauchy} ont fait usage dans différentes recherches, et qui consiste à remplacer l’intégrale proposée par une autre, dont la première puisse être considérée comme la limite, et qui reste complètement déterminée, lorsqu’on lui applique la méthode dont nous venons de donner quelques exemples.

\DRule%
\par\endgroup%
\Needspace{.49\textheight}\bigskip%
\DMarkPage{L0401}{XXVI. Multiple integrals, German notice}%
\begingroup%
\PrintInfo{\DPage{401}{XXVI}{381}\DHead{}{}}%
\PrintInfo{\DPage{402}{XXVI}{382}\DHead{}{}}%
\Folio{L0401}{Volume I\enspace / \enspace XXVI}{contents-b}{\PrintNumber{L0401}{381}--\PrintNumber{L0402}{382}}%
\begin{center}
{\Large ÜBER EINE NEUE METHODE\\
ZUR BESTIMMUNG VIELFACHER INTEGRALE.}

\smallskip

VON

\smallskip

G. LEJEUNE DIRICHLET.
\end{center}

\DBand{Bericht über die Verhandlungen der Königl. Preuss. Akademie der Wissenschaften.\ \ Jahrg. 1839, S. 18---25.}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{403}{XXVI}{383}\DHead{}{}}%
\Folio{L0403}{Volume I\enspace / \enspace XXVI}{contents-b}{\PrintNumber{L0403}{383}}%
\begin{center}
\textbf{ÜBER EINE NEUE METHODE\\
ZUR BESTIMMUNG VIELFACHER INTEGRALE.}

\smallskip

{\small [Auszug aus einer in der Akademie der Wissenschaften\\
am 14. Februar 1839 gelesenen Abhandlung.]}
\end{center}
\DRule

Bekanntlich gehört die Bestimmung eines vielfachen Integrals oder auch die Zurückführung eines solchen auf ein anderes von einer niedrigeren Ordnung im Allgemeinen zu den schwierigeren Problemen, namentlich wenn die Integrationsgrenzen für die einzelnen Veränderlichen nicht constant sondern gegenseitig von einander abhängig sind, so dass der Umfang der Integrationen durch eine oder mehrere Ungleichheiten ausgedrückt ist, welche mehr als eine Veränderliche enthalten. Bei der Behandlung einiger physikalischen Aufgaben, welche schliesslich auf die Bestimmung einer Classe vielfacher Integrale von einer unbestimmten Ordnung zurückkommen, wurde der Verfasser auf die Methode geführt, welche den Gegenstand der Abhandlung bildet, und die nicht nur die Werthe der Integrale ergiebt, auf die es bei der genannten Untersuchung ankommt, sondern sich auch auf viele andere Integrale von den verschiedenartigsten Formen anwendbar erweist. Mit dieser Fruchtbarkeit vereinigt die Methode einen so hohen Grad von Einfachheit, dass man sich in der That wundern muss, dass dieselbe nicht schon früher auf ähnliche Untersuchungen angewendet worden ist. Das Princip dieser Art der Behandlung vielfacher Integrale, welche zwischen veränderlichen Grenzen zu nehmen sind, beruht auf der bekannten Eigenschaft gewisser bestimmter Integrale, die von den in ihnen enthaltenen Constanten in verschiedenen Intervallen auf verschiedene Weise abhängen, oder mit anderen Worten, welche discontinuirliche Functionen dieser%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{404}{XXVI}{384}\DHead{384}{\footnotesize ÜBER EINE NEUE METHODE ZUR BESTIMMUNG VIELFACHER INTEGRALE.}}%
\Folio{L0404}{Volume I\enspace / \enspace XXVI}{contents-b}{\PrintNumber{L0404}{384}}%
Constanten darstellen. So weiss man z. B., dass der einfache Ausdruck:
\[\frac{2}{\pi}\int_0^\infty\cos g\varphi\,\frac{\sin\varphi}{\varphi}\,d\varphi\]
\noindent der Einheit gleich ist, so lange $g$ zwischen $-1$ und $+1$ liegt, hingegen verschwindet, wenn $g$ ausserhalb dieses Intervalles fällt. Hat man nun ein dreifaches Integral --- und wir nehmen nur deshalb keines von einer höheren Ordnung, weil bei drei Veränderlichen dem Verfahren noch eine geometrische Deutung zukommt, welche den Gang desselben anschaulich auszusprechen erlaubt --- welches über einen bestimmten Raum, z. B. über den von einer ellipsoidischen Fläche begrenzten zu erstrecken ist, so darf man nur bemerken, dass, wenn $\alpha$, $\beta$, $\gamma$ die halben Hauptaxen dieser Fläche bezeichnen, welche der Richtung nach mit den Coordinatenaxen zusammenfallen sollen, der Ausdruck:
\[\left(\frac{x}{\alpha}\right)^2+\left(\frac{y}{\beta}\right)^2+\left(\frac{z}{\gamma}\right)^2\]
\noindent unter oder über der Einheit liegt, je nachdem der Punkt $(x,\ y,\ z)$ innerhalb oder ausserhalb des genannten Raumes liegt, um sogleich zu sehen, dass das bestimmte Integral:
\[\frac{2}{\pi}\int_0^\infty\frac{\sin\varphi}{\varphi}\cos\left(\left(\frac{x}{\alpha}\right)^2+\left(\frac{y}{\beta}\right)^2+\left(\frac{z}{\gamma}\right)^2\right)\varphi\,d\varphi\]
\noindent innerhalb des Ellipsoids die Einheit zum Werthe hat, ausserhalb aber verschwindet. Multiplicirt man also den gegebenen Differentialausdruck $Pdx\,dy\,dz$, wo $P$ irgend eine Function von $x$, $y$, $z$ bezeichnet, mit vorstehendem Integral, so hat man nun bei der Integration auf die ursprünglichen Grenzen keine Rücksicht mehr zu nehmen, d. h. man kann die Integrationen nach den Veränderlichen $x$, $y$, $z$ zwischen den constanten Grenzen $-\infty$ und $\infty$ ausführen, indem offenbar durch den hinzugekommenen discontinuirlichen Factor die Elemente, auf welche sich die Integration nicht erstrecken soll, von selbst herausfallen. Man kann das eben angegebene Verfahren mit zwei Worten so charakterisiren, dass jedes über einen bestimmten Theil des Raumes, oder wenn man will, über eine nach allen Seiten hin begrenzte Masse auszudehnende Integral sogleich in ein anderes verwandelt werden kann, welches sich über den ganzen unendlichen Raum erstreckt und mithin in den meisten Fällen viel leichter zu behandeln sein wird, und zwar dadurch, dass man die Dichtigkeit ausserhalb des%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{405}{XXVI}{385}\DHead{385}{\footnotesize ÜBER EINE NEUE METHODE ZUR BESTIMMUNG VIELFACHER INTEGRALE.}\DSig{G. Lejeune Dirichlet’s Werke.}{49}}%
\Folio{L0405}{Volume I\enspace / \enspace XXVI}{contents-b}{\PrintNumber{L0405}{385}}%
gegebenen Umfanges der Null gleich werden lässt, welcher Voraussetzung immer leicht durch einen discontinuirlichen Factor genügt werden kann. Es ist überraschend, in welchem Grade durch diese Transformation, von welcher man auf den ersten Blick sich wenig Erfolg zu versprechen versucht ist, die schwierigsten Integrationen vereinfacht werden, und wie durch dieselbe Probleme, die auf anderem Wege sehr verborgene Kunstgriffe oder einen grossen Aufwand von Rechnung erfordern, ohne Schwierigkeit und mit alleiniger Hülfe einiger längst bekannter bestimmter Integrale gelöst werden können.

Von den in der Abhandlung gegebenen Anwendungen dieser Methode können hier nur einige der einfacheren kurz angedeutet werden. Als erstes Beispiel wählen wir die Attraction der Ellipsoide, welches Problem die Mathematiker so vielfach und mehr als irgend ein anderes der Integralrechnung beschäftigt hat.

Bekanntlich hat man bei diesem Probleme immer den Fall eines äusseren Punktes auf den des inneren, welcher weniger Schwierigkeiten darbietet, zurückgeführt, oder, wenn beide unabhängig von einander gelöst worden sind, so sind für jeden ganz verschiedene Mittel in Anwendung gekommen.

Durch das obige Verfahren werden beide Fälle einer ganz gleichförmigen und unabhängigen Behandlung fähig. Man hat erst dann einen Unterschied zwischen beiden zu machen, wenn man das Resultat der Untersuchung in seiner letzten und einfachsten Form aussprechen will. Ausserdem ist das Verfahren nicht auf die Voraussetzung beschränkt, dass die Attraction dem Quadrat der Entfernung umgekehrt proportional ist, sondern bleibt auch für jede andere ganze oder gebrochene Potenz der Entfernung anwendbar. Ebenso wenig braucht die Dichtigkeit der anziehenden Masse constant vorausgesetzt zu werden, sondern kann durch irgend eine rationale ganze Function der drei Coordinaten $x$, $y$, $z$ ausgedrückt sein. Der Einfachheit wegen soll jedoch hier die Dichtigkeit als constant und der Einheit gleich angenommen werden.

Es seien $\alpha$, $\beta$, $\gamma$ die halben Axen des Ellipsoides, $a$, $b$, $c$ die Coordinaten des angezogenen Punktes, $x$, $y$, $z$ die irgend eines Punktes der anziehenden Masse. Es sei ferner:
\[\varrho^2=(x-a)^2+(y-b)^2+(z-c)^2\]
\noindent und $\frac{1}{\varrho^p}$ das Attractionsgesetz, wo $p$ zwischen 2 und 3 liegend angenommen wird, weil ausserhalb dieser Grenzen das Verfahren einige unbedeutende%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{406}{XXVI}{386}\DHead{386}{\footnotesize ÜBER EINE NEUE METHODE ZUR BESTIMMUNG VIELFACHER INTEGRALE.}}%
\Folio{L0406}{Volume I\enspace / \enspace XXVI}{contents-b}{\PrintNumber{L0406}{386}}%
Modificationen erfordert. Nun ist bekanntlich die der Axe der $x$ parallele Componente $A$ der Attraction gleich dem nach $a$ genommenen Differentialquotienten des über das ganze Ellipsoid zu erstreckenden Integrals:
\[-\frac{1}{p-1}\int\frac{dx\,dy\,dz}{\varrho^{p-1}},\]
\noindent und nach dem oben Gesagten verwandelt sich dieses Integral in:
\[-\frac{2}{\pi(p-1)}\int_0^\infty\frac{\sin\varphi}{\varphi}\,d\varphi\int\cos\left(\left(\frac{x}{\alpha}\right)^2+\left(\frac{y}{\beta}\right)^2+\left(\frac{z}{\gamma}\right)^2\right)\varphi\,\frac{dx\,dy\,dz}{\varrho^{p-1}},\]
\noindent wo jetzt die Integrationen nach $x$, $y$, $z$ von $-\infty$ bis $\infty$ ausgedehnt werden können. Die Rechnung wird sehr vereinfacht, wenn man statt dieses Integrals das folgende betrachtet, dessen reeller Theil mit dem zu findenden zusammenfällt:
\[-\frac{2}{\pi(p-1)}\int_0^\infty\frac{\sin\varphi}{\varphi}\,d\varphi\int e^{\left(\left(\frac{x}{\alpha}\right)^2+\left(\frac{y}{\beta}\right)^2+\left(\frac{z}{\gamma}\right)^2\right)\varphi\sqrt{-1}}\,\frac{dx\,dy\,dz}{\varrho^{p-1}},\]
\noindent Die Integrationen nach $x$, $y$, $z$ lassen sich in dieser Form nicht bewerkstelligen; sie werden aber leicht ausführbar, wenn man den Factor $\frac{1}{\varrho^{p-1}}$ mit Hülfe eines bestimmten Integrals so ausdrückt, dass die in $\varrho$ enthaltenen Coordinaten $x$, $y$, $z$, wie in dem andern Factor, nur im Exponenten vorkommen. Man kann sich zu diesem Zwecke der bekannten \textsc{Euler}’schen Formel bedienen:
\begin{equation*}\tag*{(1)}
\int_0^\infty e^{q\psi\sqrt{-1}}\,\psi^{r-1}d\psi=\frac{\varGamma(r)}{(\pm q)^r}\,e^{\pm\frac{1}{2}r\pi\sqrt{-1}},
\end{equation*}
\noindent in welcher $r$ positiv und $<1$ sein muss, und die oberen oder die unteren Zeichen gelten, je nachdem $q$ positiv oder negativ ist. Vermöge dieser Formel ist also:
\[\frac{1}{\varrho^{p-1}}=\frac{1}{(\varrho^2)^{\frac{1}{2}(p-1)}}=\frac{e^{-\frac{1}{4}(p-1)\pi\sqrt{-1}}}{\varGamma(\tfrac{1}{2}(p-1))}\int_0^\infty e^{\varrho^2\psi\sqrt{-1}}\,\psi^{\frac{1}{2}(p-3)}\,d\psi.\]
\noindent Substituirt man diesen Ausdruck, setzt für $\varrho^2$ seinen Werth und berücksichtigt, dass:
\[\tfrac{1}{2}(p-1)\varGamma(\tfrac{1}{2}(p-1))=\varGamma(\tfrac{1}{2}(p+1))\]
\noindent ist, so erhält man:
\[-\frac{1}{\pi\varGamma(\tfrac{1}{2}(p+1))}\,e^{\frac{1}{4}(1-p)\pi\sqrt{-1}}\int_0^\infty\!\!\int_0^\infty\frac{\sin\varphi}{\varphi}\,\psi^{\frac{1}{2}(p-3)}\,e^{(a^2+b^2+c^2)\psi\sqrt{-1}}\,Ud\varphi\,d\psi,\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{407}{XXVI}{387}\DHead{387}{\footnotesize ÜBER EINE NEUE METHODE ZUR BESTIMMUNG VIELFACHER INTEGRALE.}\DSig{}{49\textsuperscript{*}}}%
\Folio{L0407}{Volume I\enspace / \enspace XXVI}{contents-b}{\PrintNumber{L0407}{387}}%
wo mit $U$ zur Abkürzung das Product von drei nach $x$, $y$, $z$ resp. genommenen einfachen Integralen bezeichnet ist, von denen das erste:
\[\int\limits_{-\infty}^{\infty}e^{\left(\left(\psi+\frac{\varphi}{\alpha^2}\right)x^2-2a\psi x\right)\sqrt{-1}}dx\]
nach einer bekannten Formel, welche leicht aus (1) folgt, den Werth hat:
\[\sqrt{\frac{\pi}{2}}\,\frac{1+\sqrt{-1}}{\sqrt{\psi+\frac{\varphi}{\alpha^2}}}\,e^{-\frac{a^2\alpha^2\psi^2\sqrt{-1}}{\alpha^2\psi+\varphi}}.\]
Substituirt man diesen Ausdruck und die beiden anderen von gleicher Form und berücksichtigt, dass:
\[\left(\frac{1+\sqrt{-1}}{\sqrt{2}}\right)^3=\sqrt{-1}\,e^{\frac{1}{4}\pi\sqrt{-1}}\]
ist, so kommt:
\begingroup\small
\[-\frac{\sqrt{\pi}\sqrt{-1}}{\varGamma(\tfrac{1}{2}(p+1))}\,e^{\frac{1}{4}(2-p)\pi\sqrt{-1}}\int\limits_0^\infty\!\int\limits_0^\infty\frac{\psi^{\frac{1}{2}(p-3)}\sin\varphi}{\varphi\sqrt{\left(\psi+\frac{\varphi}{\alpha^2}\right)\left(\psi+\frac{\varphi}{\beta^2}\right)\left(\psi+\frac{\varphi}{\gamma^2}\right)}}\,e^{\varphi\psi\left(\frac{a^2}{\varphi+\alpha^2\psi}+\frac{b^2}{\varphi+\beta^2\psi}+\frac{c^2}{\varphi+\gamma^2\psi}\right)\sqrt{-1}}d\varphi\,d\psi.\]
\endgroup
Da die Ausdrücke im Exponenten und unter dem Wurzelzeichen homogene Functionen von $\varphi$, $\psi$ sind, so sieht man sogleich, dass sich das Integral vereinfachen wird, wenn man statt einer der Variabeln $\varphi$, $\psi$, etwa statt $\psi$, ihr Verhältniss zu der andern $\varphi$ einführt. Man setze also:
\[\psi=\frac{\varphi}{s},\]
wo $s$ die neue Veränderliche bezeichnet; dann werden die Grenzen für diese $\infty$ und $0$, und man kann dafür auch $0$ und $\infty$ nehmen, wenn man dem ganzen Ausdruck das Minus-Zeichen vorsetzt. Man erhält so, wenn man zur Abkürzung:
\begin{equation*}\tag*{(2)}
S=\frac{a^2}{\alpha^2+s}+\frac{b^2}{\beta^2+s}+\frac{c^2}{\gamma^2+s}
\end{equation*}
setzt:
\[-\frac{\sqrt{\pi}\sqrt{-1}}{\varGamma(\tfrac{1}{2}(p+1))}\,e^{\frac{1}{4}(2-p)\pi\sqrt{-1}}\int\limits_0^\infty\!\int\limits_0^\infty\frac{\varphi^{\frac{1}{2}p-3}s^{1-\frac{1}{2}p}\sin\varphi}{\sqrt{\left(1+\frac{s}{\alpha^2}\right)\left(1+\frac{s}{\beta^2}\right)\left(1+\frac{s}{\gamma^2}\right)}}\,e^{\varphi S\sqrt{-1}}d\varphi\,ds.\]
Die Differentiation nach $a$ ergiebt den Ausdruck:
\[\frac{2a}{\alpha^2}\,\frac{\sqrt{\pi}}{\sqrt{\tfrac{1}{2}(p+1)}}\,e^{\frac{1}{4}(2-p)\pi\sqrt{-1}}\int\limits_0^\infty\frac{s^{1-\frac{1}{2}p}}{\sqrt{\left(1+\frac{s}{\alpha^2}\right)^3\left(1+\frac{s}{\beta^2}\right)\left(1+\frac{s}{\gamma^2}\right)}}\,ds\int\limits_0^\infty\varphi^{\frac{1}{2}p-2}\,e^{\varphi S\sqrt{-1}}\sin\varphi\,d\varphi,\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{408}{XXVI}{388}\DHead{388}{\footnotesize ÜBER EINE NEUE METHODE ZUR BESTIMMUNG VIELFACHER INTEGRALE.}}%
\Folio{L0408}{Volume I\enspace / \enspace XXVI}{contents-b}{\PrintNumber{L0408}{388}}%
\noindent dessen reeller Theil nach Obigem die gesuchte Componente $A$ darstellt. Um diesen reellen Theil zu erhalten, hat man nur den von:
\[e^{\frac{1}{4}(2-p)\pi\sqrt{-1}}\int\limits_0^\infty\varphi^{\frac{1}{2}p-2}\,e^{\varphi S\sqrt{-1}}\sin\varphi\,d\varphi\]
zu suchen, welchen man sogleich findet, wenn man $\sin\varphi$ durch Exponentialgrössen ausdrückt, und dann mit (1) vergleicht. Man gelangt so zu dem Resultat, dass der reelle Theil dieses Ausdrucks Null oder:
\[\tfrac{1}{2}\varGamma(\tfrac{1}{2}p-1)\sin(\tfrac{1}{2}p-1)\pi\pdot(1-S)^{1-\frac{1}{2}p}=\frac{\pi}{2\varGamma(2-\frac{1}{2}p)}(1-S)^{1-\frac{1}{2}p}\]
ist, je nachdem $S>1$ oder $S<1$ ist.

Um nun das Endresultat hinzuschreiben, hat man zu unterscheiden, ob der angezogene Punkt $(a,b,c)$ ein innerer oder äusserer ist.

I. Für einen inneren Punkt ist:
\[\frac{a^2}{\alpha^2}+\frac{b^2}{\beta^2}+\frac{c^2}{\gamma^2}<1,\]
also auch:
\[S=\frac{a^2}{\alpha^2+s}+\frac{b^2}{\beta^2+s}+\frac{c^2}{\gamma^2+s}<1,\]
da $s$ positiv ist. Man erhält mithin:
\[A=\frac{a}{\alpha^2}\,\frac{\pi^{\frac{3}{2}}}{\varGamma(\tfrac{1}{2}(p+1))\varGamma(2-\tfrac{1}{2}p)}\int\limits_0^\infty\frac{s^{1-\frac{1}{2}p}}{\sqrt{\left(1+\frac{s}{\alpha^2}\right)^3\left(1+\frac{s}{\beta^2}\right)\left(1+\frac{s}{\gamma^2}\right)}}(1-S)^{1-\frac{1}{2}p}ds.\]

II. Ist der Punkt ein äusserer, so hat man:
\[\frac{a^2}{\alpha^2}+\frac{b^2}{\beta^2}+\frac{c^2}{\gamma^2}>1.\]
Der Ausdruck $S$ ist also $>1$ für $s=0$. Da derselbe offenbar um so kleiner ist, je grösser $s$ ist, und für $s=\infty$ verschwindet, so giebt es einen und nur einen positiven Werth $\sigma$ von $s$, für welchen $S=1$ ist. So lange $s<\sigma$ ist, wird offenbar $S>1$; ist hingegen $s>\sigma$, so wird $S<1$. Folglich hat man das Integral nach $s$ nur von:
\[s=\sigma\quad\text{bis}\quad s=\infty\]
zu nehmen, und man erhält:
\[A=\frac{a}{\alpha^2}\,\frac{\pi^{\frac{3}{2}}}{\varGamma(\tfrac{1}{2}(p+1))\varGamma(2-\tfrac{1}{2}p)}\int\limits_\sigma^\infty\frac{s^{1-\frac{1}{2}p}}{\sqrt{\left(1+\frac{s}{\alpha^2}\right)^3\left(1+\frac{s}{\beta^2}\right)\left(1+\frac{s}{\gamma^2}\right)}}(1-S)^{1-\frac{1}{2}p}ds.\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{409}{XXVI}{389}\DHead{389}{\footnotesize ÜBER EINE NEUE METHODE ZUR BESTIMMUNG VIELFACHER INTEGRALE.}}%
\Folio{L0409}{Volume I\enspace / \enspace XXVI}{contents-b}{\PrintNumber{L0409}{389}}%
\noindent Für $p=2$ fallen diese Resultate mit den bekannten für das \textsc{Newton}’sche Gesetz geltenden zusammen.

Ein anderes Beispiel der Anwendung unserer Methode bietet das Integral dar:
\[\int x^{a-1}y^{b-1}z^{c-1}\Ddots{3}dx\,dy\,dz\Ddots{3},\]
welches über alle den Bedingungen:
\[x>0,\quad y>0,\quad z>0,\quad\Ddots{3},\quad\left(\frac{x}{\alpha}\right)^p+\left(\frac{y}{\beta}\right)^q+\left(\frac{z}{\gamma}\right)^r+\Dcdots{3}<1,\]
genügenden Elemente auszudehnen ist, und wo $a$, $b$, $c$, \Ddots{3}, $\alpha$, $\beta$, $\gamma$, \Ddots{3}, $p$, $q$, $r$, \Ddots{3} positive Constanten bezeichnen. Durch eine ähnliche, jedoch weit einfachere Rechnung findet man für dieses Integral den Ausdruck:
\[\frac{\alpha^a\beta^b\gamma^c\Ddots{3}}{pqr\Ddots{3}}\,\frac{\varGamma\left(\frac{a}{p}\right)\varGamma\left(\frac{b}{q}\right)\varGamma\left(\frac{c}{r}\right)\Ddots{3}}{\varGamma\left(1+\frac{a}{p}+\frac{b}{q}+\frac{c}{r}+\Dcdots{3}\right)}.\]
Es ist einleuchtend, dass durch dieses Resultat die Bestimmung des körperlichen Inhaltes, des Schwerpunktes und des Trägheitsmomentes einer grossen Anzahl von Körpern auf einfache Quadraturen zurückgeführt ist.

Schliesslich ist noch zu bemerken, dass man dem oben beschriebenen Verfahren durch gewisse Modificationen eine grössere Ausdehnung geben oder die Anwendung desselben erleichtern kann. Eine dieser Modificationen, welche sich sehr leicht darbietet, und sich auf den Fall bezieht, wo der zu integrirende Ausdruck in Factoren zerfällt, besteht darin, einen derselben in den discontinuirlichen Factor hineinzuziehen.

Will man z. B. den Werth des Integrals:
\[\int\frac{dx\,dy\,dz\Ddots{3}}{S^pT^q}\]
bestimmen, in welchem:
\[S=1+\left(\frac{x}{a}\right)^2+\left(\frac{y}{b}\right)^2+\Dcdots{3},\quad T=1-\left(\frac{x}{\alpha}\right)^2-\left(\frac{y}{\beta}\right)^2-\Dcdots{3}\]
und die Integration über alle Elemente zu erstrecken ist, für welche $T$ positiv%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{410}{XXVI}{390}\DHead{390}{\footnotesize ÜBER EINE NEUE METHODE ZUR BESTIMMUNG VIELFACHER INTEGRALE.}}%
\Folio{L0410}{Volume I\enspace / \enspace XXVI}{contents-b}{\PrintNumber{L0410}{390}}%
ist, so kann man leicht mit Hülfe der Gleichung (1) den Factor:
\[\frac{1}{T^q}\]
durch ein bestimmtes Integral ausdrücken, welches für ein negatives $T$ verschwindet, so dass also hierdurch schon der Bedingung hinsichtlich der Begrenzung des Integrals genügt wird. Man findet so, dass das Integral (durch welches für den speciellen Fall zweier Variabeln $x$ und $y$ und der Werthe:
\[p=-\tfrac{1}{2},\quad q=\tfrac{1}{2}\]
die Oberfläche des Ellipsoids bestimmt wird) \textls{immer} auf Quadraturen zurückführbar ist.

\DRule%
\par\endgroup%
\Needspace{.49\textheight}\bigskip%
\DMarkPage{L0411}{XXVII. Multiple integrals, Academy memoir}%
\begingroup%
\PrintInfo{\DPage{411}{XXVII}{391}\DHead{}{}}%
\PrintInfo{\DPage{412}{XXVII}{392}\DHead{}{}}%
\Folio{L0411}{Volume I\enspace / \enspace XXVII}{contents-b}{\PrintNumber{L0411}{391}--\PrintNumber{L0412}{392}}%
\begin{center}
{\Large ÜBER EINE NEUE METHODE\\
ZUR BESTIMMUNG VIELFACHER INTEGRALE.\par}

\smallskip
{\footnotesize VON\par}

\smallskip
{\large G. LEJEUNE DIRICHLET.\par}
\end{center}

\smallskip
\DBand{Abhandlungen der Königlich Preussischen Akademie der Wissenschaften von 1839, S. 61---79.}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{413}{XXVII}{393}\DHead{}{}\DSig{G. Lejeune Dirichlet’s Werke.}{50}}%
\Folio{L0413}{Volume I\enspace / \enspace XXVII}{contents-b}{\PrintNumber{L0413}{393}}%
\begin{center}
{\Large ÜBER EINE NEUE METHODE\\
ZUR BESTIMMUNG VIELFACHER INTEGRALE.\par}
\smallskip
{\small [Vorgelesen in der Akademie der Wissenschaften am 14. Februar 1839.]\par}
\end{center}
\DRule

Bekanntlich gehört die Bestimmung eines vielfachen Integrals oder auch die Zurückführung eines solchen auf ein anderes von einer niedrigeren Ordnung im Allgemeinen zu den schwierigeren Problemen, namentlich wenn die Integrationsgrenzen für die einzelnen Veränderlichen nicht constant, sondern gegenseitig von einander abhängig sind, so dass der Umfang der Integrationen durch eine oder mehrere Ungleichheiten ausgedrückt ist, welche gleichzeitig mehrere der Veränderlichen enthalten. Bei der Behandlung einiger Aufgaben, welche schliesslich auf die Bestimmung einer Classe vielfacher Integrale von einer unbestimmten Ordnung zurückkommen, bin ich auf die Methode geführt worden, welche den Gegenstand dieser Abhandlung bildet, und die nicht nur die Werthe der Integrale ergiebt, auf welche es bei der genannten Untersuchung ankommt, sondern sich auch auf viele andere Integrale von den verschiedensten Formen anwendbar zeigt. Mit dieser Fruchtbarkeit verbindet die Methode einen so hohen Grad von Einfachheit, dass man sich in der That wundern muss, dass dieselbe nicht schon früher auf ähnliche Untersuchungen angewandt worden ist. Das Princip dieser Art der Behandlung vielfacher Integrale, bei welchen die einzelnen Integrationen nicht zwischen constanten Grenzen auszuführen sind, beruht auf der Möglichkeit discontinuirliche Functionen durch bestimmte Integrale auszudrücken. So weiss man zum Beispiel, dass der Ausdruck:
\[
\frac{2}{\pi}\int_0^{\infty}\frac{\sin\varphi}{\varphi}\cos g\varphi\,d\varphi
\]
der Einheit gleich ist, so lange die Constante $g$, abgesehen von ihrem Zeichen, unter der Einheit liegt, hingegen verschwindet, wenn die Constante die Einheit übersteigt. Hat man nun ein dreifaches Integral --- und wir nehmen nur deshalb%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{414}{XXVII}{394}\DHead{394}{\footnotesize ÜBER EINE NEUE METHODE ZUR BESTIMMUNG VIELFACHER INTEGRALE.}}%
\Folio{L0414}{Volume I\enspace / \enspace XXVII}{contents-b}{\PrintNumber{L0414}{394}}%
nicht eines von beliebiger Ordnung, weil bei drei Variabeln dem Verfahren noch eine geometrische Deutung zukommt, welche das Wesen derselben anschaulich auszusprechen erlaubt --- und soll dieses Integral über einen bestimmten Raum, z. B. über den von einem Ellipsoide begrenzten erstreckt werden, so darf man nur bemerken, dass, wenn $\alpha$, $\beta$, $\gamma$ die halben Hauptaxen der Grenzfläche bezeichnen und der Richtung nach mit den Coordinatenaxen zusammenfallen, der Ausdruck:
\[
\left(\frac{x}{\alpha}\right)^2+\left(\frac{y}{\beta}\right)^2+\left(\frac{z}{\gamma}\right)^2
\]
unter oder über der Einheit liegt, je nachdem der Punkt $(x, y, z)$ im inneren oder im äusseren Raume sich befindet, um sogleich zu sehen, dass das Integral:
\[
\frac{2}{\pi}\int_0^{\infty}\frac{\sin\varphi}{\varphi}\cos\left[\left(\frac{x}{\alpha}\right)^2+\left(\frac{y}{\beta}\right)^2+\left(\frac{z}{\gamma}\right)^2\right]\varphi\,d\varphi
\]
im Inneren die Einheit zum Werthe hat ausserhalb aber verschwindet. Multiplicirt man also den gegebenen Differentialausdruck:
\[
P\,dx\,dy\,dz,
\]
wo $P$ irgend eine Function von $x$, $y$, $z$ bezeichnet, mit vorstehendem Integral, so hat man bei der Integration auf die ursprünglichen Grenzen keine Rücksicht mehr zu nehmen, d. h. man kann die Integrationen in Bezug auf $x$, $y$, $z$ zwischen den Grenzen $-\infty$ und $\infty$ ausführen, indem offenbar durch den hinzugetretenen discontinuirlichen Factor die Elemente, auf welche sich die Integration nicht erstrecken soll, von selbst heraus fallen. Um das eben beschriebene Verfahren mit zwei Worten zu charakterisiren, kann man sagen, dass jedes über einen bestimmten Theil des unendlichen Raumes oder, wenn man will, über eine nach allen Seiten hin begrenzte Masse auszudehnende Integral sogleich in ein anderes verwandelt werden kann, welches sich über den ganzen unendlichen Raum erstreckt und mithin in den meisten Fällen leichter zu behandeln sein wird, und zwar dadurch, dass man die Dichtigkeit im äusseren Raume verschwinden lässt, welcher Forderung immer leicht durch einen discontinuirlichen Factor genügt werden kann. Es ist überraschend, in welchem Grade durch diese Umformung, von der man auf den ersten Blick sich wenig Erfolg zu versprechen versucht ist, die schwierigsten Integrationen vereinfacht werden, und wie durch dieselbe Probleme, die auf anderen Wegen verborgene Kunstgriffe oder einen grossen Aufwand von Rechnung erfordern, ohne Schwierigkeit%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{415}{XXVII}{395}\DHead{395}{\footnotesize ÜBER EINE NEUE METHODE ZUR BESTIMMUNG VIELFACHER INTEGRALE.}\DSig{}{50\textsuperscript{*}}}%
\Folio{L0415}{Volume I\enspace / \enspace XXVII}{contents-b}{\PrintNumber{L0415}{395}}%
und mit alleiniger Hülfe einiger bestimmter Integrale gelöst werden können, welche wegen ihrer Wichtigkeit und ihres häufigen Vorkommens längst in die Elementarwerke übergegangen sind.

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 1.
\end{center}

Ehe wir dazu übergehen, die in der Einleitung beschriebene Methode zur Bestimmung oder Reduction vielfacher Integrale auf Beispiele anzuwenden, wird es zweckmässig sein, einige allgemeine Bemerkungen über gewisse Schwierigkeiten vorauszuschicken, welche diese Anwendung zuweilen darbieten kann. Ist:
\[
\int P\,dx\,dy\Ddots{3}
\]
ein vielfaches Integral, in welchem $P$ eine beliebige Function der Variabeln $x$, $y$, \Ddots{3} darstellt und dessen Umfang wir uns durch Ungleichheitsbedingungen zwischen diesen oder auf irgend eine andere Weise bestimmt denken, so können zwei wesentlich verschiedene Fälle eintreten, welche denen ganz ähnlich sind, die bei unendlichen Reihen statt finden. Setzt man nämlich an die Stelle der Function ihren numerischen oder absoluten Werth, so wird das so modificirte, in demselben Umfange genommen gedachte Integral entweder einen endlichen Werth erhalten oder unendlich gross werden. Im ersteren Falle hat das ursprüngliche Integral einen völlig bestimmten endlichen Werth, welcher von der Ordnung, worin die Integrationen ausgeführt werden, ganz unabhängig ist und auch derselbe bleibt, wenn man statt der Veränderlichen $x$, $y$, \Ddots{3} irgend welche neue einführt\DMark{*)}\PrintNote{L0415-1}{395}{\DMark{*)}\, Es ist hier nur von der Einführung neuer Variabeln im gewöhnlichen Sinne des Wortes die Rede, bei welcher Operation an die Stelle der ursprünglichen Variabeln $x$, $y$, \Ddots{3} andere $p$, $q$, \Ddots{3} in gleicher Anzahl treten, welche bestimmte Functionen der ersteren sind. Zerlegt man hingegen jedes Element des gegebenen Integrals durch Einführung neuer Integrale in unendlich viele neue Elemente, so kann das so entstehende Integral einer höheren Ordnung natürlich unbestimmt werden, obgleich das ursprüngliche einen völlig bestimmten endlichen Werth hatte. Es kommt dabei lediglich darauf an, ob die in das gegebene Integral eingeführten neuen Integrale völlig bestimmte sind oder nicht.}. Ganz anders verhält sich die Sache im zweiten der eben erwähnten Fälle; das Integral ist dann wesentlich unbestimmt oder unendlich. Nimmt dasselbe bei einer gewissen Aufeinanderfolge der einzelnen Integrationen einen bestimmten endlichen Werth an, so kann bei veränderter Ordnung derselben oder nach Einführung neuer Variabeln ein solcher zu existiren aufhören, oder, wenn dies auch nicht der Fall sein sollte, so kann dieser Werth von demjenigen verschieden sein, welcher der Art, wie die Integrationen zuerst%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{416}{XXVII}{396}\DHead{396}{\footnotesize ÜBER EINE NEUE METHODE ZUR BESTIMMUNG VIELFACHER INTEGRALE.}}%
\Folio{L0416}{Volume I\enspace / \enspace XXVII}{contents-b}{\PrintNumber{L0416}{396}}%
ausgeführt wurden, entsprach. Es folgt daraus, dass, wenn ein Integral der zweiten Art, bei einer bestimmten Ordnung der Integrationen, Gegenstand der Untersuchung ist, man keine der oben genannten Veränderungen damit vornehmen kann, ohne sich vorher überzeugt zu haben, dass diese keinen Einfluss auf das Resultat ausübt. Gewöhnlich wird man diesen Zweck dadurch erreichen, dass man statt der Function $P$ eine andere allgemeinere $P_\varepsilon$ einführt, welche eine neue Constante $\varepsilon$ enthält und für $\varepsilon=0$ in $P$ übergeht. Ist alsdann das Integral $\int P_\varepsilon\,dx\,dy\Ddots{3}$ zwischen denselben Grenzen und, so lange als $\varepsilon$ von Null verschieden ist, ein völlig bestimmtes, und lässt sich zugleich nachweisen, dass der Unterschied zwischen den Integralen:
\[
\int P\,dx\,dy\Ddots{3},\qquad\int P_\varepsilon\,dx\,dy\Ddots{3}
\]
vor und nach der beabsichtigten Veränderung für ein unendlich kleines $\varepsilon$ selbst unendlich klein wird, so kann man daraus schliessen, dass auch das Integral $\int P\,dx\,dy\Ddots{3}$ von dieser Veränderung nicht afficirt wird. Es ist dieses Verfahren demjenigen ganz analog, welches mehrere Mathematiker und namentlich \textsc{Poisson} und \textsc{Cauchy} schon angewandt haben, um ähnlichen Unbestimmtheiten vorzubeugen. Über die Wahl der Function $P_\varepsilon$ lassen sich keine allgemeinen Vorschriften geben. In bestimmten Fällen wird man jedoch in dieser Beziehung nur höchst selten auf erhebliche Schwierigkeiten stossen; vielmehr wird man bei einiger Übung leicht dahin gelangen, ohne das im Vorhergehenden angedeutete Verfahren wirklich anzuwenden, aus der blossen Ansicht der gegebenen Function $P$ zu erkennen, ob das zu behandelnde Integral die beabsichtigte Umformung zulässt oder nicht.

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 2.
\end{center}

Als erstes Beispiel der Anwendung der oben beschriebenen Methode wählen wir das Integral:
\begin{equation*}\tag*{(1)}
\int\!\int\Ddots{3}e^{-k(x+y+\Dcdots{3})}x^{a-1}dx\pdot y^{b-1}dy\Ddots{3},
\end{equation*}
in welchem $k$, $a$, $b$, \Ddots{3} positive Constanten bezeichnen, und welches über alle positiven Werthe der Veränderlichen ausgedehnt werden soll, die der Bedingung:
\begin{equation*}\tag*{(2)}
\sigma=x+y+\Dcdots{3}<1
\end{equation*}
genügen. Es wird, wie immer in ähnlichen Fällen, vorausgesetzt, dass die%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{417}{XXVII}{397}\DHead{397}{\footnotesize ÜBER EINE NEUE METHODE ZUR BESTIMMUNG VIELFACHER INTEGRALE.}}%
\Folio{L0417}{Volume I\enspace / \enspace XXVII}{contents-b}{\PrintNumber{L0417}{397}}%
Incremente $dx$, $dy$, \Ddots{3} positiv sein sollen. Multiplicirt man das Element dieses vielfachen Integrals mit:
\[\frac{2}{\pi}\int_0^\infty\frac{\sin\varphi}{\varphi}\cos\sigma\varphi\,d\varphi,\]
so wird man nach der oben bemerkten Eigenschaft dieses Ausdrucks die Integrationen nach den einzelnen Variabeln $x$, $y$, \Ddots{3} zwischen den Grenzen 0 und $\infty$ ausführen dürfen. Man erhält so:
\begin{equation*}\tag*{(3)}
\frac{2}{\pi}\int\!\int\!\int\Ddots{3}e^{-k\sigma}x^{a-1}dx\pdot y^{b-1}dy\Ddots{3}\frac{\sin\varphi}{\varphi}\cos\sigma\varphi\,d\varphi.
\end{equation*}

Dieses neue Integral ist kein völlig bestimmtes, und es bedarf einer Untersuchung, ob dasselbe seinen Werth nicht ändert, wenn wir, statt erst nach $\varphi$ und dann nach $x$, $y$, \Ddots{3} zu integriren, wie es eigentlich geschehen sollte, was uns aber zu dem Integral (1) zurückführen würde, die Integrationen nach $x$, $y$, \Ddots{3} der nach $\varphi$ vorangehen lassen. Um sich in diesem Falle zu überzeugen, dass die so veränderte Ordnung der Operationen keinen Einfluss auf das Resultat ausübt, darf man nur unter den Zeichen mit $e^{-\varepsilon\varphi}$ multipliciren. So lange die positive Constante $\varepsilon$ von Null verschieden ist, bleibt das so modificirte Integral völlig bestimmt, und man sieht sogleich, dass der Werth desselben für ein unendlich klein werdendes $\varepsilon$ das Integral (3) zur Grenze hat, man mag in diesem mit der Integration nach $\varphi$ oder mit denen nach $x$, $y$, \Ddots{3} beginnen. Wir dürfen daher in dem Integral (3) zuerst nach $x$, $y$, \Ddots{3} integriren. Wir sehen so, und wenn wir zugleich statt $\cos\sigma\varphi$ die imaginäre Exponentialgrösse $e^{-\sigma\varphi i}$, wo $i$ wie gewöhnlich $\sqrt{-1}$ bedeutet, einführen, dass das Integral (3) mit dem reellen Theile des folgenden zusammenfällt:
\[\frac{2}{\pi}\int_0^\infty\frac{\sin\varphi}{\varphi}\,Q\,d\varphi,\]
wo $Q$ zur Abkürzung ein Product von einfachen, nach $x$, $y$, \Ddots{3} zu nehmenden Integralen bezeichnet, von welchen das auf $x$ sich beziehende die Form hat:
\[\int_0^\infty e^{-(k+\varphi i)x}x^{a-1}dx,\]
und nach einer bekannten, zuerst von \textsc{Euler} durch Induction gefundenen Formel dem Ausdruck:
\[\frac{\varGamma(a)}{(k+\varphi i)^a}\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{418}{XXVII}{398}\DHead{398}{\footnotesize ÜBER EINE NEUE METHODE ZUR BESTIMMUNG VIELFACHER INTEGRALE.}}%
\Folio{L0418}{Volume I\enspace / \enspace XXVII}{contents-b}{\PrintNumber{L0418}{398}}%
\noindent gleich ist, in welchem die im Allgemeinen vieldeutige Potenz, wie ebenfalls bekannt ist, durch die Gleichung:
\[(k+\varphi i)^a=(k^2+\varphi^2)^{\frac{1}{2}a}e^{ia\,\mathrm{arc\,tg}\frac{\varphi}{k}}\]
zu bestimmen ist, worin $\mathrm{arctg}$ innerhalb des Intervalls zwischen $-\frac{1}{2}\pi$ und $\frac{1}{2}\pi$ genommen werden muss.

Durch Substitution dieses Werthes und der Werthe von ähnlicher Form für die übrigen Integrale erhalten wir:
\[\frac{2}{\pi}\varGamma(a)\varGamma(b)\Ddots{3}\int_0^\infty\frac{\sin\varphi}{\varphi}\,\frac{1}{(k+\varphi i)^{a+b+\Dcdots{3}}}\,d\varphi,\]
so dass also das vorgelegte vielfache Integral (1) auf den reellen Theil dieses einfachen zurückgeführt ist. Man kann diesem letzteren eine andere Form geben. Wenn nämlich in dem eben erhaltenen, für beliebig viele Veränderliche $x$, $y$, \Ddots{3} gültigen Resultat nur \textls{eine} Veränderliche $x$ als vorhanden angenommen und zugleich die Constante $a$ in $a+b+\Dcdots{3}$ verwandelt wird, so zeigt sich, dass das Integral:
\[\int_0^1 e^{-kx}x^{a+b+\Dcdots{3}-1}dx\]
gleich dem reellen Theile des Ausdrucks:
\[\frac{2}{\pi}\varGamma(a+b+\Dcdots{3})\int_0^\infty\frac{\sin\varphi}{\varphi}\,\frac{1}{(k+\varphi i)^{a+b+\Dcdots{3}}}\,d\varphi\]
ist. Führt man daher statt dieses reellen Theiles das Integral $\int_0^1 e^{-kx}x^{a+b+\Dcdots{3}-1}dx$ in das allgemeine Resultat ein, so kommt:
\[\int\!\int\Ddots{3}e^{-k(x+y+\Dcdots{3})}x^{a-1}dx\pdot y^{b-1}dy\Dcdots{3}=\frac{\varGamma(a)\varGamma(b)\Ddots{3}}{\varGamma(a+b+\Dcdots{3})}\int_0^1 e^{-kx}x^{a+b+\Dcdots{3}-1}dx,\]
wo das vielfache Integral sich über alle positiven der Bedingung (2) genügenden Werthe erstreckt. Man sieht sogleich, dass diese Gleichung ihre Gültigkeit nicht verliert, wenn man die bisher positiv vorausgesetzte Constante $k$ in Null übergehen lässt, und erhält so:
\[\int\!\int\Ddots{3}x^{a-1}dx\pdot y^{b-1}dy\Dcdots{3}=\frac{\varGamma(a)\varGamma(b)\Ddots{3}}{(a+b+\Dcdots{3})\varGamma(a+b+\Dcdots{3})}=\frac{\varGamma(a)\varGamma(b)\Ddots{3}}{\varGamma(1+a+b+\Dcdots{3})}.\]

Für den Fall, wo nur zwei Variabeln vorhanden sind, geht die eben erhaltene Gleichung in diejenige über, durch welche die \textsc{Euler}’schen Integrale der ersten Gattung auf die der zweiten zurückgeführt werden.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{419}{XXVII}{399}\DHead{399}{\footnotesize ÜBER EINE NEUE METHODE ZUR BESTIMMUNG VIELFACHER INTEGRALE.}}%
\Folio{L0419}{Volume I\enspace / \enspace XXVII}{contents-b}{\PrintNumber{L0419}{399}}%
Man kann in die allgemeine Gleichung eine grössere Anzahl von Constanten einführen, indem man statt $x$, $y$, \Ddots{3} beziehungsweise:
\[\left(\frac{x}{\alpha}\right)^p,\ \left(\frac{y}{\beta}\right)^q,\ \Ddots{3}\]
setzt, wo $\alpha$, $\beta$, \Ddots{3}, $p$, $q$, \Ddots{3} neue positive Constanten bezeichnen. Das vielfache Integral wird so:
\[\frac{p}{\alpha}\,\frac{q}{\beta}\Dcdots{3}\int\!\int\Dcdots{3}\left(\frac{x}{\alpha}\right)^{ap-1}dx\cdot\left(\frac{y}{\beta}\right)^{bq-1}dy\Ddots{3}\]
mit der Grenzbedingung:
\[\left(\frac{x}{\alpha}\right)^p+\left(\frac{y}{\beta}\right)^q+\Dcdots{3}<1.\]
Schreibt man zugleich $\frac{a}{p}$, $\frac{b}{q}$, \Ddots{3} statt $a$, $b$, \Ddots{3}, so geht die Gleichung in die folgende über:
\[\int\!\int\Ddots{3}x^{a-1}dx\pdot y^{b-1}dy\Dcdots{3}=\frac{\alpha^a\beta^b\Ddots{3}}{pq\Ddots{3}}\,\frac{\varGamma\left(\frac{a}{p}\right)\varGamma\left(\frac{b}{q}\right)\Ddots{3}}{\varGamma\left(1+\frac{a}{p}+\frac{b}{q}+\Dcdots{3}\right)};\]
wo der Umfang der Integrationen durch die vorher aufgestellte Ungleichheit bestimmt wird.

Es ist einleuchtend, dass durch dieses Resultat, auf drei Variabeln beschränkt, die Bestimmung des Inhaltes, des Schwerpunktes und des Trägheitsmomentes für eine grosse Anzahl von Körpern auf die \textsc{Euler}’schen Integrale zurückgeführt wird. So sieht man z. B., wenn man $a=b=c=1$ setzt, dass durch:
\[\frac{\alpha\beta\gamma}{pqr}\,\frac{\varGamma\left(\frac{1}{p}\right)\varGamma\left(\frac{1}{q}\right)\varGamma\left(\frac{1}{r}\right)}{\varGamma\left(1+\frac{1}{p}+\frac{1}{q}+\frac{1}{r}\right)}\]
der Raum ausgedrückt ist, welcher von den zwischen den positiven Coordinatenaxen liegenden Theilen der Coordinatenebenen und der Fläche:
\[\left(\frac{x}{\alpha}\right)^p+\left(\frac{y}{\beta}\right)^q+\left(\frac{z}{\gamma}\right)^r=1,\]
begrenzt wird. Sind $p$, $q$, $r$ gerade Zahlen oder Brüche, die in ihrer%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{420}{XXVII}{400}\DHead{400}{\footnotesize ÜBER EINE NEUE METHODE ZUR BESTIMMUNG VIELFACHER INTEGRALE.}}%
\Folio{L0420}{Volume I\enspace / \enspace XXVII}{contents-b}{\PrintNumber{L0420}{400}}%
einfachsten Gestalt grade Zahlen zu Zählern haben, so wird der bloss von der Fläche eingeschlossene Raum das Achtfache des eben gefundenen Ausdrucks sein.

Es ist also namentlich der von der Fläche:
\[\left(\frac{x}{\alpha}\right)^4+\left(\frac{y}{\beta}\right)^4+\left(\frac{z}{\gamma}\right)^4=1\]
eingeschlossene Raum:
\[\tfrac{1}{6}\alpha\beta\gamma\,\frac{\varGamma(\frac{1}{4})^3}{\varGamma(\frac{3}{4})},\]
und hängt nach den bekannten Eigenschaften der Function $\varGamma$ bloss von dem Integral $\int_0^1\frac{dx}{\sqrt{1-x^4}}$ ab, welches die Länge der Lemniscate ausdrückt.

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 3.
\end{center}

In dem eben behandelten Falle liessen sich nach Einführung des discontinuirlichen Factors und durch eine blosse Umkehrung der Integrationsordnung die Integrationen nach den ursprünglichen Veränderlichen ohne Schwierigkeit ausführen. Bei anderen Formen des gegebenen Integrals kann es erforderlich werden, noch andere Umformungen mit demselben vorzunehmen, um dasselbe auf die niedrigste Ordnung, deren es fähig ist, zurückzuführen. Zu den wirksamsten Transformationen dieser Art gehört, nebst der Einführung neuer Variabeln, die Zerlegung des zu integrirenden Elementes in eine unendliche Anzahl neuer Elemente einer höheren Ordnung, oder was dasselbe ist, die Einführung neuer Integralzeichen unter den schon vorhandenen. Nimmt man zu dieser Umformung seine Zuflucht, so wird es fast immer vortheilhaft sein, dieselbe mit der Einführung des Discontinuitätsfactors zu einer Operation zu verschmelzen, indem man die neu aufzunehmenden Integrale so wählt, dass sie den Grenzbedingungen schon von selbst genügen und also den discontinuirlichen Factor ganz überflüssig machen. Enthält z. B. das Element des ursprünglichen Integrals den Factor $\frac{1}{\sigma^q}$, wo $q$ eine positive, die Einheit nicht übersteigende Constante, und $\sigma$ irgend eine Function der Veränderlichen bezeichnet, und sollen die nach diesen zu bewerkstelligenden Integrationen sich nur auf solche Werthe derselben erstrecken, denen ein positives $\sigma$ entspricht, so kann man leicht den Factor $\frac{1}{\sigma^q}$ durch ein bestimmtes Integral darstellen, welches diesen nur für ein positives $\sigma$ ausdrückt, für ein negatives dagegen verschwindet.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{421}{XXVII}{401}\DHead{401}{\footnotesize ÜBER EINE NEUE METHODE ZUR BESTIMMUNG VIELFACHER INTEGRALE.}\DSig{G. Lejeune Dirichlet’s Werke.}{51}}%
\Folio{L0421}{Volume I\enspace / \enspace XXVII}{contents-b}{\PrintNumber{L0421}{401}}%
Zu diesem Zweck kann die Gleichung:
\[\int_0^\infty e^{\sigma\psi i}\psi^{q-1}d\psi=\frac{\varGamma(q)}{(\pm\sigma)^q}e^{\pm\frac{1}{2}q\pi i}\]
dienen, welche ein specieller Fall der schon im vorigen Paragraphen gebrauchten ist, und worin die oberen oder die unteren Zeichen gelten, je nachdem $\sigma$ positiv oder negativ ist. Sie zerfällt in die beiden folgenden:
\[\int_0^\infty\cos\sigma\psi\,\psi^{q-1}d\psi=\frac{\varGamma(q)\cos\frac{1}{2}q\pi}{(\pm\sigma)^q},\quad\int_0^\infty\sin\sigma\psi\,\psi^{q-1}d\psi=\pm\frac{\varGamma(q)\sin\frac{1}{2}q\pi}{(\pm\sigma)^q}.\]
Multiplicirt man diese resp. mit $\sin\frac{1}{2}q\pi$ und $\cos\frac{1}{2}q\pi$ und addirt, so erhält man:
\[\int_0^\infty\sin(\tfrac{1}{2}q\pi+\sigma\psi)\psi^{q-1}d\psi=\frac{\varGamma(q)\sin\frac{1}{2}(q\pi\pm q\pi)}{(\pm\sigma)^q},\]
so dass also:
\[\frac{1}{\varGamma(q)\sin q\pi}\int_0^\infty\sin(\tfrac{1}{2}q\pi+\sigma\psi)\psi^{q-1}d\psi=\frac{1}{\sigma^q}\quad\text{oder}\quad=0\]
wird, je nachdem $\sigma$ positiv oder negativ ist.

Mit Hülfe dieser Formel lässt sich z. B. das Integral:
\[U=\int\!\int\Dcdots{3}\frac{1}{(\lambda+\alpha x+\beta y+\Dcdots{3})^p}\,\frac{1}{(1-x-y-\Dcdots{3})^q}x^{a-1}dx\pdot y^{b-1}dy\Ddots{3}\qquad{\scriptstyle(x+y+\Dcdots{3}<1)}\]
so wie das Integral:
\[V=\int\!\int\Dcdots{3}\frac{1}{(\lambda+\alpha x+\beta y+\Dcdots{3})^p}\,\frac{1}{(-1+x+y+\Dcdots{3})^q}x^{a-1}dx\pdot y^{b-1}dy\Ddots{3}\qquad{\scriptstyle(x+y+\Dcdots{3}>1}\]
auf einfache Quadraturen zurückführen.

Um dies mit der grössten Kürze zu thun, wollen wir ein etwas allgemeineres betrachten, welches beide in sich begreift.

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 4.
\end{center}

Setzt man zur Abkürzung:
\[\lambda+\alpha x+\beta y+\Dcdots{3}=\varrho,\quad1-x-y-\Dcdots{3}=\sigma,\]
wo $\lambda$, $\alpha$, $\beta$, \Ddots{3} positive Constanten bezeichnen, und sind $\varepsilon$, $p$, $q$, $a$, $b$, \Ddots{3} ebenfalls positive Constanten, welche der Bedingung:
\[p+q>a+b+\Dcdots{3}\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{422}{XXVII}{402}\DHead{402}{\footnotesize ÜBER EINE NEUE METHODE ZUR BESTIMMUNG VIELFACHER INTEGRALE.}}%
\Folio{L0422}{Volume I\enspace / \enspace XXVII}{contents-b}{\PrintNumber{L0422}{402}}%
\noindent genügen, so ist, wie leicht zu sehen, das vielfache Integral:
\[W=\int\!\int\Dcdots{3}\frac{1}{\varrho^p}\,\frac{1}{(\varepsilon+\sigma i)^q}\,x^{a-1}dx\pdot y^{b-1}dy\Ddots{3},\]
welches sich über alle positiven Werthe der Variabeln erstrecken soll, und worin die Potenz mit imaginärer Basis in demselben Sinne, wie in \S. 2, genommen gedacht wird, ein völlig bestimmtes.

Da $\varrho$ und $\varepsilon$ positiv sind, so hat man:
\[\int_0^\infty e^{-\varrho\varphi}\varphi^{p-1}d\varphi=\frac{\varGamma(p)}{\varrho^p},\quad\int_0^\infty e^{-(\varepsilon+\sigma i)\psi}\psi^{q-1}d\psi=\frac{\varGamma(q)}{(\varepsilon+\sigma i)^q}.\]
Nach der oben gemachten Bemerkung wird das Integral nach Einsetzung dieser Werthe nicht aufhören völlig bestimmt zu sein. Man kann daher die Integrationen nach $x$, $y$, \Ddots{3} als die zuerst auszuführenden betrachten und hat dann:
\[W=\frac{1}{\varGamma(p)\varGamma(q)}\int_0^\infty\!\int_0^\infty e^{-\lambda\varphi-(\varepsilon+i)\psi}\varphi^{p-1}\psi^{q-1}Q\,d\varphi\,d\psi,\]
wo $Q$ ein Product von einfachen Integralen bedeutet, von denen das nach $x$ zu nehmende:
\[\int_0^\infty e^{-(\alpha\varphi-\psi i)x}x^{a-1}dx=\frac{\varGamma(a)}{(\alpha\varphi-\psi i)^a}\]
ist.

Durch Substitution dieses Ausdruckes und der übrigen von ähnlicher Form erhält man:
\[W=\frac{\varGamma(a)\varGamma(b)\Ddots{3}}{\varGamma(p)\varGamma(q)}\int_0^\infty\!\int_0^\infty e^{-\lambda\varphi-(\varepsilon+i)\psi}\varphi^{p-1}\psi^{q-1}\,\frac{1}{(\alpha\varphi-\psi i)^a}\,\frac{1}{(\beta\varphi-\psi i)^b}\Dcdots{3}d\varphi\,d\psi.\]

Bei aufmerksamer Betrachtung dieses Doppelintegrals sieht man sogleich, dass sich eine der beiden Integrationen wird ausführen lassen, wenn man statt einer der beiden Variabeln, z. B. statt $\psi$, ihr Verhältniss zur anderen als neue Veränderliche einführt. Setzt man also $\psi=\varphi s$, $d\psi=\varphi\,ds$ und integrirt dann nach $\varphi$, so kommt:
\[W=\frac{\varGamma(m)\varGamma(a)\varGamma(b)\Ddots{3}}{\varGamma(p)\varGamma(q)}\int_0^\infty\frac{s^{q-1}}{(\lambda+(\varepsilon+i)s)^m}\,\frac{1}{(\alpha-si)^a}\,\frac{1}{(\beta-si)^b}\Dcdots{3}ds,\]
wo $m$ zur Abkürzung für $p+q-a-b-\Dcdots{3}$ gesetzt worden ist.

Durch diese Gleichung ist also das vielfache Integral $W$ auf ein einfaches zurückgeführt. Da das Resultat für jeden positiven Werth von $\varepsilon$ gilt,%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{423}{XXVII}{403}\DHead{403}{\footnotesize ÜBER EINE NEUE METHODE ZUR BESTIMMUNG VIELFACHER INTEGRALE.}\DSig{}{51\textsuperscript{*}}}%
\Folio{L0423}{Volume I\enspace / \enspace XXVII}{contents-b}{\PrintNumber{L0423}{403}}%
so dürfen wir $\varepsilon$ als unendlich klein ansehen. Fügen wir aber zu den schon gemachten Voraussetzungen über die Constanten noch die hinzu, dass der Werth von $q$ ein ächter Bruch sei, so wird sowohl die erste als die zweite Seite der Gleichung für ein unendlich klein werdendes $\varepsilon$ nur unendlich wenig von dem Werthe, der $\varepsilon=0$ entspricht, verschieden sein und folglich die Gleichung für $\varepsilon=0$ noch gelten. Für das Integral auf der rechten Seite ist dies einleuchtend, und man wird sich auch hinsichtlich des vielfachen Integrals leicht von der Richtigkeit dieser Behauptung überzeugen, wenn man dieses in drei andere $W_1$, $W_2$, $W_3$ zerlegt, welche sich resp. über die Werthe der Veränderlichen erstrecken, welche den Bedingungen:
\[\sigma>k,\quad -k<\sigma<k,\quad \sigma<-k\]
genügen, in denen $k$ einen constanten positiven Bruch bezeichnet. Offenbar haben dann die Integrale $W_1$ und $W_3$ für ein ins Unendliche abnehmendes $\varepsilon$ die Integrale von ähnlicher Form, in denen geradezu $\varepsilon=0$ gesetzt ist, zu Grenzen, und was das zweite $W_2$ betrifft, so sieht man eben so leicht, dass dieses oder vielmehr der reelle Theil, so wie der Coefficient des imaginären Theiles desselben, sowohl für $\varepsilon=0$, als für ein unendlich kleines $\varepsilon$, unter einer gewissen Grenze liegt, welche beliebig klein ausfällt, wenn die Constante $k$ gehörig klein gedacht wird, woraus dann die aufgestellte Behauptung sogleich folgt.

Berücksichtigen wir nun, dass der Ausdruck:
\[\frac{1}{(\varepsilon+\sigma i)^q}\]
nach der Bedeutung, worin derselbe hier zu nehmen ist, für $\varepsilon=0$ in:
\[\frac{1}{\sigma^q}\,e^{-\frac{1}{2}q\pi i}\quad\text{oder in}\quad\frac{1}{(-\sigma)^q}\,e^{\frac{1}{2}q\pi i}\]
übergeht, je nachdem $\sigma$ positiv oder negativ ist, so sehen wir, dass das Element des vielfachen Integrals nach diesen beiden Fällen eine verschiedene Form annimmt, und dass also das Integral $W$ von selbst in zwei andere zerfällt. Wir erhalten so die Gleichung:
\[e^{-\frac{1}{2}q\pi i}\,U+e^{\frac{1}{2}q\pi i}\,V=\frac{\varGamma(m)\varGamma(a)\varGamma(b)\Ddots{3}}{\varGamma(p)\varGamma(q)}\int_0^\infty\frac{s^{q-1}ds}{(\lambda+si)^m}\,\frac{1}{(\alpha-si)^a}\,\frac{1}{(\beta-si)^b}\Dcdots{3},\]
in welcher $U$ und $V$ dieselben Integrale und zwischen denselben Grenzen, wie im vorigen Paragraphen, bedeuten. Diese Gleichung giebt, da sie die imaginäre%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{424}{XXVII}{404}\DHead{404}{\footnotesize ÜBER EINE NEUE METHODE ZUR BESTIMMUNG VIELFACHER INTEGRALE.}}%
\Folio{L0424}{Volume I\enspace / \enspace XXVII}{contents-b}{\PrintNumber{L0424}{404}}%
Grösse $i$ enthält, sogleich zwei andere, welche zur Bestimmung der beiden Integrale $U$ und $V$ dienen. Durch Differentiation oder Integration nach den in diesen Gleichungen enthaltenen Constanten lassen sich die Werthe von anderen vielfachen Integralen ableiten, die theils von $U$ und $V$ der Form nach verschieden, theils mit diesen in der Form übereinstimmend, von einigen der Beschränkungen, denen die Constanten in $U$ und $V$ unterworfen waren, befreit sind. Wir übergehen jedoch diese Folgerungen, da wir nur den Zweck haben, die Anwendung der oben beschriebenen Methode an einigen Beispielen zu zeigen.

\par\Needspace{6\baselineskip}%
\begin{center}\S. 5.\end{center}

Zum Schlusse wollen wir die Attraction eines homogenen Ellipsoides bestimmen, welches Problem bekanntlich die Mathematiker mehr als irgend ein anderes der Integralrechnung beschäftigt hat.

Es seien $\alpha$, $\beta$, $\gamma$ die halben Axen des Ellipsoides, $a$, $b$, $c$ die Coordinaten des angezogenen Punctes, $x$, $y$, $z$ die irgend eines Punktes der anziehenden Masse. Es sei ferner:
\[\varrho^2=(x-a)^2+(y-b)^2+(z-c)^2,\]
und $\frac{1}{\varrho^p}$ das Attractionsgesetz, wo $p$ zwischen 2 und 3 angenommen wird, weil ausserhalb dieser Grenzen das Verfahren einige unbedeutende Modificationen erfordert. Dann ist bekanntlich die mit der Axe der $x$ parallele und nach der Seite, nach welcher die $x$ abnehmen, als positiv zu betrachtende Componente $A$ der Attraction gleich dem nach $a$ genommenen partiellen Differentialquotienten des über den ganzen ellipsoidischen Körper auszudehnenden dreifachen Integrals:
\begin{equation*}\tag*{(1)}
-\frac{1}{p-1}\int\frac{dx\,dy\,dz}{\varrho^{p-1}}.
\end{equation*}

Nach dem oben Bemerkten verwandelt sich dieses Integral in das folgende:
\[-\frac{2}{\pi(p-1)}\int_0^\infty\frac{\sin\varphi}{\varphi}\,d\varphi\int\cos\left(\frac{x^2}{\alpha^2}+\frac{y^2}{\beta^2}+\frac{z^2}{\gamma^2}\right)\varphi\,\frac{dx\,dy\,dz}{\varrho^{p-1}},\]
wo sich jetzt die Integrationen nach $x$, $y$, $z$ von $-\infty$ bis $\infty$ erstrecken dürfen. Die Rechnung wird sehr vereinfacht, wenn man statt des vorhergehenden Integrals das folgende betrachtet, dessen reeller Theil mit jenem zusammenfällt:
\[-\frac{2}{\pi(p-1)}\int_0^\infty\frac{\sin\varphi}{\varphi}\,d\varphi\int e^{\left(\frac{x^2}{\alpha^2}+\frac{y^2}{\beta^2}+\frac{z^2}{\gamma^2}\right)\varphi i}\,\frac{dx\,dy\,dz}{\varrho^{p-1}}.\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{425}{XXVII}{405}\DHead{405}{\footnotesize ÜBER EINE NEUE METHODE ZUR BESTIMMUNG VIELFACHER INTEGRALE.}}%
\Folio{L0425}{Volume I\enspace / \enspace XXVII}{contents-b}{\PrintNumber{L0425}{405}}%
\noindent Die Integrationen nach $x$, $y$, $z$ lassen sich in dieser Form nicht bewerkstelligen; sie werden aber leicht ausführbar, wenn man den Factor $\frac{1}{\varrho^{p-1}}$ vermittelst der schon in \S. 3 angeführten Gleichung durch ein bestimmtes Integral ausdrückt. Da $\varrho^2$ positiv ist, so hat man:
\[\int_0^\infty e^{\varrho^2\psi i}\psi^{\frac{1}{2}(p-3)}d\psi=\frac{\varGamma(\tfrac{1}{2}(p-1))}{\varrho^{p-1}}\,e^{\frac{1}{4}(p-1)\pi i}.\]

Durch Substitution dieses Werthes und mit Berücksichtigung, dass:
\[\tfrac{1}{2}(p-1)\varGamma(\tfrac{1}{2}(p-1))=\varGamma(\tfrac{1}{2}(p+1))\]
ist, erhält man:
\begin{equation*}\tag*{(2)}
-\frac{1}{\pi\varGamma(\tfrac{1}{2}(p+1))}\,e^{\frac{1}{4}(1-p)\pi i}\int_0^\infty\!\int_0^\infty\frac{\sin\varphi}{\varphi}\,\psi^{\frac{1}{2}(p-3)}\,e^{(a^2+b^2+c^2)\psi i}\,Q\,d\varphi\,d\psi,
\end{equation*}
wo $Q$ ein Product von drei nach $x$, $y$, $z$ resp. genommenen einfachen Integralen bezeichnet, wovon das erste:
\[\int_{-\infty}^\infty e^{\left(\psi+\frac{\varphi}{\alpha^2}\right)x^2i-2a\psi xi}dx,\]
den Ausdruck:
\[\frac{e^{\frac{1}{4}\pi i}\sqrt{\pi}}{\sqrt{\psi+\frac{\varphi}{\alpha^2}}}\,e^{\frac{-a^2\alpha^2\psi^2i}{\varphi+\alpha^2\psi}}\]
zum Werthe hat, wie dies aus einer bekannten Formel folgt. In der That hat man:
\[\int_{-\infty}^\infty e^{(lx^2+2mx)i}\,dx=\sqrt{\frac{\pi}{l}}\,e^{\frac{\pi}{4}i}\,e^{-\frac{m^2}{l}i},\]
wenn $l$, wie es hier der Fall ist, positiv ist. Diese Gleichung ist eine sehr einfache Folgerung aus der schon angeführten des \S. 3, und daraus, dass $\varGamma(\frac{1}{2})=\sqrt{\pi}$ ist.

Substituirt man diesen Ausdruck und die beiden anderen von ganz gleicher Form, und setzt zugleich $ie^{\frac{1}{4}\pi i}$ statt $e^{\frac{3}{4}\pi i}$, so erhält man:
\begin{equation*}\tag*{(3)}
-\frac{i\sqrt{\pi}}{\varGamma(\tfrac{1}{2}(p+1))}\,e^{(2-p)\frac{\pi}{4}i}\int_0^\infty\!\int_0^\infty\frac{\sin\varphi}{\varphi}\,\psi^{\frac{1}{2}(p-3)}\,\frac{e^{S\varphi i}}{\sqrt{\left(\psi+\frac{\varphi}{\alpha^2}\right)\left(\psi+\frac{\varphi}{\beta^2}\right)\left(\psi+\frac{\varphi}{\gamma^2}\right)}}\,d\varphi\,d\psi,
\end{equation*}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{426}{XXVII}{406}\DHead{406}{\footnotesize ÜBER EINE NEUE METHODE ZUR BESTIMMUNG VIELFACHER INTEGRALE.}}%
\Folio{L0426}{Volume I\enspace / \enspace XXVII}{contents-b}{\PrintNumber{L0426}{406}}%
\noindent wo zur Abkürzung:
\[S=\left(\frac{a^2}{\varphi+\alpha^2\psi}+\frac{b^2}{\varphi+\beta^2\psi}+\frac{c^2}{\varphi+\gamma^2\psi}\right)\psi\]
gesetzt ist.

Da der Exponent $S\varphi$, so wie der Ausdruck unter dem Wurzelzeichen, homogene Functionen von $\varphi$ und $\psi$ sind, so sieht man sogleich, dass sich das Integral vereinfachen wird, wenn man statt einer der Variabeln, etwa statt $\psi$, ihr Verhältniss zur anderen als neue Variable einführt. Man setze also:
\[\psi=\frac{\varphi}{s},\]
wo $s$ die neue Veränderliche bezeichnet, so werden die Grenzen für diese $\infty$ und 0, wofür man auch 0 und $\infty$ nehmen kann, wenn man das Vorzeichen des Integrals ändert. Man erhält so:
\begin{equation*}\tag*{(4)}
-\frac{i\sqrt{\pi}}{\varGamma(\tfrac{1}{2}(p+1))}\,e^{\frac{1}{4}(2-p)\pi i}\int_0^\infty\!\int_0^\infty\frac{s^{1-\frac{1}{2}p}\,\varphi^{\frac{1}{2}p-3}\sin\varphi}{\sqrt{\left(1+\frac{s}{\alpha^2}\right)\left(1+\frac{s}{\beta^2}\right)\left(1+\frac{s}{\gamma^2}\right)}}\,e^{S\varphi i}\,d\varphi\,ds,
\end{equation*}
wo $S$ jetzt bloss von $s$ abhängt, und die Form hat:
\[S=\frac{a^2}{\alpha^2+s}+\frac{b^2}{\beta^2+s}+\frac{c^2}{\gamma^2+s}.\]

Wir haben bisher, um den Fortgang der Rechnung nicht zu unterbrechen, nachzuweisen unterlassen, worauf die Befugniss beruht, in dem Integral (2), in welchem, nach den Betrachtungen, welche dasselbe herbeigeführt haben, die beiden von einander unabhängigen Integrationen nach $\varphi$ und $\psi$ den auf $x$, $y$, $z$ bezüglichen vorangehen sollten, diese Ordnung der Operationen umzukehren. Man überzeugt sich von der Berechtigung zu dieser Veränderung, wenn man im Integral (2) die Function unter dem fünffachen Zeichen mit:
\[e^{-\varepsilon\varrho^2(\varphi+\psi)}\]
multiplicirt, wo $\varepsilon$ eine positive Constante bezeichnet, wodurch das Integral zu einem völlig bestimmten wird. Es leuchtet zunächst ein, dass das so modificirte Integral, in welchem die Integrationen nach $\varphi$ und $\psi$ leicht ausgeführt werden können, für unendlich kleine Werthe von $\varepsilon$, das Integral (2), wie dieses eigentlich genommen werden sollte, zur Grenze hat. Beginnt man hingegen in dem modificirten Integral mit den Integrationen nach $x$, $y$, $z$, die sich ebenfalls%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{427}{XXVII}{407}\DHead{407}{\footnotesize ÜBER EINE NEUE METHODE ZUR BESTIMMUNG VIELFACHER INTEGRALE.}}%
\Folio{L0427}{Volume I\enspace / \enspace XXVII}{contents-b}{\PrintNumber{L0427}{407}}%
leicht bewerkstelligen lassen, so sieht man ohne Schwierigkeit, dass das daraus hervorgehende doppelte Integral den Ausdruck (3), welcher von jeder Unbestimmtheit frei ist, zur Grenze hat, womit die verlangte Nachweisung geleistet ist. Die Ausführung der eben gegebenen Andeutung ist zu leicht, als dass es nöthig sein sollte, in weiteres Detail darüber einzugehen.

Differentiiren wir jetzt das Integral (4) nach $a$, welche Constante bloss in $S$ vorkommt, und bringen den Factor $e^{\frac{1}{4}(2-p)\pi i}$ unter das auf die Variable $s$ sich beziehende Integrationszeichen, so erhalten wir:
\[
\frac{2a}{\alpha^2}\,\frac{\sqrt{\pi}}{\varGamma(\frac{1}{2}(p+1))}\int_0^\infty\frac{s^{1-\frac{1}{2}p}}{\sqrt{\left(1+\frac{s}{\alpha^2}\right)^3\left(1+\frac{s}{\beta^2}\right)\left(1+\frac{s}{\gamma^2}\right)}}\,R\,ds,
\]
wo zur Abkürzung:
\[
R=e^{\frac{1}{4}(2-p)\pi i}\int_0^\infty\sin\varphi\,e^{S\varphi i}\,\varphi^{\frac{1}{2}p-2}\,d\varphi
\]
gesetzt worden. Da der reelle Theil dieses Doppelintegrals die gesuchte Componente $A$ darstellt, so kommt Alles darauf hinaus, den von $R$ zu erhalten. Man findet aber diesen letzteren sogleich, wenn man $\sin\varphi$ durch imaginäre Exponentialgrössen ausdrückt und dann die beiden Integrale, in welche $R$ durch diese Substitution zerfällt, mit der schon häufig angeführten Gleichung des \S.~3 vergleicht. Man erhält so das Resultat, dass der reelle Theil von $R$ Null oder:
\[
\tfrac{1}{2}\varGamma(\tfrac{1}{2}p-1)\sin(\tfrac{1}{2}p-1)\pi\pdot(1-S)^{1-\frac{1}{2}p}=\frac{\pi}{2\varGamma(2-\frac{1}{2}p)}(1-S)^{1-\frac{1}{2}p}
\]
ist, je nachdem $S>1$ oder $S<1$ ist.

Um nun zum Resultate in seiner definitiven Form zu gelangen, hat man zu unterscheiden, ob der angezogene Punkt im inneren oder im äusseren Raume liegt.

I. Für einen inneren Punkt hat man:
\[
\frac{a^2}{\alpha^2}+\frac{b^2}{\beta^2}+\frac{c^2}{\gamma^2}<1,
\]
und folglich auch:
\[
S=\frac{a^2}{\alpha^2+s}+\frac{b^2}{\beta^2+s}+\frac{c^2}{\gamma^2+s}<1,
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{428}{XXVII}{408}\DHead{408}{\footnotesize ÜBER EINE NEUE METHODE ZUR BESTIMMUNG VIELFACHER INTEGRALE.}}%
\Folio{L0428}{Volume I\enspace / \enspace XXVII}{contents-b}{\PrintNumber{L0428}{408}}%
\noindent da $s$ nur positive Werthe erhält. Es ist mithin:
\[
A=\frac{a}{\alpha^2}\,\frac{\pi^{\frac{3}{2}}}{\varGamma(\frac{1}{2}(p+1))\varGamma(2-\frac{1}{2}p)}\int_0^\infty\frac{s^{1-\frac{1}{2}p}}{\sqrt{\left(1+\frac{s}{\alpha^2}\right)^3\left(1+\frac{s}{\beta^2}\right)\left(1+\frac{s}{\gamma^2}\right)}}(1-S)^{1-\frac{1}{2}p}\,ds.
\]

II. Ist der Punkt ein äusserer, so hat man:
\[
\frac{a^2}{\alpha^2}+\frac{b^2}{\beta^2}+\frac{c^2}{\gamma^2}>1,
\]
d. h. $S>1$, für $s=0$. Da nun offenbar $S$ um so kleiner ist, je grösser $s$ ist, und für $s=\infty$ verschwindet, so giebt es einen und nur einen positiven Werth von $s$, für welchen $S=1$ ist. Nennt man $s_1$ diesen Werth, d. h. die positive Wurzel der Gleichung:
\[
\frac{a^2}{\alpha^2+s}+\frac{b^2}{\beta^2+s}+\frac{c^2}{\gamma^2+s}=1,
\]
so hat man $S>1$ oder $<1$, je nachdem $s<s_1$ oder $s>s_1$ ist. Das Integral erstreckt sich daher nur von $s=s_1$ bis $s=\infty$, und man erhält:
\[
A=\frac{a}{\alpha^2}\,\frac{\pi^{\frac{3}{2}}}{\varGamma(\frac{1}{2}(p+1))\varGamma(2-\frac{1}{2}p)}\int_{s_1}^\infty\frac{s^{1-\frac{1}{2}p}}{\sqrt{\left(1+\frac{s}{\alpha^2}\right)^3\left(1+\frac{s}{\beta^2}\right)\left(1+\frac{s}{\gamma^2}\right)}}(1-S)^{1-\frac{1}{2}p}\,ds.
\]

III. Wir haben, der etwas leichteren Rechnung wegen, die Differentiation an dem noch nicht auf ein einfaches Integral zurückgeführten Ausdruck (4) vollzogen. Hätte man umgekehrt die Differentiation erst nach Ausführung der auf $\varphi$ bezüglichen Integration ausgeführt, so würde man zu denselben Resultaten gelangt sein. Man hat auf diesem etwas längeren Wege den Vortheil, das ursprüngliche Integral (1), dessen Differentialquotienten zur Kenntniss der Attractionscomponenten allein erforderlich sind, selbst zu bestimmen. Da der Werth dieses Integrals zuweilen gebraucht werden kann, so wollen wir ihn, der Vollständigkeit wegen, so wie er aus der angedeuteten Rechnung hervorgeht, hier noch beifügen. Man findet:
\[
\int\frac{dx\,dy\,dz}{\varrho^{p-1}}=\frac{\pi^{\frac{3}{2}}}{\varGamma(\frac{1}{2}(p-1))\varGamma(3-\frac{1}{2}p)}\int^\infty\frac{s^{1-\frac{1}{2}p}}{\sqrt{\left(1+\frac{s}{\alpha^2}\right)\left(1+\frac{s}{\beta^2}\right)\left(1+\frac{s}{\gamma^2}\right)}}(1-S)^{2-\frac{1}{2}p}\,ds,
\]
wo die nicht angegebene untere Grenze den Werth Null oder $s_1$ hat, je nachdem der angezogene Punkt ein innerer oder ein äusserer ist.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{429}{XXVII}{409}\DHead{409}{\footnotesize ÜBER EINE NEUE METHODE ZUR BESTIMMUNG VIELFACHER INTEGRALE.}\DSig{G. Lejeune Dirichlet’s Werke.}{52}}%
\Folio{L0429}{Volume I\enspace / \enspace XXVII}{contents-b}{\PrintNumber{L0429}{409}}%
{\centering \S.~6.\DMark{*)}\PrintNote{L0429-1}{409}{\DMark{*)}\, Dieser letzte Paragraph befand sich nicht in der ursprünglichen Abhandlung und ist erst während des Druckes hinzugefügt worden.}\par}

Unter den im Vorhergehenden nicht behandelten Problemen, worauf sich dieselbe Methode anwendbar erweist, verdienen diejenigen eine besondere Erwähnung, welche die Theorie der Attraction in dem Falle darbietet, wo man die auf einander wirkenden Massen beide als ausgedehnt betrachtet. Sind $dv$ und $dv'$ zwei beliebige Volumenelemente der beiden als homogen angenommenen Massen, bezeichnet $\varrho$ die gegenseitige Entfernung dieser Elemente, und $f(\varrho)$ eine durch das Attractionsgesetz bestimmte Function, so hängt bekanntlich die vollständige Kenntniss der Wirkung, welche die Massen auf einander ausüben, von dem sechsfachen Integrale ab:
\[
\int f(\varrho)\,dv\,dv',
\]
welches über beide Massen auszudehnen ist, indem die sechs zu jener Kenntniss erforderlichen Grössen leicht durch die Differentialquotienten nach den sechs in den Grenzen des Integrals enthaltenen Constanten ausgedrückt werden, welche sich auf die relative Lage der beiden Massen beziehen. Das sechsfache Integral lässt sich allgemein auf ein vierfaches zurückführen\DMark{**)}\PrintNote{L0429-2}{409}{\DMark{**)}\, Principia generalia theoriae figurae fluidorum in statu aequilibrii, auct. C. F. \textsc{Gauss}, art.~6 et seq.}, welches sich über die Oberflächen beider Körper erstreckt, wenn man gewisse einfache von der Function $f(\varrho)$ abhängige Integrale als bekannt voraussetzt. Eine weitere Reduction des vierfachen Integrals wird nur für Körper von besonderer Gestalt und für ein bestimmtes Gesetz der Elementarwirkung stattfinden können; aber selbst auf solche specielle Fälle, wenn sie nicht zu den allereinfachsten gehören, wie dies z. B. von der Annahme gilt, wo eine der Massen als kugelförmig betrachtet wird, werden die bekannten Integrationsmethoden sehr schwer anwendbar sein. Ein Fall, für den die gewöhnlichen Mittel wenig Erfolg zu versprechen scheinen, ist der zweier Ellipsoide in ganz beliebiger Lage, deren Elemente sich nach dem im vorigen Paragraphen zu Grunde gelegten Gesetze anziehen. Wendet man hingegen auf dieses Problem unsere Methode an, so findet man ohne Schwierigkeit, dass das sechsfache Integral auf ein doppeltes zurückgeführt werden kann, welches sehr verschiedenartiger Formen fähig ist, welche theils von den in den ursprünglichen Ausdruck eingeführten Hülfsintegralen, theils%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{430}{XXVII}{410}\DHead{410}{\footnotesize ÜBER EINE NEUE METHODE ZUR BESTIMMUNG VIELFACHER INTEGRALE.}}%
\Folio{L0430}{Volume I\enspace / \enspace XXVII}{contents-b}{\PrintNumber{L0430}{410}}%
auch von der Wahl der Coordinaten abhängen, durch welche man sich die Elemente $dv$ und $dv'$ ausgedrückt denkt. Die einfachste und am meisten symmetrische Form des Endresultats scheint die zu sein, welche aus der Annahme eines geeigneten Systems schiefwinkliger Coordinaten hervorgeht. Nach einem bekannten Satze, welcher von \textsc{Monge} herrührt und zuerst von \textsc{Chasles} bewiesen worden ist\DMark{*)}\PrintNote{L0430-1}{410}{\DMark{*)}\, Correspondance sur l’École Polytechnique, Vol. III p. 328.}, haben zwei Flächen zweiten Grades mit Mittelpunkten immer ein der Richtung nach gemeinsames System von conjugirten Durchmessern. Nimmt man die Axen diesen Durchmessern parallel und legt zugleich den Anfangspunkt in die Mitte der Geraden, welche beide Mittelpunkte verbindet, so sind die Gleichungen für die Ellipsoide:
\[
\left(\frac{x+a}{\alpha}\right)^2+\left(\frac{y+b}{\beta}\right)^2+\left(\frac{z+c}{\gamma}\right)^2=1,\quad\left(\frac{x'-a}{\alpha'}\right)^2+\left(\frac{y'-b}{\beta'}\right)^2+\left(\frac{z'-c}{\gamma'}\right)^2=1,
\]
und die Rechnung gestaltet sich für beide ganz symmetrisch. Da das Resultat, welches diesem Ausgangspunkt entspricht, durch seine Form einiges Interesse darzubieten scheint, so wird es vielleicht nicht unpassend sein, wenn wir die Rechnungen, welche zu demselben führen, bei einer anderen Gelegenheit ausführlich entwickeln.
\DRule%
\par\endgroup%
\Needspace{.49\textheight}\bigskip%
\DMarkPage{L0431}{XXVIII. Analysis applied to number theory}%
\begingroup%
\PrintInfo{\DPage{431}{XXVIII}{411}\DHead{}{}\DSig{}{52\textsuperscript{*}}}%
\PrintInfo{\DPage{432}{XXVIII}{412}\DHead{}{}}%
\Folio{L0431}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0431}{411}--\PrintNumber{L0432}{412}}%
\begin{center}
{\Large RECHERCHES SUR DIVERSES APPLICATIONS\\
DE L’ANALYSE INFINITÉSIMALE\\
A LA THÉORIE DES NOMBRES.}

\smallskip{}
{\footnotesize PAR}

\smallskip{}
M. G. LEJEUNE DIRICHLET.
\end{center}

\smallskip{}

\DBand{\textls{Crelle}, Journal für die reine und angewandte Mathematik, Bd.~19 S.~324---369,\\
Bd.~21 S.~1---12 und S.~134---155.}

\smallskip{}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{433}{XXVIII}{413}\DHead{}{}}%
\Folio{L0433}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0433}{413}}%
\begin{center}
{\large RECHERCHES SUR DIVERSES APPLICATIONS DE L’ANALYSE\\
INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}
\end{center}
\DRule

En m’occupant, il y a deux ans\DMark{*)}\PrintNote{L0433-1}{413}{\DMark{*)}\, Le mémoire que j’ai lu sur cette question à l’Académie de Berlin, vient d’être imprimé dans la collection de l’Académie, année 1837.\DMark{\textsuperscript{1})}}, à prouver que toute progression arithmétique indéfinie dont les termes n’ont pas tous un même diviseur commun, renferme une infinité de nombres premiers, ce qui n’avait pas encore été fait d’une manière rigoureuse, j’ai été conduit à envisager un grand nombre de questions relatives aux nombres, sous un point de vue entièrement nouveau, et qui les rattache aux principes de l’analyse infinitésimale et aux propriétés remarquables d’une classe de séries et de produits infinis qui ont beaucoup d’analogie avec les expressions que l’illustre \textsc{Euler} a considérées dans le chapitre de son Introduction à l’analyse de l’infini, ayant pour titre „De seriebus ex evolutione factorum ortis.“ Dans une note insérée dans le Journal de \textsc{Crelle}\DMark{**)}\PrintNote{L0433-2}{413}{\DMark{**)}\, Tome XVIII. p. 259.\DMark{\textsuperscript{2})}}\PrintNote{L0433-3}{413}{\DMark{\textsuperscript{1})}\, S. 313 dieser Ausgabe von G. Lejeune Dirichlet’s Werken.\quad\DMark{\textsuperscript{2})}\,S. 357 dieser Ausgabe von G. Lejeune Dirichlet’s Werken.\hfill K.}, j’ai déjà indiqué plusieurs des questions auxquelles ce genre d’analyse peut être appliqué. Je me propose maintenant d’exposer mes recherches sur cette matière avec tous les développements nécessaires, dans une suite de mémoires dont celui que je soumets aujourd’hui au jugement des géomètres, sera particulièrement destiné à l’examen d’une question dont la solution n’avait pas encore été donnée, et qui a pour objet de déterminer le nombre des formes quadratiques différentes dont le déterminant $D$ est un entier quelconque positif ou négatif, ou ce qui est la même chose, le nombre des diviseurs quadratiques qui appartiennent à l’expression $x^2-Dy^2$. L’analyse qui nous conduira à la solution complète de cette question intéressante, nous fournira en même temps et pour ainsi dire, chemin faisant, des démonstrations nouvelles et très simples de plusieurs beaux théorèmes dus à M. \textsc{Gauss}, mais que cet illustre géomètre%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{434}{XXVIII}{414}\DHead{414}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}}%
\Folio{L0434}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0434}{414}}%
n’avait établis qu’au moyen de considérations très compliquées dans la seconde partie de la 5\textsuperscript{ième} section de ses Disquisitiones arithmeticae.

Cette section de l’ouvrage de M. \textsc{Gauss}, qui est consacrée à la théorie des formes du second degré, se compose de deux parties très distinctes, dont la première, qui se termine à l’art.~223, peut être considérée comme l’exposition de la partie élémentaire de cette théorie, et renferme tous les résultats antérieurement donnés par \textsc{Euler}, \textsc{Lagrange} et \textsc{Legendre}, complétés et étendus à beaucoup d’égards et déduits d’ailleurs de principes nouveaux. La seconde partie qui commence, à proprement parler, à l’art.~234, (les art.~223---233 contenant des définitions et des lemmes qui servent d’introduction à la seconde partie) se compose presque exclusivement de recherches propres à l’illustre auteur. Ces recherches, aussi remarquables par la profondeur des méthodes que par le nombre et la variété des résultats, forment sans contredit la partie de tout l’ouvrage dont l’étude présente le plus de difficultés. Aussi sont-elles très peu connues des géomètres, et l’on doit y rapporter particulièrement ce que \textsc{Legendre} dit dans la préface de la seconde édition de sa Théorie des Nombres, lorsqu’après avoir indiqué les découvertes de M. \textsc{Gauss} qu’il avait fait entrer dans son ouvrage, il ajoute:

\begin{quote}
\hspace*{2em}„On aurait désiré enrichir cet Essai d’un plus grand nombre des excellents matériaux qui composent l’ouvrage de M. \textsc{Gauss}: mais les méthodes de cet auteur lui sont tellement particulières qu’on n’aurait pu, sans des circuits très étendus, et sans s’assujettir au simple rôle de traducteur, profiter de ses autres découvertes.“
\end{quote}

J’ose donc espérer qu’indépendamment des résultats nouveaux qu’il fait connaître, mon travail pourra encore contribuer à l’avancement de la science, en établissant sur de nouvelles bases et en rapprochant des éléments, de belles et importantes théories qui n’ont été jusqu’à présent à la portée que du petit nombre de géomètres capables de la contention d’esprit nécessaire pour ne pas perdre le fil des idées dans une longue suite de calculs et de raisonnements très composés.

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 1.
\end{center}

Les lettres $k$ et $\varrho$ désignant deux quantités positives, la première constante, la seconde variable, considérons la somme de la série infinie:
\begin{equation*}
\tag*{(1)}
\frac{1}{k^{1+\varrho}}+\frac{1}{(k+1)^{1+\varrho}}+\frac{1}{(k+2)^{1+\varrho}}+\Dcdots{4}
\end{equation*}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{435}{XXVIII}{415}\DHead{415}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}}%
\Folio{L0435}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0435}{415}}%
\noindent Cette somme croissant au delà de toute limite finie, lorsque la variable $\varrho$ devient infiniment petite, voyons quelle est la fonction de $\varrho$ la plus simple qui puisse servir de mesure à cette augmentation, ou en d’autres termes, dont le rapport à l’expression précédente converge vers l’unité, lorsque $\varrho$ convergera vers zéro. Pour cela, nous aurons recours à la formule connue:
\[
\int_0^1 x^{k-1}\log^{\varrho}\left(\frac{1}{x}\right)dx=\frac{\varGamma(1+\varrho)}{k^{1+\varrho}}.
\]
\noindent En mettant successivement $k$, $k+1$, $k+2$, \Ddots{3} à la place de $k$ et faisant la somme de toutes ces équations, la série (1) se trouvera exprimée comme il suit:
\[
\frac{1}{\varGamma(1+\varrho)}\int_0^1\frac{x^{k-1}}{1-x}\log^{\varrho}\left(\frac{1}{x}\right)dx.
\]
\noindent Si l’on ajoute $\frac{1}{\varrho}$ à cette expression et que l’on en retranche la quantité égale:
\[
\frac{\varGamma(\varrho)}{\varGamma(1+\varrho)}=\frac{1}{\varGamma(1+\varrho)}\int_0^1\log^{\varrho-1}\left(\frac{1}{x}\right)dx,
\]
\noindent elle deviendra:
\[
\frac{1}{\varrho}+\frac{1}{\varGamma(1+\varrho)}\int_0^1\left[\frac{x^{k-1}}{1-x}-\frac{1}{\log\left(\frac{1}{x}\right)}\right]\log^{\varrho}\left(\frac{1}{x}\right)dx.
\]
\noindent Comme le second terme converge vers la limite finie:
\[
\int_0^1\left[\frac{x^{k-1}}{1-x}-\frac{1}{\log\left(\frac{1}{x}\right)}\right]dx,
\]
\noindent $k$ étant $>0$, on conclut que le rapport de la somme (1) à la fraction $\frac{1}{\varrho}$ a l’unité pour limite, lorsque la variable positive $\varrho$ devient moindre que toute grandeur donnée.

Au moyen du résultat précédent, il nous sera facile de démontrer le théorème suivant, dont nous ferons un usage très fréquent dans nos recherches.

„Soient:
\begin{equation*}
\tag*{(2)}
l_1,\quad l_2,\quad l_3,\quad \Ddots{3},\quad l_n,\quad \Ddots{3}
\end{equation*}
\noindent des constantes en nombre infini, positives, différentes de zéro, inégales ou en partie égales; soit encore $f(t)$ une fonction discontinue de la variable positive $t$, qui exprime combien il y a dans la suite (2) de termes dont la valeur ne surpasse pas celle de $t$. Cela posé, si la fonction $f(t)$ peut être mise sous%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{436}{XXVIII}{416}\DHead{416}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}}%
\Folio{L0436}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0436}{416}}%
la forme:
\begin{equation*}
\tag*{(3)}
f(t)=ct+t^{\gamma}\psi(t),
\end{equation*}
\noindent $c$ et $\gamma$ désignant des constantes positives dont la seconde est inférieure à l’unité, et la nouvelle fonction $\psi(t)$, abstraction faite de son signe et quelque grande qu’on y suppose la variable $t$, restant toujours moindre que la constante positive $C$, je dis que la somme:
\begin{equation*}
\tag*{(4)}
\varphi(\varrho)=\frac{1}{l_1^{1+\varrho}}+\frac{1}{l_2^{1+\varrho}}+\frac{1}{l_3^{1+\varrho}}+\Dcdots{3},
\end{equation*}
\noindent dans laquelle $\varrho$ désigne une variable positive, sera telle qu’on aura pour une valeur infiniment petite de $\varrho$:
\begin{equation*}
\tag*{(5)}
\varphi(\varrho)=\frac{c}{\varrho},
\end{equation*}
\noindent c’est-à-dire que le rapport de la somme $\varphi(\varrho)$ à la fraction $\frac{c}{\varrho}$ convergera vers l’unité, lorsque $\varrho$ devient moindre que toute grandeur donnée.“

Le nombre des termes de la suite (2) qui ne surpassent pas l’unité, est limité (ce nombre étant égal à $c+\psi(1)$), et comme parmi ces termes il n’y en a aucun dont la valeur soit zéro, il est évident par la nature de la proposition qu’il s’agit d’établir, que nous pouvons omettre la partie de l’expression $\varphi(\varrho)$, qui correspond à ces termes. Ce qui reste après ce retranchement, étant toujours désigné par $\varphi(\varrho)$, choisissons une constante $\delta$ supérieure à $\frac{1}{1-\gamma}$, et partageons la somme $\varphi(\varrho)$ en une infinité de sommes partielles, en comprenant dans la $m$\textsuperscript{ième} de ces sommes partielles tous les termes qui satisfont à la double condition:
\[
m^{\delta}<l_n\leqq(m+1)^{\delta},
\]
\noindent et par suite à celle-ci:
\[
\frac{1}{m^{\delta(1+\varrho)}}>\frac{1}{l_n^{1+\varrho}}\geqq\frac{1}{(m+1)^{\delta(1+\varrho)}}.
\]
\noindent Le nombre de ces termes sera évidemment:
\[
f((m+1)^{\delta})-f(m^{\delta}).
\]
\noindent La valeur numérique de $t^{\gamma}\psi(t)$, lorsqu’on suppose successivement $t=m^{\delta}$ et $t=(m+1)^{\delta}$, étant inférieure à $C(m+1)^{\gamma\delta}$, on aura ces deux inégalités:
\begin{align*}
f((m+1)^{\delta})-f(m^{\delta})&<c((m+1)^{\delta}-m^{\delta})+2C(m+1)^{\gamma\delta}\\
f((m+1)^{\delta})-f(m^{\delta})&>c((m+1)^{\delta}-m^{\delta})-2C(m+1)^{\gamma\delta}.
\end{align*}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{437}{XXVIII}{417}\DHead{417}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}\DSig{G. Lejeune Dirichlet’s Werke.}{53}}%
\Folio{L0437}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0437}{417}}%
\noindent En combinant ces inégalités avec celles que nous venons d’écrire, on conclura que la somme partielle dont il s’agit, est respectivement inférieure et supérieure aux quantités:
\[
c\,\frac{(m+1)^{\delta}-m^{\delta}}{m^{\delta(1+\varrho)}}+2C\,\frac{(m+1)^{\gamma\delta}}{m^{\delta(1+\varrho)}},\quad c\,\frac{(m+1)^{\delta}-m^{\delta}}{(m+1)^{\delta(1+\varrho)}}-2C\,\frac{(m+1)^{\gamma\delta}}{(m+1)^{\delta(1+\varrho)}}.
\]
Il suit de là qu’on a:
\[
\varphi(\varrho)<c\Dsum\frac{(m+1)^{\delta}-m^{\delta}}{m^{\delta(1+\varrho)}}+2C\Dsum\frac{(m+1)^{\gamma\delta}}{m^{\delta(1+\varrho)}},
\]
le signe $\Dsum$ s’étendant depuis $m=1$ jusqu’à $m=\infty$.

Puisqu’on a en vertu d’un théorème connu:
\[
(m+1)^{\delta}-m^{\delta}=\delta m^{\delta-1}+\frac{\delta(\delta-1)}{2}(m+\varepsilon_m)^{\delta-2},
\]
$\varepsilon_m$ désignant une fraction positive, l’inégalité précédente pourra se mettre sous la forme:
\[
\varphi(\varrho)<c\delta\Dsum\frac{1}{m^{1+\delta\varrho}}+\tfrac{1}{2}c\delta(\delta-1)\Dsum\left(1+\frac{\varepsilon_m}{m}\right)^{\delta}\frac{1}{m^{\delta\varrho}(m+\varepsilon_m)^{2}}+2C\Dsum\left(1+\frac{1}{m}\right)^{\gamma\delta}\frac{1}{m^{\delta(1-\gamma)+\delta\varrho}}.
\]
Or, $\varrho$ devenant infiniment petit, les deux dernières sommes resteront finies, car elles seront constamment inférieures à celles-ci:
\[
\Dsum\left(1+\frac{1}{m}\right)^{\delta}\frac{1}{m^{2}},\quad\Dsum\left(1+\frac{1}{m}\right)^{\gamma\delta}\frac{1}{m^{\delta(1-\gamma)}},
\]
qui le sont elles-mêmes, comme il est facile de le voir au moyen des principes connus, si l’on se rappelle que, d’après la supposition faite sur la constante $\delta$, on a $\delta(1-\gamma)>1$. Quant à la première somme, comme elle a une forme analogue à l’expression (1) considérée plus haut, elle sera évidemment $\frac{1}{\delta\varrho}$, $\varrho$ étant supposé infiniment petit. On voit donc que la limite supérieure de $\varphi(\varrho)$ prend la forme $\frac{c}{\varrho}$, lorsque $\varrho$ devient moindre que toute grandeur donnée, et comme le même raisonnement peut s’appliquer à la limite inférieure et conduit au même résultat, la proposition énoncée se trouve établie.

On pourrait donner au théorème que nous venons de démontrer, beaucoup plus d’étendue, mais comme ce théorème tel que nous l’avons énoncé, suffit aux applications que nous avons en vue, quant à présent, nous ne nous arrêterons pas à cette généralisation qui ne présente d’ailleurs aucune difficulté.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{438}{XXVIII}{418}\DHead{418}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}}%
\Folio{L0438}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0438}{418}}%
Nous aurons encore besoin de deux autres lemmes qui appartiennent, comme le précédent, à l’analyse infinitésimale. Le premier de ces nouveaux lemmes est tellement simple que nous nous contenterons de l’énoncer, sans en donner la démonstration qui est très facile à suppléer.

Tous les points d’un plan infini étant rapportés à deux axes rectangulaires des $x$ et des $y$, concevons dans ce plan une courbe fermée assujettie ou non à une même loi analytique dans toutes ses parties, supposons que les dimensions de cette courbe augmentent de plus en plus et au-delà de toute limite, de manière cependant que la courbe variable reste toujours semblable à elle-même, et désignons par $\sigma$ l’aire également variable à laquelle la courbe sert de contour.

Soient maintenant $a$, $b$, $\alpha$, $\beta$ quatre constantes dont les deux premières ont des valeurs positives, et supposons que l’on construise tous les points dont les coordonnées $x$ et $y$ ont la forme:
\begin{equation*}
\tag*{(6)}
x=av+\alpha,\quad y=bw+\beta,
\end{equation*}
où $v$ et $w$ désignent tous les entiers depuis $-\infty$ jusqu’à $\infty$. Cela posé, si l’on désigne par $F(\sigma)$ le nombre de ces points situés dans l’intérieur de la courbe, on aura évidemment pour des valeurs infinies de $\sigma$:
\[
F(\sigma)=\frac{1}{ab}\,\sigma,
\]
c’est-à-dire que le rapport des deux membres de cette équation convergera vers l’unité lorsque $\sigma$ croît au-delà de toute limite positive. Il est également facile de voir que la différence $F(\sigma)-\frac{\sigma}{ab}$ croîtra moins rapidement que la puissance $\sigma^{\gamma}$, l’exposant $\gamma$ étant supposé $>\frac{1}{2}$. Nous pouvons donc poser:
\begin{equation*}
\tag*{(7)}
F(\sigma)=\frac{1}{ab}\,\sigma+\sigma^{\gamma}\psi(\sigma),
\end{equation*}
où l’on a $\frac{1}{2}<\gamma<1$, et l’on sera assuré que la fonction $\psi(\sigma)$, abstraction faite de son signe, restera toujours moindre qu’une certaine constante finie $C$.

Le dernier des lemmes que nous emprunterons à l’analyse infinitésimale, se rapporte à la théorie des séries. On sait que les séries infinies convergentes sont de deux espèces très différentes, les séries de la première espèce étant convergentes indépendamment des signes dont leurs termes sont affectés, tandis que celles de la seconde ne jouissent de cette propriété que parce que les termes se détruisent en partie par l’opposition de leurs signes.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{439}{XXVIII}{419}\DHead{419}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}\DSig{}{53\textsuperscript{*}}}%
\Folio{L0439}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0439}{419}}%
La convergence d’une série de la première espèce subsiste et sa somme conserve toujours la même valeur, quel que soit l’ordre que l’on établisse entre ses termes. Les séries de la seconde espèce se comportent d’une manière entièrement différente. Une série de cette espèce, convergente pour un certain arrangement de ses termes, peut perdre cette propriété lorsque cet ordre vient à être changé. Il peut arriver aussi que la série soit encore convergente après ce changement, mais que sa somme ait varié en même temps que l’ordre de ses termes. Ces remarques intimement liées à notre sujet, comme on le verra plus loin, ne sont pas sans importance pour d’autres recherches. Il en résulte par exemple et pour le dire en passant, que si l’on parvient à sommer une série qui appartient à la seconde espèce, et que l’on trouve pour la somme de la série une valeur entièrement déterminée, sans que l’ordre dans lequel les termes sont supposés se suivre, entre comme un élément essentiel dans l’analyse dont on fait usage, la méthode de sommation doit renfermer quelque vice caché, ou du moins a besoin d’être complétée par quelque considération qui indique clairement quel est l’arrangement des termes auquel la somme obtenue correspond.

Pour revenir à notre objet, soit $s$ une variable positive et considérons la série dont le terme général est:
\[
c_n\frac{1}{n^{s}},
\]
l’entier $n$ étant susceptible de toutes les valeurs depuis $n=1$ jusqu’à $n=\infty$. Si nous supposons que $c_n$, abstraction faite de son signe, et quel que soit l’indice $n$, soit toujours moindre que la constante $C$, notre série appartiendra à la première espèce tant que l’on aura $s>1$. En posant donc $s=1+\varrho$, $\varrho$ étant une variable positive aussi petite que l’on voudra, la somme:
\[
\psi(1+\varrho)=\Dsum c_n\frac{1}{n^{1+\varrho}}
\]
aura une valeur unique et entièrement indépendante de l’arrangement de ses termes. Concevons maintenant qu’il s’agisse d’obtenir la limite vers laquelle la fonction $\psi(1+\varrho)$, évidemment continue tant que la variable $\varrho$ reste positive, converge lorsque $\varrho$ devient moindre que toute grandeur donnée, en supposant toutefois qu’une pareille limite existe, ce qui peut n’avoir pas lieu. D’après les remarques faites plus haut, on ne serait pas fondé à dire que cette limite%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{440}{XXVIII}{420}\DHead{420}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}}%
\Folio{L0440}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0440}{420}}%
soit exprimée par:
\[
\Dsum c_n\frac{1}{n},
\]
l’ordre des termes étant arbitraire, car il est évident que cette dernière série appartient à la seconde espèce, et n’a par conséquent pas de somme déterminée.

Les suppositions énoncées plus haut étant conservées, soit $k$ un entier positif, et concevons que $c_n$ satisfasse à l’équation:
\begin{equation*}
\tag*{(8)}
c_{n+k}=c_n,
\end{equation*}
ou en d’autres termes, que la suite:
\[
c_1,\quad c_2,\quad\Ddots{3},\quad c_k;\quad c_{k+1},\quad c_{k+2},\quad\Ddots{3},\quad c_{2k};\quad c_{2k+1},\quad\Ddots{3}
\]
soit périodique, le nombre des termes qui composent une période étant égal à $k$. Supposons encore que la somme de ces termes soit zéro, c’est-à-dire que l’on ait:
\begin{equation*}
\tag*{(9)}
c_1+c_2+\Dcdots{3}+c_k=0.
\end{equation*}
Cela étant, je dis que la somme:
\[
\Dsum c_n\frac{1}{n^{1+\varrho}}
\]
qui ne dépend pas de l’ordre des termes, converge vers une limite finie, donnée par l’expression:
\[
\Dsum c_n\frac{1}{n},
\]
où les termes sont supposés se suivre dans l’ordre naturel, c’est-à-dire de manière à ce que les valeurs de $n$ croissent constamment depuis $n=1$ jusqu’à $n=\infty$. Pour démontrer cette assertion, il suffira évidemment de faire voir que la série:
\[
\Dsum c_n\frac{1}{n^{s}},
\]
les termes étant rangés dans l’ordre indiqué, reste convergente et exprime une fonction continue de $s$, depuis $s=\infty$ jusqu’à $s=1$ \textls{inclusivement}. Or il est facile de prouver que cette double propriété subsiste non seulement entre les limites précédentes, mais plus généralement tant que $s$ reste supérieur à zéro. En effet, $h$ étant un entier positif quelconque, exprimons par une intégrale définie la somme des $hk$ premiers termes de la série précédente. Au moyen de%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{441}{XXVIII}{421}\DHead{421}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}}%
\Folio{L0441}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0441}{421}}%
la formule:
\[
\int_0^1 x^{n-1}\log^{s-1}\left(\frac{1}{x}\right)dx=\frac{\varGamma(s)}{n^{s}},
\]
et en ayant égard à l’équation (8), on trouvera pour cette somme:
\[
\frac{1}{\varGamma(s)}\int_0^1\frac{\Dsum c_nx^{n-1}}{1-x^{k}}\log^{s-1}\left(\frac{1}{x}\right)dx-\frac{1}{\varGamma(s)}\int_0^1\frac{\Dsum c_nx^{n-1}}{1-x^{k}}\,x^{hk}\log^{s-1}\left(\frac{1}{x}\right)dx,
\]
le signe sommatoire s’étendant depuis $n=1$ jusqu’à $n=k$. Le polynôme $\Dsum c_nx^{n-1}$ étant divisible par $1-x$, comme on le voit par l’équation (9), la fraction algébrique sous le signe d’intégration reste finie. Soit $K$ la plus grande valeur numérique de cette fraction depuis $x=0$ jusqu’à $x=1$; la seconde intégrale sera donc moindre que:
\[
\frac{K}{\varGamma(s)}\int_0^1 x^{kh}\log^{s-1}\left(\frac{1}{x}\right)dx=\frac{K}{(hk+1)^{s}},
\]
et s’évanouira pour $h=\infty$. Il résulte de là que la série prolongée à l’infini est convergente, et l’on voit avec la même facilité que sa somme exprimée par la première intégrale, est une fonction de $s$, qui varie d’une manière continue avec cette variable tant que l’on a $s>0$.

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 2.
\end{center}

$p$ étant un nombre premier impair, positif ou négatif, et $k$ un entier non-divisible par $p$, qui peut être aussi positif ou négatif, nous désignons avec \textsc{Legendre} par $\Dleg{k}{p}$ l’unité prise avec le signe plus ou avec le signe moins, suivant que $k$ sera ou ne sera pas résidu quadratique relativement à $p$. L’illustre auteur définit le symbole $\Dleg{k}{p}$ comme le reste que donne la puissance $k^{\frac{1}{2}(p-1)}$, lorsqu’on la divise par $p$; la définition précédente, quoique la même au fond, est préférable pour notre objet en ce qu’elle ne suppose pas que $p$ soit un nombre positif. Si nous désignons par $l$ un second entier non-divisible par $p$ et par $q$ un nombre premier impair dont la valeur numérique diffère de celle de $p$, on aura suivant la notation précédente:
\begin{equation*}
\tag*{(1)}
\left\{\begin{array}{c}
\displaystyle\Dleg{k}{p}\Dleg{l}{p}=\Dleg{kl}{p},\quad\Dleg{-1}{p}=(-1)^{\frac{1}{2}(p-1)},\quad\Dleg{2}{p}=(-1)^{\frac{1}{8}(p^{2}-1)},\\[2ex]
\displaystyle\Dleg{q}{p}=\Dleg{p}{q}(-1)^{\frac{1}{2}(p-1)\cdot\frac{1}{2}(q-1)}.
\end{array}\right.
\end{equation*}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{442}{XXVIII}{422}\DHead{422}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}}%
\Folio{L0442}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0442}{422}}%
\noindent Ces équations qui renferment toute la théorie des résidus quadratiques, supposent de plus, la seconde que $p$ est positif, la quatrième que $p$ et $q$ n’ont pas simultanément le signe négatif.

Les entiers $k$ et $P$, positifs ou négatifs, n’ayant pas de diviseur commun, et le second $P$, que nous supposons impair, étant décomposé en ses facteurs simples $p$, $p'$, $p''$, \Ddots{3} égaux ou inégaux, de sorte que $P=pp'p''\Ddots{3}$, nous aurons souvent à distinguer si ceux des nombres premiers $p$, $p'$, $p''$, \Ddots{3} à l’égard desquels $k$ est non-résidu quadratique, sont en nombre pair ou impair, ou ce qui est la même chose, si le produit:
\[
\Dleg{k}{p}\Dleg{k}{p'}\Dleg{k}{p''}\Dcdots{3}
\]
\noindent a la valeur $+1$ ou $-1$. M. \textsc{Jacobi} a proposé d’étendre la notation de \textsc{Legendre} à de semblables produits et d’écrire:
\[
\Dleg{k}{P}=\Dleg{k}{p}\Dleg{k}{p'}\Dleg{k}{p''}\Dcdots{4}
\]
\noindent Comme cette généralisation de la notation de \textsc{Legendre}, dont l’illustre géomètre que je viens de citer, a fait des applications ingénieuses\DMark{*)}\PrintNote{L0442-1}{422}{\DMark{*)}\, Compte rendu des séances de l’Académie de Berlin, Oct. 1837.}, est très propre à simplifier les formules et à abréger les démonstrations, nous l’adopterons dans ce qui suivra. On aura suivant cette notation:
\begin{equation*}
\left\{
\begin{gathered}
\Dleg{k}{P}\Dleg{l}{P}=\Dleg{kl}{P},\quad\Dleg{k}{P}\Dleg{k}{Q}=\Dleg{k}{PQ},\quad\Dleg{-1}{P}=(-1)^{\frac{1}{2}(P-1)},\\
\Dleg{2}{P}=(-1)^{\frac{1}{8}(P^2-1)},\quad\Dleg{Q}{P}=\Dleg{P}{Q}(-1)^{\frac{1}{2}(P-1)\cdot\frac{1}{2}(Q-1)},
\end{gathered}
\right.
\tag*{(2)}
\end{equation*}
\noindent en supposant que les entiers $k$ et $l$ n’ont pas de diviseur commun avec les nombres impairs $P$ et $Q$, que $P$ est positif dans la troisième, et enfin que $P$ et $Q$ sont premiers entre eux et n’ont pas simultanément le signe négatif dans la dernière de ces équations. Toutes ces équations sont ou évidentes ou se déduisent facilement des relations (1), et il serait d’autant plus inutile de nous arrêter à les démontrer que les théorèmes qu’elles expriment se trouvent déjà, à la notation près, dans l’ouvrage de M. \textsc{Gauss} art. 133. Pour éviter des distinctions inutiles il conviendra de ne pas exclure le cas où $P$ dans le symbole $\Dleg{k}{P}$ a la valeur $\pm1$, en supposant $\Dleg{k}{\pm1}=1$. Il est évident que cette%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{443}{XXVIII}{423}\DHead{423}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}}%
\Folio{L0443}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0443}{423}}%
nouvelle convention est compatible avec les équations précédentes, et qu’en l’adoptant, la troisième de ces équations se trouvera comprise dans la cinquième et répondra à $Q=-1$.

Nous terminerons ce paragraphe, en posant les équations évidentes qui suivent, et dans lesquelles $k$ et $l$ désignent des nombres impairs et $\delta$ la valeur $\pm1$:
\begin{equation*}
\delta^{\frac{1}{2}(k-1)}\delta^{\frac{1}{2}(l-1)}=\delta^{\frac{1}{2}(kl-1)},\quad\delta^{\frac{1}{8}(k^2-1)}\delta^{\frac{1}{8}(l^2-1)}=\delta^{\frac{1}{8}((kl)^2-1)}.
\tag*{(3)}
\end{equation*}

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 3.
\end{center}

Nous avons maintenant à rappeler quelques résultats connus qui se rapportent à la théorie des formes quadratiques. En désignant par $D$ un entier positif ou négatif (le cas de $D=0$ sera excepté), nous appellerons avec M. \textsc{Gauss} forme du déterminant $D$, toute expression comme:
\[
ax^2+2bxy+cy^2,
\]
\noindent $a$, $b$, $c$ étant des entiers donnés, liés entre eux par la condition $b^2-ac=D$, et $x$ et $y$ désignant des entiers indéterminés. Lorsque le déterminant $D$ est un nombre négatif, les coefficients extrêmes seront toujours de même signe. Nous ne considérons, dans ce cas, que les formes pour lesquelles ce signe est $+$, c’est-à-dire les formes qui n’expriment que des nombres positifs. M. \textsc{Gauss} range les formes qui appartiennent à un même déterminant en différents ordres, en comprenant dans un même ordre toutes celles pour lesquelles le plus grand diviseur commun de $a$, $b$, $c$ a la même valeur. Nous supposerons toujours qu’un pareil diviseur n’existe pas ou plutôt qu’il est égal à l’unité, les autres cas pouvant être immédiatement ramenés à celui-ci. Les formes dont il s’agit et dont l’ensemble forme l’ordre appelé primitif, peuvent elles-mêmes présenter deux cas. Il peut arriver que $a$ et $c$ soient simultanément pairs ou que cette condition n’ait pas lieu. Dans le second de ces cas, les formes constituent ce que M. \textsc{Gauss} appelle l’ordre proprement primitif, l’autre cas étant celui de l’ordre improprement primitif. Quand nous parlerons de formes quadratiques sans autre désignation, nous sous-entendrons toujours que ces formes appartiennent à l’ordre proprement primitif. On sait d’ailleurs que l’ordre improprement primitif n’existe que lorsqu’on a $D\equiv1\Dmod{4}$.

Deux formes:
\[
ax^2+2bxy+cy^2,\quad a'x'^2+2b'x'y'+c'y'^2
\]
\noindent étant telles que la première se change dans la seconde, au moyen de la%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{444}{XXVIII}{424}\DHead{424}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}}%
\Folio{L0444}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0444}{424}}%
substitution:
\[
x=\alpha x'+\beta y',\quad y=\gamma x'+\delta y',
\]
\noindent où l’on a:
\[
\alpha\delta-\beta\gamma=\pm1,
\]
\noindent sont dites équivalentes et cette équivalence est appelée propre ou impropre, suivant que le signe supérieur ou le signe inférieur a lieu. Cette distinction que M. \textsc{Gauss} a introduite dans la théorie des formes quadratiques, et qui est analogue à celle que l’on fait en géométrie entre l’égalité par superposition et l’égalité par symétrie\DMark{*)}\PrintNote{L0444-1}{424}{\DMark{*)}\, On peut consulter sur cette analogie remarquable un article que M. \textsc{Gauss} a inséré dans les annonces littéraires de Gottingue et dans lequel l’illustre auteur, après avoir rendu compte d’un ouvrage de M. \textsc{Seeber} sur les formes quadratiques à trois indéterminées, entre dans des détails très intéressants, sur la manière dont on peut représenter géométriquement les propriétés des formes du second degré qui renferment deux ou trois entiers indéterminés.\DMark{\textsuperscript{1})}}\PrintNote{L0444-2}{424}{\DMark{\textsuperscript{1})}\, Gauss’ Werke, Band II, S. 188--196.\quad K.}, a beaucoup d’importance en ce qu’elle conserve à la théorie des formes du second degré une simplicité que cette théorie n’aurait pas, à beaucoup près, si l’on n’y avait pas égard. Nous n’aurons pas à considérer l’équivalence impropre; en disant donc simplement que deux formes sont équivalentes, nous sous-entendrons toujours qu’il s’agit de l’équivalence propre.

Les formes (positives et proprement primitives) dont le déterminant est un nombre donné $D$, et qui sont toujours en nombre infini, peuvent se distribuer en un nombre limité de classes, en plaçant deux formes dans la même classe ou dans des classes différentes suivant que ces formes sont ou ne sont pas équivalentes. Si l’on prend dans chaque classe l’une quelconque des formes qui la composent, on aura ce que nous appellerons le système complet des formes différentes, ou plus simplement, les formes différentes du déterminant $D$. Ce système étant construit, il est évident que toute forme dont le déterminant est $D$, aura toujours son équivalente et n’en aura qu’une dans ce système. Il est également facile de voir que si l’on construit un système semblable pour l’ordre des formes improprement primitives, ce nouveau système jouira de la même propriété relativement à toute forme qui appartient au même ordre.

Les formes différentes qui correspondent au déterminant quelconque $D$, sont divisées par M. \textsc{Gauss} en genres, qui sont analogues à ce que \textsc{Legendre} appelle groupes de diviseurs quadratiques. La différence qui existe à cet égard entre les illustres géomètres que je viens de citer, tient uniquement à ce que \textsc{Legendre} exclut les déterminants qui ont des diviseurs carrés, ce que M. \textsc{Gauss}%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{445}{XXVIII}{425}\DHead{425}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}\DSig{G. Lejeune Dirichlet’s Werke.}{54}}%
\Folio{L0445}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0445}{425}}%
ne fait pas et ce que nous ne ferons pas non plus, la considération des déterminants de cette espèce étant indispensable dans différentes recherches. Voici maintenant les principes très faciles à établir, sur lesquels repose la division en genres. (Disq. arithm. art. 229 et suivants.)

I. Si $l$ est un nombre premier impair qui divise $D$, les entiers $m$, non-divisibles par $l$, qui peuvent être représentés par une même forme ayant $D$ pour déterminant, sont ou tous tels que $\Dleg{m}{l}=1$, ou tous tels que $\Dleg{m}{l}=-1$.

II. Lorsqu’on a $D\equiv3\Dmod{4}$, les nombres impairs $m$ susceptibles d’être représentés par la même forme, sont ou tous tels que $(-1)^{\frac{1}{2}(m-1)}=1$, ou tous tels que $(-1)^{\frac{1}{2}(m-1)}=-1$.

III. Lorsqu’on a $D\equiv2\Dmod{8}$, les nombres impairs $m$ susceptibles d’être représentés par la même forme, sont ou tous tels que $(-1)^{\frac{1}{8}(m^2-1)}=1$, ou tous tels que $(-1)^{\frac{1}{8}(m^2-1)}=-1$.

IV. Lorsqu’on a $D\equiv6\Dmod{8}$, les nombres impairs $m$ susceptibles d’être représentés par la même forme, sont ou tous tels que $(-1)^{\frac{1}{2}(m-1)+\frac{1}{8}(m^2-1)}=1$, ou tous tels que $(-1)^{\frac{1}{2}(m-1)+\frac{1}{8}(m^2-1)}=-1$.

V. Lorsqu’on a $D\equiv4\Dmod{8}$, les nombres impairs $m$ susceptibles d’être représentés par la même forme, sont ou tous tels que $(-1)^{\frac{1}{2}(m-1)}=1$, ou tous tels que $(-1)^{\frac{1}{2}(m-1)}=-1$.

VI. Lorsqu’on a $D\equiv0\Dmod{8}$, les nombres impairs $m$ susceptibles d’être représentés par la même forme, sont tous exclusivement contenus dans l’une de ces quatre formes $8\mu+1$, $3$, $5$, $7$, ou ce qui revient au même, on a à la fois $(-1)^{\frac{1}{2}(m-1)}=\pm1$, $(-1)^{\frac{1}{8}(m^2-1)}=\pm1$, chacun des deux signes ambigus restant invariable pour la même forme.

Toute propriété de la nature de celles exprimées dans les énoncés précédents, est ce que M. \textsc{Gauss} appelle un caractère particulier de la forme à laquelle cette propriété appartient. C’est ainsi que les caractères particuliers de la forme $5x^2+4xy+14y^2$, dont le déterminant est $-66=-2\pdot3\pdot11$, sont contenus dans les équations:
\[
\Dleg{m}{3}=-1,\quad\Dleg{m}{11}=1,\quad(-1)^{\frac{1}{2}(m-1)+\frac{1}{8}(m^2-1)}=-1.
\]

L’ensemble des caractères particuliers d’une forme constitue son caractère complet, et la distribution des formes en genres consiste à rapporter au%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{446}{XXVIII}{426}\DHead{426}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}}%
\Folio{L0446}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0446}{426}}%
même genre les formes qui ont le même caractère complet, et à des genres différents celles dont les caractères complets sont différents. Quant au nombre des genres différents, ou ce qui est la même chose, des caractères complets différents, il est, généralement parlant, moindre que celui des combinaisons que l’on peut former avec les caractères particuliers différents, puisqu’il existe toujours, à l’exception d’un cas singulier, une relation entre les caractères particuliers qui conviennent à la même forme quadratique, relation qui dérive des théorèmes (2) du paragraphe précédent. Pour voir en quoi consiste cette relation, soit $S^2$ le plus grand carré qui divise $D$, et désignons par $P$ ou par $2P$ le quotient $\frac{D}{S^2}$, suivant qu’il est impair ou pair. Nous aurons donc selon ces deux cas:
\[
D=PS^2,\quad\text{ou}\quad D=2PS^2,
\]
\noindent et le nombre impair $P$ étant décomposé en ses facteurs simples $p$, $p'$, $p''$, \Ddots{3}:
\[
P=pp'p''\Ddots{3},
\]
\noindent ces facteurs seront tous inégaux. Si nous considérons maintenant une forme quelconque, appartenant à l’ordre proprement primitif et ayant $D$ pour déterminant, on pourra toujours attribuer aux indéterminées $x$ et $y$ des valeurs premières entre elles et telles que la valeur correspondante $m$ de la forme soit positive, impaire et première à $D$. Cela étant, $D$ sera résidu quadratique relativement à $m$ et par suite aussi à l’égard de tous les facteurs simples de $m$. (Disq. arithm. art. 154.) On aura donc $\Dleg{D}{m}=1$, et par conséquent suivant les deux cas que nous venons de distinguer:
\[
\Dleg{P}{m}=1,\quad\text{ou}\quad\Dleg{2P}{m}=\Dleg{2}{m}\Dleg{P}{m}=1.
\]
\noindent D’un autre côté, $m$ étant positif, il résulte des équations (2) \S.~2:
\[
\Dleg{P}{m}=\Dleg{m}{P}(-1)^{\frac{1}{2}(P-1)\cdot\frac{1}{2}(m-1)}.
\]
\noindent Si l’on remarque maintenant que la puissance $(-1)^{\frac{1}{2}(P-1)\cdot\frac{1}{2}(m-1)}$ est équivalente à $1$, ou à $(-1)^{\frac{1}{2}(m-1)}$, suivant que $P\equiv1$, ou $P\equiv3\Dmod{4}$, et que l’on écrive $\Dleg{m}{p}\Dleg{m}{p'}\Ddots{3}$ à la place de $\Dleg{m}{P}$, et $(-1)^{\frac{1}{8}(m^2-1)}$ à la place de $\Dleg{2}{m}$, on aura ces résultats:%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{447}{XXVIII}{427}\DHead{427}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}\DSig{}{54\textsuperscript{*}}}%
\Folio{L0447}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0447}{427}}%
\[
\begin{array}{@{}r@{\;\;}l@{}}
D=\phantom{2}PS^2, & \left\{\begin{array}{@{}l@{\qquad}r@{}}
P\equiv1\Dmod{4}, & \Dleg{m}{p}\Dleg{m}{p'}\Dcdots{3}=1,\\[2ex]
P\equiv3\Dmod{4}, & (-1)^{\frac{1}{2}(m-1)}\Dleg{m}{p}\Dleg{m}{p'}\Dcdots{3}=1,
\end{array}\right.\\[5ex]
D=2PS^2, & \left\{\begin{array}{@{}l@{\qquad}r@{}}
P\equiv1\Dmod{4}, & (-1)^{\frac{1}{8}(m^2-1)}\Dleg{m}{p}\Dleg{m}{p'}\Dcdots{3}=1,\\[2ex]
P\equiv3\Dmod{4}, & (-1)^{\frac{1}{2}(m-1)+\frac{1}{8}(m^2-1)}\Dleg{m}{p}\Dleg{m}{p'}\Dcdots{3}=1.
\end{array}\right.
\end{array}
\]
Quant aux caractères particuliers qui n’entrent pas dans ces relations, il n’existe aucune condition à leur égard, ou pour parler plus exactement et pour ne pas aller au delà de ce qui a été démontré, il ne résulte aucune condition qui les concerne, des théorèmes (2) \S. 2 dont nous venons de faire usage. Au moyen des résultats précédents et des théorèmes énoncés plus haut, il sera facile de former le tableau suivant qui pourra servir dans chaque cas à faire l’énumération complète des genres différents qui répondent au déterminant $D$, et dans lequel:
\[
r,\quad r',\quad r'',\quad \Ddots{3}
\]
désignent les nombres premiers impairs inégaux qui divisent $D$ sans diviser $P$.

\begin{center}
\textls{Premier cas.}\quad $D=PS^2$,\quad $P\equiv1\Dmod{4}$.
\end{center}
\[
\begin{array}{l|r|r}
S\equiv1\Dmod{2}, & \Dleg{m}{p},\ \Dleg{m}{p'},\ \Ddots{3} & \Dleg{m}{r},\ \Dleg{m}{r'},\ \Ddots{3}\\[1ex]
S\equiv2\Dmod{4}, & \Dleg{m}{p},\ \Dleg{m}{p'},\ \Ddots{3} & (-1)^{\frac{1}{2}(m-1)},\ \Dleg{m}{r},\ \Dleg{m}{r'},\ \Ddots{3}\\[1ex]
S\equiv0\Dmod{4}, & \Dleg{m}{p},\ \Dleg{m}{p'},\ \Ddots{3} & (-1)^{\frac{1}{2}(m-1)},\ (-1)^{\frac{1}{8}(m^2-1)},\ \Dleg{m}{r},\ \Dleg{m}{r'},\ \Ddots{3}
\end{array}
\]
\begin{center}
\textls{Second cas.}\quad $D=PS^2$,\quad $P\equiv3\Dmod{4}$.
\end{center}
\[
\begin{array}{l|r|r}
S\equiv1\Dmod{2}, & (-1)^{\frac{1}{2}(m-1)},\ \Dleg{m}{p},\ \Dleg{m}{p'},\ \Ddots{3} & \Dleg{m}{r},\ \Dleg{m}{r'},\ \Ddots{3}\\[1ex]
S\equiv2\Dmod{4}, & (-1)^{\frac{1}{2}(m-1)},\ \Dleg{m}{p},\ \Dleg{m}{p'},\ \Ddots{3} & \Dleg{m}{r},\ \Dleg{m}{r'},\ \Ddots{3}\\[1ex]
S\equiv0\Dmod{4}, & (-1)^{\frac{1}{2}(m-1)},\ \Dleg{m}{p},\ \Dleg{m}{p'},\ \Ddots{3} & (-1)^{\frac{1}{8}(m^2-1)},\ \Dleg{m}{r},\ \Dleg{m}{r'},\ \Ddots{3}
\end{array}
\]
\begin{center}
\textls{Troisième cas.}\quad $D=2PS^2$,\quad $P\equiv1\Dmod{4}$.
\end{center}
\[
\begin{array}{l|r|r}
S\equiv1\Dmod{2}, & (-1)^{\frac{1}{8}(m^2-1)},\ \Dleg{m}{p},\ \Dleg{m}{p'},\ \Ddots{3} & \Dleg{m}{r},\ \Dleg{m}{r'},\ \Ddots{3}\\[1ex]
S\equiv0\Dmod{2}, & (-1)^{\frac{1}{8}(m^2-1)},\ \Dleg{m}{p},\ \Dleg{m}{p'},\ \Ddots{3} & (-1)^{\frac{1}{2}(m-1)},\ \Dleg{m}{r},\ \Dleg{m}{r'},\ \Ddots{3}
\end{array}
\]%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{448}{XXVIII}{428}\DHead{428}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}}%
\Folio{L0448}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0448}{428}}%
\begin{center}
\textls{Quatrième cas.}\quad $D=2PS^2$,\quad $P\equiv3\Dmod{4}$.
\end{center}
\[
\begin{array}{l|r|r}
S\equiv1\Dmod{2}, & (-1)^{\frac{1}{2}(m-1)+\frac{1}{8}(m^2-1)},\ \Dleg{m}{p},\ \Dleg{m}{p'},\ \Ddots{3} & \Dleg{m}{r},\ \Dleg{m}{r'},\ \Ddots{3}\\[1ex]
S\equiv0\Dmod{2}, & (-1)^{\frac{1}{2}(m-1)},\ (-1)^{\frac{1}{8}(m^2-1)},\ \Dleg{m}{p},\ \Dleg{m}{p'},\ \Ddots{3} & \Dleg{m}{r},\ \Dleg{m}{r'},\ \Ddots{4}
\end{array}
\]

Pour énumérer les caractères complets, c’est-à-dire les genres différents pouvant avoir lieu pour un déterminant donné, il faudra écrire toutes les expressions qui forment la ligne horizontale relative au déterminant donné dans ce tableau, les unes à la suite des autres, après avoir égalé chaque expression à $\pm1$, et varier ensuite les signes ambigus de toutes les manières possibles, en s’assujettissant toutefois à la condition que les seconds membres de celles de ces équations qui répondent à la première partie de la ligne horizontale, doivent donner 1 pour produit, cette condition coïncidant avec celle dont la nécessité a été établie plus haut. Soit, par exemple, $D=2\pdot3\pdot5^2$. Ce déterminant se rapportant à la première subdivision du quatrième cas, on aura ces 4 caractères complets:
\begingroup\small
\[
\begin{array}{@{}l@{\;\;}l@{\;\;}l@{\;\;}l@{\;\;}l@{\;\;}l@{}}
(-1)^{\frac{1}{2}(m-1)+\frac{1}{8}(m^2-1)}=1, & \Dleg{m}{3}=1, & \Dleg{m}{5}=1; & (-1)^{\frac{1}{2}(m-1)+\frac{1}{8}(m^2-1)}=1, & \Dleg{m}{3}=1, & \Dleg{m}{5}=-1;\\[2ex]
(-1)^{\frac{1}{2}(m-1)+\frac{1}{8}(m^2-1)}=-1, & \Dleg{m}{3}=-1, & \Dleg{m}{5}=1; & (-1)^{\frac{1}{2}(m-1)+\frac{1}{8}(m^2-1)}=-1, & \Dleg{m}{3}=-1, & \Dleg{m}{5}=-1.
\end{array}
\]
\endgroup
Suivant la notation de M. \textsc{Gauss}, ces genres seraient caractérisés comme il suit:
\[
\begin{array}{@{}l@{\qquad}l@{}}
1\ \text{et}\ 3,\ 8;\ \ R3;\ \ R5{:} & 1\ \text{et}\ 3,\ 8;\ \ R3;\ \ N5;\\
5\ \text{et}\ 7,\ 8;\ \ N3;\ \ R5; & 5\ \text{et}\ 7,\ 8;\ \ N3;\ \ N5.
\end{array}
\]

Il importe de remarquer que les considérations précédentes ne prouvent nullement que les genres compatibles avec la condition énoncée, existent réellement; on peut en conclure seulement qu’il ne saurait y en avoir d’autres. Quant à la question de savoir 1\textsuperscript{o}. si pour chaque déterminant il y a réellement des formes qui appartiennent à chacun des genres ainsi énumérés, et 2\textsuperscript{o}. de quelle manière les formes différentes se distribuent entre les genres, qui ont une existence réelle, c’est une question très difficile qui forme l’un des principaux objets de la seconde partie de la 5\textsuperscript{ième} section de l’ouvrage de M. \textsc{Gauss}, et dont nous donnerons aussi plus bas la solution au moyen de nos principes.

Nous ferons encore observer, avant d’aller plus loin, que si l’on désigne par $\lambda$ le nombre des expressions contenues dans la même ligne horizontale du tableau précédent, le nombre des genres énumérés de la manière indiquée sera%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{449}{XXVIII}{429}\DHead{429}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}}%
\Folio{L0449}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0449}{429}}%
évidemment exprimé par $2^{\lambda-1}$. Il n’y a qu’une seule exception à cette règle générale, exception qui a lieu lorsque la première partie de la ligne qui est assujettie à une condition dont l’effet est de réduire le nombre des combinaisons de moitié, n’existe pas. En jetant les yeux sur le tableau, on voit de suite que cela ne peut arriver que lorsque le déterminant se trouve compris dans le premier cas, et qu’en même temps $P$ ne contient aucun facteur premier $p$, $p'$, \Ddots{4} Comme l’on a alors d’une part $P\equiv1\Dmod{4}$ et de l’autre $P=\pm1$, et par suite $P=1$, on voit que ce cas n’a lieu que lorsque le déterminant est un carré positif, et que le nombre des genres est alors égal à $2^{\lambda}$.

Tout ce qui précède, est relatif aux formes proprement primitives. Il nous reste à considérer le cas des formes appartenant à l’ordre improprement primitif, et qui ne peuvent représenter que des nombres pairs. Ce cas ne peut avoir lieu que lorsqu’on a $D\equiv1\Dmod{4}$, et par suite $P\equiv1\Dmod{4}$, $S\equiv1\Dmod{2}$. Si l’on désigne par $m$ un entier positif, impair et premier à $D$, dont le double puisse être exprimé par une pareille forme, on formera sans peine le tableau qui suit, et dont l’usage est entièrement semblable à celui du tableau donné plus haut:
\[
\begin{gathered}
D=PS^2,\quad P\equiv1\Dmod{4},\quad S\equiv1\Dmod{2},\\
\begin{array}{r|l}
\Dleg{m}{p},\ \Dleg{m}{p'},\ \Ddots{3} & \Dleg{m}{r},\ \Dleg{m}{r'},\ \Ddots{4}
\end{array}
\end{gathered}
\]

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 4.
\end{center}

Nous avons maintenant à examiner sous quelles conditions et de combien de manières différentes un nombre $m$ que je suppose positif, impair et premier à $D$, ou son double, peut être représenté par les formes du déterminant $D$, en supposant que les valeurs positives ou négatives que l’on attribuera à cet effet aux indéterminées $x$ et $y$, doivent être premières entre elles. Pour qu’une telle représentation soit possible, il faut que $D$ soit résidu quadratique relativement à $m$ ou à $2m$ (Disq. arithm. 154), conditions dont la seconde ne diffère pas de la première. Or, pour que $D$ soit résidu quadratique par rapport à $m$, il faut et il suffit qu’on ait pour chacun des diviseurs simples $f$ de $m$ (art. 105):
\begin{equation*}
\Dleg{D}{f}=1.
\tag*{(1)}
\end{equation*}
En supposant $f$ positif, et distinguant comme dans le paragraphe précédent, les%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{450}{XXVIII}{430}\DHead{430}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}}%
\Folio{L0450}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0450}{430}}%
quatre cas suivants que le déterminant $D$ peut présenter:
\[
D=PS^2,\ \ P\equiv1\ \ \text{ou}\ \ 3\Dmod{4},\quad D=2PS^2,\ \ P\equiv1\ \ \text{ou}\ \ 3\Dmod{4},
\]
la condition dont il s’agit, pourra être remplacée, en vertu des théorèmes (2) \S. 2 et selon les quatre cas, par l’une de celles-ci:
\begin{equation*}
\Dleg{f}{P}=1,\ (-1)^{\frac{1}{2}(f-1)}\Dleg{f}{P}=1,\ (-1)^{\frac{1}{8}(f^2-1)}\Dleg{f}{P}=1,\ (-1)^{\frac{1}{2}(f-1)+\frac{1}{8}(f^2-1)}\Dleg{f}{P}=1.
\tag*{(2)}
\end{equation*}

Cela posé, soit:
\begin{equation*}
ax^2+2bxy+cy^2,\quad a'x^2+2b'xy+c'y^2,\quad \Ddots{3}
\tag*{(3)}
\end{equation*}
le système complet des formes différentes (proprement primitives) ayant pour déterminant le nombre négatif $D$, et voyons combien de fois le nombre $m$ dont tout diviseur simple $f$ est supposé satisfaire à la condition (1), peut être représenté de la manière indiquée, par la totalité de ces formes. Si nous désignons par $\mu$ le nombre des diviseurs premiers inégaux $f$ de $m$, la congruence:
\[
z^2\equiv D\Dmod{m}
\]
aura autant de racines différentes qu’il y aura d’unités dans la puissance $2^{\mu}$ (art. 105). Soient:
\[
l,\quad l',\quad l'',\quad \Ddots{3}
\]
ces racines et cherchons, d’après les préceptes de l’art. 180, les représentations qui appartiennent à chacune de ces racines. Pour obtenir celles qui se rapportent à $z=l$, il faudra voir si parmi les formes (3) il y en a une qui soit équivalente à celle-ci:
\[
mx^2+2lxy+\frac{l^2-D}{m}\,y^2.
\]
Or, $m$ étant impair et premier à $D$, cette dernière sera proprement primitive, et aura donc toujours son équivalente dans le système (3), par laquelle $m$ pourra être représenté de deux manières. Le même raisonnement pouvant s’appliquer à toutes les autres racines $l'$, $l''$, \Ddots{3}, on voit que $m$ peut être représenté par la totalité des formes (3) d’autant de manières différentes qu’il y a d’unités dans la puissance $2^{\mu+1}$, deux représentations étant considérées comme différentes lorsqu’elles se font par des formes différentes ou lorsqu’ayant lieu par la même forme, et désignant par $x$, $y$ et par $x'$, $y'$ les valeurs simultanées des indéterminées, on n’a pas à la fois $x=x'$, et $y=y'$.

Si le système complet (3) est celui de l’ordre improprement primitif, et si en même temps le nombre qu’il s’agit de représenter par ces formes, est%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{451}{XXVIII}{431}\DHead{431}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}}%
\Folio{L0451}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0451}{431}}%
$2m$, on arrive à la même conclusion. Il suffit de remarquer que le nombre des racines de la congruence $z^2\equiv D\Dmod{2m}$ est également $2^{\mu}$, et que l’une quelconque de ces racines étant désignée par $l$, la forme:
\[
2mx^2+2lxy+\frac{l^2-D}{2m}\,y^2
\]
sera improprement primitive. C’est ce qui résulte de ce que $m$ est impair et premier à $D$, et de ce que, $l^2$ et $D$ étant de la forme $4\nu+1$, le coefficient de $y^2$ est pair. Nous avons donc ce théorème dans lequel les deux cas sont réunis dans le même énoncé:

\begin{center}
\textls{Théorème I.}
\end{center}

Soient:
\[
ax^2+2bxy+cy^2,\quad a'x^2+2b'xy+c'y^2,\quad \Ddots{3}
\]
les formes proprement (improprement) primitives différentes, ayant l’entier négatif $D$ pour déterminant; soit encore $m$ un nombre positif, impair et premier à $D$, dont tous les diviseurs simples $f$ satisfont à celle des conditions (2), qui se rapporte au nombre donné $D$, et désignons par $\mu$ le nombre des facteurs simples inégaux de $m$. Cela posé, je dis que, si les indéterminées $x$ et $y$ sont assujetties à n’avoir pas de diviseur commun, l’entier $m$ ($2m$) sera toujours représenté par la totalité de ces formes, d’autant de manières différentes qu’il y a d’unités dans la puissance $2^{\mu+1}$.

\textls{Remarque.} Le théorème précédent est sujet à deux exceptions, dont la première a lieu lorsqu’on a $D=-1$, la seconde lorsqu’on a $D=-3$, et qu’il s’agit des formes de l’ordre improprement primitif. Il résulte de l’article déjà cité de l’ouvrage de M. \textsc{Gauss}, que le nombre des représentations est respectivement dans ces cas $2^{\mu+2}$ ou $3\pdot2^{\mu+1}$.

Pour établir le théorème que nous allons énoncer, et qui se rapporte au cas où $D$ est un nombre positif (\textit{non-carré})\DMark{*)}\PrintNote{L0451-1}{431}{\DMark{*)}\, Les formes dont le déterminant est un carré positif, et qui se décomposent toujours en deux facteurs linéaires, ne sont pas de véritables formes quadratiques. Par cette raison nous les exclurons toujours dans ce qui va suivre.}, il n’y aura rien à changer aux considérations précédentes, si ce n’est qu’au lieu de s’appuyer sur l’art. 180 des Disq. arithm., il faudra recourir à l’art. 205 du même ouvrage. Pour réunir le cas des formes proprement primitives et celui des formes improprement primitives dans un énoncé commun, nous avons fait usage de la lettre $\omega$, par laquelle il faut entendre le nombre 1 ou 2 selon ces deux cas.%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{452}{XXVIII}{432}\DHead{432}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}}%
\Folio{L0452}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0452}{432}}%
\begin{center}\textls{Théorème} II.\end{center}

Soient:
\[
ax^2+2bxy+cy^2,\quad a'x^2+2b'xy+c'y^2,\quad \Ddots{3}
\]
les formes proprement (improprement) primitives différentes ayant l’entier positif $D$ pour déterminant; soit encore $m$ un nombre positif, impair et premier à $D$, dont tous les facteurs simples $f$ satisfont à celle des conditions (2) qui se rapporte au nombre donné $D$, et désignons par $\mu$ le nombre des facteurs simples inégaux de $m$. Cela posé, et les indéterminées $x$ et $y$ étant assujetties à n’avoir pas de diviseur commun, je dis que les représentations de $\omega m$ par la totalité de ces formes pourront toujours être distribuées en $2^\mu$ groupes distincts, en comprenant dans un même groupe deux représentations telles que:
\[
ax^2+2bxy+cy^2=\omega m,\quad ax'^2+2bx'y'+cy'^2=\omega m,
\]
qui se font par la même forme quadratique, et dans lesquelles les valeurs $x$, $y$ et $x'$, $y'$ des indéterminées sont liées entre elles par les équations:
\[
x=\frac{1}{\omega}(x't-(bx'+cy')u),\quad y=\frac{1}{\omega}(y't+(ax'+by')u),
\]
$t$ et $u$ désignant des entiers quelconques positifs ou négatifs tels qu’on ait:
\begin{equation*}
t^2-Du^2=\omega^2.\tag*{(4)}
\end{equation*}

[On peut remarquer que cet énoncé, si l’on y supprimait la condition que $D$ doit être positif, resterait exact et comprendrait alors le théorème I avec ses deux exceptions. En effet, $D$ étant supposé négatif, l’équation (4) n’a en général que ces deux solutions $t=\pm\omega$, $u=0$, ce qui donne deux représentations pour chaque groupe, de sorte que le nombre total des représentations, fini dans ce cas, devient $2^{\mu+1}$ comme dans le théorème I. Il n’y a exception que lorsqu’on a ou $D=-1$, $\omega=1$; ou $D=-3$, $\omega=2$, auxquels cas le nombre des solutions de l’équation (4) est respectivement 4 ou 6, ce qui s’accorde avec les exceptions indiquées plus haut. Mais tout en faisant remarquer ce que le cas de $D$ positif et celui de $D$ négatif ont de commun, comme sous d’autres rapports ces deux cas sont très différents et doivent être traités séparément, nous avons cru devoir donner deux énoncés distincts, pour pouvoir appliquer plus facilement les résultats précédents que nous aurons souvent à employer.]

Il est facile de voir que les représentations, ou ce qui est la même chose,%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{453}{XXVIII}{433}\DHead{433}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}\DSig{G. Lejeune Dirichlet’s Werke.}{55}}%
\Folio{L0453}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0453}{433}}%
les solutions de l’équation:
\begin{equation*}
ax^2+2bxy+cy^2=\omega m,\tag*{(5)}
\end{equation*}
qui appartiennent au même groupe, peuvent toujours se déduire toutes de l’une quelconque d’entre elles, $x=\alpha$, $y=\gamma$, au moyen des formules:
\begin{equation*}
x=\frac{1}{\omega}(\alpha t-(b\alpha+c\gamma)u),\quad y=\frac{1}{\omega}(\gamma t+(a\alpha+b\gamma)u),\tag*{(6)}
\end{equation*}
en attribuant à $t$ et $u$ toutes les valeurs entières, tant positives que négatives, qui satisfont à l’équation (4).

Nous allons faire voir maintenant qu’il existe certaines limites très simples entre lesquelles se trouve toujours comprise une de ces solutions en nombre infini, et entre lesquelles il ne saurait y en avoir plus d’une. Pour éviter des distinctions inutiles à notre objet, nous supposerons que dans chacune des formes données:
\[
ax^2+2bxy+cy^2,\quad a'x^2+2b'xy+c'y^2,\quad \Ddots{3}
\]
les coefficients de $x^2$ et de $xy$ sont positifs, et que celui de $y^2$ est négatif. On s’assure facilement de la légitimité de cette supposition; il suffit de remarquer que parmi les formes qui composent une même classe, et entre lesquelles nous pouvons en choisir une à volonté, pour construire ce que nous avons appelé le système complet des formes différentes, il y en a toujours au moins une qui satisfait aux conditions énoncées. En effet, la période des formes réduites qui appartiennent à une classe donnée de déterminant positif, contient toujours au moins deux formes (Disq. arithm. art. 187), et il est évident que sur deux formes contiguës quelconques de cette période, il y en a toujours une qui est telle que:
\begin{equation*}
a>0,\quad b>0,\quad c<0.\tag*{(7)}
\end{equation*}
Ces conditions ayant lieu, il est facile de voir que parmi les solutions de l’équation (5), il ne saurait y en avoir aucune pour laquelle $x$ soit zéro, puisqu’il résulterait de cette supposition: $cy^2=\omega m$, ce qui est impossible, $c$ et $m$ ayant des signes opposés. La valeur particulière $\alpha$ sera donc aussi différente de zéro, et nous remarquerons que cette valeur peut toujours être supposée positive. Cela résulte de ce que la solution $x=\alpha$, $y=\gamma$, qui sert de point de départ pour obtenir toutes celles qui appartiennent à un même groupe, peut être choisie à volonté dans ce groupe, et de ce que le groupe qui contient la solution $x=\alpha$, $y=\gamma$, renferme évidemment aussi celle-ci: $x=-\alpha$, $y=-\gamma$, cette dernière se déduisant par les formules (6) de la première, en supposant $t=-\omega$, $u=0$.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{454}{XXVIII}{434}\DHead{434}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}}%
\Folio{L0454}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0454}{434}}%
Les solutions, en nombre infini, qui forment un même groupe, et qui résultent des équations (6), peuvent se distribuer en deux groupes partiels dont le premier comprend toutes celles pour lesquelles on a $x>0$, tandis que celles du second satisfont à la condition $x<0$.

Nous allons maintenant faire voir que dans le premier de ces groupes partiels, les valeurs de $y$ s’étendent depuis $-\infty$ jusqu’à $\infty$, sans que cette indéterminée puisse obtenir la même valeur dans deux solutions différentes, et que celle de ces solutions pour laquelle $y$ a la plus petite valeur positive, différente de zéro, satisfait à des conditions d’inégalité très simples au moyen desquelles il est facile de la séparer de toutes les autres, et de réduire chaque groupe à une représentation unique, ce qui rendra le théorème II entièrement semblable au théorème I qui se rapporte aux déterminants négatifs. Pour remplir l’objet que nous avons en vue, nous observerons qu’il résulte de l’équation:
\[
a\alpha^2+2b\alpha\gamma+c\gamma^2=\omega m,
\]
mise sous la forme:
\[
(b\alpha+c\gamma)^2-D\alpha^2=\omega cm,
\]
et de ce que $\omega cm$ est négatif, qu’on a, abstraction faite des signes:
\[
\alpha\sqrt{D}>b\alpha+c\gamma,
\]
et comme on a pareillement en vertu de l’équation (4):
\[
\frac{t}{\omega}>\frac{u}{\omega}\sqrt{D},
\]
on conclut, en faisant toujours abstraction des signes:
\[
\alpha t>(b\alpha+c\gamma)u.
\]
Il suit de là et de la supposition $\alpha>0$, que pour embrasser toutes les représentations contenues dans les équations (6) pour lesquelles $x$ a une valeur positive, on n’aura à faire usage que de celles des solutions de l’équation (4) dans lesquelles $t$ a le signe plus. Or, il résulte d’un théorème connu que toutes les solutions qui remplissent cette condition, sont données par les formules:
\begin{align*}
t_n&=\frac{\omega}{2}\left\{\left(\frac{T}{\omega}+\frac{U}{\omega}\sqrt{D}\right)^n+\left(\frac{T}{\omega}-\frac{U}{\omega}\sqrt{D}\right)^n\right\},\\
u_n&=\frac{\omega}{2\sqrt{D}}\left\{\left(\frac{T}{\omega}+\frac{U}{\omega}\sqrt{D}\right)^n-\left(\frac{T}{\omega}-\frac{U}{\omega}\sqrt{D}\right)^n\right\},
\end{align*}
dans lesquelles $T$ et $U$ désignent les plus petits nombres positifs (autres que%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{455}{XXVIII}{435}\DHead{435}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}\DSig{}{55\textsuperscript{*}}}%
\Folio{L0455}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0455}{435}}%
$\omega$ et 0) qui satisfont à l’équation (4), $n$ devant être égalé successivement à tous les entiers depuis $-\infty$ jusqu’à $\infty$. On aura donc pour le groupe partiel dans lequel $x$ est positif, en distinguant les différentes solutions de ce groupe par l’indice $n$, déjà employé dans les équations précédentes:
\[
x_n=\frac{1}{\omega}(\alpha t_n-(\alpha b+\gamma c)u_n),\quad y_n=\frac{1}{\omega}(\gamma t_n+(\alpha a+\gamma b)u_n).
\]
En substituant les expressions de $t_n$, $u_n$, la seconde de ces équations deviendra:
\[
y_n=\left(\frac{\gamma\sqrt{D}+\alpha a+\gamma b}{2\sqrt{D}}\right)\left(\frac{T}{\omega}+\frac{U}{\omega}\sqrt{D}\right)^n+\left(\frac{\gamma\sqrt{D}-\alpha a-\gamma b}{2\sqrt{D}}\right)\left(\frac{T}{\omega}-\frac{U}{\omega}\sqrt{D}\right)^n.
\]
Il est facile de voir que les quantités:
\[
\gamma\sqrt{D}+\alpha a+\gamma b,\quad \gamma\sqrt{D}-\alpha a-\gamma b
\]
sont la première positive, la seconde négative. Pour s’en assurer il suffira de faire voir que $\alpha a+\gamma b$ est numériquement supérieur à $\gamma\sqrt{D}$ et positif. La première de ces assértions se prouve, en mettant l’équation:
\[
a\alpha^2+2b\alpha\gamma+c\gamma^2=\omega m
\]
sous la forme:
\[
(\alpha a+\gamma b)^2-D\gamma^2=\omega am,
\]
et observant que le second membre est positif. Pour justifier la seconde assertion, on remarquera que, puisque la valeur numérique de $\alpha a+\gamma b$ surpasse celle de $\gamma\sqrt{D}$, elle surpassera \textit{a fortiori} celle de $\gamma b$, $b$ étant $<\sqrt{D}$. De là et de ce que $\alpha a$ a le signe positif, on conclut que $\alpha a+\gamma b$ est également positif.

Comme en vertu de ce qui précède, les coefficients qui entrent dans l’expression de $y_n$, sont le premier positif, le second négatif, et que d’un autre côté, les quantités positives:
\[
\frac{T}{\omega}+\frac{U}{\omega}\sqrt{D},\quad \frac{T}{\omega}-\frac{U}{\omega}\sqrt{D},
\]
dont le produit est 1, sont évidemment la première supérieure, la seconde inférieure à l’unité, on voit sans peine que chacun des deux termes dont se compose $y_n$, croît avec l’indice $n$. On aura donc, quel que soit cet indice:
\[
y_n>y_{n-1},
\]
ce qui prouve, comme nous l’avons avancé plus haut, que l’indéterminée $y$ ne saurait obtenir deux fois la même valeur dans le groupe partiel où $x$ est positif, et l’on voit également que $y$ doit passer du négatif au positif, car on a%
\endgroup\ifhmode\space\fi%
\begingroup%
\newcommand{\DEqLess}{\mathrel{\overset{=}{<}}}%
\PrintInfo{\DPage{456}{XXVIII}{436}\DHead{436}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}}%
\Folio{L0456}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0456}{436}}%
évidemment $y_{-\infty}=-\infty$, $y_\infty=\infty$. Pour obtenir la solution que nous avons en vue, et dans laquelle $y_n$ a la plus petite valeur positive, différente de zéro, il faudra poser ces deux conditions:
\[
y_n>0,\quad y_{n-1}\DEqLess0.
\]
Si l’on observe qu’en vertu des expressions de $x_n$, $y_n$, $t_n$, $u_n$, données plus haut, on a la relation:
\[
y_{n-1}=\frac{1}{\omega}(y_nT-(ax_n+by_n)U),
\]
la seconde de ces conditions prendra cette autre forme:
\[
(T-bU)y_n\leqq aUx_n.
\]
Comme on a $T>U\sqrt{D}$, $b<\sqrt{D}$, et par suite $T-bU>0$, l’inégalité précédente est équivalente à celle-ci:
\[
y_n\leqq\frac{aU}{T-bU}x_n.
\]
Il résulte de ce qui précède, que parmi les représentations en nombre infini, formant un même groupe, et qui sont toutes données par les équations (6), il y en a toujours une qui satisfait à ces trois conditions:
\begin{equation*}
x>0,\quad y>0,\quad y\leqq\frac{aU}{T-bU}x.\tag*{(8)}
\end{equation*}

Ces inégalités ont été déduites de la définition de la solution particulière que nous voulions séparer de toutes les autres contenues dans le même groupe qu’elle. D’après cette définition, la solution dont il s’agit devait appartenir au premier des deux groupes partiels, et répondre dans ce groupe à la plus petite valeur positive de $y$. On peut prouver réciproquement que toute solution pour laquelle les inégalités précédentes ont lieu, est nécessairement, parmi toutes les solutions formant avec elle un même groupe total, celle à laquelle s’applique la définition précédente; il suffit pour cela de répéter en sens inverse les raisonnements que nous venons de développer. Cela étant, on voit que le théorème II peut être remplacé par un autre théorème dont voici l’énoncé.

\begin{center}\textls{Théorème} III.\end{center}

Les suppositions du théorème II étant conservées, si l’on ajoute que les coefficients et les indéterminées de la forme $ax^2+2bxy+cy^2$, doivent satisfaire aux conditions (7) et (8), et que l’on assujettisse toutes les autres formes à des%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{457}{XXVIII}{437}\DHead{437}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}}%
\Folio{L0457}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0457}{437}}%
conditions analogues, je dis que le nombre des représentations différentes de l’entier $\omega m$, que l’on peut effectuer au moyen des formes données, sera exprimé par la puissance $2^\mu$.

Pour rendre plus faciles les applications que nous aurons à faire du théorème précédent, il conviendra de mettre sous une forme géométrique le résultat sur lequel ce théorème est fondé. Soient à cet effet $OX$, $OY$ deux axes rectangulaires des $x$ et des $y$, dirigés dans le sens des coordonnées positives, le premier horizontalement, le second verticalement et de bas en haut. Les variables $x$ et $y$ dans l’équation:
\[ax^2+2bxy+cy^2=\omega m\]
étant considérées comme continues, cette équation sera à une hyperbole, et l’on déduira facilement des conditions $a>0$, $b>0$, $c<0$, que l’axe des $y$ sépare l’une de l’autre, les deux branches infinies de cette courbe. Si donc nous appelons première branche celle de ces deux branches infinies sur laquelle l’abscisse $x$ est partout positive, le premier des deux groupes partiels précédemment distingués, répondra à cette première branche. Cela étant l’interprétation géométrique du résultat établi plus haut consiste en ce que, parmi les solutions en nombre infini formant le même groupe total, et qui sont toutes comprises dans les équations (6), il y en a toujours une, et qu’il ne saurait y en avoir plus d’une, qui soit représentée par un point de l’arc de la première branche, intercepté d’une part par l’axe $OX$, et de l’autre par la droite qui a pour équation:
\[y=\frac{aU}{T-bU}x;\]
ce à quoi il faut ajouter qu’on doit toujours exclure la solution qui répond à l’extrémité inférieure de cet arc.

\par\Needspace{6\baselineskip}%
\begin{center}\S.~5.\end{center}

Il nous reste une dernière question préliminaire à résoudre, avant d’en venir au véritable objet de ce mémoire. Cette question consiste à assigner toutes les valeurs simultanées des indéterminées $x$ et $y$ qui, étant substituées dans une forme donnée du déterminant $D$, rendent cette forme première à $D$, et en outre impaire ou impairement paire suivant qu’il s’agit d’une forme proprement ou improprement primitive. Nous désignons par $D_1$ la valeur numérique de $D$, et nous commencerons cette recherche par l’examen du cas où la forme donnée appartient à l’ordre proprement primitif. Ce cas se subdivise lui-même,%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{458}{XXVIII}{438}\DHead{438}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}}%
\Folio{L0458}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0458}{438}}%
suivant que $D$ est pair ou impair. Soit en premier lieu $D$ impair. Les indéterminées $x$ et $y$ étant mises sous la forme:
\[2D_1v+\alpha,\quad 2D_1w+\gamma,\]
où $v$, $w$ désignent des entiers quelconques positifs ou négatifs, $\alpha$, $\gamma$ étant des nombres pris l’un et l’autre dans la suite:
\[0,\ \ 1,\ \ 2,\ \ \Ddots{3},\ \ 2D_1-1,\]
on aura évidemment:
\[ax^2+2bxy+cy^2\equiv a\alpha^2+2b\alpha\gamma+c\gamma^2\Dmod{2D_1}.\]

La question proposée revient donc à voir pour lesquelles des combinaisons $\alpha$, $\gamma$, ou plutôt, pour combien de ces combinaisons (car c’est uniquement leur nombre qu’il nous importe de connaître) le second membre est premier à $2D_1$. Nous observerons d’abord qu’on peut, sans nuire en rien à la généralité de la question, supposer l’un des coefficients extrêmes, le premier $a$ par exemple, sans diviseur commun avec $2D_1$. En effet, si cette condition n’a pas lieu dans la forme donnée, on peut toujours transformer celle-ci en une autre où elle se trouve remplie. Soit $a'x'^2+2b'x'y'+c'y'^2$ la nouvelle forme équivalente à la première, et soient:
\[x=px'+qy',\ \ y=rx'+sy',\ \ ps-qr=1\]
les équations qui correspondent à cette transformation. Si maintenant dans les congruences:
\[\alpha\equiv p\alpha'+q\gamma',\quad \gamma\equiv r\alpha'+s\gamma'\Dmod{2D_1}\]
on combine les nombres $\alpha'$, $\gamma'$, pris l’un et l’autre dans la suite:
\[0,\ \ 1,\ \ 2,\ \ \Ddots{3},\ \ 2D_1-1,\]
de toutes les manières possibles, et que l’on détermine $\alpha$, $\gamma$ de manière que ces nombres se trouvent compris entre les mêmes limites, à chaque combinaison $\alpha'$, $\gamma'$ correspondra une combinaison $\alpha$, $\gamma$, et réciproquement, comme on le voit en mettant les congruences précédentes sous la forme:
\[\alpha'\equiv s\alpha-q\gamma,\quad \gamma'\equiv -r\alpha+p\gamma\Dmod{2D_1}.\]
De là et de ce que l’on a évidemment:
\[a\alpha^2+2b\alpha\gamma+c\gamma^2\equiv a'\alpha'^2+2b'\alpha'\gamma'+c'\gamma'^2\Dmod{2D_1},\]
on conclut que les nombres des combinaisons $\alpha$, $\gamma$ et $\alpha'$, $\gamma'$ pour lesquelles:
\[a\alpha^2+2b\alpha\gamma+c\gamma^2\quad\text{et}\quad a'\alpha'^2+2b'\alpha'\gamma'+c'\gamma'^2\]
sont premiers à $2D_1$ coïncident. Cette conclusion justifiant l’assertion avancée%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{459}{XXVIII}{439}\DHead{439}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}}%
\Folio{L0459}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0459}{439}}%
plus haut, nous pouvons considérer $a$ comme premier à $2D_1$. Cela posé, pour que le trinôme:
\[a\alpha^2+2b\alpha\gamma+c\gamma^2\]
n’ait pas de diviseur commun avec $2D_1$, il faut et il suffit que le produit:
\[a(a\alpha^2+2b\alpha\gamma+c\gamma^2)=(a\alpha+b\gamma)^2-D\gamma^2\]
jouisse de la même propriété, et par suite, que $a\alpha+b\gamma$ soit premier à $2D_1$, lorsque $\gamma$ est pair, ou que $a\alpha+b\gamma$ soit pair et premier à $D_1$, lorsque $\gamma$ est impair. Or, $\gamma$ ayant une valeur déterminée, celles de l’expression $a\alpha+b\gamma$, lorsqu’on y pose successivement:
\[\alpha=0,\ \ 1,\ \ 2,\ \ \Ddots{3},\ \ 2D_1-1,\]
coïncideront, abstraction faite des multiples de $2D_1$, avec la même suite. Tout se réduit donc à voir dans le cas de $\gamma$ pair, combien la suite précédente renferme de termes premiers à $2D_1$, et dans le cas de $\gamma$ impair, combien il y en a dans la même suite, qui jouissent de la double propriété d’être pairs et premiers à $D_1$. Si l’on désigne par $\varDelta$ le nombre des entiers positifs non-supérieurs\DMark{*)}\PrintNote{L0459-1}{439}{\DMark{*)}\, Je dis à dessein non-supérieurs, pour que le cas de $D_1=1$ ne fasse pas exception.} à $D_1$, qui n’ont pas de diviseur commun avec $D$, le nombre des termes en question sera, pour l’un et l’autre cas, exprimé par $\varDelta$. Comme d’un autre côté, $\gamma$ est susceptible de $2D_1$ valeurs différentes, on voit que les combinaisons $\alpha$, $\gamma$ qui donnent à:
\[a\alpha^2+2b\alpha\gamma+c\gamma^2\]
une valeur première à $2D_1$, sont au nombre de $2D_1\varDelta$. Une discussion toute semblable étant appliquée au cas où $D$ est pair, fait voir que le nombre des combinaisons est alors $4D_1\varDelta$.

Considérons en dernier lieu le cas où la forme donnée:
\[ax^2+2bxy+cy^2\]
appartient à l’ordre improprement primitif. Si nous posons:
\[\tfrac{1}{2}a=a',\ \ \tfrac{1}{2}c=c'\]
et comme précédemment:
\[x=2D_1v+\alpha,\ \ y=2D_1w+\gamma,\]
nous aurons:
\[a'x^2+bxy+c'y^2\equiv a'\alpha^2+b\alpha\gamma+c'\gamma^2\Dmod{2D_1},\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{460}{XXVIII}{440}\DHead{440}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}}%
\Folio{L0460}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0460}{440}}%
\noindent et il s’agira de voir pour combien de combinaisons $\alpha$, $\gamma$ le second membre est impair et premier à $D_1$. Pour y parvenir de la manière la plus simple, nous supposerons, ce qui est permis, que $a'$ n’ait pas de diviseur commun avec $2D_1$. Cela étant, il faut distinguer le cas où l’on a $D\equiv1$, et celui où $D\equiv5\Dmod{8}$. Dans le premier de ces deux cas, $b$ étant impair, il résulte de l’équation:
\[D=b^2-ac=b^2-4a'c',\]
que $c'$ est pair, et l’on voit de même que dans le second, $c'$ est impair. On conclut de là que:
\[a'\alpha^2+b\alpha\gamma+c'\gamma^2\]
ne saurait être impair dans le premier cas, à moins que les nombres $\alpha$, $\gamma$ ne soient le premier impair, le second pair, et dans le second, à moins que $\alpha$, $\gamma$ ne soient ou l’un pair, l’autre impair, ou impairs tous les deux. Pour avoir égard à l’autre condition d’après laquelle:
\[a'\alpha^2+b\alpha\gamma+c'\gamma^2\]
doit être premier à $D_1$, on remarquera qu’il faut et qu’il suffit, pour qu’elle soit remplie, que le produit:
\[4a'(a'\alpha^2+b\alpha\gamma+c'\gamma^2)=(a\alpha+b\gamma)^2-D\gamma^2\]
jouisse de la même propriété. Cela posé, si nous supposons d’abord $D\equiv1\Dmod{8}$, il faudra, après avoir attribué à $\gamma$ une valeur déterminée paire, égaler $\alpha$ à chaque terme de la suite:
\[1,\ \ 3,\ \ 5,\ \ \Ddots{3},\ \ 2D_1-1,\]
et voir combien de fois $a\alpha+b\gamma$, ou ce qui est la même chose, le reste de cette expression, pris relativement au diviseur $D_1$, est premier à $D_1$. Or il est facile de voir que les restes de $a\alpha+b\gamma$ sont, abstraction faite de l’ordre:
\[0,\ \ 1,\ \ 2,\ \ \Ddots{3},\ \ D_1-1;\]
on en conclut qu’à chaque valeur de $\gamma$ correspond un nombre $\varDelta$ de valeurs impaires de $\alpha$, telles que:
\[a'\alpha^2+b\alpha\gamma+c'\gamma^2\]
soit impair et premier à $D$. Il résulte de là et de ce que le nombre $\gamma$ est lui-même susceptible de $D_1$ valeurs différentes, que le nombre des combinaisons $\alpha$, $\gamma$ qui donnent à l’expression:
\[\tfrac{1}{2}(a\alpha^2+2b\alpha\gamma+c\gamma^2)\]
une valeur impaire et première à $D$, est égal à $D_1\varDelta$. Si nous considérons en%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{461}{XXVIII}{441}\DHead{441}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}\DSig{G. Lejeune Dirichlet’s Werke.}{56}}%
\Folio{L0461}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0461}{441}}%
second lieu le cas où $D\equiv5\Dmod{8}$, on trouve, comme dans le cas précédent, qu’à chaque valeur paire de $\gamma$, il correspond un nombre de valeurs convenables de $\alpha$, égal à $\varDelta$, puisque, $\gamma$ étant pair, $\alpha$ doit être impair; mais il n’en est plus de même, lorsque la valeur déterminée que l’on attribue à $\gamma$, est impaire, $\alpha$ pouvant être alors pair ou impair. Il faut, dans cette dernière supposition, égaler $\alpha$ dans l’expression $a\alpha+b\gamma$ à chacun des nombres:
\[0,\ \ 1,\ \ 2,\ \ \Ddots{3},\ \ 2D_1-1.\]
Or, les valeurs de $a\alpha+b\gamma$, correspondant à ces nombres, étant diminuées des multiples de $D_1$ qu’elles contiennent, coïncideront évidemment avec la suite:
\[0,\ \ 1,\ \ 2,\ \ \Ddots{3},\ \ D_1-1,\]
chacun des termes de cette suite étant supposé écrit deux fois. On conclut de là que les valeurs convenables de $\alpha$, répondant à une valeur impaire donnée de $\gamma$, sont toujours au nombre de $2\varDelta$. Si l’on remarque maintenant que, parmi les valeurs:
\[0,\ \ 1,\ \ 2,\ \ \Ddots{3},\ \ 2D_1-1\]
dont $\gamma$ est susceptible, il y en a $D_1$ qui sont paires, et autant qui sont impaires, on verra que dans le cas où l’on a $D\equiv5\Dmod{8}$, le nombre des combinaisons $\alpha$, $\gamma$, rendant le trinôme:
\[\tfrac{1}{2}(a\alpha^2+2b\alpha\gamma+c\gamma^2)\]
impair et premier à $D$, est égal à $3D_1\varDelta$.

Nous résumerons ici les résultats qui ont été établis dans ce paragraphe. La valeur numérique du déterminant $D$ étant désignée par $D_1$, et $\varDelta$ exprimant le nombre de ceux des termes:
\[1,\ \ 2,\ \ \Ddots{3},\ \ D_1\]
qui n’ont pas de diviseur commun avec $D_1$, les valeurs simultanées de $x$ et de $y$ qui rendent une forme quelconque de ce déterminant, ou la moitié de cette forme lorsqu’elle appartient à l’ordre improprement primitif, impaire et première à $D$, peuvent toujours se distribuer en systèmes de la forme:
\[x=2D_1v+\alpha,\quad y=2D_1w+\gamma,\]
où $v$ et $w$ désignent des entiers indéterminés positifs où négatifs, et où $\alpha$ et $\gamma$ sont l’un et l’autre compris dans la suite:
\[0,\ \ 1,\ \ 2,\ \ \Ddots{3},\ \ 2D_1-1;\]
quant au nombre des systèmes qui jouissent de la propriété énoncée, il sera, lorsqu’il s’agit d’une forme proprement primitive $2D_1\varDelta$ ou $4D_1\varDelta$, suivant que%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{462}{XXVIII}{442}\DHead{442}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}}%
\Folio{L0462}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0462}{442}}%
$D$ est impair ou pair, et lorsque la forme est improprement primitive, $D_1\varDelta$ ou $3D_1\varDelta$, suivant que l’on a $D\equiv1$ ou $D\equiv5\Dmod{8}$.

Nous terminerons les préliminaires en démontrant le lemme qui suit. „Soit $K=kk'k''\Ddots{3}$ le produit des nombres premiers positifs, impairs et inégaux $k$, $k'$, $k''$, \Ddots{3}, et désignons par $L$ un entier quelconque qui divise $K$. Posons encore $\theta=\pm1$, $\eta=\pm1$, les signes ambigus étant quelconques et indépendants l’un de l’autre. Cela étant, je dis que l’expression:
\[\Dsum\theta^{\frac{1}{2}(n-1)}\eta^{\frac{1}{8}(n^2-1)}\Dleg{n}{L},\]
où le signe sommatoire s’étend à tous les entiers $n$ premiers à $2K$, et compris depuis $n=1$ jusqu’à $n=8K-1$, est toujours égale à zéro, si on n’a pas simultanément $\theta=1$, $\eta=1$, $L=1$.“

Désignons par $a$ l’un quelconque des nombres $1$, $2$, \Ddots{3}, $k-1$, par $a'$ l’un quelconque des nombres $1$, $2$, \Ddots{3}, $k'-1$, et ainsi de suite. Soit encore $b$ l’un quelconque des nombres $1$, $3$, $5$, $7$. Cela posé, il est facile de voir que l’on obtiendra toutes les valeurs que $n$ doit recevoir dans la somme précédente, en déterminant, pour chacune des combinaisons $a$, $a'$, \Ddots{3}; $b$, le nombre $n$, moindre que $8K$, qui satisfait aux congruences simultanées:
\[n\equiv a\Dmod{k},\quad n\equiv a'\Dmod{k'},\quad\Ddots{3},\quad n\equiv b\Dmod{8}.\]
On conclut de ces congruences:
\[\Dleg{n}{k}=\Dleg{a}{k},\quad\Dleg{n}{k'}=\Dleg{a'}{k'},\quad\Ddots{3},\quad\theta^{\frac{1}{2}(n-1)}=\theta^{\frac{1}{2}(b-1)},\quad\eta^{\frac{1}{8}(n^2-1)}=\eta^{\frac{1}{8}(b^2-1)}.\]

Si maintenant on désigne ceux des nombres premiers $k$, $k'$, \Ddots{3} qui sont contenus dans $L$, par $k_0$, $k'_0$, \Ddots{3}, les autres par $k_1$, $k'_1$, \Ddots{3}, la somme du lemme:
\[\Dsum\theta^{\frac{1}{2}(n-1)}\eta^{\frac{1}{8}(n^2-1)}\Dleg{n}{L}\quad\text{ou}\quad\Dsum\theta^{\frac{1}{2}(n-1)}\eta^{\frac{1}{8}(n^2-1)}\Dleg{n}{k_0}\Dleg{n}{k'_0}\Ddots{3},\]
sera exprimé par le produit\DMark{*)}\PrintNote{L0462-1}{442}{\DMark{*)}\, Im Originaltext sind die einzelnen Factoren des Products angegeben; die Formel-Darstellung habe ich der Deutlichkeit wegen hinzugefügt und deshalb noch einige Aenderungen angebracht.\quad K.}:
\begin{gather*}
(k_1-1)(k'_1-1)\Ddots{3}\Dsum\limits_{a}\Dleg{a}{k_0}\Dsum\limits_{a'}\Dleg{a'}{k'_0}\Ddots{3}\Dsum\limits_{b}\theta^{\frac{1}{2}(b-1)}\eta^{\frac{1}{8}(b^2-1)}\\
\scriptstyle(a=1,\,2,\,\Ddots{3},\,k_0-1;\quad a'=1,\,2,\,\Ddots{3},\,k'_0-1;\quad\Ddots{3};\quad b=1,\,3,\,5,\,7)
\end{gather*}
dont les facteurs:
\[\Dsum\limits_{a}\Dleg{a}{k_0},\quad\Dsum\limits_{a'}\Dleg{a'}{k'_0},\quad\Ddots{3}\]
s’évanouissent évidemment. Comme on a encore:
\[\Dsum\limits_{b}\theta^{\frac{1}{2}(b-1)}\eta^{\frac{1}{8}(b^2-1)}=0\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{463}{XXVIII}{443}\DHead{443}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}\DSig{}{56\textsuperscript{*}}}%
\Folio{L0463}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0463}{443}}%
\noindent pour les trois cas: $\theta=1$, $\eta=-1$; $\theta=-1$, $\eta=1$; $\theta=-1$, $\eta=-1$, il résulte que l’expression:
\[\Dsum\theta^{\frac{1}{2}(n-1)}\eta^{\frac{1}{8}(n^2-1)}\Dleg{n}{L}\]
s’évanouit toujours, à moins qu’on n’ait à la fois $\theta=1$, $\eta=1$, $L=1$, ce qu’il s’agissait de prouver.

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 6.
\end{center}

En passant maintenant aux questions indiquées dans le préambule de ce mémoire, nous conserverons les notations dont nous avons fait usage dans les \S\S. 3, 4 et 5. Nous poserons donc:
\begin{equation*}
D=PS^2,\quad\text{ou}\quad D=2PS^2,\tag*{(1)}
\end{equation*}
$S^2$ étant toujours le plus grand carré qui divise $D$, et:
\begin{equation*}
P=pp'p''\Ddots{3},\tag*{(2)}
\end{equation*}
$p$, $p'$, $p''$, \Ddots{3} étant des nombres premiers impairs, positifs ou négatifs, tous différents les uns des autres. Nous poserons aussi:
\begin{equation*}
R=rr'r''\Ddots{3},\tag*{(3)}
\end{equation*}
$r$, $r'$, $r''$, \Ddots{3} désignant, comme plus haut, les facteurs premiers impairs inégaux, contenus dans $S$, sans l’être dans $P$. Soit encore $q$ un nombre premier positif impair quelconque, qui n’est contenu ni dans $P$ ni dans $R$, et décomposons chacun de ces produits d’une manière quelconque en deux facteurs, sans exclure le cas où l’un de ces facteurs serait égal à l’unité, c’est-à-dire, écrivons les deux équations:
\begin{equation*}
P=P_1P_2,\quad R=R_1R_2.\tag*{(4)}
\end{equation*}
Posons enfin:
\begin{equation*}
\delta=\pm1,\quad\varepsilon=\pm1,\quad\theta=\pm1,\quad\eta=\pm1,\tag*{(5)}
\end{equation*}
les signes étant quelconques et indépendants les uns des autres. Cela étant et $s$ désignant une variable continue positive, assujettie à rester supérieure à l’unité, nous aurons par le développement en série, et en ayant égard aux équations (2) et (3) du \S. 2:
\[\frac{1}{1-\theta^{\frac{1}{2}(q-1)}\eta^{\frac{1}{8}(q^2-1)}\Dleg{q}{P_2R_1}\frac{1}{q^s}}=1+\Dcdots{3}+\theta^{\frac{1}{2}(q^l-1)}\eta^{\frac{1}{8}(q^{2l}-1)}\Dleg{q^l}{P_2R_1}\frac{1}{(q^l)^s}+\Dcdots{3},\]
où, pour abréger, on n’a écrit dans le second membre que son terme général, dans lequel il faut égaler $l$ successivement à toutes les valeurs entières depuis $l=0$ jusqu’à $l=\infty$.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{464}{XXVIII}{444}\DHead{444}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}}%
\Folio{L0464}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0464}{444}}%
Supposons maintenant que dans l’équation précédente, on mette pour $q$ toutes les valeurs dont ce nombre est susceptible, c’est-à-dire tous les nombres premiers impairs positifs qui ne divisent pas $D$, et que l’on forme le produit de toutes ces équations. Le produit des seconds membres formera une série dont la loi est très facile à reconnaître, si l’on se rappelle que, d’après un théorème connu, un nombre composé ne peut résulter que d’une seule manière, de la multiplication de facteurs simples, et que l’on continue en même temps à avoir égard aux théorèmes cités du \S. 2. On obtient ainsi l’équation:
\begin{equation*}
\Dprod\frac{1}{1-\theta^{\frac{1}{2}(q-1)}\eta^{\frac{1}{8}(q^2-1)}\Dleg{q}{P_2R_1}\frac{1}{q^s}}=\Dsum\theta^{\frac{1}{2}(n-1)}\eta^{\frac{1}{8}(n^2-1)}\Dleg{n}{P_2R_1}\frac{1}{n^s},\tag*{(6)}
\end{equation*}
le signe de multiplication $\Dprod$ se rapportant à toutes les valeurs de $q$, précédemment définies, et le signe sommatoire s’étendant à tous les entiers, compris depuis $n=1$ jusqu’à $n=\infty$, qui remplissent la double condition d’être impairs et premiers à $D$, ou plus simplement, qui sont premiers à $2D$.

Avant d’aller plus loin, nous aurions à montrer la nécessité de la supposition faite plus haut, et d’après laquelle on doit avoir $s>1$. On s’en rendra facilement compte, si l’on remarque que la série précédente n’a une somme indépendante de l’arrangement de ses termes, que lorsque la condition $s>1$ a lieu, et qu’il en est de même du produit, dont la valeur n’est également indépendant de l’ordre de ses facteurs qu’autant que la même condition est remplie. Il me semble d’autant plus inutile d’entrer dans de plus grands développements à ce sujet, que je me suis déjà expliqué avec détail sur le point en question, dans la démonstration du théorème sur la progression arithmétique que j’ai citée plus haut et qui est fondée sur une équation de même nature, mais plus générale que la précédente.

Si dans l’équation (6) on remplace $\theta$, $\eta$ respectivement par $\delta\theta$, $\varepsilon\eta$, et que l’on change en même temps $P_2$ en $P_1$, elle deviendra:
\begin{equation*}
\Dprod\frac{1}{1-(\delta\theta)^{\frac{1}{2}(q-1)}(\varepsilon\eta)^{\frac{1}{8}(q^2-1)}\Dleg{q}{P_1R_1}\frac{1}{q^s}}=\Dsum(\delta\theta)^{\frac{1}{2}(n-1)}(\varepsilon\eta)^{\frac{1}{8}(n^2-1)}\Dleg{n}{P_1R_1}\frac{1}{n^s}.\tag*{(7)}
\end{equation*}
On a encore, en y faisant $\theta=1$, $\eta=1$, $P_2=1$, $R_1=1$, et remplaçant $s$ par $2s$:
\begin{equation*}
\Dprod\frac{1}{1-\frac{1}{q^{2s}}}=\Dsum\frac{1}{n^{2s}},\tag*{(8)}
\end{equation*}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{465}{XXVIII}{445}\DHead{445}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}}%
\Folio{L0465}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0465}{445}}%
\noindent les signes de multiplication et de sommation s’étendant toujours aux valeurs de $q$ et de $n$, précédemment définies. Le produit des équations (6) et (7) étant divisé par l’équation (8), le facteur général dans le premier membre sera:
\[\frac{\left(1+\frac{1}{q^s}\right)\left(1-\frac{1}{q^s}\right)}{\left(1-(\delta\theta)^{\frac{1}{2}(q-1)}(\varepsilon\eta)^{\frac{1}{8}(q^2-1)}\Dleg{q}{P_1R_1}\frac{1}{q^s}\right)\left(1-\theta^{\frac{1}{2}(q-1)}\eta^{\frac{1}{8}(q^2-1)}\Dleg{q}{P_2R_1}\frac{1}{q^s}\right)}.\]
Comme le numérateur de cette fraction est évidemment équivalent à:
\[\left(1+\theta^{\frac{1}{2}(q-1)}\eta^{\frac{1}{8}(q^2-1)}\Dleg{q}{P_2R_1}\frac{1}{q^s}\right)\left(1-\theta^{\frac{1}{2}(q-1)}\eta^{\frac{1}{8}(q^2-1)}\Dleg{q}{P_2R_1}\frac{1}{q^s}\right),\]
elle pourra se mettre sous cette forme plus simple:
\[\frac{1+\theta^{\frac{1}{2}(q-1)}\eta^{\frac{1}{8}(q^2-1)}\Dleg{q}{P_2R_1}\frac{1}{q^s}}{1-(\delta\theta)^{\frac{1}{2}(q-1)}(\varepsilon\eta)^{\frac{1}{8}(q^2-1)}\Dleg{q}{P_1R_1}\frac{1}{q^s}}.\]
L’expression précédente présente deux cas différents, suivant que l’on a:
\[\delta^{\frac{1}{2}(q-1)}\varepsilon^{\frac{1}{8}(q^2-1)}\Dleg{q}{P_1P_2}=\delta^{\frac{1}{2}(q-1)}\varepsilon^{\frac{1}{8}(q^2-1)}\Dleg{q}{P}=-1\quad\text{ou}\quad+1.\]
Dans le premier de ces deux cas, elle est égale à l’unité et peut être omise dans le produit; dans le second, on peut lui donner cette autre forme:
\[\frac{1+\theta^{\frac{1}{2}(q-1)}\eta^{\frac{1}{8}(q^2-1)}\Dleg{q}{P_2R_1}\frac{1}{q^s}}{1-\theta^{\frac{1}{2}(q-1)}\eta^{\frac{1}{8}(q^2-1)}\Dleg{q}{P_2R_1}\frac{1}{q^s}}.\]
Les doubles signes dans les valeurs $\delta=\pm1$, $\varepsilon=\pm1$, que contient l’équation (7), ont été tout à fait arbitraires jusqu’à présent. Nous supposerons désormais que suivant les quatre cas déjà distingués dans les \S\S. 3 et 4, et que le déterminant $D$ peut présenter, savoir:
\[D=PS^2,\quad P\equiv1\quad\text{ou}\quad3\Dmod{4};\quad D=2PS^2,\quad P\equiv1\quad\text{ou}\quad3\Dmod{4},\]
ces signes seront respectivement:
\begin{equation*}
\delta=1,\quad\varepsilon=1;\quad\delta=-1,\quad\varepsilon=1;\quad\delta=1,\quad\varepsilon=-1;\quad\delta=-1,\quad\varepsilon=-1.\tag*{(9)}
\end{equation*}
Cela étant, la condition:
\[\delta^{\frac{1}{2}(q-1)}\varepsilon^{\frac{1}{8}(q^2-1)}\Dleg{q}{P}=1\]
coïncidera avec celle des quatre conditions (2) du \S. 4 qui correspond à chacun des quatre cas précédents. En désignant donc les nombres premiers $q$ positifs,%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{466}{XXVIII}{446}\DHead{446}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}}%
\Folio{L0466}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0466}{446}}%
impairs et non-diviseurs de $D$ qui y satisfont, par $f$, cette lettre aura la même signification que dans le \S. 4, c’est-à-dire que l’on aura:
\begin{equation*}
\delta^{\frac{1}{2}(f-1)}\varepsilon^{\frac{1}{8}(f^2-1)}\Dleg{f}{P}=1,\tag*{(10)}
\end{equation*}
et le premier membre de l’équation dont l’origine a été indiquée plus haut, sera:
\[\Dprod\frac{1+\theta^{\frac{1}{2}(f-1)}\eta^{\frac{1}{8}(f^2-1)}\Dleg{f}{P_2R_1}\frac{1}{f^s}}{1-\theta^{\frac{1}{2}(f-1)}\eta^{\frac{1}{8}(f^2-1)}\Dleg{f}{P_2R_1}\frac{1}{f^s}},\]
le signe $\Dprod$ s’étendant à toutes les valeurs de $f$. Au moyen de l’équation:
\[\frac{1+z}{1-z}=1+2z+2z^2+2z^3+\Dcdots{3}\]
et en ayant égard aux équations (2) et (3) du \S. 2, le facteur général du produit précédent pourra se développer en une série dont le $(l+1)$\textsuperscript{ième} terme est:
\[2\theta^{\frac{1}{2}(f^l-1)}\eta^{\frac{1}{8}(f^{2l}-1)}\Dleg{f^l}{P_2R_1}\frac{1}{(f^l)^s}.\]
Le premier terme qui répond à $l=0$, fait exception à cette loi et a l’unité pour valeur. Il est facile de conclure de là, et en ayant toujours égard aux équations citées du \S. 2, que le produit précédent peut lui-même prendre la forme d’une série, ayant pour terme général:
\[\theta^{\frac{1}{2}(m-1)}\eta^{\frac{1}{8}(m^2-1)}\Dleg{m}{P_2R_1}\frac{2^\mu}{m^s},\]
où $m$ désigne généralement tous les entiers positifs, impairs et premiers à $D$, n’ayant que des diviseurs simples $f$ tels que la condition (10) soit satisfaite, et où $\mu$ indique, comme dans le \S. 4, le nombre des diviseurs simples inégaux de $m$, sans compter le diviseur 1. On peut remarquer que le terme qui répond à $m=1$, ne fait pas exception à la loi générale, l’expression précédente se réduisant à l’unité dans ce cas. Nous avons donc l’équation:
\begin{equation*}
\left\{\begin{array}{c}
\displaystyle\Dsum\frac{1}{n^{2s}}\cdot\Dsum\theta^{\frac{1}{2}(m-1)}\eta^{\frac{1}{8}(m^2-1)}\Dleg{m}{P_2R_1}\frac{2^\mu}{m^s}\\[2ex]
\displaystyle{}=\Dsum(\delta\theta)^{\frac{1}{2}(n-1)}(\varepsilon\eta)^{\frac{1}{8}(n^2-1)}\Dleg{n}{P_1R_1}\frac{1}{n^s}\cdot\Dsum\theta^{\frac{1}{2}(n-1)}\eta^{\frac{1}{8}(n^2-1)}\Dleg{n}{P_2R_1}\frac{1}{n^s},
\end{array}\right.\tag*{(11)}
\end{equation*}
dans laquelle on doit étendre les sommations à tous les entiers $n$ ou $m$, précédemment définis, et l’on doit se rappeler que les valeurs $\delta=\pm1$, $\varepsilon=\pm1$ sont celles que nous avons fixées par les conditions (9), tandis que les signes dans les équations $\theta=\pm1$, $\eta=\pm1$ restent arbitraires.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{467}{XXVIII}{447}\DHead{447}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}}%
\Folio{L0467}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0467}{447}}%
En faisant $\theta=1$, $\eta=1$, $P_2=1$, $R_1=1$, et par suite $P_1=P$, l’équation précédente prendra la forme:
\begin{equation*}\tag*{(12)}
\Dsum\frac{1}{n^{2s}}\cdot\Dsum\frac{2^\mu}{m^s}=\Dsum\frac{1}{n^s}\cdot\Dsum\delta^{\frac{1}{2}(n-1)}\,\varepsilon^{\frac{1}{8}(n^2-1)}\Dleg{n}{P}\frac{1}{n^s}.
\end{equation*}
C’est cette équation particulière qui nous servira à déterminer le nombre des formes différentes qui répondent à un déterminant quelconque positif ou négatif. Il faudra, dans cette recherche, traiter séparément le cas où $D$ est positif et celui où $D$ est négatif, et subdiviser encore chacun de ces deux cas suivant qu’il s’agira de formes proprement ou improprement primitives. Mais comme il y a néanmoins une partie commune à l’analyse de ces quatre cas, il conviendra, pour n’avoir pas à présenter deux fois les mêmes considérations, que nous nous occupions d’abord de cette partie de la discussion, dont l’objet consiste à voir quelle forme prend le second membre de l’équation (12), si l’on y suppose $s=1+\varrho$, et que l’on considère la variable positive $\varrho$ comme devenant moindre que toute quantité donnée.

Pour commencer cet examen par le premier des deux facteurs contenus dans le second membre, soient $e$, $e'$, $e''$, \Ddots{3} ceux des nombres:
\[
1,\quad 2,\quad 3,\quad \Ddots{3},\quad 2D_1-1
\]
qui n’ont pas de diviseur commun avec $2D_1$. Cela posé, il est évident que la somme $\Dsum\frac{1}{n^{1+\varrho}}$, où $n$ ne doit recevoir que des valeurs positives et premières à $2D_1$, peut être décomposée en autant de sommes partielles de la forme:
\[
\frac{1}{e^{1+\varrho}}+\frac{1}{(2D_1+e)^{1+\varrho}}+\frac{1}{(4D_1+e)^{1+\varrho}}+\Dcdots{3}
\]
qu’il y a de termes dans la suite $e$, $e'$, $e''$, \Ddots{3} Comme, d’un autre côté, on conclut facilement du résultat obtenu plus haut sur la série (1) du \S.~1, que chacune de ces sommes partielles prend la forme $\frac{1}{2D_1}\cdot\frac{1}{\varrho}$, et qu’il est d’ailleurs évident que le nombre de ces sommes partielles, ou ce qui revient au même, le nombre des termes $e$, $e'$, $e''$, \Ddots{3} est $\varDelta$ ou $2\varDelta$, selon que $D$ est impair ou pair, la lettre $\varDelta$ ayant la même signification que dans le \S.~5, on aura selon ces deux cas:
\begin{equation*}\tag*{(13)}
\Dsum\frac{1}{n^{1+\varrho}}=\frac{\varDelta}{2D_1}\cdot\frac{1}{\varrho},\qquad\text{ou}\qquad\Dsum\frac{1}{n^{1+\varrho}}=\frac{\varDelta}{D_1}\cdot\frac{1}{\varrho},
\end{equation*}
la variable $\varrho$ étant toujours supposée infiniment petite. Si nous considérons%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{468}{XXVIII}{448}\DHead{448}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}}%
\Folio{L0468}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0468}{448}}%
en second lieu l’autre facteur du second membre, il est facile de voir que ce facteur est un cas particulier de la série à laquelle se rapporte le troisième des lemmes du \S.~1; il faudra, pour l’y comprendre, supposer dans la série générale de ce lemme:
\[
c_n=\delta^{\frac{1}{2}(n-1)}\,\varepsilon^{\frac{1}{8}(n^2-1)}\Dleg{n}{P},\quad\text{ou}\quad c_n=0,
\]
suivant que $n$ est ou n’est pas premier à $2D_1$. Quant aux deux conditions que ce lemme suppose, et qui consistent 1\textsuperscript{o}. en ce que $c_n$ doit être une fonction périodique de l’indice $n$, et 2\textsuperscript{o}. en ce que la somme des termes qui composent une période, doit être zéro, on s’assure facilement qu’elles sont remplies. Cela est évident pour la première, et pour voir que la seconde a également lieu, il suffira de recourir au lemme qui termine le \S.~5, et de remarquer qu’on ne saurait avoir à la fois $\delta=1$, $\varepsilon=1$, $P=\pm1$. En effet, il résulte des conditions (9) que les équations précédentes ne sont compatibles entre elles que lorsqu’on a $P=1$; ces équations se rapportent alors au cas que nous avons exclu où le déterminant est un carré positif. Il résulte de ce qui précède que la somme:
\[
\Dsum\delta^{\frac{1}{2}(n-1)}\,\varepsilon^{\frac{1}{8}(n^2-1)}\Dleg{n}{P}\frac{1}{n^{1+\varrho}},
\]
lorsqu’on y considère la variable positive comme devenant infiniment petite, converge vers une limite finie donnée par l’expression:
\begin{equation*}\tag*{(14)}
\Dsum\delta^{\frac{1}{2}(n-1)}\,\varepsilon^{\frac{1}{8}(n^2-1)}\Dleg{n}{P}\frac{1}{n},
\end{equation*}
dans laquelle il faut supposer que les valeurs de $n$ se suivent dans l’ordre naturel, c’est-à-dire de manière à former une suite croissante.

I. Revenons maintenant à l’équation (12), et considérons en premier lieu le cas où $D$ est négatif de sorte que $D=-D_1$. Soient
\begin{equation*}\tag*{(15)}
ax^2+2bxy+cy^2,\quad a'x^2+2b'xy+c'y^2,\quad \Ddots{3}
\end{equation*}
les formes différentes et proprement primitives de ce déterminant $D$, formes dont je désignerai le nombre par $h$. Cela étant, on aura l’égalité:
\begin{equation*}\tag*{(16)}
\Dsum\frac{2^{\mu+1}}{m^s}=\Dsum\frac{1}{(ax^2+2bxy+cy^2)^s}+\Dsum\frac{1}{(a'x^2+2b'xy+c'y^2)^s}+\Dcdots{3},
\end{equation*}
où le second membre contient autant de termes qu’il y a de formes (15), et où la double sommation dans chaque terme doit s’étendre à tous les systèmes de valeurs entières de $x$ et de $y$, comprises entre $-\infty$ et $\infty$, qui remplissent%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{469}{XXVIII}{449}\DHead{449}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}\DSig{G. Lejeune Dirichlet’s Werke.}{57}}%
\Folio{L0469}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0469}{449}}%
la double condition de n’avoir pas de diviseur commun et de donner à la forme où elles sont substituées, une valeur première à $2D$. Cela résulte 1\textsuperscript{o}. de ce que chacun des entiers $m$ contenus dans le premier membre est, en vertu du théorème I du \S.~4, susceptible d’être représenté de la manière indiquée et par l’ensemble des formes (15), autant de fois qu’il y a d’unités dans l’expression $2^{\mu+1}$, et 2\textsuperscript{o}. de ce que réciproquement toute valeur première à $2D$, que l’une quelconque des formes (15) peut obtenir lorsqu’on y attribue à $x$ et $y$ des valeurs sans diviseur commun, coïncide d’après les résultats connus et que nous avons rappelés au commencement du paragraphe cité, avec l’un des entiers désignés par $m$. Si maintenant l’on substitue l’expression de $\Dsum\frac{2^{\mu+1}}{m^s}$, donnée par l’équation précédente, dans l’équation (12), il viendra:
\begin{gather*}
\Dsum\frac{1}{n^{2s}}\cdot\Dsum\frac{1}{(ax^2+2bxy+cy^2)^s}+\Dsum\frac{1}{n^{2s}}\cdot\Dsum\frac{1}{(a'x^2+2b'xy+c'y^2)^s}+\Dcdots{3}\\
=2\Dsum\frac{1}{n^s}\cdot\Dsum\delta^{\frac{1}{2}(n-1)}\,\varepsilon^{\frac{1}{8}(n^2-1)}\Dleg{n}{P}\frac{1}{n^s}.
\end{gather*}

Il est facile de voir que chacun des termes du premier membre peut être mis sous une forme plus simple. Le premier de ces termes est évidemment équivalent à l’expression:
\[
\Dsum'\frac{1}{(ax^2+2bxy+cy^2)^s},
\]
où les valeurs simultanées de $x$ et de $y$, dans la sommation double, ne sont plus assujetties qu’à la condition unique de rendre le trinôme où elles sont substituées, impair et premier à $D$. En attachant donc ce sens au signe $\Dsum'$, on aura:
\begin{equation*}\tag*{(17)}
\left\{\begin{aligned}
&\Dsum'\frac{1}{(ax^2+2bxy+cy^2)^s}+\Dsum'\frac{1}{(a'x^2+2b'xy+c'y^2)^s}+\Dcdots{3}\\
&\qquad\qquad=2\Dsum\frac{1}{n^s}\cdot\Dsum\delta^{\frac{1}{2}(n-1)}\,\varepsilon^{\frac{1}{8}(n^2-1)}\Dleg{n}{P}\frac{1}{n^s}.
\end{aligned}\right.
\end{equation*}
Il faut maintenant poser $s=1+\varrho$, la variable positive $\varrho$ étant toujours considérée comme infiniment petite, et voir ce que les différents termes du premier membre deviendront dans cette supposition. Puisque d’après les résultats que nous avons établis dans le \S.~5, les valeurs simultanées que l’on doit attribuer à $x$ et $y$, dans chacune de ces sommes doubles, dans la première par exemple, peuvent être distribuées en systèmes de la forme:
\begin{equation*}\tag*{(18)}
x=2D_1v+\alpha,\quad y=2D_1w+\gamma,
\end{equation*}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{470}{XXVIII}{450}\DHead{450}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}}%
\Folio{L0470}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0470}{450}}%
\noindent on voit que la somme en question peut être décomposée en autant de sommes partielles qu’il y a de ces systèmes, telles que:
\[
\Dsum\frac{1}{(ax^2+2bxy+cy^2)^{1+\varrho}},
\]
où il faut substituer pour $x$ et $y$ les expressions précédentes, et sommer ensuite relativement aux entiers $v$ et $w$, depuis $-\infty$ jusqu’à $\infty$. Pour obtenir cette somme partielle, nous chercherons l’entier qui exprime combien de fois le trinôme $ax^2+2bxy+cy^2$, dans cette somme, obtient une valeur ne surpassant pas la quantité positive quelconque $\sigma$. Or, cette dernière question est évidemment identique à celle de savoir combien dans l’intérieur ou sur le contour de l’ellipse, déterminée par l’équation:
\[
ax^2+2bxy+cy^2=\sigma,
\]
il y a de points dont les coordonnées $x$ et $y$ sont de la forme (18), et si l’on observe que l’aire de cette ellipse est:
\[
\frac{\pi}{\sqrt{(ac-b^2)}}\,\sigma=\frac{\pi}{\sqrt{D_1}}\,\sigma,
\]
où la lettre $\pi$ a la signification ordinaire, on conclura immédiatement du second lemme du \S.~1\DMark{*)}\PrintNote{L0470-1}{450}{\DMark{*)}\, Il est évident par la nature de ce lemme, que les points placés sur le contour de la courbe peuvent être considérés à volonté comme des points intérieurs ou comme des points extérieurs. On peut donc aussi et à plus forte raison, ranger ces points en partie parmi les points intérieurs et en partie parmi les points extérieurs, comme nous le ferons plus bas, lorsque nous nous occuperons des déterminants positifs.} que le nombre qu’il s’agit de déterminer, peut être mis sous la forme:
\[
\frac{\pi}{4\sqrt{D_1^5}}\,\sigma+\sigma^\delta\,\psi(\sigma)
\]
l’exposant constant $\delta$ ayant une valeur quelconque comprise entre $\frac{1}{2}$ et 1, et la fonction $\psi(\sigma)$ restant finie quelque grande que l’on suppose la variable $\sigma$. Il résulte de là et du premier théorème du paragraphe déjà cité, que la somme partielle que nous considérons, a la valeur:
\[
\frac{\pi}{4\sqrt{D_1^5}}\cdot\frac{1}{\varrho},
\]
d’où l’on conclut, en considérant que d’après le \S.~5, le nombre des systèmes (18) et par suite celui des sommes partielles dans lesquelles la somme:
\[
\Dsum'\frac{1}{(ax^2+2bxy+cy^2)^{1+\varrho}}
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{471}{XXVIII}{451}\DHead{451}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}\DSig{}{57\textsuperscript{*}}}%
\Folio{L0471}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0471}{451}}%
\noindent a été partagée, est $2D_1\varDelta$ ou $4D_1\varDelta$, selon que $D$ est impair ou pair, que la somme précédente est suivant ces deux cas:
\[
\frac{\pi\varDelta}{2\sqrt{D_1^3}}\cdot\frac{1}{\varrho}\qquad\text{ou}\qquad\frac{\pi\varDelta}{\sqrt{D_1^3}}\cdot\frac{1}{\varrho}.
\]
Comme ce résultat ne contient rien qui soit particulier à la forme $ax^2+2bxy+cy^2$, et qu’il ne renferme que le déterminant commun à toutes les formes (15), on voit que le premier membre de l’équation (17), en supposant toujours $\varrho$ infiniment petit et en distinguant le cas de $D$ impair et celui de $D$ pair, est:
\[
\frac{h\pi\varDelta}{2\sqrt{D_1^3}}\cdot\frac{1}{\varrho}\qquad\text{ou}\qquad\frac{h\pi\varDelta}{\sqrt{D_1^3}}\cdot\frac{1}{\varrho}.
\]
Au moyen de ces expressions et des résultats (13) et (14), précédemment établis, l’équation (17) se changera pour une valeur infiniment petite de $\varrho$, dans l’équation remarquable qui suit et où les cas de $D$ pair et impair sont confondus dans la même forme:
\begin{equation*}\tag*{(19)}
h=\frac{2}{\pi}\sqrt{D}\,\Dsum\delta^{\frac{1}{2}(n-1)}\,\varepsilon^{\frac{1}{8}(n^2-1)}\Dleg{n}{P}\frac{1}{n}.
\end{equation*}
Cette équation est sujette à une exception qui a lieu lorsque $D$ est $-1$, et qui est une suite de l’exception que le théorème I du \S.~4 souffre dans le même cas. Pour rétablir l’exactitude dans ce cas singulier, il faut doubler le second membre, comme cela résulte de l’analyse précédente, et comme on peut aussi le vérifier \textit{à posteriori}. En effet, on a dans ce cas $h=1$, $D_1=1$, $\delta=-1$, $\varepsilon=1$, $P=-1$; l’équation modifiée, comme on vient de le dire, deviendra donc:
\[
1=\frac{4}{\pi}\left(1-\frac{1}{3}+\frac{1}{5}-\frac{1}{7}+\Dcdots{3}\right),
\]
ce qui est exact d’après la série connue de \textsc{Leibniz}.

II. Le déterminant $D$ étant toujours négatif et en outre tel que $D\equiv1\Dmod{4}$, nous supposerons que les formes (15) sont celles de l’ordre impropement primitif. On aura dans cette supposition, $\delta=1$, $\varepsilon=1$, et l’égalité (16) devra être remplacée par celle-ci:
\[
\Dsum\frac{2^{\mu+1}}{(2m)^s}=\Dsum\frac{1}{(ax^2+2bxy+cy^2)^s}+\Dsum\frac{1}{(a'x^2+2b'xy+c'y^2)^s}+\Dcdots{3},
\]
où la double sommation s’étend dans chaque terme à toutes les valeurs simultanées de $x$ et de $y$ qui n’ont pas de diviseur commun, et qui rendent la moitié de la forme entrant dans ce terme, première à $2D$. La substitution de%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{472}{XXVIII}{452}\DHead{452}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}}%
\Folio{L0472}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0472}{452}}%
l’expression précédente dans l’équation (12) donne:
\begin{gather*}
\Dsum\frac{1}{n^{2s}}\cdot\Dsum\frac{1}{(ax^2+2bxy+cy^2)^s}+\Dsum\frac{1}{n^{2s}}\cdot\Dsum\frac{1}{(a'x^2+2b'xy+c'y^2)^s}+\Dcdots{3}\\
=2^{1-s}\Dsum\frac{1}{n^s}\cdot\Dsum\Dleg{n}{P}\frac{1}{n^s},
\end{gather*}
équation de laquelle on passe, comme dans le cas déjà examiné, à cette autre:
\begin{equation*}\tag*{(20)}
\left\{\begin{gathered}
\Dsum\nolimits'\frac{1}{(ax^2+2bxy+cy^2)^s}+\Dsum\nolimits'\frac{1}{(a'x^2+2b'xy+c'y^2)^s}+\Dcdots{3}\\
=2^{1-s}\Dsum\frac{1}{n^s}\cdot\Dsum\Dleg{n}{P}\frac{1}{n^s},
\end{gathered}\right.
\end{equation*}
le signe $\Dsum\nolimits'$ indiquant que dans la double sommation la moitié de la forme quadratique ne doit recevoir que des valeurs premières à $2D$. En supposant maintenant $s=1+\varrho$, $\varrho$ étant toujours une variable infiniment petite et positive, on achèvera la solution comme dans le cas déjà traité, si l’on se rappelle que d’après ce qui a été démontré dans le \S.~5, le nombre des systèmes de la forme:
\[x=2D_1v+\alpha,\quad y=2D_1w+\gamma,\]
qui rendent la moitié d’une forme improprement primitive du déterminant $D$ première à $2D$, est $D_1\varDelta$ ou $3D_1\varDelta$, suivant que l’on a $D\equiv1$ ou $D\equiv5\Dmod{8}$. On trouve ainsi pour le nombre $h$ des formes improprement primitives:
\begin{equation*}\tag*{(21)}
\left\{\begin{aligned}
h&=\phantom{\frac{1}{3}\,}\frac{2}{\pi}\sqrt{D_1}\,\Dsum\Dleg{n}{P}\frac{1}{n}, &\qquad& D\equiv1\Dmod{8},\\
h&=\frac{1}{3}\,\frac{2}{\pi}\sqrt{D_1}\,\Dsum\Dleg{n}{P}\frac{1}{n}, && D\equiv5\Dmod{8}.
\end{aligned}\right.
\end{equation*}
On doit ajouter que la seconde de ces équations est en défaut lorsqu’on a $D=-3$, comme cela résulte de l’exception à laquelle le théorème I du \S.~4 est sujet dans le même cas, et que pour rétablir l’exactitude, le second membre doit être triplé.

III. Nous passons maintenant au cas des déterminants positifs, c’est-à-dire au cas où l’on a $D=D_1$, et nous supposerons d’abord que les formes différentes (15) appartiennent à l’ordre proprement primitif, et remplissent chacune les conditions (7) du \S.~4. On a alors d’après le théorème III du \S.~4:
\[\Dsum\frac{2^\mu}{m^s}=\Dsum\frac{1}{(ax^2+2bxy+cy^2)^s}+\Dsum\frac{1}{(a'x^2+2b'xy+c'y^2)^s}+\Dcdots{3},\]
où la double sommation dans chacun des termes du second membre doit s’étendre%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{473}{XXVIII}{453}\DHead{453}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}}%
\Folio{L0473}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0473}{453}}%
à tous les systèmes de valeurs simultanées de $x$ et $y$, premières entre elles, qui donnent au trinôme où elles sont substituées, une valeur première à $2D$ et satisfont en outre aux inégalités (8) du paragraphe cité, lorsqu’il s’agit du premier terme, et à des inégalités de forme analogue pour tous les autres termes.

Comme les nombres susceptibles d’être exprimés par une forme de déterminant positif, peuvent être positifs ou négatifs, il semble d’abord que l’on doive ajouter encore la condition que les indéterminées soient choisies de manière à donner à la forme quadratique une valeur positive; mais il est aisé de voir que cette condition est déjà implicitement contenue dans les précédentes. En effet, $a$, $b$, $x$ et $y$ étant positifs, la condition:
\[x\geqq\frac{T-bU}{aU}\,y\]
entraînera évidemment celle-ci:
\[ax^2+2bxy+cy^2\geqq\frac{y^2}{aU^2}\,(T^2-(b^2-ac)\,U^2)=\frac{y^2}{aU^2}.\]
L’expression précédente de $\Dsum\frac{2^\mu}{m^s}$ étant substituée dans l’équation (12), il viendra:
\begin{gather*}
\Dsum\frac{1}{n^{2s}}\cdot\Dsum\frac{1}{(ax^2+2bxy+cy^2)^s}+\Dsum\frac{1}{n^{2s}}\cdot\Dsum\frac{1}{(a'x^2+2b'xy+c'y^2)^s}+\Dcdots{3}\\
=\Dsum\frac{1}{n^s}\cdot\Dsum\delta^{\frac{1}{2}(n-1)}\,\varepsilon^{\frac{1}{8}(n^2-1)}\Dleg{n}{P}\frac{1}{n^s}.
\end{gather*}
On voit sans peine que le produit:
\[\Dsum\frac{1}{n^s}\cdot\Dsum\frac{1}{(ax^2+2bxy+cy^2)^s}\]
peut être mis sous cette forme plus simple:
\[\Dsum\nolimits'\frac{1}{(ax^2+2bxy+cy^2)^s},\]
où la double sommation est supposée s’étendre à toutes les valeurs simultanées de $x$ et $y$, qui rendent le trinôme premier à $2D$, et en outre telles que l’on ait:
\[x>0,\quad y>0,\quad y\leqq\frac{aU}{T-bU}\,x.\]
Il suffit pour cela de remarquer que les conditions (8) du \S.~4 conservent la même forme lorsqu’on y remplace $x$ et $y$ par $nx$ et $ny$, $n$ étant positif, et que si l’on écrit ensuite $x$ et $y$ au lieu de $nx$ et $ny$, les nouvelles indéterminées $x$ et $y$ ne seront plus assujetties à la condition d’être premières entre elles. En%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{474}{XXVIII}{454}\DHead{454}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}}%
\Folio{L0474}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0474}{454}}%
attachant donc au signe $\Dsum\nolimits'$ le sens que l’on vient de définir et en supposant, bien entendu, que s’il s’agit de la seconde forme, $a$, $b$ dans la dernière des inégalités précédentes doivent être remplacées par $a'$, $b'$, et ainsi de suite, on aura l’équation:
\begin{equation*}\tag*{(22)}
\left\{\begin{gathered}
\Dsum\nolimits'\frac{1}{(ax^2+2bxy+cy^2)^s}+\Dsum\nolimits'\frac{1}{(a'x^2+2b'xy+c'y^2)^s}+\Dcdots{3}\\
=\Dsum\frac{1}{n^s}\cdot\Dsum\delta^{\frac{1}{2}(n-1)}\,\varepsilon^{\frac{1}{8}(n^2-1)}\Dleg{n}{P}\frac{1}{n^s}.
\end{gathered}\right.
\end{equation*}

Il s’agira maintenant de voir ce que les différents termes de cette équation deviendront, lorsqu’après avoir posé $s=1+\varrho$, la variable positive $\varrho$ devient moindre que toute grandeur donnée. A cet effet, nous décomposerons chacun des termes du premier membre, le premier:
\[\Dsum\nolimits'\frac{1}{(ax^2+2bxy+cy^2)^{1+\varrho}},\]
par exemple, en autant de sommes partielles qu’il y a de systèmes de la forme:
\[x=2Dv+\alpha,\quad y=2Dw+\gamma,\]
qui rendent le trinôme $ax^2+2bxy+cy^2$ premier à $2D$. Soit:
\begin{gather*}
\Dsum\frac{1}{(ax^2+2bxy+cy^2)^{1+\varrho}}\;;\quad x>0,\quad y>0,\quad y\leqq\frac{aU}{T-bU}\,x,\\
x=2Dv+\alpha,\quad y=2Dw+\gamma,
\end{gather*}
l’une de ces sommes partielles, dans laquelle la sommation double relative à $v$ et $w$ doit s’étendre à toutes les valeurs entières depuis $-\infty$ jusqu’à $\infty$\DMark{*)}\PrintNote{L0474-1}{454}{\DMark{*)}\, Compatibles avec les conditions précédentes.\DMark{\textsuperscript{1)}}}\PrintNote{L0474-2}{454}{\DMark{\textsuperscript{1)}}\, Anmerkung von Dirichlet’s Hand in dem an Gauss gesandten Exemplar.\quad K.}. Pour obtenir l’expression de cette somme, nous désignerons par $\sigma$ une variable positive quelconque, et nous chercherons le nombre qui exprime combien de fois le trinôme $ax^2+2bxy+cy^2$ dans la double sommation obtient une valeur non-supérieure à $\sigma$. Or, d’après la construction géométrique indiquée dans le \S.~4, la recherche dont il s’agit, revient évidemment à la question de savoir combien dans l’intérieur ou sur le contour du secteur hyperbolique, terminé d’une part par les droites:
\[y=0,\quad y=\frac{aU}{T-bU}\,x,\]
et de l’autre par l’arc de la première branche de l’hyperbole:
\[ax^2+2bxy+cy^2=\sigma,\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{475}{XXVIII}{455}\DHead{455}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}}%
\Folio{L0475}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0475}{455}}%
\noindent il y a de points dont les coordonnées $x$ et $y$ sont de la forme:
\[x=2Dv+\alpha,\quad y=2Dw+\gamma.\]
Ajoutons, pour être tout à fait exact, quoique cela n’influe en rien sur le résultat définitif, que l’on doit faire abstraction de ceux des points en question qui pourraient se trouver sur la partie du contour, formée par l’axe de $x$. Si l’on a recours aux coordonnées polaires $r$ et $\varphi$, liées aux coordonnées rectangulaires $x$ et $y$ par les équations $x=r\cos\varphi$, $y=r\sin\varphi$, l’aire du secteur sera:
\[\tfrac{1}{2}\!\int r^2d\varphi=\tfrac{1}{2}\sigma\!\int\frac{d\varphi}{a\cos^2\varphi+2b\cos\varphi\sin\varphi+c\sin^2\varphi},\]
les limites de l’intégrale étant zéro et l’angle aigu dont la tangente trigonométrique est $\frac{aU}{T-bU}$. L’intégration étant effectuée par les méthodes connues, on trouvera pour l’aire dont il s’agit, cette expression très simple:
\[\frac{\sigma}{2\sqrt{D}}\log(T+U\sqrt{D}).\]
Au moyen de ce résultat et du second lemme du \S.~1, on conclura que le nombre que nous nous étions proposé de déterminer, peut être mis sous la forme:
\[\frac{\sigma}{8\sqrt{D^5}}\log(T+U\sqrt{D})+\sigma^\delta\psi(\sigma),\]
l’exposant constant $\delta$ étant compris entre $\frac{1}{2}$ et 1, et la fonction $\psi(\sigma)$ restant finie, quelque grande que l’on suppose la variable $\sigma$. Il suit de là et du premier des théorèmes du \S.~1, que la somme partielle que nous considérons, est:
\[\frac{1}{8\sqrt{D^5}}\log(T+U\sqrt{D})\,\frac{1}{\varrho},\]
et comme d’après les résultats du \S.~5, le nombre des sommes partielles contenues dans la même somme totale, est $4D\varDelta$ ou $2D\varDelta$, suivant que $D$ est pair ou impair, on conclura que chacun des termes du premier membre de l’équation (22) est selon ces deux cas, et pour une valeur infiniment petite de $\varrho$:
\[\frac{\varDelta}{2\sqrt{D^3}}\log(T+U\sqrt{D})\,\frac{1}{\varrho},\quad\text{ou}\quad\frac{\varDelta}{4\sqrt{D^3}}\log(T+U\sqrt{D})\,\frac{1}{\varrho}.\]
Si donc nous désignons par $h$ le nombre des formes différentes du déterminant $D$, le premier membre sera:
\[\frac{h\varDelta}{2\sqrt{D^3}}\log(T+U\sqrt{D})\,\frac{1}{\varrho},\quad\text{ou}\quad\frac{h\varDelta}{4\sqrt{D^3}}\log(T+U\sqrt{D})\,\frac{1}{\varrho},\]
selon que $D$ est pair ou impair.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{476}{XXVIII}{456}\DHead{456}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}}%
\Folio{L0476}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0476}{456}}%
Comme, d’un autre côté et en vertu des résultats (13) et (14), le second membre est respectivement dans ces deux cas:
\[\frac{\varDelta}{D}\cdot\frac{1}{\varrho}\,\Dsum\delta^{\frac{1}{2}(n-1)}\,\varepsilon^{\frac{1}{8}(n^2-1)}\Dleg{n}{P}\frac{1}{n}\quad\text{ou}\quad\frac{\varDelta}{2D}\cdot\frac{1}{\varrho}\,\Dsum\delta^{\frac{1}{2}(n-1)}\,\varepsilon^{\frac{1}{8}(n^2-1)}\Dleg{n}{P}\frac{1}{n},\]
on conclura, en supprimant le facteur $\frac{1}{\varrho}$, commun aux deux membres:
\begin{equation*}\tag*{(23)}
h=\frac{2\sqrt{D}}{\log(T+U\sqrt{D})}\Dsum\delta^{\frac{1}{2}(n-1)}\,\varepsilon^{\frac{1}{8}(n^2-1)}\Dleg{n}{P}\frac{1}{n},
\end{equation*}
équation qui convient à un déterminant positif (non-carré) quelconque, pair ou impair, et dans laquelle $T$ et $U$ sont les plus petits entiers positifs, autres que 1 et 0, qui satisfont à l’équation $t^2-Du^2=1$.

IV. Le cas où le déterminant positif $D$ est de la forme $4\nu+1$, et où les formes de ce déterminant dont il s’agit de déterminer le nombre $h$, sont celles de l’ordre improprement primitif, étant entièrement semblable à celui que nous venons de traiter en détail, nous nous contenterons de rapporter le résultat qui répond à ce cas, et qui est contenu dans les équations qui suivent:
\begin{equation*}\tag*{(24)}
\left\{\begin{aligned}
h&=\phantom{\frac{1}{3}\,}\frac{2\sqrt{D}}{\log\tfrac{1}{2}(T+U\sqrt{D})}\Dsum\Dleg{n}{P}\frac{1}{n}, &\quad& D\equiv1\Dmod{8},\\
h&=\frac{1}{3}\,\frac{2\sqrt{D}}{\log\tfrac{1}{2}(T+U\sqrt{D})}\Dsum\Dleg{n}{P}\frac{1}{n}, && D\equiv5\Dmod{8},
\end{aligned}\right.
\end{equation*}
dans lesquelles $T$ et $U$ désignent les moindres entiers positifs, autres que 2 et 0, qui satisfont à l’équation $t^2-Du^2=4$.

V. Nous nous occuperons maintenant de la recherche déjà indiquée dans le \S.~3, en prouvant que les genres énumérés d’après les principes connus et que nous avons rappelés dans le paragraphe cité, existent tous réellement et contiennent chacun le même nombre de formes. Soient à cet effet:
\begin{equation*}\tag*{(25)}
\varphi,\quad\varphi',\quad\varphi'',\quad\Ddots{3}\qquad|\qquad\psi,\quad\psi',\quad\psi'',\quad\Ddots{3}
\end{equation*}
les expressions qui servent à faire cette énumération pour un déterminant quelconque, soit qu’il s’agisse des formes proprement primitives, soit qu’il s’agisse de celles qui composent l’ordre improprement primitif, lorsque ce dernier ordre existe pour le déterminant donné. Les déterminants carrés étant exclus, la premiére partie de la ligne précédente contiendra au moins un terme, et il résulte de l’inspection des deux tableaux donnés dans le \S.~3, que les expressions%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{477}{XXVIII}{457}\DHead{457}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}\DSig{G. Lejeune Dirichlet’s Werke.}{58}}%
\Folio{L0477}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0477}{457}}%
$\varphi$, $\varphi'$, $\varphi''$, \Ddots{3} qui forment cette première partie, sont toujours telles qu’on ait:
\begin{equation*}
\tag*{(26)}
\varphi\varphi'\varphi''\Dcdots{3}=\delta^{\frac{1}{2}(m-1)}\varepsilon^{\frac{1}{8}(m^2-1)}\Dleg{m}{P}.
\end{equation*}

Nous désignerons généralement par $\chi$ l’une quelconque des expressions (25), ou l’un quelconque des produits que l’on peut former avec ces expressions, en les combinant 2 à 2, 3 à 3, et ainsi de suite, ou enfin le produit de toutes, en n’excluant que le seul produit (26), autrement dit, nous désignerons par $\chi$ l’un quelconque des termes de l’expression développée:
\begin{equation*}
\tag*{(27)}
[(1+\varphi)(1+\varphi')(1+\varphi'')\Ddots{3}][(1+\psi)(1+\psi')(1+\psi'')\Ddots{3}]-\varphi\varphi'\varphi''\Dcdots{3}-1.
\end{equation*}
\noindent Si nous conservons à la lettre $\lambda$ la même signification que nous lui avons donnée dans le \S. 3, le nombre des expressions $\chi$ sera $2^\lambda-2$. Cela supposé, nous allons faire voir que si l’on partage le nombre total $h$ des formes qui répondent au déterminant donné, en deux groupes comprenant respectivement $H$ et $H'$ formes, en rangeant dans le premier groupe toutes celles qui satisfont à la condition $\chi=1$, et dans le second celles qui remplissent la condition opposée $\chi=-1$, on aura toujours:
\[H-H'=0.\]
\noindent Pour prouver ce dont il s’agit, il suffira d’appliquer l’analyse dont nous avons fait usage, en partant de l’équation (12), à l’équation plus générale (11), après avoir attribué dans cette dernière à $\theta$, $\eta$, $P_2$ et $R_1$ des valeurs qui font coïncider l’expression $\theta^{\frac{1}{2}(m-1)}\eta^{\frac{1}{8}(m^2-1)}\Dleg{m}{P_2R_1}$ avec $\chi$. Il est facile de voir qu’en remplissant cette condition, il ne peut arriver qu’on ait à la fois, soit:
\[\theta=1,\quad \eta=1,\quad P_2R_1=\pm1,\]
\noindent soit:
\[\delta\theta=1,\quad \varepsilon\eta=1,\quad P_1R_1=\pm1.\]
\noindent L’impossibilité du premier système de valeurs simultanées résulte de ce que $\chi$ contient au moins un facteur de l’une des formes:
\[(-1)^{\frac{1}{2}(m-1)},\quad (-1)^{\frac{1}{8}(m^2-1)},\quad \Dleg{m}{p},\quad \Dleg{m}{r};\]
\noindent et pour que le second pût avoir lieu, il faudrait que l’on eût $\theta=\delta$, $\eta=\varepsilon$, $P_2R_1=\pm P$, ce qui donnerait à $\chi$ la forme:
\[\delta^{\frac{1}{2}(m-1)}\varepsilon^{\frac{1}{8}(m^2-1)}\Dleg{m}{P}=\varphi\varphi'\varphi''\Ddots{3},\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{478}{XXVIII}{458}\DHead{458}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}}%
\Folio{L0478}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0478}{458}}%
\noindent que nous avons exclue plus haut. Il résulte de là que chacun des deux facteurs du second membre de l’équation (11) est de même nature que le second facteur du second membre de l’équation (12), et que par conséquent ces deux facteurs convergent l’un et l’autre vers une limite finie de la forme (14), lorsque la variable $\varrho$ devient infiniment petite. Pour discuter le premier membre de l’équation (11) dans la même circonstance, il faudra substituer à l’égalité (16), lorsqu’il s’agit d’un déterminant négatif et de l’ordre proprement primitif, celle-ci:
\[\Dsum\chi\frac{2^{\mu+1}}{m^s}=\pm\Dsum\frac{1}{(ax^2+2bxy+cy^2)^s}\pm\Dsum\frac{1}{(a'x^2+2b'xy+c'y^2)^s}\pm\Dcdots{3},\]
\noindent où l’on doit choisir le signe supérieur ou le signe inférieur dans chacun des termes du second membre, suivant que la forme que ce terme contient, satisfait à la condition $\chi=1$, ou à $\chi=-1$, et il faudra faire une substitution analogue dans les trois autres cas. Cela posé, on voit sans peine et sans qu’il soit nécessaire d’entrer dans aucun détail à cet égard, que le premier membre de l’équation (11), en y supposant toujours la variable $\varrho$ infiniment petite, sera, abstraction faite d’un facteur purement numérique, et qui varie suivant les quatre cas, le produit de $(H-H')\frac{1}{\varrho}$ et d’une expression telle que:
\[\frac{\varDelta}{\sqrt{D_1^3}}\pi,\quad \frac{\varDelta}{\sqrt{D^3}}\log(T+U\sqrt{D})\quad\text{ou}\quad\frac{\varDelta}{\sqrt{D^3}}\log\tfrac{1}{2}(T+U\sqrt{D}).\]
\noindent Or, cette dernière expression étant manifestement différente de zéro, il faut, pour que le premier membre reste fini comme le second, qu’on ait:
\[H-H'=0,\]
\noindent ce qu’il s’agissait de faire voir.

Au moyen de ce résultat, il nous sera facile de prouver que les formes sont également réparties entre les genres énumérés d’après les règles du \S. 3. Soit pour abréger $2^{\lambda-1}=\varkappa$, et désignons par $h_1$, $h_2$, $h_3$, \Ddots{3}, $h_\varkappa$ les nombres des formes contenues dans les différents genres, rangés dans un ordre quelconque, les termes de la suite précédente qui répondraient à des genres non-existants étant supposés égaux à zéro. Si maintenant l’on remarque que les formes qui composent un même genre, satisfont tous ou à la condition $\chi=1$, ou à la condition opposée $\chi=-1$, il est évident que toute équation de la forme:
\[H-H'=0\]
\noindent peut s’écrire comme il suit:
\begin{equation*}
\tag*{(28)}
h_1\pm h_2\pm h_3\pm\Ddots{3}\pm h_\varkappa=0.
\end{equation*}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{479}{XXVIII}{459}\DHead{459}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}\DSig{}{58\textsuperscript{*}}}%
\Folio{L0479}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0479}{459}}%
\noindent Nous avons donné dans cette équation le signe $+$ au premier terme; le signe de tout autre terme est $+$ ou $-$, selon que le genre auquel ce terme correspond, satisfait à la même condition $\chi=\pm1$ que celui auquel se rapporte $h_1$, ou à la condition opposée. Il s’agira maintenant d’examiner combien de fois, dans l’ensemble des équations analogues à la précédente et dont le nombre est $2^\lambda-2$, comme celui des expressions $\chi$, un terme quelconque $h_\omega$, autre que le premier, a le signe $+$ ou le signe $-$, ou autrement dit, combien de fois ce terme a un signe égal ou opposé à celui du premier terme. Soit à cet effet:
\[\varphi=\alpha,\quad \varphi'=\alpha',\quad \varphi''=\alpha'',\quad \Ddots{3}\quad|\quad \psi=\beta,\quad \psi'=\beta',\quad \psi''=\beta'',\quad \Ddots{3}\]
\noindent le caractère complet du genre pour lequel $h_1$ désigne le nombre des formes, $\alpha$, $\alpha'$, $\alpha''$, \Ddots{3}; $\beta$, $\beta'$, $\beta''$, \Ddots{3} étant des valeurs déterminées de la forme $\pm1$, dont les premières satisfont à la condition $\alpha\alpha'\alpha''\Dcdots{3}=1$. Soit de même:
\[\varphi=\mathrm{a},\quad \varphi'=\mathrm{a}',\quad \varphi''=\mathrm{a}'',\quad \Ddots{3}\quad|\quad \psi=\mathrm{b},\quad \psi'=\mathrm{b}',\quad \psi''=\mathrm{b}'',\quad \Ddots{3}\]
\noindent le caractère complet du genre auquel se rapporte $h_\omega$. Cela posé, il suffit de se reporter à l’expression (27) dont le développement donne toutes les expressions $\chi$, pour voir que l’excès du nombre des cas où $h_1$ et $h_\omega$ ont le même signe, sur celui où ils sont précédés de signes opposés, sera donné par l’expression qui suit:
\[[(1+\alpha\mathrm{a})(1+\alpha'\mathrm{a}')\Ddots{3}][(1+\beta\mathrm{b})(1+\beta'\mathrm{b}')\Ddots{3}]-\alpha\mathrm{a}\alpha'\mathrm{a}'\Ddots{3}-1.\]
\noindent Or les deux caractères complets étant différents, on ne saurait avoir à la fois:
\[\alpha\mathrm{a}=1,\quad \alpha'\mathrm{a}'=1,\quad \Ddots{3};\quad \beta\mathrm{b}=1,\quad \beta'\mathrm{b}'=1,\quad \Ddots{3};\]
\noindent la première partie de l’expression précédente a donc la valeur zéro, et comme l’on a évidemment:
\[\alpha\mathrm{a}\pdot\alpha'\mathrm{a}'\Dcdots{3}=1,\]
\noindent l’excès dont il s’agit a la valeur $-2$. Il suit de là que si l’on ajoute toutes les équations de la forme (28), dont le nombre est $2^\lambda-2$, et l’équation évidente:
\[2h_1+2h_2+2h_3+\Dcdots{3}+2h_\varkappa=2h,\]
\noindent il en résultera celle-ci: $2^\lambda h_1=2h$, et par suite $h_1=\frac{h}{2^{\lambda-1}}$, ce qui prouve que la totalité des formes se partage également entre les différents genres, le genre auquel se rapporte le nombre $h_1$, ayant été arbitrairement choisi.

On a ainsi une démonstration nouvelle et très simple de l’un des principaux théorèmes de la théorie des formes quadratiques et qui n’avait été établi%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{480}{XXVIII}{460}\DHead{460}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}}%
\Folio{L0480}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0480}{460}}%
jusqu’à présent que par le concours d’un grand nombre de considérations diverses. Voyez l’ouvrage de M. \textsc{Gauss}, art. 252, 261 et 287, III.

Il nous resterait maintenant à développer les théorèmes que contiennent les équations établies dans les quatre numéros précédents de ce paragraphe et qui sont de deux espèces, les uns résultant des expressions de $h$ telles que nous les avons obtenues dans ce qui précède, les autres exigeant au contraire que l’on effectue préalablement les sommations indiquées dans ces expressions, pour que le nombre $h$ se présente sous une forme purement arithmétique. Comme les résultats dont il s’agit, sont très nombreux et pour la plupart entièrement nouveaux, il sera convenable de les présenter avec quelque étendue. Par cette raison j’en remettrai l’exposition à la continuation de ces recherches, et je terminerai cette première partie, en remplissant l’engagement que j’ai pris dans le mémoire déjà cité sur la progression arithmétique. D’après le \S. 11 de ce mémoire\DMark{*)}\PrintNote{L0480-1}{460}{\DMark{*)}\, S. 341 dieser Ausgabe von G. Lejeune Dirichlet’s Werken.\quad K.}, il reste à prouver que la somme:
\[\Dsum(\pm1)^\alpha(\pm1)^\beta(\pm1)^\gamma(\pm1)^{\gamma'}\Dcdots{3}\frac{1}{n}\]
\noindent dans laquelle les signes supérieurs n’ont pas simultanément lieu, a une valeur différente de zéro.

Partageons les nombres premiers positifs $p$, $p'$, $p''$, \Ddots{3} auxquels se rapportent les valeurs ambiguës de la forme $\pm1$, à partir de la troisième, en deux groupes, en comprenant dans le premier groupe tous ceux de ces nombres premiers, auxquels le signe inférieur correspond. En continuant à représenter par $p$, $p'$, $p''$, \Ddots{3} les nombres du premier groupe, soit:
\[\pm pp'p''\Ddots{3}=P,\]
\noindent le double signe restant à fixer; soient encore $r$, $r'$, $r''$, \Ddots{3} ceux du second groupe et posons:
\[rr'r''\Ddots{3}=R.\]
\noindent Cela posé, il résulte de la signification des lettres $\alpha$, $\beta$, $\gamma$, $\gamma'$, \Ddots{3}, expliquée dans le \S. 7 du mémoire cité, que la somme précédente peut être mise sous la forme:
\[\Dsum(\pm1)^{\frac{1}{2}(n-1)}(\pm1)^{\frac{1}{8}(n^2-1)}\Dleg{n}{P}\frac{1}{n}\mathpunct{\cdot}\]
\noindent Si maintenant l’on suppose le signe arbitraire dans l’équation:
\[\pm pp'p''\Ddots{3}=P\;.\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{481}{XXVIII}{461}\DHead{461}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}}%
\Folio{L0481}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0481}{461}}%
\noindent tellement choisi que le nombre $P$ soit de la forme $4\mu+1$ ou de la forme $4\mu+3$, suivant que le signe donné dans l’expression $(\pm1)^{\frac{1}{2}(n-1)}$ est le signe supérieur ou inférieur, il est évident que la somme précédente coïncidera avec celle que contient l’expression obtenue plus haut pour le nombre $h$ des formes qui répondent au déterminant $D$, en supposant ce déterminant égal à $PR^2$ ou à $2PR^2$, suivant que le signe donné dans l’expression $(\pm1)^{\frac{1}{8}(n^2-1)}$ est le signe supérieur ou le signe inférieur. On conclut de là que la somme que nous avions à considérer, est en effet toujours différente de zéro, puisque, s’il en était autrement, le nombre $h$ se réduirait lui-même à zéro, ce qui est impossible, comme on le voit par la forme $x^2-Dy^2$, qui a lieu quel que soit le déterminant $D$.\DMark{*)}\PrintNote{L0481-1}{461}{\DMark{*)}\, Hier schliesst der erste im 19. Bande des CRELLE’schen Journals abgedruckte, vom 4. Juli 1839 datirte Theil der Abhandlung.\quad K.}

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 7.
\end{center}

Nous allons maintenant développer les conséquences qui dérivent des équations établies dans les 4 premiers numéros du paragraphe précédent, en commençant par celles qui s’obtiennent indépendamment de la sommation des deux séries générales contenues dans les expressions de $h$. Nous passerons ensuite à celles qui résultent de cette sommation, que l’on peut effectuer soit par l’intégration d’une fraction rationnelle, soit au moyen des séries connues de sinus ou de cosinus.

Reprenons l’équation (17), dans laquelle les deux sommations relatives à $n$ doivent s’étendre à tous les entiers positifs impairs et premiers au déterminant négatif $D$. Si dans la première de ces deux sommes l’on écrit $n'$ à la place de $n$, l’équation pourra se mettre sous la forme:
\begin{equation*}
\tag*{(1)}
\Dsum'\frac{1}{(ax^2+2bxy+cy^2)^s}+\Dsum'\frac{1}{(a'x^2+2b'xy+c'y^2)^s}+\Dcdots{3}=2\Dsum\delta^{\frac{1}{2}(n-1)}\varepsilon^{\frac{1}{8}(n^2-1)}\Dleg{n}{P}\frac{1}{(nn')^s},
\end{equation*}
\noindent le signe $\Dsum$ indiquant une double sommation relative à $n$ et $n'$. Il est facile de donner à cette série la forme d’une série simple, en réunissant en un seul tous les termes pour lesquels le produit $nn'$ a la même valeur. On aura ainsi pour terme général $\sigma_n\frac{1}{n^s}$, $n$ ayant toujours la même signification que précédemment, et $\sigma_n$ désignant l’excès du nombre des diviseurs $k$ de $n$ qui satisfont à la condition:
\[\delta^{\frac{1}{2}(k-1)}\varepsilon^{\frac{1}{8}(k^2-1)}\Dleg{k}{P}=1,\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{482}{XXVIII}{462}\DHead{462}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}}%
\Folio{L0482}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0482}{462}}%
\noindent sur celui de ces diviseurs qui satisfont à la condition opposée:
\[
\delta^{\frac{1}{2}(k-1)}\varepsilon^{\frac{1}{8}(k^2-1)}\Dleg{k}{P}=-1.
\]

\noindent Le premier membre peut également se réduire à une série simple de forme analogue et dont le terme général a pour coefficient le nombre qui exprime combien de fois l’entier $n$ peut être représenté par la totalité des formes quadratiques, en attribuant aux indéterminées $x$ et $y$ de ces formes des valeurs quelconques positives ou négatives, premières entre elles ou non. En désignant le nombre dont il s’agit par $\tau_n$, on aura:
\[
\Dsum\tau_n\frac{1}{n^s}=2\Dsum\sigma_n\frac{1}{n^s}\mathpunct{\cdot}
\]

\noindent Cette équation ayant lieu pour toute valeur de l’indéterminée $s$, supérieure à l’unité, il est facile d’en conclure qu’on a $\tau_n=2\sigma_n$.

Ce résultat et celui qui se déduit de la même manière de l’équation (20), après en avoir mis le second membre sous la forme:
\[
2\Dsum\Dleg{n}{P}\frac{1}{(2nn')^s},
\]

\noindent peuvent être réunis dans l’énoncé commun que voici et dans lequel nous distinguons en formes de première et de seconde espèce celles que nous avons appelées précédemment proprement et improprement primitives\DMark{*)}\PrintNote{L0482-1}{462}{\DMark{*)}\, J’ai cru devoir sur ce point m’écarter de la terminologie adoptée dans les Disq. arithm., pour pouvoir conserver dans les dénominations l’analogie qui existe entre les objets qu’elles servent à désigner. Les formes quadratiques à coefficients complexes dont nous aurons à nous occuper dans la suite de ces recherches, présentent sous le rapport dont il s’agit ici, une variété plus grande que les formes ordinaires, et à laquelle les expressions employées par M. \textsc{Gauss} ne s’adapteraient que difficilement. En effet dans les formes de cette nature, le plus grand diviseur commun de $a$, $2b$, $c$ peut être l’unité, le nombre $1+\sqrt{-1}$, ou enfin le nombre 2, en supposant toujours celui de $a$, $b$, $c$ égal à l’unité.}.

„$n$ étant un entier positif impair et premier au déterminant négatif $D$, si l’on désigne par $\sigma$ l’excès du nombre des diviseurs $k$ de $n$ qui sont tels qu’on ait $\delta^{\frac{1}{2}(k-1)}\varepsilon^{\frac{1}{8}(k^2-1)}\Dleg{k}{P}=1$ (où $\delta$, $\varepsilon$ et $P$ ont la signification que nous avons fixée au \S.~6), sur celui de ces diviseurs qui remplissent la condition opposée $\delta^{\frac{1}{2}(k-1)}\varepsilon^{\frac{1}{8}(k^2-1)}\Dleg{k}{P}=-1$, le double du nombre $\sigma$ exprimera de combien de manières différentes l’entier $n$ $(2n)$ est susceptible d’être représenté par le système complet des formes de première (seconde) espèce, dont $D$ est le déterminant.“%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{483}{XXVIII}{463}\DHead{463}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}}%
\Folio{L0483}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0483}{463}}%
Il importe de remarquer que ce résultat présente les mêmes cas d’exception que le théorème I du \S.~4, et que le nombre des représentations est respectivement pour ces deux cas $4\sigma$ ou $6\sigma$.

En attribuant à $D$ des valeurs déterminées, on obtient des théorèmes très simples tels que ceux-ci:

\begin{quote}
„Le nombre des solutions de l’équation $x^2+y^2=n$ est égal au quadruple de l’excès du nombre des diviseurs de $n$ qui ont la forme $4\nu+1$, sur celui des diviseurs compris dans la forme $4\nu+3$.“

„Le nombre des solutions de l’équation $x^2+2y^2=n$ est égal au double de l’excès des diviseurs de $n$, qui sont de l’une des formes $8\nu+1$, 3, sur celui de ces diviseurs qui sont de l’une de celles-ci: $8\nu+5$, 7.“
\end{quote}

\noindent Et ainsi de suite.

Le premier de ces théorèmes particuliers était déjà connu. M. \textsc{Jacobi} qui l’avait d’abord conclu du rapprochement de deux séries qui appartiennent à la théorie des fonctions elliptiques, en a donné depuis une démonstration purement arithmétique\DMark{*)}\PrintNote{L0483-1}{463}{\DMark{*)}\, Voyez le Tome XII du Journal de \textsc{Crelle} p.~167.}.

On peut, par des considérations du même genre, parvenir au résultat général énoncé ci-dessus en partant du théorème déjà cité du \S.~4. C’est ce que nous allons faire voir en peu de mots en nous bornant au cas où les formes sont de la première espèce, le même raisonnement s’appliquant à l’autre cas. Supposons en premier lieu que les diviseurs simples de $n$ soient tous de l’espèce de ceux que nous avons désignés par $f$, et posons $n=f_1^{\lambda_1}f_2^{\lambda_2}f_3^{\lambda_3}\Ddots{3}$, $f_1$, $f_2$, $f_3$, \Ddots{3} désignant des nombres premiers inégaux. Pour faire l’énumération complète de toutes les représentations dont $n$ est susceptible, nous les rangerons en groupes, en comprenant dans le même groupe celles de ces représentations pour lesquelles le plus grand diviseur commun des indéterminées $x$ et $y$ a la même valeur $l$, dont le carré devra évidemment diviser $n$. Il est évident que le nombre des représentations contenues dans un pareil groupe, est le même que celui des représentations de l’entier $\frac{n}{l^2}$, en assujettissant les indéterminées $x$ et $y$ à être premières entre elles. Or il résulte de la supposition faite sur la nature de $f_1$, $f_2$, \Ddots{3} et du théorème déjà cité, que ce dernier nombre est exprimé par $2\pdot2^\mu$, $\mu$ désignant le nombre des diviseurs simples inégaux de $\frac{n}{l^2}\cdot$%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{484}{XXVIII}{464}\DHead{464}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}}%
\Folio{L0484}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0484}{464}}%
Tout se réduit donc à déterminer la somme des puissances $2^\mu$ qui correspondent aux entiers de la forme $\frac{n}{l^2}\cdot$ Pour obtenir cette somme, considérons le polynôme:
\[
F_1=2f_1^{\lambda_1}+2f_1^{\lambda_1-2}+2f_1^{\lambda_1-4}+\Dcdots{3}
\]

\noindent qui doit être continué tant que les exposants ne deviennent pas négatifs, et dans lequel le coefficient du dernier terme est supposé égal à 2 ou à 1, selon que l’exposant de ce terme a la valeur 1 ou 0. Le produit développé de ce polynôme et des polynômes analogues relatifs à $f_2$, $f_3$, \Ddots{3} étant évidemment composé de tous les termes de la forme $2^\mu\frac{n}{l^2}$, on obtiendra la somme des puissances $2^\mu$, en remplaçant les nombres $f_1$, $f_2$, \Ddots{3} par l’unité. Mais par ce changement $F_1$, $F_2$, \Ddots{3} deviendront respectivement $\lambda_1+1$, $\lambda_2+1$, \Ddots{3}, d’où l’on conclut que le nombre des représentations qu’il s’agit d’obtenir, est égal au double du produit $(\lambda_1+1)(\lambda_2+1)\Ddots{3}$, qui exprime, comme l’on sait, le nombre des diviseurs de $n$. On voit que dans ce premier cas, le résultat est conforme à l’énoncé général, puisque dans ce cas, où les diviseurs remplissent tous la première des deux conditions exprimées dans cet énoncé, le nombre des diviseurs ne diffère pas de l’excès désigné par $\sigma$. Passons maintenant au cas général où $n$ renferme aussi des nombres premiers $g$, tels qu’on ait:
\[
\delta^{\frac{1}{2}(g-1)}\varepsilon^{\frac{1}{8}(g^2-1)}\Dleg{g}{P}=-1,
\]

\noindent et posons:
\[
n=f_1^{\lambda_1}f_2^{\lambda_2}\Ddots{3}\times g_1^{\nu_1}g_2^{\nu_2}\Ddots{4}
\]

Il est facile de conclure du cas déjà examiné que dans cette supposition le nombre des représentations dont $n$ est susceptible, sera exprimé par $2(\lambda_1+1)(\lambda_2+1)\Ddots{3}$, lorsque les exposants $\nu_1$, $\nu_2$, \Ddots{3} sont tous pairs, et se réduit au contraire à zéro, lorsque cette circonstance n’a pas lieu. Nous avons donc à prouver que l’excès $\sigma$ a la valeur $(\lambda_1+1)(\lambda_2+1)\Ddots{3}$ ou la valeur zéro, selon que $n$ se trouve dans le premier ou le second de ces deux cas. Pour y parvenir, faisons le produit des expressions:
\[
1+f_1+\Dcdots{3}+f_1^{\lambda_1},\quad 1+f_2+\Dcdots{3}f_2^{\lambda_2},\quad \Ddots{3},\quad 1+g_1+\Dcdots{3}+g_1^{\nu_1},\quad 1+g_2+\Dcdots{3}g_2^{\nu_2},\quad \Ddots{3}
\]

\noindent dont les différents termes donnent tous les diviseurs de $n$. L’un quelconque de ces diviseurs étant désigné par $k$, on aura $\delta^{\frac{1}{2}(k-1)}\varepsilon^{\frac{1}{8}(k^2-1)}\Dleg{k}{P}=\pm1$, le signe supérieur ou inférieur ayant lieu, selon que le nombre des facteurs $g_1$, $g_2$, \Ddots{3}%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{485}{XXVIII}{465}\DHead{465}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}\DSig{G. Lejeune Dirichlet’s Werke.}{59}}%
\Folio{L0485}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0485}{465}}%
contenus dans $k$ sera pair ou impair. On conclut de là que le produit précédent se changera en $\sigma$, si l’on y fait $1=f_1=f_2=\Dcdots{3}$, $-1=g_1=g_2=\Dcdots{4}$ Le produit deviendra ainsi:
\[
(\lambda_1+1)(\lambda_2+1)\Ddots{3}\times\frac{1-(-1)^{\nu_1+1}}{2}\cdot\frac{1-(-1)^{\nu_2+1}}{2}\Dcdots{3},
\]

\noindent et il est évident que cette expression est en effet $(\lambda_1+1)(\lambda_2+1)\Ddots{3}$, lorsque $\nu_1$, $\nu_2$, \Ddots{3} sont tous pairs, et zéro dans tout autre cas.

Les résultats précédents sont relatifs au cas où le déterminant $D$ est un entier négatif. Il existe des propriétés analogues pour les formes dont le déterminant est positif. Pour établir ces propriétés, on peut faire usage des séries que nous avons considérées dans les Nos. III et IV du \S.~6. On peut aussi y parvenir par des raisonnements purement arithmétiques entièrement semblables à ceux que nous venons d’indiquer, et en prenant pour point de départ le théorème III du \S.~4.

Il serait donc inutile d’entrer dans de nouveaux détails à cet égard, et nous nous bornerons à énoncer les résultats qui se rapportent aux formes à déterminant positif. Mais il est bon de faire précéder cet énoncé d’une remarque propre à le simplifier et qui concerne les conditions auxquelles les coefficients des formes à déterminant positif ont été assujetties dans les \S\S.~4 et 6. On y a supposé, que les coefficients de chacune de ces formes, telle que $ax^2+2bxy+cy^2$, étaient les deux premiers positifs, le troisième négatif. Or de ces conditions la première et la troisième sont seules nécessaires, et tout ce qui a été démontré dans les paragraphes cités, subsiste également lorsque $b$ est négatif ou zéro. Nous n’avons en effet eu nulle part égard au signe du coefficient moyen, si ce n’est dans le No. III du \S.~6, pour prouver que l’expression $ax^2+2bxy+cy^2$ est positive, lorsqu’on y suppose:
\[
x>0,\quad y>0,\quad y\leqq\frac{aU}{T-bU}x.
\]

\noindent Mais il est facile de voir que ce résultat ne dépend pas non plus du signe de $b$. Pour s’en assurer, on remarquera que la dernière des inégalités précédentes peut se mettre sous la forme $(ax+by)U\geqq yT$, d’où l’on conclut, le second membre étant positif, $(ax+by)^2U^2\geqq y^2T^2$. On a, d’un autre côté, $T^2>DU^2$, et par suite en multipliant, $(ax+by)^2>Dy^2$, ou ce qui revient au même, le coefficient $a$ étant positif, $ax^2+2bxy+cy^2>0$; ce qu’il s’agissait de prouver.

En ayant égard à la remarque qui vient d’être faite, et désignant comme%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{486}{XXVIII}{466}\DHead{466}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}}%
\Folio{L0486}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0486}{466}}%
précédemment par $\omega$ l’unité ou le nombre 2, selon qu’il s’agira de formes de première ou de seconde espèce, on pourra réunir les résultats dont il s’agit dans l’énoncé suivant.

„$D$ étant un entier positif (non-carré) et $T$ et $U$ désignant les plus petites valeurs positives de $t$ et $u$ (autres que $\omega$ et 0) qui satisfont à l’équation $t^2-Du^2=\omega^2$, supposons que:
\[
ax^2+2bxy+cy^2,\quad a'x^2+2b'xy+c'y^2,\quad \Ddots{3}
\]

\noindent soient les formes différentes de première (seconde) espèce, ayant le nombre $D$ pour déterminant, ces formes étant tellement choisies que les coefficients de $x^2$ soient tous positifs, et ceux de $y^2$ tous négatifs; supposons encore que les indéterminées $x$ et $y$ ne doivent recevoir que des valeurs positives, et soient de plus assujetties dans la première de ces formes à la condition $y\leqq\frac{aU}{T-bU}x$, et dans les autres à des conditions analogues. Cela étant et $n$ désignant un entier positif, impair et premier à $D$, je dis que le nombre des représentations différentes dont $\omega n$ est susceptible au moyen des formes données, est égal à l’excès du nombre des diviseurs $k$ de $n$, pour lesquels l’expression $\delta^{\frac{1}{2}(k-1)}\varepsilon^{\frac{1}{8}(k^2-1)}\Dleg{k}{P}$ a la valeur 1, sur celui de ces diviseurs qui donnent à la même expression la valeur $-1$.“

Pour appliquer ce théorème à un cas particulier, soit $D=2$. On a alors $\omega=1$, $T=3$, $U=2$, $\delta=1$, $\varepsilon=-1$, $P=1$, et le système complet des formes se réduit à un seul terme, pour lequel nous pouvons prendre la forme $x^2-2y^2$. Le résultat relatif à ce cas est donc:

„Si dans l’équation $x^2-2y^2=n$, où $n$ est impair et positif, les indéterminées $x$ et $y$ ne sont susceptibles que de valeurs positives et en outre telles qu’on ait $3y\leqq2x$, le nombre des solutions de cette équation sera exprimé par l’excès du nombre des diviseurs de $n$ qui ont l’une des formes $8\nu\pm1$, sur celui de ces diviseurs qui sont de l’une de celles-ci: $8\nu\pm5$.“

Comme dans l’équation (1) établie ci-dessus, de même que dans les trois équations analogues que pour abréger nous nous sommes dispensés d’écrire, les deux membres sont égaux par groupes de termes, en ce sens que le terme unique qui résulte de la réunion de tous les termes particuliers du second membre, pour lesquels le produit $nn'$ a une valeur déterminée, est identique à celui qui provient dans le premier de tous les termes particuliers pour lesquels%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{487}{XXVIII}{467}\DHead{467}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}\DSig{}{59\textsuperscript{*}}}%
\Folio{L0487}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0487}{467}}%
les formes quadratiques ont cette même valeur déterminée, on voit que la vérité de ces équations est indépendante de la forme particulière de la fonction qui y entre, et que cette fonction qui, dans ces équations telles qu’elles se sont présentées d’abord, est une puissance de l’exposant $-s$, peut être remplacée par une fonction entièrement arbitraire. Il viendra ainsi, en n’écrivant toujours que l’équation qui se rapporte au premier des quatre cas généraux:
\begin{equation*}
\tag*{(2)}\Dsum'\varphi(ax^2+2bxy+cy^2)+\Dsum'\varphi(a'x^2+2b'xy+c'y^2)+\Dcdots{3}=2\Dsum\delta^{\frac{1}{2}(n-1)}\varepsilon^{\frac{1}{8}(n^2-1)}\Dleg{n}{P}\varphi(nn'),
\end{equation*}
les signes sommatoires ayant toujours la même signification. Il faut seulement ajouter que la fonction désignée par la caractéristique $\varphi$ doit être telle que les séries précédentes soient convergentes et du nombre de celles que nous avons appelées séries de première espèce. Cette condition se trouvera remplie, par exemple, si l’on suppose:
\[\varphi(z)=q^z,\]
$q$ étant une constante réelle ou imaginaire, dont la valeur numérique ou le module soit moindre que l’unité. Ce cas est surtout remarquable, en ce qu’il permet d’effectuer l’une des sommations dans le second membre et de transformer les séries doubles contenues dans le premier, en sommes de produits de séries simples, de sorte que l’équation exprime alors un rapport entre certaines séries simples qui sont précisément celles qui se présentent dans la théorie des fonctions elliptiques. La simplification dont nous parlons, n’a toutefois lieu que pour l’équation (2) et pour l’autre équation analogue qui se rapporte à une valeur négative de $D$; elle ne s’étend pas au cas où le déterminant est positif. On peut bien, dans ce dernier cas, exécuter encore l’une des sommations indiquées dans le second membre, mais les conditions d’inégalité auxquelles sont assujetties celles relatives à $x$ et $y$ empêchent que les séries doubles en $x$ et $y$ ne soient transformées en produits de séries simples.

Comme les formules auxquelles on se trouve conduit par la réduction dont nous venons de parler, sont nouvelles et paraissent présenter quelque intérêt, nous indiquerons brièvement la manière dont on peut l’effectuer. L’équation (2), lorsqu’on y attribue à la fonction $\varphi$ la forme exponentielle, se change en celle-ci:
\begin{equation*}
\tag*{(3)}\Dsum'q^{ax^2+2bxy+cy^2}+\Dsum'q^{a'x^2+2b'xy+c'y^2}+\Dcdots{3}=2\Dsum\delta^{\frac{1}{2}(n-1)}\varepsilon^{\frac{1}{8}(n^2-1)}\Dleg{n}{P}q^{nn'}.
\end{equation*}
Dans le cas particulier où les coefficients moyens $b$, $b'$, \Ddots{3} sont tous égaux%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{488}{XXVIII}{468}\DHead{468}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}}%
\Folio{L0488}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0488}{468}}%
à zéro, le premier membre se présente immédiatement comme la somme d’un nombre limité de produits de séries simples. Soit, par exemple, $D=-2$; il n’existe alors que la seule forme $x^2+2y^2$, et la somme $\Dsum'q^{x^2+2y^2}$, dans laquelle $x^2+2y^2$ ne doit recevoir que des valeurs impaires, devra s’étendre à tous les entiers impairs $x$, et à tous les entiers pairs ou impairs $y$. En réunissant les termes qui répondent à des valeurs opposées de $x$ ou de $y$, le premier membre prendra la forme de ce produit:
\[2(q+q^{3^2}+q^{5^2}+\Dcdots{3})(1+2q^2+2q^{2\pdot2^2}+2q^{2\pdot3^2}+\Dcdots{3}).\]
\begingroup\emergencystretch=5em 
Quant au second membre, comme l’on a $\delta=-1$, $\varepsilon=-1$, $P=-1$, il deviendra $2\Dsum(-1)^{\frac{1}{2}(n-1)+\frac{1}{8}(n^2-1)}q^{nn'}$, le signe $\Dsum$ s’étendant à toutes les valeurs positives et impaires de $n$ et de $n'$. En effectuant la sommation par rapport à $n'$, on aura:\par\endgroup
\[2\Dsum(-1)^{\frac{1}{2}(n-1)+\frac{1}{8}(n^2-1)}\frac{q^n}{1-q^{2n}}.\]
On a donc dans ce cas particulier l’équation:
\[(q+q^9+q^{25}+\Dcdots{3})(1+2q^2+2q^8+2q^{18}+\Dcdots{3})=\frac{q}{1-q^2}+\frac{q^3}{1-q^6}-\frac{q^5}{1-q^{10}}-\frac{q^7}{1-q^{14}}+\Dcdots{3},\]
facile à vérifier par les formules connues de la théorie des fonctions elliptiques.

Passons à un cas plus général et qui suffira pour montrer de quelle manière la réduction dont il est question, pourra être effectuée quelle que soit la valeur négative attribuée à $D$. Soit $D=-p$, $p$ désignant un nombre premier $4\nu+3$. Dans cette supposition on a $\delta=1$, $\varepsilon=1$, $P=-p$; le second membre deviendra donc, en mettant au lieu de $\Dleg{n}{-p}$ l’expression équivalente $\Dleg{n}{p}$:
\[2\Dsum\Dleg{n}{p}q^{nn'}.\]
Comme $n$ et $n'$ doivent recevoir toutes les valeurs positives impaires et premières à $p$, l’expression précédente, en y effectuant la sommation relative à $n'$, se changera en:
\begin{equation*}
\tag*{(4)}2\Dsum\Dleg{n}{p}\frac{q^n}{1-q^{2n}}-2\Dsum\Dleg{n}{p}\frac{q^{np}}{1-q^{2np}}.
\end{equation*}

Considérons maintenant l’une des sommes doubles contenues dans le premier membre de l’équation (3), la première par exemple. D’après ce que nous avons vu au \S. 5, les valeurs simultanées que $x$ et $y$ doivent obtenir dans%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{489}{XXVIII}{469}\DHead{469}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}}%
\Folio{L0489}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0489}{469}}%
cette somme, peuvent être distribuées en un certain nombre de systèmes de la forme $x=2pu+\alpha$, $y=2pv+\gamma$, où $\alpha$ et $\gamma$ sont des entiers déterminés et $u$ et $v$ des entiers indéterminés qui doivent prendre toutes les valeurs depuis $-\infty$ jusqu’à $\infty$. On aura donc, pour la somme partielle qui répond à ce système, en mettant $ax^2+2bxy+cy^2$ sous la forme $\frac{1}{a}((ax+by)^2+py^2)$:
\[\Dsum q^{\frac{1}{a}(2p(au+bv)+a\alpha+b\gamma)^2}q^{\frac{p}{a}(2pv+\gamma)^2}.\]
Décomposons maintenant cette somme partielle à son tour en d’autres sommes, en écrivant successivement $av$, $av+1$, \Ddots{3}, $av+a-1$ à la place de $v$. On aura ainsi pour l’une quelconque de ces nouvelles sommes partielles, dont le nombre est $a$, l’expression suivante qui se rapporte à la substitution de $av+\lambda$, et dans laquelle on a fait, pour abréger, $2pb\lambda+a\alpha+b\gamma=k$, $2p\lambda+\gamma=l$:
\[\Dsum q^{\frac{1}{a}(2pa(u+bv)+k)^2}q^{\frac{p}{a}(2pav+l)^2}.\]
Or, si l’on considère maintenant la sommation relative à $u$ comme devant être effectuée la première, rien n’empêche de remplacer $u+bv$ par $u$, et le résultat prend la forme d’un produit de deux séries simples:
\begin{equation*}
\tag*{(5)}\Dsum q^{\frac{1}{a}(2pau+k)^2}\Dsum q^{\frac{p}{a}(2pav+l)^2}.
\end{equation*}
Il est d’ailleurs facile de voir que ces deux séries peuvent être réduites à la fonction si remarquable que M. \textsc{Jacobi} a introduite dans la théorie des fonctions elliptiques et qui a pour expression:
\[1-q\cos2x+2q^4\cos4x-2q^9\cos6x+\Dcdots{3}.\]
D’un autre côté, on peut aussi réduire aux fonctions elliptiques les deux séries (4), en combinant les formules connues de cette théorie avec les belles expressions que M. \textsc{Gauss} a données pour exprimer $\Dleg{n}{p}$ par une série finie de sinus ou de cosinus.

Les formules que l’on obtient ainsi, me paraissent surtout remarquables en ce que les produits de la forme (5), qui composent le premier membre, dépendent, quant à leur nombre et quant aux constantes $a$, $k$, $l$ qu’ils renferment, du nombre et des coefficients des formes quadratiques différentes qui ont lieu pour le déterminant correspondant, et il y a lieu d’espérer qu’en approfondissant le rapprochement que nous venons d’indiquer, on parviendra à des résultats plus importants et qui pourront jeter un nouveau jour sur la nature des formes%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{490}{XXVIII}{470}\DHead{470}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}}%
\Folio{L0490}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0490}{470}}%
quadratiques à déterminant négatif. C’est du moins la considération qui me détermine à proposer cet aperçu, tout incomplet qu’il est, à l’attention des géomètres.

\par\Needspace{6\baselineskip}%
\begin{center}\S. 8.\end{center}

Nous nous proposons dans ce paragraphe 1\textsuperscript{o}. d’établir la relation très simple qui existe entre les nombres des formes de première et de seconde espèce qui répondent au même déterminant et 2\textsuperscript{o}. d’examiner de quelle manière le nombre des formes d’un déterminant quelconque dépend de celui qui se rapporte à ce déterminant, divisé par le plus grand carré qu’il contient.

I. Soient $h$ et $h'$ respectivement les nombres des formes de première et de seconde espèce dont le déterminant $D$ est un entier $4\nu+1$. Si nous supposons en premier lieu $D$ négatif, l’équation (19) \S. 6 donnera, en observant qu’on a $\delta=1$, $\varepsilon=1$:
\[h=\frac{2}{\pi}\sqrt{D_1}\Dsum\Dleg{n}{P}\frac{1}{n}.\]
Il suffit de comparer cette expression aux équations (21), pour en conclure:
\[h=h',\quad D\equiv1\Dmod{8};\qquad h=3h',\quad D\equiv5\Dmod{8}.\]
Il faut seulement ajouter que la seconde de ces équations est en défaut pour $D=-3$, et qu’on a alors $h=h'$.

II. Lorsque $D$ est positif, la relation qui existe entre $h$ et $h'$, résulte de la même manière de la comparaison des équations (23) et (24). Si l’on désigne par $T$, $U$ et $T'$, $U'$, respectivement les plus petites valeurs positives qui satisfont aux équations:
\[\text{(1)}\quad t^2-Du^2=1,\qquad\qquad\text{(2)}\quad t'^2-Du'^2=4,\]
la relation dont il s’agit, sera exprimée comme il suit:
\begin{align*}
h&=\phantom{3}h'\frac{\log\frac{1}{2}(T'+U'\sqrt{D})}{\log(T+U\sqrt{D})},\quad D\equiv1\Dmod{8};\\
h&=3h'\frac{\log\frac{1}{2}(T'+U'\sqrt{D})}{\log(T+U\sqrt{D})},\quad D\equiv5\Dmod{8}.
\end{align*}

Pour réduire ce résultat à une forme plus simple, nous observerons que les solutions de l’équation (1) sont évidemment toutes comprises dans celles de l’équation (2); il suffit de considérer celles de ces dernières où $t'$ et $u'$ sont pairs et de poser $t=\frac{1}{2}t'$, $u=\frac{1}{2}u'$. Il résulte de là que si $T'$ et $U'$ sont pairs, on a $T=\frac{1}{2}T'$, $U=\frac{1}{2}U'$, et il est facile de voir que ce cas a toujours lieu%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{491}{XXVIII}{471}\DHead{471}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}}%
\Folio{L0491}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0491}{471}}%
lorsque $D$ est de la forme $8\nu+1$, puisque dans cette supposition l’équation (2) ne saurait être satisfaite par des valeurs impaires de $t'$ et $u'$. Reste à considérer le cas où $D$ a la forme $8\nu+5$, et où en même temps $T'$ et $U'$ sont impairs. Comme toutes les solutions positives de l’équation (2) sont données par la formule:
\[\frac{t'+u'\sqrt{D}}{2}=\left(\frac{T'+U'\sqrt{D}}{2}\right)^n,\]
où $n$ est un entier positif, on conclut de la remarque faite plus haut que l’on obtiendra les valeurs $T$ et $U$, en déterminant le plus petit exposant $n$ pour lequel $t'$ et $u'$ sont pairs, et en posant ensuite $T=\frac{1}{2}t'$, $U=\frac{1}{2}u'$. Or il est facile de voir que cet exposant est le nombre 3; car en faisant $n=2$, on trouve pour $u'$ la valeur impaire $T'U'$, tandis que celle qui répond à $n=3$, et qui est $\frac{1}{4}U'(3T'^2+DU'^2)$, est évidemment paire. On a donc:
\[T+U\sqrt{D}=\left(\frac{T'+U'\sqrt{D}}{2}\right)^3.\]
En appliquant les résultats précédents aux deux équations données ci-dessus, on voit que, pour un déterminant de la forme $8\nu+1$, on a toujours $h=h'$, et que lorsque $D$ a la forme $8\nu+5$, tout dépend des entiers $T'$ et $U'$; selon que ces entiers seront pairs ou impairs, on aura $h=3h'$ ou $h=h'$.

III. Venant à la seconde des questions énoncées ci-dessus, nous remarquerons d’abord qu’après avoir établi dans ce qui précède, le rapport qui a lieu entre les formes de première et de seconde espèce qui appartiennent au même déterminant, nous pouvons, dans la question qui nous reste à traiter, considérer les formes qu’il s’agit de comparer, quant à leur nombre, comme appartenant à la première espèce. Soient $D$ et $D'=DS^2$ les deux déterminants, $D$ n’ayant pas de facteur carré et $S$ étant supposé positif, et désignons par $h$ et $h'$ les nombres des formes qui répondent respectivement à ces deux déterminants. Comme les quantités $\delta$, $\varepsilon$, $P$ sont évidemment les mêmes pour ces deux déterminants, si l’on suppose en premier lieu $D$ négatif, on aura en vertu de l’équation (19) du \S. 6:
\[h=\frac{2\sqrt{D_1}}{\pi}\Dsum\delta^{\frac{1}{2}(n-1)}\varepsilon^{\frac{1}{8}(n^2-1)}\Dleg{n}{P}\frac{1}{n},\quad h'=\frac{2S\sqrt{D_1}}{\pi}\Dsum\delta^{\frac{1}{2}(n-1)}\varepsilon^{\frac{1}{8}(n^2-1)}\Dleg{n}{P}\frac{1}{n}.\]

Quoique les termes généraux des deux séries contenues dans ces expressions soient de même forme, ces séries ont néanmoins des valeurs différentes. En effet, dans la première équation la sommation doit s’étendre à tous les entiers $n$ impairs et premiers à $D$, tandis que dans la seconde $n$ ne doit%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{492}{XXVIII}{472}\DHead{472}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}}%
\Folio{L0492}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0492}{472}}%
recevoir que des valeurs impaires et premières à $D'$. Pour découvrir la relation qui existe entre ces deux sommes, il faut se reporter à l’équation (6) du \S.~6. Si l’on suppose dans cette équation $\theta=\delta$, $\eta=\varepsilon$, $P_2=P$, $R_1=1$, on voit que les séries précédentes peuvent être considérées l’une et l’autre comme la limite vers laquelle converge le produit:
\[
\Dprod\frac{1}{1-\delta^{\frac{1}{2}(q-1)}\varepsilon^{\frac{1}{8}(q^2-1)}\Dleg{q}{P}\frac{1}{q^s}}
\]
lorsque la variable $s$ approche indéfiniment de l’unité; mais il y a cette différence que lorsqu’il s’agit de la première série, il faut exclure de ce produit tous les nombres premiers impairs et positifs $q$ qui divisent $D$, tandis que pour obtenir la seconde série, il faut exclure tous ceux de ces nombres $q$ qui divisent $D'=DS^2$. Il résulte de là que si l’on désigne par $r$, $r'$, $r''$, \Ddots{3} les nombres premiers impairs, positifs et inégaux, contenus dans $D'$, sans l’être dans $D$, le rapport de la première série à la seconde a pour expression:
\[
\Dprod\frac{1}{1-\delta^{\frac{1}{2}(r-1)}\varepsilon^{\frac{1}{8}(r^2-1)}\Dleg{r}{P}\frac{1}{r}},
\]
le signe $\Dprod$ s’étendant à toutes les valeurs de $r$ qu’on vient de définir.

Au moyen de ce résultat, la comparaison des équations en $h$ et $h'$ donnera celle-ci:
\[
h'=hS\Dprod\left(1-\delta^{\frac{1}{2}(r-1)}\varepsilon^{\frac{1}{8}(r^2-1)}\Dleg{r}{P}\frac{1}{r}\right),
\]
qui exprime la relation cherchée entre $h$ et $h'$. On doit ajouter que cette équation ne s’applique pas au cas où $D=-1$, et qu’il faut dans ce cas doubler son premier membre.

IV. Le cas où $D$ et $D'$ sont positifs, étant susceptible d’une analyse toute semblable, nous nous bornerons à énoncer le résultat qui s’y rapporte. Si l’on désigne par $T$, $U$ et $T'$, $U'$ les plus petites valeurs positives qui satisfont aux équations $t^2-Du^2=1$, $t'^2-D'u'^2=1$, le résultat dont il s’agit, sera:
\[
h'=hS\frac{\log(T+U\sqrt{D})}{\log(T'+U'\sqrt{D'})}\left(1-\delta^{\frac{1}{2}(r-1)}\varepsilon^{\frac{1}{8}(r^2-1)}\Dleg{r}{P}\frac{1}{r}\right),
\]
où l’on peut remarquer que le facteur logarithmique équivaut évidemment a l’unité divisée par le plus petit exposant positif $\lambda$ tel que le coefficient de $\sqrt{D}$ dans la puissance $(T+U\sqrt{D})^\lambda$ développée soit divisible par $S$.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{493}{XXVIII}{473}\DHead{473}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}\DSig{G. Lejeune Dirichlet’s Werke.}{60}}%
\Folio{L0493}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0493}{473}}%
Nous observons, en finissant ce paragraphe et avant de nous occuper de la sommation mentionnée au commencement du précédent paragraphe, que les deux questions que nous venons de traiter, ont déjà été résolues dans l’ouvrage de M. \textsc{Gauss} (art. 253--256), mais par d’autres moyens. Quant aux résultats, on trouve que ceux de l’illustre auteur, identiques aux nôtres dans le cas des déterminants négatifs, en diffèrent essentiellement et se présentent sous une forme plus compliquée, lorsque la comparaison qu’il s’agit de faire, doit porter sur des formes à déterminant positif.

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 9.
\end{center}

La sommation qui nous reste à effectuer, peut être opérée par deux méthodes différentes, en s’aidant des formules remarquables que M. \textsc{Gauss} a établies dans le beau Mémoire ayant pour titre „\textit{Summatio quarumdam serierum singularium.}“\DMark{*)}\PrintNote{L0493-1}{473}{\DMark{*)}\, Gauss’ Werke, Bd. II, S. 9.\quad K.} La première de ces méthodes est fondée sur certaines séries connues ordonnées suivant les sinus ou les cosinus des arcs multiples. En l’employant dans la note\DMark{**)}\PrintNote{L0493-2}{473}{\DMark{**)}\, Voyez le tome XVIII du Journal de \textsc{Crelle} p. 259.\textsuperscript{1})}\PrintNote{L0493-3}{473}{\DMark{\textsuperscript{1})}\, S. 357 dieser Ausgabe von G. Lejeune Dirichlet’s Werken.\quad K.} qui a précédé le présent Mémoire, nous avons déjà remarqué qu’elle s’applique, de la même manière et avec une facilité égale, à toutes les séries qui servent à exprimer le nombre des formes pour un déterminant quelconque, c’est-à-dire aux deux séries générales (19) et (23) du \S.~6. Nous avons même ajouté que les séries de cette forme sont encore susceptibles d’être sommées par le même moyen, dans plusieurs cas différents de celui où l’exposant $s$ de la puissance $\frac{1}{n^s}$, contenue dans le terme général, est égal à l’unité, ce qui était d’ailleurs évident. En effet, la méthode dont il s’agit, consistant à remplacer le facteur qui multiplie $\frac{1}{n^s}$, au moyen des formules de M. \textsc{Gauss} par un nombre limité de termes de l’une des formes $\sin nx$, $\cos nx$, on voit que la série, après cette transformation, se trouve changée en une somme de suites trigonométriques dont chacune a pour terme général une expression telle que $\frac{\sin nx}{n^s}$ ou $\frac{\cos nx}{n^s}$, et peut par conséquent être sommée pour les mêmes valeurs de $s$, pour lesquelles D. \textsc{Bernoulli} a donné les sommes de ces dernières.

La seconde méthode est fondée sur le procédé connu de l’intégration des fractions rationnelles. Les séries déjà citées (19) et (23) \S.~6, coïncident%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{494}{XXVIII}{474}\DHead{474}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}}%
\Folio{L0494}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0494}{474}}%
avec celles qui forment la seconde des trois classes de suites infinies que nous avons eu à distinguer dans le Mémoire sur la progression arithmétique, et nous avons déjà observé dans le Mémoire cité \S.~10, que les séries de seconde et troisième classe peuvent être sommées par la méthode qui avait été expliquée en détail dans le \S.~4 du même Mémoire. Les deux méthodes que nous venons de citer, sont l’une et l’autre d’une grande simplicité. La seconde étant celle qui se présente le plus naturellement, nous allons l’employer d’abord. Mais avant d’entreprendre ce calcul, il faut rappeler les formules de M. \textsc{Gauss}. Voici une démonstration de ces expressions, fondée sur les mêmes principes dont j’ai déjà fait usage dans un précédent mémoire\DMark{*)}\PrintNote{L0494-1}{474}{\DMark{*)}\, S. 237 und S. 257 dieser Ausgabe von G. Lejeune Dirichlet’s Werken.\quad K.}, mais plus simple à quelques égards.

Désignant par $f(x)$ une fonction de $x$, que je suppose continue entre les limites $x=0$ et $x=\pi$, si l’on pose:
\[
\int_0^\pi f(x)\cos sx\,dx=c_s,
\]
on aura, comme l’on sait:
\[
c_0+2\Dsum c_s\cos sx=\pi f(x),
\]
le signe $\Dsum$ s’étendant à tous les entiers depuis $s=1$ jusqu’à $s=\infty$. Comme ce développement subsiste entre les limites $x=0$ et $x=\pi$ inclusivement, on aura en particulier:
\[
c_0+2\Dsum c_s=\pi f(0).
\]
Il est facile de voir comment cette équation doit être modifiée, lorsque les limites de l’intégrale $c_s$ ont des valeurs quelconques. Considérons par exemple les limites $0$ et $2h\pi$, $h$ désignant un entier positif, et posons:
\begin{equation*}\tag*{(1)}
\int_0^{2h\pi} f(x)\cos sx\,dx=c_s,
\end{equation*}
la fonction étant toujours continue entre ces limites. L’intégrale précédente étant partagée en $2h$ intégrales partielles dont les limites sont:
\[
0\text{ et }\pi,\quad \pi\text{ et }2\pi,\quad \Ddots{3},\quad (2h-1)\pi\text{ et }2h\pi,
\]
et toutes ces nouvelles intégrales étant ramenées à avoir pour limites communes $0$ et $\pi$, le premier membre de l’équation (1) se changera en:
\[
\int_0^\pi[f(x)+f(2\pi-x)+f(2\pi+x)+\Dcdots{3}+f(2(h-1)\pi-x)+f(2(h-1)\pi+x)+f(2h\pi-x)]\cos sx\,dx.
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{495}{XXVIII}{475}\DHead{475}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}\DSig{}{60\textsuperscript{*}}}%
\Folio{L0495}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0495}{475}}%
\noindent Cette expression de $c_s$ ayant la même forme que celle donnée ci-dessus, on aura:
\begin{equation*}\tag*{(2)}
c_0+2\Dsum\limits_{s=1}^{s=\infty}c_s=\pi(f(0)+f(2h\pi)+2\Dsum\limits_{s=1}^{s=h-1}f(2s\pi)),
\end{equation*}
le terme général $c_s$ du premier membre étant donné par l’équation (1). Cela posé, considérons l’intégrale:
\[
\int_{-\infty}^{\infty}\cos(x^2)\,dx=a,
\]
$a$ étant une quantité numérique. Posons dans cette intégrale $x=\frac{z}{2}\sqrt{\frac{n}{2\pi}}$, $z$ désignant la nouvelle variable et $n$ étant un entier positif divisible par 4. Il viendra ainsi:
\[
\int_{-\infty}^{\infty}\cos\left(\frac{n}{8\pi}z^2\right)dz=2a\sqrt{\frac{2\pi}{n}}.
\]
Cette intégrale étant décomposée en une infinité d’autres ayant pour limites deux multiples consécutifs de $2\pi$, tels que $2s\pi$ et $2(s+1)\pi$, et ces nouvelles intégrales étant ramenées à avoir les limites communes $0$ et $2\pi$ par le changement de $z$ en $2s\pi+z$, on aura:
\[
\Dsum\int_0^{2\pi}\cos\frac{n}{8\pi}(2s\pi+z)^2dz=2a\sqrt{\frac{2\pi}{n}},
\]
le signe $\Dsum$ s’étendant depuis $s=-\infty$ jusqu’à $s=\infty$.

En développant sous le signe cosinus, omettant le terme $\frac{1}{2}ns^2\pi$, multiple de $2\pi$, et réunissant les termes de la somme qui répondent à des valeurs opposées de $s$, il viendra:
\[
\int_0^{2\pi}\cos\left(\frac{n}{8\pi}z^2\right)dz+2\Dsum\int_0^{2\pi}\cos\left(\frac{n}{8\pi}z^2\right)\cos\left(s\frac{nz}{2}\right)dz=2a\sqrt{\frac{2\pi}{n}},
\]
le signe $\Dsum$ s’étendant depuis $s=1$ jusqu’à $s=\infty$. Si maintenant l’on fait $nz=2x$, on aura:
\[
\int_0^{n\pi}\cos\left(\frac{x^2}{2n\pi}\right)dx+2\Dsum\int_0^{n\pi}\cos\left(\frac{x^2}{2n\pi}\right)\cos sx\,dx=a\sqrt{2n\pi}.
\]
Comme l’entier $n$ est pair, le premier membre rentre dans la forme de celui de l’équation (2), $f(x)$ étant $\cos\left(\frac{x^2}{2n\pi}\right)\cdot$ On aura donc en vertu de cette équation:
\[
\cos0+\cos\left(\frac{n}{2}\right)^2\frac{2\pi}{n}+2\Dsum\limits_{s=1}^{s=\frac{1}{2}n-1}\cos s^2\frac{2\pi}{n}=a\sqrt{\frac{2n}{\pi}}.
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{496}{XXVIII}{476}\DHead{476}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}}%
\Folio{L0496}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0496}{476}}%
\noindent Si l’on observe que l’on a $\cos s^2\frac{2\pi}{n}=\cos(n-s)^2\frac{2\pi}{n}$, l’équation précédente pourra prendre cette forme plus simple:
\[
\Dsum\limits_{s=0}^{s=n-1}\cos s^2\frac{2\pi}{n}=a\sqrt{\frac{2n}{\pi}}.
\]
Pour déterminer la quantité $a$ indépendante de $n$, il suffira de donner à $n$ une valeur particulière. Posant, par exemple, $n=4$, on trouve $a=\sqrt{\frac{1}{2}\pi}$. On a donc définitivement, quel que soit l’entier $n=4\mu$:
\[
\Dsum\limits_{s=0}^{s=n-1}\cos s^2\frac{2\pi}{n}=\sqrt{n}.
\]
En opérant de la même manière sur l’intégrale $\int_{-\infty}^{\infty}\sin(x^2)\,dx$, on trouve aussi:
\[
\Dsum\limits_{s=0}^{s=n-1}\sin s^2\frac{2\pi}{n}=\sqrt{n}.
\]

Il serait facile d’obtenir par une analyse semblable les sommes de la forme des précédentes, pour les cas où $n$ est de l’une des trois formes $4\mu+1$, $4\mu+2$, $4\mu+3$; mais il est plus simple encore de ramener ces cas à celui ou $n$ a la forme $4\mu$.

Pour y parvenir, soient $n$ et $m$ deux entiers quelconques dont le premier est supposé positif, et posons:
\[
\Dsum\limits_{s=0}^{s=n-1}e^{s^2\frac{2m\pi i}{n}}=\varphi(m,n),
\]
où $i$ désigne, pour abréger, la quantité imaginaire $\sqrt{-1}$.

La fonction $\varphi(m,n)$ jouit de plusieurs propriétés remarquables. On a d’abord évidemment, si $m'$ désigne un troisième entier tel qu’on ait $m'\equiv m\Dmod{n}$:
\begin{equation*}\tag*{(3)}
\varphi(m,n)=\varphi(m',n).
\end{equation*}
On a encore, en supposant $c$ premier à $n$:
\begin{equation*}\tag*{(4)}
\varphi(m,n)=\varphi(c^2m,n).
\end{equation*}
Cela résulte de ce que l’expression $cs$, en y faisant successivement:
\[
s=0,\ 1,\ \Ddots{3},\ n-1,
\]
donne les mêmes nombres pour restes lorsqu’on la divise par $n$.

Une troisième propriété est exprimée par l’équation:
\begin{equation*}\tag*{(5)}
\varphi(m,n)\varphi(n,m)=\varphi(1,mn),
\end{equation*}
qui suppose les entiers $n$ et $m$ l’un et l’autre positifs et premiers entre eux.%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{497}{XXVIII}{477}\DHead{477}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}}%
\Folio{L0497}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0497}{477}}%
En effet, comme on a:
\[
\Dsum\limits_{s=0}^{s=n-1} e^{s^2\frac{2m\pi i}{n}}=\varphi(m,\,n),\qquad
\Dsum\limits_{t=0}^{t=m-1} e^{t^2\frac{2n\pi i}{m}}=\varphi(n,\,m),
\]
il viendra en multipliant:
\[
\Dsum\Dsum e^{(m^2s^2+n^2t^2)\frac{2\pi i}{mn}}=\varphi(m,\,n)\varphi(n,\,m),
\]
ou encore, si l’on ajoute à l’exposant l’expression $2st\pi i$, multiple de $2\pi i$:
\[
\Dsum\Dsum e^{(ms+nt)^2\frac{2\pi i}{mn}}=\varphi(m,\,n)\varphi(n,\,m).
\]
Le binôme $ms+nt$ peut être remplacé par son reste relatif au diviseur $mn$. Or, $m$ et $n$ étant premiers entre eux, il est facile de voir que les valeurs de ce reste entre les limites de la double sommation, coïncident, abstraction faite de l’ordre, avec les termes de la suite $0,\ 1,\ 2,\ \Ddots{3},\ mn-1$. Le résultat prend donc la forme d’une somme simple et l’on a:
\[
\Dsum\limits_{s=0}^{s=mn-1} e^{s^2\frac{2\pi i}{mn}}=\varphi(m,\,n)\varphi(n,\,m),
\]
ce qu’il s’agissait de prouver.

Au moyen des équations qui viennent d’être établies, il est facile d’obtenir la valeur de $\varphi(1,n)$, quelle que soit la forme de l’entier $n$. Si l’on suppose d’abord $n=4\mu$, on aura, en vertu des sommations effectuées plus haut:
\[
\varphi(1,\,n)=(1+i)\sqrt{n}.
\]
Soit en second lieu $n$ un entier impair. L’équation (5) donne, en y faisant $m=4$:
\[
\varphi(4,\,n)\varphi(n,\,4)=\varphi(1,\,4n).
\]
Le second membre est, d’après l’équation précédente, égal à $2(1+i)\sqrt{n}$. D’un autre côté, les deux expressions $\varphi(4,n)$, $\varphi(n,4)$ peuvent, au moyen des équations (3) et (4), être remplacées, la première par $\varphi(1,n)$, la seconde par $\varphi(1,4)$ ou par $\varphi(3,4)$, suivant que $n$ est de la forme $4\mu+1$ ou de $4\mu+3$. Or il est facile de voir qu’on a:
\[
\varphi(1,\,4)=2(1+i),\qquad \varphi(3,\,4)=2(1-i).
\]
On conclut de là:
\[
\varphi(1,\,n)=\sqrt{n},\quad n=4\mu+1;\qquad \varphi(1,\,n)=i\sqrt{n},\quad n=4\mu+3.
\]
Reste à considérer le cas ou $n$ a la forme $4\mu+2$. Dans cette supposition, $\frac{n}{2}$ et 2 étant premiers entre eux, l’équation (5) donnera:%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{498}{XXVIII}{478}\DHead{478}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}}%
\Folio{L0498}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0498}{478}}%
\[
\varphi\left(2,\,\frac{n}{2}\right)\cdot\varphi\left(\frac{n}{2},\,2\right)=\varphi(1,\,n),
\]
et comme d’un autre côté, $\varphi\left(\frac{n}{2},\,2\right)=\varphi(1,\,2)=0$, il s’ensuivra:
\[
\varphi(1,\,n)=0.
\]
Considérons spécialement le cas où $n$ est un nombre premier impair $p$, et soient $a$ et $b$ respectivement les résidus et les non-résidus quadratiques de $p$, moindres que ce nombre. On aura alors, en observant que l’expression $i^{\left(\frac{p-1}{2}\right)^2}$ se réduit à 1 ou à $i$, suivant que $p$ a la forme $4\mu+1$ ou $4\mu+3$:
\[
\varphi(1,\,p)=i^{\left(\frac{p-1}{2}\right)^2}\sqrt{p},
\]
équation qu’on peut mettre, en remplaçant $s^2$ par son reste, sous cette forme:
\[
1+2\Dsum e^{a\frac{2\pi i}{p}}=i^{\left(\frac{p-1}{2}\right)^2}\sqrt{p},
\]
le signe $\Dsum$ s’étendant à toutes les valeurs de $a$. Si $m$ désigne un entier non-divisible par $p$, on aura pareillement, en remplaçant $ms^2$ par son reste:
\[
\varphi(m,\,p)=1+2\Dsum e^{a\frac{2\pi i}{p}}\qquad\text{ou}\qquad\varphi(m,\,p)=1+2\Dsum e^{b\frac{2\pi i}{p}},
\]
suivant que:
\[
\Dleg{m}{p}=1\qquad\text{ou}\qquad\Dleg{m}{p}=-1.
\]
Puisque d’un autre côté:
\[
\Dsum e^{a\frac{2\pi i}{p}}+\Dsum e^{b\frac{2\pi i}{p}}=-1,
\]
on pourra réunir les deux résultats dans cette formule:
\[
\varphi(m,\,p)=\Dleg{m}{p}i^{\left(\frac{p-1}{2}\right)^2}\sqrt{p}.
\]
On donnera à l’expression $\varphi(m,p)$, en y mettant au lieu de $s^2$ son reste, cette forme:
\[
\varphi(m,\,p)=1+2\Dsum e^{a\frac{2m\pi i}{p}}
\]
et la comparaison de ces deux équations fournira celle-ci:
\[
1+2\Dsum e^{a\frac{2m\pi i}{p}}=\Dleg{m}{p}i^{\left(\frac{p-1}{2}\right)^2}\sqrt{p}.
\]
Si maintenant l’on observe qu’on a évidemment $\Dsum e^{a\frac{2m\pi i}{p}}+\Dsum e^{b\frac{2m\pi i}{p}}=-1$, l’équation précédente pourra se changer en celle-ci:
\[
1+2\Dsum e^{b\frac{2m\pi i}{p}}=-\Dleg{m}{p}i^{\left(\frac{p-1}{2}\right)^2}\sqrt{p}.
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{499}{XXVIII}{479}\DHead{479}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}}%
\Folio{L0499}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0499}{479}}%
\noindent En soustrayant cette équation de la précédente et divisant le résultat par 2, on aura définitivement:
\[
\Dsum e^{a\frac{2m\pi i}{p}}-\Dsum e^{b\frac{2m\pi i}{p}}=\Dleg{m}{p}i^{\left(\frac{p-1}{2}\right)^2}\sqrt{p}.
\]
Cette équation subsiste quel que soit l’entier $m$, pourvu qu’il ne soit pas divisible par $p$. Lorsque $m$ est un multiple de $p$, le premier membre se réduit évidemment à zéro. Nous écrirons l’équation d’une manière plus abrégée et comme il suit:
\begin{equation*}
\tag*{(6)}
\Dsum\Dleg{g}{p}e^{g\frac{2m\pi i}{p}}=\Dleg{m}{p}i^{\left(\frac{p-1}{2}\right)^2}\sqrt{p},
\end{equation*}
où le signe sommatoire s’étend depuis $g=1$ jusqu’à $g=p-1$.

\par\Needspace{6\baselineskip}%
\begin{center}
\S.~10.
\end{center}

D’après les résultats obtenus dans le \S.~8, où nous avons fait voir que la détermination du nombre $h$ des formes quadratiques qui répondent à un déterminant quelconque, se réduit toujours à une question du même genre et relative au cas où le déterminant n’a pas de diviseur carré et où les formes dont il s’agit d’obtenir le nombre, appartiennent à la première espèce, nous n’aurons plus à nous occuper que des 4 déterminants:
\[
P,\quad 2P,\quad -P,\quad -2P,
\]
$P=pp'p''\ \Ddots{3}$ désignant un entier impair et positif dont les diviseurs simples $p,\ p',\ p'',\ \Ddots{3}$ sont tous différents les uns des autres.

Il importe de remarquer que la lettre $P$ telle qu’on vient de la définir, a la même signification que dans les \S\S.~5 et 6, lorsque le déterminant que nous désignerons toujours par $D$, est positif, mais que dans le cas de $D$ négatif, cette lettre telle qu’elle a été employée dans les paragraphes cités, répond à ce que nous désignons maintenant par $-P$. Cela ne change rien à l’expression $\Dleg{n}{P}$, contenue dans l’équation (19) du \S.~6, et à la valeur de $\varepsilon$ fixée par les équations (9) du même paragraphe, cette valeur devant être $+1$ ou $-1$, suivant que le déterminant, délivré de tout diviseur carré, est impair ou pair. Mais il n’en est pas de même de $\delta$, cette valeur dépendant du reste que donne $P$, pris avec son signe, relativement au diviseur 4. Il résulte de là qu’en posant pour abréger:
\[
V=\Dsum\delta^{\frac{1}{2}(n-1)}\varepsilon^{\frac{1}{8}(n^2-1)}\Dleg{n}{P}\frac{1}{n},
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{500}{XXVIII}{480}\DHead{480}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}}%
\Folio{L0500}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0500}{480}}%
\noindent où le signe $\Dsum$ s’étend à tous les entiers $n$ positifs, impairs et premiers à $P$, les expressions $\delta=\pm1$, $\varepsilon=\pm1$ qui doivent entrer dans la série $V$ contenue dans l’équation (19) ou (23), suivant qu’il s’agit d’un déterminant négatif ou positif, seront déterminées comme il suit:
\[
\begin{array}{l}
\left.\begin{array}{l@{\qquad}l}
D=P, & P=4\mu+1\\
D=-P, & P=4\mu+3
\end{array}\right\}\delta=1,\quad\varepsilon=1;\\
\left.\begin{array}{l@{\qquad}l}
D=P, & P=4\mu+3\\
D=-P, & P=4\mu+1
\end{array}\right\}\delta=-1,\quad\varepsilon=1;\\
\left.\begin{array}{l@{\qquad}l}
D=2P, & P=4\mu+1\\
D=-2P, & P=4\mu+3
\end{array}\right\}\delta=1,\quad\varepsilon=-1;\\
\left.\begin{array}{l@{\qquad}l}
D=2P, & P=4\mu+3\\
D=-2P, & P=4\mu+1
\end{array}\right\}\delta=-1,\quad\varepsilon=-1.
\end{array}
\]
Cela posé, nous avons successivement à considérer les quatre combinaisons que présentent les équations simultanées $\delta=\pm1$, $\varepsilon=\pm1$.

I. Supposons d’abord $\delta=1$, $\varepsilon=1$. La série $V$ étant divisée par $\left(1-\Dleg{2}{P}\frac{1}{2}\right)$, il viendra:
\[
\frac{V}{1-\Dleg{2}{P}\frac{1}{2}}=\Dsum\Dleg{n}{P}\frac{1}{n},
\]
le signe $\Dsum$ s’étendant à tous les entiers positifs $n$, premiers à $P$, pairs ou impairs.

En exprimant la série par une intégrale comme au \S.~1, on aura:
\[
\frac{V}{1-\Dleg{2}{P}\frac{1}{2}}=-\int_0^1\frac{\frac{1}{x}f(x)dx}{x^P-1},
\]
où l’on a fait, pour abréger, $f(x)=\Dsum\Dleg{n}{P}x^n$, le signe $\Dsum$ s’étendant aux entiers précédemment définis moindres que $P$. En appliquant à cette intégrale la méthode ordinaire de décomposition, on trouve:
\[
\frac{V}{1-\Dleg{2}{P}\frac{1}{2}}=-\frac{1}{P}\Dsum f\left(e^{\frac{2m\pi i}{P}}\right)\int_0^1\frac{dx}{x-e^{\frac{2m\pi i}{P}}},
\]
le signe $\Dsum$ s’étendant à tous les entiers $m$ depuis $m=0$ jusqu’à $m=P-1$.

Tout se réduit donc à obtenir la fonction $f\left(e^{\frac{2m\pi i}{P}}\right)=\Dsum\Dleg{n}{P}e^{\frac{n}{P}2m\pi i}$.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{501}{XXVIII}{481}\DHead{481}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}\DSig{G. Lejeune Dirichlet’s Werke.}{61}}%
\Folio{L0501}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0501}{481}}%
Pour y parvenir, mettons la fraction $\frac{n}{P}$, contenue dans l’exposant, sous la forme:
\[
\frac{n}{P}=\mu+\frac{g}{p}+\frac{g'}{p'}+\Dcdots{3},
\]
$\mu$ étant un entier positif ou négatif, et $g,\ g',\ \Ddots{3}$ désignant des entiers positifs respectivement inférieurs à $p,\ p',\ \Ddots{4}$ On sait que cela ne peut se faire que d’une seule manière (\textit{Disq. arith.} 311), et il est manifeste, $n$ étant premier à $P$, qu’aucun des entiers $g,\ g',\ \Ddots{3}$ ne saurait être zéro. Il est encore facile de voir qu’en donnant à $n$ toutes les valeurs qu’il doit recevoir dans la sommation, $g,\ g',$ \Ddots{2}\kern.16em: présenteront toutes les combinaisons que l’on peut former avec les entiers depuis $g=1$ jusqu’à $g=p-1$, depuis $g'=1$ jusqu’à $g'=p'-1$, etc. Quant à l’entier $\mu$, on pourra le négliger parce qu’il est multiplié par $2m\pi i$ dans l’exposant. Si maintenant nous faisons pour un instant $\frac{P}{p}=r$, $\frac{P}{p'}=r'$, \Ddots{3}, l’équation précédente donne:
\[
n\equiv gr+g'r'+\Dcdots{3}\Dmod{P},
\]
d’où l’on conclut ces égalités:
\[
\Dleg{n}{p}=\Dleg{g}{p}\Dleg{r}{p},\quad\Dleg{n}{p'}=\Dleg{g'}{p'}\Dleg{r'}{p'},\quad\Ddots{3}
\]
au moyen desquelles la fonction $f\left(e^{\frac{2m\pi i}{P}}\right)$ deviendra le produit $\Dleg{r}{p}\Dleg{r'}{p'}\Dcdots{3}$ multiplié par les sommes:
\[
\Dsum\Dleg{g}{p}e^{g\frac{2m\pi i}{p}},\quad\Dsum\Dleg{g'}{p'}e^{g'\frac{2m\pi i}{p'}},\quad\Ddots{4}
\]
Remplaçant ces dernières par leurs valeurs fournies par l’équation (6) du paragraphe précédent, on aura:
\[
f\left(e^{\frac{2m\pi i}{P}}\right)=\Dleg{r}{p}\Dleg{r'}{p'}\Dcdots{3}\,i^{\left(\frac{p-1}{2}\right)^2+\left(\frac{p'-1}{2}\right)^2+\Dcdots{3}}\Dleg{m}{P}\sqrt{P}
\]
en supposant $m$ premier à $P$. Dans le cas contraire $f\left(e^{\frac{2m\pi i}{P}}\right)$ s’évanouira parce qu’une au moins des sommes précédentes se réduira à zéro. Quant au produit $\Dleg{r}{p}\Dleg{r'}{p'}\Dcdots{3}$, on remarquera qu’il se compose d’autant de produits partiels de la forme $\Dleg{p}{p'}\Dleg{p'}{p}$, que les nombres $p,\ p',\ \Ddots{3}$ peuvent être combinés deux%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{502}{XXVIII}{482}\DHead{482}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}}%
\Folio{L0502}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0502}{482}}%
à deux. Or, comme on a:
\[\Dleg{p}{p'}\Dleg{p'}{p}=(-1)^{\frac{p-1}{2}\frac{p'-1}{2}}=i^{2\frac{p-1}{2}\frac{p'-1}{2}},\]
on voit que l’expression qui multiplie $\Dleg{m}{P}\sqrt{P}$ dans l’équation obtenue plus haut, peut prendre la forme:
\[i^{\left(\frac{p-1}{2}+\frac{p'-1}{2}+\Dcdots{3}\right)^2}=i^{\left(\frac{P-1}{2}\right)^2}.\]
Nous avons donc définitivement:
\begin{equation*}
f\left(e^{\frac{2m\pi i}{P}}\right)=0\quad\text{ou}\quad f\left(e^{\frac{2m\pi i}{P}}\right)=i^{\left(\frac{P-1}{2}\right)^2}\Dleg{m}{P}\sqrt{P},\tag*{(1)}
\end{equation*}
suivant que $m$ a ou n’a pas de diviseur commun avec $P$. Substituant cette valeur et observant que tant que $m<P$, on a:
\[\int_0^1\frac{dx}{x-e^{\frac{2m\pi i}{P}}}=\log\left(2\sin\frac{m\pi}{P}\right)+\frac{\pi}{2}\left(1-\frac{2m}{P}\right)i,\]
il viendra:
\[\frac{V}{1-\Dleg{2}{P}\frac{1}{2}}=-\frac{i^{\left(\frac{P-1}{2}\right)^2}}{\sqrt{P}}\Dsum\Dleg{m}{P}\left\{\log\left(2\sin\frac{m\pi}{P}\right)+\frac{\pi}{2}\left(1-\frac{2m}{P}\right)i\right\},\]
le signe sommatoire s’étendant à tous les entiers $m$ inférieurs et premiers à $P$. L’équation précédente se simplifie en remarquant qu’on a $\Dsum\Dleg{m}{P}=0$; elle devient ainsi:
\[\frac{V}{1-\Dleg{2}{P}\frac{1}{2}}=-\frac{i^{\left(\frac{P-1}{2}\right)^2}}{\sqrt{P}}\Dsum\Dleg{m}{P}\left(\log\sin\frac{m\pi}{P}-\frac{m\pi}{P}i\right).\]
Le premier membre étant réel, les imaginaires doivent se détruire dans le second, comme il est d’ailleurs facile de le vérifier.

Distinguons maintenant les deux formes que $P$ peut présenter, en supposant successivement $P=4\mu+1$ et $P=4\mu+3$. Nous obtenons ainsi:
\begin{equation*}
\left\{\begin{array}{>{\displaystyle}l@{\qquad}>{\displaystyle}l}
P=4\mu+1, & V=-\frac{1}{\sqrt{P}}\left(1-\Dleg{2}{P}\frac{1}{2}\right)\Dsum\Dleg{m}{P}\log\sin\frac{m\pi}{P},\\[2ex]
P=4\mu+3, & V=-\frac{\pi}{(\sqrt{P})^3}\left(1-\Dleg{2}{P}\frac{1}{2}\right)\Dsum\Dleg{m}{P}m,
\end{array}\right.\tag*{($a$)}
\end{equation*}
le signe $\Dsum$ s’étendant toujours aux entiers $m$ inférieurs et premiers à $P$.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{503}{XXVIII}{483}\DHead{483}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}\DSig{}{61\textsuperscript{*}}}%
\Folio{L0503}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0503}{483}}%
II. Soit en second lieu $\delta=-1$, $\varepsilon=1$. Comme le facteur qui multiplie $\frac{1}{n}$ dans la série $V$, est le même pour des valeurs de $n$ qui diffèrent d’un multiple de $4P$, on aura d’après ce qui a été dit dans le \S.~1:
\[V=-\int_0^1\frac{\frac{1}{x}F(x)dx}{x^{4P}-1},\]
en posant pour abréger:
\[F(x)=\Dsum(-1)^{\frac{1}{2}(n-1)}\Dleg{n}{P}x^n,\]
le signe $\Dsum$ s’étendant à tous les entiers $n$ inférieurs et premiers à $4P$.

La méthode connue pour la décomposition des fractions rationnelles donne:
\[V=-\frac{1}{4P}\Dsum F\left(e^{\frac{2m\pi i}{4P}}\right)\int_0^1\frac{dx}{x-e^{\frac{2m\pi i}{4P}}},\]
où le signe $\Dsum$ s’étend à tous les entiers depuis $m=0$ jusqu’à $m=4P-1$. Tout se réduit donc à déterminer l’expression $F\left(e^{\frac{2m\pi i}{4P}}\right)$.

On peut y parvenir par des considérations analogues à celles que nous avons employées dans le numéro précédent pour trouver $f\left(e^{\frac{2m\pi i}{P}}\right)$, mais il est plus simple de ramener ce cas à celui que nous avons déjà examiné. Pour cela, on décomposera la fraction $\frac{n}{4P}$, contenue dans l’exposant, comme il suit:
\[\frac{n}{4P}=\mu+\frac{\gamma}{4}+\frac{n'}{P},\]
où il est facile de voir qu’en supposant $\gamma$ et $n'$ positifs et respectivement inférieurs à 4 et à $P$, les valeurs de $\gamma$ et de $n'$ présenteront, dans la sommation qu’il s’agit d’effectuer relativement à $n$, toutes les combinaisons des nombres $\gamma$ inférieurs et premiers à 4, avec tous les nombres $n'$ inférieurs et premiers à $P$. De l’équation précédente mise sous la forme:
\[n\equiv P\gamma+4n'\Dmod{4P},\]
on conclut facilement:
\[(-1)^{\frac{1}{2}(n-1)}=(-1)^{\frac{1}{2}(P-1)}(-1)^{\frac{1}{2}(\gamma-1)},\qquad\Dleg{n}{P}=\Dleg{n'}{P}.\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{504}{XXVIII}{484}\DHead{484}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}}%
\Folio{L0504}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0504}{484}}%
La fonction $F\left(e^{\frac{2m\pi i}{4P}}\right)$ deviendra par la substitution de ces valeurs:
\[F\left(e^{\frac{2m\pi i}{4P}}\right)=(-1)^{\frac{1}{2}(P-1)}\Dsum(-1)^{\frac{1}{2}(\gamma-1)}e^{\gamma\frac{2m\pi i}{4}}\pdot\Dsum\Dleg{n'}{P}e^{n'\frac{2m\pi i}{P}}.\]
Quant à la seconde des deux sommes contenues dans le second membre, elle est évidemment identique à la fonction $f\left(e^{\frac{2m\pi i}{P}}\right)$, $n'$ ayant ici la même signification que $n$ dans le numéro précédent. La première somme pourrait se déduire des formules données dans le \S.~9, mais comme elle n’a que deux termes répondant à $\gamma=1$, $3$, on voit sans peine et indépendamment de ces formules que, pour une valeur impaire de $m$, elle se réduit à $2i(-1)^{\frac{1}{2}(m-1)}$, et qu’elle s’évanouit dans le cas contraire. Substituant les valeurs des deux sommes et remplaçant en même temps $(-1)^{\frac{1}{2}(P-1)}$ par $(i^2)^{\frac{1}{2}(P-1)}$, on aura:
\begin{equation*}
F\left(e^{\frac{2m\pi i}{4P}}\right)=i^{\left(\frac{P+1}{2}\right)^2}(-1)^{\frac{1}{2}(m-1)}\Dleg{m}{P}\sqrt{4P}\tag*{(2)}
\end{equation*}
en supposant $m$ premier à $4P$. Dans le cas contraire le premier membre s’évanouit parce qu’une au moins des sommes que nous venons de considérer, se réduit à zéro. Au moyen de ce résultat, on conclura:
\[V=-\frac{i^{\left(\frac{P+1}{2}\right)^2}}{\sqrt{4P}}\Dsum(-1)^{\frac{1}{2}(m-1)}\Dleg{m}{P}\left(\log2\sin\frac{m\pi}{4P}+i\frac{\pi}{2}\left(1-\frac{m}{2P}\right)\right),\]
le signe s’étendant aux entiers $m$ inférieurs et premiers à $4P$. Si l’on observe que pour ces valeurs on a:
\[\Dsum(-1)^{\frac{1}{2}(m-1)}\Dleg{m}{P}=0,\]
l’équation précédente prendra la forme plus simple:
\[V=-\frac{i^{\left(\frac{P+1}{2}\right)^2}}{\sqrt{4P}}\Dsum(-1)^{\frac{1}{2}(m-1)}\Dleg{m}{P}\left(\log\sin\frac{m\pi}{4P}-i\pi\frac{m}{4P}\right).\]
En distinguant maintenant les deux formes que le nombre $P$ peut présenter lorsqu’on le divise par 4, on aura:
\begin{equation*}
\left\{\begin{array}{>{\displaystyle}l@{\qquad}>{\displaystyle}l}
P=4\mu+3, & V=-\frac{1}{\sqrt{4P}}\Dsum(-1)^{\frac{1}{2}(m-1)}\Dleg{m}{P}\log\sin\frac{m\pi}{4P},\\[2ex]
P=4\mu+1, & V=-\frac{\pi}{(\sqrt{4P})^3}\Dsum(-1)^{\frac{1}{2}(m-1)}\Dleg{m}{P}m,
\end{array}\right.\tag*{($b$)}
\end{equation*}
le signe sommatoire se rapportant aux entiers $m$ inférieurs et premiers à $4P$.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{505}{XXVIII}{485}\DHead{485}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}}%
\Folio{L0505}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0505}{485}}%
III. Les cas qui nous restent à considérer et qui répondent à $\delta=1$, $\varepsilon=-1$; $\delta=-1$, $\varepsilon=-1$, étant entièrement semblables à ceux qui viennent d’être traités, nous indiquerons rapidement le calcul qui s’y applique. En conservant d’abord la valeur ambiguë $\delta=\pm1$, on aura:
\[V=-\int_0^1\frac{\frac{1}{x}\Dsum\delta^{\frac{1}{2}(n-1)}(-1)^{\frac{1}{8}(n^2-1)}\Dleg{n}{P}x^n}{x^{8P}-1}dx,\]
le signe $\Dsum$ s’étendant aux entiers $n$ inférieurs et premiers à $8P$. On conclut de là:
\[V=-\frac{1}{8P}\Dsum A_m\int_0^1\frac{dx}{x-e^{\frac{2m\pi i}{8P}}},\]
le signe $\Dsum$ se rapportant aux entiers compris entre $m=0$ et $m=8P-1$, et $A_m$ désignant, pour abréger, la somme:
\[\Dsum\delta^{\frac{1}{2}(n-1)}(-1)^{\frac{1}{8}(n^2-1)}\Dleg{n}{P}e^{\frac{n}{8P}2m\pi i},\]
étendue aux entiers $n$ définis plus haut. En faisant:
\[\frac{n}{8P}=\mu+\frac{\gamma}{8}+\frac{n'}{P},\]
il est facile de voir que $n$ recevra toutes les valeurs auxquelles la sommation doit s’étendre, en combinant les entiers $\gamma$ inférieurs et premiers à 8 avec les $n'$ inférieurs et premiers à $P$. Si l’on remarque en outre qu’en vertu du \S.~2, la congruence $n\equiv P\gamma+8n'\Dmod{8P}$ entraîne ces équations:
\begin{gather*}
\delta^{\frac{1}{2}(n-1)}=\delta^{\frac{1}{2}(P-1)}\delta^{\frac{1}{2}(\gamma-1)},\qquad(-1)^{\frac{1}{8}(n^2-1)}=(-1)^{\frac{1}{8}(P^2-1)}(-1)^{\frac{1}{8}(\gamma^2-1)},\\
\Dleg{n}{P}=\Dleg{2}{P}\Dleg{n'}{P}=(-1)^{\frac{1}{8}(P^2-1)}\Dleg{n'}{P},
\end{gather*}
l’expression $A_m$ prendra la forme:
\[A_m=\delta^{\frac{1}{2}(P-1)}f\left(e^{\frac{2m\pi i}{P}}\right)\Dsum\delta^{\frac{1}{2}(\gamma-1)}(-1)^{\frac{1}{8}(\gamma^2-1)}e^{\gamma\frac{2m\pi i}{8}}.\]
Tout se réduit donc à avoir la somme relative à $\gamma$. On pourrait la déduire du paragraphe précédent; mais comme elle ne se compose que d’un nombre limité de termes qui répondent à $\gamma=1$, $3$, $5$, $7$, on voit de suite que lorsqu’on a $\delta=1$, la somme est zéro ou $(-1)^{\frac{1}{8}(m^2-1)}\sqrt{8}$, et que lorsqu’on a $\delta=-1$,%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{506}{XXVIII}{486}\DHead{486}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}}%
\Folio{L0506}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0506}{486}}%
elle est zéro ou $(-1)^{\frac{1}{2}(m-1)+\frac{1}{8}(m^2-1)}i\sqrt{8}$, suivant que $m$ est pair ou impair. On conclut de là ces deux équations:
\begin{align*}
\Dsum(-1)^{\frac{1}{8}(n^2-1)}\Dleg{n}{P}e^{n\frac{2m\pi i}{8P}}&=(-1)^{\frac{1}{8}(m^2-1)}\Dleg{m}{P}i^{\left(\frac{P-1}{2}\right)^2}\sqrt{8P},\tag*{(3)}\\
\Dsum(-1)^{\frac{1}{2}(n-1)+\frac{1}{8}(n^2-1)}\Dleg{n}{P}e^{n\frac{2m\pi i}{8P}}&=(-1)^{\frac{1}{2}(m-1)+\frac{1}{8}(m^2-1)}\Dleg{m}{P}i^{\left(\frac{P+1}{2}\right)^2}\sqrt{8P},\tag*{(4)}
\end{align*}
qui supposent $m$ premier à $8P$, et dont les seconds membres, dans le cas contraire, doivent être remplacés par zéro. Au moyen de ces expressions le calcul s’achève comme dans les cas déjà examinés, et l’on trouve:
\begin{equation*}
\left\{\begin{array}{l}
\delta=1,\quad\varepsilon=-1\left\{\begin{array}{>{\displaystyle}l@{\qquad}>{\displaystyle}l}
P=4\mu+1, & V=-\frac{1}{\sqrt{8P}}\Dsum(-1)^{\frac{1}{8}(m^2-1)}\Dleg{m}{P}\log\sin\frac{m\pi}{8P},\\[2ex]
P=4\mu+3, & V=-\frac{\pi}{(\sqrt{8P})^3}\Dsum(-1)^{\frac{1}{8}(m^2-1)}\Dleg{m}{P}m,
\end{array}\right.\\[6ex]
\delta=-1,\ \varepsilon=-1\left\{\begin{array}{>{\displaystyle}l@{\qquad}>{\displaystyle}l}
P=4\mu+3, & V=-\frac{1}{\sqrt{8P}}\Dsum(-1)^{\frac{1}{2}(m-1)+\frac{1}{8}(m^2-1)}\Dleg{m}{P}\log\sin\frac{m\pi}{8P},\\[2ex]
P=4\mu+1, & V=-\frac{\pi}{(\sqrt{8P})^3}\Dsum(-1)^{\frac{1}{2}(m-1)+\frac{1}{8}(m^2-1)}\Dleg{m}{P}m,
\end{array}\right.
\end{array}\right.\tag*{($c$)}
\end{equation*}
les sommations s’étendant aux entiers $m$ inférieurs et premiers à $8P$.

IV. Nous allons maintenant résoudre la question dont nous venons de nous occuper, par la première des deux méthodes indiquées plus haut, qui est celle des séries trigonométriques, en nous bornant toutefois, pour abréger, aux séries $V$ qui se rapportent aux déterminants négatifs.

Soit en premier lieu $\delta=1$, $\varepsilon=1$, $P=4\mu+3$; on a alors:
\[V=\Dsum\Dleg{n}{P}\frac{1}{n},\]
le signe $\Dsum$ se rapportant aux entiers $n$ impairs et premiers à $P$. D’après l’équation (1), on a pour un nombre $P$ de la forme $4\mu+3$:
\[\frac{1}{\sqrt{P}}\Dsum\Dleg{m}{P}\sin n\frac{2m\pi}{P}=\Dleg{n}{P}\quad\text{ou}\quad=0,\]
suivant que $n$ est ou n’est pas premier à $P$, le signe $\Dsum$ s’étendant aux entiers $m$ inférieurs et premiers à $P$. Si l’on introduit cette expression dans la série $V$ à la place de $\Dleg{n}{P}$, on pourra étendre la sommation relative à $n$ à tous les entiers impairs, l’expression précédente s’évanouissant pour des valeurs de%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{507}{XXVIII}{487}\DHead{487}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}}%
\Folio{L0507}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0507}{487}}%
$n$ qui ne sont pas premières à $P$. Il viendra ainsi, en intervertissant l’ordre des deux sommes:
\[V=\frac{1}{\sqrt{P}}\Dsum\Dleg{m}{P}\Dsum\frac{1}{n}\sin n\,\frac{2m\pi}{P}.\]
La première peut s’obtenir au moyen du résultat connu d’après lequel la série:
\begin{equation*}
\frac{\sin x}{1}+\frac{\sin 3x}{3}+\frac{\sin 5x}{5}+\Dcdots{3}
\tag*{(5)}
\end{equation*}
a la valeur $\frac{\pi}{4}$ ou $-\frac{\pi}{4}$, suivant que $x$ est compris entre $0$ et $\pi$, ou entre $\pi$ et $2\pi$. En distinguant donc les valeurs de $m$ inférieures à $\frac{1}{2}P$ de celles qui surpassent $\frac{1}{2}P$, et désignant ces valeurs respectivement par $m'$ et $m''$, il viendra:
\[V=\frac{\pi}{4\sqrt{P}}\left(\Dsum\Dleg{m'}{P}-\Dsum\Dleg{m''}{P}\right).\]
Comme dans la seconde somme on peut évidemment remplacer $m''$ par $P-m'$, et qu’on a d’ailleurs, $P$ étant de la forme $4\mu+3$:
\[\Dleg{P-m'}{P}=\Dleg{-1}{P}\Dleg{m'}{P}=-\Dleg{m'}{P},\]
on aura:
\[V=\frac{\pi}{2\sqrt{P}}\Dsum\Dleg{m'}{P},\]
expression d’une forme différente de celle que nous avons trouvée plus haut. Si, avant de sommer, on avait divisé par $\left(1-\Dleg{2}{P}\frac{1}{2}\right)$, on serait tombé sur le même résultat que nous avons obtenu par l’autre méthode.

Soit en second lieu $\delta=-1$, $\varepsilon=1$, $P=4\mu+1$. On a alors:
\[V=\Dsum(-1)^{\frac{1}{2}(n-1)}\Dleg{n}{P}\frac{1}{n},\]
où $n$ ne doit recevoir que des valeurs premières à $4P$. L’équation (2) donne pour ce cas:
\[\frac{1}{\sqrt{4P}}\Dsum(-1)^{\frac{1}{2}(m-1)}\Dleg{m}{P}\sin n\,\frac{2m\pi}{4P}=(-1)^{\frac{1}{2}(n-1)}\Dleg{n}{P}\quad\text{ou}\quad=0,\]
suivant que $n$ est ou n’est pas premier à $4P$, le signe $\Dsum$ s’étendant aux entiers $m$ inférieurs et premiers à $4P$. Introduisant cette expression dans la série $V$,%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{508}{XXVIII}{488}\DHead{488}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}}%
\Folio{L0508}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0508}{488}}%
il viendra:
\[V=\frac{1}{\sqrt{4P}}\Dsum(-1)^{\frac{1}{2}(m-1)}\Dleg{m}{P}\Dsum\frac{1}{n}\sin n\,\frac{2m\pi}{4P}.\]
L’expression qu’on a substituée, s’évanouissant lorsque $n$ n’est pas premier à $4P$, on voit que l’on peut, dans la somme:
\[\Dsum\frac{1}{n}\sin n\,\frac{2m\pi}{4P},\]
supposer à volonté que $n$ obtient toutes les valeurs entières ou seulement celles qui sont impaires.

Dans la première supposition on aura en vertu de l’équation:
\[\tfrac{1}{2}(\pi-x)=\frac{\sin x}{1}+\frac{\sin 2x}{2}+\frac{\sin 3x}{3}+\Dcdots{3}\]
qui subsiste depuis $x=0$ jusqu’à $x=2\pi$:
\[\Dsum\frac{1}{n}\sin n\,\frac{2m\pi}{4P}=\tfrac{1}{2}\left(\pi-\frac{m\pi}{2P}\right),\]
et par suite:
\[V=\frac{\pi}{2\sqrt{4P}}\Dsum(-1)^{\frac{1}{2}(m-1)}\Dleg{m}{P}-\frac{\pi}{(\sqrt{4P})^3}\Dsum(-1)^{\frac{1}{2}(m-1)}\Dleg{m}{P}m,\]
ou ce qui revient au même, la première somme étant évidemment nulle:
\[V=-\frac{\pi}{(\sqrt{4P})^3}\Dsum(-1)^{\frac{1}{2}(m-1)}\Dleg{m}{P}m,\]
ce qui coïncide avec la valeur obtenue par l’autre méthode.

Si en second lieu on suppose que $n$ ne reçoit que des valeurs impaires, on trouvera, au moyen de l’équation (5), et en désignant par $m'$ ou $m''$ les valeurs de $m$, suivant qu’elles sont inférieures ou supérieures à $2P$:
\[V=\frac{\pi}{4\sqrt{4P}}\left(\Dsum(-1)^{\frac{1}{2}(m'-1)}\Dleg{m'}{P}-\Dsum(-1)^{\frac{1}{2}(m''-1)}\Dleg{m''}{P}\right).\]
En mettant $4P-m'$ à la place de $m''$, et observant qu’on a:
\[(-1)^{\frac{1}{2}(4P-m'-1)}\Dleg{4P-m'}{P}=-(-1)^{\frac{1}{2}(m'-1)}\Dleg{m'}{P},\]
on obtiendra cette nouvelle expression de $V$:
\[V=\frac{\pi}{2\sqrt{4P}}\Dsum(-1)^{\frac{1}{2}(m'-1)}\Dleg{m'}{P}.\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{509}{XXVIII}{489}\DHead{489}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}\DSig{G. Lejeune Dirichlet’s Werke.}{62}}%
\Folio{L0509}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0509}{489}}%
En traitant les deux autres cas de la même manière, on trouvera, outre les résultats déjà obtenus par l’autre méthode, deux nouveaux résultats que nous allons réunir avec les deux précédents:
\begin{equation*}
\left\{\begin{array}{lll>{\displaystyle}l}
\delta=1, & \varepsilon=1,\cdot & P=4\mu+3, & V=\frac{\pi}{2\sqrt{P}}\Dsum\Dleg{m'}{P},\\[3ex]
\delta=-1, & \varepsilon=1, & P=4\mu+1, & V=\frac{\pi}{2\sqrt{4P}}\Dsum(-1)^{\frac{1}{2}(m'-1)}\Dleg{m'}{P},\\[3ex]
\delta=1, & \varepsilon=-1, & P=4\mu+3, & V=\frac{\pi}{2\sqrt{8P}}\Dsum(-1)^{\frac{1}{8}(m'^2-1)}\Dleg{m'}{P},\\[3ex]
\delta=-1, & \varepsilon=-1, & P=4\mu+1, & V=\frac{\pi}{2\sqrt{8P}}\Dsum(-1)^{\frac{1}{2}(m'-1)+\frac{1}{8}(m'^2-1)}\Dleg{m'}{P}.
\end{array}\right.
\tag*{($d$)}
\end{equation*}
Les valeurs $m'$ sont premières à $P$ et en outre impaires dans les trois dernières équations. Quant aux limites des sommations, on doit ajouter que les valeurs de $m'$ doivent être respectivement inférieures à $\frac{1}{2}P$, $2P$, $4P$, $4P$.

Les expressions de $V$ peuvent prendre beaucoup d’autres formes encore. On obtient, par exemple, des expressions différentes des précédentes et plus simples, si dans le cas où le terme général renferme l’un des facteurs:
\[(-1)^{\frac{1}{2}(n-1)},\quad(-1)^{\frac{1}{8}(n^2-1)},\]
ou l’un et l’autre, on les conserve dans la série, en n’introduisant les formules de M. \textsc{Gauss} que pour remplacer l’expression $\Dleg{n}{P}$. C’est ce que nous allons faire pour les trois derniers cas du tableau précédent ($d$).

Dans le premier de ces trois cas, on a:
\[V=\Dsum(-1)^{\frac{1}{2}(n-1)}\Dleg{n}{P}\frac{1}{n},\qquad P=4\mu+1,\]
et l’équation (1) donne alors:
\[\Dsum\Dleg{m}{P}\cos n\,\frac{2m\pi}{P}=\Dleg{n}{P}\sqrt{P}\quad\text{ou}\quad=0,\]
suivant que $n$ est ou n’est pas premier à $P$, $m$ devant recevoir toutes les valeurs inférieures et premières à $P$. En substituant cette expression de $\Dleg{n}{P}$, on aura:
\[V=\frac{1}{\sqrt{P}}\Dsum\Dleg{m}{P}\Dsum(-1)^{\frac{1}{2}(n-1)}\frac{1}{n}\cos n\,\frac{2m\pi}{P},\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{510}{XXVIII}{490}\DHead{490}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}}%
\Folio{L0510}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0510}{490}}%
\noindent où la sommation relative à $n$, peut maintenant s’étendre à tous les entiers impairs. Or on sait que la série:
\[\frac{\cos x}{1}-\frac{\cos 3x}{3}+\frac{\cos 5x}{5}-\Dcdots{3}\]
a la valeur:
\[\frac{\pi}{4},\qquad-\frac{\pi}{4},\qquad\frac{\pi}{4},\]
suivant que $x$ est compris dans les trois intervalles:
\[0\quad\text{et}\quad\frac{\pi}{2},\qquad\frac{\pi}{2}\quad\text{et}\quad\frac{3\pi}{2},\qquad\frac{3\pi}{2}\quad\text{et}\quad2\pi.\]
Désignant donc respectivement par $m'$, $m''$, $m'''$ les valeurs de $m$ comprises dans les trois intervalles:
\[0\ \text{ et }\ \tfrac{1}{4}P,\qquad\tfrac{1}{4}P\ \text{ et }\ \tfrac{3}{4}P,\qquad\tfrac{3}{4}P\ \text{ et }\ P,\]
on aura:
\[V=\frac{\pi}{4\sqrt{P}}\left[\Dsum\Dleg{m'}{P}-\Dsum\Dleg{m''}{P}+\Dsum\Dleg{m'''}{P}\right].\]
On a d’ailleurs évidemment:
\[\Dsum\Dleg{m'}{P}=\Dsum\Dleg{m'''}{P}\quad\text{et}\quad\Dsum\Dleg{m'}{P}+\Dsum\Dleg{m''}{P}+\Dsum\Dleg{m'''}{P}=0,\]
d’où l’on conclut:
\begin{equation*}
V=\frac{\pi}{\sqrt{P}}\Dsum\Dleg{m'}{P},
\tag*{($e$)}
\end{equation*}
$m'$ désignant les valeurs premières à $P$, comprises entre $0$ et $\frac{1}{4}P$.

Dans le second cas on a:
\[V=\Dsum(-1)^{\frac{1}{8}(n^2-1)}\Dleg{n}{P}\frac{1}{n},\quad P=4\mu+3.\]
En substituant la valeur de $\Dleg{n}{P}$ donnée par l’équation (1), il viendra:
\[V=\frac{1}{\sqrt{P}}\Dsum\Dleg{m}{P}\Dsum(-1)^{\frac{1}{8}(n^2-1)}\frac{1}{n}\sin n\,\frac{2m\pi}{P},\]
$n$ pouvant maintenant recevoir toutes les valeurs impaires premières à $P$ ou%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{511}{XXVIII}{491}\DHead{491}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}\DSig{}{62\textsuperscript{*}}}%
\Folio{L0511}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0511}{491}}%
non. Or la série:
\[\frac{\sin x}{1}-\frac{\sin 3x}{3}-\frac{\sin 5x}{5}+\frac{\sin 7x}{7}+\Dcdots{3}\]
étant sommée par les moyens connus, on trouve que sa valeur est respectivement:
\[0,\qquad\frac{\pi}{2\sqrt{2}},\qquad0,\qquad-\frac{\pi}{2\sqrt{2}},\qquad0,\]
suivant que $x$ est compris dans les cinq intervalles:
\[0\quad\text{et}\quad\frac{\pi}{4},\qquad\frac{\pi}{4}\quad\text{et}\quad\frac{3\pi}{4},\qquad\frac{3\pi}{4}\quad\text{et}\quad\frac{5\pi}{4},\qquad\frac{5\pi}{4}\quad\text{et}\quad\frac{7\pi}{4},\qquad\frac{7\pi}{4}\quad\text{et}\quad2\pi.\]
En désignant donc par $m'$ les valeurs de $m$ comprises entre $\frac{1}{8}P$ et $\frac{3}{8}P$, et par $m''$ celles qui tombent entre $\frac{5}{8}P$ et $\frac{7}{8}P$, on aura:
\[V=\frac{\pi}{2\sqrt{2P}}\left[\Dsum\Dleg{m'}{P}-\Dsum\Dleg{m''}{P}\right],\]
ou plus simplement en observant qu’on peut remplacer $m''$ par $P-m'$, et qu’on a $\Dleg{P-m'}{P}=-\Dleg{m'}{P}$:
\begin{equation*}
V=\frac{\pi}{\sqrt{2P}}\Dsum\Dleg{m'}{P}.
\tag*{($f$)}
\end{equation*}
On trouve d’une manière semblable, $P$ étant de la forme $4\mu+1$:
\begin{equation*}
V=\Dsum(-1)^{\frac{1}{2}(n-1)+\frac{1}{8}(n^2-1)}\Dleg{n}{P}\frac{1}{n}=\frac{\pi}{\sqrt{2P}}\left(\Dsum\Dleg{m'}{P}-\Dsum\Dleg{m''}{P}\right),
\tag*{($g$)}
\end{equation*}
en désignant par $m'$ et $m''$ les valeurs premières à $P$ et respectivement comprises dans les deux intervalles $0$ et $\frac{1}{8}P$, $\frac{3}{8}P$ et $\frac{1}{2}P$. Il importe de remarquer que les équations ($e$) et ($g$) ne s’appliquent pas au cas où $P=1$.

\par\Needspace{6\baselineskip}%
\begin{center}
\S.~11.
\end{center}

On pourrait donner beaucoup d’autres formes à l’expression de la série $V$, soit que cette série réponde à un déterminant négatif, soit qu’elle se rapporte à un déterminant positif. Mais comme ces détails ne présentent aucune difficulté, nous ne nous y arrêterons pas et nous passons à l’énumération des différents théorèmes, qui résultent des équations (19) et (23) du \S.~6, lorsqu’on y introduit les expressions qui viennent d’être obtenues.%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{512}{XXVIII}{492}\DHead{492}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}}%
\Folio{L0512}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0512}{492}}%
\begin{center}
\textit{Déterminants positifs.}
\end{center}
\begin{equation*}
D=P,\quad P=4\mu+1,\quad h=\frac{2-\Dleg{2}{P}}{\log(T+U\sqrt{P})}\log\frac{\Dprod\sin\frac{b\pi}{P}}{\Dprod\sin\frac{a\pi}{P}},\tag*{(I)}
\end{equation*}
où les entiers $m$ inférieurs et premiers à $P$ sont désignés par $a$ ou par $b$, suivant que l’équation $\Dleg{m}{P}=\pm1$ a lieu avec le signe supérieur ou avec le signe inférieur.
\begin{equation*}
D=P,\quad P=4\mu+3,\quad h=\frac{1}{\log(T+U\sqrt{P})}\log\frac{\Dprod\sin\frac{b\pi}{4P}}{\Dprod\sin\frac{a\pi}{4P}},\tag*{(II)}
\end{equation*}
où les entiers $m$ inférieurs et premiers à $4P$ sont désignés par $a$ ou par $b$, suivant que le signe ambigu, dans l’équation $(-1)^{\frac{1}{2}(m-1)}\Dleg{m}{P}=\pm1$, est le signe supérieur ou inférieur.
\begin{equation*}
D=2P,\quad P=4\mu+1,\quad h=\frac{1}{\log(T+U\sqrt{2P})}\log\frac{\Dprod\sin\frac{b\pi}{8P}}{\Dprod\sin\frac{a\pi}{8P}},\tag*{(III)}
\end{equation*}
où les entiers $m$ inférieurs et premiers à $8P$ sont désignés par $a$ ou par $b$, suivant que le signe ambigu, dans l’équation $(-1)^{\frac{1}{8}(m^2-1)}\Dleg{m}{P}=\pm1$, est le signe supérieur ou inférieur.
\begin{equation*}
D=2P,\quad P=4\mu+3,\quad h=\frac{1}{\log(T+U\sqrt{2P})}\log\frac{\Dprod\sin\frac{b\pi}{8P}}{\Dprod\sin\frac{a\pi}{8P}},\tag*{(IV)}
\end{equation*}
où les entiers $m$ inférieurs et premiers à $8P$ sont désignés par $a$ ou par $b$, suivant que l’on a $(-1)^{\frac{1}{2}(m-1)+\frac{1}{8}(m^2-1)}\Dleg{m}{P}=+1$ ou $=-1$.
\begin{center}
\textit{Déterminants négatifs.}
\end{center}
\begin{equation*}
D=-P,\quad P=4\mu+3,\quad h=\left(2-\Dleg{2}{P}\right)\frac{\Dsum b-\Dsum a}{P}=A-B.\tag*{(V)}
\end{equation*}
Dans cette équation $a$ et $b$ ont la même signification que dans le premier cas, et $A$ et $B$ désignent respectivement combien il existe de valeurs $a$ et $b$ au-dessous de $\frac{1}{2}P$.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{513}{XXVIII}{493}\DHead{493}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}}%
\Folio{L0513}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0513}{493}}%
\begin{equation*}
D=-P,\quad P=4\mu+1,\quad h=\frac{\Dsum b-\Dsum a}{4P}=\frac{A-B}{2}.\tag*{(VI)}
\end{equation*}
Les lettres $a$ et $b$ ont la même signification que dans le second cas, et $A$ et $B$ désignent respectivement les nombres des valeurs $a$ et $b$ qui sont inférieures à $2P$. On a encore dans ce sixième cas, en désignant par $A'$ et $B'$ les nombres des valeurs $a$ et $b$ au-dessous de $\frac{1}{4}P$, $a$ et $b$ ayant le même sens que dans le premier cas:
\[h=2(A'-B').\]
\begin{equation*}
D=-2P,\quad P=4\mu+3,\quad h=\frac{\Dsum b-\Dsum a}{8P}=\frac{A-B}{2}.\tag*{(VII)}
\end{equation*}
Les lettres $a$ et $b$ ont la même signification que dans le troisième cas, et $A$ et $B$ désignent respectivement les nombres des valeurs $a$ et $b$ moindres que $4P$. On a encore dans ce septième cas, en désignant par $A'$ et $B'$ les nombres des valeurs $a$ et $b$, comprises entre $\frac{1}{8}P$ et $\frac{3}{8}P$, $a$ et $b$ ayant le même sens que dans le premier cas:
\[h=2(A'-B').\]
\begin{equation*}
D=-2P,\quad P=4\mu+1,\quad h=\frac{\Dsum b-\Dsum a}{8P}=\frac{A-B}{2},\tag*{(VIII)}
\end{equation*}
où $a$ et $b$ ont le même sens que dans le quatrième cas, et $A$ et $B$ désignent les nombres des valeurs $a$ et $b$ qui tombent au-dessous de $4P$. On a encore si, conservant aux lettres $a$ et $b$ la même signification que dans le premier cas, l’on désigne par $A'$, $B'$ et $A''$, $B''$ les nombres des valeurs $a$, $b$ qui sont contenues dans les deux intervalles compris entre $0$ et $\frac{1}{8}P$, $\frac{3}{8}P$ et $\frac{1}{2}P$:
\[h=2(A'-B'-A''+B'').\]
\DRule

Il nous reste à présenter quelques remarques sur les résultats qui viennent d’être énoncés. Pour parler d’abord des quatre premiers cas, nous devons dire que les expressions qui s’y rapportent, quoique très simples, ne sont pas sous la forme qui en montre la véritable signification. Pour leur donner cette forme, nous nous occuperons spécialement du premier de ces cas. Les trois autres donnent lieu à des remarques entièrement semblables. Soit $x$ une indéterminée et considérons les deux produits:
\[\Dprod\left(x-e^{\frac{2a\pi i}{P}}\right),\quad\Dprod\left(x-e^{\frac{2b\pi i}{P}}\right).\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{514}{XXVIII}{494}\DHead{494}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}}%
\Folio{L0514}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0514}{494}}%
\noindent Il est évident qu’en posant:
\[X=\Dprod\left(x-e^{\frac{2a\pi i}{P}}\right)\Dprod\left(x-e^{\frac{2b\pi i}{P}}\right),\]
le polynôme $X$ ne sera autre chose que le premier membre de l’équation que l’on obtient en délivrant l’équation binôme $x^P-1=0$ de ses racines non-primitives. Il est facile de conclure de là que pour $x=1$, on a:
\[X=1\qquad\text{ou}\qquad X=P\]
suivant que le nombre des facteurs simples $p$, $p'$, $p''$, \Ddots{3} de $P$ est supérieur ou égal à l’unité. (Le cas où l’on aurait $P=1$, est exclu, le déterminant étant un carré dans ce cas.)

On a donc suivant les deux cas qui viennent d’être distingués:
\[\Dprod\left(1-e^{\frac{2a\pi i}{P}}\right)\Dprod\left(1-e^{\frac{2b\pi i}{P}}\right)=1\quad\text{ou}\quad=P.\]
On a aussi:
\begin{align*}
\Dprod\left(1-e^{\frac{2a\pi i}{P}}\right)&=\Dprod\left(-2i\sin\frac{a\pi}{P}\right)e^{\frac{\pi i}{P}\Dsum a},\\
\Dprod\left(1-e^{\frac{2b\pi i}{P}}\right)&=\Dprod\left(-2i\sin\frac{b\pi}{P}\right)e^{\frac{\pi i}{P}\Dsum b};
\end{align*}
observant donc que les valeurs $a$ et $b$ sont en nombre égal, que la suite des valeurs $a$ renferme toujours avec un nombre $a$ son complément $P-a$, et qu’il en est de même de la suite des valeurs $b$, on en conclura:
\[\frac{\Dprod\sin\frac{b\pi}{P}}{\Dprod\sin\frac{a\pi}{P}}=\frac{\Dprod\left(1-e^{\frac{2b\pi i}{P}}\right)}{\Dprod\left(1-e^{\frac{2a\pi i}{P}}\right)},\]
puis, en ayant égard à une équation précédente:
\[\frac{\Dprod\sin\frac{b\pi}{P}}{\Dprod\sin\frac{a\pi}{P}}=\Dprod\left(1-e^{\frac{2b\pi i}{P}}\right)^2\quad\text{ou}\quad=\frac{1}{P}\Dprod\left(1-e^{\frac{2b\pi i}{P}}\right)^2\]
suivant les deux cas déjà distingués. La détermination de $h$ dépend donc du produit:
\[\Dprod\left(1-e^{\frac{2b\pi i}{P}}\right).\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{515}{XXVIII}{495}\DHead{495}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}}%
\Folio{L0515}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0515}{495}}%
Or il résulte d’un théorème connu dû à M. \textsc{Gauss} et qu’il est facile d’étendre à un nombre composé $P$, que le polynôme:
\[\Dprod\left(x-e^{\frac{2b\pi i}{P}}\right)\]
est toujours de la forme $\frac{1}{2}(Y+Z\sqrt{P})$, $Y$ et $Z$ étant des polynômes à coefficients entiers. En désignant donc par $Y_1$ et $Z_1$ les valeurs que $Y$ et $Z$ prennent pour $x=1$, et passant des logarithmes aux nombres, l’équation qui détermine $h$, deviendra:
\[(T+U\sqrt{P})^h=\left(\frac{Y_1+Z_1\sqrt{P}}{2}\right)^{4-2\Dleg{2}{P}}\quad\text{ou}\quad(T+U\sqrt{P})^h=\left(\frac{Y_1+Z_1\sqrt{P}}{2\sqrt{P}}\right)^{4-2\Dleg{2}{P}},\]
suivant que le nombre des facteurs simples de $P$ est supérieur ou égal à l’unité.

Sous cette forme les résultats qui se rapportent à un déterminant positif, paraîtront bien remarquables, s’il est vrai, comme l’a dit un illustre géomètre, que l’intérêt que présentent les recherches arithmétiques ait sa source non seulement dans la difficulté de la matière, mais surtout dans les rapports intimes que les recherches de ce genre dévoilent entre des théories entre lesquelles on ne soupçonnerait aucune connexion.

Quant au calcul des polynômes $Y$ et $Z$, il peut se faire, soit par la méthode de M. \textsc{Gauss}, soit par un moyen dont \textsc{Legendre} a fait usage et qui est fondé sur les relations connues qui existent entre les coefficients d’une équation et les sommes des puissances semblables de ses racines. Il est facile de voir qu’à l’aide de ces relations on peut obtenir successivement tous les coefficients d’une équation lorsque les sommes des puissances de ses racines sont connues, comme cela arrive ici, la somme des puissances $m$\textsuperscript{ièmes} des racines de l’équation:
\[\Dprod\left(x-e^{\frac{2b\pi i}{P}}\right)=0\]
résultant sans difficulté de la formule (1) du paragraphe précédent.

On trouve ainsi, en supposant par exemple $P=3\cdot11$:
\begin{align*}
Y&=2x^{10}-x^9+8x^8+5x^7+2x^6+14x^5+2x^4+5x^3+8x^2-x+2,\\
Z&=x^9+x^7+2x^6+2x^4+x^3+x,
\end{align*}
par suite:
\[Y_1=46,\qquad Z_1=8,\]
et comme on a $\Dleg{2}{P}=1$:
\[\left(\frac{Y_1+Z_1\sqrt{P}}{2}\right)^{4-2\Dleg{2}{P}}=(23+4\sqrt{33})^2.\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{516}{XXVIII}{496}\DHead{496}{\footnotesize APPLICATIONS DE L’ANALYSE INFINITÉSIMALE A LA THÉORIE DES NOMBRES.}}%
\Folio{L0516}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0516}{496}}%
\noindent On a d’un autre côté:
\[T+U\sqrt{P}=23+4\sqrt{33},\]
d’où il suit $h=2$, ce qui est exact, les formes qui répondent au déterminant $33$, étant $x^2-33y^2$, $33x^2-y^2$.

Pour donner un exemple du cas où $P$ se réduit à un nombre premier, soit $P=17$; on trouve alors $Y_1=34$, $Z_1=8$, et l’expression:
\[\left(\frac{Y_1+Z_1\sqrt{P}}{2\sqrt{P}}\right)^{4-2\Dleg{2}{P}}\]
devient $(4+\sqrt{17})^2=33+8\sqrt{17}$, ce qui est la première puissance de $T+U\sqrt{P}$, comme cela doit être, puisque pour le déterminant $17$ il n’existe que la seule forme $x^2-17y^2$.

Les expressions de $h$, relatives aux déterminants négatifs, n’ont besoin d’aucune explication. Nous ajouterons seulement que pour un cas particulier qui se rapporte au n\textsuperscript{o}. V, le résultat avait déjà été indiqué par M. \textsc{Jacobi}. (Voir le Journal de \textsc{Crelle} Tome IX.)

Nous terminerons ce mémoire en indiquant une application que l’on peut faire des expressions de $h$, dans le cas des déterminants négatifs. On sait que, lorsqu’un entier $k$ peut être décomposé en trois carrés, ou en d’autres termes lorsque l’équation $x^2+y^2+z^2=k$ est possible, le nombre de ses solutions dépend du nombre des formes dont le déterminant est $-k$. Les théorèmes qui fixent cette dépendance, ont d’abord été découverts par \textsc{Legendre} dans les cas les plus simples et par voie d’induction. M. \textsc{Gauss} les a ensuite démontrés d’une manière générale et très ingénieuse dans la 5\textsuperscript{ième} section de son ouvrage. Il est évident qu’il suffit de comparer les théorèmes dont il s’agit avec les résultats auxquels nous sommes parvenus dans ce paragraphe et dans le \S.~8, pour en conclure, par la simple élimination du nombre des formes quadratiques qui entre dans les uns et dans les autres, de nouvelles expressions pour le nombre des solutions de l’équation $x^2+y^2+z^2=k$, expressions qui ne renfermeront plus rien qui soit relatif aux formes quadratiques. Je me bornerai ici à cette seule remarque et je n’entreprendrai pas quant à présent l’énumération de ces nouveaux théorèmes; ces détails seront mieux placés dans un autre mémoire dans lequel je chercherai à établir les résultats dont il s’agit d’une manière directe et sans y faire concourir les deux théories dont je viens de parler.
\DRule%
\par\endgroup%
\Needspace{.49\textheight}\bigskip%
\DMarkPage{L0517}{XXIX. Property of quadratic forms}%
\begingroup%
\PrintInfo{\DPage{517}{XXIX}{497}\DHead{}{}\DSig{G. Lejeune Dirichlet’s Werke.}{63}}%
\PrintInfo{\DPage{518}{XXIX}{498}\DHead{}{}}%
\Folio{L0517}{Volume I\enspace / \enspace XXIX}{contents-b}{\PrintNumber{L0517}{497}--\PrintNumber{L0518}{498}}%
\begin{center}
{\LARGE ÜBER EINE EIGENSCHAFT\\
DER QUADRATISCHEN FORMEN.}

\smallskip\smallskip
{\small VON}

\smallskip\smallskip
G. LEJEUNE DIRICHLET.
\end{center}

\smallskip\smallskip

\DBand{Bericht über die Verhandlungen der Königl. Preuss. Akademie der Wissenschaften. Jahrg. 1840, S. 49---52.}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{519}{XXIX}{499}\DHead{}{}\DSig{}{63\textsuperscript{*}}}%
\Folio{L0519}{Volume I\enspace / \enspace XXIX}{contents-b}{\PrintNumber{L0519}{499}}%
\begin{center}
{\Large\textbf{ÜBER}}\\[2pt]
{\Large\textbf{EINE EIGENSCHAFT DER QUADRATISCHEN FORMEN.}}\\[2pt]
{\small [Auszug aus einer in der Akademie der Wissenschaften am 5. März 1840 gelesenen Abhandlung.]}
\end{center}
\DRule

Die vorgelesene Abhandlung ist als die Fortsetzung einer früheren zu betrachten, welche in dem Jahrgange von 1837 gedruckt ist, und worin der erste strenge Beweis des Satzes gegeben worden ist, dass jede arithmetische Reihe, deren erstes Glied und deren Differenz ganze Zahlen ohne gemeinschaftlichen Factor sind, unendlich viele Primzahlen enthält\DMark{*)}\PrintNote{L0519-1}{499}{\DMark{*)}\, S. 313 dieser Ausgabe von G. Lejeune Dirichlet’s Werken. \quad K.}. In der gegenwärtigen Abhandlung wird dieser Satz auf quadratische Formen, d.~h. auf Ausdrücke von der Gestalt $ax^2+2bxy+cy^2$ ausgedehnt, die jedoch der Beschränkung unterworfen werden müssen, dass die darin enthaltenen bestimmten Zahlen $a$, $2b$, $c$ keinen gemeinschaftlichen Factor haben.

Die Principien, auf welchen der Beweis dieser Eigenschaft beruht, obgleich im Wesentlichen mit denjenigen übereinstimmend, von welchen in der angeführten Abhandlung Gebrauch gemacht worden ist, bedürfen zum Behufe dieser neuen Anwendung einiger Modificationen, welche wir an einem speciellen Falle anzudeuten versuchen wollen. Es ist dies der Fall, wo die Determinante eine negative Primzahl $-p$ ist, welche, abgesehen vom Zeichen, die Form $4n+3$ hat, und wo diese Determinante zugleich zu den sogenannten regelmässigen gehört \textit{(determinans regularis, Disq. arith. art. 306, VI)}.

Es sei $h=2\lambda+1$ die Anzahl der verschiedenen Formen, welche für die Determinante $-p$ stattfinden, und welche unter der gemachten Voraussetzung sich alle aus einer derselben, $\varphi_1$, durch successives Zusammensetzen bilden lassen. Diese Formen, welche wir durch $\varphi$ bezeichnen und durch Indices von einander unterscheiden wollen, lassen sich dann immer in folgende%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{520}{XXIX}{500}\DHead{500}{\footnotesize ÜBER EINE EIGENSCHAFT DER QUADRATISCHEN FORMEN.}}%
\Folio{L0520}{Volume I\enspace / \enspace XXIX}{contents-b}{\PrintNumber{L0520}{500}}%
Ordnung bringen:
\begin{equation*}
\tag*{(1)}\varphi_{-\lambda},\quad \varphi_{-(\lambda-1)},\quad \Ddots{3},\quad \varphi_{-1},\quad \varphi_0,\quad \varphi_1,\quad \Ddots{3},\quad \varphi_{\lambda-1},\quad \varphi_\lambda,
\end{equation*}
welche Reihe als in sich zurückkehrend zu betrachten ist, so dass auf $\varphi_\lambda$ wieder $\varphi_{-\lambda}$ folgt, und wo jede Form aus der vorhergehenden und der Form $\varphi_1$ zusammengesetzt ist, $\varphi_0$ die Hauptform $x^2+py^2$ bedeutet, und entgegengesetzten Formen:
\[
ax^2+2bxy+cy^2,\qquad ax^2-2bxy+cy^2,
\]
entgegengesetzte Indices entsprechen.

Theilt man die Gesammtheit der positiven ungeraden Primzahlen ($p$ ausgenommen) in zwei Classen, von welchen die erste alle diejenigen enthält, in Bezug auf welche $-p$ quadratischer Rest ist, die zweite alle übrigen umfasst, und bezeichnet die in den beiden Classen enthaltenen Zahlen allgemein respective mit $f$ und $g$, so lassen sich bekanntlich die Primzahlen der ersten Classe ausschliesslich durch die Formen (1) darstellen, und zwar ist jede Primzahl $f$ fähig, durch zwei entgegengesetzte Formen:
\[
\varphi_\gamma\quad\text{und}\quad\varphi_{-\gamma},
\]
und nur durch diese ausgedrückt zu werden; wobei es sich von selbst versteht, dass für $\gamma=0$ diese beiden Formen sich auf die Hauptform reduciren. Der doppelte Werth:
\[
\pm\gamma
\]
soll nun der Index von $f$ heissen.

Es sei ferner:
\[
\frac{2\pi}{h}=\omega,
\]
wo $\pi$ die gewöhnliche Bedeutung hat, $t$ irgend eine der Zahlen:
\begin{equation*}
\tag*{(2)}0,\quad 1,\quad 2,\quad \Ddots{3},\quad \lambda
\end{equation*}
und endlich $s$ eine positive die Einheit übertreffende Grösse. Alsdann findet folgende Gleichung statt, deren Wahrheit leicht aus den bekannten Sätzen über die Zusammensetzung der Formen folgt:
\[
2\Dprod\frac{1}{1-\dfrac{1}{g^{2s}}}\cdot\Dprod\frac{1}{1-2\dfrac{\cos t\gamma\omega}{f^s}+\dfrac{1}{f^{2s}}}=\Dsum\frac{1}{\varphi_0^s}+2\cos t\omega\Dsum\frac{1}{\varphi_1^s}+\Dcdots{3}+2\cos\lambda t\omega\Dsum\frac{1}{\varphi_\lambda^s}.
\]
In dieser Gleichung bezieht sich das erste Multiplicationszeichen auf alle Primzahlen $g$, das zweite auf alle Primzahlen $f$, und $\pm\gamma$ ist der jedesmalige Index%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{521}{XXIX}{501}\DHead{501}{\footnotesize ÜBER EINE EIGENSCHAFT DER QUADRATISCHEN FORMEN.}}%
\Folio{L0521}{Volume I\enspace / \enspace XXIX}{contents-b}{\PrintNumber{L0521}{501}}%
von $f$. Was das Zeichen $\Dsum$ betrifft, so bedeutet dasselbe, dass man in der quadratischen Form, vor welcher es steht, den unbestimmten Zahlen $x$ und $y$ alle Systeme positiver oder negativer Werthe von solcher Beschaffenheit beilegen muss, dass der entsprechende Werth der Form ungerade und nicht durch $p$ theilbar wird. Setzt man zur Abkürzung:
\[
2\Dprod\frac{1}{1-\dfrac{1}{g^{2s}}}=G
\]
und bezeichnet die rechte Seite der Gleichung mit $L_t$, nimmt dann die Logarithmen von beiden Seiten und entwickelt jeden der Logarithmen, welche $f$ enthalten, nach der bekannten Formel:
\[
-\tfrac{1}{2}\log(1-2z\cos\alpha+z^2)=\frac{z}{1}\cos\alpha+\frac{z^2}{2}\cos2\alpha+\Dcdots{3},
\]
so erhält man:
\[
\Dsum\frac{\cos t\gamma\omega}{f^s}+\tfrac{1}{2}\Dsum\frac{\cos2t\gamma\omega}{f^{2s}}+\Dcdots{3}=-\tfrac{1}{2}\log G+\tfrac{1}{2}\log L_t.
\]

Diese allgemeine Gleichung enthält, wie die frühere, $\lambda+1$ besondere Gleichungen, welche den verschiedenen Werthen (2) von $t$ entsprechen. Addirt man diese besonderen Gleichungen, nachdem man sie der Reihe nach mit:
\[
1,\quad 2\cos\mu\omega,\quad 2\cos2\mu\omega,\quad \Ddots{3},\quad 2\cos\lambda\mu\omega
\]
multiplicirt hat, und nimmt man für $\mu$ eine der Zahlen 1, 2, \Ddots{3}, $\lambda$, so kommt:
\begin{equation*}
\tag*{(3)}\Dsum\frac{1}{f^s}+\tfrac{1}{2}\Dsum\frac{1}{f^{2s}}+\Dcdots{3}=\frac{1}{h}(\log L_0+2\cos\mu\omega\log L_1+\Dcdots{3}+2\cos\lambda\mu\omega\log L_\lambda),
\end{equation*}
wo die erste Summation auf alle Primzahlen auszudehnen ist, deren Index $\pm\mu$ ist, die zweite auf diejenigen, deren doppelt genommener Index congruent $\pm\mu\Dmod{h}$ ist, u.~s.~w. Für $\mu=0$ erhält man durch dasselbe Verfahren:
\begin{equation*}
\tag*{(4)}\Dsum\frac{1}{f^s}+\tfrac{1}{2}\Dsum\frac{1}{f^{2s}}+\Dcdots{3}=-\tfrac{1}{2}\log G+\frac{1}{2h}(\log L_0+2\log L_1+\Dcdots{3}+2\log L_\lambda),
\end{equation*}
wo die Summation sich resp. über alle Primzahlen erstreckt, deren Indices, resp. mit 1, 2, \Ddots{3} multiplicirt, durch $h$ theilbar werden.

Die Gleichungen (3) und (4) gelten, wie diejenigen, aus welchen sie abgeleitet sind, für jeden Werth von $s$, welcher grösser als 1 ist. Setzt man daher:
\[
s=1+\varrho,
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{522}{XXIX}{502}\DHead{502}{\footnotesize ÜBER EINE EIGENSCHAFT DER QUADRATISCHEN FORMEN.}}%
\Folio{L0522}{Volume I\enspace / \enspace XXIX}{contents-b}{\PrintNumber{L0522}{502}}%
\noindent wo $\varrho$ positiv angenommen ist, so kann man die Veränderliche $\varrho$ unendlich klein werden lassen. Untersucht man nun die unter dem Logarithmenzeichen vorkommenden Ausdrücke in dieser Voraussetzung, so findet man durch sehr einfache Betrachtungen, die jedoch hier nicht ausgeführt werden können, dass $L_0$ unendlich wird, dass hingegen $L_t$, wenn $t$ nicht den Werth 0 hat, sich einer endlichen, von der Null verschiedenen Grenze nähert, und dass dieselbe Eigenschaft dem Producte $G$ zukommt. Aus diesem Resultate folgt sogleich, dass die zweite und also auch die erste Seite jeder von den Gleichungen (3) und (4) für ein unendlich kleines $\varrho$ unendlich gross wird, und dann ferner, wie in der früheren Abhandlung, dass die Summe:
\[
\Dsum\frac{1}{f^{1+\varrho}}
\]
aus unendlich vielen Gliedern besteht, oder, was dasselbe ist, dass jede der Formen (1) eine unendliche Anzahl von Primzahlen enthält.

\DRule%
\par\endgroup%
\Needspace{.49\textheight}\bigskip%
\DMarkPage{L0523}{XXX. Complex numbers, shorter account}%
\begingroup%
\PrintInfo{\DPage{523}{XXX}{503}\DHead{}{}}%
\PrintInfo{\DPage{524}{XXX}{504}\DHead{}{}}%
\Folio{L0523}{Volume I\enspace / \enspace XXX}{contents-b}{\PrintNumber{L0523}{503}--\PrintNumber{L0524}{504}}%
\begin{center}
{\Large UNTERSUCHUNGEN\\
ÜBER DIE THEORIE DER COMPLEXEN ZAHLEN.\par}

\smallskip
{\small VON}

\smallskip
G. LEJEUNE DIRICHLET.
\end{center}

\smallskip{}
\DBand{Bericht über die Verhandlungen der Königl. Preuss. Akademie der Wissenschaften. Jahrg. 1841, S.~190---194.}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{525}{XXX}{505}\DHead{}{}\DSig{G. Lejeune Dirichlet’s Werke.}{64}}%
\Folio{L0525}{Volume I\enspace / \enspace XXX}{contents-b}{\PrintNumber{L0525}{505}}%
\begin{center}
{\large UNTERSUCHUNGEN\\
ÜBER DIE THEORIE DER COMPLEXEN ZAHLEN.\par}
{\small [Auszug aus einer in der Akademie der Wissenschaften am 27. Mai 1841 gelesenen Abhandlung.]\par}
\end{center}
\DRule

Da sich diese Untersuchungen, sowohl hinsichtlich der darin befolgten Methode als durch ihre Resultate, an frühere Arbeiten des Verfassers anschliessen, so wird es zur leichteren Verständlichkeit der hier zu gebenden Andeutungen zweckmässig sein, wenn wir diesen eine kurze Erwähnung einiger der früher behandelten Fragen vorausschicken.

In einer Abhandlung, welche unter denen der Akademie für das Jahr 1837 gedruckt ist\DMark{*)}\PrintNote{L0525-1}{505}{\DMark{*)}\, S.~313 dieser Ausgabe von G. Lejeune Dirichlet’s Werken.\qquad K.}, hat man sich die Aufgabe gestellt, den längst bekannten und oft als Lemma benutzten Satz, nach welchem jede arithmetische Reihe, deren erstes Glied und deren Differenz keinen gemeinschaftlichen Factor haben, eine unendliche Anzahl von Primzahlen enthält, in aller Strenge zu beweisen. Der dort entwickelte Beweis bietet das Merkwürdige dar, dass er ungeachtet der rein arithmetischen Natur des zu begründenden Satzes wesentlich auf der Betrachtung stetig veränderlicher Grössen beruht, indem derselbe von der Bildung unendlicher Reihen ausgeht, die wie die schon von \textsc{Euler} in der \textit{Introd. in Anal. inf.} behandelten durch Multiplication einer unendlichen Anzahl von Factoren entstehen. Diese neuen Reihen unterscheiden sich jedoch darin von den \textsc{Euler}’schen, dass in die Factoren, von denen jeder ein Glied der Reihe der Primzahlen enthält, noch Potenzen von Wurzeln der Einheit eingehen, deren Exponenten mit den sogenannten Indices der Primzahlen zusammenfallen, wenn diese mit allen übrigen auf ein System primitiver Wurzeln bezogen wird. Sobald man den eben angedeuteten Weg betreten hat, scheint sich der Beweis mit der grössten Leichtigkeit%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{526}{XXX}{506}\DHead{506}{\footnotesize ÜBER DIE THEORIE DER COMPLEXEN ZAHLEN.}}%
\Folio{L0526}{Volume I\enspace / \enspace XXX}{contents-b}{\PrintNumber{L0526}{506}}%
und, so zu sagen, ganz von selbst zu gestalten; allein bei aufmerksamer Betrachtung bemerkt man eine Schwierigkeit, ohne deren Beseitigung das Verfahren ganz illusorisch werden oder doch nur auf besondere Fälle anwendbar sein würde. Diese Schwierigkeit besteht in der für den Erfolg unerlässlichen Nachweisung, dass die Summen gewisser Reihen, deren Convergenz leicht einzusehen ist, von der Null verschieden sind, und hat nicht etwa, wie man es zunächst vermuthen sollte, ihren Grund in der Unmöglichkeit die Summation auszuführen. Diese Operation ist vielmehr in allen Fällen leicht zu bewerkstelligen; allein der endliche Ausdruck, welchen man dadurch erhält, gewährt keine Erleichterung für die geforderte Nachweisung, und es ist im Allgemeinen eben so schwer aus der Summe in endlicher Form zu erkennen, dass sie von Null verschieden ist, als dies bei der ursprünglichen Reihe der Fall war.

Nach mancherlei fruchtlosen Versuchen war es zwar gelungen, die erwähnte Schwierigkeit vollständig zu überwinden; doch waren die Betrachtungen, zu welchen man seine Zuflucht zu nehmen genöthigt war, so complicirt und indirect, dass sie nur wenig befriedigen konnten und die Auffindung eines kürzeren und der Natur der Sache mehr entsprechenden Verfahrens sehr wünschenswerth machen mussten. Wiederholte auf diesen Gegenstand gerichtete Bemühungen hatten denn auch endlich den beabsichtigten Erfolg und führten zu dem unerwarteten Resultate, dass die erwähnten Reihen mit einer Aufgabe zusammenhängen, deren Lösung in einem der wichtigsten Theile der Zahlenlehre eine längst gefühlte Lücke ausfüllt. Die Theorie, von welcher wir reden, ist die der quadratischen Formen, welche zuerst von \textsc{Lagrange} begründet, später durch \textsc{Legendre} und besonders durch \textsc{Gauss} zu einem hohen Grade der Ausbildung gelangt ist. Bekanntlich sind die Eigenschaften solcher Formen hauptsächlich von einer durch ihre Coefficienten bestimmten ganzen Zahl, welche die Determinante der Form heisst, abhängig, und \textsc{Lagrange} hat gezeigt, dass jeder Determinante, sie sei positiv oder negativ, nur eine endliche Anzahl wesentlich verschiedener Formen entspricht, so wie derselbe grosse Geometer auch das Verfahren angegeben hat, nach welchem sich für jede numerisch gegebene Determinante diese wesentlich verschiedenen Formen darstellen lassen. Die Frage nach dem allgemeinen Zusammenhange zwischen der Anzahl der Formen und der Determinante wird jedoch durch die Kenntniss dieses nur in bestimmten Fällen auszuführenden Verfahrens nicht erledigt, und diese Frage ist es nun, welche in den oben erwähnten Untersuchungen ihre Lösung erhält.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{527}{XXX}{507}\DHead{507}{\footnotesize ÜBER DIE THEORIE DER COMPLEXEN ZAHLEN.}\DSig{}{64\textsuperscript{*}}}%
\Folio{L0527}{Volume I\enspace / \enspace XXX}{contents-b}{\PrintNumber{L0527}{507}}%
Von den daraus hervorgehenden Resultaten, welche im \textsc{Crelle}’schen Journal (Bd.~XIX u.~XXI)\DMark{*)}\PrintNote{L0527-1}{507}{\DMark{*)}\, S.~411 dieser Ausgabe von G. Lejeune Dirichlet’s Werken.\qquad K.} ausführlich entwickelt worden sind, ist für unseren Zweck nur zu erwähnen, dass die Abhängigkeit der Anzahl der Formen von der Determinante sich in einer ganz verschiedenen Weise darstellt, je nachdem die Determinante negativ oder positiv ist. Im ersteren Falle ist diese Abhängigkeit rein arithmetischer Natur, während der Ausdruck für die Anzahl der Formen im zweiten Falle gewisse Verbindungen der Coefficienten der Hülfsgleichungen enthält, welche bei der Kreistheilung vorkommen.

Was nun die neuen Untersuchungen betrifft, deren ersten Theil die der Akademie vorgelegte Abhandlung enthält, so haben diese den Zweck, die eben angeführten Resultate auf die Theorie der complexen Zahlen auszudehnen. Den Gedanken, complexe ganze Zahlen, d.~h. Ausdrücke von der Form $t+u\sqrt{-1}$, in die höhere Arithmetik einzuführen, verdankt man dem berühmten Verfasser der \textit{Disq. arithm.}, welcher auf diese Erweiterung durch seine Untersuchungen über die Theorie der biquadratischen Reste geführt worden ist, deren Fundamentaltheoreme nur dann in ihrer höchsten Einfachheit und ganzen Schönheit erscheinen, wenn man sie auf complexe Primzahlen bezieht. Die Wichtigkeit des so erweiterten Begriffs der ganzen Zahl ist jedoch nicht auf die eben erwähnte Anwendung beschränkt; es wird vielmehr durch dessen Einführung den Untersuchungen der höheren Arithmetik ein neues Gebiet aufgeschlossen, auf welchem fast jede Eigenschaft reeller Zahlen ihr Analogon findet, welches nicht selten der ersteren hinsichtlich der Einfachheit und Eleganz gleichkommt oder sie gar übertrifft. So gilt z.~B. der angeführte Satz über die arithmetische Reihe auch noch für complexe Zahlen, d.~h. der Ausdruck $an+b$ enthält unendlich viele complexe Primzahlen, wenn man darin $a$ und $b$ als gegebene complexe Zahlen ohne gemeinschaftlichen Factor, $n$ dagegen als eine unbestimmte complexe Zahl betrachtet. Der Beweis bleibt dem für reelle Zahlen sehr ähnlich, und diese Ähnlichkeit erstreckt sich auch auf den hier gleichfalls vorkommenden Umstand, dass man zu zeigen hat, dass gewisse convergirende Reihen Summen haben, welche von Null verschieden sind. Die Analogie machte es im höchsten Grade wahrscheinlich, dass zwischen diesen Reihen und der Anzahl der quadratischen Formen für die entsprechende complexe Determinante ein ähnlicher Zusammenhang stattfinden müsse, wie er früher für reelle Determinanten nachgewiesen worden war.%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{528}{XXX}{508}\DHead{508}{\footnotesize ÜBER DIE THEORIE DER COMPLEXEN ZAHLEN.}}%
\Folio{L0528}{Volume I\enspace / \enspace XXX}{contents-b}{\PrintNumber{L0528}{508}}%
Doch war dieser Zusammenhang in der Theorie der complexen Zahlen weit schwerer aufzufinden, nicht nur wegen der grösseren Complication des Gegenstandes, sondern hauptsächlich deshalb, weil die Theorie der quadratischen Formen auf dem Gebiete der complexen Zahlen noch ganz unausgebildet war und es also erforderlich wurde, die bekannten Sätze der Theorie der quadratischen Formen, im gewöhnlichen Sinne des Wortes, der Reihe nach durchzugehen, um zu erkennen, mit welchen Modificationen sie für complexe Zahlen gelten.

Nach dieser vorläufigen Untersuchung gelangt man in der That dahin, den vermutheten Zusammenhang nachzuweisen, und es bleibt alsdann nur noch übrig, die erwähnten Reihen zu summiren, um den Ausdruck zu erhalten, welcher die Anzahl der Formen für eine complexe Determinante als Function dieser Determinante bestimmt. Als schliessliches Resultat der Untersuchung stellt sich heraus, dass die Abhängigkeit der Anzahl der Formen von der Determinante derjenigen ganz ähnlich ist, welche in dem zweiten der oben angeführten Fälle stattfindet, nur mit dem Unterschiede, dass die Rolle, welche dort die Hülfsgleichungen für die Kreistheilung spielen, hier von den Gleichungen übernommen wird, welche sich auf die Theilung der Lemniscate oder, was dasselbe ist, auf die Theilung der elliptischen Functionen beziehen, welche dem Modul $\sqrt{\frac{1}{2}}$ entsprechen.

Merkwürdiger noch als dieses allgemeine Resultat ist ein besonderer Fall, wo die Anzahl der Formen unabhängig von der Theilung der Lemniscate bestimmt werden kann. Es ist dies der Fall einer reellen Determinante $D$; für eine solche ist nämlich, wenn man sie in der Theorie der complexen Zahlen betrachtet, die Anzahl der Formen ein Product von drei Factoren, von welchen der erste eine einfache algebraische Function der Determinante darstellt, während der zweite und dritte mit den Zahlen zusammenfallen, welche in der gewöhnlichen Theorie der quadratischen Formen bezeichnen, wie viel Formen für die Determinanten $+D$ und $-D$ stattfinden. Dieses Resultat enthält, wenn wir uns nicht sehr täuschen, einen der schönsten Sätze der Theorie der complexen Zahlen und muss um so mehr überraschen, als in der Theorie der reellen Zahlen zwischen den Formen, welche zwei entgegengesetzten Determinanten entsprechen, gar kein Zusammenhang zu bestehen scheint.

\DRule%
\par\endgroup%
\Needspace{.49\textheight}\bigskip%
\DMarkPage{L0529}{XXXI. Complex numbers, longer account}%
\begingroup%
\PrintInfo{\DPage{529}{XXXI}{509}\DHead{}{}}%
\PrintInfo{\DPage{530}{XXXI}{510}\DHead{}{}}%
\Folio{L0529}{Volume I\enspace / \enspace XXXI}{contents-b}{\PrintNumber{L0529}{509}--\PrintNumber{L0530}{510}}%
\begin{center}
{\Large UNTERSUCHUNGEN}\\
{\Large ÜBER DIE THEORIE DER COMPLEXEN ZAHLEN.}

\smallskip
{\footnotesize VON}

\smallskip
G. LEJEUNE DIRICHLET.
\end{center}

\DBand{Abhandlungen der Königlich Preussischen Akademie der Wissenschaften von 1841, S.~141---161.}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{531}{XXXI}{511}\DHead{}{}}%
\Folio{L0531}{Volume I\enspace / \enspace XXXI}{contents-b}{\PrintNumber{L0531}{511}}%
\begin{center}
{\large UNTERSUCHUNGEN}\\
{\large ÜBER DIE THEORIE DER COMPLEXEN ZAHLEN.}\\
{\small [Gelesen in der Akademie der Wissenschaften am 27. Mai 1841.]}
\end{center}

\DRule

Gegenwärtige Abhandlung bildet einen Theil einer grösseren Arbeit, welche den Zweck hat, mehrere der Theorie der reellen ganzen Zahlen angehörige, früher von mir gelöste Fragen auf das Gebiet der complexen Zahlen zu verpflanzen und vermittelst derselben Methode, von welcher in den erwähnten Untersuchungen Gebrauch gemacht worden ist, zu behandeln. Zu dieser Erweiterung hat mich nicht nur die Aussicht auf die neuen Resultate, welche sich von derselben erwarten liessen, sondern auch und mehr noch der Wunsch bestimmt, auf solche Weise jene frühere Behandlungsweise einer Prüfung zu unterwerfen und klar zu übersehen, ob der Erfolg derselben einer wirklichen Übereinstimmung der Methode mit der wahren Natur der gelösten Fragen oder, wie es bei mathematischen Untersuchungen nicht selten der Fall ist, mehr zufälligen Umständen zuzuschreiben sei. Diese Probe nun hat die Methode mit Glück bestanden, indem es nur geringer, sich ganz von selbst aus der veränderten Beschaffenheit des Gegenstandes ergebender Modificationen bedurfte, um sie auf die analogen, der Theorie der complexen Zahlen angehörigen Fragen anwendbar zu machen.

Der bei weitem grössere Theil der neuen Untersuchungen, deren Zweck ich im Vorhergehenden bezeichnet habe, bezieht sich auf die Lehre von den quadratischen Formen und wird nächstens an einem anderen Orte erscheinen.\DMark{*)}\PrintNote{L0531-1}{511}{\DMark{*)}\, S. 533 dieser Ausgabe von G. Lejeune Dirichlet’s Werken. \quad K.} In der gegenwärtigen Abhandlung beschäftige ich mich ausschliesslich mit dem Beweise des Satzes, dass der Ausdruck $kt+l$, in welchem $t$ eine unbestimmte complexe ganze Zahl und $k$, $l$ gegebene solche Zahlen ohne gemeinschaftlichen Factor bezeichnen, immer unendlich viele Primzahlen enthält. Dieser Beweis%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{532}{XXXI}{512}\DHead{512}{\footnotesize ÜBER DIE THEORIE DER COMPLEXEN ZAHLEN.}}%
\Folio{L0532}{Volume I\enspace / \enspace XXXI}{contents-b}{\PrintNumber{L0532}{512}}%
setzt, wie der früher gegebene des analogen Satzes für reelle Zahlen, ausser den Fundamentaltheoremen über die complexen Zahlen gewisse Eigenschaften der quadratischen Formen voraus, weshalb ich mich, um unnütze Wiederholungen zu vermeiden, auf die eben erwähnten Untersuchungen berufen werde\DMark{*)}\PrintNote{L0532-1}{512}{\DMark{*)}\, Diese Untersuchungen sind, seit gegenwärtige Abhandlung der Akademie vorgelegt worden ist, unter dem Titel „\textit{Recherches sur les formes quadratiques à coefficients et à indéterminées complexes}“ im \textsc{Crelle}schen Journal Band XXIV bekannt gemacht worden.\DMark{\textsuperscript{1})} Ausser dem im Titel angegebenen Gegenstande enthält die eben angeführte Abhandlung eine kurze Darstellung der Elemente der Theorie der complexen Zahlen, wobei ich mich jedoch auf die Sätze beschränkt habe, die zum Verständniss jener Abhandlung erforderlich waren. Eine vollständigere Darstellung dieser Elemente findet man in der zweiten Abhandlung über die biquadratischen Reste von \textsc{Gauss}, in welcher dieser grosse Geometer den Begriff der complexen Zahl zuerst in die Wissenschaft eingeführt hat, und auf welche ich den Leser verweise.}\PrintNote{L0532-2}{512}{\DMark{\textsuperscript{1})}\, S. 533 dieser Ausgabe von G. Lejeune Dirichlet’s Werken. \quad K.}.

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 1.
\end{center}

Obgleich, wie schon bemerkt worden, die Elementareigenschaften der complexen Zahlen als bekannt vorausgesetzt werden, so wird es doch zweckmässig sein, einige dieser Eigenschaften, welche für das Folgende von besonderer Wichtigkeit sind, hier ganz kurz anzugeben.

Wir setzen, wie gewöhnlich, $\sqrt{-1}=i$ und nennen complexe ganze Zahl jeden Ausdruck $f+gi$, in welchem $f$ und $g$ reelle ganze Zahlen bedeuten. Die der complexen Zahl $f+gi$ entsprechende positive Zahl $f^2+g^2$ wird ihre Norm genannt und mit $N(f+gi)$ bezeichnet werden. Vier complexe Zahlen:
\[f+gi,\quad -g+fi,\quad -f-gi,\quad g-fi,\]
welche so von einander abhängen, dass irgend drei derselben aus der vierten entstehen, wenn man diese mit $-1$, $\pm i$ multiplicirt, sollen \textit{zusammengehörig} heissen.

In Bezug auf einen gegebenen complexen Modul $m$ lässt sich immer eine Zahlenreihe bilden, welche die doppelte Eigenschaft besitzt, dass sich unter ihren Gliedern eines und nur eines befindet, welches mit einer beliebigen Zahl nach dem Modul $m$ congruent ist.

Die Anzahl der Glieder eines solchen Systems incongruenter Zahlen ist $N(m)$. Auch lässt sich allgemein bestimmen, wie viel Glieder es in einem solchen Systeme giebt, die mit $m$ keinen gemeinschaftlichen Factor haben.

Setzt man nämlich:
\begin{equation*}\tag*{(1)}
m=i^\mu a^\alpha b^\beta c^\gamma\Ddots{3},
\end{equation*}
wo $a$, $b$, $c$, \Ddots{3} Primzahlen bedeuten, von denen keine der anderen gleich ist%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{533}{XXXI}{513}\DHead{513}{\footnotesize ÜBER DIE THEORIE DER COMPLEXEN ZAHLEN.}\DSig{G. Lejeune Dirichlet’s Werke.}{65}}%
\Folio{L0533}{Volume I\enspace / \enspace XXXI}{contents-b}{\PrintNumber{L0533}{513}}%
noch mit ihr zusammengehört, und setzt ferner:
\[N(a)=A,\quad N(b)=B,\quad N(c)=C,\quad \Ddots{3},\]
so wird die verlangte Anzahl $\psi(m)$ durch die Gleichung:
\[\psi(m)=(A-1)A^{\alpha-1}\pdot(B-1)B^{\beta-1}\pdot(C-1)C^{\gamma-1}\Ddots{3}\]
gegeben.

Sind:
\begin{equation*}\tag*{(2)}
\mu,\quad \mu',\quad \mu'',\quad \Ddots{3}
\end{equation*}
die Glieder, deren Anzahl so eben bestimmt wurde, und bezeichnet $l$ eine Zahl, die mit $m$ keinen gemeinschaftlichen Factor hat, so beweist man leicht, dass die Zahlen:
\[l\mu,\quad l\mu',\quad l\mu'',\quad \Ddots{3},\]
wenn man von ihrer Ordnung absieht, mit den Zahlen (2) nach dem Modul $m$ congruent sind, und hieraus erschliesst man, wie in dem bekannten Beweise des \textsc{Fermat}’schen Satzes für reelle Zahlen, die Congruenz:
\begin{equation*}\tag*{(3)}
l^{\psi(m)}\equiv1\Dmod{m}.
\end{equation*}

Wie man in der gewöhnlichen Zahlentheorie die positiven Zahlen als die ursprünglichen und die negativen als durch Multiplication mit dem Factor $-1$ aus diesen entstanden zu betrachten pflegt, so gewährt es für manche auf complexe Zahlen bezügliche Betrachtungen eine wesentliche Erleichterung, wenn man unter je vier zusammengehörigen Zahlen eine nach einem festen Princip gewählte als die ursprüngliche oder \textls{primäre} und die übrigen als die Producte dieser in $-1$, $\pm i$ ansieht. Das Bedürfniss einer solchen Unterscheidung ist besonders bei der Betrachtung ungerader Zahlen fühlbar, und man hat bei der zu treffenden Wahl darauf zu sehen, dass, wie das Product von positiven Factoren selbst wieder positiv ist, so auch hier aus der Multiplication primärer Factoren wieder eine primäre Zahl hervorgehe. Wie leicht zu sehen, findet sich in jeder Gruppe zusammengehöriger ungerader Zahlen immer eine und nur eine Zahl $f+gi$, für welche $f$ und $g$ resp. die Form $4\mu+1$ und $2\mu$ haben, so wie auch nur eine, für welche $f-1$ und $g$ entweder beide in der Form $4\mu$ oder beide in der Form $4\mu+2$ enthalten sind, und man überzeugt sich ohne Schwierigkeit, dass der eben ausgesprochenen Bedingung Genüge geschieht, welche dieser Zahlen man auch allgemein, d. h. für alle Gruppen zusammengehöriger Zahlen, als die primäre betrachte. In der oben citirten Abhandlung haben wir die erste Definition gewählt; doch bleibt alles dort Gesagte wörtlich%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{534}{XXXI}{514}\DHead{514}{\footnotesize ÜBER DIE THEORIE DER COMPLEXEN ZAHLEN.}}%
\Folio{L0534}{Volume I\enspace / \enspace XXXI}{contents-b}{\PrintNumber{L0534}{514}}%
richtig, wenn die zweite Definition zu Grunde gelegt wird. Diese letztere ist für unseren gegenwärtigen Zweck vorzuziehen; wir werden deshalb in dieser Abhandlung diejenigen ungeraden Zahlen $f+gi$ als primär betrachten, für welche $f-1$ und $g$ gleichzeitig die Form $4\mu$ oder gleichzeitig die Form $4\mu+2$ haben, und bemerken nur noch zur leichteren Anwendung dieser Definition, dass dieselbe offenbar darauf hinauskommt, in jeder Gruppe zusammengehöriger ungerader Zahlen diejenige als primär zu bezeichnen, welche nach dem Modul $2+2i$ der positiven Einheit congruent ist.

Unter dieser Voraussetzung hat man für jede ungerade primäre Zahl $m$:
\begin{equation*}\tag*{(4)}
m=a^\alpha b^\beta c^\gamma\Ddots{3},
\end{equation*}
wo $a$, $b$, $c$, \Ddots{3} von einander verschiedene primäre Primzahlen bedeuten, welche so wie ihre Exponenten durch $m$ vollständig bestimmt sind.

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 2.
\end{center}

Ehe wir an die Behandlung der Frage gehen können, welche den eigentlichen Gegenstand dieser Abhandlung bildet, sind einige Eigenschaften der Potenzreste für complexe Moduln abzuleiten.

Sind $k$ und $l$ zwei complexe Zahlen ohne gemeinschaftlichen Factor, und ist $e$ der kleinste von Null verschiedene Exponent, für den $l^e\equiv1\Dmod{k}$ ist, so sagt man, $l$ gehöre für den Modul $k$ zum Exponenten $e$. Es ist leicht sich zu überzeugen, dass alsdann:
\[1,\quad l,\quad l^2,\quad \Ddots{3},\quad l^{e-1}\]
nach dem Modul $k$ incongruent sind, so wie auch dass, wenn man die Reihe weiter fortsetzt, dieselben Reste periodisch wiederkehren, so dass also nur diejenigen Potenzen, deren Exponenten Vielfache von $e$ sind, der Einheit congruent werden. Da:
\[l^{\psi(k)}\equiv1\Dmod{k}\]
ist, so wird also $e$ immer ein Theiler von $\psi(k)$ sein. In dem speciellen Falle, wo $e=\psi(k)$ ist, bilden die Potenzen:
\[1,\quad l,\quad l^2,\quad \Ddots{3},\quad l^{\psi(k)-1}\]
ein System, wie wir es im vorigen Paragraphen betrachtet haben, d. h. welches ein Glied, aber auch nur eines enthält, welches mit einer beliebigen Zahl, die mit $k$ keinen gemeinschaftlichen Factor hat, nach dem Modul $k$ congruent%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{535}{XXXI}{515}\DHead{515}{\footnotesize ÜBER DIE THEORIE DER COMPLEXEN ZAHLEN.}\DSig{}{65\textsuperscript{*}}}%
\Folio{L0535}{Volume I\enspace / \enspace XXXI}{contents-b}{\PrintNumber{L0535}{515}}%
ist, und $l$ heisst dann eine primitive Wurzel von $k$. Kennt man den Exponenten $e$, zu welchem $l$ gehört, so kann man leicht denjenigen bestimmen, zu dem irgend eine Potenz $l^s$ von $l$ gehört. Man sieht ohne Schwierigkeit, dass dieser Exponent gleich $\frac{e}{\delta}$ ist, wenn $\delta$ den grössten gemeinschaftlichen (positiven) Theiler von $s$ und $e$ bezeichnet.

I. Wir betrachten zuerst den Fall, wo der Modul eine Potenz $(a+bi)^f$ einer ungeraden zweigliedrigen Primzahl $a+bi$ ist, so dass also:
\[N(a+bi)=a^2+b^2=p\]
eine reelle Primzahl $4\mu+1$ ist. Für diesen Fall ist es leicht, die Existenz einer primitiven Wurzel zu zeigen. Ist die reelle Zahl $\mathfrak{a}$ eine primitive Wurzel für den Modul $p^f$, so wird sie es auch in Bezug auf den Modul $(a+bi)^f$ sein. Da nämlich nach der ausgesprochenen Voraussetzung:
\[1,\quad \mathfrak{a},\quad \mathfrak{a}^2,\quad \Ddots{3},\quad \mathfrak{a}^{(p-1)p^{f-1}-1}\]
nach dem Modul $p^f$ incongruent sind, so haben sie dieselbe Eigenschaft für den Modul $(a+bi)^f$, und andererseits ist:
\[\psi((a+bi)^f)=(p-1)p^{f-1}.\]
Hat man eine solche primitive Wurzel $\mathfrak{a}$ gewählt, so soll der Exponent:
\[\alpha_n<(p-1)p^{f-1},\]
für welchen:
\[\mathfrak{a}^{\alpha_n}\equiv n\Dmod{(a+bi)^f}\]
ist, der Index der beliebigen nicht durch $a+bi$ theilbaren Zahl $n$ heissen. Es folgt unmittelbar aus dieser Definition, dass man den Index eines Productes erhält, wenn man von der Summe der Indices der Factoren das grösste darin enthaltene Vielfache von $(p-1)p^{f-1}$ abzieht.

Die Zahl $\mathfrak{a}$ ist immer quadratischer Nichtrest von $a+bi$, da sonst jedes $n$ quadratischer Rest von $a+bi$ sein müsste. Hieraus folgt sogleich, dass $\alpha_n$ gerade oder ungerade sein wird, je nachdem $n$ quadratischer Rest oder Nichtrest von $a+bi$ ist. Man hat daher, wenn man sich des in der oben citirten Abhandlung eingeführten Zeichens bedient:
\begin{equation*}
\Dsqleg{n}{a+bi}=(-1)^{\alpha_n}.\tag*{(5)}
\end{equation*}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{536}{XXXI}{516}\DHead{516}{\footnotesize ÜBER DIE THEORIE DER COMPLEXEN ZAHLEN.}}%
\Folio{L0536}{Volume I\enspace / \enspace XXXI}{contents-b}{\PrintNumber{L0536}{516}}%
II. Der jetzt zu behandelnde Fall ist der eines Moduls von der Form $r^g$, wo $r$ eine eingliedrige Primzahl bezeichnet. Da wir $r$ reell und positiv voraussetzen können, so ist $r$ eine Primzahl $4\mu+3$.

Zu dieser Untersuchung ist die Congruenz:
\[(b+zr)^{er^{g-2}}\equiv b^{er^{g-2}}+ezb^{er^{g-2}-1}r^{g-1}\Dmod{r^g}\]
erforderlich, welche schon in den \textit{Disq. arith.} (art.~86) benutzt worden ist. Es ist zwar dort angenommen worden, dass $b$ und $z$ reell sind, aber derselbe Beweis ist auch auf den Fall anwendbar, wo $b$ und $z$ complexe Zahlen sind. Die im Exponenten vorkommenden Zahlen $e$ und $g\mathrel{\overset{=}{>}}2$ sind, wie sich von selbst versteht, positiv.

Für den Modul $r^g$ existirt keine primitive Wurzel, ausser wenn $g=1$ ist; denn es ist mit Hülfe der obigen Congruenz leicht einzusehen, dass der höchste Exponent, zu welchem eine Zahl für diesen Modul gehören kann, $(r^2-1)r^{g-1}$ ist, während:
\[\psi(r^g)=(r^2-1)r^{2g-2}\]
ist. Dass es aber zum Exponenten $(r^2-1)r^{g-1}$ gehörende Zahlen giebt, kann man, wie folgt, zeigen. Da die aufgestellte Behauptung für $g=1$ schon erwiesen ist (\textit{Theor. res. biq. auct.} C.~F. \textsc{Gauss} art.~53), so sei $b$ eine für den Modul $r$ zum Exponenten $r^2-1$ gehörige Zahl, d.~h. eine primitive Wurzel von $r$. Unter dieser Voraussetzung wird:
\[(b+zr)^e-1\]
nur dann durch $r$ theilbar sein, wenn $e$ ein Vielfaches von $r^2-1$ ist. Es folgt hieraus, dass der Exponent, zu dem $b+zr$ für den Modul $r^g$ gehört, durch $r^2-1$ theilbar sein muss. Da aber andererseits auch:
\[(b+zr)^{(r^2-1)r^{g-1}}\equiv1\Dmod{r^g}\]
ist, wie aus obiger Congruenz sogleich folgt, wenn man:
\[(b+zr)^{r^2-1}=1+ur\]
setzt, so sieht man, dass der erwähnte Exponent ein Theiler von $(r^2-1)r^{g-1}$ sein muss. Man wird daher eine zum Exponenten $(r^2-1)r^{g-1}$ gehörige Zahl $b+zr$ finden können, wenn sich $z$ so wählen lässt, dass nicht:
\[(b+zr)^{(r^2-1)r^{g-2}}\equiv1\Dmod{r^g}\]
ist. Es ist aber nach obigem Lemma:
\[-1+(b+zr)^{(r^2-1)r^{g-2}}\equiv-1+b^{(r^2-1)r^{g-2}}+(r^2-1)zb^{(r^2-1)r^{g-2}-1}r^{g-1}\Dmod{r^g}.\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{537}{XXXI}{517}\DHead{517}{\footnotesize ÜBER DIE THEORIE DER COMPLEXEN ZAHLEN.}}%
\Folio{L0537}{Volume I\enspace / \enspace XXXI}{contents-b}{\PrintNumber{L0537}{517}}%
\noindent Berücksichtigt man nun, dass:
\[-1+b^{(r^2-1)r^{g-2}}=Br^{g-1}\]
ist, wo $B$ eine ganze Zahl bedeutet, und setzt zur Abkürzung:
\[(r^2-1)b^{(r^2-1)r^{g-2}-1}=C,\]
so ist klar, dass die geforderte Bedingung erfüllt sein wird, sobald man $z$ so wählt, dass die Congruenz $Cz+B\equiv0\Dmod{r}$ nicht stattfindet; und dies kann immer geschehen, da $C$ kein Vielfaches von $r$ ist.

Es liesse sich das eben erhaltene Resultat leicht vervollständigen und allgemein bestimmen, wie viel verschiedene, d.~h. incongruente Zahlen zum Exponenten $(r^2-1)r^{g-1}$ oder überhaupt zu irgend einem Divisor desselben gehören. Ist $er^\nu$ ein solcher, wo $e$ in $r^2-1$ aufgeht, und $\nu\mathrel{\overset{=}{<}}g-1$, so wird die fragliche Anzahl durch den Ausdruck $\varphi(e)\psi(r^\nu)$ gegeben, worin $\varphi(e)$ die Anzahl der Zahlen bezeichnet, welche in der Reihe $0,\ 1,\ 2,\ \Ddots{3},\ e-1$ keinen gemeinschaftlichen Factor mit $e$ haben. Da aber die Kenntniss dieser Anzahl zu unserem Zwecke nicht erforderlich ist, so wollen wir uns bei deren Bestimmung nicht aufhalten. Das Einzige, was für das Folgende nöthig ist, betrifft die Form der zum Exponenten $r^{g-1}$ gehörigen Zahlen, welche sehr leicht auszumitteln ist. Wenn $\mathfrak{c}$ zu dem genannten Exponenten gehört, so dass also $\mathfrak{c}^{r^{g-1}}-1$ durch $r^g$ und folglich auch durch $r$ theilbar ist, so wird $r^{g-1}$ ein Vielfaches von dem Exponenten sein, zu dem $\mathfrak{c}$ für den Modul $r$ gehört. Da der letztere Exponent aber auch andererseits ein Theiler von $r^2-1$ sein muss, so hat derselbe den Werth 1, d.~h. $\mathfrak{c}$ ist von der Form $1+zr$, und es bleibt nur noch zu untersuchen, welcher Bedingung $z$ unterworfen sein muss, damit $1+zr$ für den Modul $r^g$ wirklich zum Exponenten $r^{g-1}$ gehöre. Zu diesem Zwecke bemerke man, dass, da nach dem obigen Lemma:
\[(1+zr)^{r^{g-1}}-1\]
offenbar durch $r^g$ theilbar ist, der Exponent, zu dem $1+zr$ gehört, in $r^{g-1}$ aufgehen und also kein anderer als $r^{g-1}$ selbst sein wird, wenn $z$ so beschaffen ist, dass die Congruenz:
\[(1+zr)^{r^{g-2}}\equiv1\Dmod{r^g}\]
nicht stattfindet. Giebt man dieser mit Hülfe des Lemmas die Form:
\[zr^{g-1}\equiv0\Dmod{r^g},\]
so sieht man, dass die nöthige und ausreichende Bedingung, damit $\mathfrak{c}$ zum%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{538}{XXXI}{518}\DHead{518}{\footnotesize ÜBER DIE THEORIE DER COMPLEXEN ZAHLEN.}}%
\Folio{L0538}{Volume I\enspace / \enspace XXXI}{contents-b}{\PrintNumber{L0538}{518}}%
Exponenten $r^{g-1}$ gehöre, darin besteht, dass $\mathfrak{c}$ in dem Ausdruck $1+zr$ enthalten und $z$ kein Vielfaches von $r$ sei.

Dies vorausgesetzt, wird es uns leicht sein nachzuweisen, dass, wenn $\mathfrak{b}$ eine gegebene zum Exponenten $(r^2-1)r^{g-1}$ gehörige Zahl ist, immer eine zweite zum Exponenten $r^{g-1}$ gehörige Zahl $\mathfrak{c}=1+zr$ von solcher Beschaffenheit gefunden werden kann, dass die Congruenz:
\[\mathfrak{b}^\beta\equiv\mathfrak{c}^\gamma\Dmod{r^g},\]
worin $\beta$ und $\gamma$ resp. in den Reihen:
\[0,\quad 1,\quad 2,\quad \Ddots{3},\quad (r^2-1)r^{g-1}-1;\quad 0,\quad 1,\quad \Ddots{3},\quad r^{g-1}-1\]
enthaltene Zahlen bedeuten, nicht anders bestehen kann, als wenn man gleichzeitig $\beta=0$, $\gamma=0$ hat. Wir bemerken zunächst, dass, da offenbar von den beiden Gleichungen $\beta=0$, $\gamma=0$ die eine die andere zur Folge hat, wir nur zu zeigen haben, dass $\mathfrak{c}$ so gewählt werden kann, dass die Congruenz nicht bestehen kann, wenn $\beta$ und $\gamma$ beide von Null verschieden sind. Es ist ferner leicht einzusehen, dass die Möglichkeit der Congruenz die Theilbarkeit von $\beta$ durch $r^2-1$ voraussetzt. Setzen wir daher:
\[\beta=(r^2-1)\beta',\quad \mathfrak{b}^{r^2-1}=1+kr,\]
wo $k$ eine gegebene, nicht durch $r$ theilbare Zahl bedeutet, so wird unsere Congruenz:
\[(1+kr)^{\beta'}\equiv(1+zr)^\gamma\Dmod{r^g},\]
und es ist nur noch übrig $z$ so einzurichten, dass dieselbe nicht bestehen kann, wenn $\beta'$ und $\gamma$ beide in der Reihe $1,\ 2,\ \Ddots{3},\ r^{g-1}-1$ gewählt werden. Da $1+kr$ und $1+zr$ zum Exponenten $r^{g-1}$ und folglich $(1+kr)^{\beta'}$ und $(1+zr)^\gamma$ zu den Exponenten $r^{g-1-\lambda}$ und $r^{g-1-\mu}$ gehören, wo $r^\lambda$ und $r^\mu$ die höchsten in $\beta'$ und $\gamma$ aufgehenden Potenzen von $r$ bedeuten, so erfordert unsere Congruenz, dass man $\lambda=\mu$ habe, und wird, wenn man $\beta'=r^\lambda\beta''$ und $\gamma=r^\lambda\gamma'$ setzt:
\[(1+kr)^{\beta''r^\lambda}\equiv(1+zr)^{\gamma'r^\lambda}\Dmod{r^g}.\]
Da $\lambda\mathrel{\overset{=}{<}}g-2$ ist, und diese letztere Congruenz, für $\lambda<g-2$ als richtig vorausgesetzt, auch noch für $\lambda=g-2$ bestehen wird, so haben wir bloss zu zeigen, dass für ein gehörig gewähltes $z$ die Congruenz:
\[(1+kr)^{\beta''r^{g-2}}\equiv(1+zr)^{\gamma'r^{g-2}}\Dmod{r^g}\]
nicht stattfinden kann. Nach dem obigen Lemma ist diese ganz%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{539}{XXXI}{519}\DHead{519}{\footnotesize ÜBER DIE THEORIE DER COMPLEXEN ZAHLEN.}}%
\Folio{L0539}{Volume I\enspace / \enspace XXXI}{contents-b}{\PrintNumber{L0539}{519}}%
gleichbedeutend mit:
\[(\gamma'z-\beta''k)r^{g-1}\equiv0\Dmod{r^g},\]
oder was dasselbe ist, mit:
\[\gamma'z\equiv\beta''k\Dmod{r}.\]
Jetzt bemerke man, dass, da die nicht durch $r$ theilbaren Zahlen $\gamma'$ und $\beta''$ reell sind, man immer eine reelle und offenbar nicht durch $r$ theilbare Zahl $\delta$ so bestimmen kann, dass $\beta''\equiv\gamma'\delta\Dmod{r}$ wird, wodurch die letzte Congruenz in:
\[z\equiv k\delta\Dmod{r}\]
übergeht. Da $\delta$ und also auch $k\delta$ nur $r-1$ nach dem Modul $r$ incongruente Werthe annehmen kann, während für $z$, welches nur die Bedingung zu erfüllen hat, nicht durch $r$ theilbar zu sein, $r^2-1$ verschiedene Werthe gewählt werden können, so sieht man, dass es $r^2-1-(r-1)=r(r-1)$ incongruente Werthe von $z$ von solcher Beschaffenheit giebt, dass die letzte Congruenz unmöglich wird, w.~z.~b.~w.

Das eben erhaltene Resultat, nach welchem für die auf die angegebene Weise bestimmten und zu den Exponenten $(r^2-1)r^{g-1}$ und $r^{g-1}$ gehörigen Basen $\mathfrak{b}$ und $\mathfrak{c}$ die Congruenz:
\[\mathfrak{b}^\beta\equiv\mathfrak{c}^\gamma\Dmod{r^g},\]
in welcher $\beta$ und $\gamma$ resp. Glieder der Reihen:
\[0,\quad 1,\quad 2,\quad \Ddots{3},\quad (r^2-1)r^{g-1}-1;\quad 0,\quad 1,\quad 2,\quad \Ddots{3},\quad r^{g-1}-1\]
bedeuten, nur für den Fall $\beta=\gamma=0$ bestehen kann, lässt sich auf eine etwas verschiedene Weise aussprechen, und man überzeugt sich ohne Schwierigkeit, dass nach demselben der Ausdruck:
\[\mathfrak{b}^\beta\mathfrak{c}^\gamma\]
für alle Verbindungen $\beta$, $\gamma$, deren Anzahl:
\[(r^2-1)r^{g-1}\pdot r^{g-1}=(r^2-1)r^{2g-2}=\psi(r^g)\]
ist, lauter nach dem Modul $r^g$ incongruente Zahlen darstellt, d.~h. jeder nicht durch $r$ theilbaren Zahl $n$ einmal und nur einmal congruent wird.

Die Werthe $\beta$, $\gamma$, für welche dies geschieht, sollen die Indices von $n$ heissen und mit $\beta_n$, $\gamma_n$ bezeichnet werden. Offenbar haben congruente Zahlen dieselben Indices, und man sieht leicht, wie die Indices eines Productes aus denen der Factoren abzuleiten sind.%
\par\endgroup%
\begingroup%
\providecommand{\Deqgtr}{\mathrel{\vcenter{\offinterlineskip\halign{\hfil$##$\hfil\cr=\cr\noalign{\kern-.5ex}>\cr}}}}%
\PrintInfo{\DPage{540}{XXXI}{520}\DHead{520}{\footnotesize ÜBER DIE THEORIE DER COMPLEXEN ZAHLEN.}}%
\Folio{L0540}{Volume I\enspace / \enspace XXXI}{contents-b}{\PrintNumber{L0540}{520}}%
Da $\mathfrak{c}\equiv1\Dmod{r}$ ist, so folgt aus:
\[
\mathfrak{b}^{\beta_n}\mathfrak{c}^{\gamma_n}\equiv n\Dmod{r^g}
\]
\noindent sogleich:
\[
\mathfrak{b}^{\beta_n}\equiv n\Dmod{r},
\]
\noindent und dann, da $\mathfrak{b}$ offenbar quadratischer Nichtrest von $r$ ist, dass $\beta_n$ gerade oder ungerade sein wird, je nachdem $n$ quadratischer Rest oder Nichtrest von $r$ ist, oder mit Anwendung des schon oben gebrauchten Zeichens:
\begin{equation*}\tag*{(6)}
\Dsqleg{n}{r}=(-1)^{\beta_n}.
\end{equation*}

III. Es bleibt uns noch der Fall zu untersuchen, wo der Modul eine Potenz von $1+i$ ist.

Es seien $\varkappa$ und $e$ zwei positive Zahlen, von denen die letztere als ungerade vorausgesetzt wird, und ausserdem sei $t$ eine beliebige complexe ungerade Zahl. Da:
\[
(1+t(1+i)^\varkappa)^e=1+et(1+i)^\varkappa+\Dcdots{3}
\]
\noindent ist und offenbar alle Glieder auf der rechten Seite, vom dritten an, durch $(1+i)^{\varkappa+1}$ theilbar sind, so folgt, dass $(1+t(1+i)^\varkappa)^e$ die Form $1+t'(1+i)^\varkappa$ haben wird, wo $t'$ wieder ungerade ist. Ferner ist, wenn man $\varkappa\Deqgtr3$ annimmt:
\[
(1+t(1+i)^\varkappa)^2=1+t'(1+i)^{\varkappa+2},
\]
\noindent wo $t'$ ebenfalls ungerade ist. Wenn man diese beiden Resultate mit einander verbindet, so findet man ohne Schwierigkeit, dass --- immer unter der Voraussetzung $\varkappa\Deqgtr3$ --- die Gleichung:
\[
(1+t(1+i)^\varkappa)^\vartheta=1+t'(1+i)^{\varkappa+2\varrho}
\]
\noindent besteht, in welcher $t'$ wie $t$ ungerade ist und $\varrho$ den Exponenten der höchsten in $\vartheta$ aufgehenden Potenz von $2$ bezeichnet.

Zu unserem Zwecke reicht es hin, wenn der Exponent der als Modul zu betrachtenden Potenz von $1+i$ ungerade und $\Deqgtr7$ ist. Es sei daher der Modul:
\[
(1+i)^{3+2h},
\]
\noindent so dass $h\Deqgtr2$ ist. Setzt man in dem vorher erhaltenen Resultate $\varkappa=3$ oder $\varkappa=4$, so sieht man sogleich, dass $1+t(1+i)^\varkappa$ für den Modul $(1+i)^{3+2h}$ zum Exponenten $2^h$ gehört. Dies vorausgesetzt, ist es leicht sich zu überzeugen, dass die beiden zum Exponenten $2^h$ gehörigen Zahlen $1+t(1+i)^3$ und $1+u(1+i)^4$, in denen $t$ und $u$ ungerade sind, immer die Eigenschaft besitzen, dass die%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{541}{XXXI}{521}\DHead{521}{\footnotesize ÜBER DIE THEORIE DER COMPLEXEN ZAHLEN.}\DSig{G. Lejeune Dirichlet’s Werke.}{66}}%
\Folio{L0541}{Volume I\enspace / \enspace XXXI}{contents-b}{\PrintNumber{L0541}{521}}%
Congruenz:
\[
(1+t(1+i)^3)^\delta\equiv(1+u(1+i)^4)^\varepsilon\Dmod{(1+i)^{3+2h}},
\]
\noindent wenn man darin unter $\delta$ und $\varepsilon$ aus der Reihe $0$, $1$, $2$, $\Ddots{3}$, $2^h-1$ zu nehmende Zahlen versteht, nur für den Fall bestehen kann, wo:
\[
\delta=\varepsilon=0
\]
\noindent ist. In der That, da offenbar jede der Voraussetzungen $\delta=0$, $\varepsilon=0$ die andere zur Folge hat, so haben wir nur noch nachzuweisen, dass unsere Congruenz unmöglich wird, wenn $\delta$ und $\varepsilon$ beide von der Null verschieden sind.

Bezeichnet man mit $2^\varrho$ und $2^\sigma$ die höchsten in $\delta$ und $\varepsilon$ resp. aufgehenden Potenzen von $2$, wo $\varrho<h$, $\sigma<h$, so werden die beiden Seiten resp. in den beiden Formen:
\[
1+t'(1+i)^{3+2\varrho},\quad 1+u'(1+i)^{4+2\sigma}
\]
\noindent enthalten sein, worin $t'$ und $u'$ ungerade Zahlen bezeichnen. Setzt man diese Werthe ein, so kommt:
\[
t'(1+i)^{3+2\varrho}\equiv u'(1+i)^{4+2\sigma}\Dmod{(1+i)^{3+2h}},
\]
\noindent welche Congruenz offenbar unmöglich ist, da die Exponenten $3+2\varrho$ und $4+2\sigma$ ungleich und beide kleiner als $3+2h$ sind.

Setzt man speciell $t=1$, $u=-1$, so kann also die Congruenz:
\[
(-1+2i)^\delta\equiv5^\varepsilon\Dmod{(1+i)^{3+2h}}
\]
\noindent nur unter der Voraussetzung stattfinden, dass man $\delta=\varepsilon=0$ habe, oder, was, wie man sich leicht überzeugt, auf dasselbe hinauskommt, der Ausdruck:
\[
(-1+2i)^\delta 5^\varepsilon
\]
\noindent stellt für alle Verbindungen $\delta$, $\varepsilon$, deren Anzahl offenbar $2^{2h}$ beträgt, lauter nach dem Modul $(1+i)^{3+2h}$ incongruente Zahlen dar. Alle diese Zahlen sind primär, d. h. congruent $1\Dmod{(1+i)^3}$, da $-1+2i$ und $5$ selbst diese Eigenschaft besitzen. Erwägt man nun, dass offenbar für jeden durch $(1+i)^3$ theilbaren Modul zwei congruente ungerade Zahlen immer gleichzeitig primär oder nicht primär sind, und dass folglich unser Ausdruck nur primären Zahlen congruent werden kann, und bemerkt man ferner, dass für den Modul $(1+i)^{3+2h}$, wie leicht zu sehen ist, nur $\frac14\psi((1+i)^{3+2h})=2^{2h}$ ungerade primäre Zahlen existiren, die unter einander incongruent sind, so sieht man, dass der obige Ausdruck%
\endgroup\ifhmode\space\fi%
\begingroup%
\providecommand{\Deqgtr}{\mathrel{\vcenter{\offinterlineskip\halign{\hfil$##$\hfil\cr=\cr\noalign{\kern-.5ex}>\cr}}}}%
\PrintInfo{\DPage{542}{XXXI}{522}\DHead{522}{\footnotesize ÜBER DIE THEORIE DER COMPLEXEN ZAHLEN.}}%
\Folio{L0542}{Volume I\enspace / \enspace XXXI}{contents-b}{\PrintNumber{L0542}{522}}%
jeder ungeraden primären Zahl $n$ einmal und nur einmal congruent wird. Die Exponenten $\delta_n$, $\varepsilon_n$, für welche dies geschieht, sollen wieder die Indices von $n$ heissen, und es leuchtet ein, dass man den ersten oder zweiten Index eines Productes findet, indem man von der Summe der ersten oder zweiten Indices der Factoren das grösste darin enthaltene Vielfache von $2^h$ abzieht.

Die Indices $\delta_n$, $\varepsilon_n$ besitzen wieder Eigenschaften, welche den am Schlusse der beiden vorhergehenden Nummern bemerkten analog sind und sich wie diese auf die Theorie der quadratischen Reste beziehen. Setzt man:
\[
(-1+2i)^{\delta_n}5^{\varepsilon_n}=\lambda'+\nu'i,
\]
\noindent wo $\lambda'$ und $\nu'$ resp. ungerade und gerade sind, so hat man nach dem in der angeführten Abhandlung (\S.~8, Gleichung ($e$) und ($f$)) Bewiesenen\DMark{\textsuperscript{1})}\PrintNote{L0542-1}{522}{\DMark{\textsuperscript{1})}\, S. 559 dieser Ausgabe von G. Lejeune Dirichlet’s Werken.\quad K.}:
\begin{align*}
(-1)^{\frac{\lambda'^2+\nu'^2-1}{4}}&=\Dsqleg{i}{\lambda'+\nu'i}=\Dsqleg{i}{-1+2i}^{\delta_n}\Dsqleg{i}{5}^{\varepsilon_n},\\
(-1)^{\frac{(\lambda'+\nu')^2-1}{8}}&=\Dsqleg{1+i}{\lambda'+\nu'i}=\Dsqleg{1+i}{-1+2i}^{\delta_n}\Dsqleg{1+i}{5}^{\varepsilon_n},
\end{align*}
\noindent und folglich, da:
\[
\Dsqleg{i}{-1+2i}=-1,\quad\Dsqleg{i}{5}=1,\quad\Dsqleg{1+i}{-1+2i}=1,\quad\Dsqleg{1+i}{5}=-1
\]
\noindent ist:
\[
(-1)^{\frac{\lambda'^2+\nu'^2-1}{4}}=(-1)^{\delta_n},\quad(-1)^{\frac{(\lambda'+\nu')^2-1}{8}}=(-1)^{\varepsilon_n}.
\]
\noindent Wird nun $n=\lambda+\nu i$ gesetzt, und bemerkt man, dass wegen:
\[
\lambda+\nu i\equiv\lambda'+\nu'i\Dmod{8},
\]
\noindent welche letztere Congruenz daraus folgt, dass $8$ ein Factor von $(1+i)^{3+2h}$ ist, $\lambda$ und $\nu$ resp. von $\lambda'$ und $\nu'$ um Vielfache von $8$ verschieden sind, so sieht man sogleich, dass in den zuletzt erhaltenen Gleichungen $\lambda'$, $\nu'$ mit $\lambda$, $\nu$ vertauscht werden können, und man erhält:
\begin{equation*}\tag*{(7)}
n=\lambda+\nu i,\quad(-1)^{\frac{\lambda^2+\nu^2-1}{4}}=(-1)^{\delta_n},\quad(-1)^{\frac{(\lambda+\nu)^2-1}{8}}=(-1)^{\varepsilon_n}.
\end{equation*}

IV. Wir sind jetzt im Stande, eine beliebige Zahl $k$ als Modul zu betrachten; um jedoch jede unnütze Weitläufigkeit zu vermeiden, beschränken wir uns auf den Fall, wo $k$ gerade ist, die höchste darin aufgehende Potenz von $1+i$ einen Exponenten der Form $3+2h$ hat und $h\Deqgtr2$ ist. Die Zahl $k$ sei,%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{543}{XXXI}{523}\DHead{523}{\footnotesize ÜBER DIE THEORIE DER COMPLEXEN ZAHLEN.}\DSig{}{66\textsuperscript{*}}}%
\Folio{L0543}{Volume I\enspace / \enspace XXXI}{contents-b}{\PrintNumber{L0543}{523}}%
abgesehen von dem Factor $i^\mu$, das Product der Primzahlpotenzen:
\begin{equation*}\tag*{(8)}
(a+bi)^f,\quad(a'+b'i)^{f'},\quad\Ddots{3};\qquad r^g,\quad r'^{g'},\quad\Ddots{3};\qquad(1+i)^{3+2h}.
\end{equation*}
\noindent Die ungeraden und zweigliedrigen Primzahlen $a+bi$, $a'+b'i$, $\Ddots{3}$, welche zu grösserer Einfachheit primär vorausgesetzt werden, sind ungleich, und $r$, $r'$, $\Ddots{3}$ sind eingliedrige, positive, ebenfalls von einander verschiedene Primzahlen.

Wählt man nun für jeden der Moduln (8) nach den Vorschriften der drei vorhergehenden Nummern eine oder zwei Basen:
\begin{equation*}\tag*{(9)}
\mathfrak{a},\quad\mathfrak{a}',\quad\Ddots{3};\qquad\mathfrak{b},\quad\mathfrak{c},\quad\mathfrak{b}',\quad\mathfrak{c}',\quad\Ddots{3};\qquad-1+2i,\quad5,
\end{equation*}
\noindent so erhält man für jedes $n$, welches relative Primzahl zu $k$ und zugleich primär ist, eine Reihe von Indices:
\begin{equation*}\tag*{(10)}
\alpha_n,\quad\alpha'_n,\quad\Ddots{3};\qquad\beta_n,\quad\gamma_n,\quad\beta'_n,\quad\gamma'_n,\quad\Ddots{3};\qquad\delta_n,\quad\varepsilon_n,
\end{equation*}
\noindent welche \textit{das System der Indices von $n$} heissen soll und völlig bestimmt ist, wenn die Basen ein für allemal gewählt sind. Dass congruente Zahlen $n$ und $n'$ dasselbe System der Indices haben, ist klar, und dass auch der umgekehrte Satz stattfindet, geht daraus hervor, dass bei vorausgesetzter Identität der Systeme für zwei Zahlen $n$ und $n'$, die Congruenz $n\equiv n'$ für jeden der Moduln (8) und folglich auch für den Modul $k$ besteht. Berücksichtigt man die Anzahl der Werthe, die den einzelnen Indices (10) zukommen können, so sieht man sogleich, dass die Anzahl der verschiedenen Systeme (10) durch das Product:
\[
(p-1)p^{f-1}\pdot(p'-1)p'^{f'-1}\Ddots{3}\times(r^2-1)r^{2g-2}\pdot(r'^2-1)r'^{2g'-2}\Ddots{3}\times2^{2h},
\]
\noindent d. h. durch $\frac14\psi(k)$ ausgedrückt wird, wie dies auch in der That der Fall sein muss, da $\frac14\psi(k)$ offenbar mit der Anzahl aller nach dem Modul $k$ incongruenten Zahlen, welche mit diesem keinen gemeinschaftlichen Factor haben und überdies primär sind, zusammenfällt.

Da wir in den folgenden Paragraphen häufig eine Reihe von Zahlen von der eben angegebenen Beschaffenheit zu betrachten haben werden, d. h. eine Reihe, die ein und nur ein Glied enthält, welches jeder primären, zu $k$ relativen Primzahl nach dem Modul $k$ congruent ist, so wollen wir übereinkommen, mit:
\begin{equation*}\tag*{(11)}
l
\end{equation*}
\noindent das allgemeine Glied einer solchen aus $\frac14\psi(k)$ Gliedern bestehenden Zahlenreihe zu bezeichnen.%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\providecommand{\Deqgtr}{\mathrel{\vcenter{\offinterlineskip\halign{\hfil$##$\hfil\cr=\cr\noalign{\kern-.5ex}>\cr}}}}%
\PrintInfo{\DPage{544}{XXXI}{524}\DHead{524}{\footnotesize ÜBER DIE THEORIE DER COMPLEXEN ZAHLEN.}}%
\Folio{L0544}{Volume I\enspace / \enspace XXXI}{contents-b}{\PrintNumber{L0544}{524}}%
\par\Needspace{6\baselineskip}%
\begin{center}
\S.~3.
\end{center}

Indem wir zu dem in der Einleitung als Gegenstand dieser Abhandlung bezeichneten Satze übergehen, nach welchem:
\[
kt+l
\]
\noindent immer unendlich viel Primzahlen enthält, wenn die gegebenen Zahlen $k$ und $l$ keinen gemeinsamen Theiler haben, bemerken wir zunächst, dass man offenbar, ohne der Allgemeinheit zu schaden, $k$ als durch $1+i$ theilbar und den Exponenten der höchsten darin aufgehenden Potenz von $1+i$ als ungerade und $\Deqgtr7$ betrachten kann, so dass also $k$ von der in \S.~2, IV. vorausgesetzten Form sein wird. Erwägt man ferner, dass vier zusammengehörige Zahlen immer zugleich Primzahlen sind oder nicht sind, so leuchtet ein, dass man $l$ als eine primäre Zahl ansehen kann, und dass daher auch dieser Buchstabe in der ihm unter (11) gegebenen Bedeutung genommen werden kann.

Dies vorausgesetzt, bilde man unter Beibehaltung aller in \S.~2, IV. gebrauchten Bezeichnungen, den Basen (9) der Reihe nach entsprechend, die binomischen Gleichungen:
\begin{equation*}\tag*{(12)}
\left\{\begin{aligned}
&\varphi^{(p-1)p^{f-1}}=1,\quad\varphi'^{(p'-1)p'^{f'-1}}=1,\quad\Ddots{3},\\
&\psi^{(r^2-1)r^{g-1}}=1,\quad\chi^{r^{g-1}}=1;\quad\psi'^{(r'^2-1)r'^{g'-1}}=1,\quad\chi'^{r'^{g'-1}}=1;\quad\Ddots{3},\\
&\vartheta^{2^h}=1,\quad\eta^{2^h}=1,
\end{aligned}\right.
\end{equation*}
\noindent und setze ferner zur Abkürzung:
\[
\varOmega_n=\varphi^{\alpha_n}\varphi'^{\alpha'_n}\Ddots{3}\times\psi^{\beta_n}\chi^{\gamma_n}\psi'^{\beta'_n}\chi'^{\gamma'_n}\Ddots{3}\times\vartheta^{\delta_n}\eta^{\varepsilon_n}.
\]
\noindent Das so gebildete Product besitzt mehrere sehr leicht zu beweisende und für das Folgende wichtige Eigenschaften, welche vor allen Dingen zu betrachten sind.

Denkt man sich zunächst die in $\varOmega$ enthaltenen Wurzeln der Einheit als constant, so hat man offenbar:
\begin{equation*}\tag*{(13)}
\varOmega_{nn'}=\varOmega_n\varOmega_{n'},
\end{equation*}
\noindent und wenn $n'\equiv n\Dmod{k}$ angenommen wird:
\begin{equation*}\tag*{(13$'$)}
\varOmega_{n'}=\varOmega_n.
\end{equation*}
\noindent Ferner ist, immer unter der Voraussetzung, dass man die in $\varOmega$ enthaltenen Wurzeln der Einheit nicht ändert, und wenn das Zeichen $\Dsum$ sich auf alle unter%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{545}{XXXI}{525}\DHead{525}{\footnotesize ÜBER DIE THEORIE DER COMPLEXEN ZAHLEN.}}%
\Folio{L0545}{Volume I\enspace / \enspace XXXI}{contents-b}{\PrintNumber{L0545}{525}}%
(11) definirten Werthe von $l$ erstreckt:
\begin{equation*}\tag*{(14)}
\Dsum\varOmega_l=0,\qquad\text{oder}\qquad\Dsum\varOmega_l=\tfrac{1}{4}\psi(k),
\end{equation*}
je nachdem unter den Wurzeln $\varphi$, $\varphi'$, $\Ddots{3}$, $\psi$, $\chi$, $\psi'$, $\chi'$, $\Ddots{3}$, $\vartheta$, $\eta$ wenigstens \textls{eine} von der positiven Einheit verschiedene sich befindet oder alle dieser gleich sind. In der That lässt sich unsere Summe, da allen $l$ alle möglichen Systeme (10) entsprechen, leicht in Factoren zerlegen, von denen jeder nur eine der oben genannten Wurzeln enthält. Derjenige dieser Factoren, in welchem $\varphi$ vorkommt, ist offenbar:
\[
1+\varphi+\varphi^2+\Dcdots{3}+\varphi^{(p-1)p^{f-1}-1}
\]
und folglich gleich 0 oder gleich $(p-1)p^{f-1}$, je nachdem $\varphi$ von der positiven Einheit verschieden oder derselben gleich ist, und da Ähnliches von allen übrigen gilt, so ist die ausgesprochene Behauptung bewiesen.

Wenn wir uns jetzt, wie überall im Folgenden, des Zeichens $S$ bedienen, um eine Summation anzudeuten, welche sich über alle Combinationen der Wurzeln der Gleichungen (12) erstreckt, deren Anzahl offenbar gleich $\frac{1}{4}\psi(k)$ ist, so hat man endlich:
\begin{equation*}\tag*{(15)}
S\varOmega_n=\tfrac{1}{4}\psi(k),\qquad\text{oder}\qquad S\varOmega_n=0,
\end{equation*}
je nachdem $n\equiv1$ oder nicht $\equiv1\Dmod{k}$ ist.

Das erste Resultat folgt unmittelbar daraus, dass für $n\equiv1$ alle Indices (10) verschwinden. Um sich von der Richtigkeit des zweiten zu überzeugen, darf man nur bemerken, dass $S\varOmega_n$ in Factoren zerlegt werden kann, von denen jeder nur die Wurzeln einer der Gleichungen (12) enthält, und dass der auf die erste dieser Gleichungen sich beziehende nichts anderes ist als die Summe der $\alpha_n^{\text{ten}}$ Potenzen aller Wurzeln dieser Gleichung. Dieser Factor wird daher und wegen $\alpha_n<(p-1)p^{f-1}$ immer verschwinden, ausser wenn $\alpha_n=0$ ist. Aus diesem und den ähnlichen Resultaten, welche für die übrigen Factoren gelten, folgt die zweite der Gleichungen (15) sogleich, wenn man berücksichtigt, dass, wenn $n$ nicht $\equiv1\Dmod{k}$ ist, wenigstens einer der Indices (10) von Null verschieden sein wird.

Nach den bisher getroffenen Einleitungen können wir ohne Schwierigkeit die Gleichung:
\begin{equation*}\tag*{(16)}
\Dprod\frac{1}{1-\varOmega_q\dfrac{1}{(Nq)^s}}=\Dsum\varOmega_n\frac{1}{(Nn)^s}=L
\end{equation*}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{546}{XXXI}{526}\DHead{526}{\footnotesize ÜBER DIE THEORIE DER COMPLEXEN ZAHLEN.}}%
\Folio{L0546}{Volume I\enspace / \enspace XXXI}{contents-b}{\PrintNumber{L0546}{526}}%
\noindent beweisen. In dieser Gleichung bedeutet $s$ eine beliebige positive, die Einheit übertreffende Grösse, und was das Multiplicationszeichen $\Dprod$ und das Summationszeichen $\Dsum$ betrifft, so erstreckt sich ersteres über alle primären Primzahlen $q$, welche nicht in $k$ aufgehen, während letzteres auf alle primären Zahlen $n$ auszudehnen ist, die mit $k$ keinen gemeinsamen Theiler haben. Die in $\varOmega$ eingehenden Wurzeln $\varphi$, $\varphi'$, $\Ddots{3}$ können beliebig gewählt werden, müssen aber in jedem $\varOmega$ dieselben sein, so dass also unsere allgemeine Gleichung $\frac{1}{4}\psi(k)$ besondere, den verschiedenen Wurzelverbindungen entsprechende Gleichungen darstellt.

Um sich von der Richtigkeit der Gleichung (16) zu überzeugen, entwickle man den allgemeinen Factor auf der ersten Seite mit Berücksichtigung der Gleichung (13). Man erhält so:
\[
\frac{1}{1-\varOmega_q\dfrac{1}{(Nq)^s}}=1+\varOmega_q\frac{1}{(Nq)^s}+\varOmega_{q^2}\frac{1}{(Nq^2)^s}+\Dcdots{3}\;{\cdot}
\]
Führt man nun die auf der ersten Seite der Gleichung (16) angedeutete Multiplication aus und erinnert sich, dass nach (4) jede Zahl $n$ nur auf eine Weise als ein Product von Potenzen primärer Primzahlen dargestellt werden kann, so wird die erste Seite unserer Gleichung in die zweite übergehen, w.\ z.\ b.\ w.

\par\Needspace{6\baselineskip}%
\begin{center}
\S.~4.
\end{center}

Wir müssen jetzt die allgemeine Reihe $L$ (16), welche, wie leicht zu sehen, so lange $s>1$ ist, einen endlichen, von der Art der Aufeinanderfolge ihrer Glieder unabhängigen Werth hat, näher betrachten und namentlich auszumitteln suchen, wie sich dieser Werth ändert, wenn man, $s=1+\varrho$ setzend, die positive Variable $\varrho$ unendlich klein werden lässt. Die zu untersuchende Reihe $L$ zerfällt in $\frac{1}{4}\psi(k)$ Partialreihen, von denen jede alle diejenigen Glieder enthält, für welche $n$ derselben Zahl $l$ (11) nach dem Modul $k$ congruent ist. Irgend eine solche Partialreihe ist, wenn man von dem allen ihren Gliedern gemeinsamen Factor $\varOmega_l$ abstrahirt:
\[
W=\Dsum\frac{1}{N(kt+l)^{1+\varrho}},
\]
wo sich das Zeichen $\Dsum$ auf alle complexen ganzen Zahlen $t$ bezieht. Nun ist in der Abhandlung\DMark{\textsuperscript{1})}\PrintNote{L0546-1}{526}{\DMark{\textsuperscript{1})}\, S. 533 dieser Ausgabe von G. Lejeune Dirichlet’s Werken.\quad K.} \textit{Recherches sur les formes quadratiques à coefficients et à}%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{547}{XXXI}{527}\DHead{527}{\footnotesize ÜBER DIE THEORIE DER COMPLEXEN ZAHLEN.}}%
\Folio{L0547}{Volume I\enspace / \enspace XXXI}{contents-b}{\PrintNumber{L0547}{527}}%
\textit{indéterminées complexes} (\S.~18, II.) gezeigt worden, dass letztere Reihe für ein unendlich kleines $\varrho$ dem Ausdruck $\frac{\pi}{N(k)}\frac{1}{\varrho}$ gleich wird. Dieses Resultat lässt sich mit Hülfe der am angeführten Orte entwickelten Betrachtungen vervollständigen, und man beweist leicht, dass:
\[
W=\frac{\pi}{N(k)}\frac{1}{\varrho}+A+\varrho F(\varrho)
\]
ist, wo $A$ eine reelle Constante und $F(\varrho)$ eine reelle Function von $\varrho$ bezeichnet, die sich für ein unendlich klein werdendes $\varrho$ einer endlichen Grenze nähert. Hieraus folgt sogleich mit Berücksichtigung von (14), dass:
\begin{equation*}\tag*{(17)}
L=\frac{\pi\psi(k)}{4N(k)}\frac{1}{\varrho}+F(\varrho),\qquad\text{oder}\qquad L=A+A'i+\varrho(\varPhi(\varrho)+i\varPhi'(\varrho))
\end{equation*}
ist, je nachdem die in $L$ enthaltenen Wurzeln der Einheit alle der positiven Einheit gleich sind oder wenigstens eine derselben von dieser verschieden ist. $A$ und $A'$ sind reelle Constanten und $F(\varrho)$, $\varPhi(\varrho)$, $\varPhi'(\varrho)$ reelle Functionen von $\varrho$, die für einen unendlich kleinen Werth der positiven Veränderlichen $\varrho$ sich endlichen Grenzen nähern.

Die Reihen $L$ zerfallen nach den verschiedenen in ihnen enthaltenen Wurzelcombinationen in folgende drei Classen. Die erste dieser Classen besteht aus der einzigen Reihe, in welcher alle Wurzeln der Einheit den Werth 1 haben, und auf welche sich die erste der Gleichungen (17) bezieht. Die zweite Classe umfasst alle übrigen Reihen, in denen nur reelle Wurzeln vorkommen. Bemerkt man nun, dass nur in denjenigen der Gleichungen (12), deren Wurzeln mit $\chi$, $\chi'$, $\Ddots{3}$ bezeichnet sind, die Exponenten ungerade sind, so sieht man, dass zur Darstellung aller Reihen der zweiten Classe die doppelten Zeichen in:
\[
\varphi=\pm1,\enspace\varphi'=\pm1,\enspace\Ddots{3};\enspace\psi=\pm1,\enspace\chi=1,\enspace\psi'=\pm1,\enspace\chi'=1,\enspace\Ddots{3};\enspace\vartheta=\pm1,\enspace\eta=\pm1
\]
auf jede mögliche Weise combinirt werden müssen, wobei nur die eine aus allen oberen Zeichen bestehende Verbindung als der ersten Classe entsprechend ausgeschlossen bleiben muss. Die dritte Classe endlich wird alle Reihen in sich begreifen, in denen wenigstens \textls{eine} imaginäre Wurzel der Einheit vorkommt, und man sieht ohne Schwierigkeit, dass die Reihen dieser Classe immer paarweise einander zugeordnet sind, indem, unter der ausgesprochenen Voraussetzung, die beiden Wurzelcombinationen:
\[
\varphi,\ \varphi',\ \Ddots{3};\ \psi,\ \chi,\ \psi',\ \chi',\ \Ddots{3};\ \vartheta,\ \eta\qquad\text{und}\qquad\frac{1}{\varphi},\frac{1}{\varphi'},\Ddots{3};\ \frac{1}{\psi},\frac{1}{\chi},\frac{1}{\psi'},\frac{1}{\chi'},\Ddots{3};\ \frac{1}{\vartheta},\frac{1}{\eta}
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{548}{XXXI}{528}\DHead{528}{\footnotesize ÜBER DIE THEORIE DER COMPLEXEN ZAHLEN.}}%
\Folio{L0548}{Volume I\enspace / \enspace XXXI}{contents-b}{\PrintNumber{L0548}{528}}%
\noindent offenbar von einander verschieden sind. Bei diesen Reihen findet der Übergang von einer derselben zu der ihr zugeordneten statt, wenn man in der zweiten Gleichung (17) $i$ mit $-i$ vertauscht, während für die Reihen der zweiten Classe, für welche die erwähnte Gleichung ebenfalls gilt, die in dieser Gleichung vorkommenden imaginären Glieder verschwinden.

Wird $\varrho$ unendlich klein, so wächst der Werth der die erste Classe $L$ constituirenden Reihe über jede positive Grenze hinaus, während die Werthe aller übrigen sich endlichen Grenzen nähern, wie aus (17) ersichtlich. Dies ist jedoch zu unserem Zwecke nicht ausreichend, und wir müssen nachweisen, dass alle diese Grenzen von Null verschieden sind, d.\ h. dass in der zweiten der Gleichungen (17) nie gleichzeitig $A=0$, $A'=0$ ist. Wir wollen für einen Augenblick annehmen, dieser Nachweis sei für alle Reihen der zweiten Classe geführt. Unter dieser Voraussetzung soll im folgenden Paragraphen die Richtigkeit derselben Behauptung für die dritte Classe gezeigt und zugleich der am Anfang des \S.~3 aufgestellte Satz abgeleitet werden, so dass uns dann nur noch übrig bleiben wird, am Schlusse der Abhandlung die hinsichtlich der Reihen der zweiten Classe vorausgesetzte Eigenschaft zu beweisen.

\par\Needspace{6\baselineskip}%
\begin{center}
\S.~5.
\end{center}

Nimmt man von beiden Seiten der Gleichung (16) die \textsc{Neper}’schen Logarithmen und entwickelt, so kommt:
\[
\Dcdots{3}+\frac{1}{\mu}\Dsum\varOmega_{q^\mu}\frac{1}{(Nq)^{\mu+\mu\varrho}}+\Dcdots{3}=\log L,
\]
wo wir zur Abkürzung nur das allgemeine Glied geschrieben haben, in welchem für $\mu$ successive alle Werthe von $\mu=1$ bis $\mu=\infty$ zu setzen sind, und wo sich das Summenzeichen auf alle $q$ erstreckt.

Es sei nun $l$ irgend eine bestimmte der unter (11) definirten Zahlen, und man setze $ll'\equiv1\Dmod{k}$, wo $l'$, wie $l$, primär und Primzahl zu $k$ ist. Multiplicirt man unsere Gleichung mit $\varOmega_{l'}$ und summirt nach allen Wurzelverbindungen, so erhält man:
\[
\Dcdots{3}+\frac{1}{\mu}\Dsum(S\varOmega_{l'q^\mu})\frac{1}{(Nq)^{\mu+\mu\varrho}}+\Dcdots{3}=S\varOmega_{l'}\log L.
\]
Nun ist, nach (15):
\[
S\varOmega_{l'q^\mu}=0,
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{549}{XXXI}{529}\DHead{529}{\footnotesize ÜBER DIE THEORIE DER COMPLEXEN ZAHLEN.}\DSig{G. Lejeune Dirichlet’s Werke.}{67}}%
\Folio{L0549}{Volume I\enspace / \enspace XXXI}{contents-b}{\PrintNumber{L0549}{529}}%
\noindent ausser wenn $l'q^\mu\equiv1$ oder, was dasselbe ist, ausser wenn $q^\mu\equiv l\Dmod{k}$ ist, für welchen Fall:
\[
S\varOmega_{l'q^\mu}=\tfrac{1}{4}\psi(k)
\]
ist. Die Gleichung wird daher:
\begin{equation*}
\tag*{(18)}
\Dsum\frac{1}{(Nq)^{1+\varrho}}+\tfrac{1}{2}\Dsum\frac{1}{(Nq)^{2+2\varrho}}+\Dcdots{3}=\frac{4}{\psi(k)}S\varOmega_{l'}\log L,
\end{equation*}
wo sich das Zeichen $\Dsum$ im ersten, zweiten, \Ddots{3} Gliede resp. auf die Primzahlen $q$ erstreckt, deren erste, zweite, \Ddots{3} Potenzen congruent $l\Dmod{k}$ sind. Setzt man speciell $l\equiv1$, so ist:
\[
l'\equiv1\Dmod{k},\qquad\varOmega_{l'}=1,
\]
und das allgemeine Resultat geht über in:
\[
\Dsum\frac{1}{(Nq)^{1+\varrho}}+\tfrac{1}{2}\Dsum\frac{1}{(Nq)^{2+2\varrho}}+\Dcdots{3}=\frac{4}{\psi(k)}S\log L.
\]

Wir betrachten jetzt die Summe $S\log L$ für den Fall, wo $\varrho$ unendlich klein wird. Was zunächst die den Reihen der zweiten Classe entsprechenden Glieder betrifft, so werden sich diese sämmtlich endlichen Grenzen nähern, wogegen das der ersten Classe entsprechende Glied einen unendlich grossen positiven Werth annimmt, indem dasselbe nach (17) in die Form:
\[
\log\left(\frac{1}{\varrho}\right)+\log\left(\frac{\pi\psi(k)}{4N(k)}+\varrho F(\varrho)\right)
\]
gebracht werden kann, wo der erste Theil unendlich wird, während der zweite sich einer endlichen Grenze nähert. Wäre nun der endliche Grenzwerth einer Reihe der dritten Classe der Null gleich, d. h. wäre in (17) $A=0$, $A'=0$, so würde sich aus der Vereinigung der zwei Glieder, welche in unserer Summe dieser und der ihr zugeordneten Reihe entsprechen, der Ausdruck:
\[
-2\log\left(\frac{1}{\varrho}\right)+\log(\varPhi(\varrho)^2+\varPhi'(\varrho)^2)
\]
ergeben, nach dessen Verbindung mit dem eben betrachteten die Summe das Glied:
\[
-\log\left(\frac{1}{\varrho}\right)
\]
darbieten würde, welches einen unendlich grossen negativen Werth annimmt%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{550}{XXXI}{530}\DHead{530}{\footnotesize ÜBER DIE THEORIE DER COMPLEXEN ZAHLEN.}}%
\Folio{L0550}{Volume I\enspace / \enspace XXXI}{contents-b}{\PrintNumber{L0550}{530}}%
und nicht etwa durch $\log(\varPhi(\varrho)^2+\varPhi'(\varrho)^2)$ aufgehoben werden kann, indem dieser letztere Logarithmus sich entweder einer endlichen Grenze nähert oder selbst einen unendlich grossen negativen Werth erhält. Dies widerspricht unserer obigen Gleichung, deren linke Seite nur positive Glieder enthält, und der hier hervortretende Widerspruch würde offenbar noch verstärkt werden, wenn man die Grenzwerthe für mehr als ein Paar zugeordneter Reihen der dritten Classe als verschwindend betrachten wollte. Es ist somit, unter Vorbehalt des noch zu leistenden Nachweises für die Reihen der zweiten Classe, bewiesen, dass $\log L$ sich immer einer endlichen Grenze nähert, den einzigen Fall ausgenommen, wenn $L$ die Reihe der ersten Classe bezeichnet, da für diesen Fall unser Logarithmus über jede positive noch so grosse Zahl hinaus wächst.

Kehren wir jetzt zur allgemeinen Gleichung (18) zurück, so sehen wir, dass die rechte und also auch die linke Seite derselben für ein unendlich klein werdendes $\varrho$ unendlich wird. Nun bleibt aber die Summe aller auf der linken Seite vorkommenden Reihen, von der zweiten ab, endlich, da, wie leicht zu sehen:
\[
\tfrac{1}{2}\Dsum\frac{1}{(Nq)^2}+\tfrac{1}{3}\Dsum\frac{1}{(Nq)^3}+\Dcdots{3}
\]
noch endlich ist, wenn man die Summationen nicht, wie es hier geschieht, auf gewisse Primzahlen $q$ beschränkt, sondern auf alle ganzen Zahlen, deren Norm die Einheit übertrifft, ausdehnt. Es muss daher die Summe:
\[
\Dsum\frac{1}{(Nq)^{1+\varrho}}
\]
über jede endliche Grenze hinaus wachsen, was nicht anders geschehen kann, als wenn die Gliederzahl derselben unendlich ist, d. h. als wenn es eine unendliche Anzahl von Primzahlen giebt, die in der Form $kt+l$ enthalten sind, w. z. b. w.

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 6.
\end{center}

Zur Vervollständigung des eben gegebenen Beweises ist noch zu zeigen, dass der einem unendlich kleinen $\varrho$ entsprechende Grenzwerth jeder Reihe der zweiten Classe von Null verschieden ist. Eine solche Reihe enthält eine Wurzelverbindung der Form:
\[
\varphi=\pm1,\ \ \varphi'=\pm1,\ \ \Ddots{3};\ \ \psi=\pm1,\ \ \chi=1,\ \ \psi'=\pm1,\ \ \chi'=1,\ \ \Ddots{3};\ \ \vartheta=\pm1,\ \ \eta=\pm1.
\]
Bildet man das Product aller derjenigen der Primzahlen $a+bi$, $a'+b'i$, \Ddots{3},%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{551}{XXXI}{531}\DHead{531}{\footnotesize ÜBER DIE THEORIE DER COMPLEXEN ZAHLEN.}\DSig{}{67\textsuperscript{*}}}%
\Folio{L0551}{Volume I\enspace / \enspace XXXI}{contents-b}{\PrintNumber{L0551}{531}}%
$r$, $r'$, \Ddots{3}, denen in dieser Wurzelcombination eine der negativen Einheit gleiche Wurzel $\varphi$, $\varphi'$, \Ddots{3}, $\psi$, $\psi'$, \Ddots{3} entspricht, und bezeichnet das Product dieser Primzahlen mit $Q$, so wie das aller übrigen mit $V$ (wobei es sich von selbst versteht, dass, wenn in einer dieser Gruppen keine Primzahl vorkommen sollte, man für $Q$ oder $V$ die Einheit zu wählen hat), so wird der im allgemeinen Gliede der Reihe enthaltene Ausdruck $\varOmega_n$ nach den unter (5) und (6) erhaltenen Resultaten folgende Gestalt annehmen können:
\[
\varOmega_n=\Dsqleg{n}{Q}\vartheta^{\delta_n}\eta^{\varepsilon_n}.
\]

Setzt man ferner, wie oben, $n=\lambda+\nu i$, so hat man:
\[
\vartheta^{\delta_n}=\vartheta^{\frac{\lambda^2+\nu^2-1}{4}},\qquad\eta^{\varepsilon_n}=\eta^{\frac{(\lambda+\nu)^2-1}{8}}.
\]

Ist $\vartheta=1$, so ist die erste dieser Gleichungen evident; ist dagegen $\vartheta=-1$, so fällt sie mit einer der unter (7) bewiesenen zusammen, und mit der zweiten verhält es sich ebenso. Der Grenzwerth irgend einer Reihe der zweiten Classe ist folglich:
\[
\Dsum\vartheta^{\frac{\lambda^2+\nu^2-1}{4}}\eta^{\frac{(\lambda+\nu)^2-1}{8}}\Dsqleg{\lambda+\nu i}{Q}\frac{1}{(\lambda^2+\nu^2)^{1+\varrho}},
\]
wo $\varrho$ unendlich klein vorausgesetzt ist, das Zeichen $\Dsum$ sich über alle ungeraden primären Zahlen $\lambda+\nu i$ erstreckt, die mit $k$ oder, was dasselbe ist, mit $QV$ keinen Factor gemein haben, und noch zu bemerken ist, dass nicht gleichzeitig $Q=1$, $\vartheta=1$, $\eta=1$ sein kann, da unter dieser Voraussetzung die oben betrachtete Wurzelcombination der Reihe $L$ der ersten Classe entsprechen würde. Nun ist aber unsere Reihe mit der eben angegebenen Beschränkung immer in der allgemeinen Reihe enthalten, welche, wie wir in der schon oft citirten Abhandlung\DMark{\textsuperscript{1})}\PrintNote{L0551-1}{531}{\DMark{\textsuperscript{1})}\, S. 533 dieser Ausgabe von G. Lejeune Dirichlet’s Werken.\qquad K.} gezeigt haben, von einem endlichen Factor abgesehen, die Anzahl der Classen ausdrückt, in welche sich alle quadratischen Formen für eine beliebige, keinem Quadrat gleiche, Determinante vertheilen. Vergleicht man die in jener Abhandlung (\S. 18, IV. Gleichung (18)) zur Bestimmung dieser Anzahl gefundene Reihe mit der obigen, so sieht man, dass letztere sich nach den vier Wurzelverbindungen:
\[
\vartheta=1,\ \ \eta=1;\qquad\vartheta=-1,\ \ \eta=1;\qquad\vartheta=1,\ \ \eta=-1;\qquad\vartheta=-1,\ \ \eta=-1,
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{552}{XXXI}{532}\DHead{532}{\footnotesize ÜBER DIE THEORIE DER COMPLEXEN ZAHLEN.}}%
\Folio{L0552}{Volume I\enspace / \enspace XXXI}{contents-b}{\PrintNumber{L0552}{532}}%
\noindent welche darin vorkommen können, resp. auf die vier Determinanten:
\[
QV^2,\quad iQV^2,\quad (1+i)QV^2,\quad i(1+i)QV^2
\]
bezieht.

Hieraus folgt die zu beweisende Eigenschaft sogleich; denn wenn unsere Reihe sich auf Null reducirte, so würde auch die Anzahl der Classen der quadratischen Formen für die entsprechende Determinante verschwinden, was nicht möglich ist, indem diese Anzahl immer wenigstens der Einheit gleich ist.

Wir schliessen mit einer die vorher erwähnte Vergleichung erleichternden Bemerkung, welche darin besteht, dass man in der am angeführten Orte gefundenen Reihe, ohne den Werth derselben zu ändern, die Summation auf diejenigen ungeraden, mit der Determinante keinen gemeinschaftlichen Factor darbietenden, primären Zahlen $\lambda+\nu i$ beziehen kann, denen diese Benennung in dem in gegenwärtiger Abhandlung angenommenen Sinne zukommt. Dies ergiebt sich unmittelbar daraus, dass für irgend eine Gruppe ungerader zusammengehöriger Zahlen, die nach der einen Definition als primär zu betrachtende Zahl derjenigen, welche der anderen Definition entspricht, offenbar gleich oder entgegengesetzt ist, und dann ferner daraus, dass irgend ein Glied der Reihe ungeändert bleibt, wenn man darin $\lambda+\nu i$ mit $-\lambda-\nu i$ vertauscht.

\DRule%
\par\endgroup%
\Needspace{.49\textheight}\bigskip%
\DMarkPage{L0553}{XXXII. Quadratic forms with complex coefficients}%
\begingroup%
\PrintInfo{\DPage{553}{XXXII}{533}\DHead{}{}}%
\PrintInfo{\DPage{554}{XXXII}{534}\DHead{}{}}%
\Folio{L0553}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0553}{533}--\PrintNumber{L0554}{534}}%
\begin{center}
{\large RECHERCHES\\
SUR LES FORMES QUADRATIQUES\\
A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}

\smallskip

{\small PAR}

\smallskip

M. G. LEJEUNE DIRICHLET.
\end{center}

\smallskip{}

\DBand{\textls{Crelle}, Journal für die reine und angewandte Mathematik, Bd. 24 p. 291---371.}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{555}{XXXII}{535}\DHead{}{}}%
\Folio{L0555}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0555}{535}}%
\begin{center}
{\large RECHERCHES\\
SUR LES FORMES QUADRATIQUES\\
A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}
\end{center}

\DRule

\begin{center}
\textls{Première partie.}
\end{center}

Comme les recherches que nous aurons à exposer dans ce Mémoire, présentent, par leur objet et par les résultats auxquels elles conduisent, beaucoup d’analogie avec d’autres recherches déjà publiées\DMark{*)}\PrintNote{L0555-1}{535}{\DMark{*)}\, Recherches sur diverses applications de l’Analyse infinitésimale à la Théorie des Nombres. Tome XIX et XXI du Journal de \textsc{Crelle}\DMark{\textsuperscript{1})}.}\PrintNote{L0555-2}{535}{\DMark{\textsuperscript{1})}\, S. 411 dieser Ausgabe von G. Lejeune Dirichlet’s Werken.\qquad K.}, il convient, avant d’en donner une idée générale, de rappeler en peu de mots la question qui a été traitée dans le Mémoire que nous venons de citer. Le Mémoire dont il s’agit, se rapporte à la théorie des \textit{formes quadratiques}, théorie qui, préparée par quelques énoncés de \textsc{Fermat} et par les ingénieuses recherches d’\textsc{Euler} et définitivement fondée par \textsc{Lagrange}, a reçu plus tard de notables accroissements par les travaux de \textsc{Legendre} et surtout par ceux de M. \textsc{Gauss}, qui y a consacré la plus grande partie de ses „\textit{Disquisitiones arithmeticae}“, en sorte qu’elle constitue aujourd’hui l’une des branches principales de la science des nombres. On sait que les propriétés d’une telle expression dépendent surtout d’un entier qui est une fonction très simple de ses coefficients et que, pour cette raison, on nomme le \textit{déterminant} de la forme quadratique. Quoique le nombre des formes qui ont un même déterminant donné quelconque, positif ou négatif, soit infini, ces formes se réduisent toujours à un nombre limité d’expressions distinctes, c’est-à-dire non-transformables les unes dans les autres. Cette propriété, capitale dans la matière, a été établie par \textsc{Lagrange} qui a aussi fait connaître les opérations arithmétiques, au moyen desquelles ces formes non-équivalentes peuvent être assignées, lorsque le déterminant est numériquement donné. Mais si ce procédé suffisait pour l’objet auquel son illustre auteur l’avait destiné, il ne donnait aucune lumière sur la liaison générale qui doit exister%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{556}{XXXII}{536}\DHead{536}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}}%
\Folio{L0556}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0556}{536}}%
entre le déterminant et le nombre des formes distinctes qui y répondent. La loi qui exprime cette dépendance et dont la connaissance, outre qu’elle devait présenter beaucoup d’intérêt par elle-même, était indispensable pour d’autres recherches, restait donc entièrement inconnue. Or tel est précisément l’objet de la question qu’on s’est proposée dans le Mémoire cité et qu’on y a résolue au moyen d’une analyse dont le principe fondamental consiste à exprimer les propriétés caractéristiques du système des formes non-équivalentes répondant à un déterminant quelconque, à l’aide d’une équation dont l’un des membres ne contient rien qui soit relatif à ces formes, tandis que l’autre se compose de suites infinies doubles dont le nombre est égal à celui des formes et dont chacune présente dans son terme général l’une des expressions quadratiques dont il s’agit. L’équation ainsi formée renfermant une variable assujettie à la seule condition de rester supérieure à l’unité, si l’on passe au cas-limite, où cette variable approche indéfiniment de l’unité, les séries doubles tendent toutes vers une limite commune facile à assigner, et l’égalité se transforme de manière à exprimer le nombre des formes par une suite infinie d’une loi très simple et dont la somme s’obtient aisément avec le secours des formules connues. En effectuant cette dernière opération, on reconnaît que l’expression du nombre des formes qui répondent à un déterminant quelconque, présente deux cas très distincts suivant que ce déterminant est un nombre négatif ou positif. Dans le premier de ces cas, l’expression de la loi dont il s’agit a un caractère purement arithmétique, tandis que pour un déterminant positif elle est d’une nature plus composée et en quelque sorte mixte, puisque, outre les éléments arithmétiques dont elle dépend, elle en renferme d’autres qui ont leur origine dans certaines équations auxiliaires qui se présentent dans la théorie des équations binômes, et appartiennent par conséquent à l’Algèbre. Ce dernier résultat est surtout remarquable et offre un nouvel exemple de ces rapports cachés que l’étude approfondie de l’Analyse mathématique nous fait découvrir entre les questions en apparence les plus disparates.

La solution dont nous venons de rappeler l’idée fondamentale, n’empruntant de la théorie des formes quadratiques que leurs propriétés les plus élémentaires et s’achevant sans difficulté, lorsque ces propriétés ont été une fois reconnues et mises en équation, il était naturel de chercher à étendre les applications de ce genre d’analyse et à résoudre par son moyen d’autres questions analogues mais d’un ordre plus élevé. Les questions que l’on doit considérer%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{557}{XXXII}{537}\DHead{537}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}\DSig{G. Lejeune Dirichlet’s Werke.}{68}}%
\Folio{L0557}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0557}{537}}%
comme telles, sont assez nombreuses; on peut, dans les recherches de cette nature, remplacer les formes quadratiques par des fonctions homogènes d’un degré plus élevé; sans sortir du second degré, et c’est là le cas dont nous nous sommes occupé d’abord et que nous traiterons exclusivement dans ce Mémoire, on peut aussi modifier la nature des formes quadratiques et supposer par exemple que leurs coefficients sont des entiers complexes. On doit à M. \textsc{Gauss} l’idée de considérer de pareils entiers\DMark{*)}\PrintNote{L0557-1}{537}{\DMark{*)}\, Theoria residuorum biquadraticorum. Commentatio secunda.}, et l’on sait qu’il y a été conduit par ses recherches sur les résidus biquadratiques, qui lui ont fait reconnaître que la théorie de ces résidus qui paraît très compliquée tant qu’on la rapporte aux entiers réels, se présente sous une face bien différente, lorsqu’on l’envisage sous ce nouveau point de vue, et se résume alors dans une loi de réciprocité d’une simplicité et d’une élégance extrêmes et d’ailleurs parfaitement analogue à celle que l’on connaissait depuis longtemps pour les résidus quadratiques. L’importance de l’idée si profonde que nous venons de rappeler ne consiste pas seulement à amener de pareilles simplifications; elle est d’un usage beaucoup plus étendu et l’on doit la considérer comme ouvrant un nouveau champ aux spéculations arithmétiques.

Avant de transporter, dans la théorie des nombres ainsi généralisée, la question qui avait été traitée précédemment, il fallait se livrer à un travail préliminaire indispensable et ayant pour objet de se rendre compte des modifications que les propositions fondamentales de la théorie des formes quadratiques doivent subir pour être applicables aux entiers complexes. Ce travail achevé, on a pu reconnaître que les principes dont on avait fait usage dans le Mémoire cité, s’appliquent avec le même succès à la nouvelle question. Seulement, comme cette dernière est d’une nature plus compliquée, les discussions que la solution exige, prennent plus d’étendue et l’on trouve par exemple que pour passer à ce que nous avons nommé plus haut le cas-limite, il faut ici évaluer une intégrale définie quadruple, tandis que précédemment on n’avait eu à considérer que des intégrales doubles, se réduisant d’ailleurs sur-le-champ à la quadrature de l’ellipse ou de l’hyperbole.

Mais sans entrer ici dans d’autres détails sur la marche de la solution, nous nous bornerons à dire que le résultat définitif est entièrement semblable à celui qui répond au second des deux cas que nous avons distingués plus haut.%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{558}{XXXII}{538}\DHead{538}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}}%
\Folio{L0558}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0558}{538}}%
On reconnaît en effet que, pour un déterminant complexe, le nombre des formes se rattache généralement à la division de la fonction elliptique complète de première espèce dont le module est $\sqrt{\frac{1}{2}}$, ou ce qui revient au même, à la division de la lemniscate en parties égales, le diviseur ou le nombre de ces parties étant un entier complexe.

Outre le résultat dont nous venons d’indiquer la nature, la question présente deux résultats particuliers très singuliers et tout-à-fait inattendus. Ces résultats sont relatifs aux cas où le déterminant est un entier réel ou le produit d’un tel entier par $\sqrt{-1}$, le nombre des formes pouvant alors être assigné sans le secours des équations qui se rapportent à la division des fonctions elliptiques. Pour ne parler ici que du premier de ces deux cas dont le second ne diffère pas au fond, le résultat consiste en ce que, relativement à un entier réel $D$, considéré comme le déterminant de formes quadratiques à coefficients complexes, le nombre des formes distinctes est égal au produit ou au double produit des deux nombres qui expriment combien il existe de formes pour les deux déterminants opposés $D$ et $-D$, considérés sous le point de vue ordinaire, ces deux cas étant d’ailleurs distingués par un critérium très simple.

Comme les recherches dont nous venons de présenter l’analyse, exigent des développements assez étendus, nous avons dû diviser notre travail en deux parties, dont la première que nous publions aujourd’hui, contient, outre les discussions préliminaires, la solution de la question principale conduite jusqu’au point où elle se trouve dépendre de la sommation d’une série double. Nous terminons cette première partie par l’examen des deux cas particuliers mentionnés plus haut, et qui peuvent être traités complètement, sans qu’il soit nécessaire d’effectuer la double sommation. Dans la seconde partie nous achèverons la solution générale et nous discuterons en outre quelques questions accessoires telles que celles qui concernent la distribution des formes quadratiques en genres, et que nous avons dû laisser de côté dans cette première partie, pour ne pas interrompre la marche des considérations qui se rapportent à la question principale.

Quoique les propositions élémentaires de la théorie des entiers complexes aient déjà été exposées par l’illustre géomètre que nous avons cité plus haut, nous avons pensé qu’il pourrait être commode pour le lecteur de trouver dans une courte introduction celles de ces propositions dont nous aurons à faire usage plus tard.%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{559}{XXXII}{539}\DHead{539}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}\DSig{}{68\textsuperscript{*}}}%
\Folio{L0559}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0559}{539}}%
\par\Needspace{9\baselineskip}%
\begin{center}
\textls{Définitions et théorèmes préliminaires.}

\S. 1.
\end{center}

On appelle \textit{nombre complexe} toute expression de la forme:
\[a+bi,\]
$i$ désignant la quantité imaginaire $\sqrt{-1}$, et $a$ et $b$ ayant des valeurs réelles quelconques. Comme il est souvent nécessaire de distinguer le cas où l’une des valeurs réelles $a$ et $b$ s’évanouit, de celui où ces valeurs sont l’une et l’autre différentes de zéro, nous nommerons l’expression précédente \textit{monôme} ou \textit{binôme} suivant ces deux cas.

Le nombre réel et toujours positif:
\[a^2+b^2,\]
le seul cas excepté où l’on a à la fois $a=0$, $b=0$, sera dit la \textit{norme} du nombre complexe $a+bi$. Cette norme n’est donc autre chose que ce que l’on appelle communément le carré du module de l’expression imaginaire $a+bi$. Mais comme ce carré se présentera beaucoup plus souvent dans nos recherches que le module lui-même, il convient de lui consacrer une dénomination spéciale telle que la précédente déjà proposée par M. \textsc{Gauss}, d’autant plus que l’emploi du mot module pourrait donner lieu à des équivoques.

Nous conviendrons de désigner la norme en plaçant la caractéristique $N$ devant le nombre complexe dont il s’agit, et d’écrire:
\[N(a+bi).\]
Au moyen de ce signe on aura les équations évidentes et qu’on a souvent occasion d’employer:
\[N(kl)=N(k)N(l),\quad N\left(\frac{k}{l}\right)=\frac{N(k)}{N(l)}.\]

Dans la théorie des nombres complexes on a à considérer les quatre unités:
\[1,\quad i,\quad -1,\quad -i,\]
dont l’une quelconque peut être désignée par $i^\varrho$, en supposant $\varrho=0$, $1$, $2$, $3$.

On appelle nombres complexes associés quatre nombres:
\[a+bi,\quad -b+ai,\quad -a-bi,\quad b-ai,\]
dont chacun produit les trois autres, lorsqu’on le multiplie par $i$, $-1$ et $-i$. Ces quatre nombres sont toujours inégaux à moins qu’on n’ait simultanément $a=0$, $b=0$.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{560}{XXXII}{540}\DHead{540}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}}%
\Folio{L0560}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0560}{540}}%
Deux nombres complexes:
\[a+bi,\quad a-bi\]
sont dits conjugués, l’un se changeant dans l’autre, en remplaçant $i$ par $-i$. De pareils nombres sont toujours inégaux, excepté lorsque $b=0$.

Des nombres associés ont une norme commune et la même chose a lieu pour deux nombres conjugués.

Ce qui précède s’applique à des nombres complexes quelconques.

Les nombres complexes $a+bi$ portent différents noms, suivant la nature des nombres réels $a$ et $b$, qu’on en doit considérer comme leurs éléments. Un nombre complexe $a+bi$ s’appelle entier lorsque $a$ et $b$ sont l’un et l’autre des entiers, rationnel lorsque $a$ et $b$ sont l’un et l’autre rationnels, et irrationnel dans tout autre cas. Comme les nombres que nous aurons à considérer, seront presque toujours des nombres complexes entiers, nous supprimerons généralement les adjectifs à moins que cette suppression ne puisse donner lieu à des équivoques.

Lorsque relativement à un entier complexe $k$ on a $N(k)=1$, on peut en conclure: $k=i^\varrho$. On voit encore par l’équation $N(kl)=N(k)N(l)$, que la norme d’un entier $kl$, multiple d’un autre $l$, est elle-même un multiple de celle de ce dernier. Il résulte de là que les diviseurs d’un entier quelconque $m$ ont toujours des normes inférieures ou tout au plus égales à celle de $m$, et que ce dernier cas ne peut avoir lieu que lorsque le diviseur coïncide avec le nombre dont il s’agit ou avec l’un de ses trois associés.

Si donc, pour abréger, on nomme plus grand qu’un autre un nombre complexe dont la norme surpasse celle de ce dernier, on peut dire que les plus grands diviseurs d’un entier complexe sont cet entier lui-même et ses associés.

Un entier complexe $a+bi$ autre que $i^\varrho$, est dit composé lorsqu’il peut se décomposer en deux facteurs qui ne sont ni l’un ni l’autre de la forme $i^\varrho$. Dans le cas contraire il s’appelle premier.

Il est facile de voir que des nombres associés sont toujours simultanément des nombres premiers ou simultanément des nombres composés, et qu’il en est de même pour deux nombres conjugués.

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 2.
\end{center}

Si $m$ et $m_1$ désignent deux entiers complexes quelconques, on pourra toujours trouver un entier complexe $q$ tel que l’on ait:
\[N(m-m_1q)\mathrel{\overset{=}{<}}\tfrac{1}{2}N(m_1).\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{561}{XXXII}{541}\DHead{541}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}}%
\Folio{L0561}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0561}{541}}%
\noindent Il suffit, pour s’en assurer, de remarquer qu’on a:
\[N(m-m_1q)=N(m_1)N\left(\frac{m}{m_1}-q\right),\]
et que les deux entiers réels qui entrent dans $q$, peuvent toujours être choisis de manière à différer de la partie réelle de $\frac{m}{m_1}$ et du coefficient de $i$ dans cette même expression, de quantités réelles dont les valeurs numériques ne surpassent pas le nombre $\frac{1}{2}$. Il est facile de fonder là-dessus un procédé propre à faire découvrir le plus grand diviseur commun de deux entiers complexes $m$ et $m_1$ quelconques. On formera les équations:
\[m=m_1q+m_2,\quad m_1=m_2q_1+m_3,\quad \Ddots{3},\quad m_h=m_{h+1}q_h,\]
où les entiers $q$, $q_1$, \Ddots{3} sont choisis de manière que l’on ait:
\[N(m_2)\leqq\tfrac{1}{2}N(m_1),\quad N(m_3)\leqq\tfrac{1}{2}N(m_2),\quad \Ddots{3},\]
ce qui aura nécessairement pour effet de conduire à une dernière équation où $m_{h+2}=0$. Cela fait, il suffit de parcourir les équations précédentes, pour voir que tout diviseur commun de $m$ et $m_1$ divise aussi les entiers $m_2$, $m_3$, \Ddots{3}, $m_{h+1}$. Si l’on considère ensuite les mêmes équations en sens inverse, on voit sur le champ que réciproquement tout diviseur de $m_{h+1}$ est aussi diviseur commun de $m$ et $m_1$, d’où l’on conclut que le plus grand diviseur commun cherché est l’entier $m_{h+1}$ ou l’un de ses associés, et que dans le cas particulier où $m$ et $m_1$ sont premiers entre eux, $m_{h+1}$ sera toujours de la forme $i^\varrho$.

Le procédé précédent conduit à la démonstration du théorème suivant:

„Si, $m$ et $m_1$ étant premiers entre eux, le produit $mn$ est divisible par $m_1$, $n$ sera nécessairement un multiple de $m_1$.“

En effet d’après ce qui précède, on aura nécessairement $m_{h+1}=i^\varrho$. D’un autre côté, comme $mn$ est supposé divisible par $m_1$, on conclut des équations précédentes multipliées par $n$, que les produits $m_2n$, $m_3n$, \Ddots{3}, $m_{h+1}n$ sont également des multiples de $m_1$, conclusions dont la dernière coïncide avec le résultat qu’il s’agit d’établir.

Le théorème que nous venons de démontrer, étant entièrement semblable à celui qui dans la théorie ordinaire sert de base à toutes les recherches sur les nombres en tant qu’ils sont divisibles les uns par les autres, décomposables en facteurs simples etc., on en tirera les mêmes conséquences pour la théorie des nombres complexes.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{562}{XXXII}{542}\DHead{542}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}}%
\Folio{L0562}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0562}{542}}%
En considérant en particulier $m_1$ comme un nombre premier absolu, on en conclut qu’un pareil nombre, pour diviser le produit de deux ou d’un plus grand nombre de facteurs, doit diviser au moins l’un de ces facteurs. De là suit encore qu’un entier premier à plusieurs autres l’est aussi à leur produit, qu’un entier divisible par plusieurs autres qui n’ont pas de diviseur commun, pris deux à deux, l’est de même par le produit de ces derniers, et ainsi de suite.

Le théorème connu d’après lequel un nombre réel ne peut se décomposer que d’une seule manière en facteurs simples réels, a aussi son analogue dans la théorie des nombres complexes. Mais de même que dans le théorème énoncé on considère tacitement les facteurs simples comme positifs ou du moins pris chacun avec un signe déterminé, il faut agir ici d’une manière analogue. Supposons pour cela que dans chaque groupe de nombres associés, on distingue l’un d’entre eux, d’ailleurs arbitrairement choisi, en l’appelant nombre primaire. Dans cette hypothèse, un entier quelconque $m$ pourra toujours se mettre sous la forme:
\[m=i^\varrho abc\Ddots{3},\]
$a$, $b$, $c$ étant des nombres premiers primaires, égaux ou inégaux, et il est facile de s’assurer que la décomposition précédente est toujours unique. En effet si l’on suppose encore:
\[m=i^{\varrho'}a'b'c'\Ddots{3},\]
$a'$, $b'$, $c'$ étant pareillement des nombres premiers primaires, il faudra nécessairement, pour que ces deux équations s’accordent, que $a$ divise l’un des nombres $a'$, $b'$, $c'$, \Ddots{4} Or ces derniers étant premiers et primaires, $a$ devra coïncider avec l’un d’entre eux, avec $a'$ par exemple. Divisant les deux équations par $a$ et continuant de procéder toujours de la même manière, l’identité des deux décompositions se trouvera établie. Si, comme on le fait dans la théorie ordinaire, on réunit les facteurs simples égaux sous forme de puissances, on aura donc d’une manière unique:
\[m=i^\varrho a^\alpha b^\beta c^\gamma\Ddots{3},\]
$a$, $b$, $c$, \Ddots{3} désignant des nombres premiers primaires inégaux et les exposants $\alpha$, $\beta$, \Ddots{3} étant tous au moins égaux à l’unité, c’est-à-dire que les bases et leurs exposants, de même que le facteur $i^\varrho$, seront complètement déterminés dès que le nombre $m$ sera donné.

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 3.
\end{center}

Avant d’aller plus loin, il convient de rechercher les conditions propres à faire reconnaître si un entier complexe est premier ou composé.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{563}{XXXII}{543}\DHead{543}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}}%
\Folio{L0563}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0563}{543}}%
I. Considérons d’abord un nombre binôme $a+bi$, et soit $N(a+bi)=p$. Cela posé, il est facile de prouver que $a+bi$ est un nombre premier ou non suivant que sa norme, considérée au point de vue ordinaire, est elle-même un nombre premier ou composé. Observons d’abord que, si $a+bi$ est composé, en sorte qu’on puisse supposer:
\[a+bi=(c+di)(f+gi),\quad N(c+di)>1,\quad N(f+gi)>1,\]
on aura:
\[N(a+bi)=N(c+di)N(f+gi),\]
c’est-à-dire $N(a+bi)$ égal à un nombre composé. Ce premier point établi, il ne reste évidemment qu’à prouver que si $N(a+bi)=a^2+b^2$ est un nombre composé, $a+bi$ sera aussi composé, pour que la proposition se trouve démontrée. Soit:
\[a^2+b^2=mn,\]
$m$ et $n$ étant deux entiers réels l’un et l’autre différents de l’unité. Si maintenant $a+bi$, et par suite aussi $a-bi$, était supposé premier, l’équation précédente mise sous la forme $(a+bi)(a-bi)=mn$, exigerait d’après le théorème démontré à la fin du paragraphe précédent, que $m$ et $n$ fussent également des nombres premiers, sans quoi le second membre renfermerait plus de facteurs simples que le premier, et il faudrait de plus que $m$, abstraction faite d’un facteur de la forme $i^\varrho$, coïncidât avec l’un des nombres $a+bi$, $a-bi$, ce qui est impossible, ces derniers étant binômes, tandis que $m$ est monôme.

II. D’après ce qu’on vient de prouver, on voit que pour assigner tous les nombres premiers binômes, tout revient à découvrir quels sont, parmi les nombres premiers réels et positifs, ceux qui peuvent se décomposer en deux carrés. Pour ceux de la forme $4n+3$, une pareille décomposition est impossible, la somme de deux carrés étant toujours de l’une des formes:
\[4n,\quad 4n+1,\quad 4n+2.\]
Il ne reste donc que les nombres premiers $4n+1$ et le nombre 2.

Soit $p$ un nombre premier $4n+1$, il sera facile de prouver, qu’il existe toujours deux groupes de nombres premiers binômes associés ayant $p$ pour norme commune. Cela résulte immédiatement du théorème connu, d’après lequel un nombre premier $4n+1$ est toujours la somme de deux carrés, et ne l’est que d’une seule manière. Mais nous n’avons pas besoin de ce théorème, qui peut être considéré au contraire comme un corollaire de la théorie des nombres complexes. Nous supposerons seulement qu’on sache que l’entier réel $\xi$ peut%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{564}{XXXII}{544}\DHead{544}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}}%
\Folio{L0564}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0564}{544}}%
toujours être choisi de manière à rendre la formule $\xi^2+1$ divisible par $p$, comme cela résulte entr’autres du théorème de \textsc{Wilson}, en vertu duquel on peut poser:
\[\xi=1\pdot2\Ddots{3}\tfrac{1}{2}(p-1).\]
Le produit $(\xi+i)(\xi-i)$ étant ainsi divisible par le nombre $p$, qui ne divise évidemment ni l’un ni l’autre de ces deux facteurs, on en conclut que $p$ est un nombre composé. Soit en conséquence:
\[p=(a+bi)(c+di),\quad a^2+b^2>1,\quad c^2+d^2>1,\]
on aura $p^2=(a^2+b^2)(c^2+d^2)$, d’où l’on conclut, le nombre réel $p^2$ ne comportant que la seule décomposition $p\times p$ en facteurs positifs différents de l’unité:
\[p=a^2+b^2=(a+bi)(a-bi),\]
où les deux facteurs évidemment binômes $a+bi$, $a-bi$, dont la norme commune est un nombre premier réel, seront premiers.

Remarquons encore que les nombres premiers $a+bi$ et $a-bi$ sont toujours distincts, c’est-à-dire qu’ils ne sont ni égaux ni associés. En effet, comme $a$, $b$ sont évidemment l’un pair, l’autre impair, la supposition:
\[a-bi=i^\varrho(a+bi)\]
exigerait d’abord $i^\varrho=\pm1$, et par suite l’une de celles-ci: $a=0$, $b=0$, dont l’impossibilité est manifeste.

On voit donc qu’il existe toujours deux groupes distincts de nombres premiers binômes ayant pour norme commune un nombre premier positif $4n+1$ quelconque, et l’on peut ajouter qu’il n’en existe que deux, car il résulte du théorème déjà cité que, si l’on suppose:
\[(a'+b'i)(a'-b'i)=(a+bi)(a-bi),\]
chacun des facteurs du premier membre est nécessairement égal ou associé à l’un des facteurs du second.

Le nombre 2 qui est également décomposable en deux carrés, ne donne lieu qu’à un seul groupe de nombres premiers binômes, les deux nombres conjugués $1+i$, $1-i$ appartenant pour ce cas au même groupe.

III. Il ne reste qu’à examiner quels sont les nombres monômes qui jouent le rôle de nombres premiers dans la théorie des entiers complexes. Comme sous le rapport dont il s’agit, un nombre quelconque se trouve dans la même catégorie que ses associés, nous n’aurons qu’à considérer des nombres monômes positifs, et comme, parmi ces derniers, ceux qui sont composés au point de vue ordinaire, le sont également dans la théorie des entiers complexes,%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{565}{XXXII}{545}\DHead{545}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}\DSig{G. Lejeune Dirichlet’s Werke.}{69}}%
\Folio{L0565}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0565}{545}}%
il n’est plus question que des nombres premiers positifs. Or, les nombres premiers $4n+1$ et le nombre 2 ayant déjà été reconnus comme nombres composés, il ne reste en définitif qu’à considérer les nombres premiers $4n+3$, par rapport auxquels il est facile de s’assurer qu’ils sont ici des nombres premiers, comme ils le sont au point de vue ordinaire. En effet, si pour un nombre $q$ de cette espèce on avait:
\[q=(a+bi)(c+di),\quad N(a+bi)>1,\quad N(c+di)>1,\]
et par suite $q^2=(a^2+b^2)(c^2+d^2)$, il faudrait, $q^2$ n’étant susceptible que d’une seule décomposition en facteurs positifs différents de l’unité, qu’on eût $q=a^2+b^2$, ce qui est impossible, comme nous l’avons déjà remarqué.

IV. Les nombres complexes considérés relativement au diviseur $1+i$ et à sa seconde puissance $(1+i)^2=2i$, forment trois classes, pour la désignation desquelles il est utile d’introduire des dénominations spéciales.

Un nombre sera dit \textit{impair} lorsqu’il n’est pas divisible par $1+i$, \textit{semi-pair} lorsqu’il est divisible par $1+i$ sans l’être par $(1+i)^2$ ou, ce qui revient au même, par 2, et \textit{pair} enfin lorsqu’il peut être divisé par 2. Il est évident qu’un entier complexe $a+bi$ présentera le premier cas lorsque les deux entiers réels $a$ et $b$ sont l’un pair, l’autre impair, le second lorsque ces deux entiers sont l’un et l’autre impairs, et enfin le troisième lorsque $a$ et $b$ sont tous deux pairs.

V. Nous avons déjà eu occasion de remarquer qu’il peut être utile de distinguer l’un des quatre nombres associés qui forment un même groupe, pour le considérer en quelque sorte comme le nombre primitif ou primaire de ce groupe, les trois autres étant censés dérivés de celui-là en le multipliant par $-1$, $\pm i$. Le besoin d’une telle distinction réglée sur un principe invariable, se fera surtout sentir en tant qu’il s’agira de nombres impairs, et nous conviendrons donc de considérer comme le nombre \textit{primaire} dans un groupe d’entiers complexes impairs, celui évidemment unique $a+bi$ pour lequel on a simultanément:
\[a\equiv1\Dmod{4},\qquad b\equiv0\Dmod{2}.\]
Il est facile de conclure de cette définition que le produit de deux et par suite d’un nombre quelconque d’entiers impairs primaires, est lui-même un entier primaire.

Cette convention embrasse déjà tous les nombres premiers, à l’exception de ceux qui dérivent du nombre 2, et qui sont $1+i$, $-1+i$, $-1-i$, $1-i$. Quoique, relativement à ces derniers, le choix d’un nombre primaire soit peu utile, nous conviendrons pour plus d’uniformité de regarder comme tel le nombre $1+i$.%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{566}{XXXII}{546}\DHead{546}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}}%
\Folio{L0566}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0566}{546}}%
\par\Needspace{6\baselineskip}%
\begin{center}\S. 4.\end{center}

Étant donné un entier complexe quelconque $m$, on peut toujours concevoir la série complète des entiers complexes, distribuée en séries partielles, deux entiers étant rangés dans la même série ou dans des séries distinctes, suivant que leur différence est un multiple de $m$ ou non. Si ensuite on choisit dans chacune de ces séries partielles l’un quelconque des termes qui la composent, on aura ce que nous appellerons \textit{un système de résidus} pour le module donné $m$. Un pareil système jouit donc de la double propriété de contenir un terme et de n’en contenir qu’un, qui soit congru à un entier quelconque suivant le module auquel il répond. Pour construire un système de résidus, tout se réduit à découvrir quelque condition qui soit satisfaite par l’un des termes de toute série partielle et ne le soit que par ce seul terme, et à assigner ensuite tous les entiers distincts qui remplissent la condition dont il s’agit. On parviendra, par exemple, à une condition de ce genre, si l’on cherche d’abord, $x+yi$ désignant le terme général d’une série partielle donnée, pour quels termes de cette dernière $y$ a la plus petite valeur non-négative, et si l’on choisit ensuite, parmi ces termes en nombre infini, celui nécessairement unique où $x$, supposé pareillement non-négatif, est à son tour un minimum. Pour découvrir la nature d’un pareil terme, soit $m=a+bi$, et désignons par $\alpha+\beta i$ un entier complexe arbitrairement choisi. On aura alors pour le terme général de la série partielle à laquelle cet entier appartient:
\[x+yi=(a+bi)(t+ui)+\alpha+\beta i,\quad x=at-bu+\alpha,\quad y=bt+au+\beta,\]
où $t$ et $u$ désignent tous les entiers réels depuis $-\infty$ jusqu’à $\infty$. On voit, par la dernière de ces équations, que les valeurs dont $y$ est susceptible, sont toutes telles qu’on ait $y\equiv\beta\Dmod{h}$, $h$ désignant le plus grand diviseur commun (positif) de $a$ et $b$. Il résulte de là que $y$ peut toujours être égal à l’un des entiers $0$, $1$, $2$, $\Ddots{3}$, $h-1$, et ne peut être égal qu’à l’un d’entre eux. Soit donc $y_0$ celui de ces entiers qui satisfait à la congruence précédente. Pour que $y$ obtienne cette valeur particulière, on aura à satisfaire à l’équation:
\[bt+au=y_0-\beta,\]
toujours résoluble et dont la solution complète, exprimée en fonction d’une solution particulière $t_0$, $u_0$, est:
\[t=t_0+\frac{a}{h}z,\quad u=u_0-\frac{b}{h}z,\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{567}{XXXII}{547}\DHead{547}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}\DSig{}{69\textsuperscript{*}}}%
\Folio{L0567}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0567}{547}}%
\noindent $z$ désignant un entier réel arbitraire. Au moyen de ces expressions, l’équation en $x$ deviendra:
\[x=at_0-bu_0+\frac{p}{h}z,\]
où l’on suppose $a^2+b^2=p$. Comme il reste l’indéterminée $z$ dont nous pouvons disposer à volonté, on voit que la plus petite valeur dont $x$ soit susceptible, est l’une de celles-ci:
\[0,\quad 1,\quad 2,\quad \Ddots{3},\quad \frac{p}{h}-1,\]
et il est également manifeste que parmi ces dernières il n’en existe qu’une seule que $x$ puisse comporter. Ayant ainsi reconnu que dans toute série partielle il existe toujours un terme unique pour lequel $x$ et $y$ soient respectivement compris dans les suites:
\[x=0,\quad 1,\quad 2,\quad \Ddots{3},\quad \frac{p}{h}-1,\qquad y=0,\quad 1,\quad 2,\quad \Ddots{3},\quad h-1,\]
on voit que pour obtenir un système de résidus pour le module $a+b\imath$, on n’a qu’à introduire, dans l’expression $x+yi$, les valeurs précédentes combinées entre elles de toutes les manières.

Il y a un cas particulier qui mérite une attention particulière; c’est celui où $a$ et $b$ sont premiers entre eux, le système à former se réduisant alors simplement à la suite:
\[0,\quad 1,\quad 2,\quad \Ddots{3},\quad p-1,\]
de sorte que pour un module $m$ de cette nature, on peut toujours satisfaire par un entier réel $\xi$ à la congruence:
\[\xi\equiv k\Dmod{m},\]
où $k$ désigne un entier complexe quelconque.

\par\Needspace{6\baselineskip}%
\begin{center}\S. 5.\end{center}

Le résultat auquel nous venons de parvenir, donne lieu à plusieurs conséquences importantes que nous allons rapidement indiquer.

I. On voit d’abord que le système des résidus qui répond à un module quelconque $m$, contient toujours un nombre de termes exprimé par:
\[N(m),\]
car on a $\frac{p}{h}h=p=N(m)$.

II. On peut encore assigner séparément combien parmi ces termes il y en a de divisibles par un facteur $k$ de $m$. Il est en effet facile de%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{568}{XXXII}{548}\DHead{548}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}}%
\Folio{L0568}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0568}{548}}%
voir que ces derniers, étant divisés par $k$, constitueront un système de résidus pour le module $\frac{m}{k}$, en sorte que le nombre qu’il s’agit d’obtenir, est exprimé par:
\[N\left(\frac{m}{k}\right).\]

III. Connaissant, par ce qui précède, le nombre des termes dont tout système de résidus pour le module $m$ doit se composer, on peut en conclure que si l’on a $N(m)$ entiers tels que la différence de deux quelconques d’entre eux ne soit pas un multiple de $m$, on est dès lors assuré que ces entiers forment un système de résidus relativement au module $m$.

Pour faire une application de ce principe, soit $\mu$ le terme général d’un système de résidus pour le module $m$, et désignons par $n$ et $l$ deux entiers déterminés dont le premier n’ait pas de diviseur commun avec $m$. Cela posé, je dis que l’expression $n\mu+l$ représentera également un pareil système. En effet, les valeurs de cette expression étant en nombre convenable, il ne reste plus qu’à s’assurer que deux quelconques d’entre elles ne sauraient présenter une différence multiple de $m$. Or cela est évident, puisque, $\mu'$ et $\mu''$ désignant deux des valeurs dont $\mu$ est susceptible, la différence $n\mu'+l-(n\mu''+l)$ est égale au produit $n(\mu'-\mu'')$, dont le premier facteur n’a pas de diviseur commun avec $m$, et dont le second n’est pas un multiple de cet entier.

L’expression $n\mu+l$ représentant un système de résidus, on voit que parmi les valeurs que $\mu$ comporte, il y a toujours une valeur unique telle que cette expression soit divisible par $m$, ou en d’autres termes, que la congruence:
\[nx+l\equiv0\quad\Dmod{m},\]
lorsque $n$ n’a pas de diviseur commun avec $m$, est toujours possible, et que sa solution générale est de la forme:
\[x\equiv x_0\quad\Dmod{m},\]
$x_0$ désignant une solution particulière, de sorte que cette congruence a une racine unique, en considérant à l’ordinaire comme ne constituant qu’une seule racine, toutes les valeurs qui diffèrent les unes des autres de multiples du module. La congruence en question étant équivalente à l’équation:
\[nx+my+l=0,\]
on voit encore que la solution générale de celle-ci est donnée par les formules:
\[x=x_0+mz,\quad y=y_0-nz,\]
$x_0$, $y_0$ désignant une solution particulière quelconque, et $z$ étant un entier%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{569}{XXXII}{549}\DHead{549}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}}%
\Folio{L0569}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0569}{549}}%
complexe arbitraire. Quant à la résolution effective de cette équation ou de la congruence équivalente, elle peut s’effectuer au moyen de l’algorithme employé plus haut pour découvrir le plus grand diviseur commun de deux entiers complexes; mais comme nous n’aurons pas à en faire usage, nous ne nous arrêterons pas sur cette résolution, d’ailleurs entièrement semblable à celle qui concerne les entiers réels.

IV. Soient maintenant $a$, $b$, $c$, \Ddots{3} des entiers complexes en nombre quelconque et premiers entre eux. Construisons des systèmes de résidus pour chacun de ces entiers ainsi que pour leur produit $m=abc\Ddots{3}$, et désignons par $\alpha$, $\beta$, $\gamma$, \Ddots{3} et $\mu$ les termes généraux de ces systèmes. Cela posé, si relativement à chacun des entiers $\mu$, nous déterminons les nombres $\alpha$, $\beta$, $\gamma$, \Ddots{3} qui en diffèrent respectivement d’un multiple de $a$, $b$, $c$, \Ddots{3}, à tout entier $\mu$ se trouvera correspondre une combinaison unique de la forme $\alpha$, $\beta$, $\gamma$, \Ddots{4} Prouvons réciproquement que toute combinaison de cette espèce provient toujours de l’un des entiers $\mu$, et ne saurait provenir que de l’un d’entre eux. Cette dernière assertion est facile à justifier; en effet si la même combinaison répondait à deux entiers $\mu$ distincts, leur différence serait divisible par $a$, $b$, $c$, \Ddots{3} et par suite aussi par $m$, ce qui est contraire à la nature du système dont $\mu$ désigne le terme général. Ayant ainsi reconnu que les combinaisons qui proviennent des entiers $\mu$, sont toutes différentes entre elles, il suffit de remarquer que le nombre de toutes les combinaisons possibles est évidemment:
\[
N(a)N(b)N(c)\Ddots{3}=N(m),
\]
c’est-à-dire égal à celui des entiers $\mu$, pour que la proposition énoncée se trouve établie.

V. Il est facile de voir que si $\mu$ est premier à $m$, les entiers correspondants $\alpha$, $\beta$, $\gamma$, \Ddots{3} seront \textit{tous} respectivement premiers à $a$, $b$, $c$, \Ddots{3} et réciproquement. Si donc, relativement à un entier quelconque $l$, on désigne par $\psi(l)$ le nombre de ceux des termes formant un système de résidus pour le module $l$ qui n’ont pas de diviseur commun avec ce dernier, on aura pour un module $m$ décomposé en facteurs $a$, $b$, $c$, \Ddots{3} premiers entre eux:
\[
\psi(m)=\psi(a)\psi(b)\psi(c)\Ddots{4}
\]

VI. Nous pouvons, au moyen de la remarque qui vient d’être faite, déterminer la fonction $\psi(m)$ pour un module $m$ quelconque. Soit d’abord $m=a^\alpha$, $a$ désignant un nombre premier et l’exposant $\alpha$ étant au moins égal%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{570}{XXXII}{550}\DHead{550}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}}%
\Folio{L0570}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0570}{550}}%
à l’unité. Pour ce cas on obtiendra évidemment le nombre de ceux des termes formant le système des résidus pour le module $m$ qui sont premiers à $m$, si du nombre total des termes du système on retranche le nombre de ses termes divisibles par $a$. Ces nombres étant le premier égal à $N(a^\alpha)$ et le second égal à $N(a^{\alpha-1})$ (voyez plus haut I. et II.), on obtiendra pour la différence cherchée:
\[
N(a^\alpha)-N(a^{\alpha-1})=(A-1)A^{\alpha-1},
\]
en supposant $A=N(a)$.

Après cela il est facile de voir que relativement à un nombre quelconque:
\[
m=i^\varrho a^\alpha b^\beta c^\gamma\Ddots{3},
\]
$a$, $b$, $c$, \Ddots{3} étant des nombres premiers primaires inégaux et les exposants $\alpha$, $\beta$, $\gamma$, \Ddots{3} étant tous différents de zéro, on aura:
\[
\psi(m)=(A-1)A^{\alpha-1}\pdot(B-1)B^{\beta-1}\pdot(C-1)C^{\gamma-1}\Ddots{3},
\]
en posant pour abréger:
\[
N(a)=A,\quad N(b)=B,\quad N(c)=C,\quad\Ddots{3},
\]
et l’on doit ajouter que, lorsque $m$ est de la forme $i^\varrho$, la fonction $\psi(m)$ se réduit à l’unité positive.

\par\Needspace{9\baselineskip}%
\begin{center}
\textls{Théorie des résidus quadratiques.}

\S. 6.
\end{center}

Étant donnés deux entiers complexes quelconques $k$ et $m$, le premier est dit \textit{résidu} ou \textit{non-résidu quadratique} par rapport au second, suivant que la congruence:
\[
x^2\equiv k\Dmod{m},
\]
dont l’inconnue $x$ est aussi considérée comme complexe, est ou n’est pas possible.

Pour procéder du simple au composé, dans la recherche des conditions propres à distinguer l’un de l’autre ces deux cas, nous considérons en premier lieu $m$ comme un nombre premier impair\DMark{*)}\PrintNote{L0570-1}{550}{\DMark{*)}\, Le cas où le module se réduit à la forme $i^\varrho$, ne donne lieu à aucune question, un entier quelconque étant toujours résidu quadratique d’un tel module. Il est néanmoins bon d’observer que les formules qu’on va établir, lorsqu’on y suppose $m$ de cette forme, ne donnent rien d’inexact, pour être dispensé dans les recherches générales d’avoir égard à ce cas singulier.} non-diviseur de $k$ qui reste quelconque. Soit:
\begin{equation*}
\tag*{($M$)}
\mu_1,\quad\mu_2,\quad\mu_3,\quad\Ddots{3}
\end{equation*}
le système des résidus relatif au module $m$, à l’exclusion de celui des termes%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{571}{XXXII}{551}\DHead{551}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}}%
\Folio{L0571}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0571}{551}}%
de ce système qui est un multiple de $m$. Cela étant, la congruence:
\[
\mu x\equiv k\Dmod{m},
\]
où $\mu$ désigne l’un quelconque des entiers du système $(M)$, sera toujours satisfaite par une valeur unique $x$ comprise dans la suite $(M)$. Distinguons maintenant les deux cas différents que la relation de $k$ à $m$ peut présenter, et supposons d’abord que $k$ soit non-résidu quadratique relativement à $m$. Dans cette hypothèse, $x$ sera toujours différent de $\mu$, d’où il suit que les entiers $(M)$ peuvent être distribués en groupes composés chacun de deux termes dont le produit soit congru à $k\Dmod{m}$. Or, le nombre de ces groupes étant évidemment $\frac{1}{2}(p-1)$, où l’on suppose $p=N(m)$, on aura en multipliant:
\[
\mu_1\mu_2\mu_3\Dcdots{3}\equiv k^{\frac{1}{2}(p-1)}\Dmod{m}.
\]
Dans la seconde hypothèse qui est celle de $k$ résidu quadratique par rapport à $m$, la distribution en groupes peut encore s’effectuer sur la suite $(M)$, après en avoir retranché les termes $\mu$ tels que $\mu^2\equiv k\Dmod{m}$. Mais comme les termes qui satisfont à cette dernière condition, évidemment toujours au nombre de deux, et tels que l’un est congru à l’autre pris avec le signe moins, donnent un produit congru à $-k\Dmod{m}$, on voit qu’en multipliant ce produit par tous les autres termes rangés en groupes, il viendra:
\[
\mu_1\mu_2\mu_3\Dcdots{3}\equiv-k^{\frac{1}{2}(p-1)}\Dmod{m}.
\]
Comme le produit $\mu_1\mu_2\mu_3\Ddots{3}$ est indépendant de l’entier $k$, nous pouvons le déterminer en attribuant à $k$ une valeur particulière. Si l’on suppose à cet effet $k=1$, ce qui se rapporte évidemment au second cas, on trouve le résultat:
\[
\mu_1\mu_2\mu_3\Dcdots{3}\equiv-1\Dmod{m},
\]
qui est analogue au théorème connu de \textsc{Wilson} et au moyen duquel les congruences précédentes, réunies en une seule, prennent cette forme plus simple:
\[
k^{\frac{1}{2}(p-1)}\equiv\pm1\Dmod{m},
\]
où il faut prendre le signe supérieur ou le signe inférieur, suivant que $k$ est ou n’est pas résidu quadratique relativement à $m$.

Nous conviendrons de désigner désormais par $\Dsqleg{k}{m}$ le nombre $\pm1$ qui entre dans la congruence précédente, de sorte qu’on aura:
\[
k^{\frac{1}{2}(p-1)}\equiv\Dsqleg{k}{m}\Dmod{m}.
\]
Le symbole $\Dsqleg{k}{m}$ est analogue à celui que \textsc{Legendre} a introduit, et dont l’usage est aujourd’hui généralement adopté; mais il importe de ne pas confondre%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{572}{XXXII}{552}\DHead{552}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}}%
\Folio{L0572}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0572}{552}}%
ces deux genres de notations dont la seconde, restreinte aux entiers réels, n’exprime pas toujours la même valeur que celle que nous venons de proposer désigne pour ce cas particulier. C’est ce qu’on voit par exemple, en supposant $k=2$, $m=3$, puisqu’on a alors:
\[
\Dsqleg{2}{3}=1,\qquad\Dleg{2}{3}=-1.
\]
Cette circonstance n’a d’ailleurs rien qui puisse étonner, une congruence telle que $x^2\equiv2\Dmod{3}$, qui n’est pas possible tant que l’inconnue est supposée réelle, pouvant admettre des solutions, lorsque cette inconnue est considérée comme susceptible de valeurs imaginaires.

Relativement à la notation que nous venons d’adopter, on a les deux équations évidentes:
\begin{equation*}
\tag*{($a$)}
\Dsqleg{k}{m}=\Dsqleg{l}{m},\quad\Dsqleg{k}{m}\Dsqleg{k'}{m}\Dsqleg{k''}{m}\Ddots{3}=\Dsqleg{kk'k''\Ddots{3}}{m},
\end{equation*}
où l’on suppose $k\equiv l\Dmod{m}$, et où $k$, $k'$, $k''$, \Ddots{3} sont des entiers quelconques non-divisibles par $m$.

Nous allons maintenant faire voir que la question de savoir si $k$ est ou n’est pas résidu quadratique par rapport à $m$, peut toujours se ramener à une question analogue, mais qui ne porte que sur des entiers réels; en d’autres termes, nous démontrerons qu’une expression telle que $\Dsqleg{k}{m}$ est toujours réductible à une autre de la forme $\left(\vphantom{\frac{k}{m}}\;\right)$.

Avant de montrer comment cette réduction peut être effectuée, nous remarquerons que, l’expression $\Dsqleg{k}{m}$ restant évidemment invariable lorsque le nombre $m$ est remplacé par l’un de ses associés, il sera permis de supposer désormais $m=a+bi$, $a$ et $b$ étant respectivement impair et pair. Cela posé, nous traiterons successivement le cas où $b=0$ et celui où $b$ est différent de zéro.

1. Dans le premier de ces deux cas, on a $m=a$, $a$ désignant, abstraction faite du signe, un nombre premier réel $4n+3$. Posons de plus $k=\alpha+\beta i$. Pour obtenir la valeur de $\Dsqleg{\alpha+\beta i}{a}$, tout se réduit à voir si la congruence:
\begin{equation*}
\tag*{(1)}
x^2\equiv\alpha+\beta i\Dmod{a}
\end{equation*}
est ou n’est pas possible. Si l’on y suppose $x=\varphi+\psi i$, cette congruence se décomposera en ces deux congruences simultanées équivalentes qui ne contiennent%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{573}{XXXII}{553}\DHead{553}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}\DSig{G. Lejeune Dirichlet’s Werke.}{70}}%
\Folio{L0573}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0573}{553}}%
que des entiers réels:
\begin{equation*}
\tag*{(2)}
\varphi^2-\psi^2\equiv\alpha,\quad 2\varphi\psi\equiv\beta\Dmod{a}.
\end{equation*}
Ces dernières étant élevées au carré et ajoutées donnent:
\[
(\varphi^2+\psi^2)^2\equiv\alpha^2+\beta^2\Dmod{a},
\]
ou ce qui revient au même, $\alpha^2+\beta^2$ n’étant pas divisible par $a$:
\begin{equation*}
\tag*{(3)}
\Dleg{\alpha^2+\beta^2}{a}=1,
\end{equation*}
de sorte que la possibilité de la congruence (1) suppose la condition (3). Je dis réciproquement que si cette dernière est satisfaite, la possibilité de la congruence (1), ou ce qui revient au même, celle des deux congruences simultanées (2) s’ensuit. Considérons d’abord le cas où $\alpha\equiv0\Dmod{a}$ et dans lequel la condition (3) a évidemment lieu. On voit qu’on satisfait alors à la première des congruences (2), en posant $\psi=\pm\varphi$, ce qui change la seconde en celle-ci: $2\varphi^2\equiv\pm\beta\Dmod{a}$, évidemment possible si le signe est convenablement choisi. Reste à considérer le cas où $\alpha$ n’est pas divisible par $a$. En vertu de la condition (3) supposée satisfaite, il existera un entier réel $s$ tel qu’on ait $s^2\equiv\alpha^2+\beta^2$, et par suite $(s+\beta)(s-\beta)\equiv\alpha^2\Dmod{a}$. Or, $\alpha$ n’étant pas divisible par $a$, on conclut de cette dernière congruence:
\[
\Dleg{s+\beta}{a}=\Dleg{s-\beta}{a}=\pm1,
\]
et nous observerons qu’on peut toujours faire en sorte que le signe supérieur ait lieu. En effet la congruence en $s$, d’où nous sommes parti, ne contenant que le carré $s^2$, nous pouvons, lorsque le signe inférieur a lieu, remplacer $s$ par $-s$, ce qui changera les expressions $\Dleg{s+\beta}{a}$, $\Dleg{s-\beta}{a}$ respectivement en $-\Dleg{s-\beta}{a}$, $-\Dleg{s+\beta}{a}$. On voit donc que, si $s$ est convenablement choisi, on a:
\[
\Dleg{s+\beta}{a}=\Dleg{s-\beta}{a}=1.
\]
Cela supposé, on pourra trouver deux entiers réels $t$ et $u$ tels qu’on ait:
\[
t^2\equiv s+\beta,\quad u^2\equiv s-\beta\Dmod{a},
\]
et par suite:
\[
(tu)^2\equiv s^2-\beta^2\equiv\alpha^2,\quad tu\equiv\pm\alpha\Dmod{a},
\]
le signe ambigu dépendant du choix de $t$ et $u$. Ajoutons que, les entiers $t$ et $u$ pouvant être pairs ou impairs à volonté, il sera toujours possible de les%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{574}{XXXII}{554}\DHead{554}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}}%
\Folio{L0574}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0574}{554}}%
choisir de même espèce, c’est-à-dire tous les deux pairs ou tous les deux impairs. Cela fait, il est facile de voir qu’on satisfera aux congruences (2) au moyen de ces expressions entières:
\[\varphi=\tfrac{1}{2}(t\pm u),\quad \psi=\tfrac{1}{2}(t\mp u),\]
\noindent où nous supposons que les signes soient choisis conformément à celui qui a lieu dans la congruence $tu\equiv\pm\alpha$. C’est ce dont on s’assure sans difficulté, en faisant la substitution et en ayant égard aux conditions auxquelles $s$, $t$, $u$ sont supposés satisfaire.

Il résulte de ce qui précède que si l’on a $\Dsqleg{\alpha+\beta i}{a}=1$, il s’ensuit $\Dleg{\alpha^2+\beta^2}{a}=1$, et que la réciproque a également lieu. On conclut de là et de ce que chacune des expressions précédentes est toujours de la forme $\pm1$, que quel que soit l’entier $\alpha+\beta i$ non-divisible par le nombre premier $a$, on a toujours:
\begin{equation*}\tag*{($b$)}\Dsqleg{\alpha+\beta i}{a}=\Dleg{\alpha^2+\beta^2}{a}.\end{equation*}
\noindent On peut remarquer que dans le cas particulier où l’un des entiers $\alpha$, $\beta$ s’évanouit, on a:
\[\Dsqleg{\alpha+\beta i}{a}=1.\]

II. Considérons maintenant le cas où la partie imaginaire de $m=a+bi$ n’est pas nulle. Pour décider dans ce cas si la congruence $x^2\equiv\alpha+\beta i\Dmod{m}$ est ou n’est pas possible, nous observerons que d’après ce qui a été prouvé plus haut sur les résidus d’un module $a+bi$, pour lequel $a$ et $b$ sont premiers entre eux, nous pouvons considérer $x$ comme réel. Cela étant, la congruence précédente est équivalente à l’équation:
\[x^2-\alpha-\beta i=(\varphi+\psi i)(a+bi),\]
\noindent ou à ces équations simultanées qui ne contiennent que des entiers réels:
\begin{equation*}\tag*{(4)}x^2-\alpha=a\varphi-b\psi,\quad -\beta=b\varphi+a\psi.\end{equation*}
\noindent En les ajoutant, après les avoir multipliées par $a$ et $b$, on trouve:
\begin{equation*}\tag*{(5)}ax^2-a\alpha-b\beta=p\varphi.\end{equation*}
\noindent Observons maintenant que $a\alpha+b\beta$ ne saurait être divisible par $p$. En effet, si cela était, $p$ diviserait aussi $x$, ce qui est impossible en vertu de la congruence $x^2\equiv\alpha+\beta i\Dmod{a+bi}$, dont le premier membre est, comme le second, premier à $a+bi$ et par conséquent aussi à $p$, $x$ étant réel. Cela étant, l’équation (5)%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{575}{XXXII}{555}\DHead{555}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}\DSig{}{70\textsuperscript{*}}}%
\Folio{L0575}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0575}{555}}%
donne:
\begin{equation*}\tag*{(6)}\Dleg{a}{p}=\Dleg{a\alpha+b\beta}{p}.\end{equation*}
\noindent Je dis maintenant que, cette équation qui est une conséquence très simple de la congruence $x^2\equiv\alpha+\beta i\Dmod{m}$ étant supposée satisfaite, la possibilité de la congruence ou, ce qui revient au même, celle des équations (4) s’ensuit. En effet, la condition (6) entraîne immédiatement l’équation (5), qui, en y substituant pour $p$ sa valeur $a^2+b^2$, se change en:
\[a(x^2-\alpha-a\varphi)=b(\beta+b\varphi).\]
\noindent Or, $a$ et $b$ n’ayant pas de diviseur commun, il faut qu’on ait $\beta+b\varphi=-a\psi$, $\psi$ étant un entier, et par suite $x^2-\alpha-a\varphi=-b\psi$, équations qui coïncident avec celles dont il s’agit de prouver la possibilité.

L’équation (6) pouvant se mettre sous la forme:
\[\Dleg{a}{p}\Dleg{a\alpha+b\beta}{p}=1,\]
\noindent on voit que chacune des deux équations:
\[\Dsqleg{\alpha+\beta i}{a+bi}=1,\quad \Dleg{a}{p}\Dleg{a\alpha+b\beta}{p}=1\]
\noindent est toujours une conséquence nécessaire de l’autre. De là et de ce que les expressions qui forment leurs premiers membres, sont toujours de la forme $\pm1$, on conclut:
\[\Dsqleg{\alpha+\beta i}{a+bi}=\Dleg{a}{p}\Dleg{a\alpha+b\beta}{p}.\]
\noindent Cette dernière égalité peut prendre une forme plus simple, car on a toujours:
\[\Dleg{a}{p}=1.\]
\noindent En effet, l’équation $a^2+b^2=p$ donne sur le champ $\Dleg{p}{a}=1$, si l’on fait usage du signe de \textsc{Legendre} étendu, comme l’a proposé M. \textsc{Jacobi}, aux nombres composés\DMark{\textsuperscript{1})}\PrintNote{L0575-1}{555}{\DMark{\textsuperscript{1})}\, Les théorèmes qui constituent la théorie des résidus quadratiques, en tant qu’il s’agit de nombres réels, étant généralement connus, nous nous dispenserons d’en rappeler les énoncés, lorsque nous aurons à faire usage de ces théorèmes. Quant à l’usage du signe de \textsc{Legendre}, étendu aux nombres composés, qui est moins connu, on peut sur ce point consulter le compte rendu de l’Académie de Berlin, Oct. 1837, ou le \S. 2 du Mémoire déjà cité: „Recherches sur diverses applications de l’Analyse infinitésimale à la Théorie des Nombres.“\DMark{*)}}\PrintNote{L0575-2}{555}{\DMark{*)}\, S. 422 dieser Ausgabe von G. Lejeune Dirichlet’s Werken.\qquad K.}, et par suite $\Dleg{a}{p}=1$, $p$ étant positif et de la forme $4n+1$.%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{576}{XXXII}{556}\DHead{556}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}}%
\Folio{L0576}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0576}{556}}%
Nous avons donc, quel que soit l’entier $\alpha+\beta i$ non-divisible par le nombre premier $a+bi$, dans lequel $b$ est pair, mais différent de zéro:
\begin{equation*}\tag*{($c$)}\Dsqleg{\alpha+\beta i}{a+bi}=\Dleg{a\alpha+b\beta}{p}.\end{equation*}
\noindent Il importe de remarquer que l’équation ($b$) est tout-à-fait distincte de celle que nous venons d’établir, et ne se déduit nullement de cette dernière, en y faisant $b=0$.

\par\Needspace{6\baselineskip}%
\begin{center}\S. 7.\end{center}

Nous pouvons maintenant nous occuper de la question que l’on doit regarder comme la plus importante parmi celles que la théorie des résidus quadratiques présente, et qui a pour objet, étant donné un entier complexe quelconque $k$, d’assigner les caractères propres à distinguer les nombres premiers impairs $m$ dont $k$ est résidu quadratique, de ceux auxquels cet entier a la relation opposée. Comme d’après l’équation ($a$), démontrée plus haut, la question proposée, lorsque $k$ est un nombre composé, se réduit sur-le-champ à des questions analogues relatives aux facteurs de $k$, on voit que nous n’aurons à considérer que les quatre hypothèses:
\[k=\pm1,\quad i,\quad 1+i,\quad \alpha+\beta i,\]
\noindent $\alpha+\beta i$ étant un nombre premier impair que nous pourrions considérer comme primaire, mais dans lequel nous supposerons simplement que $\beta$, qui peut d’ailleurs s’évanouir, est pair.

Le premier cas ne donne lieu à aucune question, $\pm1$ étant un carré. Les trois autres sont résolus par les équations qui suivent et dans lesquelles le nombre premier impair $a+bi$ est pareillement tel que $b$, qui peut d’ailleurs se réduire à zéro, soit pair, et où l’on a posé pour abréger, $a^2+b^2=p$:
\begin{equation*}\tag*{($d$)}\Dsqleg{i}{a+bi}=(-1)^{\frac{1}{4}(p-1)},\quad \Dsqleg{1+i}{a+bi}=(-1)^{\frac{1}{8}((a+b)^2-1)},\quad \Dsqleg{\alpha+\beta i}{a+bi}=\Dsqleg{a+bi}{\alpha+\beta i}.\end{equation*}

La première de ces équations se déduit sans difficulté, soit de la formule $k^{\frac{1}{2}(p-1)}\equiv\Dsqleg{k}{m}\Dmod{m}$ obtenue plus haut, soit des deux équations ($b$) et ($c$), si, en suivant cette dernière voie, on suppose successivement $b=0$ et $b$ différent de zéro.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{577}{XXXII}{557}\DHead{557}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}}%
\Folio{L0577}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0577}{557}}%
Pour démontrer la seconde des équations ($d$), soit d’abord $b=0$. On a alors, au moyen de l’équation ($b$) et d’un théorème connu:
\[\Dsqleg{1+i}{a}=\Dleg{2}{a}=(-1)^{\frac{1}{8}(a^2-1)},\]
\noindent conformément à l’équation qu’il s’agit d’établir. Supposons, en second lieu, $b$ différent de zéro. L’équation ($c$) donne alors:
\[\Dsqleg{1+i}{a+bi}=\Dleg{a+b}{p}.\]
\noindent Pour obtenir la valeur du second membre, nous aurons recours à l’équation identique $2p=(a+b)^2+(a-b)^2$, de laquelle on conclut successivement au moyen de théorèmes connus:
\[\Dleg{p}{a+b}=\Dleg{2}{a+b},\quad \Dleg{a+b}{p}=\Dleg{2}{a+b}=(-1)^{\frac{1}{8}((a+b)^2-1)},\]
\noindent ce qui s’accorde également avec l’équation que nous nous proposions de vérifier.

La démonstration de la troisième des équations ($d$), à laquelle nous arrivons maintenant et qui exprime une loi de réciprocité entre deux nombres premiers impairs différents, c’est-à-dire ni égaux ni opposés, donne lieu à distinguer trois cas. Le premier de ces cas est celui où $b$ et $\beta$ sont tous les deux égaux à zéro. Dans ce premier cas, la vérité de l’équation est évidente, puisque d’après la formule ($b$) on a à la fois:
\[\Dsqleg{\alpha}{a}=1,\quad \Dsqleg{a}{\alpha}=1.\]
\noindent Considérons, en second lieu, le cas où l’un des entiers $b$ et $\beta$ se réduit à zéro, et soit $\beta$ cet entier évanouissant, ce que la forme symétrique de notre équation permet évidemment de supposer. On a alors, en vertu des équations ($c$) et ($b$) et d’après une remarque déjà faite\DMark{*)}\PrintNote{L0577-1}{557}{\DMark{*)}\, S. 555: $\Dleg{a}{p}=1$.\qquad K.}:
\[\Dsqleg{\alpha}{a+bi}=\Dleg{a\alpha}{p}=\Dleg{\alpha}{p},\quad \Dsqleg{a+bi}{\alpha}=\Dleg{p}{\alpha},\]
\noindent de sorte que la vérification à effectuer résulte de l’équation connue:
\[\Dleg{\alpha}{p}=\Dleg{p}{\alpha}.\]
\noindent Passant enfin au troisième cas où $b$ et $\beta$ sont l’un et l’autre différents de zéro, on appliquera la formule ($c$) à chacun des deux membres de l’équation qu’il%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{578}{XXXII}{558}\DHead{558}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}}%
\Folio{L0578}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0578}{558}}%
s’agit de prouver et qui deviendra ainsi:
\[\Dleg{a\alpha+b\beta}{p}=\Dleg{a\alpha+b\beta}{\varpi},\]
\noindent en posant, pour un instant, $\alpha^2+\beta^2=\varpi$. Pour s’assurer de la vérité de cette dernière équation, il suffit de recourir à l’identité:
\[(a\alpha+b\beta)^2+(b\alpha-a\beta)^2=p\varpi,\]
\noindent d’où résulte successivement, $a\alpha+b\beta$ étant impair:
\[\Dleg{p}{a\alpha+b\beta}=\Dleg{\varpi}{a\alpha+b\beta},\quad \Dleg{a\alpha+b\beta}{p}=\Dleg{a\alpha+b\beta}{\varpi},\quad\text{c. q. f. d.}\]

Nous ne terminerons pas ce paragraphe sans observer que les équations ($d$) sont dues à M. \textsc{Gauss} qui les a données sans démonstration, du moins la dernière, dans le Mémoire cité plus haut. La démonstration que nous venons de développer, déjà indiquée dans une Note insérée dans le Journal de \textsc{Crelle}\DMark{\textsuperscript{1})}\PrintNote{L0578-1}{558}{\DMark{\textsuperscript{1})}\, S. 173 dieser Ausgabe von G. Lejeune Dirichlet’s Werken.\qquad K.}, est comme on voit, une application très simple des théorèmes ($b$) et ($c$), qui indépendamment de l’usage que nous en faisons ici, nous seront indispensables pour la solution de la question qui fait le principal sujet du présent Mémoire.

\par\Needspace{6\baselineskip}%
\begin{center}\S. 8.\end{center}

Le symbole $\Dsqleg{k}{m}$, tel que nous l’avons employé jusqu’à présent, suppose que $m$ est un nombre premier impair. Il arrive souvent qu’on a à considérer des produits de la forme:
\[\Dsqleg{k}{m}\Dsqleg{k}{m'}\Dsqleg{k}{m''}\Ddots{3},\]
\noindent où $m$, $m'$, $m''$, $\Ddots{3}$ sont des nombres premiers impairs non-diviseurs de $k$, mais d’ailleurs égaux ou inégaux. Soit $M=mm'm''\Ddots{3}$ et convenons de désigner désormais le produit précédent simplement par:
\[\Dsqleg{k}{M},\]
\noindent de sorte que la valeur de notre symbole ainsi généralisé, toujours égale soit à $+1$ soit à $-1$, n’indiquera plus, suivant ces deux cas, si $k$ est ou n’est pas résidu quadratique par rapport à $M$, et fera seulement connaître, si parmi les facteurs simples égaux ou inégaux de $M$, il y en a un nombre pair ou impair,%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{579}{XXXII}{559}\DHead{559}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}}%
\Folio{L0579}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0579}{559}}%
auxquels $k$ présente la dernière de ces deux relations. L’extension que nous venons d’indiquer, entièrement semblable à celle que M. \textsc{Jacobi} a proposée relativement au signe de \textsc{Legendre} et dont nous avons déjà fait un fréquent usage dans ce qui précède, donne lieu à plusieurs théorèmes analogues à ceux qui ont été démontrés dans le paragraphe précédent et faciles à déduire de ces derniers. On a d’abord évidemment les équations:
\begin{equation*}\tag*{($e$)}
\Dsqleg{k}{M}=\Dsqleg{l}{M},\quad \Dsqleg{kk'}{M}=\Dsqleg{k}{M}\Dsqleg{k'}{M},\quad \Dsqleg{k}{MM'}=\Dsqleg{k}{M}\Dsqleg{k}{M'},
\end{equation*}
qui supposent, la première, que $k$, toujours sans diviseur commun avec l’entier impair $M$, est tel qu’on ait $k\equiv l\Dmod{M}$, la seconde que $k$ et $k'$ sont premiers à $M$, et la troisième que $k$ est premier aux entiers impairs $M$ et $M'$.

Voici maintenant les équations analogues aux équations ($d$), ou pour mieux dire, d’une forme tout identique avec ces dernières:
\begin{equation*}\tag*{($f$)}
\Dsqleg{i}{A+Bi}=(-1)^{\frac{1}{4}(P-1)},\quad \Dsqleg{1+i}{A+Bi}=(-1)^{\frac{1}{8}((A+B)^2-1)},\quad \Dsqleg{\alpha+\beta i}{A+Bi}=\Dsqleg{A+Bi}{\alpha+\beta i}.
\end{equation*}
Dans ces équations $A+Bi$ et $\alpha+\beta i$ sont deux entiers complexes impairs quelconques premiers entre eux et pour lesquels les coefficients $B$ et $\beta$, toujours considérés comme pairs, peuvent se réduire à zéro. On a d’ailleurs $P=A^2+B^2$.

La première de ces équations coïncidant avec la première des équations ($d$) déjà établies, lorsque $A+Bi$ se réduit au nombre premier $a+bi$, on voit que pour s’assurer qu’elle a généralement lieu, tout se réduit à faire voir que, si on la suppose exacte pour un nombre quelconque $A+Bi$, elle ne cessera pas de subsister lorsque ce dernier vient à être remplacé par le produit:
\[(a+bi)(A+Bi)\]
que nous désignerons par $A'+B'i$. Nous avons donc à montrer que la troisième des équations:
\[\Dsqleg{i}{a+bi}=(-1)^{\frac{1}{4}(p-1)},\quad \Dsqleg{i}{A+Bi}=(-1)^{\frac{1}{4}(P-1)},\quad \Dsqleg{i}{A'+B'i}=(-1)^{\frac{1}{4}(P'-1)},\]
où l’on suppose $p=a^2+b^2$, $P'=A'^2+B'^2$, est une conséquence des deux premières. Il suffit évidemment pour cela de prouver que les deux entiers réels:
\[\tfrac{1}{4}(p-1)+\tfrac{1}{4}(P-1),\quad \tfrac{1}{4}(P'-1)\]
sont toujours de même espèce, c’est-à-dire tous les deux pairs ou tous les deux impairs. C’est ce qui résulte sur-le-champ de l’équation identique:
\[\tfrac{1}{4}(Pp-1)-\tfrac{1}{4}(p-1)-\tfrac{1}{4}(P-1)=\tfrac{1}{4}(P-1)(p-1)\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{580}{XXXII}{560}\DHead{560}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}}%
\Folio{L0580}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0580}{560}}%
\noindent dont le second membre est pair et même divisible par 4, $P$ et $p$ étant de la forme $4n+1$.

Le même moyen de démonstration peut s’appliquer à la seconde des équations ($f$), et l’on voit qu’il s’agira ainsi de démontrer que les deux nombres:
\[\tfrac{1}{8}((a+b)^2-1)+\tfrac{1}{8}((A+B)^2-1),\quad \tfrac{1}{8}((A'+B')^2-1)\]
sont toujours de même espèce. Observons pour cela qu’en vertu de l’équation identique:
\[\tfrac{1}{8}((rs)^2-1)-\tfrac{1}{8}(r^2-1)-\tfrac{1}{8}(s^2-1)=\tfrac{1}{8}(r^2-1)(s^2-1),\]
dont le second membre est pair, si $r$ et $s$ sont des entiers impairs, le premier des deux entiers que nous avons à considérer, est de même espèce que $\frac{1}{8}\{((a+b)(A+B))^2-1\}$. Mais, comme d’un autre côté deux carrés dont les racines diffèrent d’un multiple de 8, diffèrent eux-mêmes d’un multiple de 16, ce dernier est à son tour de même espèce que:
\[\tfrac{1}{8}\{((a+b)(A+B)-2Bb)^2-1\}=\tfrac{1}{8}\{(A'+B')^2-1\},\]
et l’assertion avancée se trouve établie.

La troisième des équations ($f$) est également très facile à obtenir. En effet, d’après l’hypothèse faite sur les entiers $A+Bi$, $\alpha+\beta i$, on peut les décomposer l’un et l’autre en facteurs simples ayant leurs parties réelles impaires. Soit $n$ l’un des facteurs de $A+Bi$, et $m$ l’un de ceux de $\alpha+\beta i$, on pourra, par l’emploi répété des deux dernières des équations ($e$), remplacer l’expression $\Dsqleg{\alpha+\beta i}{A+Bi}$ par un produit d’expressions de la forme $\Dsqleg{m}{n}$, où tout facteur $m$ doit être combiné avec tout facteur $n$. Si maintenant on remplace tout symbole $\Dsqleg{m}{n}$ par celui-ci: $\Dsqleg{n}{m}$ qui lui est équivalent en vertu de la troisième des équations ($d$), et que l’on effectue la multiplication au moyen des équations déjà citées, le premier membre de l’équation qu’il s’agit de vérifier, se trouvera identique au second.

Il reste à opérer d’une manière générale la réduction qui pour le cas particulier d’un nombre premier $a+bi$, peut s’obtenir au moyen des équations ($b$) et ($c$) du paragraphe précédent. Soit $A+Bi$ un entier impair quelconque ($B$ étant pair et pouvant se réduire à zéro) et $\alpha+\beta i$ un second entier, assujetti à la condition unique d’être premier à $A+Bi$; il s’agira de remplacer l’expression $\Dsqleg{\alpha+\beta i}{A+Bi}$ par des expressions analogues ne contenant que des entiers réels.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{581}{XXXII}{561}\DHead{561}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}\DSig{G. Lejeune Dirichlet’s Werke.}{71}}%
\Folio{L0581}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0581}{561}}%
Considérons d’abord le cas où $B$ s’évanouit, et celui où $A$ et $B$ n’ont pas de diviseur commun; nous verrons ensuite que le cas le plus général se réduit immédiatement à ceux-là. Relativement aux deux cas qui viennent d’être indiqués, on a respectivement:
\begin{equation*}\tag*{($g$)}
\Dsqleg{\alpha+\beta i}{A}=\Dleg{\alpha^2+\beta^2}{A},\quad \Dsqleg{\alpha+\beta i}{A+Bi}=\Dleg{A\alpha+B\beta}{P},
\end{equation*}
$P$ désignant pour abréger, dans la seconde de ces équations, le binôme $A^2+B^2$.

Pour démontrer la première, observons qu’on peut y considérer $A$ comme positif, les deux membres ne changeant pas lorsqu’on y remplace $A$ par $-A$. Cela posé, soit:
\[A=\mathrm{a}\mathrm{a}'\Ddots{4}\times pp'\Ddots{4},\]
$\mathrm{a}$, $\mathrm{a}'$, $\Ddots{3}$, $p$, $p'$, $\Ddots{3}$ désignant des nombres premiers réels et positifs, les premiers, $\mathrm{a}$, $\mathrm{a}'$, $\Ddots{3}$, de la forme $4n+3$, les seconds, $p$, $p'$, $\Ddots{3}$, de la forme $4n+1$. D’après l’équation ($b$), chacun des premiers donne une équation telle que:
\[\Dsqleg{\alpha+\beta i}{\mathrm{a}}=\Dleg{\alpha^2+\beta^2}{\mathrm{a}},\]
tandis que pour chacun des derniers, $p$ par exemple, qui peut se décomposer en deux facteurs premiers binômes $(a+bi)(a-bi)$, où $b$ est supposé pair, on a en vertu de l’équation ($c$):
\[\Dsqleg{\alpha+\beta i}{p}=\Dsqleg{\alpha+\beta i}{a+bi}\Dsqleg{\alpha+\beta i}{a-bi}=\Dleg{a\alpha+b\beta}{p}\Dleg{a\alpha-b\beta}{p}=\Dleg{a^2\alpha^2-b^2\beta^2}{p},\]
et par suite, puisque $-b^2\equiv a^2\Dmod{p}$:
\[\Dsqleg{\alpha+\beta i}{p}=\Dleg{a^2}{p}\Dleg{\alpha^2+\beta^2}{p}=\Dleg{\alpha^2+\beta^2}{p}.\]
Ces deux systèmes de relations étant multipliés entre eux, donnent la formule qu’il s’agissait d’établir.

Passons à la vérification de la seconde des équations précédentes ($g$).

Nous supposerons d’abord $\beta=0$, cas auquel celui où $\beta$ n’est pas zéro, se ramène facilement. Comme, par hypothèse, $A$ et $B$ n’ont pas de diviseur commun, on pourra poser:
\[A+Bi=(a+bi)(a'+b'i)\Ddots{3},\]
où les facteurs du second membre désignent des nombres premiers binômes, dans lesquels $b$, $b'$, $\Ddots{3}$ sont supposés pairs. L’équation ($c$) donne relativement au facteur $a+bi$:
\[\Dsqleg{\alpha}{a+bi}=\Dleg{a\alpha}{p}=\Dleg{\alpha}{p},\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{582}{XXXII}{562}\DHead{562}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}}%
\Folio{L0582}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0582}{562}}%
\noindent en posant pour abréger $a^2+b^2=p$. En faisant le produit de cette équation et des équations analogues, il viendra:
\[\Dsqleg{\alpha}{A+Bi}=\Dleg{\alpha}{pp'\Ddots{3}}=\Dleg{\alpha}{P}.\]
Or, l’équation qu’il s’agit de prouver se réduisant, par la supposition $\beta=0$, à celle-ci:
\[\Dsqleg{\alpha}{A+Bi}=\Dleg{A\alpha}{P}=\Dleg{A}{P}\Dleg{\alpha}{P},\]
nous n’avons plus qu’à démontrer qu’on a $\Dleg{A}{P}=1$. Mais, comme $A$ et $B$ sont premiers entre eux, il résulte de l’équation $A^2+B^2=P$ que $A$ et $P$ sont pareillement sans diviseur commun, de sorte que $\Dleg{P}{A}=1$, et par suite $\Dleg{A}{P}=1$.

Reste à considérer le cas où $\beta$ a une valeur différente de zéro. On cherchera alors un entier réel $s$ tel qu’on ait:
\[s\equiv\alpha+\beta i\Dmod{A+Bi},\]
dont l’existence suit de l’hypothèse admise sur les nombres $A$ et $B$. Cela fait, on aura:
\[\Dsqleg{\alpha+\beta i}{A+Bi}=\Dsqleg{s}{A+Bi}\]
et par suite, en vertu du cas déjà démontré:
\[\Dsqleg{\alpha+\beta i}{A+Bi}=\Dleg{As}{P}.\]
D’un autre côté, si l’on remplace la congruence précédente par deux équations équivalentes, on reconnaît sur-le-champ que $s$ satisfait à la condition:
\[As\equiv A\alpha+B\beta\Dmod{P}.\]
Cela étant, cette dernière congruence conduit à l’équation:
\[\Dleg{As}{P}=\Dleg{A\alpha+B\beta}{P},\]
dont la comparaison avec celle que nous avons obtenue plus haut, donne un résultat qui s’accorde avec la seconde des formules ($g$).

Il nous reste enfin à supposer l’entier impair $A+Bi$ tout-à-fait arbitraire, si ce n’est que nous considérons toujours $B$ comme pair, ce qui ne nuit en%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{583}{XXXII}{563}\DHead{563}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}\DSig{}{71\textsuperscript{*}}}%
\Folio{L0583}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0583}{563}}%
rien à la généralité. Soit $L$ le plus grand diviseur commun (réel) de $A$ et $B$, et posons:
\[A=A'L,\quad B=B'L,\quad A'^2+B'^2=P'.\]
L’expression $\Dsqleg{\alpha+\beta i}{A+Bi}$ dans laquelle $\alpha+\beta i$ n’est assujetti qu’à la seule condition d’être premier à $A+Bi$, se décomposera alors en deux facteurs:
\[\Dsqleg{\alpha+\beta i}{L},\quad \Dsqleg{\alpha+\beta i}{A'+B'i}\]
respectivement de même forme que les premiers membres des équations ($g$), et l’on aura en conséquence:
\begin{equation*}\tag*{($h$)}
\Dsqleg{\alpha+\beta i}{A+Bi}=\Dleg{\alpha^2+\beta^2}{L}\Dleg{A'\alpha+B'\beta}{P'}.
\end{equation*}

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 9.
\end{center}

Nous terminerons ce que nous avons à dire sur les résidus quadratiques, en considérant la congruence:
\begin{equation*}\tag*{(1)}
x^2\equiv k\Dmod{m},
\end{equation*}
où $k$ et $m$ sont des entiers complexes quelconques premiers entre eux, le second impair. Pour que cette congruence soit possible, il faut évidemment qu’elle puisse subsister par rapport à chacun des facteurs simples de $m$. Soient:
\[f,\quad f',\quad f'',\quad \Ddots{3}\]
les nombres premiers primaires inégaux qui divisent $m$ et soit $\mu$ leur nombre. Il faudra donc qu’on ait:
\begin{equation*}\tag*{(2)}
\Dsqleg{k}{f}=1,\quad \Dsqleg{k}{f'}=1,\quad \Dsqleg{k}{f''}=1,\quad \Ddots{3}
\end{equation*}

Je dis de plus que, ces conditions ayant lieu, la possibilité de la congruence s’ensuit et que le nombre de ses racines sera $2^{\mu}$, en considérant à l’ordinaire comme ne constituant qu’une seule racine, les entiers en nombre infini qui diffèrent les uns des autres de multiples du module $m$. Considérons d’abord la congruence $x^2\equiv k\Dmod{f^h}$, l’exposant étant un nombre positif quelconque. Si l’on y satisfait par la supposition de $x=\alpha$, et par suite par l’hypothèse plus générale de $x=\alpha+tf^h$, $t$ étant un entier arbitraire, il est facile d’en déduire une solution pour la congruence de même forme, mais relative au module%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{584}{XXXII}{564}\DHead{564}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}}%
\Folio{L0584}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0584}{564}}%
$f^{h+l}$ où l’on suppose $l\leqq h$. En effet, la substitution de l’expression de $x$ donnant:
\[\frac{x^2-k}{f^h}=\frac{\alpha^2-k}{f^h}+2\alpha t+t^2f^h,\]
où le premier terme du second membre est par hypothèse un entier, on voit que pour satisfaire à la congruence $x^2\equiv k\Dmod{f^{h+l}}$, il reste à faire en sorte qu’on ait $2\alpha t\equiv-\dfrac{\alpha^2-k}{f^h}\Dmod{f^l}$, ce qui est toujours possible, $\alpha$ et par suite $2\alpha$ étant évidemment premier au module. Comme on peut, par ce procédé, s’élever à des exposants de plus en plus grands, en partant de l’exposant $h=1$, on voit que la condition de possibilité de la congruence:
\[x^2\equiv k\Dmod{f^h},\]
quel que soit $h$, est celle qui se rapporte à $h=1$, consistant en ce que l’on doit avoir:
\[\Dsqleg{k}{f}=1.\]
Voyons maintenant quel est le nombre des racines de la congruence précédente. En considérant toujours $\alpha$ comme une de ses racines, on pourra lui donner la forme:
\[x^2-\alpha^2=(x+\alpha)(x-\alpha)\equiv0\Dmod{f^h}.\]
Or, $x+\alpha$ et $x-\alpha$ ne pouvant être simultanément divisibles par $f$, on voit qu’on ne peut satisfaire à cette dernière qu’en supposant:
\[x\equiv\alpha\quad\text{ou}\quad x\equiv-\alpha\Dmod{f^h},\]
ce qui ne donne que deux racines, qui seront toujours distinctes, leur différence $2\alpha$ n’étant pas divisible par $f$.

Si maintenant l’on observe qu’en posant $m=i^\varrho f^hf'^{h'}\Ddots{3}$, la congruence (1) est évidemment équivalente à ces congruences simultanées:
\[x^2\equiv k\Dmod{f^h},\quad x^2\equiv k\Dmod{f'^{h'}},\quad\Ddots{3},\]
dont chacune, en vertu de ce qui précède, admet deux racines distinctes de la forme $\pm\alpha$, on conclura facilement, d’après la remarque faite plus haut (\S. 5, IV.) que la congruence (1) admet elle-même $2^\mu$ racines distinctes, lorsque les conditions (2), nécessaires pour sa possibilité, sont toutes remplies. Il est bon d’ajouter que dans le cas où $m$ est de la forme $i^\varrho$, et où il n’y a aucune condition à remplir, le nombre des solutions de la congruence (1) est toujours exprimé par la formule $2^\mu$, car on a dans ce cas $\mu=0$.%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{585}{XXXII}{565}\DHead{565}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}}%
\Folio{L0585}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0585}{565}}%
\par\Needspace{9\baselineskip}%
\begin{center}
\textls{Théorèmes fondamentaux sur les formes quadratiques.}\\
\S. 10.
\end{center}

Avant d’entrer dans le sujet indiqué par le titre, il convient de faire une remarque nécessaire pour que l’exposition qu’on va lire, soit considérée sous son véritable point de vue. L’objet du présent Mémoire étant purement théorique, nous avons cherché à résoudre les questions que nous avions à traiter, par les considérations qui, théoriquement parlant, nous ont paru les plus simples, sans nous attacher à rendre les solutions propres au calcul numérique. Pour satisfaire à cette dernière condition, il faudrait entrer dans des développements assez étendus, qui ne présenteraient que très peu d’intérêt et ne seraient d’ailleurs d’aucune utilité pour l’objet de pure théorie que nous avons en vue. Limités comme nous venons de l’indiquer, les éléments de la théorie des formes quadratiques à coefficients et à indéterminées complexes peuvent être présentés dans un petit nombre de pages, si aux moyens déjà employés par les illustres géomètres qui ont fondé ou perfectionné la théorie analogue relative aux entiers réels, on ajoute quelques principes nouveaux, qui nous paraissent mériter l’attention des géomètres. Leur extrême fécondité ne sera toutefois mise dans tout son jour que par des recherches ultérieures que nous avons entreprises sur les formes des degrés supérieurs et que nous aurons à exposer plus tard.

Toute expression:
\begin{equation*}\tag*{(1)}
ax^2+2bxy+cy^2,
\end{equation*}
où $a$, $b$, $c$ sont des entiers complexes déterminés, et $x$, $y$ de pareils entiers indéterminés, est ce que nous appellerons une \textit{forme quadratique binaire} ou simplement une \textit{forme}, cette abréviation ne pouvant donner lieu ici à aucune ambiguïté. Il est essentiel de suivre un ordre fixe tant par rapport aux indéterminées $x$ et $y$, qui seront respectivement nommées la première et la seconde, que par rapport aux coefficients $a$, $b$, $c$, dont la désignation indiquera toujours la place que ces coefficients occupent dans l’expression que nous venons d’écrire.

Les propriétés de la forme (1) dépendant principalement du nombre $D$, donné par l’équation $D=b^2-ac$, ce nombre sera dit le \textit{déterminant} de la forme en question. Dans le cas particulier où $D$ est un carré, ce qui comprend la supposition de $D=0$, la forme se décompose évidemment en deux facteurs%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{586}{XXXII}{566}\DHead{566}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}}%
\Folio{L0586}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0586}{566}}%
linéaires à coefficients rationnels, en sorte que ses propriétés se déduisent facilement de celles bien connues des expressions de ce genre. C’est pourquoi nous ferons toujours abstraction de ce cas particulier. Sous cette restriction, les coefficients extrêmes $a$ et $c$ sont l’un et l’autre différents de zéro, d’où il suit que l’un d’entre eux, $c$ par exemple, peut se déduire sans indétermination de l’autre $a$, du coefficient moyen $b$ et du déterminant $D$, supposés connus, au moyen de la formule:
\[c=\frac{b^2-D}{a}.\]

Si dans la forme (1) on remplace les indéterminées $x$ et $y$ par de nouvelles indéterminées $x'$ et $y'$, liées aux premières par les équations:
\begin{equation*}\tag*{(2)}
x=\alpha x'+\beta y',\quad y=\gamma x'+\delta y',
\end{equation*}
où $\alpha$, $\beta$, $\gamma$, $\delta$ sont des entiers donnés, elle se changera en cette autre:
\begin{equation*}\tag*{(3)}
a'x'^2+2b'x'y'+c'y'^2,
\end{equation*}
où l’on a:
\begin{equation*}\tag*{(4)}
a'=a\alpha^2+2b\alpha\gamma+c\gamma^2,\quad b'=a\alpha\beta+b(\alpha\delta+\beta\gamma)+c\gamma\delta,\quad c'=a\beta^2+2b\beta\delta+c\delta^2,
\end{equation*}
et l’on dit alors que la nouvelle forme (3) est \textit{contenue} sous la forme primitive (1). En substituant les coefficients $a'$, $b'$, $c'$ de la forme (3) dans l’expression de son déterminant $D'$, il viendra:
\begin{equation*}\tag*{(5)}
D'=(\alpha\delta-\beta\gamma)^2D.
\end{equation*}
On voit ainsi qu’une forme contenue sous une autre a toujours un déterminant multiple de celui de cette dernière, et que le quotient de ces déterminants est un carré, d’où il suit que, pour que deux formes puissent se contenir mutuellement, il faut nécessairement que leurs déterminants soient ou égaux ou opposés.

Réciproquement, si les déterminants de deux formes telles que (1) et (3) sont égaux ou opposés, et qu’en outre la première contienne la seconde, je dis que celle-ci contiendra la première. Pour le prouver, remarquons que l’hypothèse $D'=\pm D$, comparée à l’équation (5), donne celle-ci:
\begin{equation*}\tag*{(6)}
\alpha\delta-\beta\gamma=i^\varrho,
\end{equation*}
les déterminants égaux à zéro étant toujours exclus. Si maintenant l’on résout les équations (2) par rapport à $x'$ et $y'$, on obtiendra les expressions:
\begin{equation*}\tag*{(7)}
x'=\frac{\delta}{i^\varrho}x-\frac{\beta}{i^\varrho}y,\quad y'=-\frac{\gamma}{i^\varrho}x+\frac{\alpha}{i^\varrho}y,
\end{equation*}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{587}{XXXII}{567}\DHead{567}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}}%
\Folio{L0587}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0587}{567}}%
\noindent dont les quatre coefficients sont entiers, et qui, étant introduites dans la forme (3), la feront évidemment coïncider avec la forme (1), ce qu’il s’agissait de prouver.

Deux formes dont chacune contient l’autre, sont dites \textit{équivalentes}. Quoique la relation mutuelle de deux formes, exprimée par cette désignation, puisse subsister aussi bien entre deux formes à déterminants opposés qu’entre deux formes dont les déterminants sont égaux, nous nous bornerons à considérer le dernier de ces deux cas. Il est en effet facile de voir que ces deux cas ne sont pas essentiellement différents, puisque, étant données deux formes qui répondent au premier, il suffit évidemment de multiplier les trois coefficients de l’une d’entre elles respectivement par $1$, $i$, $-1$, pour que le groupe des deux formes rentre dans le second de ces deux cas.

La définition de l’équivalence ainsi restreinte, donne encore lieu à une nouvelle subdivision qu’il est essentiel de prendre en considération. Comme on a $D'=D$, et par suite en vertu de l’équation (5):
\begin{equation*}\tag*{(8)}
\alpha\delta-\beta\gamma=\pm1=\varepsilon,
\end{equation*}
nous pouvons avoir égard au signe dont l’unité est précédée dans cette équation. Nous dirons désormais que la substitution donnée par les formules (2), et qui change la forme (1) dans la forme équivalente (3), est \textit{propre} ou \textit{impropre}, suivant que le signe supérieur ou le signe inférieur a lieu dans l’équation (8). Observons d’abord que la substitution inverse (7) qui sert à revenir de la forme (3) à la forme (1) et qui, pour le cas qui nous occupe, se réduit à poser:
\[x'=\frac{\delta}{\varepsilon}x-\frac{\beta}{\varepsilon}y,\quad y'=-\frac{\gamma}{\varepsilon}x+\frac{\alpha}{\varepsilon}y,\]
sera toujours de même nom que la substitution directe (2). Il suffit, pour s’en assurer, de remplacer dans l’expression (8) les entiers $\alpha$, $\beta$, $\gamma$, $\delta$ respectivement par $\dfrac{\delta}{\varepsilon}$, $-\dfrac{\beta}{\varepsilon}$, $-\dfrac{\gamma}{\varepsilon}$, $\dfrac{\alpha}{\varepsilon}$, ce qui changera cette expression en:
\[\frac{\alpha\delta-\beta\gamma}{\varepsilon^2}=\varepsilon.\]

Les deux substitutions étant de même nature quant à la distinction que nous venons de faire, on peut transporter la dénomination précédente au groupe des deux formes et appeler l’équivalence de ces formes propre ou impropre suivant que la valeur de $\varepsilon$, commune aux deux substitutions en question, est%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{588}{XXXII}{568}\DHead{568}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}}%
\Folio{L0588}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0588}{568}}%
$+1$ ou $-1$. Il n’est pas nécessaire pour notre objet de considérer l’équivalence impropre qui au reste se change toujours en équivalence propre, si dans l’une des formes on change le signe du coefficient moyen. En disant donc désormais que deux formes sont équivalentes, nous entendrons toujours qu’il s’agit de l’équivalence propre, ou autrement dit, qu’on peut passer de chacune de ces formes à l’autre, par une substitution telle que (2), où l’on a $\alpha\delta-\beta\gamma=1$. Pareillement, quand nous nous proposerons de découvrir toutes les transformations qui changent ces formes l’une dans l’autre, nous n’aurons en vue que celles qui satisfont à la condition précédente, et nous rejetterons toutes les transformations pour lesquelles on aurait $\alpha\delta-\beta\gamma=-1$. Comme dans ce qui va suivre, il sera le plus souvent inutile de désigner les indéterminées par des lettres particulières, nous conviendrons d’indiquer une forme telle que (1), ou une substitution telle que (2), par ces notations abrégées:
\[(a,\ b,\ c),\quad\begin{pmatrix}\alpha,&\beta\\\gamma,&\delta\end{pmatrix}.\]

La notion de l’équivalence ainsi que nous venons de la fixer, donne lieu à ces théorèmes très simples:

I. Toute forme est équivalente à elle-même, puisqu’il est évident qu’elle ne varie pas, si on lui applique la substitution $\bigl(\begin{smallmatrix}1,&0\\0,&1\end{smallmatrix}\bigr)$.

II. Deux formes qui équivalent à une troisième, sont équivalentes entre elles. En effet, si la forme $f$, supposée équivalente à $f'$, se transforme en celle-ci au moyen de la substitution $\bigl(\begin{smallmatrix}\alpha,&\beta\\\gamma,&\delta\end{smallmatrix}\bigr)$, et si $f'$ devient à son tour identique avec $f''$, au moyen de la substitution $\bigl(\begin{smallmatrix}\alpha',&\beta'\\\gamma',&\delta'\end{smallmatrix}\bigr)$, on passera évidemment de $f$ à $f''$, en faisant usage de la substitution unique $\bigl(\begin{smallmatrix}\alpha'',&\beta''\\\gamma'',&\delta''\end{smallmatrix}\bigr)$, où l’on a:
\begin{align*}
\alpha''&=\alpha\alpha'+\beta\gamma', &\quad \beta''&=\alpha\beta'+\beta\delta',\\
\gamma''&=\gamma\alpha'+\delta\gamma', &\quad \delta''&=\gamma\beta'+\delta\delta',
\end{align*}
et il ne reste plus qu’à prouver qu’on a $\alpha''\delta''-\beta''\gamma''=1$. Mais cette équation résulte sur-le-champ de l’équation identique:
\[\alpha''\delta''-\beta''\gamma''=(\alpha\delta-\beta\gamma)(\alpha'\delta'-\beta'\gamma'),\]
où l’on a par hypothèse, $\alpha\delta-\beta\gamma=1$ et $\alpha'\delta'-\beta'\gamma'=1$.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{589}{XXXII}{569}\DHead{569}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}\DSig{G. Lejeune Dirichlet’s Werke.}{72}}%
\Folio{L0589}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0589}{569}}%
La substitution $\bigl(\begin{smallmatrix}\alpha'',&\beta''\\\gamma'',&\delta''\end{smallmatrix}\bigr)$, qui produit le même effet que les deux substitutions $\bigl(\begin{smallmatrix}\alpha,&\beta\\\gamma,&\delta\end{smallmatrix}\bigr)$, $\bigl(\begin{smallmatrix}\alpha',&\beta'\\\gamma',&\delta'\end{smallmatrix}\bigr)$, employées l’une après l’autre, peut s’appeler convenablement une \textit{substitution composée}, où il importe de remarquer que l’ordre des substitutions composantes ne peut pas être interverti.

III. Deux formes $(a, b, c)$ et $(a', b', c')$ étant supposées équivalentes, le plus grand diviseur commun des entiers $a$, $b$, $c$ est le même que celui des entiers $a'$, $b'$, $c'$, et la même égalité subsiste entre les deux groupes $a$, $2b$, $c$ et $a'$, $2b'$, $c'$.

En effet l’équivalence admise supposant une transformation telle que (2), et par suite les équations (4), on voit immédiatement que tout diviseur commun de $a$, $b$, $c$ divise aussi $a'$, $b'$, $c'$, et l’on arrive à un résultat semblable relativement aux groupes $a$, $2b$, $c$ et $a'$, $2b'$, $c'$, si préalablement on suppose les deux membres de la seconde des équations (4) multipliés par 2. Un raisonnement analogue pouvant se faire en sens inverse, la proposition énoncée se trouve établie.

Nous observerons qu’il serait inutile de considérer des formes $(a, b, c)$ pour lesquelles le plus grand diviseur commun $\sigma$ de leurs coefficients $a$, $b$, $c$ différerait de l’unité, puisque de pareilles formes ne sont évidemment que des formes du déterminant $\frac{D}{\sigma^2}$, affectées du facteur entier $\sigma$. Nous supposerons donc toujours $a$, $b$, $c$ libres de tout diviseur commun; cela étant, le plus grand diviseur commun de $a$, $2b$, $c$, que nous désignerons constamment par $\omega$, ne peut avoir que l’une des trois valeurs 1, $1+i$ ou 2, ce qui donne lieu à diviser les formes quadratiques en trois \textit{espèces} appelées, suivant l’ordre des cas énoncés, la \textit{première}, la \textit{seconde} ou la \textit{troisième}, de sorte que des formes équivalentes sont toujours de même espèce.

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 11.
\end{center}

Relativement à l’équivalence des formes, il se présente deux questions principales à résoudre. Étant données deux formes ayant le même déterminant et appartenant à la même espèce, on peut demander 1\textsuperscript{o} si ces formes sont équivalentes ou non, et l’équivalence supposée reconnue, on peut se proposer 2\textsuperscript{o} d’assigner toutes les substitutions par lesquelles ces formes se transforment%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{590}{XXXII}{570}\DHead{570}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}}%
\Folio{L0590}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0590}{570}}%
l’une dans l’autre. Nous ne sommes pas pour le moment en mesure d’aborder la première de ces deux questions; mais nous pouvons traiter dès à présent la seconde, en la posant comme il suit:

\begingroup\leftskip=2.2em\noindent „Étant données deux formes équivalentes ainsi qu’une transformation de la première dans la seconde, trouver toutes les transformations qui produisent le même effet.“\par\endgroup

I. La question énoncée peut se réduire à une autre plus simple et qui n’est au fond qu’une question particulière, mais de même nature que la proposée. Cette question particulière consiste à assigner toutes les substitutions par lesquelles une forme donnée se change en elle-même ou, autrement dit, reste invariable quant à ses coefficients. Pour le prouver, soit:
\begin{equation*}
\begin{pmatrix}\alpha,&\beta\\\gamma,&\delta\end{pmatrix}
\tag*{(1)}
\end{equation*}
la substitution donnée par laquelle la première $f$ des formes données se change dans la seconde $f'$. Si maintenant l’on désigne par:
\begin{equation*}
\begin{pmatrix}\lambda,&\mu\\\nu,&\varrho\end{pmatrix}
\tag*{(2)}
\end{equation*}
une substitution quelconque qui change en elle-même la forme $f$, il résulte du paragraphe précédent (II.), que par la substitution composée des précédentes, rangées dans l’ordre (2), (1):
\begin{equation*}
\begin{pmatrix}\alpha',&\beta'\\\gamma',&\delta'\end{pmatrix}
\tag*{(3)}
\end{equation*}
où l’on a:
\begin{equation*}
\left\{\begin{aligned}
\alpha'&=\alpha\lambda+\gamma\mu, & \beta'&=\beta\lambda+\delta\mu,\\
\gamma'&=\alpha\nu+\gamma\varrho, & \delta'&=\beta\nu+\delta\varrho,
\end{aligned}\right.
\tag*{(4)}
\end{equation*}
$f$ se change en $f'$. Cela posé, je dis que, si dans les équations (4) on introduit successivement toutes les substitutions (2), on obtiendra toutes les transformations possibles de $f$ en $f'$, et de plus que chacune d’entre elles ne se présentera ainsi qu’une seule fois. Pour prouver d’abord ce dernier point, il suffit d’observer que les équations (4), en y considérant $\lambda$, $\mu$, $\nu$, $\varrho$ comme des inconnues, donnent ces valeurs complètement déterminées:
\begin{align*}
\lambda&=\delta\alpha'-\gamma\beta', & \mu&=\alpha\beta'-\beta\alpha',\\
\nu&=\delta\gamma'-\gamma\delta', & \varrho&=\alpha\delta'-\beta\gamma'.
\end{align*}
Reste à faire voir qu’il n’existe aucune transformation $\bigl(\begin{smallmatrix}\alpha',&\beta'\\\gamma',&\delta'\end{smallmatrix}\bigr)$ de $f$ en $f'$, qui%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{591}{XXXII}{571}\DHead{571}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}\DSig{}{72\textsuperscript{*}}}%
\Folio{L0591}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0591}{571}}%
ne soit contenue dans les formules (4), en y considérant $\lambda$, $\mu$, $\nu$, $\varrho$ généralement comme les coefficients des substitutions (2) définies plus haut.

Comme la résolution des équations en question a donné des valeurs entières, et que d’un autre côté, on conclut de l’équation identique:
\[
(\lambda\varrho-\mu\nu)(\alpha\delta-\beta\gamma)=\alpha'\delta'-\beta'\gamma',
\]
combinée avec celles-ci:
\[
\alpha\delta-\beta\gamma=1,\quad \alpha'\delta'-\beta'\gamma'=1,
\]
que l’on a aussi $\lambda\varrho-\mu\nu=1$, tout revient évidemment à s’assurer que la substitution $\bigl(\begin{smallmatrix}\lambda,&\mu\\\nu,&\varrho\end{smallmatrix}\bigr)$ formée avec les entiers $\lambda$, $\mu$, $\nu$, $\varrho$, donnés par la résolution effectuée, est en effet l’une de celles qui changent la forme $f$ en elle-même. Désignant pour un instant par $\chi$ la forme encore inconnue dans laquelle $f$ se transforme par la substitution dont il s’agit, on voit d’abord que $\chi$ devient $f'$ au moyen de la substitution $\bigl(\begin{smallmatrix}\alpha,&\beta\\\gamma,&\delta\end{smallmatrix}\bigr)$, et que par suite $f'$ se change en $\chi$ au moyen de la substitution inverse $\bigl(\begin{smallmatrix}\delta,&-\beta\\-\gamma,&\alpha\end{smallmatrix}\bigr)$. Mais d’un autre côté, cette dernière change aussi $f'$ en $f$, d’où il suit qu’on a $f=\chi$, ce qu’il s’agissait de prouver.

II. Tout se réduit donc à découvrir toutes les substitutions $\bigl(\begin{smallmatrix}\lambda,&\mu\\\nu,&\varrho\end{smallmatrix}\bigr)$ par lesquelles la forme donnée $f=(a, b, c)$ se change en elle-même. Pour résoudre cette question, il s’agira d’assigner toutes les valeurs entières $\lambda$, $\mu$, $\nu$, $\varrho$ telles qu’en remplaçant dans l’expression:
\[
ax^2+2bxy+cy^2,
\]
ou ce qui revient au même, $a$ différant de zéro, dans celle-ci:
\[
a(ax^2+2bxy+cy^2),
\]
$x$ et $y$ respectivement par $\lambda x+\mu y$ et $\nu x+\varrho y$, cette expression reste identiquement la même. Nous ferons d’abord abstraction de la condition $\lambda\varrho-\mu\nu=1$, toujours exigée dans les transformations que nous employons, et de plus nous considérerons $\lambda$, $\mu$, $\nu$, $\varrho$ comme susceptibles de valeurs rationnelles quelconques. La question ainsi généralisée une fois résolue, il sera facile d’avoir égard aux conditions jusque-là négligées.

L’expression dont il s’agit, se décompose en ces deux facteurs linéaires:
\[
(ax+(b+\sqrt{D})y),\quad (ax+(b-\sqrt{D})y),
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{592}{XXXII}{572}\DHead{572}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}}%
\Folio{L0592}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0592}{572}}%
\noindent où nous entendons par $\sqrt{D}$ une valeur déterminée, mais qui peut être arbitrairement choisie parmi les deux valeurs opposées que comporte généralement un radical carré. La substitution indiquée change le produit précédent en celui-ci:
\[
[(a\lambda+b\nu+\nu\sqrt{D})x+(a\mu+b\varrho+\varrho\sqrt{D})y][(a\lambda+b\nu-\nu\sqrt{D})x+(a\mu+b\varrho-\varrho\sqrt{D})y].
\]
Désignant pour un instant les huit coefficients de $x$ et $y$ par des lettres particulières, en posant:
\[
p=a,\quad q=b+\sqrt{D},\quad \Ddots{3},\quad p'=a\lambda+b\nu+\nu\sqrt{D},\quad q'=a\mu+b\varrho+\varrho\sqrt{D},\quad \Ddots{3}
\]
l’égalité qu’il s’agit d’établir entre ces deux produits, s’écrira ainsi:
\[
(px+qy)(rx+sy)=(p'x+q'y)(r'x+s'y).
\]
Or, les quatre constantes $p$, $q$, $r$, $s$ données étant évidemment toutes différentes de zéro, les conditions nécessaires et suffisantes pour l’identité de ces deux expressions exigent évidemment qu’on ait 1\textsuperscript{o} $\frac{p'r'}{pr}=1$, et en outre 2\textsuperscript{o} l’un ou l’autre de ces deux systèmes d’équations:
\[
\frac{p'}{p}=\frac{q'}{q},\quad \frac{r'}{r}=\frac{s'}{s};\quad \frac{r'}{p}=\frac{s'}{q},\quad \frac{p'}{r}=\frac{q'}{s}.
\]
Si maintenant, suivant qu’il s’agit du premier ou du second cas, on pose:
\[
\frac{p'}{p}=\varphi+\psi\sqrt{D},\quad\text{ou}\quad \frac{r'}{p}=\varphi+\psi\sqrt{D},
\]
où nous supposons $\varphi$ et $\psi$ rationnels, ce qui est permis, les coefficients $p$, $q$, \Ddots{3} ne renfermant que la seule irrationnelle $\sqrt{D}$, on aura respectivement:
\[
\frac{r'}{r}=\varphi-\psi\sqrt{D},\quad\text{ou}\quad \frac{p'}{r}=\varphi-\psi\sqrt{D},
\]
et l’équation $\frac{p'r'}{pr}=1$, commune aux deux cas, prendra la forme:
\begin{equation*}
\varphi^2-D\psi^2=1.
\tag*{(5)}
\end{equation*}
Quant à l’autre condition, exprimée par deux équations, il suffit d’écrire pour l’un et l’autre cas, la première de ces deux équations, celle-ci comprenant virtuellement la seconde qui n’en diffère que par le signe du radical.

On aura donc suivant les deux cas:
\[
\frac{a\lambda+b\nu+\nu\sqrt{D}}{a}=\frac{a\mu+b\varrho+\varrho\sqrt{D}}{b+\sqrt{D}}=\varphi+\psi\sqrt{D},
\]
ou:
\[
\frac{a\lambda+b\nu-\nu\sqrt{D}}{a}=\frac{a\mu+b\varrho-\varrho\sqrt{D}}{b+\sqrt{D}}=\varphi+\psi\sqrt{D}.
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{593}{XXXII}{573}\DHead{573}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}}%
\Folio{L0593}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0593}{573}}%
\noindent En égalant séparément dans ces formules les parties rationnelles et les coefficients de $\sqrt{D}$, et résolvant ensuite les équations que l’on obtient ainsi, par rapport à $\lambda$, $\mu$, $\nu$, $\varrho$, on trouve sans indétermination et suivant les deux cas:
\[
\begin{array}{l@{\qquad}l|l@{\qquad}l}
\lambda=\varphi-b\psi, & \mu=-c\psi, & \lambda=\varphi+b\psi, & \mu=\dfrac{2b}{a}\varphi+\dfrac{b^2+D}{a}\psi,\\[1.5ex]
\nu=a\psi, & \varrho=\varphi+b\psi, & \nu=-a\psi, & \varrho=-\varphi-b\psi.
\end{array}
\]
On voit donc que toutes les valeurs rationnelles $\lambda$, $\mu$, $\nu$, $\varrho$ qui satisfont à la condition d’invariabilité exigée, sont données par ces deux systèmes de formules très simples, où $\varphi$ et $\psi$ désignent généralement toutes les valeurs rationnelles simultanées compatibles avec l’équation (5).

Il s’agit maintenant d’avoir égard aux conditions que nous avons négligées, et dont l’une est exprimée par l’équation $\lambda\varrho-\mu\nu=1$. La substitution des expressions précédentes montre, par un calcul très simple, que le premier système y satisfait, tandis que relativement au second, on trouve $\lambda\varrho-\mu\nu=-1$. Ce dernier devant ainsi être rejeté, il ne reste plus qu’à examiner sous quelles conditions les expressions de $\lambda$, $\mu$, $\nu$, $\varrho$, données par le premier système, sont entières. Il est facile de voir que cela exige que les produits $\omega\varphi$, $\omega\psi$ ($\omega$ désignant toujours le plus grand diviseur commun de $a$, $2b$, $c$) soient des entiers. En effet, comme des équations précédentes on conclut facilement:
\[
\nu=\frac{a}{\omega}\omega\psi,\quad \varrho-\lambda=\frac{2b}{\omega}\omega\psi,\quad -\mu=\frac{c}{\omega}\omega\psi,
\]
on voit que, si le produit $\omega\psi$, réduit à sa plus simple expression, avait un dénominateur autre que l’unité, ce dénominateur serait diviseur commun des entiers $\frac{a}{\omega}$, $\frac{2b}{\omega}$, $\frac{c}{\omega}$, qui n’admettent pas de pareil diviseur. La conclusion obtenue pour $\omega\psi$, s’étend à $\omega\varphi$, au moyen de l’équation $\omega\varphi=\omega\lambda+b\omega\psi$. Mais la réciproque a également lieu, et il est facile de s’assurer que, si l’on fait usage de valeurs de $\varphi$ et $\psi$, telles que $\varphi=\frac{t}{\omega}$, $\psi=\frac{u}{\omega}$, où $t$ et $u$ sont des entiers, et satisfaisant à l’équation (5), il en résultera des valeurs entières pour $\lambda$, $\mu$, $\nu$, $\varrho$. Pour le voir, substituons ces expressions dans les équations obtenues plus haut; il viendra ainsi:
\begin{gather*}
t^2-Du^2=\omega^2,
\tag*{(6)}\\
\lambda=\frac{t-bu}{\omega},\quad \mu=-\frac{cu}{\omega},\quad \nu=\frac{au}{\omega},\quad \varrho=\frac{t+bu}{\omega}.
\tag*{(7)}
\end{gather*}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{594}{XXXII}{574}\DHead{574}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}}%
\Folio{L0594}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0594}{574}}%
\noindent Relativement à $\mu$ et $\nu$ il n’y a rien à prouver, $a$ et $c$ étant divisibles par $\omega$. Quant à $\lambda$ et $\varrho$, comme leur différence $\varrho-\lambda=\frac{2bu}{\omega}$ est évidemment un entier, tout revient à faire voir que l’une des expressions $\frac{t+bu}{\omega}$, $\frac{t-bu}{\omega}$ est pareillement un entier. Mais de l’équation à laquelle $t$ et $u$ sont supposés satisfaire, mise sous la forme:
\[\frac{(t+bu)(t-bu)}{\omega^2}=1-\frac{ac}{\omega^2}u^2,\]
on conclut que le produit des deux facteurs $t+bu$ et $t-bu$ est un multiple de $\omega^2$, d’où et de ce que $\omega$ ne renferme pas plusieurs nombres premiers différents, il suit que l’un au moins des deux facteurs est divisible par $\omega$, ce qu’il s’agissait de faire voir. Les formules (7), en y substituant successivement toutes les solutions entières de l’équation (6), donneront donc toutes les transformations $\bigl(\begin{smallmatrix}\lambda,&\mu\\\nu,&\varrho\end{smallmatrix}\bigr)$ de la forme $(a, b, c)$ en elle-même, et il est d’ailleurs évident que chacune de ces transformations ne se présentera qu’une seule fois, car on voit par les deux premières des formules en question qu’à des valeurs déterminées $\lambda$ et $\mu$ répondent toujours des valeurs également déterminées pour $t$ et $u$.

\textit{Remarque.} L’analyse qui vient de nous conduire de la manière la plus simple à la solution de la question proposée, a en outre l’avantage de montrer clairement ce qui distingue les transformations propres, les seules que nous ayons à considérer, de celles qu’on appelle impropres. On voit en effet que, s’il s’agit des transformations d’une forme en elle-même, les premières sont celles pour lesquelles les deux expressions linéaires dont la forme donnée peut être considérée comme le produit, restent l’une et l’autre invariables, abstraction faite des facteurs constants qu’elles acquièrent; tandis que les transformations impropres qui n’existent toutefois que pour des formes d’une nature particulière et répondent alors au second des deux systèmes d’équations obtenus plus haut, ont pour effet d’échanger entre elles les deux expressions linéaires dont il s’agit. La même remarque s’étend aux substitutions qui ne reproduisent pas la forme donnée, et la changent au contraire en une autre équivalente, mais distincte. En combinant ce qui précède avec le résultat du numéro précédent, il est facile de s’assurer que, si après avoir décomposé en facteurs linéaires la forme primitive et celle qui en dérive, on considère comme correspondants ceux de leurs facteurs qui contiennent le radical $\sqrt{D}$ avec le même signe, toute transformation%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{595}{XXXII}{575}\DHead{575}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}}%
\Folio{L0595}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0595}{575}}%
de la première dans la seconde sera propre ou impropre, suivant que les facteurs linéaires se changent en leurs correspondants ou non.

III. Si maintenant nous substituons les expressions (7) dans les équations (4), ces dernières prendront la forme:
\begin{align*}
\alpha'&=\frac{\alpha t-(b\alpha+c\gamma)u}{\omega}, & \beta'&=\frac{\beta t-(b\beta+c\delta)u}{\omega},\\
\gamma'&=\frac{\gamma t+(a\alpha+b\gamma)u}{\omega}, & \delta'&=\frac{\delta t+(a\beta+b\delta)u}{\omega}.
\end{align*}
Au moyen de ces équations, on pourra donc, une première transformation $\bigl(\begin{smallmatrix}\alpha,&\beta\\\gamma,&\delta\end{smallmatrix}\bigr)$ d’une forme $(a,\ b,\ c)$ en une autre $(a',\ b',\ c')$ équivalente étant donnée, en déduire toutes les transformations possibles, en supposant d’ailleurs que la solution complète de l’équation (6) soit également connue.

\par\Needspace{6\baselineskip}%
\begin{center}
\S.~12.
\end{center}

Lorsque la forme:
\begin{equation*}\tag*{(1)}
ax^2+2bxy+cy^2,
\end{equation*}
dont nous désignerons le déterminant par $D$, et dont nous considérerons d’abord les coefficients $a$, $b$, $c$ comme susceptibles d’un diviseur commun quelconque, obtient une valeur déterminée $m$, en y attribuant des valeurs particulières $r$ et $s$ aux indéterminées $x$ et $y$, nous dirons que l’entier $m$ est \textit{représenté} par la forme donnée. Nous supposerons toujours, si nous n’avertissons expressément du contraire, que les entiers déterminés $r$ et $s$ sont premiers entre eux. Sous cette restriction, $m$ diffère toujours de zéro; car il est facile de voir que l’hypothèse de $m=0$ suppose $r=0$, $s=0$, valeurs dont un nombre quelconque est diviseur commun. Il s’agit maintenant de déduire les conséquences qui résultent d’une représentation telle que nous venons de la définir. On voit tout d’abord que, si l’on choisit deux entiers $\varrho$ et $\sigma$ qui satisfassent à l’équation:
\begin{equation*}\tag*{(2)}
r\sigma-s\varrho=1,
\end{equation*}
évidemment résoluble, et que l’on applique ensuite la substitution $\bigl(\begin{smallmatrix}r,&\varrho\\s,&\sigma\end{smallmatrix}\bigr)$ à la forme (1), elle se changera en cette autre équivalente:
\begin{equation*}\tag*{(3)}
\left(m,\ n,\ \frac{n^2-D}{m}\right),
\end{equation*}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{596}{XXXII}{576}\DHead{576}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}}%
\Folio{L0596}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0596}{576}}%
\noindent où:
\begin{equation*}\tag*{(4)}
m=ar^2+2brs+cs^2,\qquad\qquad\text{(5)}\quad n=ar\varrho+b(r\sigma+s\varrho)+cs\sigma.
\end{equation*}
Le troisième coefficient de la forme (3) étant entier, on conclut que $n$ satisfait à la congruence:
\begin{equation*}\tag*{(6)}
z^2\equiv D\Dmod{m}.
\end{equation*}

On voit donc qu’une condition nécessaire, quoique nullement suffisante, pour que $m$ puisse être représenté par la forme (1), consiste en ce que $D$ doit être résidu quadratique relativement au module $m$, et que d’une représentation supposée connue, on peut toujours déduire une racine $n$ de la congruence (6), en substituant une solution quelconque de l’équation (2) dans la formule (5). Comme l’équation (2) admet toujours une infinité de solutions, il est naturel de rechercher comment $n$ varie, lorsqu’on passe d’une de ces solutions à une autre. Pour y parvenir, soit $\varrho_0$, $\sigma_0$ une solution particulière et soit $n_0$ la valeur correspondante de $n$; si maintenant l’on introduit dans la formule (5) la solution générale $\varrho=\varrho_0+r\xi$, $\sigma=\sigma_0+s\xi$, où $\xi$ désigne un entier complexe arbitraire, on aura pour la valeur générale de $n$:
\[n=n_0+m\xi,\]
d’où l’on conclut que les valeurs en nombre infini dont $n$ est susceptible, forment une racine unique de la congruence (6), puisqu’elles sont toutes congrues entre elles suivant le module $m$, et l’on doit ajouter que l’arbitraire $\xi$ peut toujours être choisie de manière à faire coïncider $n$ avec l’une quelconque des valeurs en nombre infini, que l’on peut considérer comme autant d’expressions différentes d’une même racine de la congruence en question.

Cela étant, nous dirons désormais d’une manière abrégée, que la représentation de l’entier $m$ par la forme (1), pour laquelle on a $x=r$, $y=s$, \textit{appartient à la valeur $n$ de l’expression $\sqrt{D}$}$\Dmod{m}$, que l’on déduit de l’équation (5), en y substituant deux quelconques des entiers $\varrho$ et $\sigma$ qui satisfont à l’équation (2).

La conclusion que nous venons d’obtenir et qui consiste en ce que la représentation $x=r$, $y=s$, appartenant à la valeur $n$ de $\sqrt{D}\Dmod{m}$, a toujours pour conséquence l’équivalence des formes (1) et (3), a également lieu en sens inverse. En effet si, supposant l’équivalence de ces dernières, nous%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{597}{XXXII}{577}\DHead{577}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}\DSig{G. Lejeune Dirichlet’s Werke.}{73}}%
\Folio{L0597}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0597}{577}}%
désignons par $\bigl(\begin{smallmatrix}r,&\varrho\\s,&\sigma\end{smallmatrix}\bigr)$ l’une quelconque des substitutions par lesquelles la première se change dans la seconde, nous aurons évidemment les équations (2), (4) et (5), dont la seconde fournit une représentation qui, en vertu des deux autres, appartient évidemment à la valeur $n$ de $\sqrt{D}\Dmod{m}$. Je dis de plus qu’il n’y a aucune représentation satisfaisant à la condition exigée, qui ne puisse s’obtenir ainsi au moyen d’une transformation de la forme (1) en (3), et que chaque représentation se présentera une seule fois, c’est-à-dire qu’elle proviendra toujours d’une transformation unique et déterminée. Pour prouver d’abord le premier point, remarquons qu’en vertu de la définition même de la valeur $n$ à laquelle une représentation est dite appartenir, supposer l’existence d’une telle représentation pour l’entier $m$, c’est supposer les équations (4), (2) et (5), desquelles il résulte sur-le-champ que la forme (1), au moyen de la substitution $\bigl(\begin{smallmatrix}r,&\varrho\\s,&\sigma\end{smallmatrix}\bigr)$, se change en une autre du même déterminant $D$, et dont les deux premiers coefficients sont $m$ et $n$. On conclut de là que le troisième coefficient est $\frac{n^2-D}{m}$, et que la substitution indiquée est en effet l’une de celles par lesquelles la forme (1) se change en (3). Quant au second point, il est évident que pour l’établir, on n’a qu’à faire voir que les deux équations (2) et (5), en y considérant $r$ et $s$ comme donnés, ne sauraient être satisfaites par plus d’un couple de valeurs de $\varrho$ et de $\sigma$. Mais cela est manifeste, puisque les équations dont il s’agit, étant résolues, donnent ces valeurs complètement déterminées:
\[\varrho=\frac{(n-b)r-cs}{m},\quad \sigma=\frac{ar+(n+b)s}{m}.\]

On voit par ce qui précède, que pour que l’entier $m$ puisse être représenté par la forme (1) de manière que ces représentations appartiennent à une valeur donnée $n$ de l’expression $\sqrt{D}\Dmod{m}$, il faut et il suffit que les formes (1) et (3) soient équivalentes entre elles. Cette condition supposée remplie, on n’aura plus qu’à chercher toutes les substitutions $\bigl(\begin{smallmatrix}r,&\varrho\\s,&\sigma\end{smallmatrix}\bigr)$ par lesquelles la forme (1) se change en (3), et l’on posera $x=r$, $y=s$. Or, les substitutions dont il s’agit ayant été exprimées dans le paragraphe précédent en fonction de l’une quelconque d’entre elles, on en conclut, si nous revenons maintenant à l’hypothèse que les coefficients de la forme (1) n’ont pas de%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{598}{XXXII}{578}\DHead{578}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}}%
\Folio{L0598}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0598}{578}}%
diviseur commun, que les représentations cherchées sont toutes comprises dans ces deux équations:
\[x=\frac{\alpha t-(b\alpha+c\gamma)u}{\omega},\quad y=\frac{\gamma t+(a\alpha+b\gamma)u}{\omega},\]
où $\alpha$, $\gamma$ appartiennent à une substitution $\bigl(\begin{smallmatrix}\alpha,&\beta\\\gamma,&\delta\end{smallmatrix}\bigr)$ arbitrairement choisie parmi celles qui transforment la forme (1) en (3), et où $t$ et $u$ satisfont généralement à l’équation $t^2-Du^2=\omega^2$. Il est bon de remarquer que le résultat est maintenant tout-à-fait indépendant de la forme (3) que nous avons eu à considérer pour l’obtenir. En effet, comme $x=\alpha$, $y=\gamma$ est évidemment une représentation particulière comprise dans les formules précédentes et qui s’en déduit en supposant $t=\omega$, $u=0$, on peut l’énoncer en disant que les équations que nous venons d’obtenir, expriment toutes les représentations appartenant à une même valeur de $\sqrt{D}\Dmod{m}$, en fonction de l’une quelconque d’entre elles.

\par\Needspace{6\baselineskip}%
\begin{center}
\S.~13.
\end{center}

Les questions que nous avons traitées dans les paragraphes précédents, s’étant trouvées dépendre de la solution de l’équation indéterminée:
\[t^2-Du^2=\omega^2,\]
il est temps de nous occuper de cette dernière. Mais pour ne pas donner une étendue démesurée au présent Mémoire, nous considérerons exclusivement le cas où $\omega=1$, cas qui est celui des formes de première espèce; et nous laisserons au lecteur qui voudrait s’exercer sur ces matières, le soin de chercher les modifications assez légères qu’il faudrait apporter aux recherches suivantes pour les rendre applicables aux formes des deux autres espèces.

La théorie de l’équation:
\[t^2-Du^2=1\]
peut se déduire d’un lemme dont voici l’énoncé:

\begin{quote}
„$a$ désignant un nombre complexe irrationnel donné, on pourra toujours trouver une infinité d’entiers complexes simultanés $x$ et $y$, tels qu’on ait:
\[N(x-ay)<\frac{4}{N(y)}\,.\text{“}\]
\end{quote}

\noindent Observons d’abord que, si l’on satisfait à la condition du lemme par le système%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{599}{XXXII}{579}\DHead{579}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}\DSig{}{73\textsuperscript{*}}}%
\Folio{L0599}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0599}{579}}%
$x$, $y$, on y satisfera aussi par $i^\varrho x$, $i^\varrho y$. Comme dans l’application que nous aurons à faire du lemme, il importe de ne pas employer simultanément des systèmes dérivant ainsi l’un de l’autre, nous éviterons cet inconvénient, en ne considérant deux systèmes comme distincts qu’autant que les valeurs de $N(x-ay)$ qui s’y rapportent, sont différentes entre elles. Il est en effet évident que pour deux systèmes comme ceux dont il vient d’être question, l’expression $N(x-ay)$ a toujours la même valeur. On voit encore que la condition du lemme se trouve remplie lorsque, $x$ étant quelconque, on a $y=0$; mais nous ferons pareillement abstraction de ce cas, de sorte que $x-ay$ aura toujours une valeur irrationnelle et par conséquent différente de zéro.

Pour démontrer notre lemme, commençons par faire voir qu’on peut toujours trouver deux entiers $x$ et $y$, qui satisfaisant à l’inégalité proposée, soient en outre tels que l’on ait:
\[
N(x-ay)<A,
\]
$A$ désignant une quantité positive arbitrairement choisie. Soit à cet effet $n$ un entier positif pour lequel on ait $A>\frac{1}{2n^2}$, et désignons par $\eta$ l’un quelconque des entiers complexes dont les deux parties, et j’entends par là la partie réelle et le coefficient de $i$ qui entrent dans une expression complexe quelconque, soient comprises dans la suite:
\[
-n,\quad -(n-1),\quad \Ddots{3},\quad -1,\quad 0,\quad +1,\quad \Ddots{3},\quad n-1,\quad n.
\]
Relativement à chacun des entiers $\eta$ dont le nombre est évidemment égal à $(2n+1)^2$, déterminons l’entier correspondant $\xi$ tel que les deux parties de l’expression:
\[
\xi-a\eta
\]
obtiennent des valeurs non-négatives et inférieures à l’unité. Cela supposé, il est évident que, si l’on désigne par:
\[
p\,\frac{1}{2n},\quad q\,\frac{1}{2n}
\]
les plus grands multiples de $\frac{1}{2n}$, respectivement contenus dans les deux parties dont il s’agit, les entiers réels $p$ et $q$ seront l’un et l’autre compris dans la suite:
\[
0,\quad 1,\quad 2,\quad \Ddots{3},\quad 2n-1.
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{600}{XXXII}{580}\DHead{580}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}}%
\Folio{L0600}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0600}{580}}%
\noindent Or, comme avec de pareils entiers on ne peut former qu’un nombre de combinaisons distinctes, exprimé par $(2n)^2$, tandis que celui des expressions $\xi-a\eta$ est $(2n+1)^2$, on voit que l’une au moins des combinaisons $p$, $q$ devra se reproduire. Soient donc:
\[
\xi-a\eta,\quad \xi'-a\eta'
\]
les deux expressions ou deux des expressions pour lesquelles cette circonstance se présente; il est évident qu’en formant la différence de ces expressions, on obtiendra, en posant:
\[
\xi-\xi'=x,\quad \eta-\eta'=y,
\]
une nouvelle expression:
\[
x-ay,
\]
dans laquelle l’entier $y$ sera évidemment différent de zéro, et dont les deux parties seront, abstraction faite du signe, inférieures à $\frac{1}{2n}$, de sorte qu’on aura:
\[
N(x-ay)<\frac{1}{2n^2},\quad\text{et par suite}\quad N(x-ay)<A,
\]
ce qui coïncide avec la seconde des conditions posées plus haut. Pour prouver que l’expression $N(x-ay)$ satisfait aussi à l’autre condition qui est celle du lemme, observons que, les deux parties de $y=\eta-\eta'$ ayant évidemment des valeurs numériques non-supérieures à $2n$, on a l’inégalité $N(y)\leqq 8n^2$, dont la comparaison avec celle que nous venons d’obtenir, donne:
\[
N(x-ay)<\frac{4}{N(y)},
\]
conformément à l’énoncé.

Ayant ainsi prouvé qu’on peut toujours trouver un couple $x$, $y$ qui, en même temps qu’il s’accorde avec la condition de l’énoncé, satisfasse à l’inégalité $N(x-ay)<A$, où $A$ est d’une petitesse arbitraire, il est facile d’en conclure la vérité du lemme. Il suffit pour cela d’observer que, quel que soit le nombre des systèmes qu’on suppose déjà connus, on trouvera un nouveau système distinct des premiers si, appliquant le procédé que nous venons d’exposer, on y suppose $A$ égal à la plus petite des valeurs que l’expression $N(x-ay)$ présente dans les systèmes antérieurement obtenus.

Remarquons maintenant que, relativement à deux quantités complexes quelconques $r$ et $s$, on a l’inégalité connue et d’ailleurs facile à vérifier:
\[
\sqrt{N(r+s)}\leqq\sqrt{N(r)}+\sqrt{N(s)},
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{601}{XXXII}{581}\DHead{581}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}}%
\Folio{L0601}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0601}{581}}%
\noindent les radicaux étant supposés pris positivement. Supposant $r=x-ay$, $s=2ay$, il viendra:
\[
\sqrt{N(x+ay)}\leqq\sqrt{N(x-ay)}+\sqrt{N(2ay)},
\]
inégalité qui au moyen de celle du lemme, mise sous la forme:
\[
\sqrt{N(x-ay)}<\frac{2}{\sqrt{N(y)}},
\]
se change en:
\[
\sqrt{N(x+ay)}<2\sqrt{N(ay)}+\frac{2}{\sqrt{N(y)}}.
\]
Ces deux dernières étant multipliées entre elles, donnent:
\[
\sqrt{N(x^2-a^2y^2)}<4\sqrt{N(a)}+\frac{4}{N(y)}
\]
et par suite, $y$ étant un entier complexe différent de zéro de sorte que $N(y)\geqq 1$:
\[
\sqrt{N(x^2-a^2y^2)}<4(\sqrt{N(a)}+1).
\]
On voit donc que pour tous les couples d’entiers qui satisfont au lemme et dont le nombre est infini, $N(x^2-a^2y^2)$ reste au-dessous d’une limite invariable. Appliquons ce résultat au cas où $a=\sqrt{D}$, $D$ étant un entier complexe non-carré et le radical désignant une racine déterminée qui restera toujours la même dans ce qui va suivre. Comme dans cette hypothèse, $x^2-a^2y^2=x^2-Dy^2$ est un entier complexe et qu’il n’y a qu’un nombre fini d’entiers dont la norme soit inférieure à une limite donnée, il faudra nécessairement que l’expression $x^2-Dy^2$ obtienne une infinité de fois une même valeur $l$ qui sera évidemment différente de zéro, $y$ n’étant pas nul. L’équation $x^2-Dy^2=l$ étant ainsi satisfaite par un nombre infini de systèmes $x$, $y$, on voit encore que parmi ces systèmes il s’en trouvera nécessairement un nombre illimité, pour lesquels les valeurs tant de $x$ que de $y$ présentent des différences multiples de $l$. Soient:
\[
x^2-Dy^2=l,\quad x'^2-Dy'^2=l
\]
deux équations pour lesquelles cela arrive, de sorte qu’on ait simultanément $x\equiv x'$, $y\equiv y'\Dmod{l}$. Le produit de ces équations étant:
\[
(xx'-Dyy')^2-D(xy'-yx')^2=l^2,
\]
et $xy'-yx'$ étant divisible par $l$ en vertu des conditions supposées, $xx'-Dyy'$ sera aussi un multiple de $l$, de sorte qu’en divisant par $l^2$, on aura:
\[
t^2-Du^2=1,
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{602}{XXXII}{582}\DHead{582}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}}%
\Folio{L0602}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0602}{582}}%
\noindent les entiers $t$ et $u$ étant donnés par les formules:
\[
t=\frac{xx'-Dyy'}{l},\quad u=\frac{xy'-yx'}{l}.
\]
Nous ajouterons qu’il ne saurait arriver qu’on eût $u=0$, car il est facile de se convaincre que cela supposerait $x'=\pm x$, $y'=\pm y$, de sorte que les systèmes $x$, $y$ et $x'$, $y'$ ne seraient pas distincts.

Étant ainsi assuré que l’équation $t^2-Du^2=1$ est toujours résoluble sans qu’on suppose $u=0$, on parviendra nécessairement à une solution si l’on attribue successivement à $u$ toutes les valeurs entières dont les normes forment la suite croissante des entiers positifs susceptibles d’être décomposés en deux carrés, jusqu’à ce que l’on tombe sur une valeur de $u$ pour laquelle $Du^2+1$ soit égal à un carré. Cette simple possibilité suffit pour notre objet. Il existe un algorithme assez expéditif et analogue à celui des fractions continues, au moyen duquel on peut obtenir toutes les solutions de l’équation proposée ou plutôt celle de ces solutions, que l’on doit considérer comme fondamentale et dont les autres se déduisent facilement; mais comme l’exposition de cet algorithme exigerait de longs détails qui ne sont nullement nécessaires pour le but que nous avons en vue, nous ne nous en occuperons pas ici.

\par\Needspace{6\baselineskip}%
\begin{center}
\S.~14.
\end{center}

La possibilité de l’équation:
\begin{equation*}
\tag*{(1)} t^2-Du^2=1
\end{equation*}
ayant été établie dans le paragraphe précédent, il s’agira maintenant de découvrir le lien qui existe entre ses solutions en nombre infini. C’est à quoi nous parviendrons par les considérations suivantes.

I. Observons d’abord que la double solution évidente $t=\pm1$, $u=0$ est la seule pour laquelle l’une des indéterminées soit égale à zéro. Car il est manifeste que l’hypothèse $t=0$ est inadmissible, $D$ n’étant pas un carré. Pour cette solution on a $N(t+u\sqrt{D})=1$, et je dis de plus qu’elle est la seule pour laquelle cette équation ait lieu. En effet, comme les expressions $N(t+u\sqrt{D})$, $N(t-u\sqrt{D})$ ont toujours des valeurs réciproques l’une de l’autre, puisque l’on a:
\[
N(t+u\sqrt{D})N(t-u\sqrt{D})=N(t^2-Du^2)=1,
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{603}{XXXII}{583}\DHead{583}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}}%
\Folio{L0603}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0603}{583}}%
\noindent la condition précédente est équivalente à celle-ci:
\[
N(t+u\sqrt{D})+N(t-u\sqrt{D})=2.
\]
Si maintenant l’on remarque que, $r$ et $s$ étant des quantités complexes quelconques, on a identiquement:
\[
N(r+s)+N(r-s)=2N(r)+2N(s),
\]
cette dernière pourra prendre la forme:
\[
N(t)+N(u)N(\sqrt{D})=1.
\]
Or, $N(\sqrt{D})$ étant une quantité égale ou supérieure à l’unité, cette équation exige évidemment que l’on ait $u=0$, ou $t=0$ lorsque $N(D)=1$; mais la dernière hypothèse ne pouvant avoir lieu, l’assertion avancée se trouve justifiée.

II. Je dis en second lieu que, si pour deux solutions $t$, $u$ et $t'$, $u'$ on a $N(t'+u'\sqrt{D})=N(t+u\sqrt{D})$, ces deux solutions sont ou identiques ou opposées, de sorte que $t'=\pm t$, $u'=\pm u$, les signes se correspondant. En effet il est clair que de deux solutions quelconques $t$, $u$ et $t'$, $u'$ on peut en déduire une troisième au moyen de l’équation:
\[
\frac{t'+u'\sqrt{D}}{t+u\sqrt{D}}=\tau+\upsilon\sqrt{D},
\]
dans laquelle il faut égaler séparément les parties rationnelles et les coefficients de $\sqrt{D}$, ce qui donne:
\[
\tau=tt'-Duu',\qquad \upsilon=tu'-ut'.
\]
Comme, relativement à cette nouvelle solution, on a:
\[
N(\tau+\upsilon\sqrt{D})=\frac{N(t'+u'\sqrt{D})}{N(t+u\sqrt{D})}=1,
\]
et par suite $\tau=\pm1$, $\upsilon=0$, on conclut $t'=\pm t$, $u'=\pm u$, ce qu’il s’agissait de prouver.

III. Si l’on excepte la double solution $t=\pm1$, $u=0$, les solutions de l’équation (1) existent toujours par groupes de quatre, les indéterminées pouvant être prises avec un signe arbitraire. Il est évident que relativement à un pareil groupe, l’expression $t+u\sqrt{D}$ a quatre valeurs distinctes exprimées par $\pm\chi$, $\pm\frac{1}{\chi}$, $\chi$ désignant l’une quelconque d’entre elles, tandis que%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{604}{XXXII}{584}\DHead{584}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}}%
\Folio{L0604}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0604}{584}}%
$N(t+u\sqrt{D})$ ne présente que ces deux valeurs distinctes: $N(\chi)$, $N\left(\frac{1}{\chi}\right)$, réciproques l'une de l'autre. L'expression $N(t+u\sqrt{D})$ n'ayant qu'une valeur unique supérieure à l'unité pour chaque groupe, cette valeur pourra servir à caractériser ce groupe et à le distinguer de tous les autres, comme cela résulte du numéro précédent où l'on a vu que la supposition $N(t+u\sqrt{D})=N(t'+u'\sqrt{D})$ ne peut avoir lieu que pour des solutions identiques ou opposées, c'est-à-dire appartenant au même groupe. Cela posé, nous appellerons \textit{groupe fondamental} celui pour lequel la valeur de $N(t+u\sqrt{D})$, toujours supposée supérieure à l'unité, est moindre que la valeur analogue relative à tout autre groupe. Si maintenant l'on remarque que, la variable positive $\varrho$ étant supposée croître à partir de $\varrho=1$, la fonction $\varrho+\frac{1}{\varrho}$ croîtra également à partir de la valeur 2, on voit que la définition précédente revient à dire que le groupe fondamental est celui pour lequel l'expression:
\[N(t+u\sqrt{D})+\frac{1}{N(t+u\sqrt{D})}=N(t+u\sqrt{D})+N(t-u\sqrt{D})=2\,N(t)+2\,N(u)N(\sqrt{D})\]
a la plus petite valeur supérieure à 2. Sous cette forme, la définition, quoique la même au fond, a l'avantage d'être indépendante de la supposition $N(t+u\sqrt{D})>1$, l'expression précédente ayant évidemment la même valeur pour chacune des quatre solutions formant un même groupe. Il est actuellement facile d'indiquer une méthode propre à faire découvrir le groupe fondamental, en supposant toujours qu'il s'agisse de simples possibilités et nullement d'une opération commode sous le rapport du calcul pratique. Ayant trouvé une première solution $t$, $u$, et déterminé la valeur correspondante de $N(t+u\sqrt{D})$, désignée par $b$, tout revient à voir quels sont parmi les couples d'entiers $t$ et $u$, tels qu'on ait:
\[1<N(t)+N(u)N(\sqrt{D})\leqq\tfrac{1}{2}\left(b+\frac{1}{b}\right),\]
et qui sont évidemment en nombre fini, ceux qui, satisfaisant à l'équation (1), donnent la plus petite valeur à l'expression qui vient d'être écrite. Les quatre couples qui remplissent ces conditions, coïncident avec les quatre solutions du groupe cherché.

Il nous reste à faire voir comment de l'une des solutions de ce groupe l'on peut déduire toutes les solutions de la proposée. Quoique cela puisse se%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{605}{XXXII}{585}\DHead{585}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}\DSig{G. Lejeune Dirichlet’s Werke.}{74}}%
\Folio{L0605}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0605}{585}}%
faire au moyen de l'une quelconque d'entre elles, nous conviendrons, pour éviter des distinctions tout-à-fait inutiles, de nous servir constamment de l'une des deux solutions opposées pour lesquelles on a $N(t+u\sqrt{D})>1$. Nous désignerons par $T$, $U$ celle des solutions fondamentales que nous emploierons et nous poserons:
\[N(T+U\sqrt{D})=\sigma,\]
la quantité $\sigma>1$ devant se présenter souvent dans ce qui suivra.

IV. Cela posé, je dis que toutes les solutions de l'équation (1) sont données par la formule:
\begin{equation*}
t+u\sqrt{D}=\pm(T+U\sqrt{D})^n,\tag*{(2)}
\end{equation*}
où il faut employer successivement chacun des deux signes et attribuer à l'exposant $n$ toutes les valeurs entières depuis $-\infty$ jusqu'à $\infty$, et de plus, que chaque solution est contenue d'une seule manière dans cette équation, c'est-à-dire qu'elle répond toujours à un signe et à un exposant déterminés. Il est sans doute inutile d'ajouter que pour faire usage de la formule (2), il faut égaler séparément les parties rationnelles et les coefficients de $\sqrt{D}$, après avoir développé le second membre, mis préalablement sous la forme $\pm(T-U\sqrt{D})^{-n}$, lorsque $n$ est négatif.

1\textsuperscript{o}. Il est d'abord facile de prouver que les entiers $t$, $u$ donnés par la formule (2), satisfont en effet à l'équation (1). Il suffit pour cela de remarquer que l'équation (2) subsiste également lorsqu'on y remplace $\sqrt{D}$ par $-\sqrt{D}$, et que l'équation ainsi modifiée, étant multipliée par l'équation primitive, donne précisément l'équation (1).

2\textsuperscript{o}. Pour faire voir en second lieu qu'il n'y a aucune solution de l'équation qui ne soit comprise dans la formule (2), posons pour un instant:
\[t_n+u_n\sqrt{D}=(T+U\sqrt{D})^n.\]
L'équation (2) est alors équivalente à ces deux équations simultanées:
\[t=\pm t_n,\quad u=\pm u_n,\]
les signes étant arbitraires, mais égaux dans les deux équations. Observons maintenant que, comme la puissance $(N(T+U\sqrt{D}))^n=\sigma^n$ croît constamment depuis la valeur zéro jusqu'à une valeur infinie, lorsque l'exposant $n$ croît lui-même depuis $-\infty$ jusqu'à $\infty$, il faut nécessairement que relativement à une%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{606}{XXXII}{586}\DHead{586}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}}%
\Folio{L0606}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0606}{586}}%
solution donnée $\tau$, $\upsilon$ quelconque, on ait:
\[N(\tau+\upsilon\sqrt{D})=\sigma^n,\quad\text{ou}\quad\sigma^n<N(\tau+\upsilon\sqrt{D})<\sigma^{n+1},\]
l'exposant $n$ ayant une valeur unique et déterminée. Dans le premier cas, où l'on a $N(\tau+\upsilon\sqrt{D})=N(t_n+u_n\sqrt{D})$, on conclura, en vertu du numéro II:
\[\tau=\pm t_n,\quad\upsilon=\pm u_n,\]
où le signe qui doit être le même pour les deux équations, est complètement déterminé, l'entier donné $\tau$ ne pouvant se réduire à zéro. On voit donc que pour ce premier cas, la solution donnée $\tau$, $\upsilon$ est comprise dans l'équation (2) et répond à un exposant et à un signe entièrement déterminés. Reste à considérer la seconde hypothèse; la double inégalité qui s'y rapporte, étant divisée par $\sigma^n$, se change en celle-ci:
\[1<\frac{N(\tau+\upsilon\sqrt{D})}{N(t_n+u_n\sqrt{D})}<N(T+U\sqrt{D}),\]
en vertu de laquelle la nouvelle solution $\tau'$, $\upsilon'$ donnée par la formule:
\[\tau'+\upsilon'\sqrt{D}=\frac{\tau+\upsilon\sqrt{D}}{t_n+u_n\sqrt{D}},\]
satisferait à la condition:
\[1<N(\tau'+\upsilon'\sqrt{D})<N(T+U\sqrt{D}),\]
ce qui est impossible, cette dernière inégalité étant en contradiction avec la définition du groupe fondamental. La seconde hypothèse ne pouvant avoir lieu, la proposition se trouve établie.

V. L'équation (1) présente deux cas particuliers qui méritent une mention spéciale comme devant donner lieu plus tard à une application très remarquable: ces cas sont ceux où $D$ est un entier réel ou le produit d'un tel entier par $i$. Comme dans la théorie des nombres complexes, l'équation (1) ne diffère pas essentiellement de celle où $D$ est remplacé par la valeur opposée, nous pouvons toujours considérer comme positif l'entier réel dont il vient d'être question.

1\textsuperscript{o}. Considérons en premier lieu le cas où $D$ est réel et positif et supposons le radical $\sqrt{D}$ également positif. Il est évident que, si l'on satisfait alors à l'équation (1) par les valeurs $t=\alpha+\beta i$, $u=\gamma+\delta i$, on y satisfera aussi par celles-ci: $t=\alpha-\beta i$, $u=\gamma-\delta i$. Or, ces deux solutions donnant évidemment la même valeur pour l'expression $N(t+u\sqrt{D})$ sont nécessairement identiques%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{607}{XXXII}{587}\DHead{587}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}\DSig{}{74\textsuperscript{*}}}%
\Folio{L0607}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0607}{587}}%
ou opposées, de sorte qu'on aura:
\[\alpha-\beta i=\pm(\alpha+\beta i),\qquad\gamma-\delta i=\pm(\gamma+\delta i)\]
et par suite ou $\beta=0$, $\delta=0$ ou $\alpha=0$, $\gamma=0$. On voit donc que $t$ et $u$ sont ou l'un et l'autre des entiers réels ou l'un et l'autre de tels entiers affectés du facteur $i$. Il résulte de là, et en ayant égard à la formule (2), que si la solution fondamentale se trouve dans le premier cas, l'équation (1) n'a que des solutions réelles, tandis que pour une solution fondamentale imaginaire, les solutions de l'équation (1) sont en partie réelles, en partie imaginaires, les premières répondant à des valeurs paires et les dernières à des valeurs impaires de l'exposant. Si l'on observe ensuite que toute solution imaginaire de l'équation (1) donne sur-le-champ une solution réelle de $t^2-Du^2=-1$, et réciproquement, on peut dire que la solution fondamentale présentera le second ou le premier des deux cas indiqués, suivant que l'équation $t^2-Du^2=-1$ admet des solutions réelles ou non. Remarquons encore qu'en vertu de la condition $N(T+U\sqrt{D})>1$ à laquelle la solution fondamentale est toujours supposée satisfaire, il est évident que dans le premier cas $T$, $U$ et dans le second $T_1$, $U_1$ (en supposant $T=T_1i$, $U=U_1i$) sont toujours de même signe, de sorte que nous pourrons toujours considérer ces entiers comme positifs, l'inégalité précédente laissant le choix entre deux solutions fondamentales opposées. Cela posé, on voit que si dans le premier cas on n'a en vue que les solutions positives de l'équation (1), il faudra, dans la formule (2), adopter le signe supérieur et n'attribuer à $n$ que des valeurs pareillement positives. La formule (2) ainsi restreinte donne évidemment des valeurs d'autant plus grandes pour le binôme $t+u\sqrt{D}$, et par suite pour chacun des entiers $t$ et $u$, qui en vertu de l'équation (1) croissent toujours simultanément, que l'exposant $n$ est lui-même plus grand, d'où il suit que les deux termes de la solution fondamentale $T$, $U$ sont les plus petits entiers positifs qui résolvent l'équation (1).

Il serait également facile de faire voir que dans le second cas $T_1$, $U_1$ sont les plus petits entiers positifs qui satisfont à l'équation $t^2-Du^2=-1$, mais il sera plus commode pour notre objet de n'employer que l'équation (1). Observons donc que pour obtenir toutes les solutions positives de cette dernière, il faudra, après avoir posé dans la formule (2) $T=T_1i$, $U=U_1i$, remplacer $n$ par $2n$ et supprimer ensuite le facteur $\pm(-1)^n$. On obtient ainsi:
\[t+u\sqrt{D}=(T_1+U_1\sqrt{D})^{2n},\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{608}{XXXII}{588}\DHead{588}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}}%
\Folio{L0608}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0608}{588}}%
\noindent et l'on voit alors que la plus petite solution positive de l'équation (1) est donnée par $(T_1+U_1\sqrt{D})^2$.

En désignant donc généralement par $\tau$, $\upsilon$ les plus petits entiers positifs qui résolvent l'équation (1), on aura suivant les deux cas:
\[\tau+\upsilon\sqrt{D}=T+U\sqrt{D},\qquad\tau+\upsilon\sqrt{D}=\left(\frac{T+U\sqrt{D}}{i}\right)^2.\]
Ces deux formules peuvent être réunies dans cette formule unique:
\begin{equation*}
\sigma=N(T+U\sqrt{D})=(\tau+\upsilon\sqrt{D})^\varkappa,\tag*{(3)}
\end{equation*}
dans laquelle $\varkappa$ désigne le nombre 1 ou le nombre 2, suivant que l'équation $t^2-Du^2=-1$ admet des solutions réelles ou n'en admet pas.

2\textsuperscript{o}. Pour traiter l'autre cas, soit $D=D'i$, $D'$ étant positif. Il est facile de voir que si l'on satisfait alors à l'équation (1), en posant:
\[t=\alpha+\beta i,\quad u=\gamma+\delta i,\]
on y satisfera pareillement en posant:
\[t=\alpha-\beta i,\quad u=\delta+\gamma i.\]
Or, ces deux solutions donnant évidemment la même valeur pour l'expression $N(t)+N(u)N(\sqrt{D})$ qui, d'après ce qu'on a vu plus haut, peut servir à caractériser les différents groupes de solutions, on voit que les solutions précédentes appartiennent au même groupe. On a donc:
\[\delta+\gamma i=\pm(\gamma+\delta i)\]
et par conséquent $\delta=\pm\gamma$. Comme en vertu de ce résultat, $u$ est toujours divisible par $1-i$, si nous posons dans l'équation (1):
\[u=(1-i)u',\quad t=t',\]
elle prendra la forme:
\[t'^2-2D'u'^2=1,\]
et nous retombons sur le cas déjà traité. Il est facile de conclure de là que l'expression $\sigma=N(T+U\sqrt{D})$, toujours supposée supérieure à l'unité, est pour le cas dont nous nous occupons, donnée par l'équation:
\begin{equation*}
\sigma=N(T+U\sqrt{D})=(\tau+\upsilon\sqrt{2D'})^\varkappa,\tag*{(4)}
\end{equation*}
$\tau$ et $\upsilon$ désignant les plus petits entiers positifs qui résolvent l'équation:
\[t'^2-2D'u'^2=1,\]
et $\varkappa$ ayant la valeur 1 ou la valeur 2, suivant que l'équation $t'^2-2D'u'^2=-1$ admet des solutions réelles ou non.%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{609}{XXXII}{589}\DHead{589}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}}%
\Folio{L0609}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0609}{589}}%
\par\Needspace{6\baselineskip}%
\begin{center}\S. 15.\end{center}

La théorie de l’équation $t^2-Du^2=1$ étant maintenant connue, nous pouvons reprendre les questions déjà traitées plus haut et en achever la solution en nous bornant, comme nous en avons déjà averti, à considérer des formes quadratiques qui appartiennent à la première espèce.

I. Nous nous occuperons en premier lieu de celle de ces questions qui concerne les représentations d’un entier donné $m$ par une forme $(a, b, c)$ également donnée. Supposons que $m$ soit susceptible d’être représenté par la forme dont il s’agit, et soient $x=\alpha$, $y=\gamma$ des valeurs particulières et premières entre elles, telles que la valeur correspondante de la forme soit égale à $m$. Cela posé, il résulte du \S. 12 que toutes les représentations appartenant à la même valeur de l’expression $\sqrt{D}\Dmod{m}$, à laquelle appartient la représentation particulière dont il s’agit, sont données par les deux équations:
\[x=\alpha t-(b\alpha+c\gamma)u,\qquad y=\gamma t+(a\alpha+b\gamma)u,\]
où il faut substituer toutes les solutions de l’équation $t^2-Du^2=1$. Les équations précédentes, étant respectivement multipliées par $a$ et $b+\sqrt{D}$, et ensuite ajoutées, donnent le résultat très simple:
\[ax+(b+\sqrt{D})y=(a\alpha+(b+\sqrt{D})\gamma)(t+u\sqrt{D}),\]
qui, au moyen de l’équation (2) du \S. 14, se change en:
\[ax+(b+\sqrt{D})y=\pm(a\alpha+(b+\sqrt{D})\gamma)(T+U\sqrt{D})^n.\]

Soit pour abréger $N(a\alpha+(b+\sqrt{D})\gamma)=A$, et comme dans le paragraphe cité. $N(T+U\sqrt{D})=\sigma>1$. Cela posé, si l’on prend les normes des deux membres de l’équation précédente, on en conclura:
\[N(ax+(b+\sqrt{D})y)=A\sigma^n,\]
où il importe de remarquer que chaque valeur de $N(ax+(b+\sqrt{D})y)$, donnée par cette dernière équation, se présentera deux fois dans la totalité des représentations que nous considérons et que pour abréger, nous nommerons désormais un \textit{groupe} de représentations, comme cela résulte évidemment du double signe contenu dans l’équation précédente, et que le passage des nombres à leurs normes a fait disparaître. Observons encore que si $k$ désigne une constante positive arbitrairement choisie, l’entier réel $n$ qui doit croître depuis $-\infty$%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{610}{XXXII}{590}\DHead{590}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}}%
\Folio{L0610}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0610}{590}}%
jusqu’à $\infty$, obtiendra évidemment une valeur et n’en obtiendra qu’une seule qui satisfasse à la double condition:
\[k<A\sigma^n\leqq k\sigma.\]
On conclut de là que dans tout groupe de représentations, ou en d’autres termes, que parmi toutes les représentations qui appartiennent à une même valeur de l’expression $\sqrt{D}\Dmod{m}$, il en existe toujours deux et qu’il n’en existe que deux pour lesquelles on ait:
\[k<N(ax+(b+\sqrt{D})y)\leqq k\sigma,\]
et il est d’ailleurs manifeste que les deux représentations particulières dont il s’agit et qui varient avec la constante $k$, sont toujours telles que, l’une étant exprimée par les formules: $x=r$, $y=s$, l’autre le sera par celles-ci: $x=-r$, $y=-s$.

Le résultat que nous venons d’obtenir, va nous fournir un moyen très simple de décider 1\textsuperscript{o} si un entier donné $m$ peut être représenté par une forme également donnée $(a, b, c)$ ou non, et 2\textsuperscript{o} d’assigner dans le premier de ces deux cas, toutes les représentations dont $m$ est susceptible au moyen de la forme dont il s’agit. On voit d’abord que la question proposée revient à examiner si l’on peut satisfaire à ces deux conditions simultanées:
\begin{gather*}
ax^2+2bxy+cy^2=m,\tag*{(1)}\\
k<N(ax+(b+\sqrt{D})y)\leqq k\sigma,\tag*{(2)}
\end{gather*}
par des entiers $x$ et $y$ premiers entre eux. Si cela n’est pas possible, on sera assuré que $m$ n’est pas susceptible d’être représenté par la forme donnée. Dans le cas contraire on trouvera une ou plusieurs doubles représentations telles que $x=\pm r$, $y=\pm s$; $x=\pm r'$, $y=\pm s'$; \Ddots{3}, qui appartiendront à autant de groupes distincts, et l’on obtiendra toutes les représentations cherchées, si dans les deux équations rappelées au commencement de ce paragraphe, on pose successivement $\alpha=r$, $\gamma=s$; $\alpha=r'$, $\gamma=s'$; \Ddots{3}

Réduite à ce point, la question ne présente plus aucune difficulté, car il est facile de se convaincre que, pour que les entiers $x$ et $y$ puissent satisfaire aux conditions simultanées (1) et (2), leurs normes doivent être comprises entre certaines limites faciles à assigner, de sorte que l’examen qu’il s’agit de faire, ne doit porter que sur un nombre limité de combinaisons $x$, $y$. En effet, si après avoir multiplié par $a$ l’équation (1), on prend les normes de ses deux%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{611}{XXXII}{591}\DHead{591}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}}%
\Folio{L0611}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0611}{591}}%
membres, il viendra:
\[N(ax+(b+\sqrt{D})y)N(ax+(b-\sqrt{D})y)=N(am).\]
Cette équation étant comparée avec la double inégalité (2), on en conclura celle-ci:
\[\frac{N(am)}{k\sigma}\leqq N(ax+(b-\sqrt{D})y)<\frac{N(am)}{k},\]
et par suite en ajoutant cette dernière et l’inégalité (2):
\[k+\frac{N(am)}{k\sigma}<2N(ax+by)+2N(\sqrt{D})N(y)<k\sigma+\frac{N(am)}{k}.\]
Il est facile de voir que les entiers $x$ et $y$, et à plus forte raison les entiers $x$ et $y$, premiers entre eux qui satisfont à cette double inégalité qui est une conséquence nécessaire des deux conditions (1) et (2), ne présentent qu’un nombre limité de combinaisons faciles à former; on pourra donc toujours décider si parmi ces entiers simultanés il en existe qui remplissent les deux conditions dont il s’agit, ce que nous nous étions proposé de faire voir.

La condition (2) qui, étant jointe à l’équation (1), a pour effet de réduire chaque groupe de représentations de l’entier $m$ par la forme $(a, b, c)$ à deux représentations particulières qu’elle sépare ainsi de toutes les autres, prend une forme remarquable lorsqu’on fait un choix convenable de la constante arbitraire $k$ qu’elle contient.

Soit $k=N(\sqrt{am})$. La condition dont nous parlons, deviendra ainsi:
\[N(\sqrt{am})<N(ax+(b+\sqrt{D})y)\leqq\sigma N(\sqrt{am}).\]
Observons que, comme il ne s’agit que de quantités positives, cette double inégalité est tout-à-fait équivalente à celle-ci:
\[N(am)<(N(ax+(b+\sqrt{D})y))^2\leqq\sigma^2N(am)\]
qui, à son tour, peut être remplacée par celle qu’on en déduit en divisant par $N(ax+(b+\sqrt{D})y)$, et en observant qu’on a:
\[N(am)=N(ax+(b+\sqrt{D})y)N(ax+(b-\sqrt{D})y).\]
On trouve ainsi:
\begin{equation*}
N(ax+(b-\sqrt{D})y)<N(ax+(b+\sqrt{D})y)\leqq\sigma^2N(ax+(b-\sqrt{D})y).\tag*{(3)}
\end{equation*}

C’est sous cette dernière forme que nous emploierons dorénavant la condition qui sert à réduire tout groupe de représentations à deux de ses termes.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{612}{XXXII}{592}\DHead{592}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}}%
\Folio{L0612}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0612}{592}}%
II. Quant aux deux questions que nous nous étions proposées sur l’équivalence des formes, comme celle d’entre elles qui a pour objet de déduire toutes les transformations d’une forme en une autre équivalente, d’une première transformation supposée donnée, s’est trouvée dépendre de l’équation $t^2-Du^2=1$, dont nous avons donné la solution générale, nous n’avons plus à traiter que la première des questions énoncées au commencement du \S. 11. Il s’agit donc de faire voir comment, étant données deux formes $(a, b, c)$ et $(a', b', c')$ ayant un déterminant commun $D$, on peut décider si ces formes sont équivalentes ou non, et obtenir, dans le premier de ces deux cas, l’une des substitutions au moyen desquelles la première se change dans la seconde. Pour résoudre cette question, on se rappellera que, d’après ce qu’on a démontré dans le \S. 12, tout revient à voir s’il existe des représentations de l’entier $a'$ par la forme $(a, b, c)$, qui appartiennent à la valeur $b'$ de l’expression $\sqrt{D}\Dmod{a'}$. Si l’on trouve qu’il n’y a aucune représentation pour laquelle la condition énoncée soit satisfaite, on sera assuré que les deux formes ne sont pas équivalentes; dans le cas contraire, l’une quelconque des représentations obtenues donnera sur-le-champ la transformation cherchée. La question proposée se trouvant ainsi réduite à celle dont nous avons donné la solution dans le numéro précédent de ce paragraphe, doit elle-même être considérée comme résolue.

III. Avant d’en venir à la question qui forme le principal sujet de ce Mémoire, nous avons encore à indiquer comment, étant donnée une forme $ax^2+2bxy+cy^2$ du déterminant $D$, on peut assigner d’une manière générale les valeurs simultanées $x$ et $y$, pour lesquelles la valeur de cette forme soit impaire et première à $D$, ou plus simplement, soit première à $(1+i)D=\varDelta$. Comme, en posant $x\equiv\alpha$, $y\equiv\gamma\Dmod{\varDelta}$, où $\alpha$ et $\gamma$ peuvent être choisis dans un système de résidus relatif au module $\varDelta$, on a:
\[ax^2+2bxy+cy^2\equiv a\alpha^2+2b\alpha\gamma+c\gamma^2\Dmod{\varDelta},\]
on voit que la question proposée se réduit à examiner pour lesquelles des combinaisons $\alpha$, $\gamma$ ou plutôt pour combien de ces combinaisons, car c’est uniquement leur nombre qu’il nous importe de connaître, le second membre est premier à $\varDelta$. J’observe maintenant que sans nuire en rien à la généralité de la question, il est permis de considérer le coefficient $a$ comme premier à $\varDelta$. En effet, comme la forme donnée est supposée de première espèce, on peut toujours, si elle ne satisfait pas à la condition énoncée, la transformer en une%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{613}{XXXII}{593}\DHead{593}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}\DSig{G. Lejeune Dirichlet’s Werke.}{75}}%
\Folio{L0613}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0613}{593}}%
autre où cette dernière se trouve remplie; et l’on prouve facilement que relativement à la nouvelle forme, le nombre des combinaisons dont il s’agit, est le même que pour la forme donnée. Le raisonnement par lequel cette dernière assertion peut être justifiée, étant très simple et d’ailleurs entièrement semblable à celui dont nous avons déjà fait usage dans la question analogue, relative aux entiers réels\DMark{*)}\PrintNote{L0613-1}{593}{\DMark{*)}\, Recherches sur diverses applications de l’Analyse infinitésimale à la théorie des Nombres, \S. 5\DMark{\textsuperscript{1})}.}\PrintNote{L0613-2}{593}{\DMark{\textsuperscript{1})}\, S. 437 dieser Ausgabe von G. Lejeune Dirichlet’s Werken. \qquad K.}, nous nous dispenserons de le répéter ici.

Cela posé, il est évident que, pour que l’expression $a\alpha^2+2b\alpha\gamma+c\gamma^2$ soit première à $\varDelta=(1+i)D$, il faut et il suffit qu’il en soit de même du produit:
\[a(a\alpha^2+2b\alpha\gamma+c\gamma^2)=(a\alpha+b\gamma)^2-D\gamma^2.\]
Distinguons maintenant le cas où $D$ est impair et celui où $D$ est divisible par $1+i$. Dans le premier de ces deux cas, il faudra, si $\gamma$ est divisible par $1+i$, que $a\alpha+b\gamma$ soit premier à $\varDelta$, et si $\gamma$ est impair, que $a\alpha+b\gamma$ soit divisible par $1+i$ et premier à $D$. Or comme, $\gamma$ ayant une valeur déterminée, l’expression $a\alpha+b\gamma$, dans laquelle $\alpha$ est le terme général d’un système de résidus pour le module $\varDelta$, représente elle-même un semblable système (\S. 5, III.), il s’agira de déterminer combien, dans un système de résidus pour le module $\varDelta$, il existe de termes premiers à $\varDelta$ ou de termes premiers à $D$ et en outre divisibles par $1+i$, selon que $\gamma$ sera ou ne sera pas divisible par $1+i$. Le premier de ces deux nombres est $\psi(\varDelta)$; pour obtenir le second, on se rappellera que, si l’on divise par $1+i$ ceux des termes du système en question qui renferment le facteur $1+i$, les quotients formeront un système de résidus pour le module $D$ (\S. 5, II.), d’où l’on conclut que le nombre que nous avons à déterminer, est exprimé par $\psi(D)$. J’ajoute que cette dernière expression peut être remplacée par $\psi(\varDelta)$ puisque, $D$ et $1+i$ étant premiers entre eux, on a (\S. 5, V.):
\[\psi(\varDelta)=\psi((1+i)D)=\psi(1+i)\psi(D)=\psi(D).\]
Ayant ainsi reconnu qu’à toute valeur déterminée $\gamma$ il répond $\psi(\varDelta)$ valeurs $\alpha$ qui satisfont aux conditions exigées, et sachant d’un autre côté que $\gamma$ est susceptible d’un nombre de valeurs exprimé par $N(\varDelta)$, on en conclura que les combinaisons $\alpha$, $\gamma$ qui rendent $a\alpha^2+2b\alpha\gamma+c\gamma^2$ premier à $\varDelta$, sont au nombre de $N(\varDelta)\psi(\varDelta)$.

Le cas où $D$ est supposé divisible par $1+i$, donne le même résultat. En effet, comme le terme $D\gamma^2$ est dans ce cas divisible par $1+i$, tout se%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{614}{XXXII}{594}\DHead{594}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}}%
\Folio{L0614}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0614}{594}}%
réduit à faire en sorte que $a\alpha+b\gamma$ soit premier à $\varDelta$, et l’on voit facilement que les valeurs $\alpha$ qui, répondant à une valeur déterminée $\gamma$, satisfont à cette condition, sont toujours au nombre de $\psi(\varDelta)$, d’où l’on conclut que celui des combinaisons dont il s’agit, est égal à $N(\varDelta)\psi(\varDelta)$, comme dans le premier cas.

On voit ainsi que les valeurs simultanées de $x$ et de $y$ qui, étant substituées dans l’expression $ax^2+2bxy+cy^2$, la rendent première à $(1+i)D=\varDelta$, peuvent toujours être distribuées en systèmes de la forme:
\[x=\varDelta v+\alpha,\quad y=\varDelta w+\gamma,\]
où $v$ et $w$ sont des entiers indéterminés, et $\alpha$ et $\gamma$ des entiers déterminés, et que le nombre de ces systèmes est toujours exprimé par $N(\varDelta)\psi(\varDelta)$.

\par\Needspace{9\baselineskip}%
\begin{center}
\textls{Classification des formes et théorèmes qui s’y rapportent.}

\S.~16.
\end{center}

La classification dont il s’agit, consiste à rapporter deux quelconques des formes qui ont un déterminant commun $D$, à la même classe ou à des classes distinctes, suivant que ces formes sont équivalentes ou non. Nous démontrerons d’abord que les classes ainsi définies sont toujours en nombre limité, quel que soit le déterminant donné. C’est à quoi nous parviendrons en faisant voir que dans chaque classe il existe au moins une forme $(a,\ b,\ c)$ telle qu’on ait à la fois $\frac{1}{2}N(a)\geqq N(b)$, $N(a)\leqq N(c)$, et en prouvant ensuite que les formes de cette nature, qu’on appelle des formes \textit{réduites}, sont toujours en nombre fini.

Pour établir le premier de ces deux points, il s’agira de montrer qu’une forme quelconque $(a,\ b,\ a')$ peut toujours se transformer en une forme réduite équivalente. Considérons à cet effet la substitution $\bigl(\begin{smallmatrix}\alpha,&\beta\\\gamma,&\delta\end{smallmatrix}\bigr)$, où nous n’avons que cette seule condition $\alpha\delta-\beta\gamma=1$, et observons que cette dernière sera satisfaite si, $\delta$ restant quelconque, nous supposons $\alpha=0$, $\beta=1$, $\gamma=-1$. Au moyen de la substitution ainsi particularisée, la forme $(a,\ b,\ a')$ se changera en une autre $(a',\ b',\ a'')$, où l’on aura $b'=-b-a'\delta$. D’après ce que nous avons remarqué au commencement du \S.~2, nous pouvons toujours disposer de l’indéterminée $\delta$ de manière que l’on ait $\frac{1}{2}N(a')\geqq N(b')$. La nouvelle forme $(a',\ b',\ a'')$ satisfaisant alors à la première des deux conditions qui définissent les formes réduites, si l’on a en outre $N(a')\leqq N(a'')$, cette forme aura toutes les propriétés requises; si non, on en déduira par le même procédé une troisième%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{615}{XXXII}{595}\DHead{595}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}\DSig{}{75\textsuperscript{*}}}%
\Folio{L0615}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0615}{595}}%
forme $(a'',\ b'',\ a''')$, où l’on aura $\frac{1}{2}N(a'')\geqq N(b'')$, et qui par conséquent sera une forme réduite si l’on a en outre $N(a'')\leqq N(a''')$. Il est manifeste que si l’on continue à opérer toujours de la même manière, on finira nécessairement par tomber sur une forme réduite équivalente à la proposée; car pour qu’il en fût autrement, il faudrait que la suite $N(a')>N(a'')>N(a''')>\Dcdots{3}$ pût être indéfiniment prolongée, ce qui évidemment est impossible, les entiers $a'$, $a''$, $a'''$, \Ddots{3} étant tous différents de zéro si, comme on le suppose toujours, $D$ n’est pas un carré.

Le premier point se trouvant ainsi établi, il nous reste à faire voir que les formes réduites $(a,\ b,\ c)$ qui ont un déterminant donné $D$, sont en nombre limité et peuvent toujours être assignées facilement. Les deux conditions $\frac{1}{2}N(a)\geqq N(b)$, $N(a)\leqq N(c)$ donnent d’abord $N(ac)\geqq 4N(b^2)$, et par suite $\sqrt{N(ac)}\geqq 2N(b)$. Si d’un autre côté, on applique à l’équation $ac=b^2-D$ le théorème déjà employé dans le \S.~13, on en conclura:
\[\sqrt{N(ac)}\leqq\sqrt{N(b^2)}+\sqrt{N(-D)},\]
ou ce qui revient au même:
\[\sqrt{N(ac)}\leqq N(b)+\sqrt{N(D)},\]
inégalité qu’il suffit de comparer à celle déjà obtenue, pour voir qu’on a:
\[N(b)\leqq\sqrt{N(D)}.\]
Comme $N(b)$ et par conséquent aussi $b$ n’est ainsi susceptible que d’un nombre limité de valeurs faciles à assigner, pour obtenir toutes les formes réduites du déterminant $D$, il suffira de décomposer chacune des valeurs correspondantes de $b^2-D$ de toutes les manières possibles en deux facteurs $a$ et $c$, en supposant $N(a)\leqq N(c)$, et de ne conserver que celles des combinaisons $a$, $b$, $c$ pour lesquelles on a $\frac{1}{2}N(a)\geqq N(b)\DMark{*)}$\PrintNote{L0615-1}{595}{\DMark{*)}\, On voit que la méthode dont nous venons de faire usage pour obtenir les formes réduites, est entièrement analogue à celle qui sert pour le même objet dans la théorie des entiers réels. Nous ajouterons que la possibilité d’appliquer cette dernière aux entiers complexes, avait déjà été remarquée par M. \textsc{Jacobi} (Tome XIX, p.~314 du Journal de \textsc{Crelle}.)\DMark{\textsuperscript{1})}.}\PrintNote{L0615-2}{595}{\DMark{\textsuperscript{1})}\, Bericht über die Verhandlungen der Königl. Preuss. Akademie der Wissenschaften, Jahrgang 1839, S.~86\hfill K.}.

Ayant ainsi obtenu toutes les formes réduites $(a,\ b,\ c)$ qui répondent à un déterminant donné, si comme nous le supposons, on n’a en vue que les formes qui appartiennent à la première espèce, il ne restera plus qu’à effacer celles des formes trouvées, pour lesquelles $a$, $b$, $c$ ou $a$, $2b$, $c$ auraient un diviseur commun.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{616}{XXXII}{596}\DHead{596}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}}%
\Folio{L0616}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0616}{596}}%
Il s’agit maintenant de faire l’énumération complète des classes qui répondent au déterminant $D$, en choisissant dans chacune de ces classes l’une quelconque des formes dont elle se compose. Des formes choisies d’après cette règle constitueront ce que nous appellerons un système complet de formes non-équivalentes ou plus simplement, \textit{un système de formes} pour le déterminant dont il s’agit. Un tel système jouira évidemment de la double propriété de présenter une forme et de n’en présenter qu’une seule qui soit équivalente à une forme quelconque, pourvu que cette dernière ait l’entier $D$ pour déterminant et soit d’ailleurs de première espèce. Pour construire un système de cette nature, on peut se servir des formes réduites que nous avons appris à déterminer dans ce qui précède. En effet, comme parmi les formes réduites il s’en trouve toujours au moins une, qui appartienne à une classe arbitrairement choisie, tout reviendra à éliminer les formes surabondantes. Après avoir rangé à cet effet les formes réduites dans un ordre quelconque, on commencera par comparer la première d’entre elles à chacune des suivantes et l’on effacera toutes celles de ces dernières, que l’on reconnaîtra lui être équivalentes. Cela fait, on comparera la seconde des formes que cette première opération aura laissées subsister, à chacune des suivantes pour effacer encore les formes qu’on trouvera lui être équivalentes, et ainsi de suite.

Le procédé que nous venons d’indiquer, suffit pour assigner le nombre des classes, ou ce qui revient au même, celui des termes composant un système de formes pour un déterminant quelconque, lorsque ce dernier est numériquement donné. Mais tel n’est pas l’objet principal que nous nous sommes proposé dans ce Mémoire, et qui consiste plutôt à découvrir la loi générale par laquelle le nombre des classes se trouve lié au déterminant auquel ces classes se rapportent. Pour résoudre cette dernière question, il faut pénétrer plus avant dans la nature de ce que nous avons nommé un système de formes, et se rendre compte des rapports qui existent entre un tel assemblage et la totalité des entiers que ces formes peuvent servir à représenter.

\par\Needspace{6\baselineskip}%
\begin{center}
\S.~17.
\end{center}

Soit:
\begin{equation*}
ax^2+2bxy+cy^2,\quad a'x^2+2b'xy+c'y^2,\quad \Ddots{3}
\tag*{(1)}
\end{equation*}
\noindent un système de formes (de première espèce) pour le déterminant $D$, et%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{617}{XXXII}{597}\DHead{597}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}}%
\Folio{L0617}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0617}{597}}%
proposons-nous de rechercher sous quelles conditions un entier $m$ que nous supposerons impair et premier à $D$, ou réunissant ces deux conditions en une seule, que nous supposerons premier à $\varDelta=(1+i)D$, peut être représenté par une ou par plusieurs de ces formes, et de déterminer, lorsque de telles représentations existent, le nombre des groupes dans lesquels leur totalité se distribue. Il est bien entendu que, comme dans ce qui précède, il n’est toujours question que de représentations pour lesquelles les indéterminées $x$ et $y$ soient premières entre elles. D’après le \S.~12, il y a une première condition à remplir, consistant en ce que $D$ doit être résidu quadratique à l’égard de $m$, et il résulte d’un autre côté du \S.~9 que, pour qu’elle soit satisfaite, il faut et il suffit que pour chacun des diviseurs simples $f$ de $m$, on ait:
\begin{equation*}
\Dsqleg{D}{f}=1.
\tag*{(2)}
\end{equation*}
Ces conditions particulières étant supposées remplies, si l’on désigne par $\mu$ le nombre des facteurs simples primaires inégaux que l’entier $m$ contient, la congruence $z^2\equiv D\Dmod{m}$ aura $2^\mu$ racines, et il s’agira de chercher quels sont les groupes de représentations qui puissent répondre à ces diverses racines. Soit $l$ l’une quelconque de ces racines, et proposons-nous de déterminer les représentations qui lui appartiennent. D’après ce qui a été démontré dans le \S.~12, nous avons à examiner si parmi les formes (1) il y en a une qui soit équivalente à celle-ci:
\[\left(m,\ l,\ \frac{l^2-D}{m}\right).\]
Observons d’abord que les coefficients de cette dernière sont évidemment sans diviseur commun, puisqu’un tel diviseur diviserait aussi le déterminant $D$, ce qui serait contraire à l’hypothèse admise d’après laquelle $m$ est premier à $D$. Comme d’un autre côté, $m$ est supposé impair, on voit que la forme précédente appartient à la première espèce, d’où il suit que la forme dont il s’agit, a son équivalente dans le système (1). Il résulte de là et du paragraphe déjà cité, qu’il existe toujours un groupe de représentations appartenant à une racine déterminée $l$, et qu’il n’en existe qu’un seul, d’où l’on conclut que les représentations dont l’entier $m$ est susceptible au moyen des expressions (1), forment toujours un nombre de groupes distincts, égal à la puissance $2^\mu$.

Nous pouvons maintenant réduire chacun des groupes dont il s’agit, à deux représentations individuelles, si dans chacune des formes (1), nous limitons%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{618}{XXXII}{598}\DHead{598}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}}%
\Folio{L0618}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0618}{598}}%
les indéterminées $x$ et $y$, au moyen de la condition d’inégalité déjà donnée dans le \S.~15, cette condition étant pour la première des expressions (1):
\begin{equation*}
N(ax+(b-\sqrt{D})y)<N(ax+(b+\sqrt{D})y)\leqq\sigma^2N(ax+(b-\sqrt{D})y),
\tag*{(3)}
\end{equation*}
et se déduisant pour les autres de celle que nous venons d’écrire, en y accentuant les lettres $a$, $b$, $c$. Ces conditions étant jointes aux formes (1), on voit que le nombre des représentations dont $m$ est susceptible au moyen des formes dont il s’agit, sera fini et exprimé par $2^{\mu+1}$.

Au moyen du résultat que nous venons d’obtenir, il est facile de former l’équation générale que nous allons écrire:
\begin{equation*}
\Dsum 2^{\mu+1}F(m)=\Dsum F(ax^2+2bxy+cy^2)+\Dsum F(a'x^2+2b'xy+c'y^2)+\Dcdots{5}\,\mathord{\cdot}
\tag*{(4)}
\end{equation*}
La sommation indiquée dans le premier membre est supposée embrasser la totalité des entiers $m$ premiers à $\varDelta$ dont tous les diviseurs simples $f$ satisfont à la condition (2), $\mu$ désignant, pour chacun de ces entiers $m$, le nombre de ses facteurs simples primaires inégaux. Quant aux sommes contenues dans le second membre, elles sont en même nombre que les formes (1), et répondent chacune à l’une des formes en question. Dans chacune de ces sommes le signe $\Dsum$ doit s’étendre à tous les systèmes de valeurs simultanées $x$ et $y$ qui remplissent la triple condition de n’avoir pas de diviseur commun, de donner à la forme où elles sont substituées, une valeur première à $\varDelta$, et enfin de satisfaire à la double inégalité (3) lorsqu’il s’agit de la première somme, et à des inégalités de même forme pour chacune des autres. La fonction désignée par la caractéristique $F$ est arbitraire et doit seulement être choisie de manière que les séries contenues dans l’équation, soient convergentes et aient des sommes indépendantes de l’ordre de succession de leurs termes. La vérité de l’équation ainsi formée est évidente, et l’on voit que cette équation n’est que la traduction de la double propriété remarquée plus haut et consistant en ce que d’une part tout entier supposé premier à $\varDelta$, pour être susceptible d’être représenté par les formes (1), doit être compris parmi ceux que nous venons de désigner par $m$, et en ce que d’autre part chacun de ces derniers admet en effet $2^{\mu+1}$ représentations au moyen des expressions (1), si à chacune de ces expressions l’on suppose jointe une condition d’inégalité comme celle de (3). D’après la manière dont l’équation précédente subsiste, il est manifeste qu’elle ne cessera pas d’avoir lieu si l’on y remplace partout les entiers complexes qui se trouvent%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{619}{XXXII}{599}\DHead{599}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}}%
\Folio{L0619}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0619}{599}}%
sous le signe $F$, par leurs normes, de sorte qu’on aura aussi:
\[
\Dsum 2^{\mu+1}F(N(m))=\Dsum F(N(ax^2+2bxy+cy^2))+\Dsum F(N(a'x^2+2b'xy+c'y^2))+\Dcdots{5},
\]
les signes sommatoires ayant toujours la même signification.

Particularisons la fonction arbitraire contenue dans l’équation, et supposons que cette fonction soit une puissance de l’exposant $-s$, où $s$ est une quantité positive supérieure à l’unité. Il viendra ainsi:
\[
\Dsum\frac{2^{\mu+1}}{(N(m))^s}=\Dsum\frac{1}{(N(ax^2+2bxy+cy^2))^s}+\Dsum\frac{1}{(N(a'x^2+2b'xy+c'y^2))^s}+\Dcdots{3}.
\]
Comme d’après la définition des entiers $m$, quatre nombres associés se trouvent évidemment toujours simultanément compris ou non parmi ces entiers $m$, on voit que nous pouvons considérer la sommation indiquée dans le premier membre, comme ne devant plus s’étendre qu’aux entiers $m$ qui satisfaisant aux conditions énoncées plus haut, soient en outre primaires, c’est-à-dire tels qu’en posant $m=\alpha+\beta i$, on ait $\alpha\equiv1\Dmod{4}$, $\beta\equiv0\Dmod{2}$, pourvu qu’en même temps nous quadruplions le premier membre. On aura ainsi:
\begin{equation*}
8\Dsum\frac{2^\mu}{(N(m))^s}=\Dsum\frac{1}{(N(ax^2+2bxy+cy^2))^s}+\Dsum\frac{1}{(N(a'x^2+2b'xy+c'y^2))^s}+\Dcdots{3}.\tag*{(5)}
\end{equation*}
L’entier $m$ étant primaire, on aura toujours, d’une manière unique (\S\S. 2 et 3, V.), $m=f'^{h'}f''^{h''}\Ddots{3}$, les exposants $h'$, $h''$, \Ddots{3} étant tous différents de zéro, et $f'$, $f''$, \Ddots{3} désignant des nombres premiers primaires inégaux qui satisfont à la condition (2), et dont le nombre est exprimé par $\mu$. Cela étant, il est facile de se convaincre qu’on a:
\begin{equation*}
\Dsum\frac{2^\mu}{(N(m))^s}=\Dprod\frac{1+\dfrac{1}{(N(f))^s}}{1-\dfrac{1}{(N(f))^s}},\tag*{(6)}
\end{equation*}
le signe $\Dprod$ s’étendant à tous les nombres premiers impairs et primaires $f$, qui ne divisent pas le déterminant $D$ et remplissent la condition (2). Il suffit de développer le facteur général comme il suit:
\[
\frac{1+\dfrac{1}{(N(f))^s}}{1-\dfrac{1}{(N(f))^s}}=1+\frac{2}{(N(f))^s}+\frac{2}{(N(f^2))^s}+\frac{2}{(N(f^3))^s}+\Dcdots{3}
\]
et d’effectuer ensuite la multiplication pour reconnaître, au moyen de la remarque que nous venons de faire, que l’équation (6) est en effet exacte.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{620}{XXXII}{600}\DHead{600}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}}%
\Folio{L0620}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0620}{600}}%
Afin de transformer ultérieurement le second membre de cette équation, soit $q$ le terme général de la suite des nombres premiers impairs et primaires, à l’exclusion de ceux qui divisent $D$, et considérons le produit:
\[
\Dprod\frac{1}{1-\dfrac{1}{(N(q))^s}},
\]
où le signe de multiplication est supposé s’étendre à toutes les valeurs $q$ que nous venons de définir. Comme l’on a:
\[
\frac{1}{1-\dfrac{1}{(N(q))^s}}=1+\frac{1}{(N(q))^s}+\frac{1}{(N(q^2))^s}+\frac{1}{(N(q^3))^s}+\Dcdots{3}
\]
et qu’on sait d’un autre côté, que tout entier impair et primaire n’est susceptible que d’une seule décomposition en facteurs simples primaires, on voit que le produit précédent équivaut à une série d’une loi très simple, et que l’on a:
\begin{equation*}
\Dprod\frac{1}{1-\dfrac{1}{(N(q))^s}}=\Dsum\frac{1}{(N(n))^s},\tag*{(7)}
\end{equation*}
le signe $\Dsum$ se rapportant à tous les entiers impairs $n$, primaires et premiers à $D$. Si au lieu du produit précédent, l’on considère le suivant:
\[
\Dprod\frac{1}{1-\Dsqleg{D}{q}\dfrac{1}{(N(q))^s}},
\]
on reconnaîtra que ce nouveau produit, traité de la même manière, se transforme en une série ayant pour terme général $\chi\dfrac{1}{(N(n))^s}$, où le coefficient $\chi$ sera donné par la formule:
\[
\chi=\Dsqleg{D}{q'}^{h'}\Dsqleg{D}{q''}^{h''}\Ddots{3},
\]
si l’on suppose $n=q'^{h'}q''^{h''}\Ddots{3}$, les exposants étant positifs, et $q'$, $q''$, \Ddots{3} désignant les nombres premiers inégaux $q$ que l’entier $n$ contient. Si maintenant l’on observe qu’en vertu de la troisième des équations ($e$) du \S. 8, l’expression $\chi$ peut être remplacée par:
\[
\Dsqleg{D}{q'^{h'}}\Dsqleg{D}{q''^{h''}}\Dcdots{3}=\Dsqleg{D}{q'^{h'}q''^{h''}\Ddots{3}}=\Dsqleg{D}{n},
\]
on aura l’équation:
\begin{equation*}
\Dprod\frac{1}{1-\Dsqleg{D}{q}\dfrac{1}{(N(q))^s}}=\Dsum\Dsqleg{D}{n}\frac{1}{(N(n))^s},\tag*{(8)}
\end{equation*}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{621}{XXXII}{601}\DHead{601}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}\DSig{G. Lejeune Dirichlet’s Werke.}{76}}%
\Folio{L0621}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0621}{601}}%
\noindent dans laquelle les signes $\Dprod$ et $\Dsum$ ont la même signification que dans l’équation (7). Cela posé, faisons le produit des équations (7) et (8), et divisons ensuite ce produit par l’équation (7), après avoir remplacé dans cette dernière $s$ par $2s$. Le facteur général du premier membre de l’équation que l’on obtient ainsi, sera évidemment:
\[
\frac{1-\dfrac{1}{(N(q))^{2s}}}{\left(1-\dfrac{1}{(N(q))^s}\right)\left(1-\Dsqleg{D}{q}\dfrac{1}{(N(q))^s}\right)}=\frac{1+\dfrac{1}{(N(q))^s}}{1-\Dsqleg{D}{q}\dfrac{1}{(N(q))^s}}.
\]
Ce facteur présente deux cas différents selon que l’on a:
\[
\Dsqleg{D}{q}=1,\quad\text{ou}\quad\Dsqleg{D}{q}=-1.
\]
Dans le second il se réduit à l’unité et peut être omis, tandis que pour le premier il prend la forme:
\[
\frac{1+\dfrac{1}{(N(q))^s}}{1-\dfrac{1}{(N(q))^s}}.
\]
Or, les nombres premiers $q$ pour lesquels on a $\Dsqleg{D}{q}=1$, coïncidant avec ceux que nous avons précédemment désignés par $f$, on voit que l’équation qu’il s’agit de former, est:
\[
\Dprod\frac{1+\dfrac{1}{(N(f))^s}}{1-\dfrac{1}{(N(f))^s}}=\frac{\Dsum\dfrac{1}{(N(n))^s}\cdot\Dsum\Dsqleg{D}{n}\dfrac{1}{(N(n))^s}}{\Dsum\dfrac{1}{(N(n))^{2s}}}.
\]

Au moyen de ce résultat et de l’équation (6), l’équation (5) peut prendre la forme:
\[
8\Dsum\frac{1}{(N(n))^s}\cdot\Dsum\Dsqleg{D}{n}\frac{1}{(N(n))^s}=\Dsum\frac{1}{(N(n^2))^s}\cdot\Dsum\frac{1}{(N(ax^2+2bxy+cy^2))^s}+\Dcdots{3},
\]
où les signes sommatoires qui se rapportent à $n$, s’étendent à tous les entiers primaires et premiers à $\varDelta$, tandis que ceux qui sont relatifs aux valeurs simultanées $x$ et $y$, conservent la signification indiquée plus haut. Il est facile de se convaincre que les produits de séries, contenus dans le second membre, sont susceptibles d’une forme beaucoup plus simple, qu’ils prennent lorsque la%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{622}{XXXII}{602}\DHead{602}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}}%
\Folio{L0622}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0622}{602}}%
multiplication indiquée est effectuée. Pour leur donner cette nouvelle forme, nous considérerons particulièrement le premier de ces produits, la même transformation s’appliquant à tous les autres. En faisant le produit des termes généraux des deux sommes qu’il s’agit de multiplier entre elles, on aura:
\[
\frac{1}{(N(n^2))^s(N(ax^2+2bxy+cy^2))^s}=\frac{1}{(N(ax'^2+2bx'y'+cy'^2))^s},
\]
où l’on a posé $x'=nx$, $y'=ny$. Voyons quelle est la nature des systèmes $x'$, $y'$ auxquels la nouvelle sommation doit se rapporter. Comme on a:
\[
n^2(ax^2+2bxy+cy^2)=ax'^2+2bx'y'+cy'^2,
\]
on voit d’abord, en ayant égard aux conditions que $x$, $y$, $n$ sont supposés remplir, 1\textsuperscript{o} que pour chacun des systèmes en question, $ax'^2+2bx'y'+cy'^2$ est premier à $\varDelta$, et 2\textsuperscript{o} que les entiers $x'$, $y'$ satisfont à la double inégalité:
\[
N(ax'+(b-\sqrt{D})y')<N(ax'+(b+\sqrt{D})y')\leqq\sigma^2N(ax'+(b-\sqrt{D})y')
\]
de même forme que (3), et qui résulte de cette dernière en multipliant par $N(n)$. Il est facile de prouver réciproquement que tout système $x'$, $y'$ qui satisfait à ces deux conditions, est en effet compris parmi ceux auxquels la nouvelle sommation doit s’étendre, et ne s’y présente qu’une fois. C’est à quoi l’on parvient, en assignant l’entier $n$ et le système $x$, $y$, l’un et l’autre entièrement déterminés, dont la combinaison fournit le système donné $x'$, $y'$. Soit à cet effet $x'=nx$, $y'=ny$, où $n$ désigne le plus grand diviseur commun primaire de $x$ et $y$, qui sera complètement déterminé ainsi que les entiers $x$ et $y$. Cela étant, il est évident que $n$ est premier à $\varDelta$, et l’on voit également sans difficulté que les entiers $x$ et $y$, premiers entre eux, satisfont aussi aux deux autres conditions auxquelles les systèmes $x$, $y$ sont assujettis. Cela est manifeste pour celle de ces conditions qui consiste en ce que $ax^2+2bxy+cy^2$ doit être premier à $\varDelta$, et pour prouver que la double inégalité (3) a pareillement lieu, il suffit de diviser par $N(n)$ celle que nous avons écrite plus haut et à laquelle $x'$ et $y'$ sont supposés satisfaire.

Après avoir ainsi reconnu la nature des systèmes $x'$, $y'$ que la nouvelle sommation doit embrasser, nous pouvons supprimer les accents des indéterminées $x'$ et $y'$. L’équation qu’il s’agissait de transformer, deviendra ainsi:
\begin{equation*}
8\Dsum\frac{1}{(N(n))^s}\cdot\Dsum\Dsqleg{D}{n}\frac{1}{(N(n))^s}=\Dsum\frac{1}{(N(ax^2+2bxy+cy^2))^s}+\Dcdots{3},\tag*{(9)}
\end{equation*}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{623}{XXXII}{603}\DHead{603}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}\DSig{}{76\textsuperscript{*}}}%
\Folio{L0623}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0623}{603}}%
\noindent où la double sommation indiquée dans le premier terme du second membre est supposée s’étendre aux valeurs simultanées $x$ et $y$ telles que $ax^2+2bxy+cy^2$ soit premier à $\varDelta$, et satisfaisant en outre à la condition (3). Quant aux autres termes, comme ils sont de même nature que celui dont nous venons de parler, et résultent de ce dernier en accentuant les lettres $a$, $b$, $c$, nous continuerons à ne pas les écrire. Il s’agit maintenant de transformer l’équation que nous venons d’obtenir, de manière qu’elle exprime le nombre des formes non-équivalentes qui répondent au déterminant $D$. Ce sera là l’objet du paragraphe suivant.

\par\Needspace{9\baselineskip}%
\begin{center}
\textls{Expression du nombre des classes au moyen d’une suite infinie double.}

\S. 18.
\end{center}

Pour parvenir au but que nous avons en vue, nous aurons à examiner ce que les différents termes de l’équation (9) du paragraphe précédent deviennent, lorsque la variable $s$ que cette équation contient, converge vers sa limite qui est l’unité.

I. Occupons-nous d’abord du second membre, en nous bornant toujours à considérer la première des sommes dont ce membre se compose. Comme indépendamment de la double condition d’inégalité à laquelle $x$ et $y$ sont supposés satisfaire, ces indéterminées doivent être telles que la valeur du trinôme $ax^2+2bxy+cy^2$ soit première à $\varDelta$, on conclut du \S. 15, III que les valeurs simultanées de $x$ et $y$ que la sommation embrasse, peuvent être distribuées en systèmes de la forme:
\begin{equation*}
x=v\varDelta+\alpha,\quad y=w\varDelta+\gamma,\tag*{(1)}
\end{equation*}
où $v$, $w$ et $\alpha$, $\gamma$ désignent des entiers complexes, les deux premiers indéterminés et les deux derniers déterminés, et que le nombre de ces systèmes est toujours $N(\varDelta)\psi(\varDelta)$. La somme dont il s’agit se décompose ainsi en $N(\varDelta)\psi(\varDelta)$ sommes partielles, telles que la suivante:
\begin{equation*}
\Dsum\frac{1}{(N(ax^2+2bxy+cy^2))^s},\tag*{(2)}
\end{equation*}
où le signe sommatoire doit s’étendre à toutes les valeurs de $x$ et $y$, données par les formules (1), et en outre telles que l’on ait:
\begin{equation*}
N(ax+(b-\sqrt{D})y)<N(ax+(b+\sqrt{D})y)\leqq\sigma^2N(ax+(b-\sqrt{D})y).\tag*{(3)}
\end{equation*}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{624}{XXXII}{604}\DHead{604}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}}%
\Folio{L0624}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0624}{604}}%
Pour évaluer la somme partielle (2), soit $z$ une variable positive, et proposons-nous de déterminer l’entier positif $Z$ qui exprime combien de fois dans la somme dont il s’agit, l’expression $N(ax^2+2bxy+cy^2)$ obtient une valeur non-supérieure à $z$. On sent que $Z$ est une fonction discontinue très compliquée de la variable $z$; mais il ne s’agira pas d’obtenir cette fonction avec une exactitude absolue, et il suffira de connaître son expression-limite, c’est-à-dire une expression dont le rapport à $Z$ converge vers l’unité, lorsque la variable $z$ devient infinie. D’après ce qui précède, l’entier $Z$ désigne le nombre des combinaisons $v$, $w$ pour lesquelles on a, outre la condition (3), celle que nous allons écrire:
\[N(ax^2+2bxy+cy^2)\leqq z,\]
ou ce qui revient au même, celle-ci:
\begin{equation*}
N(ax+(b+\sqrt{D})y)N(ax+(b-\sqrt{D})y)\leqq zN(a),\tag*{(4)}
\end{equation*}
$x$ et $y$ étant supposés remplacés dans les conditions (3) et (4) par les expressions (1).

Observons maintenant que, comme il ne s’agit que d’obtenir le nombre des combinaisons $v$, $w$ qui satisfont aux inégalités précédentes, nous pouvons remplacer les entiers $v$, $w$ par d’autres indéterminées $v'$, $w'$, entières ou non, mais tellement liées à $v$ et $w$ qu’à toute combinaison $v$, $w$ réponde une combinaison unique $v'$, $w'$, et réciproquement. Soit, pour abréger, $z=\frac{1}{\zeta^4}$, où $\zeta$ est supposé positif; il est facile de voir que nous remplirons la condition énoncée en posant les équations linéaires:
\[v'=\left(v+\frac{\alpha}{\varDelta}\right)\zeta,\quad w'=\left(w+\frac{\gamma}{\varDelta}\right)\zeta,\]
en vertu desquelles, $\zeta$ étant réel et $v$, $w$ désignant des entiers complexes indéterminés, $v'$ et $w'$ exprimeront l’un et l’autre des nombres complexes, dont les deux parties sont les termes généraux de progressions arithmétiques réelles, ayant la quantité $\zeta$ pour raison commune. Au moyen de ces expressions les formules (1) que nous avons à substituer dans les conditions (3) et (4), deviennent:
\[x=\frac{v'\varDelta}{\zeta},\quad y=\frac{w'\varDelta}{\zeta}.\]
Si maintenant l’on effectue la substitution dont il s’agit, et que l’on multiplie ensuite les inégalités (3) et (4) respectivement par $\frac{\zeta^2}{N(\varDelta)}$ et $\frac{\zeta^4}{N(\varDelta^2)}$, il viendra%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{625}{XXXII}{605}\DHead{605}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}}%
\Folio{L0625}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0625}{605}}%
simplement:
\begin{equation*}
\left\{\begin{aligned}
&N(av'+(b-\sqrt{D})w')<N(av'+(b+\sqrt{D})w')\leqq\sigma^2N(av'+(b-\sqrt{D})w'),\\
&N(av'+(b+\sqrt{D})w')N(av'+(b-\sqrt{D})w')\leqq N\left(\frac{a}{\varDelta^2}\right),
\end{aligned}\right.\tag*{(5)}
\end{equation*}
de sorte que le nombre $Z$ qu’il s’agit de déterminer, coïncide maintenant avec celui des combinaisons $v'$, $w'$ qui satisfont à ces dernières inégalités, dans lesquelles $v'$ et $w'$ ont la signification indiquée plus haut.

Il faut maintenant remplacer les nombres complexes, contenus dans ces inégalités, par leurs éléments réels. Posons pour cela:
\begin{equation*}
v'=x+x'i,\quad w'=y+y'i,\tag*{(6)}
\end{equation*}
où les quatre quantités réelles $x$, $x'$, $y$, $y'$ sont les termes généraux d’autant de progressions arithmétiques, indéfiniment prolongées dans les deux sens et dont la raison commune est $\zeta$. Posons encore:
\begin{equation*}
a=\alpha+\alpha'i,\quad b=\beta+\beta'i,\quad \sqrt{D}=\delta+\delta'i,\tag*{(7)}
\end{equation*}
$\alpha$, $\alpha'$, $\beta$, $\beta'$, $\delta$, $\delta'$ étant des constantes réelles, et soit enfin, pour abréger:
\begin{equation*}
\left\{\begin{alignedat}{3}
p&=\alpha x-\alpha'x',&\quad q&=\beta y-\beta'y',&\quad r&=\delta y-\delta'y',\\
p'&=\alpha'x+\alpha x',&\quad q'&=\beta'y+\beta y',&\quad r'&=\delta'y+\delta y'.
\end{alignedat}\right.\tag*{(8)}
\end{equation*}
En substituant les expressions (6) et (7), les inégalités (5) prendront la forme:
\begin{equation*}
\left\{\begin{aligned}
&(p+q-r)^2+(p'+q'-r')^2<(p+q+r)^2+(p'+q'+r')^2\\
&\qquad\qquad\qquad\qquad\leqq\sigma^2((p+q-r)^2+(p'+q'-r')^2),\\
&((p+q+r)^2+(p'+q'+r')^2)((p+q-r)^2+(p'+q'-r')^2)\leqq N\left(\frac{a}{\varDelta^2}\right).
\end{aligned}\right.\tag*{(9)}
\end{equation*}

Il est maintenant facile de reconnaître que l’entier $Z$, lorsque la variable $\zeta$ dont il est fonction, devient infiniment petite, dépend de l’intégrale suivante:
\begin{equation*}
\int\!\int\!\int\!\int dx\,dx'\,dy\,dy'=A,\tag*{(10)}
\end{equation*}
dans laquelle les différentielles $dx$, $dx'$, $dy$, $dy'$ sont considérées comme positives, et qui est supposée s’étendre à toutes les valeurs des variables $x$, $x'$, $y$, $y'$ compatibles avec les conditions (9). En effet, si dans l’intégrale précédente l’on considère les quatre différentielles comme constantes et égales à $\zeta$, tous les éléments de cette intégrale auront la valeur commune $\zeta^4$, de sorte que l’intégrale sera égale au produit de $\zeta^4$ par le nombre des combinaisons $x$, $x'$, $y$, $y'$ qui satisfont aux conditions (9), et dans lesquelles les variables sont supposées%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{626}{XXXII}{606}\DHead{606}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}}%
\Folio{L0626}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0626}{606}}%
croître de la différence constante $\zeta$. Or, ce dernier nombre étant précisément l’entier $Z$, on aura pour une valeur infiniment petite de $\zeta$:
\[Z\zeta^4=A,\]
ou ce qui revient au même:
\begin{equation*}
Z=Az,\tag*{(11)}
\end{equation*}
$z$ étant supposé infini. Il est encore facile de s’assurer qu’en même temps que le rapport des deux membres de cette dernière équation tend vers la limite 1, leur différence croît moins rapidement qu’une puissance de $z$, dont l’exposant constant serait tant soit peu supérieur à $\frac{3}{4}$, et généralement à $\frac{m-1}{m}$, s’il s’agissait d’une intégrale de l’ordre $m$\DMark{*)}\PrintNote{L0626-1}{606}{\DMark{*)}\, Le principe dont nous faisons usage dans le texte, est évident et résulte immédiatement de la notion même d’une intégrale multiple, considérée comme une somme d’éléments infiniment petits, lorsque, comme il arrive ici, les variables ne doivent pas obtenir des valeurs infinies dans les intégrations qu’il s’agit d’effectuer; mais il est bon d’ajouter que si, l’intégrale elle-même restant toujours finie, cette dernière circonstance n’avait plus lieu, l’application du même principe pourrait conduire à des résultats entièrement erronés, ce dont il est facile de voir la raison, et comme on peut d’ailleurs s’en assurer par des exemples, en considérant une intégrale double exprimant une aire finie, comprise entre une courbe et son asymptote. Quant à l’assertion que nous venons d’avancer et d’après laquelle les variables $x$, $x'$, $y$, $y'$ ne sauraient être infinies dans notre cas, elle résulte trop simplement des conditions (9), pour qu’il soit nécessaire de nous y arrêter.}.

Tout se réduit donc maintenant à obtenir la valeur $A$ de l’intégrale (10). Pour y parvenir, on pourrait faire usage d’une substitution unique, mais le calcul devient beaucoup plus simple, si l’on emploie plusieurs substitutions successives. Observons que, l’ordre des intégrations étant arbitraire, nous pouvons considérer les intégrations relatives à $x$ et $x'$ comme devant être effectuées les premières, et que rien ne s’oppose alors à ce que nous remplacions les variables $x$ et $x'$ par de nouvelles variables $t$ et $t'$, liées aux premières par des équations qui contiennent $y$ et $y'$, pourvu que dans ces équations l’on traite $y$ et $y'$ comme des constantes. Posons donc:
\[t=p+q,\quad t'=p'+q',\]
$p$, $q$, $p'$, $q'$ désignant les expressions linéaires (8). Si l’on applique la formule connue qui sert à la transformation des intégrales doubles, on trouvera que le produit $dx\,dx'$ devra être remplacé par:
\[\frac{1}{\alpha^2+\alpha'^2}\,dt\,dt'=\frac{1}{N(a)}\,dt\,dt'.\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{627}{XXXII}{607}\DHead{607}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}}%
\Folio{L0627}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0627}{607}}%
En substituant cette dernière expression dans l’intégrale et les nouvelles variables dans les conditions (9), qui définissent l’étendue des intégrations, on aura:
\begin{gather*}
\int\!\int\!\int\!\int dt\,dt'\,dy\,dy'=AN(a),\\
(t-r)^2+(t'-r')^2<(t+r)^2+(t'+r')^2<\sigma^2((t-r)^2+(t'-r')^2),\\
((t+r)^2+(t'+r')^2)((t-r)^2+(t'-r')^2)<N\left(\frac{a}{\varDelta^2}\right),
\end{gather*}
où nous avons supprimé les signes d’égalité qui accompagnaient ceux d’inégalité et qui sont désormais inutiles, les conditions précédentes se rapportant maintenant à des variables continues. Si en second lieu, $t$ et $t'$ étant considérés comme constants, nous remplaçons les variables $y$ et $y'$ à leur tour par de nouvelles variables $r$ et $r'$, liées à $y$ et $y'$ par les deux dernières des formules (8), l’intégrale deviendra:
\[\int\!\int\!\int\!\int dt\,dt'\,dr\,dr'=AN(a\sqrt{D}),\]
les conditions qui en définissent l’étendue, étant toujours celles que nous venons d’écrire. Distribuons actuellement les quatre variables en ces deux groupes: $t$, $r$; $t'$, $r'$, et remplaçons-les respectivement par ces deux nouveaux groupes: $x$, $x'$; $y$, $y'$, liés aux précédents par les équations:
\[x=t-r,\quad x'=t+r;\quad y=t'-r',\quad y'=t'+r',\]
en vertu desquelles il faudra mettre $\frac{1}{2}dx\,dx'$, $\frac{1}{2}dy\,dy'$ respectivement à la place de $dt\,dr$, $dt'\,dr'$. L’intégrale et les conditions qui s’y rapportent, se changeront ainsi en:
\begin{gather*}
\int\!\int\!\int\!\int dx\,dy\,dx'\,dy'=4AN(a\sqrt{D}),\\
x^2+y^2<x'^2+y'^2<\sigma^2(x^2+y^2),\quad (x^2+y^2)(x'^2+y'^2)<N\left(\frac{a}{\varDelta^2}\right).
\end{gather*}
Remplaçons maintenant les variables de chacun des groupes $x$, $y$ et $x'$, $y'$ par des coordonnées polaires, en posant:
\[x=\varrho\cos\theta,\quad y=\varrho\sin\theta;\quad x'=\varrho'\cos\theta',\quad y'=\varrho'\sin\theta',\]
où il importe de remarquer qu’indépendamment des conditions auxquelles les nouvelles variables doivent satisfaire en vertu des inégalités précédentes, il faudra regarder $\varrho$ comme positif et $\theta$ comme étant compris entre les limites 0 et $2\pi$, pour qu’à une même combinaison $x$, $y$ ne réponde pas plus d’une combinaison $\varrho$, $\theta$, et que $\varrho'$, $\theta'$ doivent être assujettis à la même limitation. Par%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{628}{XXXII}{608}\DHead{608}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}}%
\Folio{L0628}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0628}{608}}%
l’introduction de ces nouvelles variables, il viendra:
\[\int\!\int\!\int\!\int\varrho\varrho'\,d\varrho\,d\varrho'\,d\theta\,d\theta'=4AN(a\sqrt{D}),\quad \varrho^2<\varrho'^2<\sigma^2\varrho^2,\quad \varrho^2\varrho'^2<N\left(\frac{a}{\varDelta^2}\right).\]
Les conditions d’inégalité ne contenant pas les variables $\theta$ et $\theta'$, les intégrations qui s’y rapportent, devront s’étendre depuis 0 jusqu’à $2\pi$; en effectuant ces deux intégrations et remplaçant en outre $\varrho^2$, $\varrho'^2$ respectivement par $\varrho$, $\varrho'$, de sorte que ces nouvelles variables devront être considérées comme positives, on trouvera:
\[\int\!\int d\varrho\,d\varrho'=\frac{4}{\pi^2}AN(a\sqrt{D}),\quad \varrho<\varrho'<\sigma^2\varrho,\quad \varrho\varrho'<N\left(\frac{a}{\varDelta^2}\right).\]
Si maintenant, $\varrho$ étant regardé comme constant, nous remplaçons $\varrho'$ par une nouvelle variable $\nu$, déterminée par l’équation $\varrho'=\nu\varrho$, et qui en vertu de ce qui précède, doit être considérée comme positive, nous aurons d’abord:
\[\int\!\int\varrho\,d\varrho\,d\nu=\frac{4}{\pi^2}AN(a\sqrt{D}),\quad 1<\nu<\sigma^2,\quad \varrho^2<\frac{1}{\nu}N\left(\frac{a}{\varDelta^2}\right),\]
et par suite, en effectuant l’intégration relative à $\varrho$, et qui doit s’étendre depuis $\varrho^2=0$ jusqu’à $\varrho^2=\frac{1}{\nu}N\left(\frac{a}{\varDelta^2}\right)$:
\[\int\frac{d\nu}{\nu}=\frac{8}{\pi^2}AN(\varDelta^2\sqrt{D}),\quad 1<\nu<\sigma^2,\]
d’où l’on conclut enfin:
\[A=\frac{\pi^2\log\sigma}{4N(\varDelta^2\sqrt{D})}.\]

Après avoir ainsi déterminé le coefficient $A$, contenu dans l’équation (11), il sera facile de voir ce que la somme partielle (2) devient, lorsque l’exposant $s$ converge vers l’unité, ou ce qui revient au même, lorsque la variable positive $\varrho$, supposée liée à $s$ par l’équation $s=1+\varrho$, est considérée comme infiniment petite. En effet, comme la fonction $Z$ qui exprime combien de fois dans la somme en question, l’expression $N(ax^2+2bxy+cy^2)$ obtient une valeur qui ne surpasse pas celle de $z$, est telle que les deux rapports:
\[\frac{Z}{Az},\quad\frac{Z-Az}{z^\gamma},\]
où $\gamma$ désigne une constante supérieure à la fraction $\frac{3}{4}$, convergent le premier vers une limite égale à l’unité, le second vers la limite zéro, lorsque la variable $z$ devient plus grande que toute grandeur donnée, on conclut sur-le-champ, du%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{629}{XXXII}{609}\DHead{609}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}\DSig{G. Lejeune Dirichlet’s Werke.}{77}}%
\Folio{L0629}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0629}{609}}%
lemme démontré dans le \S. 1 du Mémoire déjà plusieurs fois cité\DMark{\textsuperscript{1})}\PrintNote{L0629-2}{609}{\DMark{\textsuperscript{1})}\, S. 415 und 416 dieser Ausgabe von G. Lejeune Dirichlet’s Werken.\qquad K.}, que pour une valeur infiniment petite de $\varrho$, la somme (2) prend cette forme très simple:
\[
\frac{A}{\varrho}=\frac{\pi^2\log\sigma}{4N(\varDelta^2\sqrt{D})}\,\frac{1}{\varrho}\DMark{*)}.
\]\PrintNote{L0629-1}{609}{\DMark{*)}\, Quoique les deux propriétés dont nous venons de faire usage, ressortent l’une et l’autre avec évidence des considérations indiquées plus haut, il peut être bon de faire remarquer que la première de ces propriétés suffit à elle seule pour en tirer la conclusion que nous venons d’énoncer. C’est ce qui résulte d’une remarque déjà faite dans le Mémoire précédent, et d’après laquelle le lemme dont il s’agit, comporte plus d’étendue qu’il n’a été nécessaire de lui donner à l’endroit cité. Il est en effet facile de reconnaître que la vérité de ce lemme ne suppose qu’une seule condition, consistant en ce que la fonction, désignée par $f(t)$ dans son énoncé, doit être telle que l’on ait $\frac{f(t)}{t}=c$, lorsque $t$ obtient une valeur infinie. Pour s’en assurer, on n’aura qu’à apporter une modification assez légère et qui se présente facilement, à la démonstration qui a été exposée dans le Mémoire précédent.}
Cette expression ne présente rien qui soit particulier à la somme partielle que nous avons considérée, ni même rien qui soit particulier à la somme totale dont cette somme partielle fait partie, puisqu’elle n’est fonction que du seul déterminant $D$, commun à toutes les formes quadratiques contenues dans le second membre de l’équation (9) du \S. 17. On voit donc qu’il suffit de la multiplier par le nombre $N(\varDelta)\psi(\varDelta)$ des sommes partielles contenues dans une même somme totale, et par celui des formes qui constituent un système complet relativement au déterminant $D$, pour en conclure la valeur du second membre de l’équation dont il s’agit, lorsqu’on y considère $\varrho$ comme infiniment petit. Il viendra ainsi:
\begin{equation*}\tag*{(12)}
H\,\frac{\pi^2\psi(\varDelta)\log\sigma}{4N(\varDelta\sqrt{D})}\,\frac{1}{\varrho},
\end{equation*}
$H$ désignant le nombre des classes qui répondent au déterminant $D$.

II. Il s’agit maintenant de considérer le premier membre de l’équation citée. Ce membre pouvant se mettre sous la forme:
\[
4\Dsum\frac{1}{(N(n))^s}\cdot2\Dsum\Dsqleg{D}{n}\frac{1}{(N(n))^s},
\]
occupons-nous d’abord du premier de ces deux facteurs. Comme la somme dont il s’agit, doit s’étendre à tous les entiers $n$, premiers à $\varDelta$ et en outre primaires, il est évident que nous pouvons faire abstraction de la dernière de ces deux conditions, pourvu qu’en même temps nous omettions le facteur 4. Les valeurs que $n$ doit recevoir, peuvent se distribuer en systèmes de la forme%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{630}{XXXII}{610}\DHead{610}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}}%
\Folio{L0630}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0630}{610}}%
$n=v\varDelta+\alpha$, $v$ et $\alpha$ désignant des entiers complexes, le premier indéterminé, le second déterminé pour chaque système, et devant être égalé successivement à tous ceux des termes d’un système de résidus pour le module $\varDelta$ qui n’ont pas de diviseur commun avec ce module. Considérons la somme partielle, répondant à l’un quelconque de ces termes, et qui est:
\[
\Dsum\frac{1}{(N(v\varDelta+\alpha))^{1+\varrho}}.
\]
Pour en obtenir la valeur, soit $z$ une variable positive et $Z$ la fonction discontinue de $z$ qui exprime le nombre des entiers $v$ pour lesquels on a:
\[
N(v\varDelta+\alpha)\leqq z.
\]
Si nous posons, pour abréger, $z=\frac{1}{\zeta^2}$, $\zeta$ étant positif, et que nous remplacions $v$ par une nouvelle indéterminée $v'$ telle qu’on ait:
\[
v'=\left(v+\frac{\alpha}{\varDelta}\right)\zeta,
\]
l’inégalité précédente se changera en celle-ci:
\[
N(v')\leqq\frac{1}{N(\varDelta)},
\]
et $Z$ désignera alors le nombre des valeurs $v'$ qui satisfont à cette condition. Or, en posant $v'=x+x'i$, $x$ et $x'$ seront évidemment les termes généraux de deux suites dont la première différence est constante et égale à $\zeta$; on voit donc, comme plus haut, que pour une valeur infinie de $z$, on aura $Z=Bz$, $B$ désignant l’intégrale:
\[
\int\!\int dx\,dx',\quad x^2+x'^2<\frac{1}{N(\varDelta)}.
\]
Mais cette intégrale étant évidemment égale à $\frac{\pi}{N(\varDelta)}$, on conclura du lemme déjà employé dans le numéro précédent que la somme partielle que nous considérons, se réduit simplement à $\frac{\pi}{N(\varDelta)}\frac{1}{\varrho}$ lorsque la variable $\varrho$ est supposée devenir moindre que toute grandeur donnée; d’où il suit enfin:
\begin{equation*}\tag*{(13)}
4\Dsum\frac{1}{(N(n))^{1+\varrho}}=\frac{\pi\psi(\varDelta)}{N(\varDelta)}\,\frac{1}{\varrho},
\end{equation*}
le signe sommatoire s’étendant, comme dans l’équation (9) du \S. 17, à tous les entiers $n$ premiers à $\varDelta$ et en outre primaires.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{631}{XXXII}{611}\DHead{611}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}\DSig{}{77\textsuperscript{*}}}%
\Folio{L0631}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0631}{611}}%
III. Pour mettre enfin la seconde des deux sommes, rappelées au commencement du numéro précédent, sous la forme appropriée à notre but, il faut distinguer plusieurs cas différents que le déterminant $D$ peut présenter. Observons pour cela que, si nous réunissons en un seul carré tous les facteurs doubles de $D$, nous pourrons toujours mettre cet entier sous la forme:
\begin{equation*}\tag*{(14)}
D=\chi QV^2,
\end{equation*}
$\chi$ ayant l’une de ces quatre valeurs:
\begin{equation*}\tag*{(15)}
\chi=1,\quad\chi=i,\quad\chi=1+i,\quad\chi=i(1+i),
\end{equation*}
et $Q$ ou $-Q$ désignant un produit de facteurs simples impairs et primaires, tous inégaux, sans exclure le cas où l’on aurait $Q=\pm1$, qui ne peut toutefois avoir lieu qu’autant qu’on n’a pas $\chi=1$, les déterminants carrés étant toujours exclus. Nous ajouterons que si les entiers $\chi$, $Q$, $V$ doivent être tels que nous venons de les définir, ils seront complètement déterminés pour tout déterminant donné, si ce n’est que $Q$, $V^2$ peuvent être simultanément remplacés par $-Q$, $(Vi)^2$.

Cela posé, nous allons transformer l’expression $\Dsqleg{D}{n}$ au moyen des équations ($e$) et ($f$) du \S. 8. On a d’abord évidemment en vertu des équations citées:
\[
\Dsqleg{D}{n}=\Dsqleg{\chi QV^2}{n}=\Dsqleg{\chi}{n}\Dsqleg{Q}{n}=\Dsqleg{\chi}{n}\Dsqleg{n}{Q}.
\]
Pour transformer le facteur $\Dsqleg{\chi}{n}$, il devient nécessaire d’introduire explicitement les deux entiers réels contenus dans $n$; posons donc $n=\lambda+\nu i$, $\lambda$ et $\nu$ étant respectivement des formes $4k+1$, $2k$. Il viendra alors suivant les quatre cas déjà distingués (15), et en ayant égard aux deux premières des équations ($f$) citées:
\begin{gather*}
\Dsqleg{\chi}{n}=1,\quad\Dsqleg{\chi}{n}=(-1)^{\frac{1}{4}(\lambda^2+\nu^2-1)},\\
\Dsqleg{\chi}{n}=(-1)^{\frac{1}{8}((\lambda+\nu)^2-1)},\quad\Dsqleg{\chi}{n}=(-1)^{\frac{1}{4}(\lambda^2+\nu^2-1)+\frac{1}{8}((\lambda+\nu)^2-1)}.
\end{gather*}
Pour réunir ces quatre expressions en une seule formule, nous poserons $\delta=\pm1$, $\varepsilon=\pm1$, les signes ambigus étant choisis suivant les quatre cas que $\chi$ peut présenter en vertu des équations (15), comme il suit:
\begin{equation*}\tag*{(16)}
\delta=1,\quad\varepsilon=1;\quad\delta=-1,\quad\varepsilon=1;\quad\delta=1,\quad\varepsilon=-1;\quad\delta=-1,\quad\varepsilon=-1.
\end{equation*}
Cette convention admise, nous aurons pour tous les cas:
\[
\Dsqleg{\chi}{n}=\delta^{\frac{1}{4}(\lambda^2+\nu^2-1)}\,\varepsilon^{\frac{1}{8}((\lambda+\nu)^2-1)}.
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{632}{XXXII}{612}\DHead{612}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}}%
\Folio{L0632}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0632}{612}}%
\noindent Au moyen de cette dernière expression et de celles déjà obtenues, le facteur du premier membre de l’équation (9) du \S. 17, qu’il s’agissait de transformer, prendra la forme:
\begin{equation*}\tag*{(17)}
2\Dsum\Dsqleg{D}{n}\frac{1}{(N(n))^{1+\varrho}}=2\Dsum\delta^{\frac{1}{4}(\lambda^2+\nu^2-1)}\,\varepsilon^{\frac{1}{8}((\lambda+\nu)^2-1)}\Dsqleg{\lambda+\nu i}{Q}\frac{1}{(\lambda^2+\nu^2)^{1+\varrho}}.
\end{equation*}

IV. Si maintenant nous substituons les expressions (12), (13) et (17) dans l’équation citée, et que nous effacions le facteur $\frac{1}{\varrho}$ et les autres facteurs communs aux deux membres, l’équation dont il s’agit, prendra la forme:
\begin{equation*}\tag*{(18)}
H=\frac{8N(\sqrt{D})}{\pi\log\sigma}\Dsum\delta^{\frac{1}{4}(\lambda^2+\nu^2-1)}\,\varepsilon^{\frac{1}{8}((\lambda+\nu)^2-1)}\Dsqleg{\lambda+\nu i}{Q}\frac{1}{(\lambda^2+\nu^2)^{1+\varrho}}.
\end{equation*}
Telle est la suite infinie double qui exprime le nombre des classes pour un déterminant quelconque non-carré $D$, et dans laquelle nous avons conservé la quantité infiniment petite $\varrho$, qui ne doit être annulée qu’après que l’on aura fixé l’ordre dans lequel les termes de la double somme doivent se suivre, pour que cette somme soit en effet la limite de celle qui répond à une valeur infiniment petite de la variable positive $\varrho$. La signification des lettres qui entrent dans l’équation, a été fixée dans ce qui précède, et l’on devra se rappeler que la double sommation doit s’étendre à tous les couples d’entiers réels $\lambda$ et $\nu$, respectivement des formes $4k+1$, $2k$, et tels que l’entier complexe correspondant $\lambda+\nu i$ soit premier à $D$.

Pour effectuer la double sommation, il faudra d’abord transformer le facteur $\Dsqleg{\lambda+\nu i}{Q}$ au moyen de l’équation ($h$) du \S. 8, et remplacer ensuite les nouveaux symboles ainsi introduits par une suite finie de sinus ou de cosinus, en se servant pour cet objet des formules connues dues à M. \textsc{Gauss}. Après ces deux substitutions, l’une des deux sommations pourra être exécutée au moyen d’une suite trigonométrique, dont la somme a été donnée par \textsc{Euler}, et la suite infinie double, réduite par-là à une série simple, se décomposera alors en plusieurs séries partielles qui rentrent dans celles par lesquelles \textsc{Abel} et M. \textsc{Jacobi} ont développé les fonctions trigonométriques de l’amplitude d’une fonction elliptique de première espèce. Mais si avec le secours des formules dont les illustres géomètres que nous venons de citer, ont enrichi l’Analyse, la sommation en elle-même ne présente pas de difficulté réelle et n’exige que peu d’espace, il n’en est pas de même de la discussion à laquelle il faut soumettre%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{633}{XXXII}{613}\DHead{613}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}}%
\Folio{L0633}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0633}{613}}%
le résultat qui s’en déduit, pour en reconnaître la véritable nature. Comme le résultat dont il s’agit, se trouve dépendre de la division en parties égales de la fonction elliptique complète de première espèce, pour le cas où le module a la valeur $\sqrt{\frac{1}{2}}$, et où le nombre de ces parties égales est un entier complexe, et que la théorie des équations algébriques qui se rapportent à une telle division, n’a été qu’ébauchée jusqu’à présent\DMark{*)}\PrintNote{L0633-1}{613}{\DMark{*)}\, Voir un Mémoire d’\textsc{Abel}, inséré dans le Journal de \textsc{Crelle}, Tome III, p. 160\DMark{\textsuperscript{1})}.}\PrintNote{L0633-2}{613}{\DMark{\textsuperscript{1})}\, Oeuvres complètes de N. H. Abel, Édition de 1839, T. I, p. 221; Édition de 1881, T. I, p. 352.\qquad K.}, il sera nécessaire d’entrer à cet égard dans de nouveaux développements dont l’étendue excéderait de beaucoup les bornes que nous avons dû imposer à cette première partie de notre travail. C’est pourquoi et comme nous en avons déjà averti, nous réserverons ces détails pour la seconde partie, et nous terminerons celle-ci par l’examen des deux cas particuliers, déjà mentionnés dans le préambule du présent Mémoire.

\par\Needspace{9\baselineskip}%
\begin{center}
\textls{Examen de deux cas particuliers.}\\
\S. 19.
\end{center}

Les deux cas qu’il s’agit de considérer, sont ceux où le déterminant $D$ est un entier réel ou le produit d’un tel entier par $i$. Comme en vertu de l’équation (18) du paragraphe précédent, le nombre des classes est évidemment le même pour deux déterminants opposés, nous pourrons toujours considérer comme positif, l’entier dont il vient d’être question.

I. Soit en premier lieu $D$ un entier positif non-carré, et soit $S^2$ le plus grand carré réel qui divise $D$. Nous aurons alors l’un de ces deux cas:
\begin{equation*}\tag*{(1)}
D=PS^2,\quad D=2PS^2,
\end{equation*}
$P$ désignant un produit de nombres premiers positifs, impairs et tous inégaux, produit qui peut d’ailleurs se réduire à l’unité dans le second cas. Comme, en considérant $P$ comme complexe, cet entier ou son opposé est primaire et n’a que des facteurs simples inégaux, il suffit de mettre la seconde des équations (1) sous la forme $D=iP((1-i)S)^2$, pour reconnaître que les équations (14), (15) et (16) du \S. 18, qui se rapportent à un déterminant quelconque, donnent relativement au cas particulier qui nous occupe, $Q=P$, $\varepsilon=1$, $\delta=\pm1$, où il faut choisir le signe supérieur ou le signe inférieur dans la dernière de ces équations, selon que $D$ présente le premier ou le second des deux cas (1). En substituant%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{634}{XXXII}{614}\DHead{614}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}}%
\Folio{L0634}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0634}{614}}%
ces valeurs dans l’expression générale de $H$, et remplaçant en même temps $\sigma$ par sa valeur, donnée par la formule (3) du \S.~14, ainsi que $\Dsqleg{\lambda+\nu i}{P}$ par l’expression équivalente, fournie par la première des équations ($g$) du \S.~8, il viendra:
\begin{equation*}\tag*{(2)}
H=\frac{8D}{\pi\varkappa\log(\tau+\upsilon\sqrt{D})}\Dsum\delta^{\frac{1}{4}(\lambda^2+\nu^2-1)}\Dleg{\lambda^2+\nu^2}{P}\frac{1}{(\lambda^2+\nu^2)^{1+\varrho}},
\end{equation*}
de sorte que la somme double ne contient plus l’entier complexe $\lambda+\nu i$, mais seulement sa norme $\lambda^2+\nu^2$. Il est vrai que cet entier semble y entrer encore implicitement par la condition que $\lambda+\nu i$ doit être premier à $D$; mais ce dernier entier étant réel, on voit que la condition dont il s’agit, revient à celle que $D$ et $\lambda^2+\nu^2$ doivent être sans diviseur commun.

II. Considérons en second lieu un déterminant de la forme $D=D'i$, $D'$ étant un entier positif qu’il faudra seulement supposer tel que $2D'$ ne soit pas un carré, sans quoi $D$ serait lui-même un carré. Si nous désignons par $S'^2$ le plus grand carré réel qui divise $2D'$, nous aurons l’une ou l’autre de ces deux équations:
\begin{equation*}\tag*{(3)}
2D'=P'S'^2,\quad 2D'=2P'S'^2,
\end{equation*}
dans lesquelles $P'$ est un produit de nombres premiers positifs, impairs et inégaux, $S'$ étant pair dans la première de ces deux équations. Ces équations donnent respectivement celles-ci:
\[D=P'((1+i)\tfrac{1}{2}S')^2,\qquad D=P'iS'^2,\]
qu’il suffit de comparer aux équations déjà citées du \S.~18, pour voir que nous avons $Q=P'$, $\varepsilon=1$, $\delta=\pm1$, le signe supérieur ou le signe inférieur devant être choisi, selon que $2D'$ présente le premier ou le second des deux cas (3). Au moyen de ces valeurs et par des transformations analogues à celles que nous avons opérées dans le numéro précédent, l’on trouvera:
\begin{equation*}\tag*{(4)}
H=\frac{8D'}{\pi\varkappa\log(\tau+\upsilon\sqrt{2D'})}\Dsum\delta^{\frac{1}{4}(\lambda^2+\nu^2-1)}\Dleg{\lambda^2+\nu^2}{P'}\frac{1}{(\lambda^2+\nu^2)^{1+\varrho}},
\end{equation*}
$\varkappa$, $\tau$, $\upsilon$ ayant la même signification que dans l’équation (4) du \S.~14, et la double sommation devant s’étendre à tous les couples d’entiers réels $\lambda$, $\nu$, respectivement compris dans les formes $4k+1$, $2k$, et tels que $\lambda^2+\nu^2$ soit premier à $D'$.

III. Nous allons maintenant faire voir que les sommes doubles (2) et (4) peuvent être remplacées chacune par un produit de deux séries simples. La%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{635}{XXXII}{615}\DHead{615}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}}%
\Folio{L0635}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0635}{615}}%
transformation qu’il s’agit d’effectuer, n’est qu’une application très particulière de certaines équations générales dont nous avons eu à faire usage dans le Mémoire précédent (\S.~6, V.)\DMark{\textsuperscript{1})}\PrintNote{L0635-1}{615}{\DMark{\textsuperscript{1})}\, S. 456 dieser Ausgabe von G. Lejeune Dirichlet’s Werken.\qquad K.}; mais, pour mieux faire sentir le principe sur lequel cette transformation repose, il nous paraît préférable de la rattacher à un théorème arithmétique très simple et susceptible d’une démonstration tout élémentaire. Voici en quoi consiste ce théorème:

„$m$ désignant un entier positif et impair donné, le nombre des solutions de l’équation $m=x^2+y^2$, dans laquelle $x$ et $y$ sont des entiers réels indéterminés, est égal au quadruple excès du nombre des diviseurs (positifs) de $m$, qui sont compris dans la forme $4k+1$, sur celui de ces diviseurs qui ont la forme $4k+3$.“\,\DMark{*)}\PrintNote{L0635-2}{615}{\DMark{*)}\, Voyez pour la démonstration de ce théorème, dû à M. \textsc{Jacobi}, le Tome XII du Journal de \textsc{Crelle}, p. 167, ou le Mémoire cité, \S.~7.\DMark{\textsuperscript{2})}}\PrintNote{L0635-3}{615}{\DMark{\textsuperscript{2})}\, S. 463 dieser Ausgabe von G. Lejeune Dirichlet’s Werken.\qquad K.}

Comme les entiers $x$ et $y$ qui satisfont à l’équation précédente, sont toujours l’un pair, l’autre impair, on voit que si l’on considère l’un de ces entiers, le second par exemple, comme devant être pair, le nombre des solutions se réduira de moitié, et l’on voit également que si l’on suppose en outre $x$, pris avec son signe, de la forme $4k+1$, le nombre des solutions éprouvera une seconde réduction de même étendue, et deviendra simplement égal à l’excès défini dans l’énoncé, puisqu’à une même valeur de $y$ répondent toujours deux valeurs opposées de $x$, qui sont l’une de la forme $4k+1$, l’autre de la forme $4k+3$. Au moyen de ce résultat, il est facile de former l’équation générale que nous allons écrire:
\[\Dsum F(x^2+y^2)=\Dsum(-1)^{\frac{1}{2}(n-1)}F(nn'),\]
et dans laquelle la double sommation, indiquée dans le premier membre, doit s’étendre à tous les entiers positifs ou négatifs $x$ et $y$, respectivement compris dans les formes $4k+1$, $2k$, tandis que celle du second membre est supposée embrasser tous les entiers impairs et positifs $n$ et $n'$. D’après la manière dont cette équation subsiste, il est encore évident qu’elle ne cessera pas d’avoir lieu, si aux conditions énoncées nous ajoutons celles que $x^2+y^2$ soit premier à un entier réel donné $K$, et qu’il en soit de même du produit $nn'$, ces nouvelles conditions n’ayant d’autre effet que de supprimer les mêmes termes de part et d’autre. Ainsi restreintes, les indéterminées $x$ et $y$ auront la même signification%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{636}{XXXII}{616}\DHead{616}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}}%
\Folio{L0636}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0636}{616}}%
que celles désignées par $\lambda$ et $\nu$ dans les sommes (2) et (4), en supposant respectivement $K=D$ ou $K=D'$, tandis que $n$ et $n'$ devront être respectivement supposés premiers à $D$ ou à $D'$. Cela posé, si dans les deux sommes (2) et (4) nous remplaçons l’exposant de $\delta$, par le produit:
\[\tfrac{1}{4}(\lambda^2+\nu^2-1)\cdot\tfrac{1}{2}(\lambda^2+\nu^2+1)=\tfrac{1}{8}((\lambda^2+\nu^2)^2-1),\]
ce qui est permis, le facteur ajouté étant impair, il suffira de supposer la fonction arbitraire $F(z)$ de la forme:
\[\delta^{\frac{1}{8}(z^2-1)}\Dleg{z}{P}\frac{1}{z^{1+\varrho}},\]
pour conclure de l’équation en question que la somme double (2) est équivalente à celle-ci:
\[\Dsum(-1)^{\frac{1}{2}(n-1)}\,\delta^{\frac{1}{8}((nn')^2-1)}\Dleg{nn'}{P}\frac{1}{(nn')^{1+\varrho}},\]
où le signe $\Dsum$ se rapporte à tous les entiers positifs $n$ et $n'$, impairs et premiers à $D$. Observons maintenant que, l’exposant de $\delta$ étant toujours pair ou impair en même temps que le nombre $\frac{1}{8}(n^2-1)+\frac{1}{8}(n'^2-1)$, comme nous avons déjà eu occasion de le remarquer dans le \S.~8, nous pouvons le remplacer par ce dernier. Par cette substitution, le terme général de la somme précédente se changera en un produit de deux facteurs qui ne contiennent chacun qu’un seul des entiers $n$ et $n'$, de sorte que la somme elle-même prendra la forme d’un produit de deux séries simples. On obtient ainsi et en substituant dans l’équation (2), celle que nous allons écrire:
\begin{equation*}\tag*{($2'$)}
H=\frac{8D}{\pi\varkappa\log(\tau+\upsilon\sqrt{D})}\Dsum\delta^{\frac{1}{8}(n^2-1)}\Dleg{n}{P}\frac{1}{n}\cdot\Dsum(-1)^{\frac{1}{2}(n-1)}\delta^{\frac{1}{8}(n^2-1)}\Dleg{n}{P}\frac{1}{n},
\end{equation*}
chacune des deux sommations indiquées s’étendant à tous les entiers positifs $n$, impairs et premiers à $D$. Pour plus de simplicité, nous avons remplacé $n'$ par $n$, ce qui est permis, ces deux lettres ayant la même signification et ne se trouvant plus maintenant mêlées dans une même sommation. Nous avons en outre réduit à zéro la variable infiniment petite $\varrho$, les sommes précédentes étant en effet les limites de celles où l’on aurait conservé la quantité $\varrho$, pourvu que dans ces sommes l’on considère les entiers $n$ comme formant une suite croissante, comme il est facile de s’en assurer, et comme on l’a d’ailleurs prouvé, en établissant les résultats qu’il sera nécessaire de rappeler dans le numéro suivant.%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{637}{XXXII}{617}\DHead{617}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}\DSig{G. Lejeune Dirichlet’s Werke.}{78}}%
\Folio{L0637}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0637}{617}}%
L’équation (4) étant soumise aux mêmes transformations, se changera en celle-ci:
\begin{equation*}\tag*{($4'$)}
H=\frac{8D'}{\pi\varkappa\log(\tau+\upsilon\sqrt{2D'})}\Dsum\delta^{\frac{1}{8}(n^2-1)}\Dleg{n}{P'}\frac{1}{n}\cdot\Dsum(-1)^{\frac{1}{2}(n-1)}\delta^{\frac{1}{8}(n^2-1)}\Dleg{n}{P'}\frac{1}{n}.
\end{equation*}

IV. Il faut maintenant rappeler les résultats qui se rapportent aux formes quadratiques à coefficients réels, pour les comparer à ceux que nous venons d’établir. C’est ce que nous allons faire, en choisissant les notations de manière à faciliter la comparaison dont il s’agit. Dans le Mémoire précédent (\S.~6, éq.~23)\DMark{\textsuperscript{1})}\PrintNote{L0637-1}{617}{\DMark{\textsuperscript{1})}\, S. 456 dieser Ausgabe von G. Lejeune Dirichlet’s Werken.\qquad\DMark{\textsuperscript{2})}\,S. 451 dieser Ausgabe von G. Lejeune Dirichlet’s Werken.\quad K}, on a démontré que relativement à un déterminant positif non-carré $D$, le nombre des classes que nous désignerons par $h_1$, est donné par l’équation:
\begin{equation*}\tag*{(5)}
h_1=\frac{2\sqrt{D}}{\log(\tau+\upsilon\sqrt{D})}\Dsum\theta^{\frac{1}{2}(n-1)}\,\delta^{\frac{1}{8}(n^2-1)}\Dleg{n}{P}\frac{1}{n}.
\end{equation*}
Dans cette équation la signification des lettres $\tau$, $\upsilon$, $\delta$, $P$ et $n$ est la même que dans les équations précédentes (1), (2) et ($2'$), et la sommation a la même étendue que dans la dernière de ces équations. Quant à la lettre $\theta$, elle désigne l’unité positive ou négative, selon que $P$ est de la forme $4k+1$ ou $4k+3$. Si nous considérons en second lieu le déterminant opposé $-D$, et que nous dénotions par $h_2$ le nombre des classes qui y répondent, il résulte de l’équation (19)\DMark{\textsuperscript{2})} du paragraphe déjà cité, qu’on aura:
\begin{equation*}\tag*{(6)}
h_2=\frac{2\sqrt{D}}{\pi}\Dsum(-\theta)^{\frac{1}{2}(n-1)}\,\delta^{\frac{1}{8}(n^2-1)}\Dleg{n}{P}\frac{1}{n},
\end{equation*}
la signification de toutes les lettres et l’étendue de la sommation restant toujours les mêmes. Or, $\theta$ étant toujours de la forme $\pm1$, on voit que les deux séries contenues dans les équations (5) et (6), coïncident avec celles de l’équation ($2'$), de sorte qu’en divisant cette dernière par le produit des deux autres (5) et (6), on trouvera ce résultat très simple:
\[H=\frac{2}{\varkappa}h_1h_2.\]
L’autre cas qui est celui d’un déterminant de la forme $D'i$, conduit à un résultat analogue; il suffit pour l’obtenir, de remplacer dans ce qui précède, les équations (5) et (6), par celles qui expriment les nombres $h_1$ et $h_2$ des classes%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{638}{XXXII}{618}\DHead{618}{\footnotesize SUR LES FORMES QUADRATIQUES A COEFFICIENTS ET A INDÉTERMINÉES COMPLEXES.}}%
\Folio{L0638}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0638}{618}}%
réelles répondant aux déterminants $2D'$ et $-2D'$. On trouve alors:
\[H=\frac{1}{\varkappa}h_1h_2.\]
Nous avons donc ces deux théorèmes très remarquables:

„$D$ désignant un entier positif non-carré, soit $H$ le nombre des classes dans lesquelles se distribuent les formes à coefficients complexes et au déterminant $D$, soient encore $h_1$ et $h_2$ les nombres des classes pour les formes à coefficients réels, répondant respectivement aux deux déterminants $D$ et $-D$; toutes ces formes étant supposées telles que les coefficients extrêmes et le double coefficient moyen ne présentent pas de diviseur commun. Cela étant, on aura toujours:
\[H=2h_1h_2\quad\text{ou}\quad H=h_1h_2,\]
selon que l’équation indéterminée $t^2-Du^2=-1$ admettra des solutions réelles ou non.“

„$D$ désignant un entier positif dont le double ne soit pas un carré, si l’on suppose que les lettres $H$, $h_1$, $h_2$, en conservant une signification analogue à celle de l’énoncé précédent, se rapportent maintenant aux déterminants $Di$, $2D$, $-2D$, on aura:
\[H=h_1h_2\quad\text{ou}\quad 2H=h_1h_2,\]
selon que l’équation $t^2-2Du^2=-1$ admettra des solutions réelles ou non.“\,\DMark{*)}\PrintNote{L0638-1}{618}{\DMark{*)}\, On suppose tacitement dans ces énoncés, comme on le fait ordinairement, que pour un déterminant négatif on n’admette que des formes réelles dont les coefficients extrêmes soient positifs. Si l’on n’adoptait pas cet usage, le nombre $h_2$ aurait une valeur double de celle que nous lui supposons, et les deux énoncés seraient à modifier en conséquence.}

Quoique les théorèmes précédents ne contiennent aucun élément qui ne soit relatif aux nombres entiers, il paraît difficile de les établir par des considérations purement arithmétiques, tandis que la méthode mixte dont nous venons de faire usage, et qui est fondée en partie sur l’emploi de quantités variant par degrés insensibles, nous y a conduit de la manière la plus naturelle et, pour ainsi dire, sans effort.
\DRule%
\par\endgroup%
\Needspace{.49\textheight}\bigskip%
\DMarkPage{L0639}{XXXIII. Theory of numbers}%
\begingroup%
\PrintInfo{\DPage{639}{XXXIII}{619}\DHead{}{}\DSig{}{78\textsuperscript{*}}}%
\PrintInfo{\DPage{640}{XXXIII}{620}\DHead{}{}}%
\Folio{L0639}{Volume I\enspace / \enspace XXXIII}{contents-b}{\PrintNumber{L0639}{619}--\PrintNumber{L0640}{620}}%
\begin{center}
{\Large SUR LA THÉORIE DES NOMBRES.}

\smallskip

{\small PAR}

\smallskip

G. LEJEUNE DIRICHLET.
\end{center}

\DBand{Comptes rendus hebdomadaires des séances de l’Académie des Sciences, Tome X, p. 285---288.}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{641}{XXXIII}{621}\DHead{}{}}%
\Folio{L0641}{Volume I\enspace / \enspace XXXIII}{contents-b}{\PrintNumber{L0641}{621}}%
\begin{center}
{\large SUR LA THÉORIE DES NOMBRES.}

[Extrait d’une lettre adressée à M. \textsc{Liouville}.]
\end{center}

\DRule

En voyant dans votre Journal l’élégante traduction que M. \textsc{Terquem} a bien voulu faire de mon \textit{Mémoire sur la progression arithmétique}\DMark{*)}\PrintNote{L0641-1}{621}{\DMark{*)}\, Tome IV du Journal de \textsc{Liouville}, page 393\DMark{\textsuperscript{1})}.}\PrintNote{L0641-2}{621}{\DMark{\textsuperscript{1})}\, Bd.~II dieser Ausgabe von G. Lejeune Dirichlet’s Werken.\qquad K.}, j’ai eu l’idée d’étendre la même analyse aux formes quadratiques. En combinant cette analyse avec les considérations ingénieuses que M. \textsc{Gauss} développe dans les derniers numéros de sa cinquième section, on prouve non seulement que toute forme quadratique renferme une infinité de nombres premiers, mais encore qu’elle en contient qui soient d’une forme linéaire quelconque compatible avec la forme quadratique donnée.

Je me suis aussi beaucoup occupé dans ces derniers temps à étendre aux formes quadratiques à coefficients et indéterminées complexes, c’est-à-dire de la forme $t+u\sqrt{-1}$, les théorèmes qui ont lieu dans les cas ordinaires des entiers réels. Si l’on cherche en particulier à obtenir le nombre des formes quadratiques différentes qui existent dans cette hypothèse pour un déterminant donné, on arrive à ce résultat assez remarquable, que le nombre dont il s’agit dépend de la division de la lemniscate, de même que dans le cas des formes réelles et à déterminant positif, il se rattache à la section du cercle. Ce qui m’a surtout fait plaisir dans ce travail, c’est le parti qu’on y tire de considérations géométriques et particulièrement de la théorie des propriétés perspectives des figures. Au moyen de cet auxiliaire, la question qui d’abord, et considérée d’une manière purement analytique, paraît extrêmement compliquée, devient presque aussi simple que lorsqu’il s’agit de déterminants réels.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{642}{XXXIII}{622}\DHead{622}{\footnotesize SUR LA THÉORIE DES NOMBRES.}}%
\Folio{L0642}{Volume I\enspace / \enspace XXXIII}{contents-b}{\PrintNumber{L0642}{622}}%
Les recherches dont je viens de vous indiquer l’objet, m’ont conduit à un théorème remarquable par sa simplicité et qui ne paraît pas sans importance pour la théorie des équations indéterminées des degrés supérieurs au second, matière encore très peu cultivée. Voici en quoi consiste ce théorème:

„Si l’équation:
\begin{equation*}
\tag*{(1)}
s^n+a s^{n-1}+\Dcdots{3}+gs+h=0,
\end{equation*}
à coefficients entiers, n’a pas de diviseur rationnel, et si parmi ses racines:
\[
\alpha,\ \beta,\quad\Ddots{3},\quad\omega
\]
il y en a au moins une qui soit réelle, je dis que l’équation indéterminée:
\begin{equation*}
\tag*{(2)}
F(x,\ y,\ \Ddots{3},\ z)=\varphi(\alpha)\varphi(\beta)\Ddots{3}\varphi(\omega)=1,
\end{equation*}
où l’on a posé pour abréger:
\[
\varphi(\alpha)=x+\alpha y+\Dcdots{3}+\alpha^{n-1}z,
\]
a toujours une infinité de solutions entières.“

Pour établir ce théorème, il faut d’abord faire voir qu’il existe au moins un entier $m$ tel que l’équation:
\begin{equation*}
\tag*{(3)}
F(x,\ y,\ \Ddots{3},\ z)=m
\end{equation*}
ait une infinité de solutions. C’est à quoi l’on peut parvenir par différents moyens. Dans le cas du second degré, la chose, qui pour ce cas n’est pas nouvelle, résulte immédiatement des propriétés des fractions continues.

L’équation (3) ayant une infinité de solutions, il en existera deux telles que l’on ait:
\[
F(x,\ y,\ \Ddots{3},\ z)=m,\qquad F(x',\ y',\ \Ddots{3},\ z')=m,
\]
et en même temps:
\begin{equation*}
\tag*{(4)}
x\equiv x',\ \ y\equiv y',\ \ \Ddots{3},\ \ z\equiv z'\Dmod{m}.
\end{equation*}
Cela posé, si nous considérons la fraction:
\[
\frac{x'+\alpha y'+\Dcdots{3}+\alpha^{n-1}z'}{x+\alpha y+\Dcdots{3}+\alpha^{n-1}z},
\]
on pourra évidemment, en multipliant par:
\[
\varphi(\beta)\quad\Ddots{3}\quad\varphi(\omega),
\]
lui donner la forme:
\[
\frac{X+\alpha Y+\Dcdots{3}+\alpha^{n-1}Z}{m},
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{643}{XXXIII}{623}\DHead{623}{\footnotesize SUR LA THÉORIE DES NOMBRES.}}%
\PrintInfo{\DPage{644}{XXXIII}{624}\DHead{}{}}%
\Folio{L0643}{Volume I\enspace / \enspace XXXIII}{contents-b}{\PrintNumber{L0643}{623}--\PrintNumber{L0644}{624}}%
\noindent où $X,\ Y,\ \Ddots{3},\ Z$ sont des fonctions entières et à coefficients entiers de:
\[
x,\ y,\quad\Ddots{3},\quad z,\qquad x',\ y',\quad\Ddots{3},\quad z'.
\]
Je dis maintenant que $X,\ Y,\ \Ddots{3},\ Z$ sont des multiples de $m$. Pour le faire voir, admettons pour un instant que dans ces expressions:
\[
x',\quad y',\quad\Ddots{3},\quad z'
\]
soient changés en:
\[
x,\quad y,\quad\Ddots{3},\quad z,
\]
changement par lequel $X,\ Y,\ \Ddots{3},\ Z$ resteront, en vertu des congruences (4), congrus à eux-mêmes. Par le changement dont il s’agit:
\[
X+\alpha Y+\Dcdots{3}+\alpha^{n-1}Z
\]
doit devenir égal à $m$, ce qui ne peut arriver [l’équation (1) n’ayant pas de diviseurs rationnels] qu’autant que:
\[
X,\quad Y,\quad\Ddots{3},\quad Z
\]
deviennent respectivement:
\[
m,\quad 0,\quad\Ddots{3},\quad 0.
\]
Donc $X,\ Y,\ \Ddots{3},\ Z$ sont divisibles par $m$, et la fraction considérée plus haut est:
\[
\xi+\alpha\eta+\Dcdots{3}+\alpha^{n-1}\zeta,
\]
$\xi,\ \eta,\ \Ddots{3},\ \zeta$ étant des entiers; d’où l’on conclut:
\[
F(\xi,\ \eta,\ \Ddots{3},\ \zeta)=1,
\]
solution qui en fournira une infinité d’autres.

Parmi les conséquences nombreuses qu’on peut tirer de ce théorème, il y en a une qui se présente pour ainsi dire d’elle-même; elle consiste en ce que les fonctions que \textsc{Lagrange} a d’abord considérées dans les \textit{Mémoires de Berlin}, plus tard dans les \textit{Additions à l’Algèbre} d’\textsc{Euler}, et qui se reproduisent par multiplication, si elles peuvent obtenir une certaine valeur, sont dès lors susceptibles de la même valeur pour une infinité de systèmes de valeurs des indéterminées $x,\ y,\ \Ddots{3},\ z$, en supposant toutefois que l’équation algébrique d’où ces fonctions tirent leur origine satisfasse aux conditions ci-dessus énoncées.

\DRule%
\par\endgroup%
\Needspace{.58\textheight}\bigskip%
\DMarkPage{L0645}{XXXIV. Homogeneous functions}%
\begingroup%
\PrintInfo{\DPage{645}{XXXIV}{625}\DHead{}{}\DSig{G Lejeune Dirichlet’s Werke.}{79}}%
\PrintInfo{\DPage{646}{XXXIV}{626}\DHead{}{}}%
\Folio{L0645}{Volume I\enspace / \enspace XXXIV}{contents-b}{\PrintNumber{L0645}{625}--\PrintNumber{L0646}{626}}%
\begin{center}
{\Large EINIGE RESULTATE VON UNTERSUCHUNGEN\\
ÜBER EINE CLASSE HOMOGENER FUNCTIONEN\\
DES DRITTEN UND DER HÖHEREN GRADE.\par}
\end{center}

\smallskip

\begin{center}
{\small VON}
\end{center}

\smallskip

\begin{center}
G. LEJEUNE DIRICHLET.
\end{center}

\smallskip

\DBand{Bericht über die Verhandlungen der Königl. Preuss. Akademie der Wissenschaften. Jahrg. 1841, S. 280---285.}

\smallskip%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{647}{XXXIV}{627}\DHead{}{}\DSig{}{79\textsuperscript{*}}}%
\Folio{L0647}{Volume I\enspace / \enspace XXXIV}{contents-b}{\PrintNumber{L0647}{627}}%
\begin{center}
{\large EINIGE RESULTATE VON UNTERSUCHUNGEN\\
ÜBER EINE CLASSE HOMOGENER FUNCTIONEN\\
DES DRITTEN UND DER HÖHEREN GRADE.\par}
\end{center}

\begin{center}
{\small [Mitgetheilt in der Sitzung der physikalisch-mathematischen Classe\\
der Akademie der Wissenschaften am 11. October 1841.]\par}
\end{center}

\DRule

Die homogenen Functionen mit ganzzahligen Coefficienten, auf welche sich diese Untersuchungen beziehen, sind diejenigen besonderen Functionen jedes Grades, welche eine ihrem Grade gleiche Anzahl von unbestimmten ganzen Zahlen enthalten und zugleich in lineare Factoren mit irrationalen Coefficienten zerlegt werden können. Für den zweiten Grad fallen dieselben mit den so vielfach behandelten binären quadratischen Formen zusammen, und wie die Theorie dieser Formen einen der fruchtbarsten Theile der Arithmetik bildet, so kommen auch den analogen Ausdrücken von höherem Grade eine Menge der interessantesten Eigenschaften zu, deren Erforschung nicht nur der Theorie der Zahlen sondern auch anderen damit zusammenhängenden Disciplinen bedeutende Erweiterungen zu versprechen scheint. Von den zahlreichen Untersuchungen, zu welchen dieser Gegenstand Veranlassung giebt, betrifft die der Classe gemachte Mittheilung nur die Aufgabe:

\begin{quote}
„Alle Darstellungen einer gegebenen Zahl durch eine gegebene Function der genannten Art aufzufinden, oder sich doch zu überzeugen, dass die gegebene Zahl einer solchen Darstellung nicht fähig ist.“
\end{quote}

Um die Betrachtungen, auf welchen die Lösung der eben ausgesprochenen Frage beruht, in das gehörige Licht zu setzen, wird es zweckmässig sein, dieselben zunächst auf den zweiten Grad anzuwenden, obgleich die Aufgabe für diesen Fall längst durch andere Methoden ihre vollständige Erledigung gefunden hat.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{648}{XXXIV}{628}\DHead{628}{\footnotesize ÜBER EINE CLASSE HOMOGENER FUNCTIONEN.}}%
\Folio{L0648}{Volume I\enspace / \enspace XXXIV}{contents-b}{\PrintNumber{L0648}{628}}%
Für diesen Fall verlangt die Aufgabe, dass man alle Auflösungen der unbestimmten Gleichung:
\begin{equation*}
\tag*{(1)} ax^2+2bxy+cy^2=m
\end{equation*}
darstelle, in welcher:
\[b^2-ac=D\]
als positiv und keinem Quadrate gleich vorausgesetzt werden kann, da sonst die Frage gar keine Schwierigkeit darbietet. Die Methode, welche wir anzudeuten versuchen wollen, macht die Lösung dieses Problems von der Kenntniss irgend zweier Werthe abhängig, welche der bekanntlich immer möglichen Gleichung:
\begin{equation*}
\tag*{(2)} t^2-Du^2=1
\end{equation*}
genügen. Sind:
\[T,\quad U\]
zwei solche Werthe (die wir beide positiv voraussetzen können), und hätte man andererseits irgend eine Auflösung:
\[(X,\; Y)\]
der Gleichung (1), so würde man, nach einer von \textsc{Euler} gemachten Bemerkung, unzählige neue Auflösungen daraus ableiten können, welche durch die Formel:
\begin{equation*}
\tag*{(3)} ax+(b+\sqrt{D})y=\pm(aX+[b+\sqrt{D}]\,Y)(T+U\sqrt{D})^n
\end{equation*}
bestimmt werden, in welcher $n$ irgend eine positive oder negative ganze Zahl bezeichnet, und nach geschehener Entwickelung die rationalen Theile und die Coefficienten von $\sqrt{D}$ auf beiden Seiten besonders gleich zu setzen sind. Wie wichtig die von \textsc{Euler} gemachte Bemerkung auch sei, so begründet dieselbe doch noch keineswegs eine vollständige Zurückführung der Gleichung (1) auf die Gleichung (2), da dieselbe kein Mittel an die Hand giebt, eine erste Auflösung:
\[(X,\; Y)\]
zu finden, und andererseits, wie \textsc{Lagrange} gezeigt hat, der Ausdruck (3) nicht nothwendig alle Auflösungen der Gleichung (1) zu enthalten braucht, selbst wenn man für:
\[T,\quad U\]
die kleinsten der Gleichung (2) genügenden Werthe wählt.

Um nun die oben verlangte vollständige Zurückführung zu bewerkstelligen, bemerke man, dass die in (3) enthaltenen Auflösungen eine Gruppe bilden,%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{649}{XXXIV}{629}\DHead{629}{\footnotesize ÜBER EINE CLASSE HOMOGENER FUNCTIONEN.}}%
\Folio{L0649}{Volume I\enspace / \enspace XXXIV}{contents-b}{\PrintNumber{L0649}{629}}%
welche dieselben Auflösungen zu enthalten fortfahren wird, wenn man statt der Auflösung $(X, Y)$ irgend eine der daraus ableitbaren einführt. Es folgt hieraus, dass die Gesammtheit aller Auflösungen der Gleichung (1) in Gruppen dieser Art vertheilt werden kann, und dass es zur vollständigen Lösung unserer Aufgabe nur darauf ankommen wird, aus jeder Gruppe eine Auflösung zu kennen, da alsdann die ganze Gruppe selbst durch (3) gegeben sein wird. Nun ist aber aus (3) klar, dass in jeder Gruppe der Ausdruck:
\[ax+(b+\sqrt{D})y\]
nothwendig einmal und nur einmal einen Werth annimmt, der zwischen die beiden Grenzen:
\[\sigma\quad\text{und}\quad\sigma(T+U\sqrt{D})\]
mit Ausschluss von einer derselben fällt, wenn $\sigma$ einen beliebigen positiven oder negativen Werth bezeichnet. Nimmt man z.~B. $\sigma$ positiv, so giebt es also in jeder Gruppe eine und nur eine Auflösung von solcher Beschaffenheit, dass:
\begin{equation*}
\tag*{(4)} \sigma<ax+(b+\sqrt{D})y\leqq\sigma(T+U\sqrt{D}).
\end{equation*}

Mit diesem Resultate ist nun die Frage sogleich erledigt, da man leicht durch eine endliche Anzahl von Versuchen alle den Ungleichheiten (4) genügenden Auflösungen der Gleichung (1) finden oder doch sich überzeugen kann, dass keine solche existirt. Man sieht die Möglichkeit hiervon sogleich, wenn man der Sache eine geometrische Einkleidung giebt. Als Gleichung einer auf rechtwinklige Coordinaten bezogenen Curve betrachtet, stellt (1) eine Hyperbel dar, von welcher nur ein endlicher Bogen den Bedingungen (4) genügt, so dass man also in der That leicht alle innerhalb dieses Bogens liegenden Punkte finden kann, deren Coordinaten ganze Zahlen sind. Jeder dieser Punkte bestimmt dann eine Gruppe von Auflösungen der Gleichung (1), und falls sich keiner findet, ist die Unmöglichkeit dieser Gleichung dargethan.

Wie man sieht, ist der Erfolg des eben beschriebenen Verfahrens von der Wahl der Auflösung $(T, U)$, welche dabei als Ausgangspunkt dient, ganz unabhängig. Die Rechnung wird jedoch am kürzesten, wenn diese Auflösung die in den kleinsten Zahlen ausgedrückte ist, aus welcher bekanntlich alle übrigen durch Potenziren erhalten werden können. Wählt man eine dieser abgeleiteten, so hat dies keinen anderen Uebelstand, als dass die Anzahl der Gruppen im Endresultat dadurch vergrössert wird.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{650}{XXXIV}{630}\DHead{630}{\footnotesize ÜBER EINE CLASSE HOMOGENER FUNCTIONEN.}}%
\Folio{L0650}{Volume I\enspace / \enspace XXXIV}{contents-b}{\PrintNumber{L0650}{630}}%
Indem wir zum dritten Grade übergehen, werden wir, der Kürze wegen und um das Schreiben zu complicirter Ausdrücke zu vermeiden, nicht die allgemeinste Function der oben näher bezeichneten Art betrachten, sondern uns auf diejenige besondere dritten Grades beschränken, welche zu der allgemeinsten dieses Grades in ähnlicher Beziehung steht, wie sich für den zweiten Grad die sogenannte Hauptform:
\[x^2-Dy^2\]
zu der allgemeinen Form:
\[ax^2+2bxy+cy^2\]
derselben Determinante verhält. Ist:
\begin{equation*}
s^3+as^2+bs+c=0\tag*{(5)}
\end{equation*}
eine cubische Gleichung, deren Coefficienten ganze Zahlen sind, und welche durch keinen rationalen Factor theilbar ist, und bezeichnen:
\[\alpha,\quad\beta,\quad\gamma\]
die Wurzeln derselben, so ist der zu betrachtende Ausdruck:
\[F(x,\ y,\ z)\]
das Product von:
\[x+\alpha y+\alpha^2z\]
und zwei ähnlichen aus $\beta$ und $\gamma$ gebildeten linearen Functionen. Die zu lösende Gleichung wird alsdann:
\begin{equation*}
F(x,\ y,\ z)=m,\tag*{(6)}
\end{equation*}
während die der obigen Gleichung (2) entsprechende mit der folgenden zusammenfällt:
\begin{equation*}
F(t,\ u,\ v)=1,\tag*{(7)}
\end{equation*}
Was diese letztere betrifft, so lässt sich durch Betrachtungen, die hier nicht ausgeführt werden können, nachweisen, dass sie wie jene (2) immer auflösbar ist, und es wird nun zu zeigen sein, wie man aus einer oder zwei Auflösungen der Gleichung (7) alle Werthe $x$, $y$, $z$ ableiten kann, welche der Gleichung (6) genügen, oder wie man sich davon überzeugen kann, dass keine solche existiren. Hierbei treten nun zwei wesentlich verschiedene Fälle ein, je nachdem nämlich die Gleichung (5) nur eine oder drei reelle Wurzeln hat.

Im ersteren dieser Fälle, den wir allein hier ausführlich besprechen werden, hat die Gleichung (7) mit der Gleichung (2) die Eigenschaft gemein, dass alle%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{651}{XXXIV}{631}\DHead{631}{\footnotesize ÜBER EINE CLASSE HOMOGENER FUNCTIONEN.}}%
\Folio{L0651}{Volume I\enspace / \enspace XXXIV}{contents-b}{\PrintNumber{L0651}{631}}%
ihre Auflösungen aus einer Fundamental-Auflösung durch Potenziren abgeleitet werden können; allein es ist für unsern Zweck nicht erforderlich, diese einfachste Auflösung zu kennen, sondern das Verfahren bleibt bis auf die grössere Länge der Rechnung ganz dasselbe, wenn man von einer der abgeleiteten Auflösungen ausgeht. Ist nämlich:
\[(T,\quad U,\quad V)\]
eine solche\DMark{*)}\PrintNote{L0651-1}{631}{\DMark{*)}\, Es versteht sich von selbst, dass die ganz illusorische Auflösung $(1,\ 0,\ 0)$ ausgeschlossen werden muss.}, und bezeichnet man andrerseits mit:
\[X,\quad Y,\quad Z\]
irgend welche ganze Zahlen, die der Gleichung (6) genügen, so lassen sich daraus unendlich viele neue ableiten, wenn man in der Gleichung:
\begin{equation*}
x+\alpha y+\alpha^2z=(X+\alpha Y+\alpha^2Z)(T+\alpha U+\alpha^2V)^n\tag*{(8)}
\end{equation*}
nach geschehener Entwickelung die rationalen Theile, so wie die Coefficienten von $\alpha$ und $\alpha^2$ besonders gleich setzt. Die durch diese Formel mit einander verbundenen Auflösungen bilden offenbar wieder eine Gruppe, welche von der Wahl des Anfangsgliedes $(X,\,Y,\,Z)$ unabhängig ist, d. h. welche dieselbe bleibt, wenn man dieses mit irgend einem anderen Gliede derselben Gruppe vertauscht. Es folgt daraus, wie oben, dass sich die Gesammtheit aller Auflösungen der Gleichung (6) in solche Gruppen vertheilen lassen muss, und dass man sich im Besitze aller dieser Auflösungen befinden wird, sobald man aus jeder Gruppe ein Glied anzugeben im Stande ist. Nun ist aus (6) und (8) sogleich klar, wenn man unter $\alpha$ diejenige der Wurzeln der Gleichung (5) versteht, welche reell ist, dass:
\[x+\alpha y+\alpha^2z\]
dasselbe Zeichen wie $m$ hat und in jeder Gruppe einmal und nur einmal einen Werth erhält, der zwischen den Grenzen:
\[\sigma\quad\text{und}\quad\sigma(T+\alpha U+\alpha^2V)\]
mit beliebigem Ausschlusse von einer derselben liegt, wo die Grösse $\sigma$ ganz willkürlich und der einzigen Beschränkung unterworfen ist, ein dem Zeichen von $m$ gleiches Zeichen zu haben. Die Auffindung aller Auflösungen, welche diese doppelte Bedingung erfüllen und die Repräsentanten von eben so vielen Gruppen sind, lässt sich aber sogleich durch Versuche in endlicher Anzahl%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{652}{XXXIV}{632}\DHead{632}{\footnotesize ÜBER EINE CLASSE HOMOGENER FUNCTIONEN.}}%
\Folio{L0652}{Volume I\enspace / \enspace XXXIV}{contents-b}{\PrintNumber{L0652}{632}}%
bewerkstelligen, oder es lässt sich erkennen, dass keine solche und also überhaupt keine Auflösungen der Gleichung (6) existiren. In der That stellt die Gleichung (6), wenn man darin $x$, $y$, $z$ als rechtwinklige Coordinaten betrachtet, eine krumme Fläche von unendlicher Ausdehnung dar, welche in unserem Falle, wo nur eine der Wurzeln $\alpha$, $\beta$, $\gamma$ reell ist, eine Ebene und eine Gerade zu Asymptoten hat. Die oben erhaltenen Ungleichheitsbedingungen haben dann die geometrische Bedeutung, dass man nur das Stück der Fläche zu betrachten hat, welches zwischen den durch die Gleichungen:
\[x+\alpha y+\alpha^2z=\sigma,\qquad x+\alpha y+\alpha^2z=\sigma(T+\alpha U+\alpha^2V)\]
bestimmten Ebenen liegt, welche mit der vorher erwähnten Asymptoten-Ebene parallel sind. Dieses Stück aber hat, wie man leicht sieht, nur eine endliche Ausdehnung, so dass man also durch Versuche in beschränkter Anzahl immer wird entscheiden können, welche Punkte desselben ganzzahlige Coordinaten haben, wenn überhaupt Punkte dieser Art vorhanden sind.

Wir bemerken nur noch, dass in dem zweiten der früher unterschiedenen Fälle die Gleichung (7), wie in dem eben besprochenen, unendlich viele Auflösungen zulässt, die aber nicht alle aus einer durch Potenziren abgeleitet werden können. Es existiren vielmehr in diesem Falle zwei Grundauflösungen, welche durch Multiplication und Potenzirung alle übrigen erzeugen. Ohne diese zu kennen, wird es hinlänglich sein, von den derivirten zwei von solcher Beschaffenheit zu haben, dass nicht beide durch Potenzirung in eine und dieselbe dritte übergehen können, um daraus nach einem dem oben angegebenen ähnlichen Verfahren die Gesammtheit aller Auflösungen der Gleichung (6) ableiten zu können.

\DRule%
\par\endgroup%
\Needspace{.49\textheight}\bigskip%
\DMarkPage{L0653}{XXXV. Continued fractions and applications}%
\begingroup%
\PrintInfo{\DPage{653}{XXXV}{633}\DHead{}{}\DSig{G. Lejeune Dirichlet’s Werke.}{80}}%
\PrintInfo{\DPage{654}{XXXV}{634}\DHead{}{}}%
\Folio{L0653}{Volume I\enspace / \enspace XXXV}{contents-b}{\PrintNumber{L0653}{633}--\PrintNumber{L0654}{634}}%
\begin{center}
{\Large VERALLGEMEINERUNG EINES SATZES\\
AUS DER LEHRE VON DEN KETTENBRÜCHEN\\
NEBST EINIGEN ANWENDUNGEN AUF\\
DIE THEORIE DER ZAHLEN.\par}

\smallskip

{\footnotesize VON}

\smallskip

G. LEJEUNE DIRICHLET.
\end{center}

\smallskip

\DBand{Bericht über die Verhandlungen der Königl. Preuss. Akademie der Wissenschaften.\ \ Jahrg. 1842, S. 93---95.}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{655}{XXXV}{635}\DHead{}{}\DSig{}{80\textsuperscript{*}}}%
\Folio{L0655}{Volume I\enspace / \enspace XXXV}{contents-b}{\PrintNumber{L0655}{635}}%
\begin{center}
{\large VERALLGEMEINERUNG EINES SATZES\\
AUS DER LEHRE VON DEN KETTENBRÜCHEN NEBST\\
EINIGEN ANWENDUNGEN AUF DIE THEORIE DER ZAHLEN.\par}

{\small [Auszug aus einer in der Akademie der Wissenschaften am 14. April 1842 gelesenen Abhandlung.]\par}
\end{center}

\DRule

Ist $\alpha$ ein irrationaler Werth, so giebt es immer unendlich viele zusammengehörige ganze Zahlen $x$ und $y$, für welche der lineare Ausdruck $x-\alpha y$ numerisch kleiner als $\frac{1}{y}$ ist, wie dies aus der Theorie der Kettenbrüche längst bekannt ist. Die eben ausgesprochene Eigenschaft lässt sich wie folgt verallgemeinern:

„Sind $\alpha_1$, $\alpha_2$, \Ddots{3}, $\alpha_m$ gegebene positive oder negative Werthe von solcher Beschaffenheit, dass der lineare Ausdruck:
\begin{equation*}
x_0+\alpha_1x_1+\alpha_2x_2+\Dcdots{3}+\alpha_mx_m, \tag*{(1)}
\end{equation*}
in welchem:
\begin{equation*}
x_0,\quad x_1,\quad \Ddots{3},\quad x_m \tag*{(2)}
\end{equation*}
unbestimmte positive oder negative ganze Zahlen bezeichnen, nur in dem Falle verschwinden kann, wenn $x_1=x_2=\Dcdots{3}=x_m=0$ und also auch $x_0=0$ ist, so giebt es immer unendlich viele Systeme (2), worin nicht:
\[x_1=x_2=\Dcdots{3}=x_m=0,\]
und für welche der Ausdruck (1) numerisch kleiner als $\frac{1}{s^m}$ ist, wo unter $s$ der grösste der Zahlenwerthe von $x_1$, $x_2$, \Ddots{3}, $x_m$ verstanden wird.“%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{656}{XXXV}{636}\DHead{636}{\footnotesize VERALLGEMEINERUNG EINES SATZES AUS DER LEHRE VON DEN KETTENBRÜCHEN}}%
\Folio{L0656}{Volume I\enspace / \enspace XXXV}{contents-b}{\PrintNumber{L0656}{636}}%
Um diesen eben so einfachen als fruchtbaren Satz zu beweisen, wird es genügen nachzuweisen, dass ein System von der verlangten Beschaffenheit gefunden werden kann, für welches ausserdem der numerische Werth von (1) kleiner als eine vorher bestimmte Grösse $\delta$ ist. Um ein solches zu erhalten, nehme man eine positive ganze Zahl $n$, welche die Bedingung:
\[\frac{1}{(2n)^m}<\delta\]
erfüllt, und lege in dem Ausdrucke (1) jeder der Zahlen:
\[x_1,\quad x_2,\quad \Ddots{3},\quad x_m\]
alle in der Reihe:
\[-n,\quad -(n-1),\quad \Ddots{3},\quad -1,\ \ 0,\ \ 1,\quad \Ddots{3},\quad n-1,\ \ n\]
enthaltenen Werthe bei. Bestimmt man nun für jede dieser $(2n+1)^m$ Verbindungen $x_0$ so, dass (1) einen nicht negativen unter der Einheit liegenden Werth erhält, so hat man $(2n+1)^m$ ächte Brüche, von denen nothwendig wenigstens zwei in \textit{demselben} der durch die Werthe:
\[0,\ \ \frac{1}{(2n)^m},\ \ \frac{2}{(2n)^m},\ \ \Ddots{3},\ \ \frac{(2n)^m-1}{(2n)^m},\ \ 1\]
begrenzten $(2n)^m$ Intervalle liegen müssen. Zieht man zwei Ausdrücke, denen solche Werthe entsprechen, von einander ab, so erhält man einen neuen Ausdruck von der Form (1), in welchem offenbar \textit{erstens} die Zahlen $x_1$, $x_2$, \Ddots{3}, $x_m$ nicht alle zugleich verschwinden, \textit{zweitens} keine dieser Zahlen, abgesehen vom Zeichen, $2n$ übertrifft, und dessen numerischer Werth endlich \textit{drittens} kleiner als:
\[\frac{1}{(2n)^m}<\delta\]
und also auch kleiner als $\frac{1}{s^m}$ ist.

Hieraus folgt dann sogleich die Existenz von unendlich vielen Systemen (2), welche der Aussage des Satzes entsprechen. In der That, wie viele solcher Systeme man auch als schon bekannt voraussetzen möge, so wird es, da für keines derselben der Ausdruck (1) verschwindet, nach dem eben Gesagten möglich sein, ein neues von den gegebenen verschiedenes zu finden, indem man zu diesem Zwecke nur für $\delta$ den kleinsten Zahlenwerth des Ausdrucks (1) zu wählen braucht, welcher einem der schon bekannten Systeme entspricht.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{657}{XXXV}{637}\DHead{637}{\footnotesize NEBST EINIGEN ANWENDUNGEN AUF DIE THEORIE DER ZAHLEN.}}%
\Folio{L0657}{Volume I\enspace / \enspace XXXV}{contents-b}{\PrintNumber{L0657}{637}}%
Es giebt analoge Sätze für zwei oder mehr simultane Ausdrücke der Form (1), welche durch dieselben einfachen Betrachtungen erwiesen werden können, und von welchen der auf zwei bezügliche so lautet:

„Sind:
\[\alpha_1,\quad \alpha_2,\quad \Ddots{3},\quad \alpha_m\]
und:
\[\beta_1,\quad \beta_2,\quad \Ddots{3},\quad \beta_m\]
(wo $m>2$) zwei Reihen gegebener Werthe von solcher Beschaffenheit, dass die Summen:
\begin{gather*}
\alpha_1x_1+\alpha_2x_2+\Dcdots{3}+\alpha_mx_m, \tag*{(3)}\\
\beta_1x_1+\beta_2x_2+\Dcdots{3}+\beta_mx_m, \tag*{(4)}
\end{gather*}
nur in dem Falle gleichzeitig verschwinden können, wenn:
\[x_1=x_2=\Dcdots{3}=x_m=0\]
ist, so giebt es immer unendlich viele Systeme $x_1$, $x_2$, \Ddots{3}, $x_m$ nicht gleichzeitig verschwindender Zahlen, für welche (3) und (4) resp. numerisch kleiner sind als:
\[\frac{A}{s^a}\]
und:
\[\frac{B}{s^{m-2-a}},\]
in welchen Ausdrücken $A$ und $B$ bestimmte von:
\[\alpha_1,\quad \alpha_2,\quad \Ddots{3},\quad \alpha_m,\qquad \beta_1,\quad \beta_2,\quad \Ddots{3},\quad \beta_m\]
abhängende und $a$ eine beliebige zwischen 0 und $m-2$ liegende Constante bezeichnen.“

Ein für die Anwendungen auf die Zahlentheorie besonders wichtiger Fall ist der, wo die Exponenten $a$ und $m-2-a$ einander gleich genommen werden und die Ausdrücke in $\dfrac{A}{s^{\frac{m}{2}-1}}$ und $\dfrac{B}{s^{\frac{m}{2}-1}}$ übergehen.

Wir fügen noch hinzu, dass diese Sätze und ihre Beweise mit geringen Modificationen auf complexe Zahlen ausgedehnt werden können.

Vermittelst der eben erhaltenen Resultate lässt sich das Lemma, auf welchem die Verallgemeinerung der \textsc{Fermat}schen Gleichung $t^2-Du^2=1$ beruht, ganz elementar beweisen\DMark{*)}\PrintNote{L0657-1}{637}{\DMark{*)}\, Comptes rendus des séances de l’Académie des sciences de Paris.\ \ Premier semestre 1840, p. 286.\DMark{\textsuperscript{1)}}}\PrintNote{L0657-2}{637}{\DMark{\textsuperscript{1)}}\, S. 622 dieser Ausgabe von G. Lejeune Dirichlet’s Werken.\qquad K.}, und man sieht zugleich, dass das Lemma, so wie der%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{658}{XXXV}{638}\DHead{638}{\footnotesize VERALLGEMEINERUNG EINES SATZES AUS DER LEHRE VON DEN KETTENBRÜCHEN ETC.}}%
\Folio{L0658}{Volume I\enspace / \enspace XXXV}{contents-b}{\PrintNumber{L0658}{638}}%
darauf gegründete Satz noch richtig bleibt, wenn die algebraische Gleichung:
\[s^n+as^{n-1}+\Dcdots{3}+gs+h=0,\]
nur imaginäre Wurzeln hat, vorausgesetzt dass alsdann $n$ grösser als 2 sei. Die in Rede stehende Erweiterung fordert den Nachweis, dass es immer wenigstens \textit{eine} ganze Zahl $m$ giebt, für welche die unbestimmte Gleichung:
\[F(x,\ y,\ z,\ \Ddots{3})=m\]
unendlich viele Auflösungen zulässt, und dies folgt mit der grössten Leichtigkeit aus dem ersten oder dem erwähnten besonderen Falle des zweiten der obigen Sätze, je nachdem sich unter den Wurzeln der Gleichung wenigstens eine reelle befindet oder diese sämmtlich imaginär sind.

\DRule%
\par\endgroup%
\Needspace{.49\textheight}\bigskip%
\DMarkPage{L0659}{XXXVI. Complex units}%
\begingroup%
\PrintInfo{\DPage{659}{XXXVI}{639}\DHead{}{}}%
\PrintInfo{\DPage{660}{XXXVI}{640}\DHead{}{}}%
\Folio{L0659}{Volume I\enspace / \enspace XXXVI}{contents-b}{\PrintNumber{L0659}{639}--\PrintNumber{L0660}{640}}%
\linespread{1.01}\normalsize\parskip=0pt%
\begin{center}
{\Large ZUR THEORIE\\
DER COMPLEXEN EINHEITEN.\par}

\smallskip
{\footnotesize VON\par}

\smallskip
G. LEJEUNE DIRICHLET.
\end{center}

\DBand{Bericht über die Verhandlungen der Königl. Preuss. Akademie der Wissenschaften. Jahrg. 1846, S. 103---107.}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{661}{XXXVI}{641}\DHead{}{}\DSig{G. Lejeune Dirichlet’s Werke.}{81}}%
\Folio{L0661}{Volume I\enspace / \enspace XXXVI}{contents-b}{\PrintNumber{L0661}{641}}%
\linespread{1.01}\normalsize\parskip=0pt%
\begin{center}
{\large ZUR THEORIE DER COMPLEXEN EINHEITEN.\DMark{\textsuperscript{1})}\PrintNote{L0661-1}{641}{\DMark{\textsuperscript{1})}\, Die einleitenden Worte im Bericht über die Sitzung lauten: „Hr. \textls{Lejeune Dirichlet} machte einige Mittheilungen über \textls{eine von ihm ausgeführte Untersuchung, welche die Theorie der complexen Einheiten zum Gegenstande hat} und nächstens an einem andern Orte bekannt gemacht werden soll“.\quad K.}\par}
{\small [Mitgetheilt in der Sitzung der physikalisch-mathematischen Classe\\
der Akademie der Wissenschaften am 30. März 1846.]\par}
\end{center}
\DRule

Es sei:
\begin{equation*}
F(\omega)=\omega^n+p_1\omega^{n-1}+p_2\omega^{n-2}+\Dcdots{3}+p_n=0 \tag*{(1)}
\end{equation*}

\noindent eine Gleichung von beliebigem Grade mit ganzen Coefficienten $p_1$, $p_2$, $\Ddots{3}$, $p_n$, die keinen rationalen Factor hat, und deren Wurzeln mit $\alpha$, $\beta$, $\Ddots{3}$, $\varrho$ bezeichnet werden sollen. Bildet man nun mit $n$ unbestimmten ganzen Zahlen $t$, $u$, $\Ddots{3}$, $z$ Ausdrücke von der Form:
\[
\varphi(\alpha)=t+u\alpha+\Dcdots{3}+z\alpha^{n-1},\quad \varphi(\beta)=t+u\beta+\Dcdots{3}+z\beta^{n-1},\quad \Ddots{4},
\]
so wird das Product:
\[
\varphi(\alpha)\varphi(\beta)\Dcdots{3}\varphi(\varrho)
\]
eine homogene Function mit ganzen Coefficienten von $t$, $u$, $\Ddots{3}$, $z$ sein, welche, wie \textsc{Lagrange} zuerst bemerkt hat, die merkwürdige Eigenschaft besitzt, sich durch Multiplication und folglich auch durch Potenzirung zu reproduciren. Für die Theorie der so gebildeten Functionen ist nun vor Allem die Beantwortung der Frage, für welche Systeme von Werthen $t$, $u$, $\Ddots{3}$, $z$ sie der Einheit gleich werden, d. h. die vollständige Auflösung der Gleichung:
\begin{equation*}
\varphi(\alpha)\varphi(\beta)\Dcdots{3}\varphi(\varrho)=1 \tag*{(2)}
\end{equation*}
von der grössten Wichtigkeit und als ein Fundamentalproblem dieser Theorie zu betrachten.

Nimmt man gewisse besondere Auflösungen dieser Gleichung aus, welche immer leicht gefunden werden können, und für welche die Factoren:
\[
\varphi(\alpha),\ \varphi(\beta),\ \Ddots{3},\ \varphi(\varrho)
\]
Wurzeln der Einheit sind, so wird jede gegebene Auflösung, zu einer unbestimmten ganzen positiven oder negativen Potenz erhoben, unendlich viele neue Auflösungen erzeugen, und eben so einleuchtend ist es, dass man bei zwei oder mehr gegebenen Auflösungen unbestimmte Potenzen derselben durch Multiplication zu%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{662}{XXXVI}{642}\DHead{642}{\footnotesize ZUR THEORIE DER COMPLEXEN EINHEITEN.}}%
\Folio{L0662}{Volume I\enspace / \enspace XXXVI}{contents-b}{\PrintNumber{L0662}{642}}%
\linespread{1.01}\normalsize\parskip=0pt%
demselben Zwecke verbinden kann. Für den speciellen Fall, wo $F(\omega)=\omega^2-D$, geht unsere Gleichung in die bekannte \textsc{Pell}sche Gleichung über, deren sämmtliche Auflösungen aus einer Fundamentalauflösung durch Potenziren und Multipliciren mit $\pm1$ erhalten werden. Es entsteht nun hier die Frage, ob für die allgemeine Gleichung eine ähnliche Eigenschaft stattfindet, und ob auch für diese solche Fundamentalauflösungen existiren, aus welchen durch Potenziren und Multipliciren sämmtliche Auflösungen gebildet werden können. Diese Frage findet ihre vollständige Erledigung in folgendem durch seine grosse Allgemeinheit merkwürdigen Satze:

{\leftskip=2.5em\relax „Bezeichnet $h$ die Gesammtanzahl der reellen und der Paare imaginärer conjugirter Wurzeln der Gleichung (1), so giebt es immer $h-1$ Fundamentalauflösungen von solcher Beschaffenheit, dass, wenn man dieselben potenzirt und in einander multiplicirt und dem so gebildeten allgemeinen Product der Reihe nach jede der vorher erwähnten besonderen Auflösungen als Factor zugesellt, alle Auflösungen von (2) und zwar jede nur einmal dargestellt werden.“\par}

Für die nächsten Grade nach dem zweiten liess sich dieser Satz ohne erhebliche Schwierigkeiten beweisen, und wir haben das auf den dritten Grad bezügliche Resultat in einer früheren Note\DMark{*)}\PrintNote{L0662-1}{642}{\DMark{*)}\, Monatsbericht für October 1841.\DMark{\textsuperscript{1})}}\PrintNote{L0662-2}{642}{\DMark{\textsuperscript{1})}\, S. 625 dieser Ausgabe von G. Lejeune Dirichlet’s Werken.\quad K.} schon vor mehreren Jahren ausgesprochen. Dem Beweise des Satzes in seiner ganzen Allgemeinheit, wie er sich auf dem Wege der Induction bald herausstellte, traten jedoch die grössten Schwierigkeiten entgegen, die erst nach vielen fruchtlosen Versuchen vollständig überwunden werden konnten. Fortgesetzte Beschäftigung mit diesem Gegenstande hat dann endlich den Beweis in solchem Grade vereinfacht, dass wir die Hauptmomente desselben mit wenigen Worten auf eine verständliche Weise zu bezeichnen im Stande sind.

Als der eigentliche Nerv dieses Beweises ist die Auffindung von $h-1$ von einander unabhängigen Auflösungen zu betrachten, unter welcher Benennung wir solche verstehen, die, zu beliebigen Potenzen erhoben und in einander multiplicirt, nie die evidente Auflösung $t=1$, $u=0$, $\Ddots{3}$, $z=0$ ergeben, ausser wenn sämmtliche Potenzexponenten der Null gleich genommen werden. Sind nämlich $h-1$ solche Auflösungen bekannt, so lässt sich vermittelst der in der vorher angeführten Note entwickelten Methode die Gleichung:
\[
\varphi(\alpha)\varphi(\beta)\Dcdots{3}\varphi(\varrho)=r,
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{663}{XXXVI}{643}\DHead{643}{\footnotesize ZUR THEORIE DER COMPLEXEN EINHEITEN.}}%
\Folio{L0663}{Volume I\enspace / \enspace XXXVI}{contents-b}{\PrintNumber{L0663}{643}}%
\linespread{1.01}\normalsize\parskip=0pt%
\noindent in welcher $r$ eine gegebene ganze Zahl bezeichnet, immer vollständig auflösen oder doch zeigen, dass diese Gleichung keiner Auflösung fähig ist. Auf den besonderen Fall angewandt, wo $r=1$, giebt dieses Verfahren die vollständige Auflösung der Gleichung (2) und nach einigen Umformungen des Resultats gerade in der Form, wie sie unser Satz ausspricht.

Was nun den Nachweis betrifft, dass immer $h-1$ von einander unabhängige Auflösungen existiren, so wird das dazu erforderliche Princip durch gewisse allgemeine Sätze an die Hand gegeben, die eine merkwürdige Verallgemeinerung der Eigenschaften der Kettenbrüche darbieten und der Akademie schon vor vier Jahren mitgetheilt worden sind\DMark{*)}\PrintNote{L0663-1}{643}{\DMark{*)}\, Monatsbericht für April 1842.\DMark{\textsuperscript{1})}}\PrintNote{L0663-2}{643}{\DMark{\textsuperscript{1})}\, S. 633 dieser Ausgabe von G. Lejeune Dirichlet’s Werken.\quad K.}. Mit Hülfe dieser Sätze kann man immer eine Auflösung der Gleichung (2) finden, für welche der Zahlenwerth jedes der Ausdrücke $\varphi(\alpha)$, $\varphi(\beta)$, $\Ddots{3}$, $\varphi(\varrho)$, die reellen Wurzeln entsprechen, so wie jedes Product von je zweien, zu conjugirten imaginären Wurzeln gehörenden nach Belieben unter oder über der Einheit liegt, wenn man nur die zwei offenbar unmöglichen Combinationen ausschliesst, wo alle zugleich grösser oder alle zugleich kleiner als die Einheit sein sollen. Ist dieser Punkt erst erledigt, so lässt sich das über die unabhängigen Auflösungen Behauptete wie folgt zeigen.

Bezeichnet man für eine gegebene Auflösung mit:
\[
a,\ b,\ \Ddots{3},\ k
\]
diejenigen der Ausdrücke $\varphi(\alpha)$, $\varphi(\beta)$, $\Ddots{3}$, $\varphi(\varrho)$, welche reell sind, so wie die Producte von je zwei zusammengehörigen imaginären, so hat man:
\[
ab\Dcdots{3}k=1.
\]

Sollen nun z. B. drei Auflösungen, für die wir $a$, $b$, $\Ddots{3}$, $k$ mit den Indices 1, 2, 3 versehen wollen, unabhängig von einander sein, so muss die Gleichung:
\[
a_1^{m_1}\,a_2^{m_2}\,a_3^{m_3}=1
\]
nicht anders bestehen können, als wenn die ganzen Zahlen $m_1$, $m_2$, $m_3$ gleichzeitig verschwinden. Berücksichtigt man, dass diese Gleichung, wenn sie stattfindet, nicht aufhören wird, richtig zu sein, wenn man $a$ in $b$ oder $c$ verwandelt, und bezeichnet mit den grossen Buchstaben die Logarithmen der Zahlenwerthe der durch die entsprechenden kleinen ausgedrückten Grössen, so sieht man, dass die Bedingung für die Unabhängigkeit der drei Auflösungen darin besteht, dass die drei linearen Gleichungen:%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{664}{XXXVI}{644}\DHead{644}{\footnotesize ZUR THEORIE DER COMPLEXEN EINHEITEN.}}%
\Folio{L0664}{Volume I\enspace / \enspace XXXVI}{contents-b}{\PrintNumber{L0664}{644}}%
\linespread{1.01}\normalsize\parskip=0pt%
\[
A_1m_1+A_2m_2+A_3m_3=0,\quad B_1m_1+B_2m_2+B_3m_3=0,\quad C_1m_1+C_2m_2+C_3m_3=0
\]
\noindent keine andere Auflösung in ganzen Zahlen zulassen dürfen als:
\[
m_1=0,\quad m_2=0,\quad m_3=0.
\]
Diese Bedingung wird aber offenbar erfüllt sein, wenn die sogenannte Determinante aus den neun Coefficienten oder nach der üblichen Bezeichnung der Ausdruck:
\[
\Dsum\pm A_1B_2C_3
\]
von Null verschieden ist, da alsdann die Gleichungen nur auf die angegebene Weise erfüllt werden können, selbst wenn man davon abstrahirt, dass $m_1$, $m_2$, $m_3$ ganz sein sollen.

Durch dieses Resultat, in Verbindung mit dem vorher erwähnten, ist nun ein Mittel gegeben, die Anzahl der unabhängigen Auflösungen allmählich zu vergrössern, bis sie gleich $h-1$ geworden ist. Um z. B. zu drei bekannten, für welche $\Dsum\pm A_1B_2C_3$ von Null verschieden ist, eine vierte hinzuzufügen, hat man nur $A_4$, $B_4$, $C_4$, $D_4$ so einzurichten, dass $\Dsum\pm A_1B_2C_3D_4$ ebenfalls nicht verschwinde. Nun ist aber bekanntlich:
\[
\Dsum\pm A_1B_2C_3D_4=D_4\Dsum\pm A_1B_2C_3+C_4F+B_4G+A_4H,
\]
wo $F$, $G$, $H$ nichts die nun hinzukommende Auflösung Betreffendes enthalten. Giebt man jetzt $D_4$ dasselbe Zeichen, welches $\Dsum\pm A_1B_2C_3$ hat, und $C_4$, $B_4$, $A_4$ resp. die Zeichen von $F$, $G$, $H$, falls sie nicht verschwinden, so ist die zweite Seite und also auch die erste positiv, d. h. die neu hinzugekommene Auflösung bildet mit den drei schon vorhandenen ein System unabhängiger Auflösungen.

Wir bemerken zum Schlusse noch, dass die Untersuchungen, über welche wir so eben einige Andeutungen gegeben haben, mittelst derselben Principien einer viel grösseren Ausdehnung fähig sind, als denselben hier gegeben worden ist. Man kann, statt wie es hier geschehen ist, nur \textit{eine} Gleichung zu Grunde zu legen, mehrere Gleichungen betrachten, und die Factoren der zu bildenden Function aus den einzelnen Combinationen der Wurzeln dieser Gleichungen zusammensetzen, so wie man auch andererseits statt der ganzen Zahlen, welche als Coefficienten oder als Variabeln der homogenen Function vorkommen, complexe Zahlen einer beliebigen Form einführen kann. Auf alle diese Erweiterungen bleiben dieselben Principien anwendbar, was das günstigste Zeugniss dafür ablegt, dass diese Principien dem wahren Wesen des Gegenstandes entnommen sind.

\DRule%
\par\endgroup%
\ReadEnd

%% file: english.tex
\ReadBegin{23}%
\def\ThisPrefix{dirichlet-werke-I-bi-e-}%
\def\Twin{dirichlet-werke-I-bi-o-}%
\def\BookName{DIRICHLET}%
\def\LangName{English}%
\def\TwinName{Original}%
\def\FrontKey{dirichlet-werke-I-bi-opening}%
\DMarkPage{L0008}{Portrait}%
\begingroup%
\PrintInfo{\DPage{8}{Front}{}\DHead{}{}}%
\Folio{L0008}{Volume I}{contents-a}{\PrintNumber{L0008}{Fig.}}%
\vspace*{3mm}\DPlate
\noindent\textit{Julius Schrader. \SourceUncertain{1853}}

\begin{center}
\bigskip
{\Large\textit{G. Lejeune. Dirichlet}\par}

\bigskip
{\tiny Photogravure and printing by H. Riffarth. Berlin.\par}
\end{center}%
\par\endgroup%
\clearpage
\DMarkPage{L0010}{General title}%
\begingroup%
\PrintInfo{\DPage{10}{Front}{}\DHead{}{}}%
\Folio{L0010}{Volume I}{contents-a}{\PrintNumber{L0010}{Tit.}}%
\vspace*{25mm}
\begin{center}
{\Huge\textls{G. LEJEUNE DIRICHLET’S}\par}
\medskip
{\Huge\textls{WORKS.}\par}
\end{center}
\DRule
\begin{center}
{\small EDITED AT THE REQUEST\par}
{\tiny OF THE\par}
{\small ROYAL PRUSSIAN ACADEMY OF SCIENCES.\par}
\end{center}
\DRule
\vspace{4\baselineskip}
\begin{center}
IN TWO VOLUMES.\par
\end{center}
\vspace{3\baselineskip}
\DRule[.7\linewidth]
\begin{center}
{\large\textls{BERLIN.}\par}
{\footnotesize\textls{PRINTED AND PUBLISHED BY GEORG REIMER.}\par}
{\footnotesize 1889.\par}
\end{center}%
\par\endgroup%
\clearpage
\DMarkPage{L0011}{Volume I}%
\begingroup%
\PrintInfo{\DPage{11}{Front}{}\DHead{}{}}%
\Folio{L0011}{Volume I}{contents-a}{\PrintNumber{L0011}{I}}%
\vspace*{24mm}
\begin{center}
{\Huge\textls{G. LEJEUNE DIRICHLET’S}\par}
\medskip
{\Huge\textls{WORKS.}\par}
\end{center}
\DRule
\begin{center}
{\small EDITED AT THE REQUEST\par}
{\tiny OF THE\par}
{\small ROYAL PRUSSIAN ACADEMY OF SCIENCES\par}
\medskip
{\tiny BY\par}
\medskip
{\textbf{\textls{L. KRONECKER.}}\par}
\end{center}
\DRule
\vspace{2\baselineskip}
\begin{center}
{\textbf{FIRST VOLUME.}\par}
\bigskip
{\footnotesize WITH A PORTRAIT OF G. LEJEUNE DIRICHLET.\par}
\end{center}
\DRule[.7\linewidth]
\begin{center}
{\large\textls{BERLIN.}\par}
{\footnotesize\textls{PRINTED AND PUBLISHED BY GEORG REIMER.}\par}
{\footnotesize 1889.\par}
\end{center}%
\par\endgroup%
\clearpage
\DMarkPage{L0013}{Preface by Leopold Kronecker}%
\begingroup%
\PrintInfo{\DPage{13}{Front}{V}\DHead{}{}}%
\Folio{L0013}{Volume I}{contents-a}{\PrintNumber{L0013}{V}}%
\begin{center}
{\LARGE\textls{PREFACE.}\par}
\end{center}
\DRule

My original intention was to bring together in one volume all the papers published by \textsc{Dirichlet} himself, which are to form the first division of this edition of his works. As the printing progressed, however, it became apparent that its generous use of space would make such a volume too bulky for ready use. The volume therefore had to be brought to a formal close at a suitable point before the end of the first division. It now contains, for the most part in chronological order, all the papers that \textsc{Dirichlet} published before 1843, that is, before his journey to Italy, as well as the paper \textit{“Zur Theorie der complexen Einheiten”}, which appeared in the monthly report of the Academy here in March 1846 and follows directly in subject from the three preceding papers. Although \textsc{Dirichlet} did not read this paper to the Academy until a year after his return from Italy, the investigations, as fundamental as they were far-reaching, on which he then “offered some remarks” had already been brought to completion during his stay in Italy, as I know from his own lips.

The memoir \textit{“Mémoire sur l’impossibilité de quelques Équations indéterminées du cinquième degré”}, with which the volume begins, is reprinted with its typography faithfully reproduced from a copy found among \textsc{Dirichlet}’s papers. This copy differs in its wording at many points from the memoir of the same title published in \textsc{Crelle}’s Journal and reprinted second in this volume, but gives the text%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{14}{Front}{VI}\DHead{VI}{\footnotesize\textls{PREFACE.}}}%
\Folio{L0014}{Volume I}{contents-a}{\PrintNumber{L0014}{VI}}%
probably exactly as it was submitted to the Paris Academy in 1825. Nothing certain can be established on this point, for although it was decided to include the memoir in the collection of \textit{Mémoires des Savans étrangers}, it never appeared there. To my knowledge, copies of the same kind as the one mentioned among \textsc{Dirichlet}’s papers can still be found in Göttingen among \textsc{Gauss}’s papers, here in Berlin in the Royal Library, and in Paris in the library of the Institut, specifically in the \textit{Fonds Huzard}. On the last (twentieth) page they bear the notice \textit{“Printed by Huzard-Courcier, Rue du Jardinet n\textsuperscript{o} 12”}. I have yet to learn the full circumstances of their production. I shall report what I have been able to find out in the notes to the second volume, in particular all the findings from the records of the Paris \textit{Académie des Sciences}, which its permanent secretary, Mr. \textsc{Bertrand}, has ascertained with his customary care and very kindly placed at my disposal, as well as some valuable notes for which I am indebted to Messrs. \textsc{Ernst Schering} in Göttingen and \textsc{Jules Tannery} in Paris.

Mr. \textsc{Lampe} gave me invaluable assistance in editing this volume, as did Mr. \textsc{Molk} in revising the text of all the French papers, which occupy more than fifty sheets. My esteemed friend Mr. \textsc{Hermite} was kind enough to go over every one of the French proof sheets with his expert eye. In revising the original texts and the proofs I also had the kind help of Messrs. \textsc{Hensel}, \textsc{Hettner}, and \textsc{Schwering}, and Messrs. \textsc{Gutzmer}, \textsc{Richard Müller}, and \textsc{Schrentzel} most readily assisted me in matters relating to the publication.

It is a pleasant duty to offer these gentlemen my warmest thanks here.

Berlin, 14 October 1889.

{\raggedleft\textsc{L. Kronecker}.\hspace*{.1\linewidth}\par}%
\par\endgroup%
\clearpage
\DMarkPage{L0015}{Table of contents}%
\begingroup%
\PrintInfo{\DPage{15}{Front}{VII}\DHead{}{}}%
\Folio{L0015}{Volume I}{contents-a}{\PrintNumber{L0015}{VII}}%
\parskip=1.6pt%
{\centering\LARGE\textls[150]{TABLE OF CONTENTS.}\par}

\DRule

\noindent\hfill{\scriptsize Page}\par

\addvspace{3pt}{\noindent\leftskip=4em\rightskip=2.5em\parfillskip=-\rightskip\llap{I.\enspace}\DTo{L0021}{Memoir on the impossibility of some indeterminate Equations of the fifth degree.}\nobreak\dotfill\nobreak\makebox[2.5em][r]{\DTo{L0021}{1}}\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent\hspace*{1.5em}Read to the Royal Academy of Sciences (Institut de France), on 11 July 1825.\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent Reprinted from a copy found among \textsc{Lejeune Dirichlet}’s papers.\par}

\addvspace{3pt}{\noindent\leftskip=4em\rightskip=2.5em\parfillskip=-\rightskip\llap{II.\enspace}\DTo{L0041}{Memoir on the impossibility of some indeterminate equations of the fifth degree.}\nobreak\dotfill\nobreak\makebox[2.5em][r]{\DTo{L0041}{21}}\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent\hspace*{1.5em}Read to the Royal Academy of Sciences (Institut de France), on 11 July 1825.\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent \textsc{Crelle}, Journal für die reine und angewandte Mathematik, vol. 3, pp. 354---375. (1828.)\par}

\addvspace{3pt}{\noindent\leftskip=4em\rightskip=2.5em\parfillskip=-\rightskip\llap{III.\enspace}\DTo{L0067}{A dissertation on linear forms in which are contained the prime divisors of certain formulae of higher degrees,}\nobreak\dotfill\nobreak\makebox[2.5em][r]{\DTo{L0067}{47}}\par}

{\leftskip=4em\rightskip=2.5em\relax\small\noindent written by \textsc{Gustavus Lejeune Dirichlet}, doctor of philosophy, to obtain permission to teach from the distinguished faculty of philosophy of the Royal University of Breslau.\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent Breslau, printed by Kupfer.\hfill(Probably 1828.)\par}

\addvspace{3pt}{\noindent\leftskip=4em\rightskip=2.5em\parfillskip=-\rightskip\llap{IV.\enspace}\DTo{L0083}{Researches on the prime divisors of a class of formulae of the fourth degree.}\nobreak\dotfill\nobreak\makebox[2.5em][r]{\DTo{L0083}{63}}\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent \textsc{Crelle}, Journal für die reine und angewandte Mathematik, vol. 3, pp. 35---69. (1828.)\par}

\addvspace{3pt}{\noindent\leftskip=4em\rightskip=2.5em\parfillskip=-\rightskip\llap{V.\enspace}\DTo{L0119}{New proofs of some theorems in number theory.}\nobreak\dotfill\nobreak\makebox[2.5em][r]{\DTo{L0119}{99}}\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent \textsc{Crelle}, Journal für die reine und angewandte Mathematik, vol. 3, pp. 390---393. (1828.)\par}

\addvspace{3pt}{\noindent\leftskip=4em\rightskip=2.5em\parfillskip=-\rightskip\llap{VI.\enspace}\DTo{L0125}{A question in indeterminate analysis.}\nobreak\dotfill\nobreak\makebox[2.5em][r]{\DTo{L0125}{105}}\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent \textsc{Crelle}, Journal für die reine und angewandte Mathematik, vol. 3, pp. 407---408. (1828.)\par}

\addvspace{3pt}{\noindent\leftskip=4em\rightskip=2.5em\parfillskip=-\rightskip\llap{VII.\enspace}\DTo{L0129}{Note on definite integrals.}\nobreak\dotfill\nobreak\makebox[2.5em][r]{\DTo{L0129}{109}}\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent \textsc{Crelle}, Journal für die reine und angewandte Mathematik, vol. 4, pp. 94---98. (1829.)\par}

\addvspace{3pt}{\noindent\leftskip=4em\rightskip=2.5em\parfillskip=-\rightskip\llap{VIII.\enspace}\DTo{L0137}{On the convergence of trigonometric series used to represent an arbitrary function between given limits.}\nobreak\dotfill\nobreak\makebox[2.5em][r]{\DTo{L0137}{117}}\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent \textsc{Crelle}, Journal für die reine und angewandte Mathematik, vol. 4, pp. 157---169. (1829.)\par}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{16}{Front}{VIII}\DHead{VIII}{\footnotesize TABLE OF CONTENTS.}}%
\Folio{L0016}{Volume I}{contents-a}{\PrintNumber{L0016}{VIII}}%
\parskip=1.6pt%
\noindent\hfill{\scriptsize Page}\par

\addvspace{3pt}{\noindent\leftskip=4em\rightskip=2.5em\parfillskip=-\rightskip\llap{IX.\enspace}\DTo{L0153}{On the representation of entirely arbitrary functions by sine and cosine series.}\nobreak\dotfill\nobreak\makebox[2.5em][r]{\DTo{L0153}{133}}\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent Repertorium der Physik, with contributions from Messrs. \textsc{Lejeune Dirichlet}, \textsc{Jacobi}, \textsc{Neumann}, \textsc{Riess}, and \textsc{Strehlke}, edited by \textsc{Heinrich Wilhelm Dove} and \textsc{Ludwig Moser}. Vol. I, 1837, pp. 152---174.\par}

\addvspace{3pt}{\noindent\leftskip=4em\rightskip=2.5em\parfillskip=-\rightskip\llap{X.\enspace}\DTo{L0181}{Solution of a question concerning the mathematical theory of heat.}\nobreak\dotfill\nobreak\makebox[2.5em][r]{\DTo{L0181}{161}}\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent \textsc{Crelle}, Journal für die reine und angewandte Mathematik, vol. 5, pp. 287---295. (1830.)\par}

\addvspace{3pt}{\noindent\leftskip=4em\rightskip=2.5em\parfillskip=-\rightskip\llap{XI.\enspace}\DTo{L0193}{Proof of a property analogous to the law of reciprocity that holds between any two prime numbers.}\nobreak\dotfill\nobreak\makebox[2.5em][r]{\DTo{L0193}{173}}\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent \textsc{Crelle}, Journal für die reine und angewandte Mathematik, vol. 9, pp. 379---389. (1832.)\par}

\addvspace{3pt}{\noindent\leftskip=4em\rightskip=2.5em\parfillskip=-\rightskip\llap{XII.\enspace}\DTo{L0209}{Proof of Fermat’s theorem for the case of 14\textsuperscript{th} powers.}\hfill\makebox[2.5em][r]{\DTo{L0209}{189}}\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent \textsc{Crelle}, Journal für die reine und angewandte Mathematik, vol. 9, pp. 390---393. (1832.)\par}

\addvspace{3pt}{\noindent\leftskip=4em\rightskip=2.5em\parfillskip=-\rightskip\llap{XIII.\enspace}\DTo{L0215}{Investigations on the theory of quadratic forms.}\nobreak\dotfill\nobreak\makebox[2.5em][r]{\DTo{L0215}{195}}\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent Abhandlungen der Königlich Preussischen Akademie der Wissenschaften for 1833, pp. 101---121.\par}

\addvspace{3pt}{\noindent\leftskip=4em\rightskip=2.5em\parfillskip=-\rightskip\llap{XIV.\enspace}\DTo{L0239}{Some new propositions on indeterminate equations.}\nobreak\dotfill\nobreak\makebox[2.5em][r]{\DTo{L0239}{219}}\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent Abhandlungen der Königlich Preussischen Akademie der Wissenschaften for 1834, pp. 649---664.\par}

\addvspace{3pt}{\noindent\leftskip=4em\rightskip=2.5em\parfillskip=-\rightskip\llap{XV.\enspace}\DTo{L0257}{On a new application of definite integrals to the summation of finite or infinite series.}\nobreak\dotfill\nobreak\makebox[2.5em][r]{\DTo{L0257}{237}}\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent Abhandlungen der Königlich Preussischen Akademie der Wissenschaften for 1835, pp. 391---407.\par}

\addvspace{3pt}{\noindent\leftskip=4em\rightskip=2.5em\parfillskip=-\rightskip\llap{XVI.\enspace}\DTo{L0277}{On the use of definite integrals in the summation of finite or infinite series.}\nobreak\dotfill\nobreak\makebox[2.5em][r]{\DTo{L0277}{257}}\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent \textsc{Crelle}, Journal für die reine und angewandte Mathematik, vol. 17, pp. 57---67. (1837.)\par}

\addvspace{3pt}{\noindent\leftskip=4em\rightskip=2.5em\parfillskip=-\rightskip\llap{XVII.\enspace}\DTo{L0291}{On the Eulerian integrals.}\nobreak\dotfill\nobreak\makebox[2.5em][r]{\DTo{L0291}{271}}\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent \textsc{Crelle}, Journal für die reine und angewandte Mathematik, vol. 15, pp. 258---263. (1836.)\par}

\addvspace{3pt}{\noindent\leftskip=4em\rightskip=2.5em\parfillskip=-\rightskip\llap{XVIII.\enspace}\DTo{L0299}{On the method of least squares.}\nobreak\dotfill\nobreak\makebox[2.5em][r]{\DTo{L0299}{279}}\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent Bericht über die Verhandlungen der Königl. Preuss. Akademie der Wissenschaften. 1836 issue, pp. 67---68.\par}

\addvspace{3pt}{\noindent\leftskip=4em\rightskip=2.5em\parfillskip=-\rightskip\llap{XIX.\enspace}\DTo{L0303}{On series whose general term depends on two angles and which serve to express arbitrary functions between given limits.}\nobreak\dotfill\nobreak\makebox[2.5em][r]{\DTo{L0303}{283}}\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent \textsc{Crelle}, Journal für die reine und angewandte Mathematik, vol. 17, pp. 35---56. (1837.)\par}

\addvspace{3pt}{\noindent\leftskip=4em\rightskip=2.5em\parfillskip=-\rightskip\llap{XX.\enspace}\DTo{L0327}{Proof of a theorem on arithmetic progressions.}\nobreak\dotfill\nobreak\makebox[2.5em][r]{\DTo{L0327}{307}}\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent Bericht über die Verhandlungen der Königl. Preuss. Akademie der Wissenschaften. 1837 issue, pp. 108---110.\par}

\addvspace{3pt}{\noindent\leftskip=4em\rightskip=2.5em\parfillskip=-\rightskip\llap{XXI.\enspace}\DTo{L0333}{Proof of the theorem that every infinite arithmetic progression whose first term and common difference are integers with no common factor contains infinitely many primes.}\nobreak\dotfill\nobreak\makebox[2.5em][r]{\DTo{L0333}{313}}\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent Abhandlungen der Königlich Preussischen Akademie der Wissenschaften for 1837, pp. 45---81.\par}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{17}{Front}{IX}\DHead{IX}{\footnotesize TABLE OF CONTENTS.}\DSig{G. Lejeune Dirichlet’s Works.}{*}}%
\Folio{L0017}{Volume I}{contents-a}{\PrintNumber{L0017}{IX}}%
\parskip=1.6pt%
\noindent\hfill{\scriptsize Page}\par

\addvspace{3pt}{\noindent\leftskip=4em\rightskip=2.5em\parfillskip=-\rightskip\llap{XXII.\enspace}\DTo{L0363}{On solving the equation $t^2-pu^2=1$ by means of trigonometric functions.}\nobreak\dotfill\nobreak\makebox[2.5em][r]{\DTo{L0363}{343}}\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent \textsc{Crelle}, Journal für die reine und angewandte Mathematik, vol. 17, pp. 286---290. (1837.)\par}

\addvspace{3pt}{\noindent\leftskip=4em\rightskip=2.5em\parfillskip=-\rightskip\llap{XXIII.\enspace}\DTo{L0371}{On the determination of asymptotic laws in number theory.}\nobreak\dotfill\nobreak\makebox[2.5em][r]{\DTo{L0371}{351}}\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent Bericht über die Verhandlungen der Königl. Preuss. Akademie der Wissenschaften. 1838 issue, pp. 13---15.\par}

\addvspace{3pt}{\noindent\leftskip=4em\rightskip=2.5em\parfillskip=-\rightskip\llap{XXIV.\enspace}\DTo{L0377}{On the use of infinite series in number theory.}\nobreak\dotfill\nobreak\makebox[2.5em][r]{\DTo{L0377}{357}}\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent \textsc{Crelle}, Journal für die reine und angewandte Mathematik, vol. 18, pp. 259---274. (1838.)\par}

\addvspace{3pt}{\noindent\leftskip=4em\rightskip=2.5em\parfillskip=-\rightskip\llap{XXV.\enspace}\DTo{L0395}{On a new method for evaluating multiple integrals.}\hfill\makebox[2.5em][r]{\DTo{L0395}{375}}\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent Comptes rendus hebdomadaires des séances de l’Académie des Sciences. Vol. VIII, pp. 156---160. (1839.)\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent (\textsc{Liouville}, Journal de Mathématiques, Ser. I, vol. IV, pp. 164---168.)\par}

\addvspace{3pt}{\noindent\leftskip=4em\rightskip=2.5em\parfillskip=-\rightskip\llap{XXVI.\enspace}\DTo{L0401}{On a new method for evaluating multiple integrals.}\nobreak\dotfill\nobreak\makebox[2.5em][r]{\DTo{L0401}{381}}\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent Bericht über die Verhandlungen der Königl. Preuss. Akademie der Wissenschaften. 1839 issue, pp. 18---25.\par}

\addvspace{3pt}{\noindent\leftskip=4em\rightskip=2.5em\parfillskip=-\rightskip\llap{XXVII.\enspace}\DTo{L0411}{On a new method for evaluating multiple integrals.}\nobreak\dotfill\nobreak\makebox[2.5em][r]{\DTo{L0411}{391}}\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent Abhandlungen der Königlich Preussischen Akademie der Wissenschaften for 1839, pp. 61---79.\par}

\addvspace{3pt}{\noindent\leftskip=4em\rightskip=2.5em\parfillskip=-\rightskip\llap{XXVIII.\enspace}\DTo{L0431}{Investigations on various applications of infinitesimal analysis to number theory.}\nobreak\dotfill\nobreak\makebox[2.5em][r]{\DTo{L0431}{411}}\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent \textsc{Crelle}, Journal für die reine und angewandte Mathematik, vol. 19, pp. 324---369, vol. 21, pp. 1---12 and pp. 134---155. (1839, 1840.)\par}

\addvspace{3pt}{\noindent\leftskip=4em\rightskip=2.5em\parfillskip=-\rightskip\llap{XXIX.\enspace}\DTo{L0517}{On a property of quadratic forms.}\nobreak\dotfill\nobreak\makebox[2.5em][r]{\DTo{L0517}{497}}\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent Bericht über die Verhandlungen der Königl. Preuss. Akademie der Wissenschaften. 1840 issue, pp. 49---52.\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent (\textsc{Crelle}, Journal für die reine und angewandte Mathematik, vol. 21, pp. 98---100.)\par}

\addvspace{3pt}{\noindent\leftskip=4em\rightskip=2.5em\parfillskip=-\rightskip\llap{XXX.\enspace}\DTo{L0523}{Investigations on the theory of complex numbers.}\nobreak\dotfill\nobreak\makebox[2.5em][r]{\DTo{L0523}{503}}\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent Bericht über die Verhandlungen der Königl. Preuss. Akademie der Wissenschaften. 1841 issue, pp. 190---194.\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent (\textsc{Crelle}, Journal für die reine und angewandte Mathematik, vol. 22, pp. 375---378.)\par}

\addvspace{3pt}{\noindent\leftskip=4em\rightskip=2.5em\parfillskip=-\rightskip\llap{XXXI.\enspace}\DTo{L0529}{Investigations on the theory of complex numbers.}\nobreak\dotfill\nobreak\makebox[2.5em][r]{\DTo{L0529}{509}}\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent Abhandlungen der Königlich Preussischen Akademie der Wissenschaften for 1841, pp. 141---161.\par}

\addvspace{3pt}{\noindent\leftskip=4em\rightskip=2.5em\parfillskip=-\rightskip\llap{XXXII.\enspace}\DTo{L0553}{Investigations on quadratic forms with complex coefficients and indeterminates.}\nobreak\dotfill\nobreak\makebox[2.5em][r]{\DTo{L0553}{533}}\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent \textsc{Crelle}, Journal für die reine und angewandte Mathematik, vol. 24, pp. 291---371. (1842.)\par}

\addvspace{3pt}{\noindent\leftskip=4em\rightskip=2.5em\parfillskip=-\rightskip\llap{XXXIII.\enspace}\DTo{L0639}{On number theory.}\nobreak\dotfill\nobreak\makebox[2.5em][r]{\DTo{L0639}{619}}\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent Comptes rendus hebdomadaires des séances de l’Académie des Sciences, vol. X, pp. 285---288. (1840.)\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent (\textsc{Liouville}, Journal de Mathématiques, Ser. I, vol. V, pp. 72---74.)\par}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{18}{Front}{X}\DHead{X}{\footnotesize TABLE OF CONTENTS.}}%
\Folio{L0018}{Volume I}{contents-a}{\PrintNumber{L0018}{X}}%
\parskip=1.6pt%
\noindent\hfill{\scriptsize Page}\par

\addvspace{3pt}{\noindent\leftskip=4em\rightskip=2.5em\parfillskip=-\rightskip\llap{XXXIV.\enspace}\DTo{L0645}{Some results of investigations on a class of homogeneous functions of the third and higher degrees.}\nobreak\dotfill\nobreak\makebox[2.5em][r]{\DTo{L0645}{625}}\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent Bericht über die Verhandlungen der Königl. Preuss. Akademie der Wissenschaften. 1841 issue, pp. 280---285.\par}

\addvspace{3pt}{\noindent\leftskip=4em\rightskip=2.5em\parfillskip=-\rightskip\llap{XXXV.\enspace}\DTo{L0653}{Generalization of a theorem in the theory of continued fractions with some applications to number theory.}\nobreak\dotfill\nobreak\makebox[2.5em][r]{\DTo{L0653}{633}}\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent Bericht über die Verhandlungen der Königl. Preuss. Akademie der Wissenschaften. 1842 issue, pp. 93---95.\par}

\addvspace{3pt}{\noindent\leftskip=4em\rightskip=2.5em\parfillskip=-\rightskip\llap{XXXVI.\enspace}\DTo{L0659}{On the theory of complex units.}\nobreak\dotfill\nobreak\makebox[2.5em][r]{\DTo{L0659}{639}}\par}

\nobreak{\leftskip=5em\rightskip=2.5em\relax\small\noindent Bericht über die Verhandlungen der Königl. Preuss. Akademie der Wissenschaften. 1846 issue, pp. 103---107.\par}

\DRule%
\par\endgroup%
\clearpage
\DMarkPage{L0019}{Division I}%
\begingroup%
\PrintInfo{\DPage{19}{Front}{}\DHead{}{}}%
\Folio{L0019}{Volume I}{contents-a}{\PrintNumber{L0019}{Div.}}%
{\centering\LARGE\textls[300]{I. DIVISION,}\par}

\bigskip

{\centering\footnotesize CONTAINING\par}

\bigskip

{\centering\large THE PAPERS PUBLISHED BY G. LEJEUNE DIRICHLET HIMSELF.\par}%
\par\endgroup%
\Needspace{.49\textheight}\bigskip%
\DMarkPage{L0021}{I. Fifth powers, posthumous memoir}%
\begingroup%
\PrintInfo{\DPage{21}{I}{1}\DHead{}{}\DSig{G. Lejeune Dirichlet’s Works.}{1}}%
\PrintInfo{\DPage{22}{I}{2}\DHead{}{}}%
\Folio{L0021}{Volume I\enspace / \enspace I}{contents-a}{\PrintNumber{L0021}{1}--\PrintNumber{L0022}{2}}%
\begin{center}
{\Large\textls{MEMOIR}\par}
{\normalsize\itshape On the impossibility of some indeterminate Equations of the fifth degree,\par}
{\footnotesize READ TO THE ROYAL ACADEMY OF SCIENCES (INSTITUT DE FRANCE), ON 11 JULY 1825,\par}
{\normalsize BY G. LEJEUNE DIRICHLET.\par}
\smallskip
{\footnotesize (According to the Report of Messrs. Lacroix and Legendre, this Memoir has been approved, and is to be printed in the Recueil des Mémoires des Savans étrangers.)\par}
\end{center}
\smallskip{}
\begin{center}{\fontsize{8.1}{10.2}\selectfont (Reprinted from a copy which was found among Lejeune Dirichlet's papers.)}\end{center}
\smallskip{}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{23}{I}{3}\DHead{}{}\DSig{}{1\textsuperscript{*}}}%
\Folio{L0023}{Volume I\enspace / \enspace I}{contents-a}{\PrintNumber{L0023}{3}}%
\begin{center}
{\Large\textls{MEMOIR}\par}
{\normalsize\itshape On the impossibility of some indeterminate Equations of the fifth degree,\par}
{\footnotesize READ TO THE ROYAL ACADEMY OF SCIENCES (INSTITUT DE FRANCE), ON 11 JULY 1825,\par}
{\normalsize BY G. LEJEUNE DIRICHLET.\par}
\smallskip
{\footnotesize (According to the Report of Messrs. Lacroix and Legendre, this Memoir has been approved, and is to be printed in the Recueil des Mémoires des Savans étrangers.)\par}
\end{center}
\DRule[.09\linewidth]

It is known that the theory of indeterminate equations of degrees higher than the second is still very little advanced; it is true that there are infinitely many equations of all degrees whose impossibility can be demonstrated by showing that whatever values are assigned to the indeterminates, the two sides of the proposed equation can never give the same remainder when divided by a certain number or modulus; but when an equation cannot be treated by this means, it becomes difficult to prove that it is impossible, and this has been achieved, up to the present, only for a very small number of equations. All these equations are very special, and of such a form that, when one seeks to solve them, one is naturally led to one or more quadratic formulae which must be equated to perfect powers. One then satisfies this condition in the most general manner, by expressing the indeterminates in terms of other indeterminates, of which the former become polynomial functions, and it turns out, at least in all cases in which the method in question succeeds, that the new indeterminates or other quantities which depend on them in a very simple manner, likewise satisfy an equation similar to the proposed equation. As the new indeterminates are at the same time smaller than the original indeterminates, the impossibility of the proposed equation is established; for it is evident that, were it possible, one would have a means of obtaining an indefinitely decreasing sequence of integers, which implies a contradiction. It is in this%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{24}{I}{4}\DHead{4}{\footnotesize MEMOIR ON THE IMPOSSIBILITY}}%
\Folio{L0024}{Volume I\enspace / \enspace I}{contents-a}{\PrintNumber{L0024}{4}}%
manner that Fermat and Euler proved the impossibility of several equations of the third and fourth degrees.

In attempting to apply similar considerations to some equations of the fifth degree and of a form analogous to those of the equations treated by Fermat and Euler, one is stopped at once. The quadratic formula at which one arrives, and which must be equated to a fifth power, admits several different solutions, and among these solutions, there is only one which leads to an equation similar to the proposed equation. Reflecting on this difficulty, I recognized that it could be removed very simply by subjecting the fixed number which enters the equation to certain conditions. It follows from a theorem set out in the preliminaries that, when these conditions are fulfilled, the different solutions of which the quadratic formula is susceptible, in general, must be rejected, with the exception of a single one, which is precisely that from which one deduces numbers satisfying an equation similar to the proposed equation. One thus succeeds in establishing the impossibility of a fairly extensive class of indeterminate equations of the fifth degree. The left-hand side of these equations is the sum or difference of two fifth powers, and the right-hand side is the product of a fifth power and a fixed number subject to various conditions. By assigning to this number particular values compatible with these conditions, one may obtain as many particular theorems as one wishes. This generality of our theorems is all the more remarkable, since the analogous equations of the third and fourth degrees, whose impossibility has been demonstrated up to the present, are finite in number and indeed very few.
\DRule

The numbers $\mathrm{P}$ and $\mathrm{Q}$ being required to be relatively prime, one even, the other odd, and the first moreover not divisible by $5$, it can be demonstrated that, to equate the binomial $\mathrm{P}^2-5\mathrm{Q}^2$ to a fifth power in the requisite generality, one need only put
\[
\mathrm{P}+\mathrm{Q}\sqrt{5}=(\mathrm{M}\pm \mathrm{N}\sqrt{5})^5(t\pm u\sqrt{5}),
\]
\noindent the rational parts and the coefficients of $\sqrt{5}$ being equated separately, $t$ and $u$ satisfying in general the equation $t^2-5u^2=1$, and the numbers $\mathrm{M}$ and $\mathrm{N}$ being relatively prime, one even, the other odd, and the first not divisible%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{25}{I}{5}\DHead{5}{\footnotesize OF SOME INDETERMINATE EQUATIONS OF THE FIFTH DEGREE.}}%
\Folio{L0025}{Volume I\enspace / \enspace I}{contents-a}{\PrintNumber{L0025}{5}}%
by $5$ \DMark{(*)}\PrintNote{L0025-1}{5}{\DMark{(*)}\, To keep this Memoir from growing too long, I omit here a first part of the manuscript memoir containing some theorems on numbers of the form $t^2-au^2$, and the demonstration of the proposition in question, founded on these theorems.}. This being supposed, it is not difficult to establish the theorem which we shall state.
\begin{center}\textit{Theorem I.}\end{center}
\indent “The numbers $\mathrm{P}$ and $\mathrm{Q}$ being relatively prime, one even and the other\par
\noindent “odd, and the latter also divisible by $5$, I say that to equate\par
\noindent “the binomial $\mathrm{P}^2-5\mathrm{Q}^2$ to a fifth power in the most general manner,\par
\noindent “it will suffice to put\par
\[
\mathrm{P}+\mathrm{Q}\sqrt{5}=(\varphi+\psi\sqrt{5})^5.
\]
\noindent “The indeterminates $\varphi$ and $\psi$ being relatively prime, one even and the other\par
\noindent “odd, and the first also not divisible by $5$\DMark{(**)}\PrintNote{L0025-2}{5}{\DMark{(**)}\, It may be worth pointing out that there are analogous theorems for many other prime numbers, and that, to establish them, one may make use of the same considerations which we employ here.}.”\par

To equate $\mathrm{P}^2-5\mathrm{Q}^2$ to a fifth power, we shall put, according to what has just been said,
\[
\mathrm{P}+\mathrm{Q}\sqrt{5}=(\mathrm{M}\pm \mathrm{N}\sqrt{5})^5(t\pm u\sqrt{5}).
\]

$\mathrm{N}$ not being divisible by $5$, if we put for a moment
\[
(\mathrm{M}+\mathrm{N}\sqrt{5})^5=\mathrm{M}'+\mathrm{N}'\sqrt{5},
\]
\noindent it will be easy to see that $\mathrm{N}'$ is divisible by $5$, and that $\mathrm{M}'$ is not. Substituting the preceding expression in the value of $\mathrm{P}+\mathrm{Q}\sqrt{5}$, we shall have
\[
\mathrm{P}+\mathrm{Q}\sqrt{5}=(\mathrm{M}'\pm \mathrm{N}'\sqrt{5})(t\pm u\sqrt{5}),
\]
\noindent whence one obtains
\[
\mathrm{Q}=\pm \mathrm{M}'u\pm \mathrm{N}'t.
\]
\noindent $\mathrm{N}'$ being divisible by $5$, and $\mathrm{M}'$ not being so, it is evident that $\mathrm{Q}$ can be divisible by $5$, only if $u$ is. The smallest values which satisfy the equation
\[
t^2-5u^2=1,
\]
\noindent are these,
\[
t=9,\quad u=4.
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{26}{I}{6}\DHead{6}{\footnotesize MEMOIR ON THE IMPOSSIBILITY}}%
\Folio{L0026}{Volume I\enspace / \enspace I}{contents-a}{\PrintNumber{L0026}{6}}%
\noindent The general values will consequently be given by this formula,
\[
t+u\sqrt{5}=(9+4\sqrt{5})^p,
\]
\noindent in which $p$ is any positive integer \DMark{(*)}\PrintNote{L0026-1}{6}{\DMark{(*)}\, See the Additions to Euler’s Algebra (art. 75), or the \textit{Disquisitiones arithmeticae} (art. 200).}; from this one obtains
\[
u=\frac{p}{1}9^{p-1}\pdot 4+\frac{p(p-1)(p-2)}{1\pdot 2\pdot 3}9^{p-3}\pdot 4^3\pdot 5+\mathrm{etc.}
\]

All the terms of this value, beginning with the second, being divisible by $5$, whatever $p$ may be, one sees that, for $u$ to be divisible by $5$, the first term, and consequently also $p$, must be divisible by $5$. If, therefore, we put $p=5p'$, $p'$ being an integer, and substitute the value of $t+u\sqrt{5}$ in that of $\mathrm{P}+\mathrm{Q}\sqrt{5}$, we shall have
\[
\mathrm{P}+\mathrm{Q}\sqrt{5}=(\mathrm{M}\pm \mathrm{N}\sqrt{5})^5(9\pm4\sqrt{5})^{5p'},
\]
\noindent a result which, by introducing the new indeterminates $\varphi$ and $\psi$ such that
\[
(\mathrm{M}\pm \mathrm{N}\sqrt{5})(9\pm4\sqrt{5})^{p'}=\varphi+\psi\sqrt{5},
\]
\noindent changes into this one,
\[
\mathrm{P}+\mathrm{Q}\sqrt{5}=(\varphi+\psi\sqrt{5})^5.
\]

The form of the solution given by the statement of the theorem being thus justified, it remains only to determine the nature of the indeterminates.

Since one has
\[
\mathrm{P}^2-5\mathrm{Q}^2=(\varphi^2-5\psi^2)^5,
\]
\noindent and the numbers $\mathrm{P}$ and $\mathrm{Q}$ are respectively divisible by $\varphi$ and $\psi$, one sees easily that the indeterminates $\varphi$ and $\psi$ must be supposed relatively prime, one even, the other odd, and the first moreover not divisible by $5$. One may even add that $\varphi$ or $\psi$ will be odd according to the oddness of $\mathrm{P}$ and $\mathrm{Q}$, respectively. Conversely, if the indeterminates $\varphi$ and $\psi$ satisfy the preceding conditions, the numbers $\mathrm{P}$ and $\mathrm{Q}$ determined by the formula
\[
\mathrm{P}+\mathrm{Q}\sqrt{5}=(\varphi+\psi\sqrt{5})^5,
\]
\noindent will be relatively prime, as is easy to verify. These preliminaries being established, we may turn to the theorems which form the principal object of this Memoir. The first of these theorems may be stated in the following manner.%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{27}{I}{7}\DHead{7}{\footnotesize OF SOME INDETERMINATE EQUATIONS OF THE FIFTH DEGREE.}}%
\Folio{L0027}{Volume I\enspace / \enspace I}{contents-a}{\PrintNumber{L0027}{7}}%
\begin{center}\textit{Theorem II.}\end{center}
\indent “The numbers $m$ and $n$ being positive, greater than zero, and the second\par
\noindent “also different from $2$, and the number $\mathrm{A}$ being divisible neither by $2$ nor by $5$,\par
\noindent “nor by any prime number of either of the forms $10k\pm1$\DMark{(*)}\PrintNote{L0027-1}{7}{\DMark{(*)}\, The theorems of this Memoir, as well as those contained in the addition, admit of an extension which I shall indicate in a few words. These theorems still hold even if $\mathrm{A}$ has prime divisors of the form $10k-1$. It will be seen, indeed, that our demonstration supposes only that the number $\mathrm{A}$ cannot have any common divisor with the formula $t^4+10t^2s^2+5s^4$, $t$ and $s$ being supposed relatively prime. Now, this formula being expressible in the form $\frac{(t+s)^5+(t-s)^5}{2t}$, and the number $5$ being prime, it follows from Euler’s known theorems on the linear forms of the prime divisors of the expression $x^n\pm y^n$, that our formula has only prime divisors of the form $10k+1$, and is consequently prime to $\mathrm{A}$. See the Theory of Numbers or Euler’s Memoir, \textit{circa divisores numerorum}, in the 1\textsuperscript{st} vol. of the \textit{Novi Acad. Comment. Petrop.}}, it will be\par
\noindent “impossible to find two relatively prime numbers $x$ and $y$ such that\par
\noindent “$x^5\pm y^5=2^m5^n\mathrm{A}z^5$ $(\alpha)$.”\par

Suppose, contrary to the statement of the theorem, that the equation is possible. Since the right-hand side is even ($m$ having been supposed $>0$), the numbers $x$ and $y$, which are relatively prime, must both be odd. If we put $x\pm y=2p$, $x\mp y=2q$, and consequently,
\[
x=p+q,\quad \pm y=p-q,
\]
\noindent the numbers $p$ and $q$ will be integers, relatively prime, and moreover one even, the other odd. By substituting the preceding values of $x$ and $\pm y$ in equation $(\alpha)$, one will change it into this one:
\[
2p(p^4+10p^2q^2+5q^4)=2^m5^n\mathrm{A}z^5.
\]

The left-hand side can equal the right-hand side, which is divisible by $5$, only if $p$ is supposed divisible by $5$. Putting therefore $p=5r$, we shall have
\[
2\pdot 5^2r(q^4+2\pdot 5^2q^2r^2+5^3r^4)=2^m5^n\mathrm{A}z^5.
\]

The number $n$ is by hypothesis equal to unity or greater than $2$. If $n$ is equal to unity, it will be necessary, in the preceding equation, to suppose $z$ divisible by $5$. One may, in this case, put $5z$ in place of $z$, or, what is the same thing, give $5$ the exponent $6$, whence one sees that one may suppose in all cases, that $n>2$. If one now puts the preceding equation in this form,
\[
r(q^4+2\pdot 5^2q^2r^2+5^3r^4)=2^{m-1}5^{n-2}\mathrm{A}z^5,
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{28}{I}{8}\DHead{8}{\footnotesize MEMOIR ON THE IMPOSSIBILITY}}%
\Folio{L0028}{Volume I\enspace / \enspace I}{contents-a}{\PrintNumber{L0028}{8}}%
\noindent and recalls that the numbers $q$ and $p=5r$, are relatively prime, and moreover, one even, the other odd, it will be easy to see that the trinomial factor is odd, not divisible by $5$, and prime to $r$; thus $r$ must be divisible by $5$, $n$ being $>2$. Let us now choose two positive numbers, $\mu$ and $\nu$, such that \DMark{(*)}\PrintNote{L0028-1}{8}{\DMark{(*)}\, If $m-1$ were divisible by $5$, one would choose for $\mu$ a value other than zero in order to avoid negative exponents in what follows.} $m+\mu-1$, $n+\nu-2$, are divisible by $5$, and a number $\mathrm{B}$ having no prime divisors other than those of $\mathrm{A}$, and such that the product $\mathrm{AB}$ is a fifth power. If we multiply the preceding equation by $2^{\mu}5^{\nu}\mathrm{B}$, we shall have this one:
\[
2^{\mu}5^{\nu}\mathrm{B}r(q^4+2\pdot 5^2q^2r^2+5^3r^4)=2^{m+\mu-1}5^{n+\nu-2}\mathrm{AB}z^5.
\]

Since the right-hand side of this equation is a fifth power, so is the left-hand side. Now, I say that the two factors into which the left-hand side can be decomposed, the factor $2^{\mu}5^{\nu}\mathrm{B}r$ and the trinomial factor, are relatively prime. Indeed, we have already seen above that the trinomial factor is prime to $2^{\mu}5^{\nu}r$, and to verify that it is also prime to $\mathrm{B}$, one will put it in this form,
\[
(q^2+5^2r^2)^2-5(10r^2)^2.
\]

The numbers $q^2+5^2r^2$ and $10r^2$ being evidently relatively prime, every prime number by which the trinomial factor is divisible, will be of one of these two forms, $10k\pm1$, neither of which by hypothesis applies to the numbers which are prime divisors of $\mathrm{A}$, and consequently also of $\mathrm{B}$, $\mathrm{B}$ having no prime divisors other than those of $\mathrm{A}$. Thus the number $2^{\mu}5^{\nu}\mathrm{B}r$ and the trinomial factor must both be fifth powers.

The trinomial factor being expressible in this manner,
\[
(q^2+5^2r^2)^2-5(10r^2)^2,
\]
\noindent and the numbers $q^2+5^2r^2$, $10r^2$ being relatively prime, the first odd and the second even and divisible by $5$, it will suffice, by virtue of theorem I, to equate the trinomial factor with all suitable generality to a fifth power, to put these two equations,
\begin{align*}
q^2+5^2r^2&=t(t^4+2\pdot 5^2t^2s^2+5^3s^4),\\
10r^2&=5s(t^4+10t^2s^2+5s^4).
\end{align*}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{29}{I}{9}\DHead{9}{\footnotesize OF SOME INDETERMINATE EQUATIONS OF THE FIFTH DEGREE.}\DSig{G. Lejeune Dirichlet’s Works.}{2}}%
\Folio{L0029}{Volume I\enspace / \enspace I}{contents-a}{\PrintNumber{L0029}{9}}%
The numbers $s$ and $t$ must be supposed relatively prime, and moreover the first even and the second odd and not divisible by $5$. It follows that $s$ must be divisible by $5$; indeed, $t$ not being divisible by $5$, the right-hand side of the second equation can be divisible by $5^2$ only if $s$ is divisible by $5$; but the left-hand side, which has $r^2$ as a factor, is divisible by $5^2$; therefore $s$ is divisible by $5$.

We have seen above that $2^{\mu}5^{\nu}\mathrm{B}r$ must be a fifth power. The number $2^{2\mu}5^{2\nu}\mathrm{B}^2r^2$, the square of the preceding number, must therefore be a power of the same degree, and even of the tenth degree. Now, multiplying both sides of the last equation by $2^{2\mu-1}5^{2\nu-1}\mathrm{B}^2$, one will have this one:
\[
2^{2\mu}5^{2\nu}\mathrm{B}^2r^2=2^{2\mu-1}5^{2\nu}\mathrm{B}^2s(t^4+10t^2s^2+5s^4).
\]

If, therefore, we put for brevity: $2\mu-1=g$, $2\nu=h$, $\mathrm{B}^2=\mathrm{C}$, everything will reduce to showing that it is impossible to find two relatively prime numbers $s$ and $t$, of which the first is moreover even and divisible by $5$, such that the product
\[
2^g5^h\mathrm{C}s(t^4+10t^2s^2+5s^4)\DRight{($\beta$)}
\]
\noindent is a fifth power.

Taking into account the nature of the prime divisors of $\mathrm{C}$, one will easily verify that the factor $2^g5^h\mathrm{C}s$ and the trinomial factor are relatively prime. Thus, for the product $(\beta)$ to be a fifth power, each of these factors would have to be one as well. The trinomial factor can be written in this manner:
\[
(t^2+5s^2)^2-5(2s^2)^2.
\]

Since the numbers $t^2+5s^2$, $2s^2$ are evidently relatively prime, and moreover the first odd and the second even and divisible by $5$, theorem I is applicable here, and one may put
\begin{align*}
t^2+5s^2&=t'({t'}^4+2\pdot 5^2{t'}^2{s'}^2+5^3{s'}^4)\\
2s^2&=5s'({t'}^4+10{t'}^2{s'}^2+5{s'}^4).
\end{align*}

The numbers $s'$ and $t'$ must be supposed relatively prime, and moreover the first even and the second odd and not divisible by $5$. Since $t'$ is not divisible by $5$, it is evident from the second equation, whose left-hand side contains the factor $s^2$, and is consequently divisible by $5^2$, that $s'$%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{30}{I}{10}\DHead{10}{\footnotesize MEMOIR ON THE IMPOSSIBILITY}}%
\Folio{L0030}{Volume I\enspace / \enspace I}{contents-a}{\PrintNumber{L0030}{10}}%
must be divisible by $5$. Thus the numbers $s'$ and $t'$ are relatively prime, like the numbers $s$ and $t$, and the first $s'$ is in addition even and divisible by $5$ like $s$.

It is easy also to see that $s'$ is smaller than $s$; for one concludes immediately from the last equation $5^2{s'}^5<2s^2$ and consequently $s'<\sqrt[5]{\frac{2s^2}{25}}$.

It was seen above that $2^g5^h\mathrm{C}s$ must be a fifth power. The number $2^{2g}5^{2h}\mathrm{C}^2s^2$, the square of the preceding one, must therefore be a power of the same degree. Now, multiplying both sides of the last equation by $2^{2g-1}5^{2h}\mathrm{C}^2$, one will have
\[
2^{2g}5^{2h}\mathrm{C}^2s^2=2^{2g-1}5^{2h+1}\mathrm{C}^2s'({t'}^4+10{t'}^2{s'}^2+5{s'}^4),
\]
\noindent or what is the same thing, putting $2g-1=g'$, $2h+1=h'$, $\mathrm{C}^2=\mathrm{C}'$, on the right-hand side,
\[
2^{2g}5^{2h}\mathrm{C}^2s^2=2^{g'}5^{h'}\mathrm{C}'s'({t'}^4+10{t'}^2{s'}^2+5{s'}^4),\DRight{($\beta'$)}
\]
\noindent an equation both of whose sides must be powers of the fifth degree.

We have thus arrived at a product $(\beta')$ similar to the product $(\beta)$, but in which the number $s'$ is smaller than the number $s$ of the product $(\beta)$, and this product $(\beta')$ would be a fifth power, if the product $(\beta)$ were one. By treating the product $(\beta')$ as we have treated the product $(\beta)$, one would arrive at a third product $(\beta^{\prime\prime})$, in which the number $s^{\prime\prime}$ would be smaller than $s'$, and one could continue this procedure as far as one wished. It is easy to see in addition that, however far one prolongs the sequences $s,\ s',\ s^{\prime\prime},\ \Ddots{3};\ t,\ t',\ t^{\prime\prime},\ \Ddots{3}$, one can never encounter a term equal to zero; for it is evident that, if one supposed one of these terms to be zero, one would conclude, working backwards, that $s=0$, an evident case, and one which is moreover excluded, since the numbers $s$ and $t$ have been supposed relatively prime.

If, therefore, the product $(\beta)$ could be a fifth power, one could obtain, by the preceding analysis, an indefinite sequence of positive integers, in which each term would be smaller than the preceding term, without any of the terms being zero: which implies a contradiction. One must conclude from this that the product $(\beta)$ cannot be a power of the fifth degree.
\DRule%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{31}{I}{11}\DHead{11}{\footnotesize OF SOME INDETERMINATE EQUATIONS OF THE FIFTH DEGREE.}\DSig{}{2\textsuperscript{*}}}%
\Folio{L0031}{Volume I\enspace / \enspace I}{contents-a}{\PrintNumber{L0031}{11}}%
Theorem II being thus established, we shall give the means of deducing from it another, more general theorem. Consider the equation
\[
x^5\pm y^5=2^m\mathrm{A}z^5,
\]
\noindent in which we suppose $x$ and $y$ relatively prime, $m>0$, and $\mathrm{A}$ subject to the same restrictions as in the statement of theorem II. Let $\alpha$, $\beta$, $\gamma$ be positive numbers less than $5$, and such that $x\equiv\alpha$, $\pm y\equiv\beta$, $z\equiv\gamma\Dimod{5}$ and let $\mathrm{H}$ also be a positive number $<25$ such that $2^m\mathrm{A}\equiv \mathrm{H}\Dimod{25}$. Since $5$ is a prime number, we shall have
\[
x^5\equiv x,\quad y^5\equiv y,\quad z^5\equiv z,\Dimod{5}.
\]
\noindent From this, taking into account the equation set down above, one concludes
\[
x\pm y\equiv2^m\mathrm{A}z\Dimod{5},
\]
\noindent and hence
\[
\alpha+\beta\equiv \mathrm{H}\gamma\Dimod{5}.
\]

Since $\alpha$ is the remainder of $x$, one may put $x=\alpha+5k$, $k$ being an integer; from this, raising both sides to the fifth power, one obtains
\[
x^5=\alpha^5+5\pdot\alpha^4(5k)+\frac{5\pdot 4}{1\pdot 2}\alpha^3(5k)^2+\mathrm{etc.},
\]
\noindent and one will therefore have
\[
x^5\equiv\alpha^5\Dimod{25}.
\]
\noindent In the same manner one will find $\pm y^5\equiv\beta^5$, $z^5\equiv\gamma^5\Dimod{25}$, and since one also has $2^m\mathrm{A}\equiv \mathrm{H}\Dimod{25}$, one will find, taking into account the cited equation,
\[
\alpha^5+\beta^5\equiv \mathrm{H}\gamma^5\Dimod{25}.
\]

If now, substituting in this congruence successively for $\alpha$, $\beta$, all the combinations that can be formed with the positive numbers less than $5$, and for $\gamma$ the corresponding values likewise less than $5$, given by the formula
\[
\alpha+\beta\equiv \mathrm{H}\gamma\Dimod{5},
\]
\noindent one finds that the congruence $\alpha^5+\beta^5\equiv \mathrm{H}\gamma^5\Dimod{25}$ can hold only when $\gamma$ is zero, one will be assured that the equation
\[
x^5\pm y^5=2^m\mathrm{A}z^5
\]
\noindent cannot hold unless $z$ is supposed divisible by $5$. One may therefore, in this case, put $5z$ in place of $z$, which changes our equation%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{32}{I}{12}\DHead{12}{\footnotesize MEMOIR ON THE IMPOSSIBILITY}}%
\Folio{L0032}{Volume I\enspace / \enspace I}{contents-a}{\PrintNumber{L0032}{12}}%
into this one:
\[
x^5\pm y^5=2^m5^5\mathrm{A}z^5,
\]
\noindent which evidently falls under theorem II, and consequently is impossible. Now, this case occurs whenever the number $\mathrm{H}$ is one of the following eight numbers, $3$, $4$, $9$, $12$, $13$, $16$, $21$, $22$, as one can verify by a very simple calculation. We thus have this new theorem:
\begin{center}\textit{Theorem III.}\end{center}
\indent “The numbers $m$ and $\mathrm{A}$ being subject to the same restrictions as in\par
\noindent “the statement of Theorem II, if the number $2^m\mathrm{A}$, when divided by $25$, gives one of the\par
\noindent “eight remainders $3$, $4$, $9$, $12$, $13$, $16$, $21$, $22$, it will be impossible to find\par
\noindent “two relatively prime numbers $x$ and $y$ such that $x^5\pm y^5=2^m\mathrm{A}z^5$.”\par

To give a very simple example, consider the following two equations: $x^5\pm y^5=4z^5$, $x^5\pm y^5=16z^5$.

Since in these equations one may, without loss of generality, suppose the numbers $x$ and $y$ relatively prime, it will be easy to see that they fall under theorem II. Indeed, if one puts $\mathrm{A}=1$, and successively $m=2$, $m=4$, one will have respectively
\[
2^m\mathrm{A}=4,\quad 2^m\mathrm{A}=16.
\]
\noindent It is therefore proved that the two preceding equations are impossible.

Consider also the equation
\[
x^5\pm y^5=z^5,
\]
\noindent which is one of those that Fermat asserted to be impossible. By considerations similar to those which served us in establishing the preceding theorem, one may verify that this equation cannot hold unless one of the indeterminates $x$, $y$, $z$, is divisible by $5$. Let $z$ be the indeterminate divisible by $5$, for it is evident that one can arrange for any one of the indeterminates to stand alone on one side. On the other hand, if these indeterminates are supposed relatively prime, one of them will be even and the other two will be odd. If $z$ were even, one could replace this indeterminate by $2\pdot5\pdot z$, which would change the preceding equation into this one:
\[
x^5\pm y^5=2^55^5z^5,
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{33}{I}{13}\DHead{13}{\footnotesize OF SOME INDETERMINATE EQUATIONS OF THE FIFTH DEGREE.}}%
\Folio{L0033}{Volume I\enspace / \enspace I}{contents-a}{\PrintNumber{L0033}{13}}%
\noindent which is impossible, since it evidently falls under theorem II. It would therefore remain only to treat the case in which the indeterminate divisible by $5$ is odd. But the method set out in this Memoir appears insufficient for this case, and I do not see how one could complete the demonstration of the particular case of Fermat’s theorem just mentioned.
\DRule
\par\Needspace{9\baselineskip}%
\begin{center}{\large ADDITION TO THE PRECEDING MEMOIR.}\end{center}
\begin{center}
\smallskip
{\footnotesize (This Addition was presented to the Academy, and initialled by M. Fourier, the perpetual secretary, on 14 November 1825.)\par}
\end{center}
\DRule[.09\linewidth]

Since the preceding Memoir was presented to the Academy, M. Legendre has published a second supplement to his Theory of Numbers, in which he demonstrates the impossibility of the equation
\[
x^5\pm y^5=z^5.
\]
\noindent The case of the indeterminate divisible at the same time by $2$ and by $5$, is treated in that work as in the preceding Memoir, and the author then proves the impossibility of the other case by means of a new analysis, although of the same kind as that used for the first case. The object of this addition is to establish two new theorems on indeterminate equations of the fifth degree, which include, as a particular case, Fermat’s theorem for fifth powers. To this end, I rely on the results obtained above, and employ an analysis similar to that which M. Legendre used in the cited work, presenting it so as to show how closely it resembles the method set out in the preceding memoir.

The numbers $\mathrm{P}$ and $\mathrm{Q}$, of which the first is supposed not to be divisible by $5$, being both odd, and having no common divisor, the number $\mathrm{P}^2-5\mathrm{Q}^2$ will be of the form $8k+4$, and one may put
\[
\mathrm{P}^2-5\mathrm{Q}^2=4\mathrm{L},
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{34}{I}{14}\DHead{14}{\footnotesize MEMOIR ON THE IMPOSSIBILITY}}%
\Folio{L0034}{Volume I\enspace / \enspace I}{contents-a}{\PrintNumber{L0034}{14}}%
\noindent $\mathrm{L}$ being an odd number not divisible by $5$. If we multiply the respective sides of the preceding equation and the following one,
\[
3^2-5\pdot 1^2=4,
\]
\noindent we shall have
\[
(3\mathrm{P}\pm5\mathrm{Q})^2-5(\mathrm{P}\pm3\mathrm{Q})^2=16\mathrm{L}.
\]

Since the numbers $\mathrm{P}$ and $\mathrm{Q}$ are both odd, it is evident that, by choosing the sign suitably, the expressions
\[
\frac{3\mathrm{P}\pm5\mathrm{Q}}{4},\quad\frac{\mathrm{P}\pm3\mathrm{Q}}{4},
\]
\noindent will both be integral; putting accordingly
\[
\frac{3\mathrm{P}\pm5\mathrm{Q}}{4}=\mathrm{P}',\quad\frac{\pm(\mathrm{P}\pm3\mathrm{Q})}{4}=\mathrm{Q}',
\]
\noindent the sign outside the parenthesis being chosen so as to give a positive value for $\mathrm{Q}'$, the equation obtained above will change into this one, ${\mathrm{P}'}^2-5{\mathrm{Q}'}^2=\mathrm{L}$, and one will easily verify that
\[
\mathrm{P}+\mathrm{Q}\sqrt{5}=(\mathrm{P}'\pm \mathrm{Q}'\sqrt{5})(3\pm\sqrt{5}).
\]
\noindent the signs being suitably chosen, and that the numbers $\mathrm{P}'$ and $\mathrm{Q}'$ are relatively prime, and moreover one even, the other odd.

Suppose now that the number $\mathrm{L}$ is to be a fifth power. One will satisfy this condition in the most general manner by putting
\[
\mathrm{P}'+\mathrm{Q}'\sqrt{5}=(\mathrm{M}\pm \mathrm{N}\sqrt{5})^5(9\pm4\sqrt{5})^p.
\]
\noindent Substituting this value in the last equation, one will have this one:
\[
\mathrm{P}+\mathrm{Q}\sqrt{5}=(\mathrm{M}\pm \mathrm{N}\sqrt{5})^5(9\pm4\sqrt{5})^p(3\pm\sqrt{5}),
\]
\noindent in which the signs are independent, as in the two preceding equations. One may put $p=5k\pm r$, $k$ being a positive integer and $r$ taking one of the three values $0$, $1$, $2$. The quantity $(9\pm4\sqrt{5})^p$ will thus decompose into these two factors $(9\pm4\sqrt{5})^{5k}$ and $(9\pm4\sqrt{5})^{\pm r}$ of which the first may be omitted because it is absorbed into $(\mathrm{M}\pm \mathrm{N}\sqrt{5})^5$. If we observe moreover that, by virtue of the equation
\[
9\pm4\sqrt{5}=(9\mp4\sqrt{5})^{-1},
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{35}{I}{15}\DHead{15}{\footnotesize OF SOME INDETERMINATE EQUATIONS OF THE FIFTH DEGREE.}}%
\Folio{L0035}{Volume I\enspace / \enspace I}{contents-a}{\PrintNumber{L0035}{15}}%
\noindent one may change simultaneously the signs of $r$ and of the radical in $(9\pm4\sqrt{5})^{\pm r}$, we may suppose the sign of $r$ positive, and the equation given above will become
\[
\mathrm{P}+\mathrm{Q}\sqrt{5}=(\mathrm{M}\pm \mathrm{N}\sqrt{5})^5(9\pm4\sqrt{5})^r(3\pm\sqrt{5}).
\]
\noindent $\mathrm{L}$ still being required to be the fifth power of an odd number not divisible by $5$, let us determine the conditions necessary for $\mathrm{Q}$ to be divisible by $5$. Since the coefficient of $\sqrt{5}$, in the expansion of $(\mathrm{M}\pm \mathrm{N}\sqrt{5})^5$ is divisible by $5$, whereas the rational part of this expansion is not, $\mathrm{M}$ not being divisible by $5$, one concludes, as in the demonstration of theorem I, that for $\mathrm{Q}$ to be divisible by $5$, the coefficient of $\sqrt{5}$, in the expanded value of $(9\pm4\sqrt{5})^r(3\pm\sqrt{5})$ must be so.

Now, substituting successively for $r$ the three values $0$, $1$, $2$, one finds that this occurs only in the case $r=2$, the signs of the radicals in the two factors $(9\pm4\sqrt{5})^r$ and $(3\pm\sqrt{5})$ being at the same time opposite. If one observes that
\[
\frac{(3\pm\sqrt{5})^3}{2^3}=9\pm4\sqrt{5}\quad\text{and}\quad3\mp\sqrt{5}=\frac{4}{3\pm\sqrt{5}},
\]
\noindent one will find that, in the case in question, the preceding product will be equivalent to
\[
\frac{(3\pm\sqrt{5})^5}{2^4},
\]
\noindent a value that changes the equation obtained above into the following when substituted into it
\[
\mathrm{P}+\mathrm{Q}\sqrt{5}=\frac{(\mathrm{M}\pm \mathrm{N}\sqrt{5})^5(3\pm\sqrt{5})^5}{2^4}.
\]

The numbers $\mathrm{M}$ and $\mathrm{N}$ being one even, the other odd, the numbers $\varphi$ and $\psi$ determined by the equation
\[
\varphi+\psi\sqrt{5}=(\mathrm{M}\pm \mathrm{N}\sqrt{5})(3\pm\sqrt{5})
\]
\noindent will both be odd, and one will have
\[
\mathrm{P}+\mathrm{Q}\sqrt{5}=\frac{(\varphi+\psi\sqrt{5})^5}{2^4}
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{36}{I}{16}\DHead{16}{\footnotesize MEMOIR ON THE IMPOSSIBILITY}}%
\Folio{L0036}{Volume I\enspace / \enspace I}{contents-a}{\PrintNumber{L0036}{16}}%
\noindent and consequently
\begin{align*}
\mathrm{P}&=\varphi\,\frac{(\varphi^4+2\pdot 5^2\varphi^2\psi^2+5^3\psi^4)}{2^4},\\
\mathrm{Q}&=5\psi\,\frac{(\varphi^4+10\varphi^2\psi^2+5\psi^4)}{2^4}.
\end{align*}

For $\mathrm{P}$ and $\mathrm{Q}$ to be relatively prime, $\varphi$ and $\psi$ must have no common divisor, and the first of these numbers must not be divisible by $5$, and conversely, if the numbers $\varphi$ and $\psi$, of which the first is supposed not to be divisible by $5$, have no common divisor, and are both odd, the numbers $\mathrm{P}$ and $\mathrm{Q}$ will be integral and relatively prime. Indeed, the quarter of the quantity $\varphi^4+10\varphi^2\psi^2+5\psi^4$, being expressible in the form
\[
\left(\frac{\varphi^2+5\psi^2}{2}\right)^2-5(\psi^2)^2,
\]
\noindent and this last expression being evidently the quadruple of an odd number, one sees that the value of $\mathrm{Q}$ is integral and odd; the same thing will be proved for the value of $\mathrm{P}$, and one will easily verify that the numbers $\mathrm{P}$ and $\mathrm{Q}$, which are both odd, have no common divisor. We thus have this theorem:
\begin{center}\textit{Theorem IV.}\end{center}
\indent “The numbers $\mathrm{P}$ and $\mathrm{Q}$ being relatively prime and both odd,\par
\noindent “and the latter being divisible by $5$, I say that to equate the\par
\noindent “binomial $\mathrm{P}^2-5\mathrm{Q}^2$ to four times a fifth power in the\par
\noindent “requisite generality, it will suffice to put\par
\[
\mathrm{P}+\mathrm{Q}\sqrt{5}=\frac{(\varphi+\psi\sqrt{5})^5}{2^4},
\]
\noindent “the indeterminate numbers $\varphi$ and $\psi$ being relatively prime and both odd,\par
\noindent “and the first also not divisible by $5$\DMark{(*)}\PrintNote{L0036-1}{16}{\DMark{(*)}\, This theorem, like theorem I, has its analogues for many other prime numbers.}.”\par

Here now is the first of the new theorems which we announced at the beginning of this addition.%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{37}{I}{17}\DHead{17}{\footnotesize OF SOME INDETERMINATE EQUATIONS OF THE FIFTH DEGREE.}\DSig{G. Lejeune Dirichlet’s Works.}{3}}%
\Folio{L0037}{Volume I\enspace / \enspace I}{contents-a}{\PrintNumber{L0037}{17}}%
\begin{center}\textit{Theorem V.}\end{center}
\indent “The letter $n$ denoting a positive number other than $0$ and $2$, and the\par
\noindent “number $\mathrm{A}$ being divisible neither by $2$ nor by $5$, nor by any prime number\par
\noindent “of either of the forms $10k\pm1$, it will be impossible to find two\par
\noindent “relatively prime numbers $x$ and $y$ such that\par
\[
x^5\pm y^5=5^n\mathrm{A}z^5\DRight{($\gamma$).”}
\]

The numbers $x$ and $y$ may be both odd, or one even and the other odd. In the first case, $z$ will be divisible by $2$, and one may put $2z$ in place of $z$, which will change equation $(\gamma)$ into this one:
\[
x^5\pm y^5=2^55^n\mathrm{A}z^5,
\]
\noindent which is impossible since it evidently falls under theorem II. It therefore remains to prove the impossibility of the second case, in which one of $x$ and $y$ is assumed even and the other odd. If we put
\[
x\pm y=p,\quad x\mp y=q,
\]
\noindent we shall have
\[
2x=p+q,\quad\pm2y=p-q,
\]
\noindent and the numbers $p$ and $q$ will be relatively prime, and moreover both odd. Substituting the preceding values of $2x$ and $\pm2y$ in equation $(\gamma)$, after multiplying its two sides by $2^5$, we shall have
\[
p(p^4+10p^2q^2+5q^4)=2^45^n\mathrm{A}z^5.
\]
\noindent Since $p$ must evidently be divisible by $5$, we shall put $p=5r$, which will give
\[
5^2r(q^4+2\pdot 5^2q^2r^2+5^3r^4)=2^45^n\mathrm{A}z^5.
\]
\noindent By hypothesis the number $n$ is equal to unity or greater than $2$. If $n$ is equal to unity, it will be necessary, in the preceding equation, to suppose $z$ divisible by $5$. One may therefore, in this case, put $5z$ in place of $z$, or, what is the same thing, give $5$ the exponent $6$, whence one sees that in all cases one may suppose $n>2$.

If one puts the preceding equation in this form
\[
r(q^4+2\pdot 5^2q^2r^2+5^3r^4)=2^45^{n-2}\mathrm{A}z^5,
\]
\noindent and observes that $n>2$, and that $q$ is prime to $p=5r$, one sees that $r$ must be supposed divisible by $5$.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{38}{I}{18}\DHead{18}{\footnotesize MEMOIR ON THE IMPOSSIBILITY}}%
\Folio{L0038}{Volume I\enspace / \enspace I}{contents-a}{\PrintNumber{L0038}{18}}%
Let us now choose a positive number $\nu$ such that $n+\nu-2$ is divisible by $5$ and a number $\mathrm{B}$ having no prime divisor other than a prime divisor of $\mathrm{A}$ and such that the product $\mathrm{AB}$ is a fifth power. Multiplying the last equation by $5^{\nu}\mathrm{B}$, we shall have
\[
5^{\nu}\mathrm{B}r(q^4+2\pdot 5^2q^2r^2+5^3r^4)=2^45^{n+\nu-2}\mathrm{AB}z^5.
\]

The trinomial factor being expressible in the form $(q^2+5^2r^2)^2-5(10r^2)^2$ and the numbers $q^2+5^2r^2$, $10r^2$ evidently having $2$ as their only common divisor, all the odd prime divisors of the trinomial factor will be of one of these forms $10k\pm1$, and the trinomial factor will consequently be prime to $\mathrm{B}$. It is evident that it is also prime to $5^{\nu}r$, and consequently to $5^{\nu}\mathrm{B}r$.

Since the factor $5^{\nu}\mathrm{B}r$ and the trinomial factor are relatively prime, and the first of these factors is odd, it follows from the last equation, whose right-hand side is the product of $2^4$ and the fifth power of an odd number, that $5^{\nu}\mathrm{B}r$ must be a fifth power, and the trinomial factor a fifth power multiplied by $2^4$.

The quarter of the trinomial factor being required to be the quadruple of a fifth power, and this quarter being expressible in the form
\[
\left(\frac{q^2+5^2r^2}{2}\right)^2-5(5r^2)^2,
\]
\noindent where the numbers $\dfrac{q^2+5^2r^2}{2}$, $5r^2$, are evidently relatively prime, both odd, and the latter moreover divisible by $5$, it will suffice, by virtue of the theorem established at the beginning of this addition, to equate the quarter of the trinomial factor to the quadruple of a fifth power, to put these two equations
\begin{align*}
\frac{q^2+5^2r^2}{2}&=t\,\frac{(t^4+2\pdot 5^2t^2s^2+5^3s^4)}{2^4}\\
5r^2&=5s\,\frac{(t^4+10t^2s^2+5s^4)}{2^4},
\end{align*}
\noindent the indeterminate numbers $t$ and $s$ being assumed relatively prime, both odd, and the first moreover not divisible by $5$. Since $t$ is not divisible by $5$, and $r$ is so, as we have seen above, it follows from the last of the preceding equations that $s$ must be divisible by $5$.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{39}{I}{19}\DHead{19}{\footnotesize OF SOME INDETERMINATE EQUATIONS OF THE FIFTH DEGREE.}\DSig{}{3\textsuperscript{*}}}%
\Folio{L0039}{Volume I\enspace / \enspace I}{contents-a}{\PrintNumber{L0039}{19}}%
We have seen above that $5^{\nu}\mathrm{B}r$ must be a fifth power. The number $5^{2\nu}\mathrm{B}^2r^2$, the square of the preceding one, must therefore be a power of the same degree, and even of the tenth degree.

Now, multiplying both sides of the last equation by $2^4\pdot 5^{2\nu-1}\mathrm{B}^2$, we shall have this one:
\[
2^45^{2\nu}\mathrm{B}^2r^2=5^{2\nu}\mathrm{B}^2s(t^4+10t^2s^2+5s^4).
\]

If, therefore, we put for brevity $2\nu=h$, $\mathrm{B}^2=\mathrm{C}$, everything reduces to showing that it is impossible to find two relatively prime numbers $t$ and $s$, both odd, and of which the latter $s$ is moreover divisible by $5$, such that the product
\[
5^h\mathrm{C}s(t^4+10t^2s^2+5s^4)\DRight{($\delta$)}
\]
\noindent is a fifth power multiplied by $2^4$.

It is easy to see that the product $(\delta)$ cannot be the product of $2^4$ and a fifth power unless $5^h\mathrm{C}s$ is a fifth power, and the trinomial factor a fifth power multiplied by $2^4$.

Since a quarter of the trinomial factor must be four times a fifth power and can be written
\[
\left(\frac{t^2+5s^2}{2}\right)^2-5(s^2)^2,
\]
\noindent where the numbers $\dfrac{t^2+5s^2}{2}$, $s^2$ are evidently relatively prime, both odd, and the latter moreover divisible by $5$, it will suffice, to equate the trinomial factor divided by $4$ to the quadruple of a fifth power, to put these equations
\begin{align*}
\frac{t^2+5s^2}{2}&=t'\,\frac{({t'}^4+2\pdot 5^2{t'}^2{s'}^2+5^3{s'}^4)}{2^4}\\
s^2&=5s'\,\frac{({t'}^4+10{t'}^2{s'}^2+5{s'}^4)}{2^4},
\end{align*}
\noindent the numbers $t'$ and $s'$ being supposed relatively prime, both odd, and the first $t'$ moreover not divisible by $5$. Since $s$ is divisible by $5$, and $t'$ is not, it follows from the last equation that $s'$ must also be divisible by $5$. One also concludes from the last equation that $\dfrac{25}{16}{s'}^5<s^2$ and hence that $s'$ is much smaller than $s$.

The number $5^h\mathrm{C}s$ being required to be a fifth power, $5^{2h}\mathrm{C}^2s^2$ the square of the preceding number, must be a power of the same degree, and even of the tenth%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{40}{I}{20}\DHead{20}{\footnotesize ON THE IMPOSSIBILITY OF SOME INDETERM. EQUAT. OF THE FIFTH DEGREE.}}%
\Folio{L0040}{Volume I\enspace / \enspace I}{contents-a}{\PrintNumber{L0040}{20}}%
degree. Now, multiplying both sides of the last equation by $2^45^{2h}\mathrm{C}^2$, we shall have this one:
\[
2^45^{2h}\mathrm{C}^2s^2=5^{2h+1}\mathrm{C}^2s'({t'}^4+10{t'}^2{s'}^2+5{s'}^4)
\]
\noindent or what is the same thing, putting $2h+1=h'$, $\mathrm{C}^2=\mathrm{C}'$, on the right-hand side,
\[
2^45^{2h}\mathrm{C}^2s^2=5^{h'}\mathrm{C}'s'({t'}^4+10{t'}^2{s'}^2+5{s'}^4),\DRight{($\delta'$)}
\]
\noindent an equation whose two sides must be fifth powers multiplied by $2^4$.

The product $(\delta')$ being exactly similar to the product $(\delta)$, and the number $s'$ being much smaller than the number $s$, one will conclude, as in the demonstration of theorem II of the preceding memoir, that the product $(\delta)$ cannot be equal to a fifth power, multiplied by $2^4$, and that consequently equation $(\gamma)$ cannot hold.
\DRule

Fermat’s theorem, for the case of fifth powers, is included as a particular case in the theorem we have just established. Indeed, the equation $x^5\pm y^5=z^5$ being unable to hold unless one of the indeterminates, $z$ for example, is divisible by $5$, we may put $5z$ in place of $z$, which will give $x^5\pm y^5=5^5z^5$, an impossible equation, since it falls under the last theorem.

An argument entirely similar to the one by which we established theorem III, starting from theorem II, may serve to deduce from the theorem we have just demonstrated a new theorem which may be stated as follows:
\begin{center}\textit{Theorem VI.}\end{center}
\indent “The number $\mathrm{A}$ being subject to the same restrictions as in the statement\par
\noindent “of Theorem V, and this number giving one of the following eight remainders, $3$, $4$, $9$,\par
\noindent “$12$, $13$, $16$, $21$, $22$, when divided by $25$, it will be impossible to find\par
\noindent “two relatively prime numbers $x$ and $y$ such that $x^5\pm y^5=\mathrm{A}z^5$.”\par
\begin{center}{\small END.}\end{center}
\DRule%
\par\endgroup%
\Needspace{.58\textheight}\bigskip%
\DMarkPage{L0041}{II. Fifth powers, Crelle printing}%
\begingroup%
\PrintInfo{\DPage{41}{II}{21}\DHead{}{}}%
\PrintInfo{\DPage{42}{II}{22}\DHead{}{}}%
\Folio{L0041}{Volume I\enspace / \enspace II}{contents-a}{\PrintNumber{L0041}{21}--\PrintNumber{L0042}{22}}%
\begin{center}
{\Large MEMOIR ON THE IMPOSSIBILITY OF SOME\\[4pt]
INDETERMINATE EQUATIONS OF THE FIFTH\\[4pt]
DEGREE.\par}
\smallskip{}
{\small BY\par}
\smallskip{}
{\large Mr. LEJEUNE DIRICHLET,\par}
{\footnotesize PROFESSOR OF MATHEMATICS.\par}
\smallskip{}
{\small READ TO THE ROYAL ACADEMY OF SCIENCES (INSTITUT DE FRANCE) ON 11 JULY 1825,\\
BY THE AUTHOR.\par}
\end{center}
\smallskip{}
\DBand{\textls{Crelle}, Journal für die reine und angewandte Mathematik, vol.~3 pp.~354---375.}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{43}{II}{23}\DHead{}{}}%
\Folio{L0043}{Volume I\enspace / \enspace II}{contents-a}{\PrintNumber{L0043}{23}}%
\begin{center}
{\Large MEMOIR ON THE IMPOSSIBILITY OF SOME\\
INDETERMINATE EQUATIONS OF THE FIFTH DEGREE.\par}
{\small Read to the Royal Academy of Sciences (Institut de France) on 11 July 1825, by the author.\par}
\smallskip
{\footnotesize (ACCORDING TO THE REPORT OF MESSRS. LACROIX AND LEGENDRE, THIS MEMOIR HAS BEEN APPROVED AND IS TO BE PRINTED IN THE RECUEIL DES MÉMOIRES DE SAVANTS ÉTRANGERS\DMark{*)}\PrintNote{L0043-1}{23}{\DMark{*)}\, This Memoir has yet to be published.\hfill\textls{(Editor's note.)}}).\par}
\end{center}
\DRule[.09\linewidth]

It is known that the theory of indeterminate equations of degrees higher than the second is still very little advanced. It is true that there are infinitely many equations of all degrees whose impossibility can be shown by proving that, whatever values are attributed to the unknowns, the two sides of the proposed equation can never give the same remainder when divided by a certain number, or modulus. But when an equation cannot be treated by this means, it becomes difficult to prove that it is impossible, and up to the present this has been achieved only for a very small number of equations. All these equations are very special, and of such a form that, when one seeks to solve them, one is naturally led to one or more quadratic formulae that must be made equal to perfect powers. One then satisfies this condition in the most general way by expressing the unknowns by means of others, of which the former become polynomial functions; and it turns out, at least in all cases in which the method in question succeeds, that the new unknowns, or other quantities depending on them in a very simple way, likewise satisfy an equation similar to the proposed equation. Since the new unknowns are at the same time smaller than the original unknowns, the impossibility of the proposed equation is thereby established: for it is evident that, if it were possible, one would have a means of obtaining an indefinitely decreasing sequence of integers, which implies a contradiction. It is in this%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{44}{II}{24}\DHead{24}{\footnotesize MEMOIR ON THE IMPOSSIBILITY}}%
\Folio{L0044}{Volume I\enspace / \enspace II}{contents-a}{\PrintNumber{L0044}{24}}%
way that \textsc{Fermat} and \textsc{Euler} proved the impossibility of several equations of the third and fourth degrees.

When one tries to apply similar considerations to certain equations of the fifth degree and of a form analogous to those of the equations treated by \textsc{Fermat} and \textsc{Euler}, one is immediately stopped. The quadratic formula at which one arrives, and which has to be made equal to a fifth power, admits several different solutions; and among these solutions there is only one that leads to an equation similar to the proposed equation. Reflecting on this difficulty, I recognized that it could be removed very simply by subjecting to several conditions the fixed number that enters into the equation. It follows from a theorem stated in the preliminaries that, when these conditions are fulfilled, the different solutions of which the quadratic formula is susceptible in general must be rejected, with the exception of a single one, which is precisely that from which one deduces numbers satisfying an equation similar to the proposed equation. One thus succeeds in establishing the impossibility of a fairly extensive class of indeterminate equations of the fifth degree. The left-hand side of these equations is the sum or the difference of two fifth powers, and the right-hand side is the product of a fifth power and a determined number subject to various conditions. By assigning to this number particular values compatible with these conditions, one can obtain as many particular theorems as one wishes. This generality of our theorems is all the more remarkable because the analogous equations of the third and fourth degrees whose impossibility has been proved up to the present are finite in number and indeed very few.

\begin{center}\textls{Theorem I.}\end{center}

“Let $l$ be an odd prime number not dividing the number $a$, and suppose that
\begin{equation*}
\tag*{(1)}\delta^2-a\varepsilon^2=l;
\end{equation*}
\noindent It is known that the equation
\begin{equation*}
\tag*{(2)}d^2-ae^2=l^n
\end{equation*}
\noindent is satisfied by the numbers $d$ and $e$ given by the formula
\begin{equation*}
\tag*{(3)}(\delta+\varepsilon\sqrt{a})^n=d+e\sqrt{a},
\end{equation*}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{45}{II}{25}\DHead{25}{\footnotesize OF SOME INDETERMINATE EQUATIONS OF THE FIFTH DEGREE.}\DSig{G. Lejeune Dirichlet’s Works.}{4}}%
\Folio{L0045}{Volume I\enspace / \enspace II}{contents-a}{\PrintNumber{L0045}{25}}%
\noindent when the rational parts and the coefficients of $\sqrt{a}$ are equated. I further say that the numbers $d$ and $e$ thus obtained are relatively prime\DMark{*)}\PrintNote{L0045-1}{25}{\DMark{*)}\, If the number $l$, instead of being prime, were any odd number and the numbers $\delta$ and $a\varepsilon$ were relatively prime, the numbers $d$ and $ae$ would likewise be relatively prime, as is easily verified by an argument just like the one used in the text.}.”

It is evident from equation (2) that if the numbers $d$ and $e$ had a common divisor, it could only be the number $l$ or a power of that number. It will therefore suffice to show that $d$ is not divisible by $l$. Formula (3) gives this value of $d$:
\[
d=\delta^n+\frac{n(n-1)}{1\pdot 2}a\delta^{n-2}\varepsilon^2+\frac{n(n-1)(n-2)(n-3)}{1\pdot 2\pdot 3\pdot 4}a^2\delta^{n-4}\varepsilon^4+\mathrm{etc.}
\]
\noindent On the other hand, from equation (1), using the sign employed by Mr. \textsc{Gauss}, one concludes
\[
\delta^2\equiv a\varepsilon^2,
\quad \delta^4\equiv a^2\varepsilon^4,
\quad \delta^6\equiv a^3\varepsilon^6,
\quad \Ddots{3} \Dmod{l},
\]
\noindent and, multiplying respectively by $\delta^{n-2}$, $\delta^{n-4}$, \Ddots{3}:
\[
\delta^n\equiv a\delta^{n-2}\varepsilon^2,
\quad \delta^n\equiv a^2\delta^{n-4}\varepsilon^4,
\quad \Ddots{3} \Dmod{l}.
\]
\noindent Combining these congruences with the equation that gives $d$, one obtains
\[
d\equiv\delta^n\left(1+\frac{n(n-1)}{1\pdot 2}+\frac{n(n-1)(n-2)(n-3)}{1\pdot 2\pdot 3\pdot 4}+\mathrm{etc.}\right),
\]
\noindent or, what is the same thing, since the quantity in brackets is the expansion of $\frac12[(1+1)^n+(1-1)^n]$ and consequently equal to $2^{n-1}$,
\[
d\equiv2^{n-1}\delta^n\Dmod{l}.
\]
\noindent It is now easy to see that $d$ is not divisible by $l$, because for that to happen $\delta$ would have to be divisible by $l$; but inspection of equation (1) alone shows that this is impossible, $\delta$ and $\varepsilon$ being evidently relatively prime and $a$ not divisible by $l$.

\begin{center}\textls{Theorem II.}\end{center}

“Let the letter $l$ designate an odd prime not dividing $a$. If one supposes that
\begin{align*}
\tag*{(4)}d^2-ae^2&=l^n,\\
\tag*{(5)}d'^2-ae'^2&=l^n,
\end{align*}
\noindent the numbers $d$ and $e$, $d'$ and $e'$ being relatively prime, I say that one can%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{46}{II}{26}\DHead{26}{\footnotesize MEMOIR ON THE IMPOSSIBILITY}}%
\Folio{L0046}{Volume I\enspace / \enspace II}{contents-a}{\PrintNumber{L0046}{26}}%
find two numbers $t$ and $u$ satisfying
\begin{equation*}
\tag*{(6)}t^2-au^2=1
\end{equation*}
\noindent and also such that
\begin{equation*}
\tag*{(7)}(d'\pm e'\sqrt{a})(t\pm u\sqrt{a})=d+e\sqrt{a},
\end{equation*}
\noindent the signs being suitably chosen and the rational parts and the coefficients of $\sqrt{a}$ equated separately.”

Equations (4) and (5) give immediately
\[
d^2\equiv ae^2,
\quad d'^2\equiv ae'^2,\Dmod{l^n};
\]
\noindent multiplying the respective sides gives
\[
d^2d'^2\equiv a^2e^2e'^2\Dmod{l^n},
\]
\noindent and by transposing,
\[
d^2d'^2-a^2e^2e'^2\equiv(dd'+aee')(dd'-aee')\equiv0\Dmod{l^n}.
\]
\noindent This congruence shows that one of the numbers $dd'+aee'$, $dd'-aee'$ is divisible by $l^n$, or that they are both divisible by $l$\DMark{*)}\PrintNote{L0046-1}{26}{\DMark{*)}\, In the case $n=1$, the first hypothesis is included in the second and therefore necessarily holds; but the same reasoning would still prove the impossibility of the second.}.

But it is easy to see that this last case is impossible. Indeed, if these numbers were both divisible by $l$, their sum $2dd'$ would also be divisible by $l$; hence in that case one of the numbers $d$, $d'$ would have to be divisible by $l$. But one easily verifies that this cannot be, taking account of the hypotheses made in the statement of the theorem. The expression $\dfrac{dd'\pm aee'}{l^n}$ with the proper sign will therefore be an integer. For greater simplicity we shall put $i=\pm1$, $i$ being chosen so as to make the preceding expression integral.

If one multiplies the respective sides of equations (4) and (5), one obtains
\[
(dd'\pm aee')^2-a(d'\pm de')^2=e^{2n},
\]
\noindent in which one may take either the upper signs or the lower signs at will. Therefore one also has
\[
(dd'+iaee')^2-a(d'e+ide')^2=l^{2n}.
\]
\noindent Since the number $dd'+iaee'$ is divisible by $l^n$, and $a$ is not divisible by $l$,%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{47}{II}{27}\DHead{27}{\footnotesize OF SOME INDETERMINATE EQUATIONS OF THE FIFTH DEGREE.}\DSig{}{4\textsuperscript{*}}}%
\Folio{L0047}{Volume I\enspace / \enspace II}{contents-a}{\PrintNumber{L0047}{27}}%
one sees from the preceding equation that $d'e+ide'$ is likewise divisible by $l^n$. This being so, I say that one has
\[
t=\frac{dd'+iaee'}{l^n},\qquad
u=\frac{i'(d'e+ide')}{l^n},
\]
\noindent where $i'$ is $1$ or $-1$ according as the quantity in parentheses is positive or negative. Indeed, dividing the two sides of the equation above by $l^{2n}$, one has
\[
\left(\frac{dd'+iaee'}{l^n}\right)^2-a\left(\frac{d'e+ide'}{l^n}\right)^2=1,
\]
\noindent or, what is the same thing, $t^2-au^2=1$, and by substitution one easily verifies that the preceding values of $t$ and $u$ also satisfy equation (7), when the signs are determined in the following way:
\[
(d'-ie'\sqrt{a})(t+i'u\sqrt{a})=d+e\sqrt{a}.
\]

\textls{Remark.} Since it is evident that one can change simultaneously the signs of $e'$, $u$, $e$ in the equation
\[
(d'\pm e'\sqrt{a})(t\pm u\sqrt{a})=d+e\sqrt{a},
\]
\noindent one sees that one may put
\[
(d'\pm e'\sqrt{a})(t\pm u\sqrt{a})=(d\pm e\sqrt{a}),
\]
\noindent the sign of $e$ being arbitrary and the signs of $e'$ and $u$ being suitably chosen.

\begin{center}\textls{Theorem III.}\end{center}

“Let $l$ denote an odd prime not dividing $a$, and let $k$ be an odd number that has no common divisor with $a$ and is not divisible by $l$. If we suppose that the two equations $D^2-aE^2=l^nk$, $d^2-ae^2=l^n$ hold, and that $D$ and $E$ are relatively prime and that $d$ and $e$ are relatively prime, I say that one can find two numbers $D'$ and $E'$, relatively prime, satisfying the equation $D'^2-5E'^2=k$, and also such that
\[
(D'\pm E'\sqrt{a})(d\pm e\sqrt{a})=D+E\sqrt{a},
\]
\noindent the signs being suitably chosen and the rational parts and the coefficients of $\sqrt{a}$ being equated separately.”

The proof of this theorem is so similar to that of Theorem II that we shall refrain from developing it here.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{48}{II}{28}\DHead{28}{\footnotesize MEMOIR ON THE IMPOSSIBILITY}}%
\Folio{L0048}{Volume I\enspace / \enspace II}{contents-a}{\PrintNumber{L0048}{28}}%
A similar remark applies here, and it is easy to see that one may put
\[
(D'\pm E'\sqrt{a})(d\pm e\sqrt{a})=D\pm E\sqrt{a},
\]
\noindent the sign of $E$ being arbitrary and the signs of $E'$ and $e$ being suitably chosen.

The theorems that we have just established, and which may be useful on several occasions, will now serve us to establish a proposition concerning the way to make the binomial $P^2-5Q^2$, in which $P$ and $Q$ are indeterminate numbers subject to the restriction of being relatively prime, equal to a fifth power. The proposition is that to make the binomial $P^2-5Q^2$ equal, in the most general manner, to an odd fifth power not divisible by $5$, one need only put
\[
P+Q\sqrt{5}=(M\pm N\sqrt{5})^5(t\pm u\sqrt{5}),
\]
\noindent where $M$ and $N$ are new unknowns subject to the sole restriction of being relatively prime, one even, the other odd, and the first moreover not divisible by $5$; and the letters $t$ and $u$ designate the general solution of the equation $t^2-5u^2=1$. That is to say, whenever $P$ and $Q$ are relatively prime and the binomial $P^2-5Q^2$ is an odd fifth power not divisible by $5$, there exist numbers $M$ and $N$, relatively prime, such that
\[
P+Q\sqrt{5}=(M\pm N\sqrt{5})^5(t\pm u\sqrt{5}),
\]
\noindent with $t$ and $u$ satisfying $t^2-5u^2=1$.

To verify the truth of this proposition, put $P^2-5Q^2=L$, where $L$ denotes an odd fifth power not divisible by $5$, and let us see what follows concerning the nature of the numbers $P$ and $Q$. Let $l$ denote any one of the prime divisors of $L$, and let $l^{5n}$ be the highest power of $l$ that divides $L$, so that, putting $L=l^{5n}L'$, $L'$ is prime to $l$. It follows from a known theorem that the number $l$ dividing $P^2-5Q^2$ will itself be of the form $\delta^2-5\varepsilon^2$. If we now put
\[
(\delta+\varepsilon\sqrt{5})^n=d+e\sqrt{5},\qquad
(\delta+\varepsilon\sqrt{5})^{5n}=D+E\sqrt{5},
\]
\noindent then $d$ and $e$ and also $D$ and $E$ are relatively prime by Theorem I, and one has
\[
(d+e\sqrt{5})^5=D+E\sqrt{5}.
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{49}{II}{29}\DHead{29}{\footnotesize OF SOME INDETERMINATE EQUATIONS OF THE FIFTH DEGREE.}}%
\Folio{L0049}{Volume I\enspace / \enspace II}{contents-a}{\PrintNumber{L0049}{29}}%
\noindent If one then applies Theorem III to the equations
\[
D^2-5E^2=l^{5n},\qquad P^2-5Q^2=l^{5n}L',
\]
\noindent which follow immediately from what precedes, one sees that there exist numbers $P'$ and $Q'$, relatively prime, such that
\[
P'^2-5Q'^2=L',\qquad P+Q\sqrt{5}=(D\pm E\sqrt{5})(P'\pm Q'\sqrt{5}),
\]
\noindent or, what amounts to the same thing, replacing $D+E\sqrt{5}$ by $(d+e\sqrt{5})^5$,
\[
P+Q\sqrt{5}=(d\pm e\sqrt{5})^5(P'\pm Q'\sqrt{5}).
\]
\noindent The equation $P'^2-5Q'^2=L'$ at which we have just arrived is entirely analogous to $P^2-5Q^2=L$, for the number $L'$ obtained by dividing $L$ by $l^{5n}$ is a fifth power, like $L$. Suppose for a moment that the proposition we seek to prove is true for the equation $P'^2-5Q'^2=L'$, and let us see how one could infer that it also holds for the binomial $P^2-5Q^2$. Under the supposition just made, there exist numbers $M'$ and $N'$ such that
\[
P+Q\sqrt{5}=(M'\pm N'\sqrt{5})^5(t\pm u\sqrt{5}).
\]

Putting this value of $P'+Q'\sqrt{5}$ into the equation obtained above, whose left-hand side contains $P+Q\sqrt{5}$, gives
\[
P+Q\sqrt{5}=(M'\pm N'\sqrt{5})^5(d\pm e\sqrt{5})^5(t\pm u\sqrt{5}),
\]
\noindent where the signs depend on those found in the two equations whose combination has produced it. If we now put
\[
(M'\pm N'\sqrt{5})(d\pm e\sqrt{5})=M\pm N\sqrt{5},
\]
\noindent the sign of $N$ being $+$ or $-$ according as the coefficient of $\sqrt{5}$ in the expansion of the left-hand side is positive or negative, the preceding equation becomes
\[
P+Q\sqrt{5}=(M\pm N\sqrt{5})^5(t\pm u\sqrt{5}),
\]
\noindent which conforms to the statement of the proposition under consideration.

Having thus shown that the proposition in question is true for the binomial $P^2-5Q^2$ equal to the fifth power $L$, if it is supposed to hold for the binomial $P'^2-5Q'^2$ equal to the fifth power $L'$, which has one prime divisor less than $L$, it remains, to make the proof%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{50}{II}{30}\DHead{30}{\footnotesize MEMOIR ON THE IMPOSSIBILITY}}%
\Folio{L0050}{Volume I\enspace / \enspace II}{contents-a}{\PrintNumber{L0050}{30}}%
complete, only to prove the truth of our proposition in the case where $P^2-5Q^2$ is a fifth power with only one prime divisor $l$. This is very easy to do using Theorem II. Indeed, in the case just stated one has $P^2-5Q^2=l^{5n}$; on the other hand, since the number $l$ can be put under the form $\delta^2-5\varepsilon^2$, if one sets
\[
(\delta+\varepsilon\sqrt{5})^n=M+N\sqrt{5},
\qquad
(\delta+\varepsilon\sqrt{5})^{5n}=D+E\sqrt{5},
\]
\noindent one also has
\[
D+E\sqrt{5}=(M+N\sqrt{5})^5,\qquad D^2-5E^2=l^{5n},
\]
\noindent with $D$ and $E$ relatively prime by Theorem I. This being so, application of Theorem II to the equations
\[
P^2-5Q^2=l^{5n},\qquad D^2-5E^2=l^{5n},
\]
\noindent immediately gives the relation
\[
P+Q\sqrt{5}=(D\pm E\sqrt{5})(t\pm u\sqrt{5}),
\]
\noindent where $t$ and $u$ satisfy $t^2-5u^2=1$ and the signs are suitably chosen; or, what amounts to the same thing, replacing $D\pm E\sqrt{5}$ by $(M\pm N\sqrt{5})^5$,
\[
P+Q\sqrt{5}=(M\pm N\sqrt{5})^5(t\pm u\sqrt{5}),
\]
\noindent a result conforming to the statement of our proposition. It is thus proved that whenever $P^2-5Q^2$ is an odd fifth power, there exist numbers $M$ and $N$ satisfying the preceding formula. As for the converse of this proposition, namely that by assigning in the preceding formula to $M$ and $N$ values subject only to the restrictions already stated several times, one obtains numbers $P$ and $Q$ relatively prime and such that $P^2-5Q^2$ is a fifth power, its proof is so simple that it is useless to pause over it. --- By means of what precedes it will be easy to establish the theorem we are about to state and which will serve as the basis for the propositions that form the principal object of this memoir.

\begin{center}\textls{Theorem IV.}\end{center}

“The numbers $P$ and $Q$ being relatively prime, one even, the other odd, and the latter moreover divisible by $5$, I say that to make the binomial $P^2-5Q^2$ equal, in the most general way, to a fifth%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{51}{II}{31}\DHead{31}{\footnotesize OF SOME INDETERMINATE EQUATIONS OF THE FIFTH DEGREE.}}%
\Folio{L0051}{Volume I\enspace / \enspace II}{contents-a}{\PrintNumber{L0051}{31}}%
power, it suffices to put
\[
P+Q\sqrt{5}=(\varphi+\psi\sqrt{5})^5.
\]
\noindent The unknowns $\varphi$ and $\psi$ are relatively prime, one even, the other odd, and the first moreover not divisible by $5$\DMark{*)}\PrintNote{L0051-1}{31}{\DMark{*)}\, It may be worth pointing out that there are analogous theorems for many other prime numbers, and that to establish them one can use the same considerations that we use here.}.”

To make $P^2-5Q^2$ equal to a fifth power, we shall put, by what has just been said,
\[
P+Q\sqrt{5}=(M\pm N\sqrt{5})^5(t\pm u\sqrt{5}).
\]
\noindent The number $M$ not being divisible by $5$, if for a moment we put
\[
(M+N\sqrt{5})^5=M'+N'\sqrt{5},
\]
\noindent it will be easy to see that $N'$ is divisible by $5$ and that $M'$ is not. Substituting the preceding expression into the value of $P+Q\sqrt{5}$, one obtains
\[
P+Q\sqrt{5}=(M'\pm N'\sqrt{5})(t\pm u\sqrt{5}),
\]
\noindent whence
\[
Q=\pm M'u\pm N't.
\]
\noindent Since $N'$ is divisible by $5$ and $M'$ is not, it is evident that $Q$ can be divisible by $5$ only if $u$ is. The smallest values satisfying
\[
t^2-5u^2=1,
\]
\noindent are
\[
t=9,
\qquad u=4.
\]
\noindent The general values are therefore given by
\[
t+u\sqrt{5}=(9+4\sqrt{5})^p,
\]
\noindent where $p$ is any positive integer\DMark{**)}\PrintNote{L0051-2}{31}{\DMark{**)}\, See the Additions to \textsc{Euler}’s Algebra (art. 75).}. This gives
\[
u=\frac{p}{1}9^{p-1}\pdot 4+\frac{p(p-1)(p-2)}{1\pdot 2\pdot 3}9^{p-3}\pdot 4^3\pdot 5+\mathrm{etc.}
\]

All terms, beginning with the second, being divisible by $5$ for every $p$, one sees that, for $u$ to be divisible by $5$, the first term, and consequently also $p$, must be divisible by $5$. If then we put $p=5p'$, with $p'$ an integer, and substitute the%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{52}{II}{32}\DHead{32}{\footnotesize MEMOIR ON THE IMPOSSIBILITY}}%
\Folio{L0052}{Volume I\enspace / \enspace II}{contents-a}{\PrintNumber{L0052}{32}}%
value of $t+u\sqrt{5}$ in that of $P+Q\sqrt{5}$, we get
\[
P+Q\sqrt{5}=(M\pm N\sqrt{5})^5(9\pm4\sqrt{5})^{5p'},
\]
\noindent a result which, by introducing new unknowns $\varphi$ and $\psi$ such that
\[
(M\pm N\sqrt{5})(9\pm4\sqrt{5})^{p'}=\varphi+\psi\sqrt{5},
\]
\noindent becomes
\[
P+Q\sqrt{5}=(\varphi+\psi\sqrt{5})^5.
\]

The form of the solution given by the theorem now being justified, it remains only to determine the nature of the unknowns.

Since
\[
P^2-5Q^2=(\varphi^2-5\psi^2)^5,
\]
\noindent and the numbers $P$ and $Q$ are respectively divisible by $\varphi$ and $\psi$, one easily sees that the unknowns $\varphi$ and $\psi$ must be supposed relatively prime, one even, the other odd, and the first moreover not divisible by $5$. One may even add that $\varphi$ or $\psi$ will be odd according as $P$ or $Q$ is odd. Conversely, if the unknowns $\varphi$ and $\psi$ satisfy the preceding conditions, the numbers $P$ and $Q$ determined by
\[
P+Q\sqrt{5}=(\varphi+\psi\sqrt{5})^5,
\]
\noindent will be relatively prime, as is easily verified. These preliminaries established, we can consider the theorems that form the principal object of this memoir. The first can be stated as follows.

\begin{center}\textls{Theorem V.}\end{center}

“Let the numbers $m$ and $n$ be positive, greater than zero, the second moreover different from $2$, and let the number $A$ be divisible neither by $2$ nor by $5$, nor by any prime number of the form $10k+1$. It will be impossible to find two relatively prime numbers $x$ and $y$ such that
\begin{equation*}
\tag*{($\alpha$)}x^5\pm y^5=2^m5^nAz^5.\text{”}
\end{equation*}

Suppose, contrary to the theorem, that the equation is possible. Since the right-hand side is even (as $m$ has been supposed $>0$), the relatively prime numbers $x$ and $y$ must both be odd. If%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{53}{II}{33}\DHead{33}{\footnotesize OF SOME INDETERMINATE EQUATIONS OF THE FIFTH DEGREE.}\DSig{G. Lejeune Dirichlet’s Works.}{5}}%
\Folio{L0053}{Volume I\enspace / \enspace II}{contents-a}{\PrintNumber{L0053}{33}}%
we set $x\pm y=2p$, $x\mp y=2q$, and consequently
\[
x=p+q,
\qquad \pm y=p-q,
\]
\noindent then $p$ and $q$ are integers, relatively prime, and one is even and the other odd. Substituting the preceding values of $x$ and $\pm y$ into equation $(\alpha)$ transforms it into
\[
2p(p^4+10p^2q^2+5q^4)=2^m5^nAz^5.
\]

The left-hand side can equal the right-hand side, which is divisible by $5$, only if $p$ is divisible by $5$. Putting therefore $p=5r$, we get
\[
2\pdot 5^2r(q^4+2\pdot 5^2q^2r^2+5^3r^4)=2^m5^nAz^5.
\]

By hypothesis, $n$ is equal to unity or greater than $2$. If $n$ is equal to unity, then in the preceding equation $z$ must be supposed divisible by $5$. In that case one can put $5z$ in place of $z$, or, what is the same thing, give $5$ the exponent $6$, whence one sees that in all cases one may suppose $n>2$. If now one puts the preceding equation in the form
\[
r(q^4+2\pdot 5^2q^2r^2+5^3r^4)=2^{m-1}5^{n-2}Az^5,
\]
\noindent and recalls that the numbers $q$ and $p=5r$ are relatively prime, and moreover one even and the other odd, it is easy to see that the trinomial factor is odd, not divisible by $5$, and prime to $r$; therefore $r$ must be divisible by $5$, since $n>2$. Now choose two positive numbers $\mu$ and $\nu$ such that\DMark{*)}\PrintNote{L0053-1}{33}{\DMark{*)}\, If $m-1$ were divisible by $5$, one would choose for $\mu$ a value other than zero in order to avoid negative exponents in what follows.} $m+\mu-1$ and $n+\nu-2$ are divisible by $5$, and a number $B$ having no prime divisors other than those of $A$ and such that the product $AB$ is a fifth power. If we multiply the preceding equation by $2^\mu5^\nu B$, we get
\[
2^\mu5^\nu Br(q^4+2\pdot 5^2q^2r^2+5^3r^4)=2^{m+\mu-1}5^{n+\nu-2}ABz^5.
\]

The right-hand side of this equation being a fifth power, the left-hand side is also a fifth power. I now say that the two factors into which this left-hand side can be decomposed, the factor $2^\mu5^\nu Br$ and the trinomial factor, are relatively prime. Indeed, we have already seen that the trinomial factor is prime to $2^\mu5^\nu r$, and it follows%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{54}{II}{34}\DHead{34}{\footnotesize MEMOIR ON THE IMPOSSIBILITY}}%
\Folio{L0054}{Volume I\enspace / \enspace II}{contents-a}{\PrintNumber{L0054}{34}}%
on the other hand from \textsc{Euler}’s known theorems on the linear form of the prime divisors of the formula $x^n\pm y^n$ (\textit{Théorie des nombres}, no.~156) that the trinomial factor, in which $q$ and $r$ have no common divisor, is divisible only by prime numbers of the form $10k+1$; this form, by the hypotheses in the statement of the theorem, is not suitable for any divisor of $A$, and consequently not for any divisor of $B$, since $B$ has no prime divisors other than those of $A$. Hence the number $2^\mu5^\nu Br$ and the trinomial factor must both be fifth powers.

The trinomial factor can be written as
\[
(q^2+5^2r^2)^2-5(10r^2)^2,
\]
\noindent and the numbers $q^2+5^2r^2$, $10r^2$ are relatively prime, the first odd, the second even and divisible by $5$. Therefore, by Theorem I, to make the trinomial factor equal, with the proper generality, to a fifth power, it will suffice to put
\begin{align*}
q^2+5^2r^2&=t(t^4+2\pdot 5^2t^2s^2+5^3s^4),\\
10r^2&=5s(t^4+10t^2s^2+5s^4).
\end{align*}
\noindent The numbers $s$ and $t$ must be supposed relatively prime, the first even, the second odd and not divisible by $5$. It follows that $s$ must be divisible by $5$: indeed, since $t$ is not divisible by $5$, the right-hand side of the second equation can be divisible by $5^2$ only if $s$ is divisible by $5$; but the left-hand side, which has $r^2$ as a factor, is divisible by $5^2$; hence $s$ is divisible by $5$.

We have seen above that $2^\mu5^\nu Br$ had to be a fifth power. The number $2^{2\mu}5^{2\nu}B^2r^2$, the square of the preceding number, must therefore be a power of the same degree, indeed of the tenth degree. Now, multiplying both sides of the last equation by $2^{2\mu-1}5^{2\nu-1}B^2$, one obtains
\[
2^{2\mu}5^{2\nu}B^2r^2=2^{2\mu-1}5^{2\nu}B^2s(t^4+10t^2s^2+5s^4).
\]
\noindent Thus, writing for abbreviation $2\mu-1=g$, $2\nu=h$, $B^2=C$, everything reduces to showing that it is impossible to find two relatively prime numbers $s$ and $t$, the first moreover even and divisible by $5$, such that the product
\begin{equation*}
\tag*{($\beta$)}2^g5^hCs(t^4+10t^2s^2+5s^4)
\end{equation*}
\noindent is a fifth power.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{55}{II}{35}\DHead{35}{\footnotesize OF SOME INDETERMINATE EQUATIONS OF THE FIFTH DEGREE.}\DSig{}{5\textsuperscript{*}}}%
\Folio{L0055}{Volume I\enspace / \enspace II}{contents-a}{\PrintNumber{L0055}{35}}%
Taking account of the nature of the prime divisors of $C$, one verifies easily that the factor $2^g5^hCs$ and the trinomial factor are relatively prime. For the product $(\beta)$ to be a fifth power, each of these factors would have to be one. The trinomial factor can be written as
\[
(t^2+5s^2)^2-5(2s^2).
\]
\noindent Since the numbers $t^2+5s^2$ and $2s^2$ are evidently relatively prime, and the first is odd while the second is even and divisible by $5$, Theorem I is applicable here, and one may put
\begin{align*}
t^2+5s^2&=t'(t'^4+2\pdot 5^2t'^2s'^2+5^3s'^4),\\
2s^2&=5s'(t'^4+10t'^2s'^2+5s'^4).
\end{align*}
\noindent The numbers $s'$ and $t'$ must be supposed relatively prime, the first even, the second odd and not divisible by $5$. Since $t'$ is not divisible by $5$, it is evident from the second equation, whose left-hand side contains the factor $s^2$ and is consequently divisible by $5^2$, that $s'$ must be divisible by $5$. Thus the numbers $s'$ and $t'$ are relatively prime, just as the numbers $s$ and $t$ are, and the first, $s'$, is moreover even and divisible by $5$ like $s$.

It is still easy to see that $s'$ is smaller than $s$; for from the last equation one immediately concludes $5^2s'^5<2s^2$, and hence $s'<\sqrt[5]{\dfrac{2s^2}{25}}$.

We saw above that $2^g5^hCs$ had to be a fifth power. The number $2^{2g}5^{2h}C^2s^2$, the square of the preceding one, must therefore be a power of the same degree. Multiplying both sides of the last equation by $2^{2g-1}5^{2h}C^2$, one gets
\[
2^{2g}5^{2h}C^2s^2=2^{2g-1}5^{2h+1}C^2s'(t'^4+10t'^2s'^2+5s'^4),
\]
\noindent or, what is the same thing, putting $2g-1=g'$, $2h+1=h'$, $C^2=C'$ in the right-hand side,
\begin{equation*}
\tag*{($\beta'$)}2^{2g}5^{2h}C^2s^2=2^{g'}5^{h'}C's'(t'^4+10t'^2s'^2+5s'^4),
\end{equation*}
\noindent an equation whose two sides must be fifth powers.

We have therefore reached a product $(\beta')$ similar to the product $(\beta)$, but in which the number $s'$ is smaller than the number $s$ of the product $(\beta)$; and this product $(\beta')$ would be a fifth power if the product $(\beta)$ were%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{56}{II}{36}\DHead{36}{\footnotesize MEMOIR ON THE IMPOSSIBILITY}}%
\Folio{L0056}{Volume I\enspace / \enspace II}{contents-a}{\PrintNumber{L0056}{36}}%
one. Treating the product $(\beta')$ as we treated the product $(\beta)$, one would arrive at a third product $(\beta'')$, in which the number $s''$ would be smaller than $s'$, and one could continue this procedure as far as desired. It is also easy to see that, however far one prolongs the series $s,s',s'',\Ddots{3}$; $t,t',t'',\Ddots{3}$, one can never meet a term equal to zero; for it is evident that, if one of these terms were supposed zero, on going back one would conclude that $s=0$, an obvious case and, moreover, one excluded because the numbers $s$ and $t$ were supposed relatively prime.

If therefore the product $(\beta)$ could be a fifth power, the preceding analysis would give an indefinite sequence of positive integers in which each term is smaller than the preceding term, without any term being zero; this implies a contradiction. One must conclude from this that the product $(\beta)$ cannot be a power of the fifth degree.

\DRule

Theorem V thus established, we shall now give a way to deduce from it another, more general theorem. Consider the equation
\[
x^5\pm y^5=2^mAz^5,
\]
\noindent in which we suppose $x$ and $y$ relatively prime, $m>0$, and $A$ subject to the same restrictions as in the statement of Theorem V. Let $\alpha$, $\beta$, $\gamma$ be positive numbers less than $5$, such that $x\equiv\alpha$, $\pm y\equiv\beta$, $z\equiv\gamma\Dmod{5}$, and let $H$ be a positive number $<25$ such that $2^mA\equiv H\Dmod{25}$. Since $5$ is a prime number, one has
\[
x^5\equiv x,\quad y^5\equiv y,\quad z^5\equiv z\Dmod{5}.
\]
\noindent From this, taking account of the equation set down above, one concludes
\[
x\pm y\equiv 2^mAz\Dmod{5},
\]
\noindent and hence
\[
\alpha+\beta\equiv H\gamma\Dmod{5}.
\]

Since $\alpha$ is the remainder of $x$, one may put $x=\alpha+5k$, where $k$ is an integer. Raising both sides to the fifth power gives
\[
x^5=\alpha^5+5\alpha^4(5k)+\frac{5\pdot 4}{1\pdot 2}\alpha^3(5k)^2+\mathrm{etc.},
\]
\noindent and hence
\[
x^5\equiv\alpha^5\Dmod{25}.
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{57}{II}{37}\DHead{37}{\footnotesize OF SOME INDETERMINATE EQUATIONS OF THE FIFTH DEGREE.}}%
\Folio{L0057}{Volume I\enspace / \enspace II}{contents-a}{\PrintNumber{L0057}{37}}%
\noindent In the same way one finds $\pm y^5\equiv\beta^5$, $z^5\equiv\gamma^5\Dmod{25}$; and since also $2^mA\equiv H\Dmod{25}$, one obtains, taking account of the cited equation,
\[
\alpha^5+\beta^5\equiv H\gamma^5\Dmod{25}.
\]
\noindent If now, substituting successively in this congruence for $\alpha$, $\beta$ all combinations that can be formed with the positive numbers less than $5$, and for $\gamma$ the corresponding values, also less than $5$, given by
\[
\alpha+\beta\equiv H\gamma\Dmod{5},
\]
\noindent one finds that the congruence $\alpha^5+\beta^5\equiv H\gamma^5\Dmod{25}$ can hold only when $\gamma$ is zero, then one is certain that the equation
\[
x^5\pm y^5=2^mAz^5
\]
\noindent cannot hold unless $z$ is divisible by $5$. In that case one may put $5z$ in place of $z$, which changes our equation into
\[
x^5\pm y^5=2^m5^5Az^5,
\]
\noindent which evidently falls under Theorem II and is therefore impossible. Now this case occurs whenever the number $H$ is one of the following eight numbers, $3$, $4$, $9$, $12$, $13$, $16$, $21$, $22$, as one may verify by a very simple calculation. Thus we have this new theorem.

\begin{center}\textls{Theorem VI.}\end{center}

“Let the numbers $m$ and $A$ be subject to the same restrictions as in the statement of Theorem II. If the number $2^mA$, when divided by $25$, gives one of the eight remainders $3$, $4$, $9$, $12$, $13$, $16$, $21$, $22$, it will be impossible to find two relatively prime numbers $x$ and $y$ such that $x^5\pm y^5=2^mAz^5$.”

As a very simple example, consider the two equations
\[
x^5\pm y^5=4z^5,
\qquad
x^5\pm y^5=16z^5.
\]

Since in these equations one may suppose, without loss of generality, that $x$ and $y$ are relatively prime, it is easy to see that they fall under Theorem II. Indeed, if one takes $A=1$ and successively $m=2$, $m=4$, one obtains respectively
\[
2^mA=4,
\qquad 2^mA=16.
\]
\noindent It is therefore proved that the two preceding equations are impossible.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{58}{II}{38}\DHead{38}{\footnotesize MEMOIR ON THE IMPOSSIBILITY}}%
\Folio{L0058}{Volume I\enspace / \enspace II}{contents-a}{\PrintNumber{L0058}{38}}%
Consider again the equation
\[
x^5\pm y^5=z^5,
\]
\noindent which is one of those that \textsc{Fermat} asserted to be impossible. By considerations similar to those used to establish the preceding theorem, one can make sure that this equation cannot hold unless one of the unknowns $x$, $y$, $z$ is divisible by $5$. Let $z$ be the unknown divisible by $5$, for evidently one can arrange that any one of the unknowns stands alone on one side. On the other hand, if these unknowns are assumed relatively prime, one of them will be even and the two others odd. If $z$ were even, one could replace it by $2\pdot5\pdot z$, which would transform the preceding equation into
\[
x^5\pm y^5=2^55^5z^5,
\]
\noindent which is impossible, since it plainly falls under Theorem II. It would remain only to treat the case in which the unknown divisible by $5$ is odd; but the method set out in this memoir appears insufficient for this case, and I do not see how one could complete the proof of the particular case of \textsc{Fermat}'s theorem just mentioned.

\DRule
\par\Needspace{9\baselineskip}%
\begin{center}{\Large ADDITION TO THE PRECEDING MEMOIR.}\end{center}

Since the preceding memoir was presented to the Academy, M. \textsc{Legendre} has published a second supplement to his Theory of Numbers, in which he proves the impossibility of the equation
\[
x^5\pm y^5=z^5.
\]
\noindent The case of the unknown divisible at the same time by $2$ and by $5$ is treated in that work as in the preceding memoir, and the author then proves the impossibility of the other case by means of a new analysis. The object of this addition is to establish two new theorems on indeterminate equations of the fifth degree, which include as a particular case \textsc{Fermat}'s theorem for fifth powers. I arrive at them by starting from the results obtained above and by using an analysis that differs in several respects from that of M. \textsc{Legendre} and is entirely analogous to the method set out in the preceding memoir. We have seen that the success of the analysis%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{59}{II}{39}\DHead{39}{\footnotesize OF SOME INDETERMINATE EQUATIONS OF THE FIFTH DEGREE.}}%
\Folio{L0059}{Volume I\enspace / \enspace II}{contents-a}{\PrintNumber{L0059}{39}}%
used there is based on the fact that, in order to make the binomial $P^2-5Q^2$, in which $Q$ must be divisible by $5$, equal to an odd fifth power, it suffices to put
\[
P+Q\sqrt{5}=(\varphi+\psi\sqrt{5})^5,
\]
\noindent because this circumstance gives rise to the repeated appearance of the expression that we called the trinomial factor. In treating the new equations that form the object of this addition, one is likewise led to the binomial $P^2-5Q^2$, with $Q$ still divisible by $5$; but there is this difference: the numbers $P$ and $Q$, which previously were one even and the other odd, are here both odd, and the binomial $P^2-5Q^2$, which in the other case had to be an odd fifth power, must here be made equal to four times such a power. Now the formula that satisfies this latter condition in the most general manner can be made perfectly similar to the one that serves to satisfy the first condition, for I have observed that it can be presented as
\[
P+Q\sqrt{5}=\frac{(\varphi+\psi\sqrt{5})^5}{16},
\]
\noindent an expression distinguished from the result just recalled only in that the unknowns $\varphi$ and $\psi$, instead of being one even and the other odd, must both be odd. Once this remark has been made, and once in treating the new equations now to occupy us one has arrived at the binomial that must be made equal to four times a fifth power, one sees at a glance that the impossibility of these equations should be proved by using a procedure altogether analogous to the course followed in the proof of Theorem V. --- We shall now enter into the matter, beginning by establishing the proposition already stated.

The numbers $P$ and $Q$, the first of which is supposed not to be divisible by $5$, being both odd and having no common divisor, the number $P^2-5Q^2$ will be of the form $8k+4$, and one may put
\[
P^2-5Q^2=4L,
\]
\noindent where $L$ is odd and not divisible by $5$. Multiplying the respective sides of this equation and the following one
\[
3^2-5\pdot 1^2=4,
\]
\noindent one obtains
\[
(3P\pm5Q)^2-5(P\pm3Q)^2=16L.
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{60}{II}{40}\DHead{40}{\footnotesize MEMOIR ON THE IMPOSSIBILITY}}%
\Folio{L0060}{Volume I\enspace / \enspace II}{contents-a}{\PrintNumber{L0060}{40}}%
Since $P$ and $Q$ are both odd, it is evident that, by choosing the sign suitably, the expressions
\[
\frac{3P\pm5Q}{4},\qquad \frac{P\pm3Q}{4}
\]
\noindent will both be integers. Accordingly put
\[
\frac{3P\pm5Q}{4}=P',\qquad \frac{\pm(P\pm3Q)}{4}=Q',
\]
\noindent the sign outside the parentheses being chosen so as to give a positive value for $Q'$. The equation obtained above then becomes $P'^2-5Q'^2=L$, and one easily verifies that
\[
P+Q\sqrt{5}=(P'\pm Q'\sqrt{5})(3\pm\sqrt{5}),
\]
\noindent the signs being suitably chosen, and that the numbers $P'$ and $Q'$ are relatively prime and, moreover, one even and the other odd.

Suppose now that the number $L$ is to be a fifth power. This condition is satisfied in the most general way by putting
\[
P'+Q'\sqrt{5}=(M\pm N\sqrt{5})^5(9\pm4\sqrt{5})^p.
\]
\noindent Substituting this value into the last equation gives
\[
P+Q\sqrt{5}=(M\pm N\sqrt{5})^5(9\pm4\sqrt{5})^p(3\pm\sqrt{5}),
\]
\noindent in which the signs are independent, as in the two preceding equations. One can write $p=5k\pm r$, with $k$ a positive integer and $r$ having one of the three values $0$, $1$, $2$; the quantity $(9\pm4\sqrt{5})^p$ thus decomposes into two factors, $(9\pm4\sqrt{5})^{5k}$ and $(9\pm4\sqrt{5})^{\pm r}$, of which the first can be omitted because it is absorbed into $(M\pm N\sqrt{5})^5$. If we observe moreover that, by virtue of
\[
9\pm4\sqrt{5}=(9\mp4\sqrt{5})^{-1}
\]
\noindent one can in $(9\pm4\sqrt{5})^{\pm r}$ change simultaneously the signs of $r$ and of the radical, we may suppose $r$ positive, and the equation above becomes
\[
P+Q\sqrt{5}=(M\pm N\sqrt{5})^5(9\pm4\sqrt{5})^r(3\pm\sqrt{5}).
\]
\noindent Since $L$ must always be the fifth power of an odd number not%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{61}{II}{41}\DHead{41}{\footnotesize OF SOME INDETERMINATE EQUATIONS OF THE FIFTH DEGREE.}\DSig{G. Lejeune Dirichlet’s Works.}{6}}%
\Folio{L0061}{Volume I\enspace / \enspace II}{contents-a}{\PrintNumber{L0061}{41}}%
divisible by $5$, let us determine the necessary conditions for $Q$ to be divisible by $5$. Since the coefficient of $\sqrt{5}$ in the expansion of $(M\pm N\sqrt{5})^5$ is divisible by $5$, while the rational part is not, $M$ not being divisible by $5$, one concludes, as in the proof of Theorem IV, that for $Q$ to be divisible by $5$, the coefficient of $\sqrt{5}$ in the expansion of $(9\pm4\sqrt{5})^r(3\pm\sqrt{5})$ must be divisible by $5$.

Substituting successively for $r$ the three values $0$, $1$, $2$, one finds that this occurs only when $r=2$, the signs of the radicals in the two factors $(9\pm4\sqrt{5})^r$ and $(3\pm\sqrt{5})$ being at the same time opposite. If one notes that
\[
\frac{(3\pm\sqrt{5})^3}{2^3}=9\pm4\sqrt{5}\quad\text{and}\quad 3\mp\sqrt{5}=\frac{4}{3\pm\sqrt{5}},
\]
\noindent one finds that the preceding product is, in the case in question, equivalent to
\[
\frac{(3\pm\sqrt{5})^5}{2^4},
\]
\noindent and substitution of this value in the equation obtained above changes it into
\[
P+Q\sqrt{5}=\frac{(M\pm N\sqrt{5})^5(3\pm\sqrt{5})^5}{2^4}.
\]

Since $M$ and $N$ are one even and the other odd, the numbers $\varphi$ and $\psi$ determined by
\[
\varphi+\psi\sqrt{5}=(M\pm N\sqrt{5})(3\pm\sqrt{5})
\]
\noindent are both odd, and one has
\[
P+Q\sqrt{5}=\frac{(\varphi+\psi\sqrt{5})^5}{2^4}
\]
\noindent and consequently
\begin{align*}
P&=\varphi\,\frac{(\varphi^4+2\pdot5^2\varphi^2\psi^2+5^3\psi^4)}{2^4},\\
Q&=5\psi\,\frac{(\varphi^4+10\varphi^2\psi^2+5\psi^4)}{2^4}.
\end{align*}
\noindent For $P$ and $Q$ to be relatively prime, $\varphi$ and $\psi$ must have no%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{62}{II}{42}\DHead{42}{\footnotesize MEMOIR ON THE IMPOSSIBILITY}}%
\Folio{L0062}{Volume I\enspace / \enspace II}{contents-a}{\PrintNumber{L0062}{42}}%
common divisor and the first of these numbers must not be divisible by $5$; conversely, if $\varphi$ and $\psi$, the first supposed not divisible by $5$, have no common divisor and are both odd, then the numbers $P$ and $Q$ will be integers and relatively prime. Indeed, the quarter of the quantity $\varphi^4+10\varphi^2\psi^2+5\psi^4$ can be written as
\[
\left(\frac{\varphi^2+5\psi^2}{2}\right)^2-5(\psi^2)^2,
\]
\noindent and since this last expression is evidently four times an odd number, the value of $Q$ is integral and odd; the same is proved for $P$, and one easily verifies that $P$ and $Q$, both odd, have no common divisor. We have therefore this theorem.

\begin{center}\textls{Theorem VII.}\end{center}

“The numbers $P$ and $Q$ being relatively prime, both odd, and the latter divisible by $5$, I say that to make the binomial $P^2-5Q^2$ equal to four times a fifth power with the proper generality, it suffices to put
\[
P+Q\sqrt{5}=\frac{(\varphi+\psi\sqrt{5})^5}{2^4},
\]
\noindent where the indeterminate numbers $\varphi$ and $\psi$ are relatively prime, both odd, and the first moreover not divisible by $5$\DMark{*)}\PrintNote{L0062-1}{42}{\DMark{*)}\, This theorem, like Theorem IV, has its analogues for many other prime numbers.}.”

Here is now the first of the new theorems announced at the beginning of this addition.

\begin{center}\textls{Theorem VIII.}\end{center}

“Let the letter $n$ denote a positive number other than $0$ and $2$, and let the number $A$ be divisible neither by $2$ nor by $5$ nor by any prime number of the form $10k+1$. It will be impossible to find two relatively prime numbers $x$ and $y$ such that
\begin{equation*}
\tag*{($\gamma$)}x^5\pm y^5=5^nAz^5.\text{”}
\end{equation*}

The numbers $x$ and $y$ may both be odd, or one even%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{63}{II}{43}\DHead{43}{\footnotesize OF SOME INDETERMINATE EQUATIONS OF THE FIFTH DEGREE.}\DSig{}{6\textsuperscript{*}}}%
\Folio{L0063}{Volume I\enspace / \enspace II}{contents-a}{\PrintNumber{L0063}{43}}%
and the other odd. In the first case, $z$ will be divisible by $2$, and one may put $2z$ in place of $z$, which changes equation $(\gamma)$ into
\[
x^5\pm y^5=2^55^nAz^5,
\]
\noindent which is impossible since it evidently falls under Theorem V. It remains, then, to prove the impossibility of the second case, in which $x$ and $y$ are supposed one even and the other odd. If we put
\[
x\pm y=p,
\qquad
x\mp y=q,
\]
\noindent then
\[
2x=p+q,
\qquad
\pm2y=p-q,
\]
\noindent and $p$ and $q$ are relatively prime and moreover both odd. Substituting the preceding values of $2x$ and $\pm2y$ into equation $(\gamma)$, after multiplying both sides by $2^5$, gives
\[
p(p^4+10p^2q^2+5q^4)=2^45^nAz^5.
\]
\noindent Since $p$ must evidently be divisible by $5$, put $p=5r$, which gives
\[
5^2r(q^4+2\pdot 5^2q^2r^2+5^3r^4)=2^45^nAz^5.
\]
\noindent By hypothesis $n$ is equal to unity or greater than $2$. If $n$ is equal to unity, then in the preceding equation $z$ must be supposed divisible by $5$. Therefore in that case one may put $5z$ in place of $z$, or, what is the same thing, give $5$ the exponent $6$, whence one sees that in all cases one may suppose $n>2$.

Putting the preceding equation in the form
\[
r(q^4+2\pdot 5^2q^2r^2+5^3r^4)=2^45^{n-2}Az^5,
\]
\noindent and observing that $n>2$ and $q$ is prime to $p=5r$, one sees that $r$ must be supposed divisible by $5$.

Choose now a positive number $\nu$ such that $n+\nu-2$ is divisible by $5$, and a number $B$ that has no prime divisors except those of $A$ and such that the product $AB$ is a fifth power. Multiplying the last equation by $5^\nu B$, one gets
\[
5^\nu Br(q^4+2\pdot 5^2q^2r^2+5^3r^4)=2^45^{n+\nu-2}ABz^5.
\]

Since all divisors of the trinomial factor, in which $q$ and $r$ are relatively%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{64}{II}{44}\DHead{44}{\footnotesize MEMOIR ON THE IMPOSSIBILITY}}%
\Folio{L0064}{Volume I\enspace / \enspace II}{contents-a}{\PrintNumber{L0064}{44}}%
prime, are of the form $10k+1$, it is evident that it has no common divisor with $B$; it is no less evident that it is also prime to $5^\nu r$, and consequently to $5^\nu Br$.

Since the factor $5^\nu Br$ and the trinomial factor are relatively prime, and since the first of these factors is odd, it follows from the last equation, whose right-hand side is the product of $2^4$ and the fifth power of an odd number, that $5^\nu Br$ is a fifth power, and the trinomial factor is a fifth power multiplied by $2^4$.

Since a quarter of the trinomial factor must be four times a fifth power and can be written
\[
\left(\frac{q^2+5^2r^2}{2}\right)^2-5(5r^2)^2,
\]
\noindent where the numbers $\dfrac{q^2+5^2r^2}{2}$ and $5r^2$ are evidently relatively prime, both odd, and the latter moreover divisible by $5$, it will suffice, by the theorem established at the beginning of this addition, to make the quarter of the trinomial factor equal to four times a fifth power by putting
\begin{align*}
\frac{q^2+5^2r^2}{2}&=t\,\frac{(t^4+2\pdot5^2t^2s^2+5^3s^4)}{2^4},\\
5r^2&=5s\,\frac{(t^4+10t^2s^2+5s^4)}{2^4},
\end{align*}
\noindent the indeterminate numbers $t$ and $s$ being assumed relatively prime, both odd, and the first moreover not divisible by $5$. Since $t$ is not divisible by $5$ and $r$ is, as we saw above, it follows from the last of the preceding equations that $s$ must be divisible by $5$.

We saw above that $5^\nu Br$ had to be a fifth power. The number $5^{2\nu}B^2r^2$, its square, must therefore be a power of the same degree, and even of the tenth degree.

Multiplying both sides of the last equation by $2^45^{2\nu-1}B^2$, one obtains
\[
2^45^{2\nu}B^2r^2=5^{2\nu}B^2s(t^4+10t^2s^2+5s^4).
\]

If then, for abbreviation, we put $2\nu=h$, $B^2=C$, everything reduces to%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{65}{II}{45}\DHead{45}{\footnotesize OF SOME INDETERMINATE EQUATIONS OF THE FIFTH DEGREE.}}%
\Folio{L0065}{Volume I\enspace / \enspace II}{contents-a}{\PrintNumber{L0065}{45}}%
proving that it is impossible to find two relatively prime numbers $t$ and $s$, both odd, with the latter $s$ moreover divisible by $5$, such that the product
\begin{equation*}
\tag*{($\delta$)}5^hCs(t^4+10t^2s^2+5s^4)
\end{equation*}
\noindent is a fifth power multiplied by $2^4$.

It is easy to see that expression $(\delta)$ cannot be the product of $2^4$ and a fifth power unless $5^hCs$ is a fifth power and the trinomial factor is a fifth power multiplied by $2^4$.

Since a quarter of the trinomial factor must be four times a fifth power, and since this quarter can be put in the form
\[
\left(\frac{t^2+5s^2}{2}\right)^2-5(s^2)^2,
\]
\noindent where the numbers $\dfrac{t^2+5s^2}{2}$ and $s^2$ are evidently relatively prime, both odd, and the latter moreover divisible by $5$, it will suffice, in order to make the trinomial factor divided by $4$ equal to four times a fifth power, to set down the following equations
\begin{align*}
\frac{t^2+5s^2}{2}&=t'\,\frac{(t'^4+2\pdot5^2t'^2s'^2+5^3s'^4)}{2^4},\\
s^2&=5s'\,\frac{(t'^4+10t'^2s'^2+5s'^4)}{2^4},
\end{align*}
\noindent the numbers $t'$ and $s'$ being supposed relatively prime, both odd, and the first $t'$ moreover not divisible by $5$. Since $s$ is divisible by $5$ and $t'$ is not, it follows from the last equation that $s'$ is also divisible by $5$. One also concludes from the last equation that $\frac{25}{16}s'^5<s^2$, and hence that $s'$ is much smaller than $s$.

The number $5^hCs$ having to be a fifth power, $5^{2h}C^2s^2$, the square of the preceding number, must be a power of the same degree and even of the tenth degree. Multiplying both sides of the last equation by $2^45^{2h}C^2$, one obtains
\[
2^45^{2h}C^2s^2=5^{2h+1}C^2s'(t'^4+10t'^2s'^2+5s'^4)
\]
\noindent or, what is the same thing, putting $2h+1=h'$, $C^2=C'$ on the right-hand%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{66}{II}{46}\DHead{46}{\footnotesize ON THE IMPOSSIBILITY OF SOME INDETERM. EQUAT. OF THE FIFTH DEGREE.}}%
\Folio{L0066}{Volume I\enspace / \enspace II}{contents-a}{\PrintNumber{L0066}{46}}%
side:
\begin{equation*}
\tag*{($\delta'$)}2^45^{2h}C^2s^2=5^{h'}C's'(t'^4+10t'^2s'^2+5s'^4),
\end{equation*}
\noindent an equation whose two sides must be fifth powers multiplied by $2^4$.

The product $(\delta')$ is perfectly similar to the product $(\delta)$, and the number $s'$ is much smaller than $s$; hence, as in the proof of Theorem V of the preceding memoir, one concludes that the product $(\delta)$ cannot be equal to a fifth power multiplied by $2^4$, and consequently that equation $(\gamma)$ cannot hold.

\DRule

\textsc{Fermat}’s theorem, in the case of fifth powers, is included as a particular case in the theorem just established. Indeed, since the equation $x^5\pm y^5=z^5$ cannot hold unless one of the unknowns, $z$ for instance, is divisible by $5$, we may put $5z$ in place of $z$; this gives $x^5\pm y^5=5^5z^5$, an impossible equation because it falls under the last theorem.

An argument just like the one by which we established Theorem VI from Theorem V can serve to deduce from the theorem just proved a new theorem, which can be stated as follows.

\begin{center}\textls{Theorem IX.}\end{center}

“Let the number $A$ be subject to the same restrictions as in the statement of Theorem VIII, and let this number give one of the eight remainders $3$, $4$, $9$, $12$, $13$, $16$, $21$, $22$ when divided by $25$. It will be impossible to find two relatively prime numbers $x$ and $y$ such that $x^5\pm y^5=Az^5$.”

\DRule%
\par\endgroup%
\Needspace{.58\textheight}\bigskip%
\DMarkPage{L0067}{III. Linear forms and prime divisors}%
\begingroup%
\PrintInfo{\DPage{67}{III}{47}\DHead{}{}}%
\PrintInfo{\DPage{68}{III}{48}\DHead{}{}}%
\Folio{L0067}{Volume I\enspace / \enspace III}{contents-a}{\PrintNumber{L0067}{47}--\PrintNumber{L0068}{48}}%
\begin{center}
ON\\[.6em]
{\Large\textls{LINEAR FORMS},}\\[.6em]
IN WHICH ARE CONTAINED THE PRIME DIVISORS OF CERTAIN\\
FORMULAE OF HIGHER DEGREES\\[.8em]
{\large\textls{A DISSERTATION},}\\[.65em]
WRITTEN TO OBTAIN\\
THE PERMISSION TO TEACH\\
FROM THE MOST DISTINGUISHED FACULTY OF PHILOSOPHY\\
AT THE ROYAL UNIVERSITY OF LETTERS IN BRESLAU,\\[.65em]
BY\\[.8em]
{\large GUSTAVUS LEJEUNE DIRICHLET,}\\
{\footnotesize DOCTOR OF PHILOSOPHY.}
\end{center}

\DBand{Breslau, printed by Kupfer.}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{69}{III}{49}\DHead{}{}\DSig{G. Lejeune Dirichlet's Works.}{7}}%
\Folio{L0069}{Volume I\enspace / \enspace III}{contents-a}{\PrintNumber{L0069}{49}}%
\begin{center}ON LINEAR FORMS, IN WHICH ARE CONTAINED THE PRIME\\DIVISORS OF CERTAIN FORMULAE OF HIGHER DEGREES.\end{center}

\DRule[.12\linewidth]

It is known from the doctrine of quadratic residues, or the theory of the divisors of formulae of the second degree, that the prime divisors of such formulae are contained in certain linear forms, and that there are linear forms distinct from these in which the non-divisors are comprised; hence, in order to settle the question whether a given prime divides a given formula or not, it is enough to examine whether the prime is contained in one or the other of the two preceding classes of forms. The matter is quite otherwise for formulae of higher degree: their divisors cannot be distinguished from their non-divisors in this way, and criteria must be used that are quite different from those proposed in the doctrine of quadratic residues. To illustrate by an example the manner in which the divisors of formulae of higher degree are distinguished from the non-divisors, let us consider the formula of the fourth degree $x^4-3$. From the simplest principles of higher arithmetic it follows that, for this formula, only primes of the form $12n+1$ require a criterion of a higher kind; for the remaining primes the question can be decided by means of the familiar theory of quadratic residues. If a prime of this form is proposed and it is asked whether it is a divisor of $x^4-3$ or not, the following criterion is to be used. Reduce the prime to the form $t^2+3u^2$, which, as is known, can always be done in exactly one way. Then the number $t$, which is evidently divisible neither by $2$ nor by $3$, will be of the form $12n\pm1$, or of the form $12n\pm5$. If the former case occurs, the prime will be a divisor of $x^4-3$; if the latter, it will not be. There is another criterion suitable for deciding the same question; but in order that it have a more elegant form, it is to be referred not to $x^4-3$, but to $x^4+3$. The latter is so closely connected with the former that, if we know whether a certain number is or is not a divisor of the latter, we can at once conclude whether the same number divides the former. To use this second criterion, the proposed prime number is to be resolved into two squares. Of the squares supplied by this decomposition, one will plainly be even and the other%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{70}{III}{50}\DHead{50}{\footnotesize ON LINEAR FORMS, IN WHICH ARE CONTAINED THE PRIME DIVISORS}}%
\Folio{L0070}{Volume I\enspace / \enspace III}{contents-a}{\PrintNumber{L0070}{50}}%
odd, and it is no less easy to see that one of these two squares, and only one, will be divisible by $3$. With these preliminaries, the criterion may be stated as follows:

“If the even square is divisible by $3$, the prime will divide the formula $x^4+3$. If the odd square is divisible by $3$, the prime will not divide it.”

The proofs of the theorems just stated will be found in several memoirs in which I shall attempt to construct the general theory of the divisors of the formula $\alpha x^4+\beta x^2+\gamma$, the first of which has lately appeared in the celebrated mathematical journal of \textsc{Crelle} (Recherches sur les diviseurs premiers d'une classe de formules du quatrième degré. Premier Mémoire). The preceding theorems have been brought forward here only so that an example may show how much formulae of higher degree differ from quadratic formulae when the nature of their prime divisors is investigated. Although this difference appears to hold in general, there are nevertheless particular formulae of almost any degree which, with respect to their divisors, behave in a way similar to formulae of the second degree, so that from the linear form in which a prime is contained one can know whether it divides a formula of this kind. To this class belong the formulae comprised in the expression $x^n\pm1$, on which the illustrious \textsc{Euler} carried out investigations no less remarkable for the exceptional simplicity of this great man’s reasoning than for the great generality of the theorems established by it. In pursuing these investigations of the illustrious \textsc{Euler} I came upon a certain new species of formulae which, as far as divisors are concerned, has similar properties, as I shall explain below.

Since part of the following investigation is based on some of the Eulerian theorems just mentioned, we have thought it useful to place before the reader the theorems that will be needed. We omit the proofs for brevity, referring the reader to the dissertations of the illustrious \textsc{Euler} or to the excellent work of the illustrious \textsc{Legendre}, which expounds both these and the other arithmetical discoveries of \textsc{Euler} with the greatest clarity.

\textls{Theorem} I. If $p$ is an odd prime, all the prime divisors of the formula $\frac{x^p-1}{x-1}$ are contained in the linear form $2mp+1$, and conversely every prime contained in this form is a divisor of the formula.

\textls{Theorem} II. If $\alpha$ is a power of the number $2$, the divisors of the formula $x^\alpha+1$ are contained in the form $2m\alpha+1$, and conversely every prime of this form divides the formula.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{71}{III}{51}\DHead{51}{\footnotesize OF CERTAIN FORMULAE OF HIGHER DEGREES.}\DSig{}{7\textsuperscript{*}}}%
\Folio{L0071}{Volume I\enspace / \enspace III}{contents-a}{\PrintNumber{L0071}{51}}%
The formulae whose divisors we shall investigate below arise from the expansion of the power $(x+\sqrt b)^n$, where $n$ and $b$ are given integers, the latter not a square, while $x$ denotes an indeterminate integer. Suppose that, when the expansion is completed, it gives $U+V\sqrt b$, where both $U$ and $V$ are assumed free of the irrational quantity $\sqrt b$; thus we have
\begin{equation*}
\begin{gathered}
(x+\sqrt b)^n=U+V\sqrt b,\qquad (x-\sqrt b)^n=U-V\sqrt b, \\
V=nx^{n-1}+\frac{n(n-1)(n-2)}{1\pdot2\pdot3}x^{n-3}b+
\frac{n(n-1)(n-2)(n-3)(n-4)}{1\pdot2\pdot3\pdot4\pdot5}x^{n-5}b^2+\Dcdots{3}
\end{gathered}
\tag*{(1)}
\end{equation*}

Our object is to determine the prime numbers by which $V$ becomes divisible when all integral values, positive as well as negative, are successively assigned to $x$. Only values not prime to $b$ are excepted, since they disturb the neatness of the theorems. It is also very easy to see that the case in which $x$ is assumed to have a common divisor with $b$ can be reduced to the case in which $x$ and $b$ are relatively prime.

To begin the investigation, let us show that $U$ and $V$ can have no common divisor, except $2$, whenever $x$ takes a value prime to $b$. To prove this, we start from the contrary supposition. Let $\delta$ be a prime dividing both $U$ and $V$. If the first of equations (1) is multiplied by the second, we get
\[
(x^2-b)^n=U^2-bV^2,
\]
from which it follows that $\delta$ divides $x^2-b$. Using the notation introduced by the illustrious \textsc{Gauss}, we write this as
\[
x^2\equiv b\Dmod{\delta},
\]
and from this congruence the following are obtained:
\[
x^4\equiv b^2,\quad x^6\equiv b^3,\quad x^8\equiv b^4,\ \Ddots{3}\Dmod{\delta}.
\]
If now in expression (1) for $V$ we substitute, in place of $b,b^2,b^3,\Ddots{3}$, the values respectively congruent to them modulo $\delta$, namely $x^2,x^4,x^6,\Ddots{3}$, we obtain
\[
V\equiv x^{n-1}\left(
n+\frac{n(n-1)(n-2)}{1\pdot2\pdot3}
+\frac{n(n-1)(n-2)(n-3)(n-4)}{1\pdot2\pdot3\pdot4\pdot5}+\Dcdots{3}
\right)\Dmod{\delta},
\]
Since the expression in parentheses is plainly $\frac12((1+1)^n-(1-1)^n)$, that is, $2^{n-1}$, we may also write
\[
V\equiv 2^{\,n-1}x^{\,n-1}\Dmod{\delta}.
\]
It follows from this congruence that the odd prime $\delta$, which we supposed to divide $V$, also divides $x$. But we saw above that%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{72}{III}{52}\DHead{52}{\footnotesize ON LINEAR FORMS, IN WHICH ARE CONTAINED THE PRIME DIVISORS}}%
\Folio{L0072}{Volume I\enspace / \enspace III}{contents-a}{\PrintNumber{L0072}{52}}%
$x^2-b$ is divisible by $\delta$; hence $\delta$ would divide both $x$ and $b$, contrary to the supposition that $x$ and $b$ are relatively prime. Therefore the supposition that $U$ and $V$ have an odd common divisor cannot hold.

With these preliminaries, let us inquire into the nature of the prime divisors of the formula $V$. Although the method to be used here can be applied for any value of $n$, in order that this dissertation not become too long I shall examine only two cases: first, when $n$ is an odd prime, and second, when $n$ is a power of $2$.

Let $n$ first be an odd prime, denoted by $p$, and let $k$ be an odd prime different from $p$ which divides the formula $V$. Two cases are now to be distinguished, according as $b$ is a quadratic residue or a quadratic non-residue modulo $k$.

In the former case there is a number $\mu$ satisfying $\mu^2\equiv b\Dmod{k}$. The prime $k$, which we have assumed to divide $V$, will divide the same formula if we substitute for $b$ the value $\mu^2$, congruent to it modulo $k$.

Comparing the first and second of equations (1), the formula $V$ can be written as follows:
\[
\frac{(x+\sqrt b)^p-(x-\sqrt b)^p}{2\sqrt b},
\]
After the substitution just described this becomes:
\[
\frac{(x+\mu)^p-(x-\mu)^p}{2\mu},
\]
I say that in this expression neither $x+\mu$ nor $x-\mu$ is divisible by $k$. For if one were, and the other were not, then $(x+\mu)^p-(x-\mu)^p$ would not be divisible by $k$. That both cannot be divisible by $k$ is shown as follows: then $k$ would divide each of
\[
\tfrac12\big((x+\mu)+(x-\mu)\big)
\quad\text{and}\quad
\tfrac12\big((x+\mu)-(x-\mu)\big),
\]
that is, both $x$ and $\mu$; and since $\mu^2\equiv b\Dmod{k}$, $k$ would also divide $b$. The numbers $x$ and $b$ would therefore have the common divisor $k$, against our assumption.

Since neither $x+\mu$ nor $x-\mu$ is divisible by $k$, the congruence
\[
(x-\mu)y\equiv x+\mu\Dmod{k}
\]
can be satisfied by some number $y$.

If now, in the value of $2\mu V$, we substitute for $x+\mu$ the congruent number $y(x-\mu)$, we have the following expression divisible by $k$:%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{73}{III}{53}\DHead{53}{\footnotesize OF CERTAIN FORMULAE OF HIGHER DEGREES.}}%
\Folio{L0073}{Volume I\enspace / \enspace III}{contents-a}{\PrintNumber{L0073}{53}}%
\[
(x-\mu)^p(y^p-1),
\]
Since $x-\mu$, as was seen above, is not divisible by $k$, it follows that $y^p-1$ is a multiple of $k$. I next say that $y-1$ is not divisible by $k$: for if $k$ divided $y-1$, we would have $y\equiv1\Dmod{k}$, and the congruence $(x-\mu)y\equiv x+\mu\Dmod{k}$ would become $2\mu\equiv0\Dmod{k}$; that is, $\mu$, and hence $b$, would be divisible by $k$. But inspection of the formula $V$ shows that $k$ cannot divide $b$, unless either $k$ is equal to $p$ or $k$ divides $x$, both of which cases were excluded above. It follows, by Theorem I, that the prime $k$ is of the form $2mp+1$.

We have therefore the theorem: “No prime for which $b$ is a residue can divide the formula $V$, unless it is contained in the form $2mp+1$.” This proposition is also conversely true, and it can be proved that every prime of the form $2mp+1$ is a divisor of $V$. Since the proof of this proposition offers no difficulty, I omit it for brevity.

We now pass to the primes for which $b$ is a non-residue, and whose relation to the formula $V$, in so far as they are divisors or non-divisors of the formula, is determined by the following theorems:

“If a prime for which $b$ is a non-residue is also of the form $2mp-1$, it will be a divisor of $V$.”

“No prime $k$ for which $b$ is a non-residue can divide $V$ unless it is contained in the form $2mp-1$.”

The former of these theorems was proposed and proved long ago by the illustrious \textsc{Lagrange} in a memoir preserved in the academic collection (\emph{Nouveaux Mémoires de Berlin}, année 1775). In that memoir he used it to establish several particular propositions belonging to the doctrine of quadratic residues. The theorem and the demonstration by which that great man supported it are also found in the excellent work \emph{Disquisitiones arithmeticae}; and since that work is in the hands of everyone who works in Diophantine analysis, I have not thought it necessary to add the proof here. ---

The latter theorem, which is the converse of the former, has, so far as I know, not yet been stated by anyone. Its less obvious proof is carried through by reasonings very similar to those which I have already used elsewhere, in the \emph{Mémoire sur l'impossibilité de quelques équations du cinquième degré}, in an entirely different argument.

Consider the formula $(x+\sqrt b)^{k+1}$, and suppose that its expansion gives $M+N\sqrt b$, where $M$ and $N$ are free of the irrational quantity $\sqrt b$. For brevity we omit the value of%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{74}{III}{54}\DHead{54}{\footnotesize ON LINEAR FORMS, IN WHICH ARE CONTAINED THE PRIME DIVISORS}}%
\Folio{L0074}{Volume I\enspace / \enspace III}{contents-a}{\PrintNumber{L0074}{54}}%
$N$ obtained by substituting $k+1$ for $n$ in expression (1) for $V$. It is clear that the coefficients of all terms of $N$ are divisible by $k$, except the coefficients of the first and last terms.

Since these terms are $(k+1)x^k$ and $(k+1)xb^{\frac{k-1}{2}}$, we get
\[
N\equiv (k+1)\big(x^k+xb^{\frac{k-1}{2}}\big)\Dmod{k}.
\]
The number $b$, which we have supposed to be a non-residue modulo $k$, satisfies $b^{\frac{k-1}{2}}\equiv -1\Dmod{k}$, and since we also have $x^k\equiv x\Dmod{k}$, it follows that
\[
x^k+xb^{\frac{k-1}{2}}\equiv0\Dmod{k}.
\]
Thus $N$ will be divisible by $k$ whatever value is assigned to $x$.

Now suppose that, for a determined value of $x$, the formula $V$ becomes divisible by a prime $k$ for which $b$ is a non-residue; we shall try to prove that such a prime is of the form $2mp-1$.

Since $V$ is divisible by $k$, the formula $U$ will not be divisible by $k$, because we have seen that it is prime to $V$, provided $x$ is assigned a value prime to $b$, as we always assume. It remains to prove that the prime $k$ is of the form $2mp-1$, or that $k+1$ is divisible by $p$.

If $k+1$ were not divisible by $p$, there would exist positive integers $g$ and $h$ such that $g(k+1)-hp=1$.

Return now to the formula $M+N\sqrt b$, in which we saw $N$ to be divisible by $k$, and raise it to the $g$-th power. If this power is denoted by $M'+N'\sqrt b$, it is easy to see that $N'$ is divisible by $N$, and therefore by $k$; but $M'$ is not divisible by $k$, since $M'+N'\sqrt b$ is a power of $x+\sqrt b$, with exponent $g(k+1)$, and consequently $M'$ and $N'$ cannot have a common divisor. In the same way, if $(U+V\sqrt b)^h=U'+V'\sqrt b$, then $V'$ will be divisible by $k$, but $U'$ will not. Comparing the equations
\[
(x+\sqrt b)^{g(k+1)}=M'+N'\sqrt b,\quad
(x+\sqrt b)^{hp}=U'+V'\sqrt b,\quad
g(k+1)-hp=1
\]
gives
\[
(x+\sqrt b)(U'+V'\sqrt b)=M'+N'\sqrt b.
\]
Multiplying out and equating separately the rational parts and the coefficients of $\sqrt b$, we obtain
\[
M'=U'x+bV',\qquad N'=V'x+U'.
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{75}{III}{55}\DHead{55}{\footnotesize OF CERTAIN FORMULAE OF HIGHER DEGREES.}}%
\Folio{L0075}{Volume I\enspace / \enspace III}{contents-a}{\PrintNumber{L0075}{55}}%
\noindent The latter of these equations is plainly impossible, since $N'$ and $V'$ are multiples of $k$, while $U'$ is not divisible by $k$. Hence the supposition from which we started cannot hold, and $k+1$ must indeed be divisible by $p$; equivalently, $k$ is of the form $2mp-1$, q.~e.~d.

If what has been proved so far is joined with the familiar doctrine of quadratic residues, one can assign the linear forms in which the prime divisors of the formula $V$ are included.

For illustration, let $p=5$ and $b=-1$. In this case $V$ is $5x^4-10x^2+1$.

From what we have proved above, primes for which $-1$ is a residue cannot be divisors of $V$ unless they are of the form $10m+1$; and by the theory of quadratic residues, primes for which $-1$ is a residue are contained in the form $4n+1$. The numbers included in both forms $10m+1$ and $4n+1$ are of the form $20h+1$. Thus every prime for which $-1$ is a residue and which at the same time divides $V$ is contained in that form.

As for the prime divisors of $V$ for which $-1$ is a non-residue, one similarly finds that all such primes are comprised in the form $20h-1$.

Therefore the double formula $20h\pm1$ supplies all primes dividing the expression $5x^4-10x^2+1$, and conversely every prime contained in either of the forms $20h+1$, $20h-1$ is a divisor of $V$.

As a second example take $p=7,b=2$. Then:
\[
V=7x^6+70x^4+84x^2+8.
\]

Primes for which $2$ is a residue are contained in the forms $8m+1,8m+7$; but such primes cannot divide $V$ unless they are of the form $14n+1$. Comparing these forms with the preceding ones gives the forms $56h+1,56h+15$, in which are included the prime divisors of $V$ for which $2$ is a residue.

Prime divisors of $V$ for which $2$ is a non-residue are found to be comprised in the forms $56h+13,56h+27$.

The formulae $56h+1,13,15,27$ therefore supply all primes dividing the quadrinomial $7x^6+70x^4+84x^2+8$, and conversely every prime contained in one of these forms is a divisor of the quadrinomial.

\DRule%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{76}{III}{56}\DHead{56}{\footnotesize ON LINEAR FORMS, IN WHICH ARE CONTAINED THE PRIME DIVISORS}}%
\Folio{L0076}{Volume I\enspace / \enspace III}{contents-a}{\PrintNumber{L0076}{56}}%
There are special cases which deserve particular attention because of the elegance of the theorems. I shall now treat more fully those cases that occur whenever $b$ is equal to $p$, taken positively or negatively.

First let $b=p$, and suppose that the prime $p$ is of the form $4n+1$. It is known that the primes for which $b=p$ is a residue are contained in $\frac12(p-1)$ linear forms of the following kind:
\begin{equation*}
mp+1,\quad mp+\alpha,\quad mp+\alpha',\quad mp+\alpha'',\ \Ddots{3},
\tag*{(2)}
\end{equation*}
where the numbers $1,\alpha,\alpha',\alpha'',\ \Ddots{3}$, which may be assumed positive and less than $p$, are all distinct and arise from the remainders of the squares $1,\ 2^2,\ 3^2,\Ddots{3}\ \left(\frac12(p-1)\right)^2$ on division by the prime $p$. Among these numbers, $p-1$ is known to occur whenever $p$ is of the form $4n+1$. The primes for which $b$ is a non-residue are contained in $\frac12(p-1)$ other linear forms:
\begin{equation*}
mp+\beta,\quad mp+\beta',\quad mp+\beta'',\ \Ddots{3},
\tag*{(3)}
\end{equation*}
where $\beta,\beta',\beta'',\ \Ddots{3}$, assumed less than $p$, are distinct from each other and from $1,\alpha,\alpha',\alpha'',\ \Ddots{3}$, so that $p-1$ cannot occur among $\beta,\beta',\beta'',\ \Ddots{3}$.

We proved above that a prime for which $b$ is a residue, and hence is contained in one of the forms (2), cannot be a divisor of $V$ unless it is of the form $mp+1$, which is the same as the first of the forms (2) and cannot agree with any of the others. It follows that primes for which $b=p$ is a residue and which also divide $V$ are comprised in the form $mp+1$, and conversely, etc.

As for the primes for which $b=p$ is a non-residue, and which are therefore contained in one of the forms (3), what was established above shows that such primes cannot be divisors of $V$ unless at the same time they are included in the form $mp-1$, or equivalently in $mp+p-1$. But this form cannot agree with any of the forms (3), since none of $\beta,\beta',\beta'',\ldots$ is equal to $p-1$.

It is therefore proved that no prime for which $b=p$ is a non-residue is a divisor of $V$, and that all primes dividing $V$ are comprised in the form $mp+1$.

If the case $b=-p$ is examined in the same way, with $p$ denoting a prime of the form $4m+1$, one finds that no prime can be a divisor of $V$ unless it is contained in one of the forms $4mp\pm1$; and conversely every prime included in one of these forms really divides $V$.

The third case occurs when $b=p$ and $p$ is of the form $4m+3$. In this%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{77}{III}{57}\DHead{57}{\footnotesize OF CERTAIN FORMULAE OF HIGHER DEGREES.}\DSig{G. Lejeune Dirichlet's Works.}{8}}%
\Folio{L0077}{Volume I\enspace / \enspace III}{contents-a}{\PrintNumber{L0077}{57}}%
case the primes dividing $V$ are found to be comprised in the forms $4mp+1, 4mp+2p-1$.

It remains to examine the fourth case. Here $p$ is of the form $4m+3$, and $b$ is equal to $p$ taken negatively. If the considerations used in the preceding cases are applied to the present case, we arrive at this theorem:

“No prime can divide the formula $V$, in which $b=-p$ and $p$ denotes a prime of the form $4m+3$, unless it is contained in one of the forms $mp+1,mp-1$; and conversely all primes comprised in these forms are divisors of $V$.”

Whenever the fourth case occurs, the formula $V$ is found to be the product of two rational factors. We must now inquire more deeply into their nature, in order to decide of which factor a prime dividing the formula is a divisor.

It is known from the theory of the division of the circle, due to the illustrious \textsc{Gauss}, that the expression $4\,\frac{t^p-u^p}{t-u}$, whenever $p$ is a prime of the form $4n+3$, can be reduced to the form $R^2+pS^2$, where $R$ and $S$ are rational integral functions of $x$. The formula $4\frac{t^p-u^p}{t-u}$ is plainly a symmetric function of $t$ and $u$; and from the proof by which that great man established the theorem just mentioned, it follows easily that $R$ is a function which takes the opposite value when $t$ and $u$ are interchanged. Since $S$ is a symmetric function of degree $\frac{p-1}{2}$, it will be a sum of several terms of the form
\[
\alpha t^m u^{k-m}+\alpha t^{k-m}u^m,
\]
where $k=\frac{p-1}{2}$ and one may suppose $m<\frac{k}{2}$. Such a term can also be written as
\[
\alpha t^m u^m\big(t^{k-2m}+u^{k-2m}\big).
\]

If in this expression we substitute for $t$ and $u$ respectively $x+\sqrt{-p}$ and $x-\sqrt{-p}$, then $t^m u^m$ takes the value $(x^2+p)^m$, which is an even function of $x$ (by this term, for brevity, I mean a function in which all exponents are even). The other factor, $t^{k-2m}+u^{k-2m}$, since the exponent $k-2m$ is odd, will by the same substitution be transformed into an integral odd function of $x$, that is, into a function in which all exponents are odd. Thus the value of that term after substitution will be an odd function of $x$.

Since what has just been said holds for every term from which $S$ is built, it follows that $S$, after the same substitution, will be changed into an odd%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{78}{III}{58}\DHead{58}{\footnotesize ON LINEAR FORMS, IN WHICH ARE CONTAINED THE PRIME DIVISORS}}%
\Folio{L0078}{Volume I\enspace / \enspace III}{contents-a}{\PrintNumber{L0078}{58}}%
function of $x$. This function, all of whose coefficients are easily seen to be even, will be denoted by $2S'$.

In a similar way one finds that the formula $R$, if $x+\sqrt{-p}$ and $x-\sqrt{-p}$ are substituted respectively for $t$ and $u$, will take a value consisting of two factors, of which the first is $\sqrt{-p}$ and the second is a rational even function of $x$. If the latter is denoted by $2R'$, then $2R'\sqrt{-p}$ is the value that $R$ obtains under the substitution.

If now in the formula $R^2+pS^2$ we substitute $2R'\sqrt{-p}$ and $2S'$ for $R$ and $S$, respectively, the same value is obtained as that which $4\frac{t^p-u^p}{t-u}$ takes when $x+\sqrt{-p}$ and $x-\sqrt{-p}$ are substituted for $t$ and $u$. Thus we have
\[
2\,\frac{(x+\sqrt{-p})^p-(x-\sqrt{-p})^p}{\sqrt{-p}}
=4pS'^2-4pR'^2,
\]
And since also
\[
V=\frac{(x+\sqrt{-p})^p-(x-\sqrt{-p})^p}{2\sqrt{-p}},
\]
we conclude that
\[
V=p(S'+R')(S'-R').
\]
It is therefore proved that $\frac{V}{p}$ can be decomposed into two rational factors whenever $b=-p$ and the prime $p$ is of the form $4n+3$.

Since $R'$ is an even function and $S'$ an odd function of $x$, it is clear that when the sign of $x$ is changed the former factor $S'+R'$ changes into $R'-S'$, that is, into the negative of the latter factor; and conversely the latter factor $S'-R'$, after the same change, becomes $-S'-R'$, that is, the negative of the former factor.

Having established this, let $k$ be a prime divisor of the formula $V$, and let $\alpha$ be a value to be assigned to $x$ so that $V$ becomes divisible by $k$. I now say that $R'+S'$ will be divisible by $k$ if $x$ is given a suitable value. For since $k$ divides the formula $V=p(R'+S')(R'-S')$, with $x=\alpha$, either $R'+S'$ or $R'-S'$ will be divisible by $k$.

If the former case occurs, $\alpha$ is the required value; if the latter occurs, it follows from the preceding observations that $R'+S'$ will be divisible by $k$ when $x$ is made equal to $-\alpha$. Thus in this case the suitable value is $-\alpha$.

In the same way it is shown that a value of $x$ can be chosen so that $R'-S'$ is divisible by $k$.

Hence every prime dividing $V$ is a divisor of each of the factors $R'+S'$, $R'-S'$, where it hardly needs to be noted that these factors are not divisible by $k$ for the same value%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{79}{III}{59}\DHead{59}{\footnotesize OF CERTAIN FORMULAE OF HIGHER DEGREES.}\DSig{}{8\textsuperscript{*}}}%
\Folio{L0079}{Volume I\enspace / \enspace III}{contents-a}{\PrintNumber{L0079}{59}}%
of $x$, but for opposite values, that is, for values differing only in sign.

To illustrate the preceding discussion by a few examples, first put $p=7$.

In this case the factors of $V$ are found to be:
\[
x^3-7x^2+7x+7,\qquad x^3+7x^2+7x-7,
\]
which plainly have the same divisors. All prime divisors of these formulae are contained in the form $7n\pm1$, and conversely every prime comprised in this form is a divisor of the formulae.

Secondly, let $p=11$. The factors of the fifth degree whose product is $V$ in this case are:
\[
\begin{gathered}
x^5+11x^4-2\pdot 11\pdot{}x^3-2\pdot 11^2\pdot{}x^2-3\pdot 11^2\pdot{}x-11^2, \\
x^5-11x^4-2\pdot 11\pdot{}x^3+2\pdot 11^2\pdot{}x^2-3\pdot 11^2\pdot{}x+11^2,
\end{gathered}
\]
Neither of these formulae is divisible by a prime unless that prime is contained in the form $11n\pm1$, and conversely every prime, etc.

\DRule

Up to this point we have supposed that the number $n$ in the formulae (1) is an odd prime. We now consider the case in which $n$ is a power of the number $2$. The theorems belonging to this case are to be referred not to the formula $V$, but to the formula $U$. --- In what follows we shall denote the number $n$ by $\alpha$, and $k$ will be an odd prime dividing the formula $U$. Again two cases are to be distinguished, according as $b$ is a quadratic residue or non-residue modulo $k$. If $b$ is a residue modulo $k$, there is a number $\mu$ such that $\mu^2\equiv b\Dmod{k}$. The prime $k$, which we have assumed to be a divisor of $U$, will divide the same formula if $\mu^2$ is substituted for $b$. The formula $2U$, which, as the comparison of the first and second of equations (1) shows, can also be written
\[
2U=(x+\sqrt b)^\alpha+(x-\sqrt b)^\alpha,
\]
is changed by the indicated substitution into $(x+\mu)^\alpha+(x-\mu)^\alpha$. This expression plainly cannot be divisible by $k$ unless $k$ divides either both or neither of $x+\mu$ and $x-\mu$. That the former case cannot occur is shown as follows. Then each of the numbers
\[
\tfrac12(x+\mu)+\tfrac12(x-\mu),\qquad
\tfrac12(x+\mu)-\tfrac12(x-\mu),
\]
would be divisible by $k$, that is, both $x$ and $\mu$ would be divisible by $k$; and since $b\equiv\mu^2\Dmod{k}$, $k$ would also divide $b$, contrary to the supposition that the values assigned to $x$ are prime to $b$.

Since neither $x+\mu$ nor $x-\mu$ is divisible by $k$, a number $y$ can be assigned satisfying the congruence:%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{80}{III}{60}\DHead{60}{\footnotesize ON LINEAR FORMS, IN WHICH ARE CONTAINED THE PRIME DIVISORS}}%
\Folio{L0080}{Volume I\enspace / \enspace III}{contents-a}{\PrintNumber{L0080}{60}}%
\[
(x+\mu)y\equiv x-\mu\Dmod{k}.
\]
If now in the formula $2U$ we substitute for $x-\mu$ the value congruent to it modulo $k$, namely $y(x+\mu)$, we obtain the expression $(x+\mu)^\alpha(y^\alpha+1)$, which is divisible by $k$. Therefore the prime $k$ must divide the factor $y^\alpha+1$, and by Theorem II it follows that $k$ is of the form $2m\alpha+1$. Thus we have the theorem:

“All primes for which $b$ is a residue and which divide the formula $U$, where $n=\alpha$ is a power of the number $2$, are contained in the form $2m\alpha+1$.”

This proposition is also conversely true and can be proved in a similar way.

We pass to the consideration of primes for which $b$ is a quadratic non-residue and for which the following theorem holds:

“If a prime for which $b$ is a non-residue is of the form $2m\alpha-1$, then it is a divisor of $U$; and conversely no prime for which $b$ is a non-residue divides the formula unless it is contained in the form $2m\alpha-1$.”

Since the proof of the first part of this theorem is sufficiently similar to what we have set out above, I leave it to the reader to develop. The proof of the latter part, however, requires new devices and will be explained more fully. Let $k$ be a prime for which $b$ is a non-residue and which divides $U$ for a determined value of $x$. We must prove that $k$ is of the form $2m\alpha-1$, or that $k+1$ is divisible by $2\alpha$. Suppose that $k+1$ is not divisible by $2\alpha$, and let us see what follows. Let $\beta$ denote the highest power of $2$ dividing $k+1$. Then $\frac{k+1}{\beta}$ is an odd number and $\frac{2\alpha}{\beta}$ is either $2$ or a power of $2$. Therefore the numbers $\frac{k+1}{\beta}$ and $\frac{2\alpha}{\beta}$ have no common divisor, whence positive integers can be assigned such that
\[
g\frac{k+1}{\beta}-\frac{2\alpha}{\beta}h=1,
\]
and this equation may also be written $g(k+1)-2h\alpha=\beta$.

We saw above that $N$ in the equation $M+N\sqrt b=(x+\sqrt b)^{k+1}$ is divisible by $k$ for every value of $x$. If $M+N\sqrt b$ raised to the power $g$ is denoted by $M'+N'\sqrt b$, then $N'$ is divisible by $N$ and therefore by $k$, while $M'$ is not divisible by $k$. Indeed, $M'+N'\sqrt b$ is plainly a power of $x+\sqrt b$, so $M'$ and $N'$ cannot have an odd common divisor.

We have the equation:
\[
(x+\sqrt b)^\alpha=U+V\sqrt b,
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{81}{III}{61}\DHead{61}{\footnotesize OF CERTAIN FORMULAE OF HIGHER DEGREES.}}%
\Folio{L0081}{Volume I\enspace / \enspace III}{contents-a}{\PrintNumber{L0081}{61}}%
\noindent in which, since $U$ is divisible by $k$, the formula $V$ will not be, for it is prime to $U$. From the preceding equation we get:
\[
(x+\sqrt b)^{2\alpha}=U^2+bV^2+2UV\sqrt b
\]
or equivalently, if for brevity we put $U^2+bV^2=P$ and $2UV=Q$:
\[
(x+\sqrt b)^{2\alpha}=P+Q\sqrt b.
\]

Since $k$ does not divide $b$, and since $U$ is a multiple of $k$ while $V$ is not, it follows that $k$ divides $Q$ but not $P$.

Now if we put:
\[
(P+Q\sqrt b)^h=P'+Q'\sqrt b,
\]
then, as above, it can be proved that $Q'$ will be a multiple of $k$, while $P'$ will not. ---

From comparison of the equations
\[
(x+\sqrt b)^{g(k+1)}=M'+N'\sqrt b,\quad
(x+\sqrt b)^{2h\alpha}=P'+Q'\sqrt b,\quad
g(k+1)-2h\alpha=\beta,
\]
we get:
\[
M'+N'\sqrt b=(P'+Q'\sqrt b)(x+\sqrt b)^\beta,
\]
which, putting for brevity $(x+\sqrt b)^\beta=R+S\sqrt b$, this may also be written:
\[
M'+N'\sqrt b=(P'+Q'\sqrt b)(R+S\sqrt b).
\]

Multiplying and equating separately the rational parts and the coefficients of $\sqrt b$, we obtain:
\[
M'=P'R+bQ'S,\qquad N'=P'S+Q'R.
\]

Since $Q'$ and $N'$ are multiples of $k$, but $P'$ is not divisible by $k$, the latter of the preceding equations plainly cannot hold unless $S$ is divisible by $k$.

We have the equations:
\[
(x+\sqrt b)^\alpha=U+V\sqrt b,\qquad (x+\sqrt b)^\beta=R+S\sqrt b,
\]
and comparison gives the new relation:
\[
U+V\sqrt b=(R+S\sqrt b)^{\frac{\alpha}{\beta}},
\]
Here $\frac{\alpha}{\beta}$ is an integer, since $\frac{2\alpha}{\beta}$ is either $2$ or a power of $2$. It follows from this equation, in which the exponent $\frac{\alpha}{\beta}$ is integral, that $V$ is divisible by $S$. And since $k$, as we saw above, divides the formula $S$, one would have to conclude that $k$ is a divisor of $V$, contrary to what was established above. For we showed that the formulae $U$ and $V$ cannot have an odd common divisor; hence the prime $k$, which we assumed to be a divisor of $U$, cannot divide $V$. Thus it is proved that the supposition%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{82}{III}{62}\DHead{62}{\footnotesize ON LINEAR FORMS, IN WHICH ARE CONTAINED THE PRIME DIVISORS ETC.}}%
\Folio{L0082}{Volume I\enspace / \enspace III}{contents-a}{\PrintNumber{L0082}{62}}%
from which we started cannot hold; $k+1$ is in fact divisible by $2\alpha$, or $k$ is of the form $2m\alpha-1$.

Here are some examples belonging to the theorems just proved.

Let $\alpha=4$. Then $U$ is $x^4+6bx^2+b^2$, and this formula will be divisible by no prime for which $b$ is a quadratic residue unless that prime is contained in the form $8m+1$, and by no prime for which $b$ is a non-residue unless it is included in the form $8m-1$.

Put $b=-3$. Then $U$ is $x^4-18x^2+9$. From the theory of quadratic residues it is known that primes for which $-3$ is a residue are of the form $3m+1$, while primes for which $-3$ is a non-residue are of the form $3m-1$. Combining this with the preceding result, one finds: “the formula $x^4-18x^2+9$ is divisible by no prime unless that prime is contained in one of the forms $24m\pm1$, and conversely every prime, etc.”

Another example is obtained by taking $\alpha=8, b=5$. In this case the value of the formula $U$ is $x^8+140x^6+1750x^4+3500x^2+625$, whose prime divisors will be of the form $16m+1$ or of the form $16m-1$, according as $5$ is a quadratic residue or non-residue of them. Combining this correctly with the known proposition, “primes for which $5$ is a residue are of the form $5m\pm1$, while primes for which $5$ is a non-residue are of the form $5m\pm2$,” gives the theorem:

“The primes dividing $x^8+140x^6+1750x^4+3500x^2+625$ are contained in the forms $80m+1,47,49,63$, and conversely every prime comprised in one of these forms is a divisor of the formula.”

\DRule%
\par\endgroup%
\Needspace{.49\textheight}\bigskip%
\DMarkPage{L0083}{IV. Prime divisors of quartic expressions}%
\begingroup%
\PrintInfo{\DPage{83}{IV}{63}\DHead{}{}}%
\PrintInfo{\DPage{84}{IV}{64}\DHead{}{}}%
\Folio{L0083}{Volume I\enspace / \enspace IV}{contents-a}{\PrintNumber{L0083}{63}--\PrintNumber{L0084}{64}}%
\begin{center}
{\Large RESEARCHES ON THE PRIME DIVISORS\\[4pt]
OF A CLASS OF FORMULAE OF THE\\[4pt]
FOURTH DEGREE.\par}
\smallskip{}
{\small BY\par}
\smallskip{}
{\large MR. G. LEJEUNE DIRICHLET,\par}
{\footnotesize PROF. OF MATH. AT BRESLAU.\par}
\end{center}
\smallskip{}
\DBand{\textls{Crelle}, Journal für die reine und angewandte Mathematik, vol.~3 pp.~35---69.}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{85}{IV}{65}\DHead{}{}\DSig{G. Lejeune Dirichlet's Works.}{9}}%
\Folio{L0085}{Volume I\enspace / \enspace IV}{contents-a}{\PrintNumber{L0085}{65}}%
\begin{center}
{\large RESEARCHES ON THE PRIME DIVISORS OF A CLASS\\
OF FORMULAE OF THE FOURTH DEGREE.}\par
\DRule[.10\linewidth]
1\textsuperscript{st} \textls{Memoir.}
\end{center}

In the literary announcements of Göttingen (11 April 1825) one finds an extract
from a memoir on indeterminate analysis which Mr. \textsc{Gauss} presented to the
Royal Society of Sciences of that city, but which has not yet been printed.
This memoir is the first of a series of memoirs which the illustrious author
of the \emph{Disquisitiones arithmeticae} proposes to give on the theory of biquadratic
residues, and its object is to determine the distinguishing properties of the prime
divisors of the formula $x^4-2$. The author establishes in it two extremely elegant
theorems which can serve to decide whether a prime divisor of $x^2-2$
divides the preceding formula. Having learned, in the course
of the year just ended, of the cited extract, which contains only the statements
of the two theorems just mentioned and of some auxiliary propositions, I wished
to prove for myself the beautiful theorems discovered by Mr. \textsc{Gauss}.
This investigation led me to a proof founded on
extremely simple considerations and probably entirely different from that of
Mr. \textsc{Gauss}, which appears to require very delicate and rather extensive
preliminary researches. I then applied analogous considerations to other questions
and particularly to the search for the properties which distinguish the prime
divisors of the formula $\alpha x^4+\beta x^2+\gamma$; and I thus arrived at a large number
of interesting theorems. The purpose of this memoir is to give a brief account of some of the results of these investigations. I begin by
setting down some definitions and by stating some theorems very easy to establish
and on which we shall have to rely in what follows.
\DRule%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{86}{IV}{66}\DHead{66}{\footnotesize RESEARCHES ON THE PRIME DIVISORS}}%
\Folio{L0086}{Volume I\enspace / \enspace IV}{contents-a}{\PrintNumber{L0086}{66}}%
\begin{center}1.\end{center}

“If one can assign to the indeterminate $x$ a value such that $x^4-A$ becomes
divisible by $B$, $A$ will be called a biquadratic residue with respect to $B$.”

It is easy to see that, if a number $A$ is a biquadratic residue with respect to
a number $B$, or in other words, if $B$ is a divisor of $x^4-A$, each prime factor
of $B$ will likewise be a divisor of $x^4-A$, and reciprocally, that if this condition
holds with respect to every prime factor of the number $B$, $B$ will itself be
a divisor of $x^4-A$. Thus, when it is a question of assigning all the numbers
which divide the formula $x^4-A$, one can confine oneself to considering prime numbers.

It is no less evident that, for a number to divide the formula $x^4-A$, it is
necessary that this number be a divisor of $x^2-A$. There are therefore only
the prime divisors of this latter formula to examine, that is to say, the prime
numbers with respect to which $A$ is a quadratic residue. One may add that,
relative to those among these latter which are of the form $4n+3$, the question
presents no difficulty; for one verifies by a very simple reasoning that every
prime number $4n+3$, divisor of $x^2-A$, also divides the formula $x^4-A$.

Let $p$ be a prime number $4n+1$, divisor of $x^2-A$, $A$ designating a positive
or negative number not divisible by $p$; one has, as is known,
$A^{\frac{p-1}{2}}\equiv1\Dmod{p}$. From this one concludes
$A^{\frac{p-1}{4}}\equiv\pm1\Dmod{p}$ and one proves easily that the upper sign holds if $p$ divides the formula $x^4-A$ and the lower sign if it does not.
Thus one may state this theorem:

“If $A$ is a quadratic residue with respect to the
prime number $p=4n+1$, we have $A^{\frac{p-1}{4}}\equiv1$ or
$A^{\frac{p-1}{4}}\equiv-1\Dmod{p}$. In the first case, $A$ will be a biquadratic
residue with respect to $p$, in the second, $A$ will be a biquadratic non-residue
with respect to $p$.”

If this theorem is applied to the case where $A=-1$, one will find that $-1$
is a biquadratic residue with respect to the prime numbers $8n+1$, and on the
contrary a non-residue relative to those of the form $8n+5$. From the preceding
theorem one easily deduces the following other theorem, in whose statement one
supposes, as in all that follows, that $p$ is a prime number $4n+1$, and that
$A$ and $A'$ designate numbers not divisible by $p$ and which are both quadratic
residues with respect to $p$.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{87}{IV}{67}\DHead{67}{\footnotesize OF A CLASS OF FORMULAE OF THE FOURTH DEGREE.}\DSig{}{9\textsuperscript{*}}}%
\Folio{L0087}{Volume I\enspace / \enspace IV}{contents-a}{\PrintNumber{L0087}{67}}%
“If the numbers $A$ and $A'$ are both biquadratic residues or both biquadratic
non-residues with respect to $p$, the product $AA'$ will be a biquadratic residue
with respect to $p$; if, on the contrary, one of the numbers $A$ and $A'$ is a
residue and the other a biquadratic non-residue relative to $p$, $AA'$ will be a
biquadratic non-residue with respect to $p$.”

Taking $A'=-1$, and having regard to what precedes, one will see that, if $p$
is of the form $8n+1$, $A$ and $-A$ are either both biquadratic residues
or both biquadratic non-residues, and that, on the contrary, if $p$ is of the form $8n+5$, one of
the numbers $A$ and $-A$ will be a residue and the other a biquadratic non-residue
with respect to $p$.
\begin{center}2.\end{center}

After establishing these preliminaries, we shall look for the
properties that distinguish the prime divisors of the formula $x^4-2$. It is
known that the prime divisors of $x^2-2$ are of one of these two forms:
$8n+1$, $8n+7$, and that reciprocally every prime number of one of these forms
divides the formula $x^2-2$. According to what we said in the preceding paragraph,
we need not take account of the latter of these two forms, and it will suffice
to consider the prime numbers $8n+1$. Let $p$ be a prime number of this kind,
and put, as one is permitted to do, $p=t^2+2u^2$, where $u$ will be even and
$t$ odd. Let $u=2^\nu kk'k''\Ddots{3}$, $2^\nu$ being the highest power of $2$ which
divides $u$, and $k$, $k'$, $k''$, $\Ddots{3}$ designating odd prime numbers, several
of which may be equal to one another. The equation $t^2+2u^2=p$ immediately
gives $t^2\equiv p\Dmod{k}$. The number $p$ is therefore a quadratic residue
with respect to $k$, which we shall write thus: $\Dleg{p}{k}=1$, adopting the
notation used by Mr. \textsc{Legendre}. Recall that, if $c$ designates a prime
number and $M$ any number not divisible by $c$, this illustrious geometer uses
the sign $\Dleg{M}{c}$ to designate the remainder which one obtains by dividing
by $c$ the power $M^{\frac{c-1}{2}}$, a remainder which is known to be equal to
$1$ or $-1$, according as $M$ is or is not a quadratic residue with respect to $c$.
Applying to the relation $\Dleg{p}{k}=1$ the law of
reciprocity (the \emph{theorema fundamentale} of Mr. \textsc{Gauss}), one will have, $p$ being%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{88}{IV}{68}\DHead{68}{\footnotesize RESEARCHES ON THE PRIME DIVISORS}}%
\Folio{L0088}{Volume I\enspace / \enspace IV}{contents-a}{\PrintNumber{L0088}{68}}%
of the form $4n+1$, $\Dleg{k}{p}=1$. One finds in the same way:
\[
\Dleg{k'}{p}=1,\quad \Dleg{k''}{p}=1,\quad\text{etc.}
\]
On the other hand, since $p$ is of the form $8n+1$, one also has $\Dleg{2}{p}=1$,
and consequently $\Dleg{2^\nu}{p}=1$. Multiplying this last relation by all the
preceding ones, one obtains:
\[
\Dleg{2^\nu kk'k''\Ddots{3}}{p}=\Dleg{u}{p}=1.
\]
Now consider the prime factors of the odd number $t$. We shall divide these factors
into two classes. The first class will comprise the prime divisors of one of
these two forms: $8n+1$, $8n+7$, and the numbers belonging to it will be designated
by $g$, $g'$, $g''$, $\Ddots{3}$; the second class will be composed of numbers
$h$, $h'$, $h''$, $\Ddots{3}$, contained in these two forms: $8n+3$, $8n+5$.
One first has:
\[
t=gg'g''\Ddots{3}\times hh'h''\Ddots{3},
\]
and one will then conclude from the equation $p=t^2+2u^2$:
\[
\begin{aligned}
\Dleg{2p}{g}&=1, &\Dleg{2p}{g'}&=1, &\Dleg{2p}{g''}&=1, &\text{etc.}\\
\Dleg{2p}{h}&=1, &\Dleg{2p}{h'}&=1, &\Dleg{2p}{h''}&=1, &\text{etc.}
\end{aligned}
\]
On the other hand, by known theorems one has:
\[
\begin{aligned}
\Dleg{2}{g}&=1, &\Dleg{2}{g'}&=1, &\Dleg{2}{g''}&=1, &\text{etc.}\\
\Dleg{2}{h}&=-1, &\Dleg{2}{h'}&=-1, &\Dleg{2}{h''}&=-1, &\text{etc.}
\end{aligned}
\]
If one now compares these relations with the preceding ones, one will find:
\[
\begin{aligned}
\Dleg{p}{g}&=1, &\Dleg{p}{g'}&=1, &\Dleg{p}{g''}&=1, &\text{etc.}\\
\Dleg{p}{h}&=-1, &\Dleg{p}{h'}&=-1, &\Dleg{p}{h''}&=-1, &\text{etc.}
\end{aligned}
\]
The application of the law of reciprocity to these last relations gives:
\[
\begin{aligned}
\Dleg{g}{p}&=1, &\Dleg{g'}{p}&=1, &\Dleg{g''}{p}&=1, &\text{etc.}\\
\Dleg{h}{p}&=-1, &\Dleg{h'}{p}&=-1, &\Dleg{h''}{p}&=-1, &\text{etc.}
\end{aligned}
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{89}{IV}{69}\DHead{69}{\footnotesize OF A CLASS OF FORMULAE OF THE FOURTH DEGREE.}}%
\Folio{L0089}{Volume I\enspace / \enspace IV}{contents-a}{\PrintNumber{L0089}{69}}%
\noindent
hence, on multiplying:
\[
\Dleg{gg'g''\Ddots{3}\times hh'h''\Ddots{3}}{p}=\Dleg{t}{p}=\pm1,
\]
where the upper or lower sign must be taken according as the numbers $h$,
$h'$, $h''$, $\Ddots{3}$ are even or odd in number. But it is easy to see, from the
equation $t=gg'g''\Ddots{3}\times hh'h''\Ddots{3}$, that the first case will occur when
$t$ is of one of these forms: $8n+1$, $8n+7$, and the second when $t$ is contained
in one of these: $8n+3$, $8n+5$. Thus one has:
\[
\begin{aligned}
\Dleg{t}{p}&=1, &&\text{when }t=8n+1\quad\text{or}\quad8n+7,\\
\Dleg{t}{p}&=-1, &&\text{when }t=8n+3\quad\text{or}\quad8n+5.
\end{aligned}
\]
Return to the equation $t^2+2u^2=p$ and put it in the form of a congruence:
\[
t^2\equiv-2u^2\Dmod{p}.
\]
Raising both sides to the power $\dfrac{p-1}{4}$, one will have $\left(\dfrac{p-1}{4}\text{ being even}\right)$:
\[
t^{\frac{p-1}{2}}\equiv2^{\frac{p-1}{4}}u^{\frac{p-1}{2}}\Dmod{p},
\]
or, what comes to the same thing, having proved that $\Dleg{u}{p}=1$:
\[
t^{\frac{p-1}{2}}\equiv2^{\frac{p-1}{4}}\Dmod{p}.
\]
Thus one sees that $\pm2$ (we may use both signs because $p=8n+1$) is or is
not a biquadratic residue with respect to $p$ according as one has
$\Dleg{t}{p}=1$ or $\Dleg{t}{p}=-1$. Comparing this result with what precedes,
one has the theorem:

“Let $p$ be a prime of the form $8n+1$ and write $p=t^2+2u^2$. I say that $\pm2$ is a biquadratic residue with respect to $p$ when $t$ is of the form $8n+1$ or $8n+7$, and a biquadratic non-residue when $t$ is of the form $8n+3$ or $8n+5$.”

This is the first of the two theorems of Mr. \textsc{Gauss} mentioned in the
preamble of this memoir. The second of these theorems is relative to the
decomposition of the number $p$ into two squares, and can easily be deduced
from the one just established.

Let $p=\varphi^2+\psi^2$ (where $\psi$ is supposed divisible by $4$) and equate this
value of $p$ with the one we have just considered.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{90}{IV}{70}\DHead{70}{\footnotesize RESEARCHES ON THE PRIME DIVISORS}}%
\Folio{L0090}{Volume I\enspace / \enspace IV}{contents-a}{\PrintNumber{L0090}{70}}%
We shall thus have:
\[
p=t^2+2u^2=\varphi^2+\psi^2,
\]
and, after transposing:
\[
t^2-\psi^2=(t+\psi)(t-\psi)=\varphi^2-2u^2.
\]

Since $\varphi$ is odd, the greatest common divisor of $\varphi$ and $u$ will be odd;
designate it by $m$ and put $\varphi=m\varphi'$, $u=mu'$. Substitution of these
values in the preceding equation changes it into:
\[
(t+\psi)(t-\psi)=m^2(\varphi'^2-2u'^2).
\]
The odd number $t+\psi$ is thus composed of two factors $E$ and $K$, the first
of which divides $m^2$, the second $\varphi'^2-2u'^2$; and the same is true of
$t-\psi$, whose factors we denote by $F$ and $L$, $L$ being allowed to be negative.
We therefore have the equations:
\[
\begin{aligned}
t+\psi&=EK, &t-\psi&=FL,\\
m^2&=EF, &\varphi'^2-2u'^2&=KL.
\end{aligned}
\]
It is easy to verify that the numbers $E$ and $F$ are relatively prime. Indeed,
let $\delta$ be a prime divisor of $E$, and suppose that $\delta$ also divides $F$.
The number $\delta$ would be a common divisor of $t+\psi$ and $t-\psi$, and consequently
would divide the number $t$, which is the half-sum of the preceding two numbers.
On the other hand, from the fact that $\delta$ is a prime divisor of $E$, it follows
successively, having regard to the equations $EF=m^2$, $u=mu'$, that $m^2$, $m$,
and $u$ are multiples of $\delta$. The numbers $t$ and $u$ would therefore have the
common divisor $\delta$, and $p=t^2+2u^2$ would not be a prime number.

The product of the numbers $E$ and $F$, which are relatively prime, being a
square, each of them is also a square. Let $E=e^2$; then $t+\psi=e^2K$. The odd
square $e^2$ is of the form $8n+1$, and $K$, as an odd divisor of
$\varphi'^2+2u'^2$ (where $\varphi'$ and $u'$ are relatively prime), is of one of
these forms: $8n+1$, $8n+7$. Thus the number $t+\psi$ will itself be of one of
the forms $8n+1$, $8n+7$. The number $\psi$, which we know to be divisible by $4$,
will be of the form $8n$ or of the form $8n+4$. It follows from the preceding
that, in the first case, $t$ will be of one of these two forms: $8n+1$, $8n+7$,
and in the second of one of these: $8n+3$, $8n+5$. Comparing this result with
the preceding theorem, one has this other theorem:

“Let $p$ be a prime of the form $8n+1$ and write $p=\varphi^2+\psi^2$ (with $\psi$ assumed divisible by $4$). Then $\pm2$ is a biquadratic residue with respect to $p$ if $\psi$ is of the form $8n$, and a biquadratic non-residue if $\psi$ is of the form $8n+4$.”%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{91}{IV}{71}\DHead{71}{\footnotesize OF A CLASS OF FORMULAE OF THE FOURTH DEGREE.}}%
\Folio{L0091}{Volume I\enspace / \enspace IV}{contents-a}{\PrintNumber{L0091}{71}}%
There is a third theorem suitable for deciding whether $\pm2$ is or is not a
biquadratic residue relative to a prime number $p=8n+1$, which may be stated
as follows:

“Write $p=t^2-2u^2$ in any way. Then $\pm2$ is a biquadratic residue with respect to $p$ if $t$ is of the form $8n+1$ or $8n+3$, and a biquadratic non-residue if $t$ is of the form $8n+5$ or $8n+7$.”

We shall not stop to prove this theorem, which can be established directly
and by considerations analogous to those on which the proof of the first of
the two preceding theorems is founded. One can also deduce it from each of the
preceding theorems almost as one has just passed from the first to the second.
\begin{center}3.\end{center}

We now pass to more general considerations. Let $b$ be a prime number $4n+3$,
$p$ a prime number $4n+1$ capable of being put under the form $t^2-bu^2$, and let
us propose to decide whether $-b$ is or is not a biquadratic residue with respect
to $p$. It is easy to see that, if $p$ can be put under the form $t^2-bu^2$, one
can always do so in such a way that $u$ is even, and consequently $t$ odd\DMark{*)}\PrintNote{L0091-1}{71}{\DMark{*)}\, To prove that this is always possible, we shall show that, if one has $t^2-bu^2=p$,
$t$ being even, it is easy to deduce from the values of $t$ and $u$ other numbers $t'$ (odd) and $u'$ which likewise
satisfy the equation $t'^2-bu'^2=p$. Let $r$ and $s$ be the least numbers such that $r^2-bs^2=1$; I say that
$r$ will be even. Indeed, it is known that, if $b$ designates a prime number $4n+3$, the equation $\varrho^2-b\sigma^2=\pm2$
always has a solution, and that, $\varrho$ and $\sigma$ being supposed the least numbers which satisfy it, one has $r=b\sigma^2\pm1$,
$s=\varrho\sigma$ (\emph{Théorie des Nombres}, no.\,44.\,45). From this, and from the fact that the numbers $\varrho$ and $\sigma$
are evidently both odd, it follows that $r$ is an even number. This being so, if one multiplies together the equations
$r^2-bs^2=1$, $t^2-bu^2=p$, one obtains $(rt\pm bsu)^2-b(ru\pm st)^2=p$, and one will easily see that $rt\pm bsu$
is an odd number.}.
Let therefore $p=t^2-bu^2$, and put $u=2^\nu kk'k''\Ddots{3}$, where $k$, $k'$, $k''$, $\Ddots{3}$
are the simple odd factors of $u$. One concludes immediately from the preceding
equation:
\[
\Dleg{p}{k}=1,\quad \Dleg{p}{k'}=1,\quad \Dleg{p}{k''}=1,\quad\text{etc.}
\]
The application of the reciprocity law then gives, $p$ being of the form $4n+1$:
\[
\Dleg{k}{p}=1,\quad \Dleg{k'}{p}=1,\quad \Dleg{k''}{p}=1,\quad\text{etc.}
\]
Multiplying these relations together and with the identical relation $\Dleg{2^\nu}{p}=\Dleg{2^\nu}{p}$,%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{92}{IV}{72}\DHead{72}{\footnotesize RESEARCHES ON THE PRIME DIVISORS}}%
\Folio{L0092}{Volume I\enspace / \enspace IV}{contents-a}{\PrintNumber{L0092}{72}}%
one has the result:
\begin{equation*}
\Dleg{u}{p}=\Dleg{2^\nu}{p}.\tag*{($\alpha$)}
\end{equation*}
Now decompose the odd number $t$ into its prime factors and divide them into two classes. Those of the first class will be designated by $g$,
$g'$, $g''$, $\Ddots{3}$, and are such that:
\begin{equation*}
\Dleg{-b}{g}=1,\quad\Dleg{-b}{g'}=1,\quad\Dleg{-b}{g''}=1,\quad\text{etc.}\tag*{($\beta$)}
\end{equation*}
As for those which form the second class and which we shall designate by $h$,
$h'$, $h''$, $\Ddots{3}$, they are such that:
\begin{equation*}
\Dleg{-b}{h}=-1,\quad\Dleg{-b}{h'}=-1,\quad\Dleg{-b}{h''}=-1,\quad\text{etc.}\tag*{($\beta'$)}
\end{equation*}
The product of all these numbers is equal to $t$, that is:
\[
t=gg'g''\Ddots{3}\times hh'h''\Ddots{3}.
\]
Inspection of the equation $t^2-bu^2=p$ gives the results:
\[
\begin{aligned}
\Dleg{-bp}{g}&=1, &\Dleg{-bp}{g'}&=1, &\Dleg{-bp}{g''}&=1, &\text{etc.}\\
\Dleg{-bp}{h}&=1, &\Dleg{-bp}{h'}&=1, &\Dleg{-bp}{h''}&=1, &\text{etc.}
\end{aligned}
\]
Comparison of these relations with the preceding ones then gives:
\[
\begin{aligned}
\Dleg{p}{g}&=1, &\Dleg{p}{g'}&=1, &\Dleg{p}{g''}&=1, &\text{etc.}\\
\Dleg{p}{h}&=-1, &\Dleg{p}{h'}&=-1, &\Dleg{p}{h''}&=-1, &\text{etc.}
\end{aligned}
\]
Applying now the reciprocity law, one obtains:
\[
\begin{aligned}
\Dleg{g}{p}&=1, &\Dleg{g'}{p}&=1, &\Dleg{g''}{p}&=1, &\text{etc.}\\
\Dleg{h}{p}&=-1, &\Dleg{h'}{p}&=-1, &\Dleg{h''}{p}&=-1, &\text{etc.}
\end{aligned}
\]
Multiplying these relations together, one will have:
\[
\Dleg{gg'g''\Ddots{3}\times hh'h''}{p}=\Dleg{t}{p}=\pm1,
\]
the upper or lower sign holding according as the numbers $h$, $h'$, $h''$, $\Ddots{3}$
are even or odd in number. On the other hand, if one applies the reciprocity
law to the relations $(\beta)$ and $(\beta')$, one obtains, $b$ being of the form $4n+3$:%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{93}{IV}{73}\DHead{73}{\footnotesize OF A CLASS OF FORMULAE OF THE FOURTH DEGREE.}\DSig{G. Lejeune Dirichlet's Works.}{10}}%
\Folio{L0093}{Volume I\enspace / \enspace IV}{contents-a}{\PrintNumber{L0093}{73}}%
\[
\begin{aligned}
\Dleg{g}{b}&=1, &\Dleg{g'}{b}&=1, &\Dleg{g''}{b}&=1, &\text{etc.}\\
\Dleg{h}{b}&=-1, &\Dleg{h'}{b}&=-1, &\Dleg{h''}{b}&=-1, &\text{etc.}
\end{aligned}
\]
equalities which, when multiplied together, give:
\[
\Dleg{gg'g''\Ddots{3}\times hh'h''}{b}=\Dleg{t}{b}=\pm1,
\]
where the upper or lower sign must be taken according as the numbers $h$,
$h'$, $h''$, $\Ddots{3}$ are even or odd in number.

Comparison of this result with the one obtained a moment ago shows that
one always has:
\begin{equation*}
\Dleg{t}{p}=\Dleg{t}{b}.\tag*{($\gamma$)}
\end{equation*}
Let us now return to the equation $p=t^2-bu^2$ and put it in congruence form:
\[
t^2\equiv bu^2\Dmod{p}.
\]
From this, raising both sides to the power $\dfrac{p-1}{4}$, one obtains:
\[
t^{\frac{p-1}{2}}\equiv b^{\frac{p-1}{4}}u^{\frac{p-1}{2}}\Dmod{p}.
\]
The formula $(\alpha)$, namely $\Dleg{u}{p}=\Dleg{2^\nu}{p}$, where $2^\nu$ denotes the
highest power dividing $u$, can be presented in another manner. For this it
is necessary to distinguish two cases, according as $p$ is of the form $8n+1$
or of the form $8n+5$. If $p$ is a prime number $8n+1$, one has, as is known,
$\Dleg{2}{p}=1$, and consequently $\Dleg{2^\nu}{p}=1$; the formula in question
therefore becomes in this case $\Dleg{u}{p}=1$. If $p$ is a prime number $8n+5$,
$\nu=1$. If $\nu$ were greater than one, $u^2$ would be divisible
by $8$, and $p=t^2-bu^2$ would be of the form $8n+1$. Moreover, since in this
case $\Dleg{2}{p}=-1$, formula $(\alpha)$ becomes $\Dleg{u}{p}=-1$. The two cases
just examined are included in the formula $\Dleg{u}{p}=(-1)^{\frac{p-1}{4}}$, which
is equivalent to the congruence $u^{\frac{p-1}{2}}\equiv(-1)^{\frac{p-1}{4}}\Dmod{p}$.
Substituting the value which this gives%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{94}{IV}{74}\DHead{74}{\footnotesize RESEARCHES ON THE PRIME DIVISORS}}%
\Folio{L0094}{Volume I\enspace / \enspace IV}{contents-a}{\PrintNumber{L0094}{74}}%
for $u^{\frac{p-1}{2}}$ in the congruence obtained above, one has:
\[
t^{\frac{p-1}{2}}\equiv(-b)^{\frac{p-1}{4}}\Dmod{p},
\]
a result which shows that $-b$ will or will not be a biquadratic residue with
respect to $p$ according as $t$ is or is not a quadratic residue with respect to $p$.
If one now compares this result with that contained in formula $(\gamma)$, one will arrive at
the theorem which we shall state:

“Let $b$ designate a prime number $4n+3$, and $p$ a prime number $4n+1$ capable
of being put under the form $t^2-bu^2$. Having written $p=t^2-bu^2$ (where $t$
is supposed odd), I say that $-b$ will or will not be a biquadratic residue with
respect to $p$ according as $t$ is or is not a quadratic residue with respect to $b$.”
\begin{center}4.\end{center}

We shall now deduce from this theorem another by means of which one can
decide still more quickly whether $-b$ is or is not a biquadratic residue with
respect to $p$. Keep the preceding notation and put $p=\varphi^2+\psi^2$
(where $\psi$ is supposed even). Equating this value of $p$ to the one considered
above, one has:
\[
p=t^2-bu^2=\varphi^2+\psi^2,
\]
and, after transposing:
\[
t^2-\psi^2=(t+\psi)(t-\psi)=\varphi^2+bu^2.
\]
There are now two cases to distinguish, according as $\varphi$ is or is not
divisible by $b$. We begin with the case in which $\varphi$ is not divisible by $b$. Let $m$ be the
greatest common divisor of $\varphi$ and $u$, which will be odd ($\varphi$ being odd)
and not divisible by $b$, and put $\varphi=m\varphi'$, $u=mu'$. Substitution of
these values in the last equation changes it into:
\[
(t+\psi)(t-\psi)=m^2(\varphi'^2+bu'^2).
\]
It is evident, from this equation, that $t+\psi$ is composed of two factors
$E$ and $K$, the first of which divides $m^2$, the second $\varphi'^2+bu'^2$,
and that the same is true of $t-\psi$. Denoting the factors of this last
number by $F$ and $L$, we shall have the equations:
\[
\begin{aligned}
t+\psi&=EK, &t-\psi&=FL,\\
m^2&=EF, &\varphi'^2+bu'^2&=KL.
\end{aligned}
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{95}{IV}{75}\DHead{75}{\footnotesize OF A CLASS OF FORMULAE OF THE FOURTH DEGREE.}\DSig{}{10\textsuperscript{*}}}%
\Folio{L0095}{Volume I\enspace / \enspace IV}{contents-a}{\PrintNumber{L0095}{75}}%
\noindent It is easy to verify that the numbers $E$ and $F$ are relatively prime. Indeed, let
$\delta$ be any prime factor of $E$ (the factor is necessarily odd because $E$ itself is odd) and
suppose that $\delta$ also divides $F$. Inspection of the preceding equations shows that, under
this supposition, $\delta$ would be a common divisor of $t+\psi$ and $t-\psi$, and consequently
would divide the number $t$, which is the half-sum of the preceding two. But on the other hand one
sees that $\delta$, as a prime divisor of $E$, divides $m^2$, and consequently $m$ and $u$ ($u$
being $=mu'$). The numbers $t$ and $u$ would therefore, under this supposition, have the common
factor $\delta$, which is absurd, since $p=t^2-bu^2$ is a prime number. It is therefore proved
that $E$ and $F$ cannot have a common divisor, and since the product of these numbers is a square,
each of them is likewise a square. Thus one has:
\[
\Dleg{E}{b}=1,\qquad \Dleg{F}{b}=1.
\]

\noindent As for the numbers $K$ and $L$, they are likewise such that one has:
\[
\Dleg{K}{b}=1,\qquad \Dleg{L}{b}=1.
\]

\noindent Indeed, the last equation (p.~74) shows that both numbers divide the formula $\varphi'^2+bu'^2$ (where $\varphi'$ and $bu'$ are relatively prime) and one knows by
a known theorem that follows easily from the law of reciprocity (\emph{Théorie des Nombres}, no.
197) that every odd divisor $R$ of such a formula is such that $\Dleg{R}{b}=1$. Multiplying the
first of the last relations by the third, and the second by the fourth, one obtains:
\[
\Dleg{EK}{b}=1,\qquad \Dleg{FL}{b}=1,
\]
or, which is the same thing:
\begin{equation*}\tag*{($\delta$)}
\Dleg{t+\psi}{b}=1,\qquad \Dleg{t-\psi}{b}=1.
\end{equation*}

\noindent Examining in a similar way the case in which $\varphi$ is divisible by $b$, one will find that, in
this case, one of the numbers $t+\psi$ and $t-\psi$ is divisible by $b$, and that the other is, as
in the case with which we have just been occupied, a quadratic residue with respect to $b$, so
that, denoting by $t\pm\psi$ that one of these numbers which is divisible by $b$, one has:
\begin{equation*}\tag*{($\delta'$)}
t\pm\psi\equiv0\Dmod{b},\qquad
\Dleg{t\mp\psi}{b}=1.
\end{equation*}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{96}{IV}{76}\DHead{76}{\footnotesize RESEARCHES ON THE PRIME DIVISORS}}%
\Folio{L0096}{Volume I\enspace / \enspace IV}{contents-a}{\PrintNumber{L0096}{76}}%
\noindent It follows from the theorem stated at the end of the preceding paragraph that, in order to decide
whether $-b$ is or is not a biquadratic residue with respect to $p$, everything reduces to the
question of knowing whether $t$ is or is not a quadratic residue with respect to $b$. We can now
show, by means of the results just obtained, that this latter question can be decided without
knowing $t$, that is, without its being necessary to put $p$ under the form $t^2-bu^2$. Suppose
first that $\varphi$ is not divisible by $b$. The relations $(\delta)$, which hold in this case,
can be presented in this way, observing that $b$ is a prime number $4n+3$:
\[
\Dleg{\psi+t}{b}=1,\qquad \Dleg{\psi-t}{b}=-1.
\]

\noindent The equation $p=t^2-bu^2$ immediately gives $t^2\equiv p\Dmod{b}$. This shows
that, on solving the congruence $\chi^2\equiv p\Dmod{b}$, and denoting by $\chi$ one of its roots
chosen arbitrarily, one will have $t\equiv\chi$, or $t\equiv-\chi\Dmod{b}$. In the first case, one has:
\[
\Dleg{t}{l}=\Dleg{\chi}{b},\qquad \Dleg{\chi+\psi}{b}=1,
\]
for it is evident that the expressions $\Dleg{t}{b}$ and $\Dleg{t+\psi}{b}$ do not change when one
puts, in place of $t$, another number $\chi$ which differs from $t$ only by a multiple of $b$.
Multiplying the last relations together, one obtains:
\[
\Dleg{t}{b}=\Dleg{\chi(\chi+\psi)}{b}.
\]

\noindent Consider now the other case, in which $t\equiv-\chi\Dmod{b}$. One will then have:
\[
\Dleg{t}{b}=-\Dleg{\chi}{b},\qquad \Dleg{\psi+\chi}{b}=-1,
\]
the last of these relations resulting from the formula $\Dleg{\psi-t}{b}=-1$, if one puts, in place
of $-t$, the number $\chi$, which differs from it only by a multiple of $b$. Multiplying the
preceding relations together, one will find, as above:
\[
\Dleg{t}{b}=\Dleg{\chi(\chi+\psi)}{b}.
\]

\noindent We have therefore arrived at this remarkable result: If $\varphi$ is not divisible by $b$, one can
decide very simply whether one has:
\[
\Dleg{t}{b}=1\quad\text{or}\quad \Dleg{t}{b}=-1.
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{97}{IV}{77}\DHead{77}{\footnotesize OF A CLASS OF FORMULAE OF THE FOURTH DEGREE.}}%
\Folio{L0097}{Volume I\enspace / \enspace IV}{contents-a}{\PrintNumber{L0097}{77}}%
\noindent It will suffice to seek a number satisfying the congruence $\chi^2\equiv p\Dmod{b}$; having found
such a number $\chi$, one will always have:
\[
\Dleg{t}{b}=\Dleg{\chi(\chi+\psi)}{b}.
\]

Let us now come to the case in which $\varphi$ is divisible by $b$. The relations $(\delta')$
which then hold are:
\[
t\pm\psi\equiv0\Dmod{b},\qquad
\Dleg{t\mp\psi}{b}=1.
\]
In the last of these relations one may add to $t\mp\psi$ any multiple of $b$. If one adds to it
the number $t\pm\psi$, which, by virtue of the first relation, is divisible by $b$, there will
result $\Dleg{2t}{b}=1$, a result which entails this other one: $\Dleg{t}{b}=\Dleg{2}{b}$.

Combining this result with a known theorem, one will see that, in the case of $\varphi$ divisible
by $b$, one has $\Dleg{t}{b}=1$ or $\Dleg{t}{b}=-1$, according as $t$ is of the form $8n+7$ or of
this one: $8n+3$.

Comparing what has just been proved with the theorem established at the end of the preceding
paragraph, one will see that it is possible to decide, independently of the knowledge of the
number $t$, whether $-b$ is or is not a biquadratic residue with respect to $p$. Since the result
thus reached no longer contains any trace of the number $t$, one is led to believe that it does
not presuppose the possibility of the equation $t^2-bu^2=p$, from which the number $t$ takes its
origin, and that it is generally true for all values of $b$ and $p$ such that $\Dleg{b}{p}=1$. This
is indeed what takes place, as one can prove, by examining, instead of the equation $t^2-bu^2=p$,
the more general equation $t^2\pm Mu^2=p$, where $M$ denotes the product of any number of distinct
prime numbers, and then combining the results of this examination with the following theorem, of
whose truth one cannot doubt, but whose rigorous demonstration nevertheless presents difficulties:

“$c$ denoting any prime number whatever and $p$ a prime number $4n+1$, such that $\Dleg{c}{p}=1$,
one can always determine a number $\delta$, composed of prime factors all smaller than $c$, and
such that the equation $t^2\pm c\delta u^2=p$, is solvable.”

In any event, the foregoing argument rigorously proves the theorem we are about to state for all values%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{98}{IV}{78}\DHead{78}{\footnotesize RESEARCHES ON THE PRIME DIVISORS}}%
\Folio{L0098}{Volume I\enspace / \enspace IV}{contents-a}{\PrintNumber{L0098}{78}}%
of $b$ such that the formula $t^2-bu^2$ has just one quadratic divisor $\pm(t^2-bu^2)$.
The first of the tables appended to the \emph{Théorie des Nombres} shows
that all the prime numbers $4n+3$ smaller than 136 (the limit of the table) are in this case,
excepting the single number 79. It would be easy, by following the path just indicated, to prove
the truth of the theorem for this value or for any other particular value of $b$, whatever $p$ may
be; but in order to establish it in all its generality, it is necessary first to prove, as we have
already said, that one can always satisfy the condition which we stated only a moment ago.
\begin{center}\textls{Theorem I.}\end{center}

“Let $b$ be a prime of the form $4n+3$ and $p$ a prime of the form $4n+1$ with $\Dleg{b}{p}=1$. Write $p=\varphi^2+\psi^2$ with $\psi$ even. The following rule determines whether $-b$ is a biquadratic residue with respect to $p$. If $\varphi$ is
divisible by $b$, $-b$ will or will not be a biquadratic residue, according as $b$ is of the form
$8n+7$ or $8n+3$, respectively. If $\varphi$ is not divisible by $b$, one will seek a number $\chi$
such that $\chi^2\equiv p\Dmod{b}$. This being done, $-b$ will or will not be a biquadratic residue
with respect to $p$, according as one has $\Dleg{\chi(\chi+\psi)}{b}=1$ or
$\Dleg{\chi(\chi+\psi)}{b}=-1$.”

By successively taking $b=3$, $b=7$ etc., one will obtain the following particular theorems, which
are analogous to the second of Mr. \textsc{Gauss}'s theorems and which must be regarded as
rigorously proved by the considerations that we have set out in this paragraph and in the
preceding one.

“Let $p$ be a prime of the form $12n+1$ and write $p=\varphi^2+\psi^2$ with $\psi$ even. One of the numbers $\varphi$ and $\psi$ will necessarily be divisible by 3.
I say that $-3$ will or will not be a biquadratic residue with respect to $p$, according as it is
$\psi$ or $\varphi$ which is divisible by 3.”

“Let $p$ be a prime of one of the forms $28n+1$, $28n+9$, $28n+25$, and write $p=\varphi^2+\psi^2$. I say that $-7$ will be a biquadratic residue with respect to $p$, if one of
the numbers $\varphi$ and $\psi$ is divisible by 7, and that $-7$ will be a biquadratic
non-residue with respect to $p$, if neither of these numbers is divisible by 7.”

etc.%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{99}{IV}{79}\DHead{79}{\footnotesize OF A CLASS OF FORMULAE OF THE FOURTH DEGREE.}}%
\Folio{L0099}{Volume I\enspace / \enspace IV}{contents-a}{\PrintNumber{L0099}{79}}%
\begin{center}5.\end{center}

Let $a$ and $p$ be primes of the form $4n+1$, and suppose that $p$ can be written in the form $t^2-au^2$. We can therefore write $p=t^2-au^2$ where
the number $t$, as is easy to see, is necessarily odd. One will find, as in paragraph 3, that if
one denotes by $2^\nu$ the highest power of 2 that divides $u$, one has
$\Dleg{u}{p}=\Dleg{2^\nu}{p}$, a relation which one will then change, as in the cited place, into
this one: $\Dleg{u}{p}=(-1)^{\frac{p-1}{4}}$.

Let us now decompose the odd number $t$ into its prime factors, putting $t=gg'g''\Ddots{3}{}\times
hh'h''\Ddots{3}$, where the prime numbers $g$, $g'$, $g''$, etc., $h$, $h'$, $h''$, etc. are such
that:
\begin{equation*}\tag*{($\varepsilon$)}
\left\{
\begin{array}{llll}
\Dleg{-a}{g}=1,& \Dleg{-a}{g'}=1,& \Dleg{-a}{g''}=1,& \text{etc.}\\[0.3em]
\Dleg{-a}{h}=-1,& \Dleg{-a}{h'}=-1,& \Dleg{-a}{h''}=-1,& \text{etc.}
\end{array}
\right.
\end{equation*}

\noindent The equation $t^2-au^2=p$ gives immediately:
\[
\begin{array}{llll}
\Dleg{-ap}{g}=1,& \Dleg{-ap}{g'}=1,& \Dleg{-ap}{g''}=1,& \text{etc.}\\[0.3em]
\Dleg{-ap}{h}=1,& \Dleg{-ap}{h'}=1,& \Dleg{-ap}{h''}=1,& \text{etc.}
\end{array}
\]
Comparing these relations with the preceding ones, one obtains:
\[
\begin{array}{llll}
\Dleg{p}{g}=1,& \Dleg{p}{g'}=1,& \Dleg{p}{g''}=1,& \text{etc.}\\[0.3em]
\Dleg{p}{h}=-1,& \Dleg{p}{h'}=-1,& \Dleg{p}{h''}=-1,& \text{etc.}
\end{array}
\]
The application of the law of reciprocity will then give, $p$ being of the form $4n+1$:
\[
\begin{array}{llll}
\Dleg{g}{p}=1,& \Dleg{g'}{p}=1,& \Dleg{g''}{p}=1,& \text{etc.}\\[0.3em]
\Dleg{h}{p}=-1,& \Dleg{h'}{p}=-1,& \Dleg{h''}{p}=-1,& \text{etc.}
\end{array}
\]
whence one concludes, by multiplying:
\[
\Dleg{gg'g''\Ddots{3}{}\times hh'h''\Ddots{3}}{p}=\Dleg{t}{p}=\pm1,
\]
the upper or lower sign taking place according as the prime numbers $h$,%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{100}{IV}{80}\DHead{80}{\footnotesize RESEARCHES ON THE PRIME DIVISORS}}%
\Folio{L0100}{Volume I\enspace / \enspace IV}{contents-a}{\PrintNumber{L0100}{80}}%
$h'$, $h''$, \Ddots{3}{} are even or odd in number. One can state this result in a slightly different
way, by saying that $\Dleg{t}{p}$ is equal to the product of the second members of the relations
$(\varepsilon)$.

In the relations $(\varepsilon)$, one may everywhere change $-a$ into $a$, provided that at the
same time one changes the sign of the second members of those of these relations in which there
occurs a prime number $g$, $g'$, $g''$, \Ddots{3}{}, $h$, $h'$, $h''$, \Ddots{3}{} of the form $4n+3$.
One will thus have:
\begin{equation*}\tag*{($\zeta$)}
\left\{
\begin{array}{llll}
\Dleg{a}{g}=\pm1,& \Dleg{a}{g'}=\pm1,& \Dleg{a}{g''}=\pm1,& \text{etc.}\\[0.3em]
\Dleg{a}{h}=\pm1,& \Dleg{a}{h'}=\pm1,& \Dleg{a}{h''}=\pm1,& \text{etc.}
\end{array}
\right.
\end{equation*}

Comparing the second member of each of these relations with the second member of the corresponding
relation of table $(\varepsilon)$, one will find as many changes of sign as there are prime
numbers $4n+3$ among the numbers $g$, $g'$, $g''$, \Ddots{3}{}, $h$, $h'$, $h''$, \Ddots{3}{}.

The number of changes will therefore be even, when among the numbers $g$, $g'$, $g''$, \Ddots{3}{},
$h$, $h'$, $h''$, \Ddots{3}{} there is an even number of the form $4n+3$. In this case, which will
occur every time that $t=gg'g''\Ddots{3}{}\times hh'h''\Ddots{3}$ is of the form $4n+1$, the product of
the second members of the relations $(\zeta)$ will therefore be the same as the product of the
second members of the relations $(\varepsilon)$.

On the other hand, one may, by virtue of the law of reciprocity, interchange the numerator and denominator of each Legendre sign in the
relations $(\zeta)$ without changing any of the signs on the right-hand sides. The product of all the reversed expressions, that is, $\Dleg{gg'g''\Ddots{3}{}\times
hh'h''\Ddots{3}}{a}$ or $\Dleg{t}{a}$, is therefore equal to the product of the second members of the
relations $(\zeta)$ and consequently also, according to what has previously been seen, equal to
the product of the second members of the relations $(\varepsilon)$. Now, having proved above that
this last product is equal to $\Dleg{t}{p}$, one has:
\[
\Dleg{t}{p}=\Dleg{t}{a}.
\]

This result concerns the case in which $t$ is of the form $4n+1$; if one examines in a similar way
the case of $t=4n+3$, one will find that one then has:
\[
\Dleg{t}{p}=-\Dleg{t}{a}.
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{101}{IV}{81}\DHead{81}{\footnotesize OF A CLASS OF FORMULAE OF THE FOURTH DEGREE.}\DSig{G. Lejeune Dirichlet's Works.}{11}}%
\Folio{L0101}{Volume I\enspace / \enspace IV}{contents-a}{\PrintNumber{L0101}{81}}%
These two cases are comprised in the following formula, to which we
join a result obtained above:
\begin{equation*}\tag*{($\eta$)}
\Dleg{t}{p}=(-1)^{\frac{t-1}{2}}\Dleg{t}{a},\quad
\Dleg{u}{p}=(-1)^{\frac{p-1}{4}}.
\end{equation*}

The equation $t^2-au^2=p$ gives successively:
\[
t^2\equiv au^2,\quad t^{\frac{p-1}{2}}\equiv a^{\frac{p-1}{4}}u^{\frac{p-1}{2}}\Dmod{p},
\]
whence one sees that $a$ will or will not be a biquadratic residue with respect to
$p$, according as one has $\Dleg{t}{p}=\Dleg{u}{p}$ or $\Dleg{t}{p}=-\Dleg{u}{p}$.
Putting in place of $\Dleg{t}{p}$ and $\Dleg{u}{p}$ the values given by the
expressions $(\eta)$, one can replace the preceding conditions by those that follow:
\begin{equation*}
\tag*{($\theta$)}
\begin{gathered}
\parbox{.78\linewidth}{$a$ will or will not be a biquadratic residue with respect to $p$, according as one has:}\\[.4em]
\Dleg{t}{a}=(-1)^{\frac{t-1}{2}+\frac{p-1}{4}}\quad\text{or}\quad
\Dleg{t}{a}=-(-1)^{\frac{t-1}{2}+\frac{p-1}{4}},
\end{gathered}
\end{equation*}
\noindent
a result that we shall not pause to demonstrate.

Let us now put $p=\varphi^2+\psi^2$ (where $\psi$ is supposed even) and equate this
value of $p$ to the one we considered previously. We shall thus have
$p=t^2-au^2=\varphi^2+\psi^2$, whence one concludes by transposing:
\[
t^2-\psi^2=(t+\psi)(t-\psi)=\varphi^2+au^2.
\]

There are now two cases to distinguish, according as $\varphi$ is or is not
divisible by $a$. Let us begin with that in which $\varphi$ is not divisible by $a$. Let
$m$ be the greatest common divisor of $\varphi$ and of $u$, which will necessarily be
odd and not divisible by $a$, and put $\varphi=m\varphi'$, $u=mu'$, values whose
substitution in the equation obtained above changes it into this one:
\[
(t+\psi)(t-\psi)=m^2(\varphi'^2+au'^2).
\]
This equation shows that $t+\psi$ is composed of two factors, one of which
divides $m^2$, the other $\varphi'^2+au'^2$, and that the same holds for $t-\psi$. If we denote
the factors of $t+\psi$ by $E$ and $K$ and those of $t-\psi$ by $F$ and $L$, we shall have:
\[
\begin{aligned}
t+\psi&=EK, &t-\psi&=FL,\\
m^2&=EF, &\varphi'^2+au'^2&=KL.
\end{aligned}
\]
One will ascertain, as in paragraph 4, that the numbers $E$ and $F$ are
relatively prime. It follows from this and from the equation $m^2=EF$ that each of
these numbers is a square, so that:
\[
\Dleg{E}{a}=1,\quad\Dleg{F}{a}=1.
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{102}{IV}{82}\DHead{82}{\footnotesize RESEARCHES ON THE PRIME DIVISORS}}%
\Folio{L0102}{Volume I\enspace / \enspace IV}{contents-a}{\PrintNumber{L0102}{82}}%
The difference of the odd numbers $t+\psi$ and $t-\psi$ being $2\psi$ and consequently
divisible by 4, one sees that these two numbers are either both
of the form $4n+1$, or both of the form $4n+3$. Since, on the other
hand, the numbers $E$ and $F$ are both of the form $4n+1$ (these numbers
being odd squares), it follows from the equations $t+\psi=EK$, $t-\psi=FL$, that
the numbers $K$ and $L$ are either both of the form $4n+1$ or both
of the form $4n+3$, and that the first or the second of these cases holds according
as the numbers $t+\psi$ and $t-\psi$ are both of the form $4n+1$, or both
of the form $4n+3$. Let us now distinguish two cases, according as $p$
is of the form $8n+1$ or $8n+5$. One sees, from the equation
$p^2=\varphi^2+\psi^2$, that, in the first case, $\psi$ is divisible by 4, whence it follows that
$t+\psi$ and $t-\psi$ are then both of the form $4n+1$ or both
of the form $4n+3$, according as $t$ is of the form $4n+1$, or of this one: $4n+3$.
The contrary holds in the case of $p=8n+5$, and the results relating to these
two cases can be comprised in this statement:

The numbers $t+\psi$ and $t-\psi$, and consequently also the numbers $K$ and
$L$, are both of the form $4n+1$ or of this one: $4n+3$, according as
$(-1)^{\frac{p-1}{4}+\frac{t-1}{2}}$ is equal to 1 or to $-1$.

It follows from the equation $\varphi'^2+au'^2=KL$ that the numbers $K$ and $L$ are
divisors of the formula $\varphi'^2+au'^2$ (where $\varphi'$ and $au'$ are relatively prime and where
$a$ denotes a prime number $4n+1$). Now, one knows that, if $R$ denotes an
odd divisor of such a formula, one has:
\[
\Dleg{R}{a}=1,\quad\text{or}\quad\Dleg{R}{a}=-1,
\]
according as $R$ is of the form $4n+1$ or of the form $4n+3$. (\emph{Théorie des Nombres}, no. 196.)

Applying this theorem to the numbers $K$ and $L$, one obtains:
\[
\Dleg{K}{a}=\Dleg{L}{a}=(-1)^{\frac{p-1}{4}+\frac{t-1}{2}},
\]
whence one will then conclude, by multiplying by the expressions $\Dleg{E}{a}=1$,
$\Dleg{F}{a}=1$, found above:
\[
\Dleg{t+\psi}{a}=\Dleg{t-\psi}{a}=(-1)^{\frac{p-1}{4}+\frac{t-1}{2}},
\]
or, which comes to the same thing, $a$ being a prime number $4n+1$:
\[
\Dleg{\psi+t}{a}=\Dleg{\psi-t}{a}=(-1)^{\frac{p-1}{4}+\frac{t-1}{2}}.
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{103}{IV}{83}\DHead{83}{\footnotesize OF A CLASS OF FORMULAE OF THE FOURTH DEGREE.}\DSig{}{11\textsuperscript{*}}}%
\Folio{L0103}{Volume I\enspace / \enspace IV}{contents-a}{\PrintNumber{L0103}{83}}%
\noindent
If one compares what has just been proved with the result $(\theta)$, obtained above,
one will see that $a$ is or is not a biquadratic residue with respect to $p$, according
as one has:
\[
\Dleg{\psi+t}{a}=\Dleg{\psi-t}{a}=\Dleg{t}{a},
\]
or:
\[
\Dleg{\psi+t}{a}=\Dleg{\psi-t}{a}=-\Dleg{t}{a}.
\]
The equation $p=t^2-au^2$ shows that, if one denotes by $\chi$ either
of the two roots of the congruence $\chi^2\equiv p\Dmod{a}$, one has $t\equiv\chi$ or $t\equiv-\chi\Dmod{a}$. It follows from this, $a$ being of the form $4n+1$, that $\Dleg{t}{a}=\Dleg{\chi}{a}$.
On the other hand, since by virtue of what precedes $\Dleg{\psi+t}{a}=\Dleg{\psi-t}{a}$, one sees that one
always has:
\[
\Dleg{\psi+\chi}{a}=\Dleg{\psi+t}{a}=\Dleg{\psi-t}{a}.
\]
Together with what we have just shown, this implies that $a$ will be a biquadratic residue with respect to $p$ when one has
$\Dleg{\chi+\psi}{a}=\Dleg{\chi}{a}$ or, which is the same thing, when
$\Dleg{\chi(\chi+\psi)}{a}=1$, and that
$a$ will be a biquadratic non-residue with respect to $p$ when one has $\Dleg{\chi+\psi}{a}=-\Dleg{\chi}{a}$,
or, which comes to the same thing, when $\Dleg{\chi(\chi+\psi)}{a}=-1$.

This result concerns the case in which $\varphi$ is not divisible by $a$. It remains to
examine the case of $\varphi$ divisible by $a$. Treating this case in a similar
way, one finds that, when it holds, one of the numbers $t+\psi$, $t-\psi$ (we shall
denote it by $t\pm\psi$) is divisible by $a$ and that, as in the first case,
the other, $t\mp\psi$, is such that:
\[
\Dleg{t\mp\psi}{a}=(-1)^{\frac{p-1}{4}+\frac{t-1}{2}},
\]
or, which comes to the same thing, on adding to $t\mp\psi$ the number $t\pm\psi$, a multiple of $a$:
\[
\Dleg{2t}{a}=(-1)^{\frac{p-1}{4}+\frac{t-1}{2}}.
\]

Comparing this with what was proved above $(\theta)$, one will find
that, in the case of $\varphi$ divisible by $a$, $a$ is or is not a biquadratic residue
with respect to $p$, according as one has $\Dleg{2}{a}=1$, or $\Dleg{2}{a}=-1$, or, which is the%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{104}{IV}{84}\DHead{84}{\footnotesize RESEARCHES ON THE PRIME DIVISORS}}%
\Folio{L0104}{Volume I\enspace / \enspace IV}{contents-a}{\PrintNumber{L0104}{84}}%
same thing, by a known theorem, according as $a$ is of the form $8n+1$
or of the form $8n+5$.

The results we have just obtained, like those we established in paragraph 4, still hold when $p$ cannot be written in the form $t^2-au^2$. They require only that the primes $a=4n+1$ and $p=4n+1$ satisfy $\Dleg{a}{p}=1$. To prove them in this generality, it suffices to follow the procedure indicated towards the end of paragraph 4 and to rely on the auxiliary proposition discussed there. We stated it in sufficient generality to serve as the basis for both the proof of the general theorem at the end of paragraph 4 and the proof of the theorem we are about to state. These two theorems properly form only one, and
by proceeding as was said in the cited place, that is, by applying to
the equation $t^2\pm Mu^2=p$, where $M$ denotes the product of any number of
distinct prime numbers, considerations analogous to those employed
in this paragraph and in the preceding ones, one will demonstrate
these two theorems simultaneously, or rather one will arrive at a theorem in whose statement
they are united.
\begin{center}\textls{Theorem II.}\end{center}

“Let $a$ be a prime of the form $4n+1$ and $p$ another prime of that form with $\Dleg{a}{p}=1$. Write $p=\varphi^2+\psi^2$ with $\psi$ even. We can then decide as follows whether $a$ is a biquadratic residue with respect to $p$. If $\varphi$ is divisible by $a$, $a$ will or will not be a
biquadratic residue with respect to $p$, according as $a$ is of the form $8n+1$ or $8n+5$, respectively. If $\varphi$ is not divisible by $a$, one will seek a number $\chi$ such
that $\chi^2\equiv p\Dmod{a}$. This being done, $a$ will or will not be a biquadratic
residue with respect to $p$, according as one has $\Dleg{\chi(\chi+\psi)}{a}=1$ or
$\Dleg{\chi(\chi+\psi)}{a}=-1$.”

By successively taking $a=5$, $a=13$, one will have the following particular
theorems, which must be regarded as rigorously proved by what
precedes, the formula $t^2-au^2$ having, for these values of $a$, no quadratic
divisor other than this one: $t^2-au^2$, or in other words, every divisor of $t^2-au^2$
being itself of the form $t^2-au^2$.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{105}{IV}{85}\DHead{85}{\footnotesize OF A CLASS OF FORMULAE OF THE FOURTH DEGREE.}}%
\Folio{L0105}{Volume I\enspace / \enspace IV}{contents-a}{\PrintNumber{L0105}{85}}%
“Let $p$ be a prime of either of the forms $20n+1$, $20n+9$, and write $p=\varphi^2+\psi^2$ with $\psi$ even. It is easy to see that one of the numbers $\varphi$, $\psi$ is a multiple of 5. I say that 5 will or will
not be a biquadratic residue with respect to $p$, according as it is $\psi$ or $\varphi$ that is
divisible by 5.”

etc.

In indicating above a method that could serve to establish
theorems I and II in all their generality, we said that, in following this
method, one found oneself obliged to rely on a subsidiary
proposition that appears rather difficult to demonstrate with complete rigour. On
reflecting on this difficulty, I recognized that it was very easy to remedy it by
modifying slightly the procedure outlined above. This modification is
extremely slight and consists in this: instead of considering the equations $t^2-bu^2=p$,
$t^2-au^2=p$, which may have no solution even when $\Dleg{b}{p}=1$, $\Dleg{a}{p}=1$,
one must apply considerations of the preceding kind to the more general equations
$t^2-bu^2=ps^2$, $t^2-au^2=ps^2$ (it is advantageous to replace the latter by $t^2+au^2=ps$, which is easier to treat), which
can always be satisfied when the conditions $\Dleg{b}{p}=1$, $\Dleg{a}{p}=1$ hold,
as follows from the beautiful theorem that Mr. \textsc{Legendre} gave for deciding
whether there are solutions to the equation $\alpha x^2+\beta y^2=\gamma z^2$ (\emph{Théorie des Nombres}, no. 27).

The demonstration thus modified, besides being entirely rigorous,
has the further advantage of greater simplicity, as any reader who has fully
grasped the spirit of the preceding considerations will be able to judge by developing
this demonstration according to the indication just given.
\DRule
\par\Needspace{9\baselineskip}%
\begin{center}\textls{Addition to the preceding memoir.}\end{center}
\DRule[.10\linewidth]

The directions we gave at the end of the preceding memoir for proving theorems I and II with full rigour may suffice for any reader familiar with indeterminate analysis. We believe there is some value in developing those proofs in detail in this addition, since they can be greatly%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{106}{IV}{86}\DHead{86}{\footnotesize RESEARCHES ON THE PRIME DIVISORS}}%
\Folio{L0106}{Volume I\enspace / \enspace IV}{contents-a}{\PrintNumber{L0106}{86}}%
simplified by a few observations that may not occur to the reader immediately. We begin with the proof of the first of the theorems cited.

Let us denote by $p$ a prime number $4n+1$, by $b$ a prime number
$4n+3$, such that $\Dleg{b}{p}=1$, and consider the equation:
\begin{equation*}\tag*{($\alpha'$)}
t^2-bu^2=ps^2.
\end{equation*}
By the theorem already cited (\emph{Théorie des Nombres}, no. 27), the necessary
conditions for this equation to have a solution are these: $\Dleg{b}{p}=1$ and
$\Dleg{p}{b}=1$. Now, of these conditions the first holds by hypothesis, and as
for the second, it follows from the theorem known as the law of reciprocity
that it always holds when the first is satisfied. The equation is therefore
solvable. We may clearly assume the numbers $t$, $u$, $s$ in a solution to be pairwise relatively prime. Then one of these three numbers will be even and the other two odd, and it is easy to see that $s$ cannot be even. The number $s$ being odd,
of the numbers $t$, $u$, one will be even, the other odd, and there would be two cases to
examine according as $t$ is even or odd. But although these two cases can
be treated by the same analysis, it is simpler to consider only
one of them, that of $t$ odd for example, and to show that the other
can easily be reduced to it. Let us therefore show that it is always permissible to
suppose $t$ odd in the equation $t^2-bu^2=ps^2$. If $t$ were even in
the equation $(\alpha')$, one would deduce from the numbers $t$, $u$, by the means indicated in the note
relating to the beginning of paragraph 3 of the preceding memoir, other
numbers $t'$ (odd), $u'$ (even) such that $t'^2-bu'^2=ps^2$. We may therefore
regard $t$ as odd in all that follows.

Let us decompose the numbers $t$ and $u$ into their prime factors, putting:
\[
t=ll'l''\Ddots{3},\quad u=2^\nu kk'k''\Ddots{3},
\]
$l$, $l'$, $l''$, $\Ddots{3}$ and $k$, $k'$, $k''$, $\Ddots{3}$ denoting odd prime numbers. Mere
inspection of the equation $(\alpha')$ gives:
\[
\Dleg{p}{k}=1,\quad\Dleg{p}{k'}=1,\quad\Dleg{p}{k''}=1,\quad\Ddots{3}.
\]
One will then have, on applying the law of reciprocity, $p$ being a prime
number $4n+1$:
\[
\Dleg{k}{p}=1,\quad\Dleg{k'}{p}=1,\quad\Dleg{k''}{p}=1,\quad\Ddots{3}.
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{107}{IV}{87}\DHead{87}{\footnotesize OF A CLASS OF FORMULAE OF THE FOURTH DEGREE.}}%
\Folio{L0107}{Volume I\enspace / \enspace IV}{contents-a}{\PrintNumber{L0107}{87}}%
\noindent
Taking the product of all these expressions and of the identical formula
$\Dleg{2^\nu}{p}=\Dleg{2^\nu}{p}$, one obtains:
\[
\Dleg{2^\nu kk'k''\Ddots{3}}{p}=\Dleg{u}{p}=\Dleg{2^\nu}{p}.
\]
The number $p$ is of one of the two forms $8n+1$, $8n+5$. If $p$ is of the
first form, one has, by a known theorem, $\Dleg{2}{p}=1$, and consequently
also $\Dleg{2^\nu}{p}=1$. Thus $\Dleg{u}{p}=1$. If $p$ is of the form $8n+5$, the
number $u$ will be even with an odd half, so that $\nu=1$, and since one has, on the
other hand, for prime numbers $p=8n+5$, $\Dleg{2}{p}=-1$, one obtains
$\Dleg{u}{p}=-1$. The two cases just considered are comprised in
the formula:
\begin{equation*}\tag*{($\beta'$)}
\Dleg{u}{p}=(-1)^{\frac{p-1}{4}}.
\end{equation*}
Let us return to the equation $(\alpha')$ from which we immediately obtain:
\[
\Dleg{-b}{l}=\Dleg{p}{l},\quad\Dleg{-b}{l'}=\Dleg{p}{l'},\quad
\Dleg{-b}{l''}=\Dleg{p}{l''},\quad\Ddots{3}.
\]
Since $p$ is a prime number $4n+1$, and $b$ a prime number $4n+3$, one
will find, on applying the law of reciprocity:
\[
\Dleg{l}{b}=\Dleg{l}{p},\quad\Dleg{l'}{b}=\Dleg{l'}{p},\quad
\Dleg{l''}{b}=\Dleg{l''}{p},\quad\Ddots{3}.
\]
Multiplication will then give:
\[
\Dleg{ll'l''\Ddots{3}}{b}=\Dleg{ll'l''\Ddots{3}}{p},
\]
or, which comes to the same thing:
\begin{equation*}\tag*{($\gamma'$)}
\Dleg{t}{b}=\Dleg{t}{p}.
\end{equation*}
Putting the equation $(\alpha')$ into the form of a congruence, one has:
\[
t^2\equiv bu^2\Dmod{p}.
\]
One concludes from this, by raising both members to the power $\dfrac{p-1}{4}$:
\[
t^{\frac{p-1}{2}}\equiv b^{\frac{p-1}{4}}u^{\frac{p-1}{2}}\Dmod{p},
\]
or, which comes to the same thing, by replacing $u^{\frac{p-1}{2}}$ by its value $(-1)^{\frac{p-1}{4}}$ given
by the formula $(\beta')$:
\[
t^{\frac{p-1}{2}}\equiv(-b)^{\frac{p-1}{4}}\Dmod{p}.
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{108}{IV}{88}\DHead{88}{\footnotesize RESEARCHES ON THE PRIME DIVISORS}}%
\Folio{L0108}{Volume I\enspace / \enspace IV}{contents-a}{\PrintNumber{L0108}{88}}%
\noindent
This last congruence shows that $-b$ is or is not a biquadratic residue
with respect to $p$, according as one has $\Dleg{t}{p}=1$, or $\Dleg{t}{p}=-1$. If one compares
this result with the formula $(\gamma')$, one will obtain this statement:
\begin{equation*}\tag*{($\delta'$)}
\begin{minipage}{0.83\textwidth}
$-b$ is or is not a biquadratic residue with respect to $p$, according
as one has $\Dleg{t}{b}=1$ or $\Dleg{t}{b}=-1$.
\end{minipage}
\end{equation*}

Let us now decompose the prime number $p$ into two squares, putting
$p=\varphi^2+\psi^2$ (where $\psi$ is supposed even) and substitute this value of $p$ in
the equation $(\alpha')$. One thus obtains:
\[
t^2-bu^2=s^2\varphi^2+s^2\psi^2,
\]
and one will then have, on transposing:
\[
t^2-\psi^2s^2=(t+\psi s)(t-\psi s)=s^2\varphi^2+bu^2.
\]

Since $s$, $t$, $u$ are pairwise relatively prime, it follows from equation $(\alpha')$ that $s$ cannot be divisible by $b$. We shall now
distinguish two cases according as $\varphi$ is or is not divisible by $b$, and we
shall first examine the latter of these two cases. If we denote by
$m$ the greatest common divisor of $\varphi$ and $u$, $m$ will be odd and not divisible
by $b$, like $\varphi$. Let us put $\varphi=m\varphi'$, $u=mu'$ and substitute these values in
the last equation. One thus obtains:
\[
(t+\psi s)(t-\psi s)=m^2(s^2\varphi'^2+bu'^2).
\]
Since $s\varphi'$ and $bu'$ are relatively prime, by what precedes, it follows
from a known theorem, a very simple consequence of the law of reciprocity (\emph{Théorie des Nombres} no. 197), that every divisor $R$ of the evidently odd binomial factor on the right-hand side satisfies $\Dleg{R}{b}=1$.

The last equation shows that each of the numbers $t+\psi s$, $t-\psi s$
is composed of two factors, one a divisor of $m^2$, the other a divisor of $s^2\varphi'^2+bu'^2$.
If we denote these 4 factors by $E$, $F$, $K$ and $L$, we shall have the equations:
\[
\begin{array}{ll}
t+\psi s=EK,&m^2=EF,\\
t-\psi s=FL,&\varphi^2s'^2+bu'^2=KL.
\end{array}
\]

It is easy to ascertain that the numbers $E$ and $F$, which are both odd,
as divisors of $m^2$, are relatively prime. Indeed, if these
numbers were both divisible by the same prime number $\delta$, $\delta$
would divide each of the numbers $t+\psi s$, $t-\psi s$ and consequently also their half-sum
and their half-difference, that is to say, the numbers $t$ and $\psi s$. On the other%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{109}{IV}{89}\DHead{89}{\footnotesize OF A CLASS OF FORMULAE OF THE FOURTH DEGREE.}\DSig{G. Lejeune Dirichlet's Works.}{12}}%
\Folio{L0109}{Volume I\enspace / \enspace IV}{contents-a}{\PrintNumber{L0109}{89}}%
hand, since $\delta$ divides $m^2$, it will also divide the number $\varphi$, $\varphi$ being equal to $m\varphi'$;
it follows from this and from $\varphi^2+\psi^2$ being equal to the prime number $p$, that $\psi$ is not
divisible by $b$. It would therefore follow, by what precedes, that $\delta$ was a common divisor
of $t$ and $s$, which is impossible, these numbers being relatively
prime. Thus the numbers $E$ and $F$ are relatively prime, and since their product
is a square, each of them will likewise be a square. One therefore has:
\[
\Dleg{E}{b}=1,\quad\Dleg{F}{b}=1.
\]
One also has:
\[
\Dleg{K}{b}=1,\quad\Dleg{L}{b}=1,
\]
$K$ and $L$ being divisors of $s^2\varphi'^2+bu'^2$. One concludes from this, by multiplying:
\[
\Dleg{EK}{b}=1,\quad\Dleg{FL}{b}=1,
\]
or, which is the same thing:
\[
\Dleg{t+\psi s}{b}=1,\quad\Dleg{t-\psi s}{b}=1.
\]
If one observes that $b$ is a prime number $4n+3$, one will be able to present
the last of these relations in this other manner:
\[
\Dleg{\psi s-t}{b}=-1.
\]
This being so, one sees that both can be comprised in this formula:
\begin{equation*}\tag*{($\varepsilon'$)}
\Dleg{\psi s\pm t}{b}=\pm1,
\end{equation*}
where we may choose either sign, using the same sign on both sides.

Since one has $\Dleg{p}{b}=1$, the congruence $\chi^2\equiv p\Dmod{b}$ is possible and
has, as is well known, two roots between $-\frac12b$ and $\frac12b$. Let $\chi$ be either of these roots, chosen arbitrarily. The equation $(\alpha')$ gives this congruence:
$t^2\equiv ps^2\Dmod{b}$. If one compares this with the preceding one, one will have $t^2\equiv\chi^2s^2\Dmod{b}$. One concludes from this that $\pm t\equiv\chi s\Dmod{b}$, the sign being sometimes positive,
sometimes negative and depending on the choice made between the two roots
of the congruence $\chi^2\equiv p\Dmod{b}$. Since the signs can be chosen freely in formula $(\varepsilon')$, we may use the same choice there as in $\pm t\equiv\chi s\Dmod{b}$. Replacing $\pm t$ by the number $\chi s$, which differs from $\pm t$ only by a
multiple of $b$, one obtains:
\[
\Dleg{\psi s+\chi s}{b}=\pm1.
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{110}{IV}{90}\DHead{90}{\footnotesize RESEARCHES ON THE PRIME DIVISORS}}%
\Folio{L0110}{Volume I\enspace / \enspace IV}{contents-a}{\PrintNumber{L0110}{90}}%
\noindent
On the other hand, if one recalls that $b$ is of the form $4n+3$, one will obtain
from the formula $\pm t\equiv\chi s\Dmod{b}$: $\pm\Dleg{t}{b}=\Dleg{\chi s}{b}$. If one multiplies this equality
by the preceding one, one will have, the signs being the same in these two
formulae:
\[
\Dleg{\chi(\chi+\psi)}{b}\Dleg{s^2}{b}=\Dleg{t}{b}
\]
or, which comes to the same thing:
\[
\Dleg{\chi(\chi+\psi)}{b}=\Dleg{t}{b}.
\]
If one compares this formula with what was proved above $(\delta')$, one will obtain
this result:
\begin{equation*}\tag*{($\zeta'$)}
\begin{minipage}{.79\linewidth}
$-b$ is or is not a biquadratic residue with respect to $p$,\par
according as one has $\Dleg{\chi(\chi+\psi)}{b}=1$ or $\Dleg{\chi(\chi+\psi)}{b}=-1$.
\end{minipage}
\end{equation*}
This proposition concerns the case where $\varphi$ is not divisible by $b$. Let us
now examine the case of $\varphi$ divisible by $b$. Let $b^{1+k}$ and $b^h$ be respectively
the highest powers of $b$ that divide $\varphi$ and $u$ ($k$ and $h$ may be
zero), and let $m$ moreover be the greatest common divisor of $\dfrac{\varphi}{b^{1+k}}$ and $\dfrac{u}{b^h}$. If we
put $\varphi=b^{1+k}m\varphi'$, $u=b^hmu'$, the numbers $\varphi'$ and $u'$, of which the first is
odd, the second even, will be relatively prime, and not divisible by $b$, and $m$
will be odd and not divisible by $b$. Substitution of the preceding values
gives this equation:
\[
(t+\psi s)(t-\psi s)=m^2[b^{2k+2}(s\varphi')^2+b^{2h+1}u'^2].
\]
We must now distinguish two cases according as one has $k\geqq h$ or $k<h$.
In the first, the binomial factor on the right-hand side may be put in this
form:
\[
b^{2h+1}[u'^2+b(b^{k-h}s\varphi')^2],
\]
where it must be observed that the numbers $u'$ and $b^{k-h}s\varphi'$ are relatively prime.
In the case of $k<h$, one puts the binomial factor in the following form:
\[
b^{2k+2}[(s\varphi')^2+b(b^{h-k-1}u')^2],
\]
where the numbers $s\varphi'$ and $b^{h-k-1}u'$ are relatively prime. One therefore sees that the
binomial factor is always the product of a power of $b$ and an odd expression
such as $g^2+bh^2$, in which $g$ and $bh$ are relatively prime. Denoting
by $b^r$ the power of $b$ in question, one may therefore write the last%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{111}{IV}{91}\DHead{91}{\footnotesize OF A CLASS OF FORMULAE OF THE FOURTH DEGREE.}\DSig{}{12\textsuperscript{*}}}%
\Folio{L0111}{Volume I\enspace / \enspace IV}{contents-a}{\PrintNumber{L0111}{91}}%
equation in this manner:
\[
(t+\psi s)(t-\psi s)=m^2b^r(g^2+bh^2).
\]
The numbers $t+\psi s$, $t-\psi s$ cannot both be divisible by $b$,
for then their half-sum, which is $t$, would also be so, which was seen above
to be impossible. If one denotes by $t\pm\psi s$ that one of these two numbers which is
divisible by $b$, one has $t\pm\psi s\equiv0\Dmod{b}$ and I say that the other $t\mp\psi s$ is such
that $\Dleg{t\mp\psi s}{b}=1$. Indeed $t\mp\psi s$ is composed of two factors $E$ and $K$ of which
the first $E$ divides $m^2$, the second $g^2+bh^2$.

Now, one ascertains, as in the case of $\varphi$ not divisible by $b$, that $E$
is a square, so that one has $\Dleg{E}{b}=1$. One also has $\Dleg{K}{b}=1$, $K$ being a divisor
of $g^2+bh^2$. One concludes from this by multiplying:
\[
\Dleg{EK}{b}=\Dleg{t\mp\psi s}{b}=1.
\]
We may add any multiple of $b$ to $t\mp\psi s$ in this formula. Adding the number $t\pm\psi s$, which was seen to be such a multiple, one obtains
$\Dleg{2t}{b}=1$ or, which comes to the same thing: $\Dleg{t}{b}=\Dleg{2}{b}$, a result whose comparison
with a known theorem shows that in the case of $\varphi$ divisible by $b$,
one has $\Dleg{t}{b}=1$ or $\Dleg{t}{b}=-1$, according as $b$ is of the form $8n+7$ or $8n+3$, respectively. If one combines this with the result obtained above $(\delta')$,
one finds that, when $\varphi$ is a multiple of $b$:

\begin{quote}
$-b$ is or is not a biquadratic residue with respect to $p$, according as $b$ is of the form $8n+7$ or $8n+3$.
\end{quote}

Combining this last result with that reached
above $(\zeta')$, one obtains Theorem I stated at the end of paragraph 4 of the preceding
memoir, a theorem thus established in a very simple
and entirely rigorous manner.

Let us now turn to the demonstration of Theorem II. Let us denote,
as in all that precedes, by $a$ a prime number $4n+1$ and
by $p$ another prime number likewise of the form $4n+1$ and such that
$\Dleg{a}{p}=1$. One concludes from this, on applying the law of reciprocity, that one also has
$\Dleg{p}{a}=1$. These conditions holding, it follows from the theorem already cited several%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{112}{IV}{92}\DHead{92}{\footnotesize RESEARCHES ON THE PRIME DIVISORS}}%
\Folio{L0112}{Volume I\enspace / \enspace IV}{contents-a}{\PrintNumber{L0112}{92}}%
times, that the equation:
\begin{equation*}\tag*{($\eta'$)}
t^2+au^2=ps^2,
\end{equation*}
can be solved. If we take $t$, $u$, $s$ to be pairwise relatively prime, it is easy to see that $s$ is odd and that one of the other two numbers is even and the other odd. It is moreover evident
that, if the equation is in this state, $u$ is not divisible by $p$, $s$ is not divisible
by $a$, and $t$ is divisible neither by $a$ nor by $p$.

Let us decompose the numbers $t$ and $u$ into their prime factors, putting
$u=2^\nu kk'k''\Ddots{3}$, $t=2^\mu ll'l''\Ddots{3}$, $k$, $k'$, $k''\Ddots{3}$ and $l$, $l'$, $l''\Ddots{3}$ denoting odd
prime numbers, and one of the numbers $\mu$, $\nu$ being equal to zero.

The equation $(\eta')$ first gives:
\[
\Dleg{p}{k}=1,\quad\Dleg{p}{k'}=1,\quad\Dleg{p}{k''}=1,\quad\Ddots{3}
\]
whence one then concludes, on applying the law of reciprocity:
\[
\Dleg{k}{p}=1,\quad\Dleg{k'}{p}=1,\quad\Dleg{k''}{p}=1,\quad\Ddots{3}.
\]
Taking the product of the preceding equations and of the identical equation $\Dleg{2^\nu}{p}=\Dleg{2^\nu}{p}$,
one obtains:
\[
\Dleg{2^\nu kk'k''\Ddots{3}}{p}=\Dleg{u}{p}=\Dleg{2^\nu}{p}.
\]
It also follows from the equation $(\eta')$, that one has:
\[
\Dleg{a}{l}=\Dleg{p}{l},\quad\Dleg{a}{l'}=\Dleg{p}{l'},\quad
\Dleg{a}{l''}=\Dleg{p}{l''},\quad\Ddots{3}.
\]
Since the prime numbers $a$ and $p$ are both of the form $4n+1$,
one concludes from this, by the law of reciprocity:
\[
\Dleg{l}{a}=\Dleg{l}{p},\quad\Dleg{l'}{a}=\Dleg{l'}{p},\quad
\Dleg{l''}{a}=\Dleg{l''}{p},\quad\Ddots{3}.
\]
Multiplying all these relations together, one obtains the equation:
\[
\Dleg{ll'l''\Ddots{3}}{a}=\Dleg{ll'l''\Ddots{3}}{p},
\]
which, if one multiplies both sides by $\Dleg{2^\mu}{a}\Dleg{2^\mu}{p}$, changes into this one:
\[
\Dleg{t}{a}\Dleg{2^\mu}{p}=\Dleg{t}{p}\Dleg{2^\mu}{a}.
\]

Let us now distinguish two cases, according as $u$ is even or odd. If%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{113}{IV}{93}\DHead{93}{\footnotesize OF A CLASS OF FORMULAE OF THE FOURTH DEGREE.}}%
\Folio{L0113}{Volume I\enspace / \enspace IV}{contents-a}{\PrintNumber{L0113}{93}}%
$u$ is even, $t$ is odd; one then has $\mu=0$, and the last equality reduces
to this one:
\[
\Dleg{t}{a}=\Dleg{t}{p}.
\]
As for the relation $\Dleg{u}{p}=\Dleg{2^\nu}{p}$, it is easy to see that it is equivalent, in
this case, to this one:
\[
\Dleg{u}{p}=(-1)^{\frac{p-1}{4}}.
\]
To be convinced of this, it suffices to observe that, if $p$ is of the form $8n+1$,
one has $\Dleg{2}{p}=1$, and consequently also $\Dleg{2^\nu}{p}=1$, and that, if $p$ has the form
$8n+5$, $\nu$ is equal to unity and one has for every prime number $p=8n+5$,
$\Dleg{2}{p}=-1$.

Let us pass to the other case, that of $t$ even and $u$ odd. One then has
$\nu=0$, which reduces the equation $\Dleg{u}{p}=\Dleg{2^\nu}{p}$ to $\Dleg{u}{p}=1$.

If the numbers $p$ and $a$ are both of the form $8n+1$, or both
of the form $8n+5$, one has $\Dleg{2}{a}=\Dleg{2}{p}$ and consequently also
$\Dleg{2^\mu}{a}=\Dleg{2^\mu}{p}$, and the equality $\Dleg{t}{p}\Dleg{2^\mu}{a}=\Dleg{t}{a}\Dleg{2^\mu}{p}$ changes into this one:
$\Dleg{t}{p}=\Dleg{t}{a}$. If, on the contrary, of the numbers $a$, $p$, one is of the form $8n+1$,
the other of the form $8n+5$, one has $\Dleg{2}{a}=-\Dleg{2}{p}$. On the other hand, the equation
$(\eta')$ shows that, in this case, the number $t$ is even with an odd half, so that
$\mu=1$. One therefore then has $\Dleg{t}{p}=-\Dleg{t}{a}$. These two results are comprised
in the formula:
\[
\Dleg{t}{p}=\Dleg{t}{a}(-1)^{\frac{a-1}{4}+\frac{p-1}{4}}.
\]
If we combine all that we have just proved, we shall obtain this statement:

\begin{quote}
If $u$ is even, one has $\Dleg{t}{p}=\Dleg{t}{a}$, $\Dleg{u}{p}=(-1)^{\frac{p-1}{4}}$; if $u$ is odd, one has $\Dleg{t}{p}=\Dleg{t}{a}(-1)^{\frac{p-1}{4}+\frac{a-1}{4}}$, $\Dleg{u}{p}=1$.
\end{quote}

Comparing this result with the congruence $t^{\frac{p-1}{2}}\equiv(-a)^{\frac{p-1}{4}}u^{\frac{p-1}{2}}\Dmod{p}$,
which follows immediately from the equation $(\eta')$, one obtains this theorem:%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{114}{IV}{94}\DHead{94}{\footnotesize RESEARCHES ON THE PRIME DIVISORS}}%
\Folio{L0114}{Volume I\enspace / \enspace IV}{contents-a}{\PrintNumber{L0114}{94}}%
\begin{equation*}\tag*{($\vartheta'$)}
\begin{minipage}{.79\linewidth}
If $u$ is even, $a$ is or is not a biquadratic residue with respect
to $p$, according as one has:
\[
\Dleg{t}{a}=1\quad\text{or}\quad\Dleg{t}{a}=-1;
\]
if $u$ is odd, $a$ is or is not a biquadratic residue with respect
to $p$, according as one has:
\[
\Dleg{t}{a}=(-1)^{\frac{a-1}{4}}\quad\text{or}\quad\Dleg{t}{a}=-(-1)^{\frac{a-1}{4}}.
\]
\end{minipage}
\end{equation*}

Let us decompose $p$ into two squares, putting $p=\varphi^2+\psi^2$ ($\psi$ being supposed
even). Substitution of this value in the equation $(\eta')$ gives:
\[
(t+\psi s)(t-\psi s)=\varphi^2s^2-au^2.
\]
We shall now distinguish two cases according as $\varphi$ is or is not divisible by $a$.

First case: $\varphi$ is not divisible by $a$.

Since $\varphi$ is odd and not divisible by $a$, the greatest common divisor
of $\varphi$ and of $u$, which we shall denote by $m$, will also be odd and not divisible
by $a$. If we put $\varphi=m\varphi'$, $u=mu'$, the preceding equation
changes into this one:
\[
(t+\psi s)(t-\psi s)=m^2(\varphi'^2s^2-au'^2);
\]
$s$ is prime to $au$ and consequently also to $au'$, $\varphi'$ is likewise prime
to $au'$; thus $\varphi's$ and $au'$ have no common divisor. This being so, it follows
from a known theorem (\emph{Théorie des Nombres} no. 197) that every odd divisor
$R$ of $s^2\varphi'^2-au'^2$ is such that one has $\Dleg{R}{a}=1$.

Introduce four indeterminates $E$, $K$, $F$ and $L$. We may then replace the last equation by the following:
\[
\begin{array}{ll}
t+\psi s=EK,&m^2=EF,\\
t-\psi s=FL,&(s\varphi')^2-au'^2=KL.
\end{array}
\]
One readily ascertains that the odd numbers $E$ and $F$ are relatively
prime. It follows from this that each of them is a square, so that one has:
\[
\Dleg{E}{a}=1,\quad\Dleg{F}{a}=1.
\]
We must now consider successively the case of $u$ even and that of $u$
odd. If $u$ is even, $u'=\dfrac{u}{m}$ will likewise be so, and since $s\varphi'$ is always
odd, $(s\varphi')^2-au'^2$ will also be odd. The numbers $K$ and $L$ will therefore%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{115}{IV}{95}\DHead{95}{\footnotesize OF A CLASS OF FORMULAE OF THE FOURTH DEGREE.}}%
\Folio{L0115}{Volume I\enspace / \enspace IV}{contents-a}{\PrintNumber{L0115}{95}}%
both be odd in this case, and since they divide the preceding binomial,
one has:
\[
\Dleg{K}{a}=1,\quad\Dleg{L}{a}=1.
\]
Multiplying these relations by those which we have just written, one obtains:
\[
\Dleg{EK}{a}=\Dleg{t+\psi s}{a}=1,\quad\Dleg{FL}{a}=\Dleg{t-\psi s}{a}=1.
\]
Since $a$ is a prime number $4n+1$, it is permissible to write the formula
$\Dleg{t-\psi s}{a}=1$ in this other manner: $\Dleg{\psi s-t}{a}=1$. One therefore has, in the case
of $u$ even, $\Dleg{\psi s\pm t}{a}=1$, with either choice of sign.

Let us pass to the case where $u$ is odd. The number $u'=\dfrac{u}{m}$ will likewise be
odd in this case, and since the odd squares $(s\varphi')^2$, $u'^2$ are of the form
$8n+1$, one sees that the binomial $(s\varphi')^2-au'^2$ will be of the form $8n$ or of the form
$8n+4$, according as $a$ is of the form $8n+1$ or of this one: $8n+5$. It is easy
to ascertain that, if $a$ is of the form $8n+1$, one has $\Dleg{K}{a}=1$, $\Dleg{L}{a}=1$.
Indeed, if one puts $K=2^\beta K'$, $2^\beta$ being the highest power of 2 that
divides $K$, $K'$ will be an odd divisor of $(s\varphi')^2-au'^2$ and one has $\Dleg{K'}{a}=1$.
On the other hand, one knows, by a known theorem, that every prime number
$a=8n+1$, is such that $\Dleg{2}{a}=1$. One concludes from this that $\Dleg{2^\beta}{a}=1$, and then
multiplying by $\Dleg{K'}{a}=1$, one obtains $\Dleg{K}{a}=1$. In an entirely
similar manner one proves that one also has $\Dleg{L}{a}=1$. Multiplying these relations by the following:
$\Dleg{E}{a}=1$, $\Dleg{F}{a}=1$, obtained above, one obtains:
\[
\Dleg{EK}{a}=\Dleg{t+\psi s}{a}=1,\quad\Dleg{FL}{a}=\Dleg{t-\psi s}{a}=1.
\]
It is easy to see that these results, which hold when $u$ is odd and
at the same time $a$ is of the form $8n+1$, can be combined in the formula
$\Dleg{\psi s\pm t}{a}=1$, with either choice of sign.

Still taking $u$ odd, suppose that $a$ is of the form $8n+5$.
The product $KL$, which is equivalent to the binomial $(s\varphi')^2-au'^2$, then being of the form
$8n+4$, and the numbers $K$ and $L$ being evidently both even, each%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{116}{IV}{96}\DHead{96}{\footnotesize RESEARCHES ON THE PRIME DIVISORS}}%
\Folio{L0116}{Volume I\enspace / \enspace IV}{contents-a}{\PrintNumber{L0116}{96}}%
of them will be of the form $4n+2$, so that, putting $K=2K'$, $L=2L'$, $K'$
and $L'$ will be odd; and since these latter numbers are moreover divisors
of $(s\varphi')^2-au'^2$, it follows from what was said above, that one has $\Dleg{K'}{a}=1$,
$\Dleg{L'}{a}=1$. But one has, on the other hand, $a$ being of the form $8n+5$,
$\Dleg{2}{a}=-1$. Multiplying by the preceding equalities, one first obtains
$\Dleg{K}{a}=-1$, $\Dleg{L}{a}=-1$, and if one then multiplies by the equalities
$\Dleg{E}{a}=1$, $\Dleg{F}{a}=1$, found above, one has:
\[
\Dleg{EK}{a}=\Dleg{t+\psi s}{a}=-1,\quad\Dleg{FL}{a}=\Dleg{t-\psi s}{a}=-1.
\]
These results, which concern the case where $u$ is odd and the number $a$ is
of the form $8n+5$, are comprised in the double formula:
\[
\Dleg{\psi s\pm t}{a}=-1.
\]
Summing up all that precedes, one obtains this statement:

“If $u$ is even, one has $\Dleg{\psi s\pm t}{a}=1$; if, on the contrary, $u$ is odd, one has
$\Dleg{\psi s\pm t}{a}=(-1)^{\frac{a-1}{4}}$, and either sign may be used in both cases.”

It was seen above $(\vartheta')$ that, when $u$ is even, $a$ is or is not a biquadratic
residue with respect to $p$, according as one has $\Dleg{t}{a}=1$, or $\Dleg{t}{a}=-1$.
On the other hand, it follows from what precedes, that one has, in this same case,
$\Dleg{\psi s\pm t}{a}=1$. One concludes from this that, if $u$ is even, $a$ is or is not a biquadratic
residue with respect to $p$, according as one has:
\[
\Dleg{t}{a}=\Dleg{\psi s\pm t}{a}\quad\text{or}\quad
\Dleg{t}{a}=-\Dleg{\psi s\pm t}{a}.
\]
It was also seen above $(\vartheta')$ that, when $u$ is odd, $a$ is or is not
a biquadratic residue with respect to $p$, according as one has:
\[
\Dleg{t}{a}=(-1)^{\frac{a-1}{4}}\quad\text{or}\quad
\Dleg{t}{a}=-(-1)^{\frac{a-1}{4}}.
\]
On the other hand, the preceding statement shows, that one has, in the case of $u$ odd,
$\Dleg{\psi s\pm t}{a}=(-1)^{\frac{a-1}{4}}$. Comparing these two results, one concludes that, when%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{117}{IV}{97}\DHead{97}{\footnotesize OF A CLASS OF FORMULAE OF THE FOURTH DEGREE.}\DSig{G. Lejeune Dirichlet's Works.}{13}}%
\Folio{L0117}{Volume I\enspace / \enspace IV}{contents-a}{\PrintNumber{L0117}{97}}%
$u$ is odd, $a$ is or is not a biquadratic residue with respect to $p$, according
as one has:
\[
\Dleg{t}{a}=\Dleg{\psi s\pm t}{a}\quad\text{or}\quad
\Dleg{t}{a}=-\Dleg{\psi s\pm t}{a}.
\]
The conclusion being the same in the case of $u$ even and in that of $u$ odd,
one may state this theorem:

“If $a$ is a biquadratic residue with respect to $p$, one has $\Dleg{t}{a}=\Dleg{\psi s\pm t}{a}$;
if, on the contrary, $a$ is not a biquadratic residue with respect to $p$, one has
$\Dleg{t}{a}=-\Dleg{\psi s\pm t}{a}$, and either sign may be used in both cases.”

Since one has $\Dleg{p}{a}=1$, the congruence $\chi^2\equiv p\Dmod{a}$ is solvable and, as is well known, has two roots between $-\frac12a$ and $\frac12a$. Let $\chi$ denote either of these roots. One immediately obtains
from the equation $(\eta')$: $t^2\equiv ps^2\Dmod{a}$, a congruence whose comparison
with the preceding one gives $t^2\equiv\chi^2s^2$, $\pm t\equiv\chi s\Dmod{a}$, the upper sign holding
for one and the lower sign for the other of the two roots of the congruence
$\chi^2\equiv p\Dmod{a}$. If $a$ is a biquadratic residue with respect to $p$, one
has, as was seen just a moment ago, $\Dleg{t}{a}=\Dleg{\psi s\pm t}{a}$. Since we may choose either sign in this formula, we may use the same sign as in the congruence $\pm t\equiv\chi s\Dmod{a}$. If we replace $\pm t$ by
$\chi s$, one obtains:
\[
\Dleg{t}{a}=\Dleg{\psi s+\chi s}{a}=\Dleg{\psi+\chi}{a}\Dleg{s}{a}.
\]
On the other hand, one obtains from the congruence $\pm t\equiv\chi s\Dmod{a}$, recalling
that $a$ is of the form $4n+1$: $\Dleg{t}{a}=\Dleg{\chi}{a}\Dleg{s}{a}$. Multiplying this equation and the preceding one side by side gives $\Dleg{t^2}{a}=\Dleg{\chi}{a}\Dleg{\chi+\psi}{a}\Dleg{s^2}{a}$
or which comes to the same thing: $\Dleg{\chi(\chi+\psi)}{a}=1$, a result which holds when $a$ is
a biquadratic residue with respect to $p$. In the same manner one would find
that, if $a$ is not a biquadratic residue with respect to $p$, one has $\Dleg{\chi(\chi+\psi)}{a}=-1$.

These results apply when $\varphi$ is not divisible by $a$. The case in which $\varphi$ is divisible by $a$ remains. The analysis that applies%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{118}{IV}{98}\DHead{98}{\footnotesize RESEARCHES ON THE PRIME DIVISORS OF A CLASS OF FORMULAE ETC.}}%
\Folio{L0118}{Volume I\enspace / \enspace IV}{contents-a}{\PrintNumber{L0118}{98}}%
to this second case is entirely analogous to the analysis developed in detail above. We therefore give only the conclusion:

“If $\varphi$ is divisible by $a$, $a$ is or is not a biquadratic residue with
respect to $p$, according as $a$ is of the form $8n+1$ or $8n+5$, respectively.”

This result and the preceding one constitute Theorem II stated in
the last paragraph of the preceding memoir.

It has doubtless been observed that the statements of Theorems I and II are
such that only the root $\psi$ of the even square $\psi^2$ obtained by decomposing
$p$ into two squares enters into them. It would be easy to modify these statements so
that they contained only the root $\varphi$ of the odd square. One
would achieve this by following a procedure entirely similar to that which we
have set out in what precedes.

The results $(\delta')$ and $(\vartheta')$, on which we have relied to
establish Theorems I and II, themselves contain infinitely many
interesting theorems analogous to the first of M. \textsc{Gauss}'s theorems. One deduces, for
example, from the statement $(\vartheta')$, on supposing $a=5$ in it:

“Let $p$ be a prime of the form $20n+1$ and write $p=t^2+5u^2$. Then 5 is a biquadratic residue with respect to $p$ if $u$ is even and a biquadratic non-residue if $u$ is odd. If $p$ is instead a prime of the form $20n+9$ and we likewise write $p=t^2+5u^2$, then 5 is a biquadratic residue with respect to $p$ if $u$ is odd and a biquadratic non-residue if $u$ is even.”

The theorems $(\delta')$ and $(\vartheta')$ concern the equations:
\[
t^2-bu^2=ps^2,\quad t^2+au^2=ps^2.
\]
By considerations of the same kind one would find analogous results
concerning the equations $t^2+bu^2=ps^2$, $t^2-au^2=ps^2$.

Treating the first of these equations and then putting, to give
an example, $b=3$, one would obtain this particular theorem:

“Let $p$ be a prime of the form $12n+1$ and write $p=t^2+3u^2$. Then $t$ will be odd. I say that 3 is a biquadratic residue with respect to $p$ if $t$ is of the form $12n\pm1$, and a biquadratic non-residue if $t$ is of the form $12n\pm5$.”
\DRule%
\par\endgroup%
\Needspace{.49\textheight}\bigskip%
\DMarkPage{L0119}{V. New proofs in number theory}%
\begingroup%
\PrintInfo{\DPage{119}{V}{99}\DHead{}{}\DSig{}{13\textsuperscript{*}}}%
\PrintInfo{\DPage{120}{V}{100}\DHead{}{}}%
\Folio{L0119}{Volume I\enspace / \enspace V}{contents-a}{\PrintNumber{L0119}{99}--\PrintNumber{L0120}{100}}%
\begin{center}
{\LARGE NEW PROOFS OF SOME\\
THEOREMS IN NUMBER THEORY.\par}

\smallskip{}
{\footnotesize BY\par}

\smallskip{}
MR. G. LEJEUNE DIRICHLET,\\
{\scriptsize PROF. OF MATH.\par}
\end{center}

\smallskip{}
\DBand{\textls{Crelle}, Journal für die reine und angewandte Mathematik, vol. 3 p. 390---393.}

\vspace{6\baselineskip}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{121}{V}{101}\DHead{}{}}%
\Folio{L0121}{Volume I\enspace / \enspace V}{contents-a}{\PrintNumber{L0121}{101}}%
\begin{center}
{\Large NEW PROOFS OF SOME THEOREMS\\
IN NUMBER THEORY.\par}
\end{center}
\DRule

Of the various proofs of \textsc{Wilson}’s theorem that mathematicians have given over time, the one Mr. \textsc{Gauss} presents in his “\textit{Disquisitiones arithmeticae, art.} 77” is undoubtedly the simplest. It is based on the notion of corresponding numbers (\textit{numeri socii}). By generalizing the definition of corresponding numbers slightly and then proceeding along lines similar to those of Mr. \textsc{Gauss}, we can prove \textsc{Wilson}’s theorem together with two other propositions widely used in number theory. We shall briefly show how.

Let $p$ denote a prime number. \textsc{Euler}, who first used this notion, calls two numbers $m$ and $n$ \textls{corresponding} if both are less than $p$ and their product $mn$ leaves a remainder of one when divided by $p$.

Let us generalize the definition and call two numbers $m$ and $n$ less than $p$ corresponding if their product $mn$ leaves the same remainder as a fixed number $a$, which we assume is not divisible by $p$. With this definition, consider the sequence
\begin{equation*}
\tag*{(1)}
1,\quad 2,\quad 3,\quad \Ddots{3},\quad p-1.
\end{equation*}

It is easy to see that if $m$ denotes any number in this sequence, then $m$ has exactly one corresponding number $n$. This follows immediately because the congruence $my\equiv a\Dmod{p}$, in which neither $m$ nor $a$ is divisible by $p$, always has exactly one root $y$ less than $p$.

It may happen that $n$ equals $m$. In that case $m^2\equiv a\Dmod{p}$, so this is possible only if there is a square%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{122}{V}{102}\DHead{102}{\footnotesize NEW PROOFS}}%
\Folio{L0122}{Volume I\enspace / \enspace V}{contents-a}{\PrintNumber{L0122}{102}}%
leaving the same remainder as $a$, or in other words, only if $a$ is a quadratic residue modulo $p$. Let us now distinguish the two cases, according as $a$ is or is not a quadratic residue modulo $p$, and begin with the latter.

In this case, let $m$ be any of the numbers in (1) and $n$ its corresponding number. Then $mn\equiv a\Dmod{p}$ and $n$ is different from $m$. Removing $m$ and $n$ from the sequence (1) leaves $p-3$ numbers. Let $m'$ be any of these $p-3$ remaining numbers and let $n'$ be its corresponding number. Then $n'$ is different from $m'$ and $m'n'\equiv a\Dmod{p}$. Continuing in this way, we exhaust the sequence (1) and form $\frac{1}{2}(p-1)$ groups, each consisting of two corresponding numbers. Since each number has only one corresponding number, and the two are set aside together, no number already set aside is ever needed to form a new group.

The product of the two numbers in each group leaves the same remainder as $a$, and there are $\frac{1}{2}(p-1)$ groups. Thus the product of all the numbers in these groups, that is, of the numbers in the sequence (1), leaves the same remainder as $a$ raised to the power $\frac{1}{2}(p-1)$. In the case we have just examined, we therefore have
\begin{equation*}
\tag*{(2)}
1\pdot2\pdot3\Ddots{3}(p-1)\equiv a^{\frac{1}{2}(p-1)}\Dmod{p}.
\end{equation*}

We now turn to the second case, in which $a$ is a quadratic residue modulo $p$. In this case there is a square $k^2$ (whose root $k$ may be taken to be $<p$) such that $k^2\equiv a\Dmod{p}$. The number $p-k$ is also less than $p$, and its square leaves the same remainder as $a$ when divided by $p$. Once $k$ and $p-k$ are removed from the sequence (1), no number $x$ remains with $x^2\equiv a\Dmod{p}$. Indeed, if one of the remaining numbers satisfied this condition, $x^2-k^2=(x+k)(x-k)$ would be divisible by $p$. One of the factors $x+k$, $x-k$ would then also have to be divisible by it. This is clearly impossible, since $x$ is less than $p$ and distinct from $k$ and $p-k$. --- As in the case already examined, the $p-3$ numbers left in the sequence (1) after removing $k$ and $p-k$ correspond in pairs. Hence, as before, their product leaves the same remainder as $a^{\frac{1}{2}(p-3)}$. It follows that the product of all the numbers in the sequence (1) leaves the same remainder%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{123}{V}{103}\DHead{103}{\footnotesize OF SOME THEOREMS IN NUMBER THEORY.}}%
\Folio{L0123}{Volume I\enspace / \enspace V}{contents-a}{\PrintNumber{L0123}{103}}%
as $a^{\frac{1}{2}(p-3)}k(p-k)$. Since we have already seen that $k(p-k)\equiv-k^2\equiv-a\Dmod{p}$, we obtain
\[
1\pdot2\pdot3\Ddots{3}(p-1)\equiv-a^{\frac{1}{2}(p-1)}\Dmod{p}.
\]
We can combine this result and the one obtained above in the following formula
\begin{equation*}
\tag*{(3)}
1\pdot2\pdot3\Ddots{3}(p-1)\equiv\mp a^{\frac{1}{2}(p-1)}\Dmod{p},
\end{equation*}
where the upper or lower sign is to be taken according as $a$ is or is not a quadratic residue modulo $p$. If we put $a=1$, the upper sign applies, since one is a square and hence a quadratic residue modulo any number. We therefore have
\[
1\pdot2\pdot3\Ddots{3}(p-1)\equiv-1\Dmod{p},
\]
which is the congruence that constitutes \textsc{Wilson}’s theorem.

Replace the left-hand side of formula (3) by the number $-1$, which, as we have just seen, differs from it only by a multiple of $p$. Then reverse the signs on both sides to obtain
\[
a^{\frac{1}{2}(p-1)}\equiv\pm1\Dmod{p},
\]
where we take the sign $+$ or the sign $-$ according as $a$ is or is not a quadratic residue modulo $p$. The theorem expressed by this formula was discovered by \textsc{Euler} and is of great importance in the theory of residues. --- Squaring both sides of the last congruence removes the double sign. We thus find
\[
a^{p-1}\equiv1\Dmod{p},
\]
which is \textsc{Fermat}’s theorem.

This last theorem can be proved very simply as follows, without using any of the preceding results.

With $a$ and $p$ as before, consider the following $p-1$ multiples of $a$
\[
a,\quad 2a,\quad 3a,\quad \Ddots{3},\quad (p-1)a.
\]

It is easy to see that no two of these numbers can leave the same remainder when divided by $p$. For if the remainders for the multiples $ma$ and $na$ were equal, $ma-na=(m-n)a$ would be divisible by $p$. This is impossible, since $a$ is not divisible by $p$ and $m-n$ is $<p$ and cannot%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{124}{V}{104}\DHead{104}{\footnotesize NEW PROOFS OF SOME THEOREMS IN NUMBER THEORY.}}%
\Folio{L0124}{Volume I\enspace / \enspace V}{contents-a}{\PrintNumber{L0124}{104}}%
be zero. If we divide by $p$ each of the $p-1$ multiples of $a$, all the resulting remainders are distinct, and it is easy to see that none can be zero. They must therefore coincide, regardless of order, with the numbers in the sequence $1,\ 2,\ 3,\ \Ddots{3},\ p-1$. It follows that the product of the $p-1$ multiples of $a$ must leave the same remainder as the product $1\pdot2\pdot3\Ddots{3}(p-1)$.

The difference of these products is therefore a multiple of $p$. Since this difference can easily be written in the form
\[
(a^{p-1}-1)(1\pdot2\pdot3\Ddots{3}(p-1))
\]
and $1\pdot2\pdot3\Ddots{3}(p-1)$ is not divisible by $p$, we conclude that $a^{p-1}-1$ is a multiple of $p$, or equivalently that $a^{p-1}$ leaves a remainder of one when divided by $p$.

\DRule%
\par\endgroup%
\Needspace{.49\textheight}\bigskip%
\DMarkPage{L0125}{VI. Indeterminate analysis}%
\begingroup%
\PrintInfo{\DPage{125}{VI}{105}\DHead{}{}\DSig{G. Lejeune Dirichlet’s Works.}{14}}%
\PrintInfo{\DPage{126}{VI}{106}\DHead{}{}}%
\Folio{L0125}{Volume I\enspace / \enspace VI}{contents-a}{\PrintNumber{L0125}{105}--\PrintNumber{L0126}{106}}%
\begin{center}
{\LARGE A QUESTION IN INDETERMINATE ANALYSIS.}

\smallskip{}
{\footnotesize BY}

\smallskip{}
{\large MR. G. LEJEUNE DIRICHLET,}\\
{\scriptsize PROF. OF MATH.}
\end{center}

\smallskip{}
\DBand{\textls{Crelle}, Journal für die reine und angewandte Mathematik, vol.~3 p.~407---408.}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{127}{VI}{107}\DHead{}{}\DSig{}{14\textsuperscript{*}}}%
\Folio{L0127}{Volume I\enspace / \enspace VI}{contents-a}{\PrintNumber{L0127}{107}}%
\begin{center}
{\large A QUESTION IN INDETERMINATE ANALYSIS.}
\end{center}
\DRule

Let $p$ denote an odd prime. By \textsc{Wilson}’s theorem, the product $1\pdot2\pdot3\Ddots{3}(p-1)$, increased by one, is divisible by $p$. We may substitute for this product the one obtained by replacing its last $\frac{1}{2}(p-1)$ factors
\[p-1,\quad p-2,\quad \Ddots{3},\quad \tfrac{1}{2}(p+1),\]
by the numbers
\[-1,\quad -2,\quad \Ddots{3},\quad -\tfrac{1}{2}(p-1),\]
each of which is $p$ less than the corresponding original factor. Thus the expression
\[\pm[1\pdot2\pdot3\Ddots{3}\tfrac{1}{2}(p-1)]^2+1,\]
in which the upper or lower sign is taken according as $\frac{1}{2}(p-1)$ is even or odd, is always a multiple of $p$. Now $\frac{1}{2}(p-1)$ is even or odd according as $p$ is of the form $4n+1$ or $4n+3$. Thus, for every prime $p=4n+1$,
\[[1\pdot2\pdot3\Ddots{3}\tfrac{1}{2}(p-1)]^2+1\]
is a multiple of $p$, and for every prime $p=4n+3$,
\[-[1\pdot2\pdot3\Ddots{3}\tfrac{1}{2}(p-1)]^2+1,\]
or, equivalently,
\[[1\pdot2\pdot3\Ddots{3}\tfrac{1}{2}(p-1)]^2-1\]
is a multiple of $p$.

These two corollaries of \textsc{Wilson}’s theorem are due to \textsc{Lagrange}, who stated them in the fine memoir in which he gave the first proof of that theorem. The second corollary raises a question that we venture to put to mathematicians working in number theory.

The difference
\[[1\pdot2\pdot3\Ddots{3}\tfrac{1}{2}(p-1)]^2-1\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{128}{VI}{108}\DHead{108}{\footnotesize A QUESTION IN INDETERMINATE ANALYSIS.}}%
\Folio{L0128}{Volume I\enspace / \enspace VI}{contents-a}{\PrintNumber{L0128}{108}}%
\noindent is divisible by $p$ (where $p$ denotes a prime of the form $4n+3$), and this difference can be written as the product of the two factors
\[1\pdot2\pdot3\Ddots{3}\tfrac{1}{2}(p-1)+1,\qquad 1\pdot2\pdot3\Ddots{3}\tfrac{1}{2}(p-1)-1,\]
so the expression
\[1\pdot2\pdot3\Ddots{3}\tfrac{1}{2}(p-1)\pm1\]
is a multiple of $p$ when the appropriate sign is chosen. We seek a rule for determining the appropriate sign without having to use successive multiplications to find the remainder obtained on dividing the product $1\pdot2\pdot3\Ddots{3}\frac{1}{2}(p-1)$ by $p$. It is easy to see that the question amounts to deciding whether or not $1\pdot2\pdot3\Ddots{3}\frac{1}{2}(p-1)$ is a quadratic residue modulo $p$.

\DRule%
\par\endgroup%
\Needspace{.49\textheight}\bigskip%
\DMarkPage{L0129}{VII. Definite integrals}%
\begingroup%
\PrintInfo{\DPage{129}{VII}{109}\DHead{}{}}%
\PrintInfo{\DPage{130}{VII}{110}\DHead{}{}}%
\Folio{L0129}{Volume I\enspace / \enspace VII}{contents-a}{\PrintNumber{L0129}{109}--\PrintNumber{L0130}{110}}%
\begin{center}
{\LARGE NOTE ON DEFINITE INTEGRALS.}

\smallskip{}
{\small BY}

\smallskip{}
{\large MR. G. LEJEUNE DIRICHLET,}\\
{\scriptsize PROF. OF MATH.}
\end{center}

\smallskip{}
\DBand{\textls{Crelle}, Journal für die reine und angewandte Mathematik, vol.~4 pp.~94---98.}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{131}{VII}{111}\DHead{}{}}%
\Folio{L0131}{Volume I\enspace / \enspace VII}{contents-a}{\PrintNumber{L0131}{111}}%
\begin{center}
\large NOTE ON DEFINITE INTEGRALS.
\end{center}
\DRule[.12\linewidth]

Although most of the integrals considered in this note are among those whose values Messrs. \textsc{Poisson} and \textsc{Cauchy} and other scholars have recently determined, I hope that this new way of obtaining them will interest mathematicians by its extreme simplicity. The procedure I use rests on the familiar property of double integrals, that their value is independent of the order in which the integrations are carried out. It extends the method that Messrs. \textsc{Laplace} and \textsc{Poisson} used to such good effect in the theory of definite integrals. The method owes its chief importance to the ingenious applications made by the mathematicians just named. Justice requires, however, that we credit \textsc{Euler} with the first idea of using this property of double integrals to evaluate simple definite integrals\DMark{*)}\PrintNote{L0131-1}{111}{\DMark{*)}\, \textit{Novi Comment. acad. Petrop. vol. XVI.}}.

\DRule

Let $k$ and $m$ be two positive constants, and adopt Mr. \textsc{Legendre}'s notation. Then the simple change from $ky$ to $y$ gives:
\begin{equation*}
\tag*{(1)}
\int e^{-ky}y^{m-1}dy=\frac{\int e^{-y}y^{m-1}dy}{k^m}=\frac{\varGamma(m)}{k^m},
\end{equation*}
the limits being zero and positive infinity. By induction, \textsc{Euler} was led to replace the real constant $k$ by a quantity of the form $k+\theta\sqrt{-1}$, with the real part still positive, since otherwise the integral would become infinite. In this way he obtained the following equation:
\[
\int_0^\infty e^{-(k+\theta\sqrt{-1})y}y^{m-1}dy=\frac{\varGamma(m)}{(k+\theta\sqrt{-1})^m},
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{132}{VII}{112}\DHead{112}{\footnotesize NOTE ON DEFINITE INTEGRALS.}}%
\Folio{L0132}{Volume I\enspace / \enspace VII}{contents-a}{\PrintNumber{L0132}{112}}%
\noindent which has since been verified by Mr. \textsc{Poisson}\DMark{*)}\PrintNote{L0132-1}{112}{\DMark{*)}\, To avoid any ambiguity, it is useful to specify the meaning of several symbols. The letters $k$ and $\theta$ denote two real quantities, the first also positive. The notation $l(k+\theta\sqrt{-1})$ will stand for the expression $l(r)+\varphi\sqrt{-1}$, where $r$ is the positive quantity $\sqrt{(k^2+\theta^2)}$ and $\varphi$ is the arc between $-\frac{\pi}{2}$ and $\frac{\pi}{2}$ determined by the equation $\mathrm{tg}\,\varphi=\frac{\theta}{k}$. Under the same assumptions, with $q$ denoting any real or nonreal quantity, $(k+\theta\sqrt{-1})^q$ will mean the quantity $e^{ql(k+\theta\sqrt{-1})}=e^{ql(r)+q\varphi\sqrt{-1}}$. Verification of equation (2) shows that the equation holds only if the notation $(k+\theta\sqrt{-1})^{-p}$ is understood in the sense I have just defined.}. The preceding equation holds for positive real values of $m$ and continues to hold even when $m$ is nonreal, provided the real part of $m$ is positive. This is readily shown by the same procedure used to verify it for real $m$. Thus if we let $p$ denote a quantity subject only to the restriction that its real part be positive, we have:
\begin{equation*}
\tag*{(2)}
\int_0^\infty e^{-(k+\theta\sqrt{-1})y}y^{p-1}dy=\frac{\varGamma(p)}{(k+\theta\sqrt{-1})^p}.
\end{equation*}
In this last formula replace the arbitrary real quantity $\theta$ by $x+l$, with $x$ and $l$ arbitrary real quantities, and then write simply $k$ in place of $k+l\sqrt{-1}$. This gives:
\begin{equation*}
\tag*{(3)}
\int_0^\infty e^{-(k+x\sqrt{-1})y}y^{p-1}dy=\frac{\varGamma(p)}{(k+x\sqrt{-1})^p},
\end{equation*}
where $x$ denotes a real quantity and $k$ and $p$ are two quantities whose real parts must be positive.

Besides the preceding formula, we shall need another one, which we owe to Mr. \textsc{Laplace}. With $\alpha$ a positive real constant and $b$ a quantity whose real part must be positive, the formula is:
\[
\int_{-\infty}^{\infty}\frac{b^2+x^2}{\cos\alpha x}dx=\frac{\pi}{b}e^{-\alpha b}.
\]
We shall write it in a slightly different way by replacing $\cos\alpha x$ by $e^{-\alpha x\sqrt{-1}}$. This is permissible because the integral $\int_{-\infty}^{\infty}\frac{b^2+x^2}{\sin\alpha x}dx$, made up of elements that are equal in pairs but have opposite signs, is evidently zero. We%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{133}{VII}{113}\DHead{113}{\footnotesize NOTE ON DEFINITE INTEGRALS.}\DSig{G. Lejeune Dirichlet’s Works.}{15}}%
\Folio{L0133}{Volume I\enspace / \enspace VII}{contents-a}{\PrintNumber{L0133}{113}}%
therefore have:
\begin{equation*}
\tag*{(4)}
\int_{-\infty}^{\infty}\frac{e^{-\alpha x\sqrt{-1}}}{b^2+x^2}dx=\frac{\pi}{b}e^{-b\alpha}.
\end{equation*}

Since equation (3) holds for all real values of $x$, its two sides can be integrated with respect to this quantity between any limits after multiplying them by $dx$ and by any function of $x$. If we multiply both sides by $\frac{e^{-cx\sqrt{-1}}}{b^2+x^2}dx$ (with $c$ real and positive and $b$ retaining its previous meaning) and then integrate from $x=-\infty$ to $x=\infty$, we obtain:
\[
\int_0^\infty e^{-ky}y^{p-1}\left(\int_{-\infty}^{\infty}\frac{e^{-(c+y)x\sqrt{-1}}}{b^2+x^2}dx\right)dy=\varGamma(p)\int_{-\infty}^{\infty}\frac{e^{-cx\sqrt{-1}}}{(k+x\sqrt{-1})^p}\cdot\frac{dx}{b^2+x^2}.
\]
Since $c+y$ is positive (as $y$ takes only positive values in the integration with respect to that variable), formula (4) gives:
\[
\int_{-\infty}^{\infty}\frac{e^{-(c+y)x\sqrt{-1}}}{b^2+x^2}dx=\frac{\pi}{b}e^{-bc}e^{-by}.
\]
Substituting this value on the left reduces that side to the quantity:
\[
\frac{\pi e^{-bc}}{b}\int_0^\infty e^{-(b+k)y}y^{p-1}dy,
\]
or, equivalently by equation (2), since the real part of $b+k$ is evidently positive:
\[
\frac{\pi\varGamma(p)e^{-bc}}{b(b+k)^p}.
\]
Equating this quantity to the right-hand side and cancelling the factor $\varGamma(p)$ common to both sides, we finally obtain:
\begin{equation*}
\tag*{(5)}
\int_{-\infty}^{\infty}\frac{e^{-cx\sqrt{-1}}}{(k+x\sqrt{-1})^p}\cdot\frac{dx}{b^2+x^2}=\frac{\pi e^{-bc}}{b(b+k)^p}.
\end{equation*}
By specializing the constants in this formula, we obtain all those considered in the memoir on definite integrals that Mr. \textsc{Poisson} published in the 18\textsuperscript{th} issue of the Journal de l’École Polytechnique.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{134}{VII}{114}\DHead{114}{\footnotesize NOTE ON DEFINITE INTEGRALS.}}%
\Folio{L0134}{Volume I\enspace / \enspace VII}{contents-a}{\PrintNumber{L0134}{114}}%
I now put primes on the letters $k$ and $p$ in equation (3), multiply both sides by the quantity under the $\int$ sign in formula (5), and then integrate them from $x=-\infty$ to $x=\infty$.

The double integration is carried out in the same way as for equation (5), with the sole difference that equation (5) now takes the place of formula (4) in the calculation.

The calculation gives:
\[
\int_{-\infty}^{\infty}\frac{e^{-cx\sqrt{-1}}}{b^2+x^2}\cdot\frac{1}{(k+x\sqrt{-1})^p}\cdot\frac{1}{(k'+x\sqrt{-1})^{p'}}\,dx=\frac{\pi e^{-bc}}{b}\cdot\frac{1}{(b+k)^p}\cdot\frac{1}{(b+k')^{p'}}.
\]
By continuing in this way, we arrive at the formula:
\begin{equation*}
\tag*{(6)}
\left\{
\begin{aligned}
&\int_{-\infty}^{\infty}\frac{e^{-cx\sqrt{-1}}}{b^2+x^2}\cdot\frac{1}{(k+x\sqrt{-1})^p}\cdot\frac{1}{(k'+x\sqrt{-1})^{p'}}\cdot\frac{1}{(k''+x\sqrt{-1})^{p''}}\Dcdots{3}\,dx\\
&\qquad\qquad=\frac{\pi e^{-bc}}{b}\cdot\frac{1}{(b+k)^p}\cdot\frac{1}{(b+k')^{p'}}\cdot\frac{1}{(b+k'')^{p''}}\Dcdots{3}
\end{aligned}
\right.
\end{equation*}
in which the factors:
\[
\frac{1}{(k+x\sqrt{-1})^p},\quad\frac{1}{(k'+x\sqrt{-1})^{p'}},\quad\frac{1}{(k''+x\sqrt{-1})^{p''}},\quad\Ddots{3}
\]
are arbitrary in number. Recall that $c$ denotes a positive quantity and that $b$, $k$, $p$, $k'$, $p'$, $k''$, $p''$, \Ddots{3} are also positive, or at least their real parts are.

Formula (6) has a great many consequences. I shall mention just one.

Let $h$ be a positive quantity greater than unity, or a nonreal quantity with such a real part, and let $x$ be any real quantity. The real part of $l(h+x\sqrt{-1})$ will be positive\DMark{*)}\PrintNote{L0134-1}{114}{\DMark{*)}\, Let $h=m+n\sqrt{-1}$, with $m$ and $n$ real and $m$ also positive and ${}>1$. The real part of $l(h+x\sqrt{-1})$, or equivalently of $l[m+(n+x)\sqrt{-1}]$, will be $\frac{1}{2}l[m^2+(n+x)^2]$. This value is always positive because $m^2+(n+x)^2$ can never fall below the positive quantity $m^2$, much less below unity, since $m$ is ${}>1$.}. We can therefore put the logarithm in place of $k+\theta\sqrt{-1}$ in formula (2). If we also replace $p$ by $q$ (where $q$ is a quantity of the same kind, that is, subject to the same restrictions as $p$), we obtain:%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{135}{VII}{115}\DHead{115}{\footnotesize NOTE ON DEFINITE INTEGRALS.}\DSig{}{15\textsuperscript{*}}}%
\Folio{L0135}{Volume I\enspace / \enspace VII}{contents-a}{\PrintNumber{L0135}{115}}%
\begin{equation*}
\tag*{(7)}
\int_0^{\infty}e^{-yl(h+x\sqrt{-1})}y^{q-1}\,dy=\frac{\varGamma(q)}{[l(h+x\sqrt{-1})]^q},
\end{equation*}
or, writing simply $\dfrac{1}{(h+x\sqrt{-1})^y}$ in place of $e^{-yl(h+x\sqrt{-1})}$:
\[
\int_0^{\infty}\frac{y^{q-1}}{(h+x\sqrt{-1})^y}\,dy=\frac{\varGamma(q)}{[l(h+x\sqrt{-1})]^q}.
\]
I multiply both sides of this last equation by the quantity under the $\int$ sign in equation (6) and then integrate them from $x=-\infty$ to $x=\infty$:
\begin{align*}
&\int_0^{\infty}y^{q-1}dy\left(\int_{-\infty}^{\infty}\frac{e^{-cx\sqrt{-1}}}{b^2+x^2}\cdot\frac{1}{(h+x\sqrt{-1})^y}\cdot\frac{1}{(k+x\sqrt{-1})^p}\cdot\frac{1}{(k'+x\sqrt{-1})^{p'}}\Dcdots{3}dx\right)\\
&\qquad=\varGamma(q)\int_{-\infty}^{\infty}\frac{e^{-cx\sqrt{-1}}}{b^2+x^2}\left(\frac{1}{(k+x\sqrt{-1})^p}\cdot\frac{1}{(k'+x\sqrt{-1})^{p'}}\Dcdots{3}\right)\frac{dx}{[l(h+x\sqrt{-1})]^q}.
\end{align*}
The integral with respect to $x$ on the left can be obtained from formula (6), since $y$ is positive. Carrying out that integration reduces the left-hand side to:
\[
\frac{\pi e^{-bc}}{b}\cdot\frac{1}{(b+k)^p}\cdot\frac{1}{(b+k')^{p'}}\cdot\frac{1}{(b+k'')^{p''}}\Dcdots{3}\int_0^{\infty}\frac{y^{q-1}}{(b+h)^y}\,dy.
\]
If in this quantity we substitute for the integral its value:
\[
\frac{\varGamma(q)}{[l(b+h)]^q},
\]
then equate the quantity to the right-hand side of the preceding equation and cancel the common factor $\varGamma(q)$, we obtain:
\begin{equation*}
\tag*{(8)}
\left\{
\begin{aligned}
&\int_{-\infty}^{\infty}\frac{e^{-cx\sqrt{-1}}}{b^2+x^2}\left(\frac{1}{(k+x\sqrt{-1})^p}\cdot\frac{1}{(k'+x\sqrt{-1})^{p'}}\Dcdots{3}\right)\frac{dx}{[l(h+x\sqrt{-1})]^q}\\
&\qquad\qquad=\frac{\pi e^{-bc}}{b}\left(\frac{1}{(b+k)^p}\cdot\frac{1}{(b+k')^{p'}}\Dcdots{3}\right)\frac{1}{[l(b+h)]^q}.
\end{aligned}
\right.
\end{equation*}
If we put primes on the letters $h$ and $q$ in formula (7), multiply both sides by the quantity under the $\int$ sign in equation (8), and then integrate them from $x=-\infty$ to $x=\infty$, we obtain a formula like (8) with two factors under the $\int$ sign of the form:
\[
\frac{1}{[l(h+x\sqrt{-1})]^q},\quad\frac{1}{[l(h'+x\sqrt{-1})]^{q'}}.
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{136}{VII}{116}\DHead{116}{\footnotesize NOTE ON DEFINITE INTEGRALS.}}%
\Folio{L0136}{Volume I\enspace / \enspace VII}{contents-a}{\PrintNumber{L0136}{116}}%
\noindent In this way we can introduce any number of such factors, obtaining the formula
\begingroup\small
\begin{equation*}
\tag*{(9)}
\left\{
\begin{aligned}
&\int_{-\infty}^{\infty}\frac{e^{-cx\sqrt{-1}}}{b^2+x^2}\left(\frac{1}{(k+x\sqrt{-1})^p}\cdot\frac{1}{(k'+x\sqrt{-1})^{p'}}\Dcdots{3}\right)\left(\frac{1}{[l(h+x\sqrt{-1})]^q}\cdot\frac{1}{[l(h'+x\sqrt{-1})]^{q'}}\Dcdots{3}\right)dx\\
&\qquad\qquad=\frac{\pi e^{-bc}}{b}\left(\frac{1}{(b+k)^p}\cdot\frac{1}{(b+k')^{p'}}\Dcdots{3}\right)\left(\frac{1}{[l(b+h)]^q}\cdot\frac{1}{[l(b+h')]^{q'}}\Dcdots{3}\right)
\end{aligned}
\right.
\end{equation*}
\endgroup
in which $c$ is assumed positive, the real parts of the quantities $b$, $k$, $k'$, $k''$, \Ddots{3}, $p$, $p'$, $p''$, \Ddots{3}, $q$, $q'$, $q''$, \Ddots{3}, $h$, $h'$, $h''$, \Ddots{3} are likewise assumed positive, and the real parts of the quantities in the last series $h$, $h'$, $h''$, \Ddots{3} are further assumed greater than unity.

\DRule%
\par\endgroup%
\Needspace{.49\textheight}\bigskip%
\DMarkPage{L0137}{VIII. Convergence of trigonometric series}%
\begingroup%
\PrintInfo{\DPage{137}{VIII}{117}\DHead{}{}}%
\PrintInfo{\DPage{138}{VIII}{118}\DHead{}{}}%
\Folio{L0137}{Volume I\enspace / \enspace VIII}{contents-a}{\PrintNumber{L0137}{117}--\PrintNumber{L0138}{118}}%
\begin{center}
{\Large\textbf{ON THE CONVERGENCE OF TRIGONOMETRIC SERIES USED TO REPRESENT AN ARBITRARY FUNCTION BETWEEN GIVEN LIMITS.}}
\end{center}

\begin{center}
{\small BY}
\end{center}

\begin{center}
{\large MR. G. LEJEUNE DIRICHLET,}\\
{\scriptsize PROF. OF MATH.}
\end{center}

\DBand{\textls{Crelle}, Journal für die reine und angewandte Mathematik, vol. 4 pp. 157---169.}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{139}{VIII}{119}\DHead{}{}}%
\Folio{L0139}{Volume I\enspace / \enspace VIII}{contents-a}{\PrintNumber{L0139}{119}}%
\begin{center}
\textbf{ON THE CONVERGENCE OF TRIGONOMETRIC SERIES USED TO REPRESENT AN ARBITRARY FUNCTION BETWEEN GIVEN LIMITS.}
\end{center}

\DRule

The series of sines and cosines by which an arbitrary function can be represented in a given interval have, among other remarkable properties, that of convergence. This property had not escaped the illustrious mathematician who opened a new field for the applications of analysis by introducing this way of expressing arbitrary functions. It is stated in the memoir containing his first investigations on heat. Yet no one, to my knowledge, has so far given a general proof. I know of only one work on the subject, by Mr. \textsc{Cauchy}, in the Mémoires de l’Académie des sciences de Paris for 1823. Its author himself acknowledges that his proof fails for certain functions for which convergence is nevertheless indisputable. A careful examination of the cited memoir has led me to believe that the proof given there is insufficient even in the cases to which the author thinks it applies. Before proceeding to the subject, I shall briefly state the objections to which Mr. \textsc{Cauchy}'s proof seems open to me. The procedure that this celebrated mathematician follows requires us to consider the values taken by the function $\varphi(x)$ to be expanded when the variable $x$ is replaced by a quantity of the form $u+v\sqrt{-1}$. The consideration of these values seems foreign to the question. It is also unclear how to interpret the result of such a substitution when the function involved cannot be expressed by an analytic formula. I put forward this objection with all the more confidence because the author seems to share my opinion on this point. In several of his works he insists on the need to define%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{140}{VIII}{120}\DHead{120}{\footnotesize ON THE CONVERGENCE OF TRIGONOMETRIC SERIES.}}%
\Folio{L0140}{Volume I\enspace / \enspace VIII}{contents-a}{\PrintNumber{L0140}{120}}%
precisely the meaning attached to such a substitution, even when it is made in a function governed by a regular analytic law. In particular, the memoir he published in the 19\textsuperscript{th} issue of the Journal de l’École Polytechnique, pp. 567 ff., contains remarks on the difficulties that arise when imaginary quantities appear under the signs of arbitrary functions. Whatever one makes of this first observation, Mr. \textsc{Cauchy}'s proof is open to a further objection that seems to leave no doubt about its insufficiency. By considering imaginary quantities, the author obtains a result about how the terms of the series decrease. This result is far from proving that those terms form a convergent series. It can be stated as follows, assuming the interval under consideration extends from zero to $2\pi$.

“The ratio of the term of rank $n$ to the quantity $A\frac{\sin nx}{n}$ (where $A$ denotes a fixed constant depending on the values of the function at the endpoints) differs from positive unity by a quantity that decreases indefinitely as $n$ grows.”

From this result, and from the convergence of the series whose general term is $A\frac{\sin nx}{n}$, the author concludes that the general trigonometric series also converges. But this conclusion is unwarranted, for it is easy to see that, at least when the terms do not all have the same sign, as is the case here, one series can converge and the other diverge even though the ratio of corresponding terms comes as close as desired to positive unity at sufficiently high ranks.

A very simple example is furnished by two series, one having general term $\frac{(-1)^n}{\sqrt{n}}$, the other $\frac{(-1)^n}{\sqrt{n}}\left(1+\frac{(-1)^n}{\sqrt{n}}\right)\cdot$ The first of these series converges. The second diverges, for subtracting it from the first gives the divergent series:
\[
-1-\tfrac{1}{2}-\tfrac{1}{3}-\tfrac{1}{4}-\tfrac{1}{5}-\text{ etc.}
\]
and yet the ratio of corresponding terms, which is $1\pm\frac{1}{\sqrt{n}}$, tends to unity as $n$ grows.

I shall now turn to the subject itself and begin with the simplest cases, to which all the others can be reduced. Let%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{141}{VIII}{121}\DHead{121}{\footnotesize ON THE CONVERGENCE OF TRIGONOMETRIC SERIES.}\DSig{G. Lejeune Dirichlet’s Works.}{16}}%
\Folio{L0141}{Volume I\enspace / \enspace VIII}{contents-a}{\PrintNumber{L0141}{121}}%
$h$ be a positive number less than or at most equal to $\frac{\pi}{2}$, and let $f(\beta)$ be a function of $\beta$ that is continuous between the limits 0 and $h$. By this I mean a function with a finite and definite value for every value of $\beta$ between 0 and $h$, and such that the difference $f(\beta+\varepsilon)-f(\beta)$ becomes indefinitely small as $\varepsilon$ becomes smaller and smaller. Suppose further that the function stays positive between the limits 0 and $h$ and decreases continually from 0 to $h$, so that if $p$ and $q$ denote two numbers between 0 and $h$, then $f(p)-f(q)$ always has the opposite sign to $p-q$. Consider the integral:
\begin{equation*}
\tag*{(1)}
\int_0^h\frac{\sin i\beta}{\sin\beta}f(\beta)d\beta
\end{equation*}
in which $\imath$ is a positive quantity, and let us see what becomes of the integral as $\imath$ increases. To this end, split it into several integrals, the first taken from $\beta=0$ to $\beta=\frac{\pi}{i}$, the second from $\beta=\frac{\pi}{i}$ to $\beta=\frac{2\pi}{i}$, and so on. The penultimate integral has limits $(r-1)\frac{\pi}{i}$ and $\frac{r\pi}{i}$, and the last has limits $\frac{r\pi}{i}$ and $h$, where $\frac{r\pi}{i}$ denotes the greatest multiple of $\frac{\pi}{i}$ contained in $h$. It is easy to see that these new integrals, of which there are $r+1$, are alternately positive and negative, since the function under the integral sign is evidently positive between the limits of the first, negative between the limits of the second, and so on. It is just as easy to see that each has smaller absolute value than the one before it. With $\nu$ denoting an integer $<r$, the expressions:
\[
\int_{(\nu-1)\frac{\pi}{i}}^{\frac{\nu\pi}{i}}\frac{\sin i\beta}{\sin\beta}f(\beta)d\beta\quad\text{and}\quad\int_{\frac{\nu\pi}{i}}^{(\nu+1)\frac{\pi}{i}}\frac{\sin i\beta}{\sin\beta}f(\beta)d\beta
\]
represent two successive integrals. In the second, replace $\beta$ by $\frac{\pi}{i}+\beta$. It then becomes:
\[
\int_{(\nu-1)\frac{\pi}{i}}^{\frac{\nu\pi}{i}}\frac{\sin(i\beta+\pi)}{\sin\left(\beta+\frac{\pi}{i}\right)}f\left(\beta+\frac{\pi}{i}\right)d\beta
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{142}{VIII}{122}\DHead{122}{\footnotesize ON THE CONVERGENCE OF TRIGONOMETRIC SERIES.}}%
\Folio{L0142}{Volume I\enspace / \enspace VIII}{contents-a}{\PrintNumber{L0142}{122}}%
\noindent or, equivalently:
\[
-\int_{(\nu-1)\frac{\pi}{i}}^{\frac{\nu\pi}{i}}\frac{\sin i\beta}{\sin\left(\beta+\frac{\pi}{i}\right)}f\left(\beta+\frac{\pi}{i}\right)d\beta.
\]
The two integrals to be compared now have the same limits, so we readily see that the second is smaller in absolute value than the first. Indeed, the assumption about the function $f(\beta)$ gives:
\[
f\left(\frac{\pi}{i}+\beta\right)<f(\beta),
\]
and on the other hand:
\[
\sin\left(\frac{\pi}{i}+\beta\right)>\sin\beta,
\]
since both arcs $\beta$ and $\frac{\pi}{i}+\beta$ are less than $\frac{\pi}{2}$. This yields the inequality:
\[
\frac{f(\beta)}{\sin\beta}>\frac{f\left(\beta+\frac{\pi}{i}\right)}{\sin\left(\beta+\frac{\pi}{i}\right)},
\]
which holds for all values of $\beta$ between the limits $(\nu-1)\frac{\pi}{i}$ and $\frac{\nu\pi}{i}$, and therefore shows that each integral is greater than the next in absolute value, as we said. This holds a fortiori when we compare the penultimate integral to the last, since the difference between the limits $\frac{r\pi}{i}$ and $h$ of the last is less than $\frac{\pi}{i}$, the common difference between the limits of all the others.

Let us now examine more closely the integral of rank $\nu$, namely:
\[
\int_{(\nu-1)\frac{\pi}{i}}^{\frac{\nu\pi}{i}}\frac{\sin i\beta}{\sin\beta}f(\beta)d\beta.
\]

Since the function of $\beta$ under the $\int$ sign is the product of the factors $\frac{\sin i\beta}{\sin\beta}$ and $f(\beta)$, each of which is a continuous function of%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{143}{VIII}{123}\DHead{123}{\footnotesize ON THE CONVERGENCE OF TRIGONOMETRIC SERIES.}\DSig{}{16\textsuperscript{*}}}%
\Folio{L0143}{Volume I\enspace / \enspace VIII}{contents-a}{\PrintNumber{L0143}{123}}%
$\beta$ between the limits of integration, and since the first factor keeps the same sign throughout those limits, a well-known theorem implies that the integral under consideration equals the integral of the first factor multiplied by a quantity between the greatest and least values of the other factor. Since the second factor decreases from the first limit to the second, the quantity in question lies between $f\left(\frac{(\nu-1)\pi}{i}\right)$ and $f\left(\frac{\nu\pi}{i}\right)\cdot$ Denoting it by $\varrho_\nu$, we can write our integral as:
\[\varrho_\nu\int_{(\nu-1)\frac{\pi}{i}}^{\frac{\nu\pi}{i}}\frac{\sin i\beta}{\sin\beta}\,d\beta.\]

The integral still present in this expression depends on both $\nu$ and $i$. It is positive or negative according as $\nu-1$ is even or odd. From now on we denote its absolute value by $K_\nu$. We shall soon need to know the limit of the integral as, with $\nu$ fixed, $i$ grows larger and larger. To find this limit, replace $\beta$ by $\frac{\gamma}{i}$, with $\gamma$ a new variable. We thus have:
\[\int_{(\nu-1)\pi}^{\nu\pi}\frac{\sin\gamma}{i\sin\left(\frac{\gamma}{i}\right)}\,d\gamma.\]
In this form, it evidently converges to the limit:
\[\int_{(\nu-1)\pi}^{\nu\pi}\frac{\sin\gamma}{\gamma}\,d\gamma,\]
whose absolute value we denote for brevity by $k_\nu$.

We know that the integral $\int_0^\infty\frac{\sin\gamma}{\gamma}\,d\gamma$ has a finite value equal to $\frac{\pi}{2}\cdot$ This integral can be split into infinitely many others, the first taken from $\gamma=0$ to $\gamma=\pi$, the second from $\gamma=\pi$ to $\gamma=2\pi$, and so on. The new integrals are alternately positive and negative, each is smaller in absolute value than the one before it, and the absolute value of the one of rank $\nu$ is $k_\nu$. The proposition just cited therefore amounts to saying that the infinite series:%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{144}{VIII}{124}\DHead{124}{\footnotesize ON THE CONVERGENCE OF TRIGONOMETRIC SERIES.}}%
\Folio{L0144}{Volume I\enspace / \enspace VIII}{contents-a}{\PrintNumber{L0144}{124}}%
\begin{equation*}\tag*{(2)}
k_1-k_2+k_3-k_4+k_5-\text{ etc.}
\end{equation*}
\noindent converges and has sum $\frac{\pi}{2}\cdot$

Since the magnitudes of the terms of this series continually decrease, a well-known proposition shows that the sum of the first $n$ terms is greater or less than $\frac{\pi}{2}$ according as $n$ is odd or even, and that this sum, which we can denote by $S_n$, differs from $\frac{\pi}{2}$ by less than the next term $k_{n+1}$.

Let us return to integral (1) and seek its limit as $i$ increases indefinitely. As the number $i$ increases, the integrals into which we split integral (1) change in value continually while their number increases. We need to find the result of this double change as it continues indefinitely. For this purpose, take an integer $m$ (assumed even for simplicity) and suppose that $m$ stays fixed as $i$ grows. The number $r$, which grows continually with $i$, will soon exceed the fixed number $m$, however large we have chosen it.

Now split the integrals whose sum equals integral (1) into two groups. The first will contain the first $m$ of these integrals and the second all the remaining ones. The sum of the first group is:
\begin{equation*}\tag*{(3)}
K_1\varrho_1-K_2\varrho_2+K_3\varrho_3-K_4\varrho_4+\Dcdots{3}-K_m\varrho_m
\end{equation*}
and the second group, whose number of terms grows continually with $i$, starts with the terms:
\begin{equation*}\tag*{(4)}
K_{m+1}\varrho_{m+1}-K_{m+2}\varrho_{m+2}+\Dcdots{4}
\end{equation*}

Consider these two groups separately. As the number $i$ grows indefinitely, sum (3) converges to a limit that is easy to determine. Indeed, the quantities $\varrho_1$, $\varrho_2$, $\Ddots{3}$, $\varrho_m$, of which the first lies between $f(0)$ and $f\left(\frac{\pi}{i}\right)$, the second between $f\left(\frac{\pi}{i}\right)$ and $f\left(\frac{2\pi}{i}\right)$, and the last between $f\left(\frac{(m-1)\pi}{i}\right)$ and $f\left(\frac{m\pi}{i}\right)$, each converge to the limit $f(0)$ as, with $m$ fixed, $i$ grows continually. On the other hand, we have seen that the quantities:
\[K_1,\quad K_2,\quad \Ddots{3},\quad K_m\]
converge in the same circumstances to the respective limits:
\[k_1,\quad k_2,\quad \Ddots{3},\quad k_m.\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{145}{VIII}{125}\DHead{125}{\footnotesize ON THE CONVERGENCE OF TRIGONOMETRIC SERIES.}}%
\Folio{L0145}{Volume I\enspace / \enspace VIII}{contents-a}{\PrintNumber{L0145}{125}}%
\noindent Thus sum (3) converges to the limit:
\[(k_1-k_2+k_3-\Dcdots{3}-k_m)f(0)=S_m f(0),\]
which means that the absolute difference between sum (3) and $S_m f(0)$ will eventually stay smaller than $\omega$, where $\omega$ denotes a positive quantity as small as desired.

Consider likewise sum (4), whose number of terms increases continually. Its terms are alternately positive and negative, and each is smaller in absolute value than the preceding term, as we saw by considering the integrals they represent. It follows from a known principle\DMark{*)}\PrintNote{L0145-1}{125}{\DMark{*)}\, The principle on which we rely can be stated as follows.\par Let the letters $A$, $A'$, $A''$, \Ddots{3} denote any number of positive quantities such that:
\[A>A'>A''>\text{ etc.},\]
the quantity:
\[A-A'+A''-A'''+\text{ etc.}\]
is positive and less than $A$. This follows immediately because the preceding quantity can be put in either of these two forms:
\begin{gather*}
(A-A')+(A''-A''')+\text{ etc.},\\
A-(A'-A'')-(A'''-A^{\mathrm{IV}})-\text{ etc.}
\end{gather*}} that, however many terms this sum has, it is positive like its first term $K_{m+1}\varrho_{m+1}$ and is smaller than that term. Since the first term converges to $k_{m+1}f(0)$, sum (4) will eventually be less than $k_{m+1}f(0)$ plus a positive quantity $\omega'$ as small as desired. Combining this result with the one just obtained for sum (3), we see that integral (1), which is the sum of expressions (3) and (4), will eventually differ from $S_m f(0)$ by less than $\omega+\omega'+k_{m+1}f(0)$ in absolute value, where $\omega$ and $\omega'$ are two arbitrarily small numbers. On the other hand, $S_m$ differs from $\frac{\pi}{2}$ by less than $k_{m+1}$ in absolute value. Thus the integral will eventually differ from $\frac{\pi}{2}f(0)$ by less than $\omega+\omega'+2k_{m+1}f(0)$ in absolute value.

Since $m$ can be chosen so large that $k_{m+1}$ is smaller than any given quantity, it follows that, as $i$ grows without limit, integral (1) will eventually stay within any desired distance of $\frac{\pi}{2}f(0)$. This proves%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{146}{VIII}{126}\DHead{126}{\footnotesize ON THE CONVERGENCE OF TRIGONOMETRIC SERIES.}}%
\Folio{L0146}{Volume I\enspace / \enspace VIII}{contents-a}{\PrintNumber{L0146}{126}}%
that integral (1) converges to the limit $\frac{\pi}{2}f(0)$ as $i$ increases.

Suppose now that the function $f(\beta)$ is constant and equal to unity, instead of decreasing throughout the interval from $0$ to $h$. In this case the limit to which integral (1) converges can be found by the same reasoning as before. This is clear once we recall that the preceding proof rests on the fact that the absolute values of the integrals into which we split integral (1) form a decreasing sequence. This decrease has two causes, the decrease of the factor $f(\beta)$ and the increase of the divisor $\sin\beta$. If $f(\beta)$ becomes a constant, the increase of $\sin\beta$ will still suffice to make each integral in the sequence smaller in absolute value than the preceding one. Thus, still assuming $h$ positive and at most equal to $\frac{\pi}{2}$, we find that the integral $\int_0^h\frac{\sin i\beta}{\sin\beta}\,d\beta$ converges to the limit $\frac{\pi}{2}\cdot$ It follows that the integral $\int_0^h c\,\frac{\sin i\beta}{\sin\beta}\,d\beta$, in which $c$ is a positive or negative constant, converges to the limit $c\,\frac{\pi}{2}\cdot$

We had assumed that the function $f(\beta)$ was decreasing and positive between the limits $0$ and $h$. Keeping the first condition, so that $f(p)-f(q)$ still has the opposite sign to $p-q$ for values $p$ and $q$ between $0$ and $h$, suppose that $f(\beta)$ is not always positive. We then take a positive constant $c$ large enough for $c+f(\beta)$ to remain positive from $\beta=0$ to $\beta=h$. The integral $\int_0^h f(\beta)\frac{\sin i\beta}{\sin\beta}\,d\beta$ is the difference of the following two:
\[\int_0^h[c+f(\beta)]\frac{\sin i\beta}{\sin\beta}\,d\beta\quad\text{and}\quad\int_0^h c\,\frac{\sin i\beta}{\sin\beta}\,d\beta,\]
so its limit is the difference of the limits to which these converge. The latter integrals fall within the cases already considered (since $c+f(\beta)$ is a decreasing positive function), and converge to $[c+f(0)]\frac{\pi}{2}$ and $c\,\frac{\pi}{2}$, respectively. It follows that the original integral converges to $\frac{\pi}{2}f(0)$.

Now consider a function $f(\beta)$ increasing from $0$ to $h$. In this case $-f(\beta)$ will be a decreasing function. The integral%
\endgroup\ifhmode\space\fi%
\begingroup%
\begingroup\emergencystretch=5em%
\PrintInfo{\DPage{147}{VIII}{127}\DHead{127}{\footnotesize ON THE CONVERGENCE OF TRIGONOMETRIC SERIES.}}%
\Folio{L0147}{Volume I\enspace / \enspace VIII}{contents-a}{\PrintNumber{L0147}{127}}%
$\int_0^h-f(\beta)\frac{\sin i\beta}{\sin\beta}\,d\beta$ therefore converges to the limit $-\frac{\pi}{2}f(0)$, and consequently the integral $\int_0^h f(\beta)\frac{\sin i\beta}{\sin\beta}\,d\beta$ to the limit $\frac{\pi}{2}f(0)$.\par\endgroup

Combining these results gives the following statement:
\begin{equation*}\tag*{(5)}
\left\{\begin{array}{@{}p{.78\linewidth}@{}}
“Whatever the function $f(\beta)$ may be, provided it stays continuous between the limits $0$ and $h$ $\left(h\text{ being positive and at most equal to }\frac{\pi}{2}\right)$ and increases or decreases from the first limit to the second, the integral $\int_0^h f(\beta)\frac{\sin i\beta}{\sin\beta}\,d\beta$ will eventually stay within any assignable distance of $\frac{\pi}{2}f(0)$ as $i$ grows beyond every positive bound.”
\end{array}\right.
\end{equation*}

Let $g$ be a positive number different from zero and less than $h$, and suppose that the function stays continuous and increases or decreases from $g$ to $h$. The integral $\int_g^h f(\beta)\frac{\sin i\beta}{\sin\beta}\,d\beta$ then converges to a limit that is easy to find. We could find it by reasoning analogous to what we used for integral (1), but it is simpler to reduce this case to the ones already considered. Since the function is given only from $g$ to $h$, it remains entirely arbitrary for values of $\beta$ between $0$ and $g$. Let $f(\beta)$, for values of $\beta$ between $0$ and $g$, be a continuous function increasing or decreasing from $0$ to $g$ according as $f(\beta)$ increases or decreases from $g$ to $h$. Suppose further that $f(g-\varepsilon)$ differs infinitely little from $f(g+\varepsilon)$ as $\varepsilon$ becomes indefinitely small. Once we have satisfied these conditions, which we can do in infinitely many ways, the function $f(\beta)$ will satisfy the conditions of statement (5) from $0$ to $h$. The integrals:
\[\int_0^g f(\beta)\frac{\sin i\beta}{\sin\beta}\,d\beta\quad\text{and}\quad\int_0^h f(\beta)\frac{\sin i\beta}{\sin\beta}\,d\beta\]
therefore both converge to the limit $\frac{\pi}{2}f(0)$. Hence the integral $\int_g^h f(\beta)\frac{\sin i\beta}{\sin\beta}\,d\beta$, their difference, has limit zero.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{148}{VIII}{128}\DHead{128}{\footnotesize ON THE CONVERGENCE OF TRIGONOMETRIC SERIES.}}%
\Folio{L0148}{Volume I\enspace / \enspace VIII}{contents-a}{\PrintNumber{L0148}{128}}%
This new result can be combined in a single statement with the one obtained above, as follows:
\begin{equation*}
\left\{\parbox{.84\linewidth}{“Let $h$ denote a positive quantity at most equal to $\frac{\pi}{2}$, and $g$ a quantity that is positive and less than $h$. The integral:
\par\smallskip\noindent\makebox[\linewidth][c]{$\displaystyle \int_{g}^{h}f(\beta)\frac{\sin i\beta}{\sin\beta}d\beta$}\par\smallskip\noindent 
in which the function $f(\beta)$ is continuous between the limits of integration and increases throughout or decreases throughout from $\beta=g$ to $\beta=h$, converges to a certain limit as $i$ grows larger and larger. This limit is zero except when $g$ is zero, in which case it is $\frac{\pi}{2}f(0)$.”}\right.
\tag*{(6)}
\end{equation*}

This result would evidently change only slightly if the function $f(\beta)$ had a discontinuity at $\beta=g$ and at $\beta=h$, that is, if $f(g)$ differed from $f(g+\varepsilon)$ and $f(h)$ from $f(h-\varepsilon)$, with $\varepsilon$ denoting an infinitely small positive quantity, provided the values $f(g)$ and $f(h)$ were finite. All that would be needed in this case is to replace $f(0)$ by $f(\varepsilon)$ in the preceding statement. This can be done even when there is no discontinuity, since $f(\varepsilon)$ then equals $f(0)$.

We are now in a position to prove the convergence of periodic series that express arbitrary functions between given limits. Our procedure will establish their convergence and determine their values at the same time. Let $\varphi(x)$ be a function of $x$ having a finite and definite value for every value of $x$ between $-\pi$ and $\pi$, and suppose we wish to expand it in a series of sines and cosines of multiples of $x$. The series that answers this question is, as is well known:
\begin{equation*}
\frac{1}{2\pi}\int\varphi(\alpha)d\alpha+\frac{1}{\pi}\left\{\begin{array}{l}
\displaystyle\cos x\int\varphi(\alpha)\cos\alpha\,d\alpha+\cos2x\int\varphi(\alpha)\cos2\alpha\,d\alpha+\Dcdots{3}\\
\displaystyle\sin x\int\varphi(\alpha)\sin\alpha\,d\alpha+\sin2x\int\varphi(\alpha)\sin2\alpha\,d\alpha+\Dcdots{3}
\end{array}\right\},
\tag*{(7)}
\end{equation*}
the integrals that determine the constant coefficients being taken from%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{149}{VIII}{129}\DHead{129}{\footnotesize ON THE CONVERGENCE OF TRIGONOMETRIC SERIES.}\DSig{G. Lejeune Dirichlet’s Works.}{17}}%
\Folio{L0149}{Volume I\enspace / \enspace VIII}{contents-a}{\PrintNumber{L0149}{129}}%
$\alpha=-\pi$ to $\alpha=\pi$, and $x$ denoting any quantity between $-\pi$ and $\pi$ (\textit{Théorie de la Chaleur}, no.\ 232 ff.).

Consider the first $2n+1$ terms of this series (with $n$ an integer) and let us see to what limit their sum converges as $n$ grows larger and larger. The sum can be put in the following form:
\[\frac{1}{\pi}\int_{-\pi}^{+\pi}\varphi(\alpha)d\alpha[\tfrac{1}{2}+\cos(\alpha-x)+\cos2(\alpha-x)+\Dcdots{3}+\cos n(\alpha-x)],\]
or, on summing the cosine series:
\begin{equation*}
\frac{1}{\pi}\int_{-\pi}^{+\pi}\varphi(\alpha)\frac{\sin(n+\frac{1}{2})(\alpha-x)}{2\sin\frac{1}{2}(\alpha-x)}d\alpha.
\tag*{(8)}
\end{equation*}

It now remains to determine the limit that this integral continually approaches as $n$ grows indefinitely. For this purpose, split it into two integrals, one taken from $-\pi$ to $x$ and the other from $x$ to $\pi$. If in the first we replace $\alpha$ by $x-2\beta$ and in the second $\alpha$ by $x+2\beta$, with $\beta$ a new variable, the two integrals apart from the factor $\frac{1}{\pi}$ become:
\begin{equation*}
\int_{0}^{\frac{1}{2}(\pi+x)}\frac{\sin(2n+1)\beta}{\sin\beta}\varphi(x-2\beta)d\beta\quad\text{and}\quad\int_{0}^{\frac{1}{2}(\pi-x)}\frac{\sin(2n+1)\beta}{\sin\beta}\varphi(x+2\beta)d\beta.
\tag*{(9)}
\end{equation*}

Consider the second of these two integrals. Since the absolute value of $x$ is less than or at most equal to $\pi$, the quantity $\frac{1}{2}(\pi-x)$ cannot lie outside the limits 0 and $\pi$. If $\frac{1}{2}(\pi-x)=0$, as happens when $x=\pi$, the integral is zero for every $n$. In all other cases it converges, as $n$ increases, to a limit that we shall now determine. First suppose $\frac{1}{2}(\pi-x)$ to be less than or at most equal to $\frac{\pi}{2}$, and note that the function $\varphi(x+2\beta)$ can have several discontinuities from $\beta=0$ to $\beta=\frac{1}{2}(\pi-x)$, as well as several maxima and minima in that interval. Let $l$, $l'$, $l''$, \Ddots{3}, $l^{(\nu)}$, arranged in order of magnitude, be the different values of $\beta$ at which either circumstance occurs, and split our integral into several others taken between the respective limits:
\[0\text{ and }l,\quad l\text{ and }l',\quad l'\text{ and }l'',\quad\Ddots{3},\quad l^{(\nu)}\text{ and }\tfrac{1}{2}(\pi-x).\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{150}{VIII}{130}\DHead{130}{\footnotesize ON THE CONVERGENCE OF TRIGONOMETRIC SERIES.}}%
\Folio{L0150}{Volume I\enspace / \enspace VIII}{contents-a}{\PrintNumber{L0150}{130}}%
\noindent All these integrals fall under statement (6). Thus as $n$ grows, all converge to zero except the first, which converges to $\frac{\pi}{2}\varphi(x+\varepsilon)$, where $\varepsilon$ is an infinitely small positive number. If $\frac{1}{2}(\pi-x)$ were greater than $\frac{1}{2}\pi$, as happens when $x$ is negative, we would split the integral into two others, one taken from $\beta=0$ to $\beta=\frac{1}{2}\pi$, and the other from $\beta=\frac{1}{2}\pi$ to $\beta=\frac{1}{2}(\pi-x)$. The first of these new integrals falls under the same case as the one we have just considered, so it converges to $\frac{\pi}{2}\varphi(x+\varepsilon)$. As for the second, replacing $\beta$ by $\pi-\gamma$, with $\gamma$ a new variable, gives:
\[\int_{\frac{1}{2}(\pi+x)}^{\frac{1}{2}\pi}\varphi(x+2\pi-2\gamma)\frac{\sin(2n+1)(\pi-\gamma)}{\sin(\pi-\gamma)}d\gamma,\]
or, equivalently, since $n$ is an integer:
\[\int_{\frac{1}{2}(\pi+x)}^{\frac{1}{2}\pi}\varphi(x+2\pi-2\gamma)\frac{\sin(2n+1)\gamma}{\sin\gamma}d\gamma.\]
It now has a form analogous to the preceding one. Splitting it as before into several others shows that it converges to zero except when $\frac{1}{2}(\pi+x)$ is zero, that is, when $x=-\pi$. In that case it continually approaches the limit $\varphi(\pi-\varepsilon)$, with $\varepsilon$ retaining the same meaning. To sum up, the second integral in (9) is zero when $x=\pi$, converges to $\frac{\pi}{2}[\varphi(\pi-\varepsilon)+\varphi(-\pi+\varepsilon)]$ when $x=-\pi$, and in all other cases continually approaches the limit $\frac{\pi}{2}\varphi(x+\varepsilon)$.

The first integral in (9) is entirely analogous to the second. The same reasoning shows that it is zero when $x=-\pi$, converges to $\frac{\pi}{2}[\varphi(\pi-\varepsilon)+\varphi(-\pi+\varepsilon)]$ when $x=\pi$, and in all other cases has the limit $\frac{\pi}{2}\varphi(x-\varepsilon)$. Once the limits of the two integrals in (9) are known, it is easy to%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{151}{VIII}{131}\DHead{131}{\footnotesize ON THE CONVERGENCE OF TRIGONOMETRIC SERIES.}\DSig{}{17\textsuperscript{*}}}%
\Folio{L0151}{Volume I\enspace / \enspace VIII}{contents-a}{\PrintNumber{L0151}{131}}%
find the limit that integral (8) continually approaches as $n$ grows larger and larger. We need only recall that this integral equals the sum of the integrals in (9) divided by $\pi$. Since integral (8) equals the sum of the first $2n+1$ terms of series (7), this proves that the series converges. The preceding results give its value as:
\[\tfrac{1}{2}[\varphi(x+\varepsilon)+\varphi(x-\varepsilon)]\]
for every value of $x$ between $-\pi$ and $\pi$. At each of the endpoints $\pi$ and $-\pi$ it equals:
\[\tfrac{1}{2}[\varphi(\pi-\varepsilon)+\varphi(-\pi+\varepsilon)].\]

The preceding account covers every case. It simplifies when the given value of $x$ is not a point of discontinuity. In fact, since $\varphi(x+\varepsilon)$ and $\varphi(x-\varepsilon)$ are then both equivalent to $\varphi(x)$, the series has value $\varphi(x)$.

The preceding considerations prove rigorously that, if the function $\varphi(x)$, all of whose values are assumed finite and definite, has only finitely many discontinuities between the limits $-\pi$ and $\pi$, and further has only a definite number of maxima and minima between these limits, then series (7), whose coefficients are definite integrals depending on $\varphi(x)$, converges and has a value generally expressed by:
\[\tfrac{1}{2}[\varphi(x+\varepsilon)+\varphi(x-\varepsilon)],\]
where $\varepsilon$ denotes an infinitely small number. It remains to consider the cases in which our assumptions on the number of discontinuities or the number of maxima and minima fail. These singular cases can be reduced to the ones we have just considered. For series (8) to have a meaning when there are infinitely many discontinuities, it is only necessary for the function $\varphi(x)$ to satisfy the following condition.

The function $\varphi(x)$ must then be such that, if $a$ and $b$ denote any two quantities between $-\pi$ and $\pi$, we can always place between $a$ and $b$ two other quantities $r$ and $s$ close enough together for the function to remain continuous from $r$ to $s$. We shall readily see%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{152}{VIII}{132}\DHead{132}{\footnotesize ON THE CONVERGENCE OF TRIGONOMETRIC SERIES.}}%
\Folio{L0152}{Volume I\enspace / \enspace VIII}{contents-a}{\PrintNumber{L0152}{132}}%
why this restriction is necessary by considering that the various terms of the series are definite integrals and going back to the basic notion of an integral. We then see that the integral of a function has a meaning only in so far as the function satisfies the condition just stated. A function that fails to satisfy it is obtained by taking $\varphi(x)$ equal to a fixed constant $c$ when the variable $x$ has a rational value, and equal to another constant $d$ when that variable is irrational. The function so defined has finite and definite values for every value of $x$, and yet it cannot be substituted into the series, since the various integrals occurring in the series would then have no meaning. The restriction just specified and the requirement that the function remain finite are the only ones to which $\varphi(x)$ is subject, and all cases they allow can be reduced to the ones considered above. But to do this with the clarity one could desire requires some details connected with the fundamental principles of infinitesimal analysis. These will be set out in another note, in which I shall also discuss some other rather remarkable properties of series (7).

Berlin, January 1829.

\DRule%
\par\endgroup%
\Needspace{.49\textheight}\bigskip%
\DMarkPage{L0153}{IX. Sine and cosine series}%
\begingroup%
\PrintInfo{\DPage{153}{IX}{133}\DHead{}{}}%
\PrintInfo{\DPage{154}{IX}{134}\DHead{}{}}%
\Folio{L0153}{Volume I\enspace / \enspace IX}{contents-a}{\PrintNumber{L0153}{133}--\PrintNumber{L0154}{134}}%
\begin{center}
{\Large ON THE REPRESENTATION OF ENTIRELY ARBITRARY FUNCTIONS BY SINE AND COSINE SERIES.\par}

\smallskip

{\footnotesize BY\par}

\smallskip

G. LEJEUNE DIRICHLET.
\end{center}

\DBand{Repertorium der Physik, with the collaboration of Messrs. \textls{Lejeune Dirichlet}, \textls{Jacobi}, \textls{Neumann}, \textls{Riess}, \textls{Strehlke}, edited by \textls{Heinrich Wilhelm Dove} and \textls{Ludwig Moser}.\\ Vol. I, 1837, pp. 152---174.}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{155}{IX}{135}\DHead{}{}}%
\Folio{L0155}{Volume I\enspace / \enspace IX}{contents-a}{\PrintNumber{L0155}{135}}%
\begin{center}
{\large ON THE REPRESENTATION OF ENTIRELY ARBITRARY\\
FUNCTIONS BY SINE AND COSINE SERIES.\par}
\end{center}
\DRule

The remarkable series that represent, on a specified interval, functions that follow no law at all or that follow quite different laws on different parts of the interval have found so many applications in the analytic treatment of physical problems since \textsc{Fourier} founded the mathematical theory of heat, that it seems appropriate to introduce the extracts intended for the coming volumes of this work, from the latest investigations on several parts of mathematical physics, by deriving some of the most important of these series.

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 1.
\end{center}

Let $a$ and $b$ stand for two fixed values and $x$ for a variable that is to take in succession every value between $a$ and $b$. If to each $x$ there corresponds a single finite $y$, and if, as $x$ runs continuously through the interval from $a$ to $b$, $y=f(x)$ likewise varies gradually, then $y$ is called a continuous or uninterrupted\DMark{*)}\PrintNote{L0155-1}{135}{\DMark{*)}\, Since only continuous functions will be considered in what follows, the qualification may be dropped without loss.} function of $x$ on this interval. There is no need for $y$ to depend on $x$ according to the same law throughout the interval, or even for this dependence to be expressible by mathematical operations. In a geometric representation, with $x$ and $y$ taken as abscissa and ordinate, a continuous function appears as a connected curve having just one point for each abscissa between $a$ and $b$. The definition prescribes no common law for the individual parts of the curve. We can imagine it composed of parts of the most diverse kinds, or drawn without any law at all. It%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{156}{IX}{136}\DHead{136}{\footnotesize ON THE REPRESENTATION OF ENTIRELY ARBITRARY FUNCTIONS}}%
\Folio{L0156}{Volume I\enspace / \enspace IX}{contents-a}{\PrintNumber{L0156}{136}}%
follows that such a function can be regarded as fully determined on an interval only if it is given graphically throughout the interval or is subject to mathematical laws valid on its individual parts. As long as the function is specified on only part of the interval, the manner of its continuation over the rest is entirely arbitrary.

Let $A$ and $B$ be the endpoints at $a$ and $b$, and $\alpha\gamma\beta$ the curve corresponding to the function $f(x)$. It is clear that the function also determines the area $A\alpha\gamma\beta B$ bounded by the ordinates $A\alpha$, $B\beta$, the segment $AB$ of the abscissa axis, and the curve $\alpha\gamma\beta$, even if this area cannot always be given exactly. This area is also known as the definite integral of the function $f(x)$, taken from $a$ to $b$, or between the limits $a$ and $b$, and is denoted by $\int\limits_a^b f(x)\,dx$. The origin of this symbol lies in the way infinitesimal calculus treats an area or such an integral. If the line $AB=b-a$ is divided into $n$ equal parts whose common value is $=\dfrac{b-a}{n}=\delta$, and through $\alpha$ and the endpoints of the ordinates at the division points 1, 2, 3, \Ddots{3} we draw lines parallel to the abscissa axis, there arise $n$ rectangles whose sum:
\begin{equation*}\tag*{(1)}
\delta f(a)+\delta f(a+\delta)+\delta f(a+2\delta)+\Dcdots{3}+\delta f(a+(n-1)\delta),
\end{equation*}
as can easily be proved rigorously and is already clear by inspection, tends, as the number $n$ grows continually, to the area $A\alpha\gamma\beta B$. That is, $n$ can always be chosen so large that sum (1) differs from this area by less than any quantity assigned beforehand, however small. If $b-a$ and hence $\delta$ are taken as positive, the rectangles in (1) are evidently positive or negative according as they lie on the side of positive or negative $y$. The reverse holds if $b-a$ is negative. It follows that a definite integral $\int\limits_a^b f(x)\,dx$ (regarded as the limiting value of (1) for infinite $n$) can be treated as an area only if the parts on opposite sides of the abscissa axis are taken with%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{157}{IX}{137}\DHead{137}{\footnotesize BY SINE AND COSINE SERIES.}\DSig{G. Lejeune Dirichlet’s Works.}{18}}%
\Folio{L0157}{Volume I\enspace / \enspace IX}{contents-a}{\PrintNumber{L0157}{137}}%
opposite signs, with the parts on the side of positive $y$ taken as positive or negative according as $b$ is greater or less than $a$.

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 2.
\end{center}

From the definition of the definite integral as the limit of (1), or as an area with the qualification just given, several properties follow almost immediately. I collect them here to make it easier to refer to them later. The letter $c$, like $a$ and $b$, denotes a constant.
\begin{gather*}
\tag*{(2)}\int\limits_a^b f(x)\,dx=-\int\limits_b^a f(x)\,dx,\\
\tag*{(3)}\int\limits_a^b cf(x)\,dx=c\int\limits_a^b f(x)\,dx,\\
\tag*{(4)}\int\limits_a^b f(x)\,dx=\int\limits_{a+c}^{b+c} f(x-c)\,dx,\\
\tag*{(5)}\int\limits_a^b f(x)\,dx=\frac{1}{c}\int\limits_{ac}^{bc} f\left(\frac{x}{c}\right)dx,\\
\tag*{(6)}\int\limits_a^b [f(x)\pm F(x)]\,dx=\int\limits_a^b f(x)\,dx\pm\int\limits_a^b F(x)\,dx,
\end{gather*}
\begin{equation*}\tag*{(7)}
\left\{\begin{array}{@{}p{.82\linewidth}@{}}
If $f(x)$ has the same sign throughout the interval between $x=a$ and $x=b$, then $\int\limits_a^b f(x)\,dx$ is positive or negative according as that sign agrees with or is opposite to the sign of $b-a$.
\end{array}\right.
\end{equation*}
\begin{equation*}\tag*{(8)}
\left\{\begin{array}{@{}p{.82\linewidth}@{}}
The integral $\int\limits_a^b\varphi(x)F(x)\,dx$ always lies between $M\int\limits_a^b F(x)\,dx$ and $N\int\limits_a^b F(x)\,dx$ if $F(x)$ does not change sign between the limits $a$ and $b$, and if $M$ and $N$ denote the greatest and least values\DMark{*)}, respectively, taken by $\varphi(x)$ on that interval.
\end{array}\right.
\end{equation*}\PrintNote{L0157-1}{137}{\DMark{*)}\, In ordering two values, we take their signs into account. We say that $r$ is greater than $s$, or write $r>s$, when the algebraic difference $r-s$ is positive.}

This theorem, which will often be applied below, is easily derived from the preceding ones. Under the assumptions made about $M$ and $N$,%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{158}{IX}{138}\DHead{138}{\footnotesize ON THE REPRESENTATION OF ENTIRELY ARBITRARY FUNCTIONS}}%
\Folio{L0158}{Volume I\enspace / \enspace IX}{contents-a}{\PrintNumber{L0158}{138}}%
the expressions:
\[
M-\varphi(x),\quad \varphi(x)-N
\]
remain positive throughout the interval between $x=a$ and $x=b$. The expressions
\[
[M-\varphi(x)]F(x),\quad [\varphi(x)-N]F(x)
\]
are therefore either both positive throughout this interval or both negative throughout. It follows from (7) that the integrals:
\[
\int\limits_a^b [M-\varphi(x)]F(x)\,dx,\quad \int\limits_a^b [\varphi(x)-N]F(x)\,dx
\]
have the same sign. If (6) and (3) are used to put these integrals in the form:
\[
M\int\limits_a^b F(x)\,dx-\int\limits_a^b \varphi(x)F(x)\,dx,\quad \int\limits_a^b \varphi(x)F(x)\,dx-N\int\limits_a^b F(x)\,dx
\]
the assertion is proved.
\begin{equation*}\tag*{(9)}
\left\{\begin{array}{l}
\text{If $c$ lies between $a$ and $b$, then:}\\[1ex]
\qquad\qquad\displaystyle\int\limits_a^b f(x)\,dx=\int\limits_a^c f(x)\,dx+\int\limits_c^b f(x)\,dx.
\end{array}\right.
\end{equation*}
This theorem simply says that the area $\int\limits_a^b f(x)\,dx$ is split into two other areas by the ordinate corresponding to the abscissa $c$. Repeated application of the theorem splits any integral into any number of other integrals.

For example, it follows
\begin{equation*}\tag*{(10)}
\left\{\begin{array}{@{}p{.82\linewidth}@{}}
that $\int\limits_0^{\frac{\pi}{2}}\cos2mx\,dx=0$ whenever $m$ denotes any integer different from 0.
\end{array}\right.
\end{equation*}
For if this area is divided into $2m$ others between the limits:
\[
0\ \text{and}\ \frac{\pi}{4m},\quad \frac{\pi}{4m}\ \text{and}\ \frac{2\pi}{4m},\quad \frac{2\pi}{4m}\ \text{and}\ \frac{3\pi}{4m},\quad \Ddots{3},\quad \frac{(2m-1)\pi}{4m}\ \text{and}\ \frac{2m\pi}{4m},
\]
it is easy to see that the first and second are equal and opposite, as are the third and fourth, and so on.

Finally, for what follows we shall need the sum $z$ of the finite series:
\[
z=\cos\vartheta+\cos2\vartheta+\Dcdots{3}+\cos n\vartheta
\]
To determine it, multiply the%
\endgroup\ifhmode\space\fi%
\begingroup%
\begingroup\emergencystretch=5em%
\PrintInfo{\DPage{159}{IX}{139}\DHead{139}{\footnotesize BY SINE AND COSINE SERIES.}\DSig{}{18\textsuperscript{*}}}%
\Folio{L0159}{Volume I\enspace / \enspace IX}{contents-a}{\PrintNumber{L0159}{139}}%
equation by $2\cos\vartheta$ and use the familiar formula $2\cos\beta\cos\gamma=\cos(\beta-\gamma)+\cos(\beta+\gamma)$ to turn the products of cosines into sums. This gives:\par\endgroup
\begin{align*}
2z\cos\vartheta={}&\qquad1+\cos\vartheta+\cos2\vartheta+\Dcdots{3}+\cos(n-1)\vartheta\\
&+\cos2\vartheta+\cos3\vartheta+\cos4\vartheta+\Dcdots{3}+\cos(n+1)\vartheta.
\end{align*}
Comparing the upper row with the series denoted by $z$ gives for that row:
\[z+1-\cos n\vartheta;\]
similarly, for the lower row we find:
\[z-\cos\vartheta+\cos(n+1)\vartheta.\]
Substituting both values gives:
\[2z\cos\vartheta=2z+1-\cos\vartheta+\cos(n+1)\vartheta-\cos n\vartheta:\]
Moving $2z$ to the other side and dividing by $2(\cos\vartheta-1)$ gives:
\[z=-\frac{1}{2}+\frac{\cos n\vartheta-\cos(n+1)\vartheta}{2(1-\cos\vartheta)}.\]
This expression for $z$ can be simplified by substituting $2\sin^2\frac{1}{2}\vartheta$ for $1-\cos\vartheta$ and $2\sin\frac{1}{2}\vartheta\sin(n+\frac{1}{2})\vartheta$ for $\cos n\vartheta-\cos(n+1)\vartheta$ and cancelling the common factor $2\sin\frac{1}{2}\vartheta$. We thus find:
\begin{equation*}\tag*{(11)}
\cos\vartheta+\cos2\vartheta+\Dcdots{3}+\cos n\vartheta=-\frac{1}{2}+\frac{\sin(n+\frac{1}{2})\vartheta}{2\sin\frac{1}{2}\vartheta}.
\end{equation*}

\par\Needspace{6\baselineskip}%
\begin{center}
\S.~3.
\end{center}

Various problems of mathematical physics require a function given entirely arbitrarily on the interval from 0 to $\pi$, denoted by $f(x)$, to be represented by an infinite series of the following form:
\[a_1\sin x+a_2\sin2x+a_3\sin3x+\Dcdots{3},\]
where $a_1$, $a_2$, $a_3$, \Ddots{3} denote quantities independent of $x$. The most natural route to the required expansion seems to be the so-called passage from the finite to the infinite. Imagine first that the series consists of a finite number $(n-1)$ of terms, that is, consider the expression:
\[a_1\sin x+a_2\sin2x+\Dcdots{3}+a_{n-1}\sin(n-1)x.\]

Its arbitrary $n-1$ coefficients $a_1$, $a_2$, \Ddots{3}, $a_{n-1}$ can be chosen so that for the same number of particular values of $x$, namely $\frac{\pi}{n}$, $\frac{2\pi}{n}$, \Ddots{3}, $(n-1)\frac{\pi}{n}$, the given function $f(x)$%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{160}{IX}{140}\DHead{140}{\footnotesize ON THE REPRESENTATION OF ENTIRELY ARBITRARY FUNCTIONS}}%
\Folio{L0160}{Volume I\enspace / \enspace IX}{contents-a}{\PrintNumber{L0160}{140}}%
equals this expression. Once the values of the coefficients have been found, let $n$ grow without bound. The finite series becomes infinite, and the values $\frac{\pi}{n}$, $\frac{2\pi}{n}$, \Ddots{3}, $(n-1)\frac{\pi}{n}$ move closer and closer together until they fill the whole interval from 0 to $\pi$, so that the function and the infinite series are equal throughout that interval.

Equating the given function $f(x)$ and the finite series at the particular values listed above gives the following conditions:
\begin{align*}
a_1\sin\frac{\pi}{n}+a_2\sin\frac{2\pi}{n}+\Dcdots{3}+a_m\sin\frac{m\pi}{n}+\Dcdots{3}+a_{n-1}\sin\,(n-1)\frac{\pi}{n}&=f\Bigl(\frac{\pi}{n}\Bigr),\\
a_1\sin\frac{2\pi}{n}+a_2\sin\frac{4\pi}{n}+\Dcdots{3}+a_m\sin\frac{2m\pi}{n}+\Dcdots{3}+a_{n-1}\sin2(n-1)\frac{\pi}{n}&=f\Bigl(\frac{2\pi}{n}\Bigr),\\
a_1\sin\frac{3\pi}{n}+\alpha_2\sin\frac{6\pi}{n}+\Dcdots{3}+a_m\sin\frac{3m\pi}{n}+\Dcdots{3}+a_{n-1}\sin3(n-1)\frac{\pi}{n}&=f\Bigl(\frac{3\pi}{n}\Bigr),\\
\intertext{\hspace*{.04\linewidth}\Drowdots{28}{.84\linewidth}}
a_1\sin(n-1)\frac{\pi}{n}+\Dcdots{3}+a_m\sin(n-1)\frac{m\pi}{n}+\Dcdots{3}+a_{n-1}\sin(n-1)^2\frac{\pi}{n}&=f\Bigl((n-1)\frac{\pi}{n}\Bigr).
\end{align*}

To obtain any of the coefficients occurring in these $n-1$ equations, say $a_m$ (where $m$ is one of the numbers 1, 2, 3, \Ddots{3}, $n-1$), multiply the equations in succession by $2\sin\frac{m\pi}{n}$, $2\sin\frac{2m\pi}{n}$, $2\sin\frac{3m\pi}{n}$, \Ddots{3}, $2\sin(n-1)\frac{m\pi}{n}$, and then add them all. The new equation thus formed contains $a_m$ alone and determines this quantity. To see this, consider all the terms of this equation containing a coefficient $a_h$, where $h$, like $m$, is one of the numbers 1, 2, 3, \Ddots{3}, $n-1$. Factoring out the common factor $a_h$ gives the following sum of these terms:
\[a_h\Bigl(2\sin\frac{m\pi}{n}\sin\frac{h\pi}{n}+2\sin\frac{2m\pi}{n}\sin\frac{2h\pi}{n}+\Dcdots{3}+2\sin(n-1)\frac{m\pi}{n}\sin(n-1)h\frac{\pi}{n}\Bigr),\]
and it is easy to prove that the expression in parentheses is zero whenever $h$ differs from $m$. Indeed, writing the products of sines as differences of cosines gives the following difference:
\begin{equation*}\tag*{(12)}
\left\{\begin{aligned}
&\phantom{-\Bigl(}\cos(m-h)\frac{\pi}{n}+\cos2(m-h)\frac{\pi}{n}+\Dcdots{3}+\cos(n-1)(m-h)\frac{\pi}{n}\\
&-\Bigl(\cos(m+h)\frac{\pi}{n}+\cos2(m+h)\frac{\pi}{n}+\Dcdots{3}+\cos(n-1)(m+h)\frac{\pi}{n}\Bigr).
\end{aligned}\right.
\end{equation*}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{161}{IX}{141}\DHead{141}{\footnotesize BY SINE AND COSINE SERIES.}}%
\Folio{L0161}{Volume I\enspace / \enspace IX}{contents-a}{\PrintNumber{L0161}{141}}%
Each of these series can be summed using formula (11). If we set $\vartheta=(m-h)\frac{\pi}{n}$ there and change $n$ into $n-1$, we find for the first:
\[-\frac{1}{2}+\frac{\sin(n-\frac{1}{2})(m-h)\frac{\pi}{n}}{2\sin(m-h)\frac{\pi}{2n}}.\]

Recall that for any integer $l$:
\[\sin(l\pi-\gamma)=\mp\sin\gamma,\]
where the upper or lower sign applies according as $l$ is even or odd. We see at once that:
\[\sin(n-\tfrac{1}{2})(m-h)\frac{\pi}{n}=\sin\Bigl((m-h)\pi-(m-h)\frac{\pi}{2n}\Bigr)=\mp\sin(m-h)\frac{\pi}{2n},\]
so that the first series in (12):
\[\cos(m-h)\frac{\pi}{n}+\cos2(m-h)\frac{\pi}{n}+\Dcdots{3}+\cos(n-1)(m-h)\frac{\pi}{n}\]
has the value $-1$ or 0 according as $m-h$ is even or odd. Similarly, we find for the second series in (12):
\[-\Bigl(\cos(m+h)\frac{\pi}{n}+\cos2(m+h)\frac{\pi}{n}+\Dcdots{3}+\cos(n-1)(m+h)\frac{\pi}{n}\Bigr)\]
the value $+1$ or 0 according as $m+h$ is even or odd. Now $m-h$ and $m+h$ must both be even or both be odd, since their sum $2m$ is even. Thus expression (12) vanishes, as asserted above.

Note that the result just obtained depends essentially on $h$ being different from $m$. When $h=m$, the expression for the sum of the first series in (12) takes the form $\frac{0}{0}$, and the preceding calculation ceases to apply. In this case, however, every term of that series is equal to unity, so its sum is at once seen to be $n-1$, while the second has value 1 because $m+h=2m$ is even in this case. Thus expression (12) vanishes for every $h$ different from $m$, but for $h=m$ it takes the value $n$. It follows that the equation whose formation was described above contains just the one coefficient $a_m$ and has the very simple form:
\[na_m=2\sin\frac{m\pi}{n}f\Bigl(\frac{\pi}{n}\Bigr)+2\sin\frac{2m\pi}{n}f\Bigl(\frac{2\pi}{n}\Bigr)+\Dcdots{3}+2\sin(n-1)\frac{m\pi}{n}f\Bigl(\frac{(n-1)\pi}{n}\Bigr)\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{162}{IX}{142}\DHead{142}{\footnotesize ON THE REPRESENTATION OF ENTIRELY ARBITRARY FUNCTIONS}}%
\Folio{L0162}{Volume I\enspace / \enspace IX}{contents-a}{\PrintNumber{L0162}{142}}%
\noindent and consequently:
\[a_m=\frac{2}{n}\Bigl[\sin\frac{m\pi}{n}f\Bigl(\frac{\pi}{n}\Bigr)+\sin\frac{2m\pi}{n}f\Bigl(\frac{2\pi}{n}\Bigr)+\Dcdots{3}+\sin(n-1)\frac{m\pi}{n}f\Bigl(\frac{(n-1)\pi}{n}\Bigr)\Bigr].\]

Now that the coefficients of the finite series have been found, we must examine how the coefficient in an arbitrary but fixed place changes as terms are continually added. That is, we must find what value the preceding expression for $a_m$ takes as $n$ grows without limit while $m$ is held constant. Write the expression as follows:
\begin{align*}
a_m=\frac{2}{\pi}\Bigl[&\frac{\pi}{n}\sin\Bigl(\frac{0m\pi}{n}\Bigr)f\Bigl(\frac{0\pi}{n}\Bigr)+\frac{\pi}{n}\sin\Bigl(\frac{m\pi}{n}\Bigr)f\Bigl(\frac{\pi}{n}\Bigr)+\frac{\pi}{n}\sin\frac{2m\pi}{n}f\Bigl(\frac{2\pi}{n}\Bigr)+\Dcdots{3}\\
&\hspace{9em}\Dcdots{3}+\frac{\pi}{n}\sin(n-1)\frac{m\pi}{n}f\Bigl((n-1)\frac{\pi}{n}\Bigr)\Bigr],
\end{align*}
Comparing the sum in brackets with equation (1) shows at once that for $n=\infty$ this sum becomes the definite integral $\int_0^\pi\sin mx\,f(x)dx$.

The series, now infinite, represents the function $f(x)$, as remarked earlier, throughout the interval from 0 to $\pi$ in the variable $x$. Thus on the whole of this interval:
\begin{equation*}\tag*{(13)}
f(x)=a_1\sin x+a_2\sin2x+\Dcdots{3}+a_m\sin mx+\Dcdots{3},
\end{equation*}
in which the coefficients, by means of the general equation:
\[a_m=\frac{2}{\pi}\int_0^\pi\sin mx\,f(x)dx\]
are to be determined.

Similar considerations lead to a series containing only cosines of $x$ and its multiples, representing the function $f(x)$ on the same interval from 0 to $\pi$ as the sine series just found. A shorter way to reach this result uses (13). If there we replace $f(x)$ by the product $2f(x)\sin x$, we obtain:
\[2\sin x\,f(x)=a_1\sin x+a_2\sin2x+\Dcdots{3}+a_m\sin mx+\Dcdots{3},\]
where:
\[a_m=\frac{2}{\pi}\int_0^\pi2\sin mx\sin x\,f(x)dx.\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{163}{IX}{143}\DHead{143}{\footnotesize BY SINE AND COSINE SERIES.}}%
\Folio{L0163}{Volume I\enspace / \enspace IX}{contents-a}{\PrintNumber{L0163}{143}}%
\noindent This value of $a_m$ can also be written:
\[a_m=\frac{2}{\pi}\int_0^\pi\cos(m-1)x\,f(x)dx-\frac{2}{\pi}\int_0^\pi\cos(m+1)x\,f(x)dx,\]
or, if for brevity we set:
\[\frac{2}{\pi}\int_0^\pi\cos hx\,f(x)dx=b_h,\]
where $h$ denotes a positive integer or zero:
\[a_m=b_{m-1}-b_{m+1}.\]

Taking $m=1$, 2, 3, \Ddots{3} in succession and substituting in the above series gives:
\[2\sin x\,f(x)=(b_0-b_2)\sin x+(b_1-b_3)\sin2x+(b_2-b_4)\sin3x+\Dcdots{3},\]
or, collecting terms by $b_0$, $b_1$, $b_2$, \Ddots{3}:
\[2\sin x\,f(x)=b_0\sin x+b_1\sin2x+b_2(\sin3x-\sin x)+b_3(\sin4x-\sin2x)+\ \text{etc.}\]
Substituting the products $2\sin x\cos x$, $2\sin x\cos2x$, \Ddots{3} for $\sin2x$, $\sin3x-\sin x$, \Ddots{3} makes the whole equation divisible by $2\sin x$. Removing this common factor gives:
\begin{equation*}\tag*{(14)}
f(x)=\tfrac{1}{2}b_0+b_1\cos x+b_2\cos2x+\Dcdots{3}+b_m\cos mx+\Dcdots{3}
\end{equation*}
This equation, like equation (13) from which it was derived, holds for all values between 0 and $\pi$. The general coefficient $b_m$ is:
\[\frac{2}{\pi}\int_0^\pi\cos mx\,f(x)dx.\]

Although both series (13) and (14) represent an entirely arbitrary function $f(x)$ on the interval from 0 to $\pi$, they differ essentially. The latter is unchanged when $x$ is replaced by $-x$, because the cosine has equal values on opposite arcs, while in the same case the former changes to the opposite value, as follows just as readily from the nature of the sine. This shows that, under certain circumstances, a function of $x$ on the interval from $-\pi$ to $\pi$ can be represented by series (14) or (13). Suppose that $f(x)$, given entirely arbitrarily from $x=0$ to $x=\pi$, is then continued as a function or curve in $x$ from $x=0$ to $x=-\pi$ so that always:
\[f(-x)=f(x),\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{164}{IX}{144}\DHead{144}{\footnotesize ON THE REPRESENTATION OF ENTIRELY ARBITRARY FUNCTIONS}}%
\Folio{L0164}{Volume I\enspace / \enspace IX}{contents-a}{\PrintNumber{L0164}{144}}%
\noindent then the function can be expressed from $x=\pi$ to $x=-\pi$ by series (14). This series always holds from 0 to $\pi$. Since it remains unchanged on replacing $x$ by $-x$, as does the function under the specified continuation, the series also represents the function from 0 to $-\pi$. In exactly the same way, if a function given arbitrarily from 0 to $\pi$ is continued so that:
\[
f(-x)=-f(x),
\]
series (13) applies to it between $x=-\pi$ and $x=\pi$. On this simple observation we can base a series that includes (13) and (14) as special cases and can represent a function given entirely arbitrarily from $x=-\pi$ to $x=\pi$, denoted by $\varphi(x)$. --- In fact, if $\varphi(x)$ is put in the form:
\[
\frac{\varphi(x)+\varphi(-x)}{2}+\frac{\varphi(x)-\varphi(-x)}{2},
\]
the first part $\frac{\varphi(x)+\varphi(-x)}{2}$ is unchanged on replacing $x$ by $-x$. By what precedes, it can therefore be expressed from $x=-\pi$ to $x=\pi$ by (14). Similarly, the second part $\frac{\varphi(x)-\varphi(-x)}{2}$ can evidently be represented by series (13). Combining the two parts gives, for the whole interval from $-\pi$ to $\pi$:
\begin{equation*}\tag*{(15)}
\left\{\begin{aligned}
\varphi(x)&=\tfrac{1}{2}b_0+b_1\cos x+b_2\cos 2x+\Dcdots{3}+b_m\cos mx+\Dcdots{3}\\
&\phantom{=\tfrac{1}{2}b_0}+a_1\sin x+a_2\sin 2x+\Dcdots{3}+a_m\sin mx+\Dcdots{3},
\end{aligned}\right.
\end{equation*}
where the coefficients are determined by the equations:
\begin{align*}
b_m&=\frac{1}{\pi}\int_0^\pi\cos mx[(\varphi x)+\varphi(-x)]dx,\\
a_m&=\frac{1}{\pi}\int_0^\pi\sin mx[\varphi(x)-\varphi(-x)]dx
\end{align*}
We can put these expressions in a simpler form. Indeed:
\[
\int_0^\pi\cos mx[\varphi(x)+\varphi(-x)]dx=\int_0^\pi\cos mx\,\varphi(x)dx+\int_0^\pi\cos mx\,\varphi(-x)dx
\]
and by (5):
\[
\int_0^\pi\cos mx\,\varphi(-x)dx=-\int_0^{-\pi}\cos mx\,\varphi(x)dx,
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{165}{IX}{145}\DHead{145}{\footnotesize BY SINE AND COSINE SERIES.}\DSig{G. Lejeune Dirichlet’s Works.}{19}}%
\Folio{L0165}{Volume I\enspace / \enspace IX}{contents-a}{\PrintNumber{L0165}{145}}%
\noindent or by (2), $=\int_{-\pi}^0\cos mx\,\varphi(x)dx$, whence:
\[
b_m=\frac{1}{\pi}\left(\int_{-\pi}^0\cos mx\,\varphi(x)dx+\int_0^\pi\cos mx\,\varphi(x)dx\right)
\]
or by (9):
\[
b_m=\frac{1}{\pi}\int_{-\pi}^{+\pi}\cos mx\,\varphi(x)dx.
\]
Similarly, we obtain:
\[
a_m=\frac{1}{\pi}\int_{-\pi}^{+\pi}\sin mx\,\varphi(x)dx.
\]

\par\Needspace{6\baselineskip}%
\begin{center}
\S.~4.
\end{center}

However natural and satisfactory at first sight the procedure that led to the series of the preceding section may appear, a closer look shows that it leaves something to be desired as a rigorous proof of their validity. From the notion of the definite integral as established in (1), it is indisputable that any coefficient $a_m$ occupying a \textls{fixed} place $m$ in the finite series tends, as $n$ continually grows, to the integral $\frac{2}{\pi}\int_0^\pi\sin mx\,f(x)dx$. But we must remember that as $n$ grows more and more new terms are also introduced. To prove series (13) valid, we would have to regard the terms of the finite series as divided into two groups. The first would contain all the terms up to a given fixed rank $m$, the second all the remaining terms. If we could now show that, while the coefficients of the first group approach indefinitely the values expressed by definite integrals, the sum of all terms of the second, whose number grows continually with $n$, never exceeds a certain bound depending on $m$ that can be made arbitrarily small by choosing $m$ sufficiently large, we would be sure that series (13) converges and actually represents the function $f(x)$ on the interval from 0 to $\pi$. --- The need for the proof just indicated, if the passage from the finite to the infinite is to be made fully rigorous, becomes most%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{166}{IX}{146}\DHead{146}{\footnotesize ON THE REPRESENTATION OF ENTIRELY ARBITRARY FUNCTIONS}}%
\Folio{L0166}{Volume I\enspace / \enspace IX}{contents-a}{\PrintNumber{L0166}{146}}%
evident when a different form is given to the finite series from which we start. If we consider a series of the form:
\[
a_0+a_1x+a_2x^2+\Dcdots{3}+a_{n-1}x^{n-1},
\]
its coefficients can likewise easily be determined so that it equals a completely arbitrary function for $n$ values of $x$ in any interval, say the function $f(x)$. Once any coefficient has been determined, let $n$ grow without limit while the rank $m$ of that coefficient remains fixed. The coefficient continually approaches a certain final value, so the procedure of the preceding section would lead us to the false conclusion that a function following no law, or following entirely different laws on different parts, can be represented by a series arranged in powers of the variable $x$.

The considerations that would give due rigor to the procedure by which we obtained series (13) are so involved that we shall follow another route. We shall consider series (15), which includes the other two, (13) and (14), as special cases, on its own merits and, making no assumptions from what has gone before, prove directly that this series:
\[
\begin{aligned}
&\tfrac{1}{2}b_0+b_1\cos x+b_2\cos 2x+\Dcdots{3}+b_m\cos mx+\Dcdots{3}\\
&\phantom{\tfrac{1}{2}b_0}+a_1\sin x+a_2\sin 2x+\Dcdots{3}+a_m\sin mx+\Dcdots{3},
\end{aligned}
\]
if its coefficients are determined by the equations:
\[
b_m=\frac{1}{\pi}\int_{-\pi}^{+\pi}\cos mx\,\varphi(x)dx,\qquad a_m=\frac{1}{\pi}\int_{-\pi}^{+\pi}\sin mx\,\varphi(x)dx
\]
always converges and, for every point between $-\pi$ and $\pi$ in the variable $x$, equals the function $\varphi(x)$.

In the preceding integrals, replace $x$ by another letter $\alpha$. This is evidently permissible, since a definite integral depends only on the nature of the function and the values of the limits. Substituting the values of the first $2n+1$ coefficients gives for the sum of the first $2n+1$ terms of the series:
\[
\begin{aligned}
&\frac{1}{2\pi}\int_{-\pi}^{+\pi}d\alpha\,\varphi(\alpha)+\frac{1}{\pi}\cos x\int_{-\pi}^{+\pi}d\alpha\cos\alpha\,\varphi(\alpha)+\Dcdots{3}+\frac{1}{\pi}\cos nx\int_{-\pi}^{+\pi}d\alpha\cos n\alpha\,\varphi(\alpha)\\
&\phantom{\frac{1}{2\pi}\int_{-\pi}^{+\pi}d\alpha\,\varphi(\alpha)}+\frac{1}{\pi}\sin x\int_{-\pi}^{+\pi}d\alpha\sin\alpha\,\varphi(\alpha)+\Dcdots{3}+\frac{1}{\pi}\sin nx\int_{-\pi}^{+\pi}d\alpha\sin n\alpha\,\varphi(\alpha)
\end{aligned}
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{167}{IX}{147}\DHead{147}{\footnotesize BY SINE AND COSINE SERIES.}\DSig{}{19\textsuperscript{*}}}%
\Folio{L0167}{Volume I\enspace / \enspace IX}{contents-a}{\PrintNumber{L0167}{147}}%
\noindent or by (3) and (6):
\[
\frac{1}{\pi}\int_{-\pi}^{+\pi}d\alpha\,\varphi(\alpha)[\tfrac{1}{2}+\cos(\alpha-x)+\cos 2(\alpha-x)+\Dcdots{3}+\cos n(\alpha-x)]
\]
or finally, on summing the cosine series using formula (11):
\[
\frac{1}{\pi}\int_{-\pi}^{+\pi}d\alpha\,\varphi(\alpha)\frac{\sin(2n+1)\dfrac{\alpha-x}{2}}{2\sin\dfrac{\alpha-x}{2}}.
\]
Thus if the series is to converge to the value $\varphi(x)$, the difference between $\varphi(x)$ and this integral, which expresses the sum of the first $2n+1$ terms of the series, must eventually become smaller than any quantity, however small, as $n$ grows continually. Before studying this integral in full generality, we must treat some simple cases to which all the others can be reduced.

\par\Needspace{6\baselineskip}%
\begin{center}
\S.~5.
\end{center}

First consider the integral:
\[
\int_0^{\frac{\pi}{2}}\frac{\sin(2n+1)\beta}{\sin\beta}d\beta,
\]
in which $n$, as before, denotes a positive integer. If we replace $\dfrac{\sin(2n+1)\beta}{\sin\beta}$ by the equivalent expression given by (11):
\[
1+2\cos 2\beta+2\cos 4\beta+\Dcdots{3}+2\cos 2n\beta,
\]
it is clear from (10) that all its terms except the first vanish when integrated between the stated limits. This gives:
\[
\int_0^{\frac{\pi}{2}}\frac{\sin(2n+1)\beta}{\sin\beta}d\beta=\frac{\pi}{2}.
\]
Setting $2n+1=k$ for brevity and dividing the integral into $n+1$ others between the limits 0 and $\frac{\pi}{k}$, $\frac{\pi}{k}$ and $\frac{2\pi}{k}$, \Ddots{3}, $\frac{n\pi}{k}$ and $\frac{\pi}{2}$, we find from (7) that the first is positive, the second negative, the third positive, and so on, since $\frac{\sin k\beta}{\sin\beta}$ is positive between the limits of the first, negative between those of the second, and so on. If we denote the integral of rank $\nu$,%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{168}{IX}{148}\DHead{148}{\footnotesize ON THE REPRESENTATION OF ENTIRELY ARBITRARY FUNCTIONS}}%
\Folio{L0168}{Volume I\enspace / \enspace IX}{contents-a}{\PrintNumber{L0168}{148}}%
that is, the one taken from $\dfrac{(\nu-1)\pi}{k}$ to $\dfrac{\nu\pi}{k}$, without regard to its sign, by $\varrho_\nu$, so that:
\[
\varrho_\nu=\mp\int_{\frac{(\nu-1)\pi}{k}}^{\frac{\nu\pi}{k}}\frac{\sin k\beta}{\sin\beta}d\beta,
\]
where the upper or lower sign applies according as $\nu$ is even or odd, then, since $\mp\sin k\beta$ remains positive between $\dfrac{(\nu-1)\pi}{k}$ and $\dfrac{\nu\pi}{k}$, it follows readily from (8) that $\varrho_\nu$ lies between the two products obtained by multiplying:
\[
\int_{\frac{(\nu-1)\pi}{k}}^{\frac{\nu\pi}{k}}\mp\sin k\beta\,d\beta=\frac{2}{k}
\]
by the greatest and least values taken by the factor $\dfrac{1}{\sin\beta}$ in the stated interval.

By (4) the preceding integral is:
\[
=\int_0^{\frac{\pi}{k}}\mp\sin((\nu-1)\pi+k\beta)d\beta=\int_0^{\frac{\pi}{k}}\sin k\beta\,d\beta,
\]
or by (5):
\[
=\frac{1}{k}\int_0^\pi\sin\beta\,d\beta=\frac{\varDelta}{k},
\]
where for brevity we denote the value independent of $k$, namely $\int_0^\pi\sin\beta\,d\beta$, by $\varDelta$.

The factor $\dfrac{1}{\sin\beta}$ decreases as $\beta$ increases. Its greatest value is therefore $\dfrac{1}{\sin\dfrac{(\nu-1)\pi}{k}}$ and its least value is $\dfrac{1}{\sin\dfrac{\nu\pi}{k}}$, so that:
\[
\varrho_\nu>\frac{\varDelta}{k}\,\frac{1}{\sin\dfrac{\nu\pi}{k}}\quad\text{and}\quad\varrho_\nu<\frac{\varDelta}{k}\,\frac{1}{\sin\dfrac{(\nu-1)\pi}{k}}.
\]
For the last integral $\varrho_{n+1}$ the bounds are $\dfrac{\varDelta}{k}$ and $\dfrac{\varDelta}{k}\,\dfrac{1}{\sin\dfrac{n\pi}{k}}$, found in the same way. On comparing the bounds between which%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{169}{IX}{149}\DHead{149}{\footnotesize BY SINE AND COSINE SERIES.}}%
\Folio{L0169}{Volume I\enspace / \enspace IX}{contents-a}{\PrintNumber{L0169}{149}}%
each pair of successive integrals lies, we see at once that $\varrho_1$, $\varrho_2$, $\varrho_3$, \Ddots{3}, $\varrho_{n+1}$ form a decreasing sequence, that is:
\[
\varrho_1>\varrho_2>\varrho_3>\Dcdots{3}>\varrho_{n+1}.
\]
The original integral, subsequently split into $n+1{\cdot}$ other integrals, had the value $\frac{\pi}{2}$. The following equation therefore holds:
\[
\frac{\pi}{2}=\varrho_1-\varrho_2+\varrho_3-\varrho_4+\Dcdots{3}\pm\varrho_{n+1}.
\]
From the decrease of the terms $\varrho_1$, $\varrho_2$, \Ddots{2}, we readily obtain the following inequalities by stopping the series at its $2m^{\text{th}}$ and $(2m+1)^{\text{th}}$ terms (where of course $2m<n$):
\begin{equation*}
\tag*{(16)}
\left\{\begin{aligned}
&\frac{\pi}{2}>\varrho_1-\varrho_2+\varrho_3-\Dcdots{3}-\varrho_{2m},\\
&\frac{\pi}{2}<\varrho_1-\varrho_2+\varrho_3-\Dcdots{3}-\varrho_{2m}+\varrho_{2m+1}.
\end{aligned}\right.
\end{equation*}

To see that these inequalities hold, note that in the first case, grouping the omitted terms in pairs gives positive differences $\varrho_{2m+1}-\varrho_{2m+2}$, $\varrho_{2m+3}-\varrho_{2m+4}$, \Ddots{3}, so that a positive quantity is omitted, and the reverse holds in the second case.

We now turn to the integral:
\[
\int\limits_0^h\frac{\sin k\beta}{\sin\beta}f(\beta)\,d\beta=S,
\]
where $h$ denotes a positive constant not exceeding $\frac{\pi}{2}$ and $f(\beta)$ a continuous function of $\beta$ that always remains positive and never increases as $\beta$ grows from 0 to $h$. I deliberately say that it never increases, to include the case in which $f(\beta)$ stays constant on parts of the interval or on the whole of it. The letter $k$ is introduced merely as an abbreviation for $2n+1$, and we wish to investigate how $S$ changes as $n$ increases without bound. Let $r\frac{\pi}{k}$ be the greatest multiple contained in $h$ of $\frac{\pi}{k}$. Evidently the integer $r$ cannot exceed $n$. Split the integral into $r+1$ others, between the limits 0 and $\frac{\pi}{k}$, $\frac{\pi}{k}$ and $\frac{2\pi}{k}$, \Ddots{3}, $\frac{r\pi}{k}$ and $h$. These integrals are again alternately positive and negative. If we denote the one in the $\nu^{\text{th}}$ place, without regard to its sign,%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{170}{IX}{150}\DHead{150}{\footnotesize ON THE REPRESENTATION OF ENTIRELY ARBITRARY FUNCTIONS}}%
\Folio{L0170}{Volume I\enspace / \enspace IX}{contents-a}{\PrintNumber{L0170}{150}}%
by $R_\nu$, so that:
\[
R_\nu=\mp\int\limits_{\frac{(\nu-1)\pi}{k}}^{\frac{\nu\pi}{k}}\frac{\sin k\beta}{\sin\beta}f(\beta)\,d\beta,
\]
where again the upper or lower sign applies according as $\nu$ is even or odd, we have:
\[
S=R_1-R_2+R_3-\Dcdots{3}\pm R_{r+1}.
\]
The positive values $R_1$, $R_2$, $R_3$, \Ddots{3} form a decreasing sequence, as we can readily see by applying theorem (8) to $R_\nu$. Taking account of the assumption made about $f(\beta)$, we find that:
\[
R_\nu=\int\limits_{\frac{(\nu-1)\pi}{k}}^{\frac{\nu\pi}{k}}\mp\frac{\sin k\beta}{\sin\beta}f(\beta)\,d\beta
\]
lies between the two products:
\[
f\left(\frac{\nu\pi}{k}\right)\int\limits_{\frac{(\nu-1)\pi}{k}}^{\frac{\nu\pi}{k}}\mp\frac{\sin k\beta}{\sin\beta}\,d\beta\quad\text{and}\quad f\left(\frac{(\nu-1)\pi}{k}\right)\int\limits_{\frac{(\nu-1)\pi}{k}}^{\frac{\nu\pi}{k}}\mp\frac{\sin k\beta}{\sin\beta}\,d\beta\quad.
\]
that is:
\[
R_\nu>\varrho_\nu f\left(\frac{\nu\pi}{k}\right),\quad R_\nu<\varrho_\nu f\left(\frac{(\nu-1)\pi}{k}\right)\DMark{*)}.
\]\PrintNote{L0170-1}{150}{\DMark{*)}\, If $f\left(\frac{\nu\pi}{k}\right)=f\left(\frac{(\nu-1)\pi}{k}\right)$, the two bounds coincide. To include all cases, we must understand $t>w$ here to mean that $t$ is no smaller than $w$.}
Compare the lower bound $\varrho_\nu f\left(\frac{\nu\pi}{k}\right)$ for $R_\nu$ with the upper bound for $R_{\nu+1}$, which is $\varrho_{\nu+1}f\left(\frac{\nu\pi}{k}\right)$. Since $\varrho_\nu>\varrho_{\nu+1}$, we have $R_\nu>R_{\nu+1}$ as claimed. If we truncate series $S$ at $R_{2m}$ and at $R_{2m+1}$ (where $2m<r$), we obtain the inequalities:
\begin{align*}
&S>R_1-R_2+R_3-\Dcdots{3}-R_{2m},\\
&S<R_1-R_2+R_3-\Dcdots{3}-R_{2m}+R_{2m+1}.
\end{align*}

The first of these inequalities still holds if we replace the terms to be added, $R_1$, $R_3$, \Ddots{3}, by their lower bounds $\varrho_1 f\left(\frac{\pi}{k}\right)$, $\varrho_3 f\left(\frac{3\pi}{k}\right)$, \Ddots{3}, and the terms to be subtracted, $R_2$, $R_4$, \Ddots{3}, by their upper%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{171}{IX}{151}\DHead{151}{\footnotesize BY SINE AND COSINE SERIES.}}%
\Folio{L0171}{Volume I\enspace / \enspace IX}{contents-a}{\PrintNumber{L0171}{151}}%
bounds $\varrho_2 f\left(\frac{\pi}{k}\right)$, $\varrho_4 f\left(\frac{3\pi}{k}\right)$, \Ddots{3}. This, together with the reverse procedure applied to the second inequality, gives:
\begin{align*}
&S>(\varrho_1-\varrho_2)f\left(\frac{\pi}{k}\right)+(\varrho_3-\varrho_4)f\left(\frac{3\pi}{k}\right)+\Dcdots{3}+(\varrho_{2m-1}-\varrho_{2m})f\left(\frac{(2m-1)\pi}{k}\right),\\
&S<\varrho_1 f(0)-(\varrho_2-\varrho_3)f\left(\frac{2\pi}{k}\right)-(\varrho_4-\varrho_5)f\left(\frac{4\pi}{k}\right)-\Dcdots{3}-(\varrho_{2m}-\varrho_{2m+1})f\left(\frac{2m\pi}{k}\right).
\end{align*}
Since the differences $\varrho_1-\varrho_2$, $\varrho_2-\varrho_3$, $\varrho_3-\varrho_4$, \Ddots{3} are positive and the function $f(\beta)$ never increases, in the first inequality we can evidently replace $f\left(\frac{\pi}{k}\right)$, $f\left(\frac{3\pi}{k}\right)$, \Ddots{3}, and in the second $f\left(\frac{2\pi}{k}\right)$, $f\left(\frac{4\pi}{k}\right)$, \Ddots{3}, by $f\left(\frac{2m\pi}{k}\right)$. Thus:
\begin{gather*}
S>(\varrho_1-\varrho_2+\varrho_3-\Dcdots{3}-\varrho_{2m})f\left(\frac{2m\pi}{k}\right),\\
S<\varrho_1 f(0)-(\varrho_2-\varrho_3+\varrho_4-\Dcdots{3}-\varrho_{2m+1})f\left(\frac{2m\pi}{k}\right).
\end{gather*}
The number $2m$ is less than $r$, hence certainly less than $n$, so the results in (16) apply.

The inequalities we found there can be written:
\[
\varrho_2-\varrho_3+\Dcdots{3}+\varrho_{2m}>\varrho_1-\frac{\pi}{2},\quad\varrho_1-\varrho_2+\Dcdots{3}-\varrho_{2m}>\frac{\pi}{2}-\varrho_{2m+1}.
\]
If we subtract $\varrho_{2m+1}$ from both sides of the first and then compare them with the bounds already obtained for $S$, we find the following simple results:
\begin{gather*}
S>\frac{\pi}{2}f\left(\frac{2m\pi}{k}\right)-\varrho_{2m+1}f\left(\frac{2m\pi}{k}\right),\\
S<\frac{\pi}{2}f\left(\frac{2m\pi}{k}\right)+\varrho_{2m+1}f\left(\frac{2m\pi}{k}\right)+\varrho_1\left[f(0)-f\left(\frac{2m\pi}{k}\right)\right].
\end{gather*}
Our object was to investigate how the integral:
\[
S=\int\limits_0^h\frac{\sin k\beta}{\sin\beta}f(\beta)\,d\beta
\]
changes gradually when we put $k=2n+1$ in it and let the integer $n$ grow beyond every bound. The expressions just found answer this question at once. From what precedes, the even number $2m$ in them is still arbitrary for a given $n$, in so far as it%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{172}{IX}{152}\DHead{152}{\footnotesize ON THE REPRESENTATION OF ENTIRELY ARBITRARY FUNCTIONS}}%
\Folio{L0172}{Volume I\enspace / \enspace IX}{contents-a}{\PrintNumber{L0172}{152}}%
can take any value not exceeding $r$, where $r$ denotes, as before, the greatest integer contained in $\frac{h}{\pi}k=\frac{h}{\pi}(2n+1)$. Thus $r$ clearly grows beyond every bound along with $n$, so $2m$ may also exceed every bound.

Now suppose that $2m$ and $n$ grow together in such a way that $\frac{2m}{k}$ becomes arbitrarily small. The bounds found for $S$ will ultimately coincide. Consider first the lower bound:
\[
\frac{\pi}{2}f\left(\frac{2m\pi}{k}\right)-\varrho_{2m+1}f\left(\frac{2m\pi}{k}\right),
\]
Under this assumption its first term tends to $\frac{\pi}{2}f(0)$. As for the second term, the factor $\varrho_{2m+1}$ lies, by the above, between:
\[
\frac{\varDelta}{k}\,\frac{1}{\sin\frac{2m\pi}{k}}\quad\text{and}\quad\frac{\varDelta}{k}\,\frac{1}{\sin\frac{(2m+1)\pi}{k}}.
\]
Write these as:
\[
\frac{\varDelta}{2m\pi}\,\frac{\frac{2m\pi}{k}}{\sin\frac{2m\pi}{k}}\quad\text{and}\quad\frac{\varDelta}{(2m+1)\pi}\,\frac{(2m+1)\frac{\pi}{k}}{\sin(2m+1)\frac{\pi}{k}},
\]
It is then easy to see that both ultimately vanish. As $m$ grows continually, $\frac{\varDelta}{2m\pi}$ approaches zero, while $\frac{\frac{2m\pi}{k}}{\sin\frac{2m\pi}{k}}$ approaches unity because $\frac{2m\pi}{k}$ decreases. Thus the product tends to zero, and so does the second product. It follows that the lower bound for $S$ eventually coincides with $\frac{\pi}{2}f(0)$. The first two terms of the upper bound are entirely analogous to those already examined, and we have only the third, $\varrho_1\left[f(0)-f\left(\frac{2m\pi}{k}\right)\right]$, left to consider. The second factor evidently approaches zero, so this term vanishes if the first factor stays bounded. That it%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{173}{IX}{153}\DHead{153}{\footnotesize BY SINE AND COSINE SERIES.}\DSig{G. Lejeune Dirichlet’s Works.}{20}}%
\Folio{L0173}{Volume I\enspace / \enspace IX}{contents-a}{\PrintNumber{L0173}{153}}%
does stay bounded follows immediately from the two inequalities:
\[
\varrho_1<\frac{\pi}{2}+\varrho_2,\quad \varrho_2<\frac{\varDelta}{k}\frac{1}{\sin\frac{\pi}{k}},
\]
the first of which follows from (16) if we set $m=1$ there. Comparing them gives:
\[
\varrho_1<\frac{\pi}{2}+\frac{\varDelta}{k}\frac{1}{\sin\frac{\pi}{k}},
\]
and the value of:
\[
\frac{\varDelta}{k}\frac{1}{\sin\frac{\pi}{k}}\quad\text{or}\quad\frac{\varDelta}{\pi}\frac{\frac{\pi}{k}}{\sin\frac{\pi}{k}}
\]
approaches, as $k$ grows, the value $\frac{\varDelta}{\pi}$.

This proves rigorously that the two bounds enclosing $S$ ultimately coincide, as $n$ grows continually, with $\frac{\pi}{2}f(0)$, which is thus also the value of the integral:
\[
\int_0^h\frac{\sin k\beta}{\sin\beta}f(\beta)d\beta
\]
for an infinitely large $n$.

We have so far assumed that the function $f(\beta)$, as $\beta$ increases from 0 to $h$, never increases and always remains positive. The preceding theorem still holds if the first condition is kept, that is, if for any two values between 0 and $h$, denoted by $p$ and $q$, the difference $f(p)-f(q)$ is always negative or zero when $p-q$ is positive, without adding the second assumption that $f(\beta)$ never becomes negative. Indeed, take a positive constant $c$ large enough for $f(\beta)+c$ to stay nonnegative. Then the theorem applies to $f(\beta)+c$, that is, the integral:
\[
\int_0^h[f(\beta)+c]\frac{\sin k\beta}{\sin\beta}d\beta
\]
becomes, for an infinitely large $n$:
\[
\frac{\pi}{2}[f(0)+c].
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{174}{IX}{154}\DHead{154}{\footnotesize ON THE REPRESENTATION OF ENTIRELY ARBITRARY FUNCTIONS}}%
\Folio{L0174}{Volume I\enspace / \enspace IX}{contents-a}{\PrintNumber{L0174}{154}}%
\noindent At the same time it is clear that this integral is the sum of:
\[
\int_0^h f(\beta)\frac{\sin k\beta}{\sin\beta}d\beta,\quad \int_0^h c\frac{\sin k\beta}{\sin\beta}d\beta,
\]
of which the second becomes $\frac{\pi}{2}c$ in the same case. (The preceding treatment included the case in which the positive function was constant on the entire interval). Thus as $n$ grows continually, the first must ultimately take the value $\frac{\pi}{2}f(0)$.

Now consider a function $f(\beta)$ that never decreases as $\beta$ grows from 0 to $h$. Then $-f(\beta)$ never increases. Thus, as $n$ grows without limit:
\[
\int_0^h-f(\beta)\frac{\sin k\beta}{\sin\beta}d\beta=-\frac{\pi}{2}f(0)
\]
and consequently:
\[
\int_0^h f(\beta)\frac{\sin k\beta}{\sin\beta}d\beta=\frac{\pi}{2}f(0).
\]
The preceding results can be summarized in the following theorem:
\begin{equation*}
\left\{\begin{minipage}{.82\linewidth}
If $f(\beta)$ is a continuous function of $\beta$ and, as $\beta$ grows from 0 to $h$ $\left(\text{where the constant } h>0 \text{ and } \leqq\frac{\pi}{2}\right)$, never passes from decreasing to increasing or the reverse, then the integral:
\par\smallskip\noindent\makebox[\linewidth][c]{$\displaystyle 
\int_0^h\frac{\sin(2n+1)\beta}{\sin\beta}f(\beta)d\beta,
$}\par\smallskip\noindent 
as the integer $n$ is given ever larger positive values, will ultimately stay within any assignable distance of $\frac{\pi}{2}f(0)$.
\end{minipage}\right.
\tag*{(17)}
\end{equation*}

Let the constant $h$ remain subject to the preceding conditions, and let $g$ denote a second constant that is less than $h$, positive and different from zero. Suppose $f(\beta)$ is a continuous function on the interval from $g$ to $h$ in the variable $\beta$, and that as $\beta$ grows from $g$ to $h$ it never passes from decreasing to increasing or the reverse. The preceding theorem then readily determines what becomes of the integral:
\[
\int_g^h\frac{\sin(2n+1)\beta}{\sin\beta}f(\beta)d\beta
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{175}{IX}{155}\DHead{155}{\footnotesize BY SINE AND COSINE SERIES.}\DSig{}{20\textsuperscript{*}}}%
\Folio{L0175}{Volume I\enspace / \enspace IX}{contents-a}{\PrintNumber{L0175}{155}}%
\noindent as $n$ grows without limit. Since $f(\beta)$ is given only from $\beta=g$ to $\beta=h$, the manner of extending it outside the stated interval is entirely arbitrary. Take $f(\beta)$ to be constant for every value of $\beta$ between 0 and $g$ inclusive, with value $=f(g)$. This gives a continuous function from $\beta=0$ to $\beta=h$ that never passes from decreasing to increasing or the reverse anywhere in the interval, so the preceding theorem applies to it. Accordingly, the integral:
\[
\int_0^h\frac{\sin(2n+1)\beta}{\sin\beta}f(\beta)d\beta,
\]
on setting $n=\infty$, becomes $=\frac{\pi}{2}f(0)=\frac{\pi}{2}f(g)$. Splitting the same integral into the following two:
\[
\int_0^g\frac{\sin(2n+1)\beta}{\sin\beta}f(\beta)d\beta+\int_g^h\frac{\sin(2n+1)\beta}{\sin\beta}f(\beta)d\beta
\]
gives $=\frac{\pi}{2}f(0)=\frac{\pi}{2}f(g)$ for the first as well, by the preceding theorem. The second must therefore vanish for infinite $n$. Thus we have the following theorem:
\begin{equation*}
\left\{\begin{minipage}{.82\linewidth}
If $g$ and $h$ are constants satisfying $g>0$ and $\frac{\pi}{2}\geqq h>g$, and if the function $f(\beta)$ never passes from decreasing to increasing or the reverse as $\beta$ grows from $g$ to $h$, then the integral:
\par\smallskip\noindent\makebox[\linewidth][c]{$\displaystyle 
\int_g^h\frac{\sin(2n+1)\beta}{\sin\beta}f(\beta)d\beta
$}\par\smallskip\noindent 
becomes zero for an infinitely large $n$.
\end{minipage}\right.
\tag*{(18)}
\end{equation*}

Theorems (17) and (18) now make it easy to prove the assertion at the end of \S. 4.

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 6.
\end{center}

The sum of the first $2n+1$ terms of the series under investigation was expressed by the integral:
\[
\frac{1}{\pi}\int_{-\pi}^{+\pi}d\beta\,\varphi(\beta)\frac{\sin(2n+1)\frac{\beta-x}{2}}{2\sin\frac{\beta-x}{2}}
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{176}{IX}{156}\DHead{156}{\footnotesize ON THE REPRESENTATION OF ENTIRELY ARBITRARY FUNCTIONS}}%
\Folio{L0176}{Volume I\enspace / \enspace IX}{contents-a}{\PrintNumber{L0176}{156}}%
\noindent above. We previously assumed that the function $\varphi(\beta)$ was continuous over the whole interval from $\beta=-\pi$ to $\beta=\pi$. Without making the argument that follows in the least more difficult, however, we may suppose that $\varphi(\beta)$ changes abruptly at isolated values of $\beta$ without becoming infinite. The curve whose abscissa is $\beta$ and whose ordinate is $\varphi(\beta)$ then consists of several pieces, with breaks over the points of the abscissa axis corresponding to those particular values of $\beta$. At each such abscissa there are in effect two ordinates, one belonging to the piece of curve that ends there and the other to the piece starting there. We shall need to distinguish these two values of $\varphi(\beta)$ and shall denote them by $\varphi(\beta-0)$ and $\varphi(\beta+0)$. To avoid needless distinctions that would lengthen the exposition, note that the same notation can also be used for values of $\beta$ at which continuity is unbroken. In that case $\varphi(\beta-0)$ and $\varphi(\beta+0)$ both mean $\varphi(\beta)$.

By (9), the above integral can be split into the following two:
\[
\frac{1}{\pi}\int_{-\pi}^{x}d\beta\,\varphi(\beta)\frac{\sin(2n+1)\frac{\beta-x}{2}}{2\sin\frac{\beta-x}{2}},\quad \frac{1}{\pi}\int_{x}^{\pi}d\beta\,\varphi(\beta)\frac{\sin(2n+1)\frac{\beta-x}{2}}{2\sin\frac{\beta-x}{2}}
\]
or by (4):
\[
\frac{1}{\pi}\int_{-(\pi+x)}^{0}d\beta\,\varphi(x+\beta)\frac{\sin(2n+1)\frac{\beta}{2}}{2\sin\frac{\beta}{2}},\quad \frac{1}{\pi}\int_{0}^{\pi-x}d\beta\,\varphi(x+\beta)\frac{\sin(2n+1)\frac{\beta}{2}}{2\sin\frac{\beta}{2}}.
\]
Applying (3) to both and then (2) and (5) to the first gives:
\begin{equation*}
\frac{1}{\pi}\int_0^{\frac{\pi+x}{2}}d\beta\,\varphi(x-2\beta)\frac{\sin(2n+1)\beta}{\sin\beta},\quad \frac{1}{\pi}\int_0^{\frac{\pi-x}{2}}d\beta\,\varphi(x+2\beta)\frac{\sin(2n+1)\beta}{\sin\beta}.
\tag*{(19)}
\end{equation*}

We now consider the second of these integrals, apart from the constant factor $\frac{1}{\pi}$. Since $x$ lies between $-\pi$ and $+\pi$, the quantity $\frac{\pi-x}{2}$ lies between 0 and $\pi$. If $\frac{\pi-x}{2}=0$, as happens when $x=\pi$, the integral%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{177}{IX}{157}\DHead{157}{\footnotesize BY SINE AND COSINE SERIES.}}%
\Folio{L0177}{Volume I\enspace / \enspace IX}{contents-a}{\PrintNumber{L0177}{157}}%
is zero for every $n$ and calls for no further investigation. Suppose first that $\frac{\pi-x}{2}$ is no greater than $\frac{\pi}{2}\cdot$ Let $e_1$, $e_2$, $\Ddots{3}$, $e_\nu$, in order of magnitude, denote, \textit{first}, the values of $\beta$ for which $\varphi(x+2\beta)$ is discontinuous in the interval from $\beta=0$ to $\beta=\frac{\pi-x}{2}$ and, \textit{second}, the values for which it passes from increasing to decreasing or from decreasing to increasing. Split the integral into others taken between the limits 0 and $e_1$, $e_1$ and $e_2$, $\Ddots{3}$, $e_\nu$ and $\frac{\pi-x}{2}$. Theorem (18) evidently applies to all these new integrals except the first, since within the limits of each the function is continuous and never passes from decreasing to increasing or the reverse. Thus they all approach zero indefinitely as $n$ grows beyond every bound. The first integral satisfies the conditions of (17) and ultimately tends, as $n$ grows continually, to $\frac{\pi}{2}\varphi(x+0)$. Thus the integral:
\[\int_0^{\frac{\pi-x}{2}}d\beta\,\varphi(x+2\beta)\,\frac{\sin(2n+1)\beta}{\sin\beta}\]
for $n=\infty$, takes the value $\frac{\pi}{2}\varphi(x+0)$.

If $\frac{\pi-x}{2}$ exceeds $\frac{\pi}{2}$, or if $x$ is negative, split the preceding integral into two others with limits 0 and $\frac{\pi}{2}$, and $\frac{\pi}{2}$ and $\frac{\pi-x}{2}\cdot$ The preceding procedure still applies to the first of these new integrals, which accordingly becomes $\frac{\pi}{2}\varphi(x+0)$ when $n$ grows without bound. The other:
\[\int_{\frac{\pi}{2}}^{\frac{\pi-x}{2}}d\beta\,\varphi(x+2\beta)\,\frac{\sin(2n+1)\beta}{\sin\beta}\]
can be put by (4) and (5) in the form:
\[-\int_{\frac{\pi}{2}}^{\frac{(\pi+x)}{2}}d\beta\,\varphi(x+2\pi-2\beta)\,\frac{\sin(2n+1)(\pi-\beta)}{\sin(\pi-\beta)}\mathpunct{\cdot}\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{178}{IX}{158}\DHead{158}{\footnotesize ON THE REPRESENTATION OF ENTIRELY ARBITRARY FUNCTIONS}}%
\Folio{L0178}{Volume I\enspace / \enspace IX}{contents-a}{\PrintNumber{L0178}{158}}%
Applying (2) and substituting $\sin\beta$ for $\sin(\pi-\beta)$ and $\sin(2n+1)\beta$ for $\sin(2n+1)(\pi-\beta)$ (since $n$ is an integer) gives the integral:
\[\int_{\frac{\pi+x}{2}}^{\frac{\pi}{2}}\varphi(x+2\pi-2\beta)\,\frac{\sin(2n+1)\beta}{\sin\beta}\,d\beta.\]
Since $x$, as already stated, is negative in this case and so lies between 0 and $-\pi$, the quantity $\frac{\pi+x}{2}$ is positive and different from zero except when $x=-\pi$. Split the integral into others between whose limits $\varphi(x+2\pi-2\beta)$ remains continuous and never passes from increasing to decreasing or the reverse. By (18), all these integrals are zero for $n=\infty$. The result fails if $\frac{\pi+x}{2}=0$ and hence $x=-\pi$, because theorem (18) then ceases to apply to the first integral produced by the division, and theorem (17) must be used. This first integral is then (since $x=-\pi$):
\[\int_0^{e_1}d\beta\,\varphi(x+2\pi-2\beta)\,\frac{\sin(2n+1)\beta}{\sin\beta}=\int_0^{e_1}d\beta\,\varphi(\pi-2\beta)\,\frac{\sin(2n+1)\beta}{\sin\beta}\]
and therefore takes for $n=\infty$ the value $\frac{\pi}{2}\varphi(\pi-0)$, while all the others vanish.

Combining the results for the second integral in (19), we see that as its integer $n$ grows continually, it tends, for each point between $-\pi$ and $+\pi$ specified by $x$, to the value $\frac{1}{2}\varphi(x+0)$. The cases $x=\pi$ and $x=-\pi$ are exceptions. In the former the integral is zero, in the latter it becomes $\frac{1}{2}[\varphi(\pi-0)+\varphi(-\pi+0)]$. An entirely similar investigation of the first integral in (19) shows that in general for $n=\infty$ it becomes $\frac{1}{2}\varphi(x-0)$, but in the particular cases $x=-\pi$ and $x=\pi$ it becomes zero and $\frac{1}{2}[\varphi(\pi-0)+\varphi(-\pi+0)]$, respectively.

If we now recall that the two integrals in (19) taken together represent the sum of the first $2n+1$ terms of the series:
\begin{equation*}
\tag*{(20)}
\left\{\begin{aligned}
&\tfrac{1}{2}b_0+b_1\cos x+b_2\cos 2x+\Dcdots{3}+b_m\cos mx+\Dcdots{3}\\
&\qquad+a_1\sin x+a_2\sin 2x+\Dcdots{3}+a_m\sin mx+\Dcdots{3},
\end{aligned}\right.
\end{equation*}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{179}{IX}{159}\DHead{159}{\footnotesize BY SINE AND COSINE SERIES.}}%
\Folio{L0179}{Volume I\enspace / \enspace IX}{contents-a}{\PrintNumber{L0179}{159}}%
\noindent whose coefficients are to be determined from the equations:
\[b_m=\frac{1}{\pi}\int_{-\pi}^{+\pi}d\beta\,\varphi(\beta)\cos m\beta,\quad a_m=\frac{1}{\pi}\int_{-\pi}^{+\pi}d\beta\,\varphi(\beta)\sin m\beta\]
then the foregoing proves rigorously that this series always converges. That is, there is always a certain value from which the sum of the first $2n+1$ terms of the series, as $n$ grows beyond every bound, will ultimately stay within any assignable distance. This value, the sum of the infinite series, is given, for $x$ between $-\pi$ and $\pi$, by $\frac{1}{2}[\varphi(x+0)+\varphi(x-0)]$, and for $x=\pi$ and $x=-\pi$ by $\frac{1}{2}[\varphi(\pi-0)+\varphi(-\pi+0)]$.

This result covers all cases. If $x$ is not one of the particular values at which $\varphi(x)$ is discontinuous, then $\varphi(x+0)$ and $\varphi(x-0)$ are equal and the series has value $\varphi(x)$. At a discontinuity, where the function $\varphi(x)$ in effect has two values, the series, which by its nature has just one value for each $x$, represents half their sum. At the endpoints of the interval from $-\pi$ to $+\pi$, that is, at those very values, the sum of the infinite series equals half the sum of the two values $\varphi(\pi)$ and $\varphi(-\pi)$. Thus the series represents the function $\varphi(x)$ correctly at the endpoints only if $\varphi(\pi)=\varphi(-\pi)$.

We remarked earlier that the series just investigated, (20) or (15), includes (13) and (14) as special cases. We need only suppose that $\varphi(x)$ is given entirely arbitrarily over half the interval, namely from $x=0$ to $x=\pi$, and extended for values between 0 and $-\pi$ as prescribed by the equations $\varphi(-x)=\varphi(x)$ or $\varphi(-x)=-\varphi(x)$. This gives (14) and (13), respectively. I shall show this briefly for the first case, since this derivation gives a property of series (14) that did not emerge in the previous treatment.

If the function given arbitrarily from 0 to $\pi$, denoted by $\varphi(x)$, is extended according to $\varphi(-x)=\varphi(x)$, it is clear that at $x=0$ no discontinuity occurs and that $\varphi(-\pi)=\varphi(\pi)$. Series (20) therefore takes the value $\varphi(0)$ at $x=0$ and $\varphi(\pi)$ at $x=\pi$. The equations for the coefficients%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{180}{IX}{160}\DHead{160}{\footnotesize REPRESENTATION OF ARBITRARY FUNCTIONS BY SINE AND COSINE SERIES.}}%
\Folio{L0180}{Volume I\enspace / \enspace IX}{contents-a}{\PrintNumber{L0180}{160}}%
become, on splitting the integrals they contain:
\begin{align*}
b_m&=\frac{1}{\pi}\int_{-\pi}^{0}d\beta\,\varphi(\beta)\cos m\beta+\frac{1}{\pi}\int_0^{\pi}d\beta\,\varphi(\beta)\cos m\beta,\\
a_m&=\frac{1}{\pi}\int_{-\pi}^{0}d\beta\,\varphi(\beta)\sin m\beta+\frac{1}{\pi}\int_0^{\pi}d\beta\,\varphi(\beta)\sin m\beta.
\end{align*}
Apply (5) and then (2) to the two integrals taken from $-\pi$ to 0 and note that:
\[\varphi(-\beta)=\varphi(\beta),\quad\cos(-m\beta)=\cos m\beta,\quad\sin(-m\beta)=-\sin m\beta,\]
this gives:
\[b_m=\frac{2}{\pi}\int_0^{\pi}d\beta\,\varphi(\beta)\cos m\beta,\quad a_m=0.\]
Thus the function given entirely arbitrarily from $x=0$ to $x=\pi$, denoted by $\varphi(x)$, is represented by the series:
\[\tfrac{1}{2}b_0+b_1\cos x+b_2\cos 2x+\Dcdots{3}+b_m\cos mx+\Dcdots{3}\]
which also holds for the endpoints 0 and $\pi$. Of course, if $\varphi(x)$ is discontinuous between 0 and $\pi$, the series at each such value of $x$ expresses half the sum of the corresponding values of $\varphi(x)$. In much the same way we arrive at series (13) and find that in general it ceases to be valid at $x=0$ and $x=\pi$. This is evident in the present case, since regardless of its coefficients the series vanishes at those values.

\DRule%
\par\endgroup%
\Needspace{.49\textheight}\bigskip%
\DMarkPage{L0181}{X. Heat}%
\begingroup%
\PrintInfo{\DPage{181}{X}{161}\DHead{}{}\DSig{G. Lejeune Dirichlet’s Works.}{21}}%
\PrintInfo{\DPage{182}{X}{162}\DHead{}{}}%
\Folio{L0181}{Volume I\enspace / \enspace X}{contents-a}{\PrintNumber{L0181}{161}--\PrintNumber{L0182}{162}}%
\begin{center}
{\Large SOLUTION OF A QUESTION CONCERNING THE\\
MATHEMATICAL THEORY OF HEAT.\par}

\smallskip{}
{\footnotesize BY}

\smallskip{}
MR. G. LEJEUNE DIRICHLET,\\
{\scriptsize PROF. OF MATH.}
\end{center}

\smallskip{}
\DBand{\textls{Crelle}, Journal für die reine und angewandte Mathematik, vol. 5 pp. 287---295.}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{183}{X}{163}\DHead{}{}\DSig{}{21\textsuperscript{*}}}%
\Folio{L0183}{Volume I\enspace / \enspace X}{contents-a}{\PrintNumber{L0183}{163}}%
\begin{center}
{\large SOLUTION OF A QUESTION CONCERNING THE MATHEMATICAL\\
THEORY OF HEAT.\par}
\end{center}

\DRule[.09\linewidth]

The question to be considered here, namely that of determining the successive states of a bar initially heated in any manner and whose two ends are kept at temperatures given as functions of time, was already solved by Mr. \textsc{Fourier} in a memoir in vol. VIII of the collection of the Académie Royale des Sciences de Paris. The method this illustrious mathematician used in that investigation is a singular kind of passage from the finite to the infinite. It offers another example of the fruitfulness of this analytic procedure, which had already led its author to so many remarkable results in his great work on the theory of heat. I have treated the same question by an analysis that proceeds very differently from Mr. \textsc{Fourier}'s and uses some devices of calculation that may prove useful in other investigations.

\DRule

To simplify the calculations we shall suppose the arbitrary unit of length so chosen that the bar has length $\pi$, this letter denoting, as usual, the ratio of the diameter to the circumference. Let $x$ be the distance from any point of the bar to one of its ends, which we shall call the first end. The temperature of the point $x$ at time $t$ is a function $u$ of $x$ and $t$, and this function is what we seek. Let $F(t)$ be the given function of $t$ expressing the temperature at which the first end is kept, and let $f(t)$ likewise be the temperature of the second end, $F(t)$ and $f(t)$ being arbitrary functions whose values are given for every positive value of $t$. Finally, let $\varphi(x)$ be the initial temperature at the point whose abscissa is $x$.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{184}{X}{164}\DHead{164}{\footnotesize SOLUTION OF A QUESTION}}%
\Folio{L0184}{Volume I\enspace / \enspace X}{contents-a}{\PrintNumber{L0184}{164}}%
Neglecting lateral radiation, the function $u$ must satisfy the partial differential equation $\frac{\partial u}{\partial t}=k\frac{\partial^2u}{\partial x^2}$, in which $k$ denotes a coefficient depending on the specific properties of the material of the bar.

For simplicity we assume the coefficient $k$ equal to unity. It can easily be restored at the end of the calculation. The preceding equation then becomes:
\begin{equation*}\tag*{(1)}
\frac{\partial u}{\partial t}=\frac{\partial^2u}{\partial x^2}.
\end{equation*}

\noindent This being so, the required function must evidently satisfy the following four conditions:
\begin{equation*}\tag*{(2)}
\left\{\begin{array}{@{}l@{\quad}p{.74\linewidth}@{}}
\text{1\textsuperscript{o}.} & It must satisfy equation (1) for every $x$ and $t$.\\
\text{2\textsuperscript{o}.} & At $x=0$, it must reduce to the given function $F(t)$.\\
\text{3\textsuperscript{o}.} & At $x=\pi$, it must reduce to the function $f(t)$, which is also given.\\
\text{4\textsuperscript{o}.} & When $t$ is zero, it must agree throughout the bar, that is, as long as $x$ is less than $\pi$, with the function $\varphi(x)$ expressing the initial temperatures.
\end{array}\right.
\end{equation*}

The question we have to solve naturally divides into two others. First disregard the fourth condition and seek a function $v$ of $x$ and $t$ required to satisfy only the first 3. Infinitely many functions satisfy these 3 conditions and reduce to different functions of $x$ on setting $t=0$, but finding just one will suffice. Having found such a function $v$, set $t=0$ in it. It then reduces to a function $\chi(x)$ of $x$. Next form the difference $\varphi(x)-\chi(x)$ and seek the uniquely determined function $w$ of $x$ and $t$ that satisfies equation (1), vanishes at $x=0$ and $x=\pi$ whatever $t$ may be, and reduces to $\varphi(x)-\chi(x)$ on setting $t=0$.

This second question was solved long ago. It is the problem of determining the motion of heat in a bar whose initial state is expressed by $\varphi(x)-\chi(x)$ and whose ends are kept at temperature zero. The two functions $v$ and $w$ just considered,%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{185}{X}{165}\DHead{165}{\footnotesize CONCERNING THE MATHEMATICAL THEORY OF HEAT.}}%
\Folio{L0185}{Volume I\enspace / \enspace X}{contents-a}{\PrintNumber{L0185}{165}}%
when added, form a new function of $x$ and $t$ satisfying all the conditions in (2). Indeed, each satisfies equation (1), so their sum does too. Since the first reduces to $F(t)$ at $x=0$ and the second vanishes in that case, their sum evidently satisfies the second condition in (2). The same holds for the third condition. The fourth is also plainly satisfied by the sum $v+w$ we have just formed, since $v$ reduces to $\chi(x)$ and $w$ to $\varphi(x)-\chi(x)$ when the time is set to zero. The sum $v+w$ is therefore the required function $u$.

The procedure just described amounts to keeping one end of a bar at temperature $F(t)$ and the other at $f(t)$ without prescribing an arbitrary initial state for this bar. We then consider a second bar whose ends are kept at temperature zero and whose initial state is the difference between the arbitrary initial state $\varphi(x)$ and the initial state of the first bar, and add the expressions for the changing states of the two bars.

The search for $v$ can in turn be divided into two simpler questions. To obtain a function satisfying the first 3 conditions in (2), we need only find first an expression $v'$ that satisfies the first and third conditions and vanishes at $x=0$, and then a second expression $v''$ that satisfies the first and second conditions and becomes zero at $x=\pi$. Their sum $v'+v''$ will evidently satisfy the first 3 conditions in (2) and can accordingly be taken for $v$.

It is easy to see that these new functions $v'$ and $v''$ can be obtained in the same manner. Once one of them, say the first, $v'$, has been found, the other, $v''$, follows immediately. It suffices to substitute $F(t)$ for the arbitrary function $f(t)$ in the expression $v'$ and at the same time replace $x$ by $\pi-x$. The expression $v'$ so modified evidently continues to satisfy equation (1), and at $x=0$, $x=\pi$ it reduces, respectively, to $F(t)$ and to zero. It can therefore be taken for $v''$.

The whole difficulty of the problem we set out to solve therefore reduces to finding a function $v'$ of $x$ and $t$ that%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{186}{X}{166}\DHead{166}{\footnotesize SOLUTION OF A QUESTION}}%
\Folio{L0186}{Volume I\enspace / \enspace X}{contents-a}{\PrintNumber{L0186}{166}}%
satisfies the 3 conditions of fulfilling equation (1), vanishing at $x=0$, and reducing to $f(t)$ at $x=\pi$.

The equation:
\[
\frac{\partial u}{\partial t}=\frac{\partial^2u}{\partial x^2}
\]
is satisfied by a particular solution of the form:
\begin{equation*}
r\cos\alpha t+s\sin\alpha t,\tag*{(3)}
\end{equation*}
where $\alpha$ denotes an arbitrary constant and $r$ and $s$ are functions of $x$ and $\alpha$ independent of $t$. Indeed, differentiating the preceding expression once with respect to $t$ and twice with respect to $x$ and equating the results gives:
\[
\frac{\partial^2r}{\partial x^2}\cos\alpha t+\frac{\partial^2s}{\partial x^2}\sin\alpha t=\alpha s\cos\alpha t-\alpha r\sin\alpha t,
\]
an equation that evidently holds for any $x$ and $t$ if the functions $r$ and $s$ are such that:
\begin{equation*}
\frac{\partial^2r}{\partial x^2}=\alpha s,\quad\frac{\partial^2s}{\partial x^2}=-\alpha r.\tag*{(4)}
\end{equation*}
Since these simultaneous differential equations are linear and have constant coefficients, their complete solutions are easy to find. Both equations are of the second order, so the general values of $r$ and $s$ each contain two arbitrary constants. These 4 constants can be used to impose two conditions on each of the functions $r$ and $s$. Choose them so that $r=0$, $s=0$ when $x=0$, and $r=1$, $s=0$ on setting $x=\pi$. Let $R$ and $S$ denote the values of $r$ and $s$ so specialized. We obtain the expression:
\begin{equation*}
R\cos\alpha t+S\sin\alpha t\tag*{(5)}
\end{equation*}
which, in addition to satisfying the equation:
\[
\frac{\partial u}{\partial t}=\frac{\partial^2u}{\partial x^2}
\]
has the two properties of vanishing at $x=0$ and reducing to $\cos\alpha t$ at $x=\pi$. The preceding expression, multiplied by $\psi(\alpha)d\alpha$ with $\psi(\alpha)$ denoting an entirely arbitrary function of $\alpha$, and integrated%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{187}{X}{167}\DHead{167}{\footnotesize CONCERNING THE MATHEMATICAL THEORY OF HEAT.}}%
\Folio{L0187}{Volume I\enspace / \enspace X}{contents-a}{\PrintNumber{L0187}{167}}%
from $\alpha=0$ to $\alpha=\infty$, gives the following new function of $x$ and $t$:
\[
\int_0^\infty(R\cos\alpha t+S\sin\alpha t)\psi(\alpha)d\alpha,
\]
which likewise satisfies the equation:
\[
\frac{\partial u}{\partial t}=\frac{\partial^2u}{\partial x^2},
\]
vanishes at $x=0$ and becomes:
\[
\int_0^\infty\psi(\alpha)\cos\alpha t\,d\alpha,
\]
at $x=\pi$. Since the function $\psi(\alpha)$ is arbitrary, we can choose it so that the preceding integral equals the given function $f(t)$ for every positive value of $t$. By the well-known theorem of Mr. \textsc{Fourier} (\textit{Théorie de la chaleur}, art. 346, p. 431), the function $\psi(\alpha)$ satisfying this condition is given by the equation:
\[
\psi(\alpha)=\frac{2}{\pi}\int_0^\infty\cos\alpha\mu f(\mu)d\mu,
\]
in which $\mu$ is an auxiliary variable that disappears on definite integration. Substituting this value of $\psi(\alpha)$ into the expression obtained above gives the new expression:
\begin{equation*}
\frac{2}{\pi}\int_0^\infty\int_0^\infty(R\cos\alpha t+S\sin\alpha t)f(\mu)\cos\alpha\mu\,d\alpha\,d\mu,\tag*{(6)}
\end{equation*}
which satisfies the 3 conditions of fulfilling the equation:
\[
\frac{\partial u}{\partial t}=\frac{\partial^2u}{\partial x^2},
\]
of vanishing at $x=0$, and of becoming $f(t)$ at $x=\pi$. This expression can therefore be taken for $v'$. If in the preceding expression we replace $x$ by $\pi-x$ and $f(\mu)$ by $F(\mu)$, we obtain a new expression that can be taken for $v''$. It then remains only to form the third part $w$ of the solution.

This third part, as we saw earlier, expresses the successive states of a bar whose two ends are kept at temperature zero and whose initial state is $\varphi(x)-\chi(x)$, where $\varphi(x)$ is a function%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{188}{X}{168}\DHead{168}{\footnotesize SOLUTION OF A QUESTION}}%
\Folio{L0188}{Volume I\enspace / \enspace X}{contents-a}{\PrintNumber{L0188}{168}}%
given initially and $\chi(x)$ denotes the function of $x$ to which the sum $v'+v''=v$ reduces on setting $t=0$. Although, as noted above, solving our problem requires only one of the infinitely many functions that satisfy the first 3 conditions in (2), the choice makes a difference. The calculation simplifies remarkably if we choose for $v$ a function for which we can tell in advance the function $\chi(x)$ to which it reduces for $t=0$. We can then form the third part $w$ immediately, since this part involves $\chi(x)$. The value of $v$ obtained above does not offer this convenience, but one that meets the requirement is easy to obtain by slightly modifying the analysis we have just used. To show this, we return to the argument following expression (5).

When the variable $t$ in this expression is replaced by $t-\mu$, with $\mu$ denoting a new arbitrary quantity independent of $\alpha$, $x$, and $t$, the expression still satisfies the equation:
\[
\frac{\partial u}{\partial t}=\frac{\partial^2u}{\partial x^2}
\]
and still vanishes at $x=0$ for every positive or negative value of $t$, but at $x=\pi$ it reduces to $\cos\alpha(t-\mu)$.

Multiplying the expression thus modified by $\frac{1}{\pi}f(\mu)\,d\alpha\,d\mu$ and integrating from $\mu=0$, $\alpha=0$ to $\mu=\infty$, $\alpha=\infty$ gives the following new function of $x$ and $t$:
\begin{equation*}
\frac{1}{\pi}\int_0^\infty\int_0^\infty(R\cos\alpha(t-\mu)+S\sin\alpha(t-\mu))f(\mu)\,d\alpha\,d\mu,\tag*{(7)}
\end{equation*}
which still satisfies the equation:
\[
\frac{\partial u}{\partial t}=\frac{\partial^2u}{\partial x^2},
\]
vanishes at $x=0$, and reduces to:
\[
\frac{1}{\pi}\int_0^\infty\int_0^\infty\cos\alpha(t-\mu)f(\mu)\,d\alpha\,d\mu,
\]
on setting $x=\pi$. The value of this double integral is known from the%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{189}{X}{169}\DHead{169}{\footnotesize CONCERNING THE MATHEMATICAL THEORY OF HEAT.}\DSig{G. Lejeune Dirichlet’s Works.}{22}}%
\Folio{L0189}{Volume I\enspace / \enspace X}{contents-a}{\PrintNumber{L0189}{169}}%
theorem of Mr. \textsc{Fourier}. Since integration with respect to $\mu$ extends only from $\mu=0$ to $\mu=\infty$, the value is $f(t)$ when $t$ is positive and is zero when the time $t$ is negative. Formula (7) therefore expresses the changing states of a bar whose two ends were kept at temperature zero throughout the infinite time preceding the instant corresponding to $t=0$, and whose second end from that time on is kept at temperature $f(t)$, while the first remains at temperature zero. Now it is evident that a bar whose two ends have been kept at temperature zero for an infinite time has acquired that same temperature throughout. Thus expression (7) must vanish for every value of $x$ less than $\pi$ on setting $t=0$. This same consequence could readily be obtained by examining expression (7) alone, without any physical considerations.

Take expression (7) for $v'$ and the expression derived from it by changing $f(\mu)$ into $F(\mu)$ and $x$ into $\pi-x$ for $v''$. The sum $v'+v''$ then vanishes at $t=0$, and the function $\chi(x)$ will be zero. The third part $w$ will express the changing states of a bar whose two ends are kept at temperature zero and whose initial state is expressed by the known function $\varphi(x)$. This third part $w$ is given by the following formula, in which the sign $\Dsum$ refers to all positive integer values of $i$:
\[
\frac{2}{\pi}\Dsum e^{-i^2\pdot t}\sin ix\int_0^\pi\varphi(\mu)\sin i\mu\,d\mu,
\]
(\textit{Théorie de la chaleur}, art. 252, p. 436).

The value of $v'$ in (7) has a rather complicated form. So does the second part $v''$. Both expressions are much simplified by giving them a form analogous to that of the third part, that is, by expanding them in series of sines of multiples of $x$. This expansion is evidently permissible, since the variable $x$ need take only values less than $\pi$ in the expression $v'$ in (7) and in the analogous expression $v''$. To put the function (7) into such a series, we need only expand $R$ and $S$, the only terms involving the variable $x$. Thus let:
\begin{equation*}
R=\Dsum b_i\sin ix,\quad S=\Dsum c_i\sin ix\tag*{(8)}
\end{equation*}
the sign $\Dsum$ referring, as before, to the positive integer values%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{190}{X}{170}\DHead{170}{\footnotesize SOLUTION OF A QUESTION}}%
\Folio{L0190}{Volume I\enspace / \enspace X}{contents-a}{\PrintNumber{L0190}{170}}%
of $i$. The coefficients $b_i$ and $c_i$, which can depend only on $\alpha$, are given according to the familiar theory of sine series by these definite integrals:
\begin{equation*}\tag*{(9)}
b_i=\frac{2}{\pi}\int_0^\pi R\sin ix\,dx,\quad c_i=\frac{2}{\pi}\int_0^\pi S\sin ix\,dx.
\end{equation*}

\noindent The values of these two definite integrals can be obtained without solving the differential equations (4).

To do this, in the preceding expressions for $b_i$ and $c_i$ we replace $R$ and $S$ by the second derivatives $-\frac{1}{\alpha}\cdot\frac{\partial^2S}{\partial x^2}$, $\frac{1}{\alpha}\cdot\frac{\partial^2R}{\partial x^2}$, which are respectively equal to them by equations (4), of which $R$ and $S$ are particular solutions. Then integrate the expressions for $b_i$ and $c_i$ by parts twice, noting that at the first limit $x=0$, the quantities $\sin ix$, $R$ and $S$ vanish, while at the second limit $x=\pi$ we have $\sin i\pi=0$, $R=1$, $S=0$. This gives:
\begin{align*}
b_i&=\frac{2}{\pi}\cdot\frac{i^2}{\alpha}\int_0^\pi S\sin ix\,dx,\\
c_i&=-\frac{2}{\pi}\cdot\frac{i\cos i\pi}{\alpha}-\frac{2i^2}{\pi\alpha}\int_0^\pi R\sin ix\,dx.
\end{align*}

\noindent But by equations (9), the two preceding integrals equal $\frac{\pi}{2}b_i$ and $\frac{\pi}{2}c_i$, respectively. Substituting these values gives the following two relations between $b_i$ and $c_i$:
\[
b_i=\frac{i^2}{\alpha}c_i,\quad c_i=-\frac{2}{\pi}\cdot\frac{i\cos i\pi}{\alpha}-\frac{i^2}{\alpha}b_i,
\]

\noindent from which we obtain:
\[
b_i=-\frac{2}{\pi}\cdot\frac{i^3\cos i\pi}{\alpha^2+i^4},\quad c_i=-\frac{2}{\pi}\cdot\frac{i\alpha\cos i\pi}{\alpha^2+i^4}.
\]

\noindent Insert these values of the coefficients $b_i$ and $c_i$ into $R$ and $S$ in (8), substitute $R$ and $S$ so transformed into expression (7), and interchange the order of the signs $\Dsum$ and $\int$. Expression (7) then becomes:
\begin{equation*}\tag*{(10)}
-\frac{1}{\pi}\int_0^\infty f(\mu)\,d\mu\,\Dsum\frac{2i\cos i\pi\sin ix}{\pi}\left(\int_0^\infty\frac{i^2\cos\alpha(t-\mu)}{\alpha^2+i^4}\,d\alpha+\int_0^\infty\frac{\alpha\sin\alpha(t-\mu)}{\alpha^2+i^4}\,d\alpha\right).
\end{equation*}

\noindent The two integrals with respect to $\alpha$ in this expression are easy to%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{191}{X}{171}\DHead{171}{\footnotesize CONCERNING THE MATHEMATICAL THEORY OF HEAT.}\DSig{}{22\textsuperscript{*}}}%
\Folio{L0191}{Volume I\enspace / \enspace X}{contents-a}{\PrintNumber{L0191}{171}}%
obtain by the known formulas. As is well known:
\[
\int_0^\infty\frac{b\cos\alpha l}{b^2+\alpha^2}\,d\alpha=\frac{\pi}{2}e^{\mp bl},\quad\int_0^\infty\frac{\alpha\sin\alpha l}{\alpha^2+b^2}\,d\alpha=\pm\frac{\pi}{2}e^{\mp bl},
\]

\noindent where $b$ denotes a positive quantity and the upper or lower sign applies according as $l$ is positive or negative. Comparing these results with the preceding integrals, we see that both integrals have the value $\frac{\pi}{2}e^{-i^2(t-\mu)}$ when $t-\mu$ is positive, and that when $t-\mu$ is negative they have the respective values:
\[
\frac{\pi}{2}e^{i^2(t-\mu)},\quad-\frac{\pi}{2}e^{i^2(t-\mu)},
\]

\noindent which differ only in sign. Thus the sum of the integrals is $\pi e^{-i^2(t-\mu)}$ or zero according as $t-\mu$ is positive or negative. It follows that the series in formula (10) can be replaced by:
\begin{equation*}\tag*{(11)}
2\Dsum ie^{-i^2(t-\mu)}\cos i\pi\sin ix,
\end{equation*}

\noindent when $t-\mu$ is positive, that is, as long as $\mu$ is less than $t$, and that it reduces to zero when $\mu$ exceeds $t$. The function of $\mu$ to be integrated from $\mu=0$ to $\mu=\infty$, of which this series is a factor, therefore also vanishes for all values of $\mu$ greater than $t$.

We can therefore integrate from $\mu=0$ only to $\mu=t$. Changing the upper limit of integral (10) in this way, and replacing the series in it by expression (11), which equals it whenever $\mu<t$, that is, throughout the interval of integration, puts expression (10) in the following simple form:
\[
-\frac{2}{\pi}\int_0^t f(\mu)\,d\mu\,\Dsum ie^{-i^2(t-\mu)}\cos i\pi\sin ix,
\]

\noindent or, equivalently, interchanging the order of the signs $\int$ and $\Dsum$:
\[
-\frac{2}{\pi}\Dsum ie^{-i^2t}\cos i\pi\sin ix\int_0^t e^{i^2\mu}f(\mu)\,d\mu.
\]

Having thus obtained the first part $v'$ of the solution, we deduce the second part $v''$ by changing $x$ into $\pi-x$ and $f(\mu)$ into $F(\mu)$. If we then add $v'$ and $v''$ to the third part $w$ formed above, we obtain the following expression for the varying temperature $u$ at the point whose abscissa is $x$:%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{192}{X}{172}\DHead{172}{\footnotesize QUESTION CONCERNING THE THEORY OF HEAT.}}%
\Folio{L0192}{Volume I\enspace / \enspace X}{contents-a}{\PrintNumber{L0192}{172}}%
\begin{align*}
u={}&-\frac{2}{\pi}\Dsum ie^{-i^2t}\cos i\pi\sin ix\int_0^t e^{i^2\mu}f(\mu)\,d\mu\\
&-\frac{2}{\pi}\Dsum ie^{-i^2t}\sin ix\int_0^t e^{i^2\mu}F(\mu)\,d\mu\\
&+\frac{2}{\pi}\Dsum e^{-i^2t}\sin ix\int_0^\pi\varphi(\mu)\sin i\mu\,d\mu.
\end{align*}

\noindent This expression differs somewhat in form from the result given by Mr. \textsc{Fourier}. To make it agree with the formula in the memoir already cited, we must replace the integral in the first part $v'$ of $u$ by the expression given by integration by parts:
\[
\frac{e^{i^2t}f(t)-f(0)}{i^2}-\frac{1}{i^2}\int_0^t e^{i^2\mu}f'(\mu)\,d\mu,
\]

\noindent where $f'(\mu)$ denotes the derivative of $f(\mu)$.

The first part $v'$ thus becomes:
\[
-\frac{2}{\pi}f(t)\Dsum\frac{\cos i\pi\sin ix}{i}+\frac{2}{\pi}\Dsum e^{-i^2t}\cos i\pi\frac{\sin ix}{i}\left(f(0)+\int_0^t e^{i^2\mu}f'(\mu)\,d\mu\right).
\]

\noindent Now substituting for $\Dsum\frac{\cos i\pi\sin ix}{i}$ its known value $-\frac{1}{2}x$ gives $v'$ in the form:
\[
\frac{x}{\pi}f(t)+\frac{2}{\pi}\Dsum e^{-i^2t}\cos i\pi\frac{\sin ix}{i}\left(f(0)+\int_0^t e^{i^2\mu}f'(\mu)\,d\mu\right).
\]

Treating $v''$ in the same way and then adding the 3 parts $v'$, $v''$, and $w$ gives the expression for the temperature $u$ in the form given by Mr. \textsc{Fourier}.

\DRule%
\par\endgroup%
\Needspace{.49\textheight}\bigskip%
\DMarkPage{L0193}{XI. Reciprocity}%
\begingroup%
\PrintInfo{\DPage{193}{XI}{173}\DHead{}{}}%
\PrintInfo{\DPage{194}{XI}{174}\DHead{}{}}%
\Folio{L0193}{Volume I\enspace / \enspace XI}{contents-a}{\PrintNumber{L0193}{173}--\PrintNumber{L0194}{174}}%
\begin{center}
{\Large PROOF OF A PROPERTY\\
ANALOGOUS TO THE LAW OF RECIPROCITY THAT\\
HOLDS BETWEEN ANY TWO\\
PRIME NUMBERS.\par}

\smallskip

\textsc{by}

\smallskip

{\large MR. G. LEJEUNE DIRICHLET,\par}

\textsc{prof. of math.}
\end{center}

\smallskip

\DBand{\textls{Crelle}, Journal für die reine und angewandte Mathematik, vol. 9 pp. 379---389.}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{195}{XI}{175}\DHead{}{}}%
\Folio{L0195}{Volume I\enspace / \enspace XI}{contents-a}{\PrintNumber{L0195}{175}}%
\begin{center}
{\large PROOF OF A PROPERTY ANALOGOUS TO THE LAW OF\\
RECIPROCITY THAT HOLDS BETWEEN ANY TWO\\
PRIME NUMBERS.\par}
\end{center}
\DRule

In a memoir just published in the proceedings of the Royal Society of Göttingen, Mr. \textsc{Gauss} has extended the domain of indeterminate analysis to expressions of the form $t+u\sqrt{-1}$, where $t$ and $u$ denote positive or negative integers. This great geometer recognized that expressions of this kind are entirely analogous in their properties to the real integers, which they include as a special case. The analogy is so close in this respect that the statements of most of the known theorems concerning real integers can be carried over almost word for word to the theory of numbers thus generalized. The proofs are another matter and appear to present new difficulties, except in the case of the very simple theorems that follow directly from the fundamental notions. By applying induction to questions of a higher order, Mr. \textsc{Gauss} arrived at a proposition equal in simplicity and elegance to the theorem so celebrated under the name of the law of reciprocity. The illustrious author considers the proof of this new theorem to present great difficulties and defers it to another memoir, where it will be set out together with the proof of a more general proposition. I propose in this memoir to prove the theorem in question by very simple considerations that may deserve a moment's attention because they can be applied equally well to other questions\DMark{*)}\PrintNote{L0195-1}{175}{\DMark{*)}\, In place of expressions of the form $t+u\sqrt{-1}$, one may consider those of the more general form $t+u\sqrt{a}$, where $a$ has no square divisor. Expressions of this kind, viewed in the same way, give rise to theorems analogous to the one that is the subject of this memoir and admitting a completely similar proof.}.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{196}{XI}{176}\DHead{176}{\footnotesize PROOF OF A PROPERTY ANALOGOUS TO THE LAW OF RECIPROCITY}}%
\Folio{L0196}{Volume I\enspace / \enspace XI}{contents-a}{\PrintNumber{L0196}{176}}%
I shall begin by stating a few definitions and proving several preliminary propositions, most of which are already found in the memoir cited above.

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 1.
\end{center}

An expression of the form $g+h\sqrt{-1}$, in which $g$ and $h$ denote real integers, zero included, will be called a complex integer. It follows that the real integers are special cases of complex integers. With this definition in place, the meaning to be assigned to the words divisibility and congruence requires no explanation. Just as every real number is divisible by $\pm1$, every complex number is to be regarded as containing the factors $\pm1$, $\pm\sqrt{-1}$. A complex number will be called prime when it cannot be decomposed into two factors each different from $\pm1$ and $\pm\sqrt{-1}$. Let us see how we can tell from this whether a complex number $g+h\sqrt{-1}$ is prime. For this purpose we shall distinguish two cases according as the two terms $g$, $h$ of the complex number are or are not both different from zero. The second of these two cases appears to split into two, since the surviving term may be real or may be the product of $\sqrt{-1}$ and a real number. But it is easy to see that this comes to the same thing, since if $h\sqrt{-1}$ is prime, $h$ is likewise prime, and conversely. Now for a real number $q$ regarded as complex to be prime, it must first be prime in the ordinary sense as well. This is insufficient on its own. Apart from its sign it must also be of the form $4n+3$, for if it had the form $4n+1$, which always entails the form $c^2+d^2$, it could be decomposed into the factors $c+d\sqrt{-1}$ and $c-d\sqrt{-1}$. Conversely, every real prime $q$ that is of the form $4n+3$ apart from its sign must also be regarded as prime in the theory of complex numbers. For if we had
\[q=(c+d\sqrt{-1})(e+f\sqrt{-1}),\]
we would also have
\[q=(c-d\sqrt{-1})(e-f\sqrt{-1})\]
and hence on multiplying we would obtain
\[q^2=(c^2+d^2)(e^2+f^2),\]
an impossible equation, since $q$ cannot divide the sum of two squares.%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{197}{XI}{177}\DHead{177}{\footnotesize THAT HOLDS BETWEEN ANY TWO PRIME NUMBERS.}\DSig{G. Lejeune Dirichlet’s Works.}{23}}%
\Folio{L0197}{Volume I\enspace / \enspace XI}{contents-a}{\PrintNumber{L0197}{177}}%
Let us consider, secondly, the case in which neither of the two terms of the expression $g+h\sqrt{-1}$ vanishes. For it then to represent a complex prime, it is necessary and sufficient that $g^2+h^2$ be a real prime. To see this, suppose that $g+h\sqrt{-1}$ can be decomposed into the two factors $c+d\sqrt{-1}$ and $e+f\sqrt{-1}$. Then $g-h\sqrt{-1}$ will be the product of $c-d\sqrt{-1}$ and $e-f\sqrt{-1}$, and we find
\[g^2+h^2=(c^2+d^2)(e^2+f^2),\]
that is, $g^2+h^2$ is equal to a composite number. Conversely, if $g^2+h^2$ is a composite real number, $g+h\sqrt{-1}$ is likewise a composite complex number. This is evident when $g$, $h$ have a common factor. If there is no such factor, $g^2+h^2$ has only real prime divisors $4n+1$. Let $p=c^2+d^2$ be one of these divisors. We then have
\[g^2\equiv-h^2,\quad c^2\equiv-d^2\Dmod{p}\]
and hence on multiplying and transposing,
\[(cg+dh)(cg-dh)\equiv0\Dmod{p},\]
from which we conclude that $\frac{cg\pm dh}{p}$ is an integer when the appropriate sign is chosen. On the other hand we have
\[p(g^2+h^2)=(cg\pm dh)^2+(ch\mp dg)^2,\]
an equation which evidently requires $\frac{ch\mp dg}{p}$ to be an integer whenever $\frac{cg\pm dh}{p}$ is, the upper and lower signs corresponding. This being so, it is evident that the quotient
\[\frac{g+h\sqrt{-1}}{c\pm d\sqrt{-1}}=\frac{cg\pm dh}{p}+\frac{ch\mp dg}{p}\sqrt{-1}\]
is a complex integer and that $g+h\sqrt{-1}$ is consequently a composite number. Thus, if $g^2+h^2$ is a real prime, $g+h\sqrt{-1}$ is a complex prime, and conversely.

It follows from this discussion that there are two different kinds of primes. Those of the first kind reduce to a single term and, apart from the sign or the factor $\pm\sqrt{-1}$, are simply%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{198}{XI}{178}\DHead{178}{\footnotesize PROOF OF A PROPERTY ANALOGOUS TO THE LAW OF RECIPROCITY}}%
\Folio{L0198}{Volume I\enspace / \enspace XI}{contents-a}{\PrintNumber{L0198}{178}}%
real primes of the form $4n+3$. For simplicity we shall always suppose them free of the factor $\sqrt{-1}$.

Those of the second kind arise from real primes that are sums of two squares, all of which except 2 are of the form $4n+1$. If $c+d\sqrt{-1}$ denotes a prime of this kind (except $\pm(1+\sqrt{-1})$, $\pm(1-\sqrt{-1})$, which arise from the number 2), it is evident that the real integers $c$, $d$ are one even and the other odd. Thus for greater uniformity in what follows we shall take $d$ to be even. This is permissible because if $d$ is odd, one need only multiply by $\sqrt{-1}$. This gives the number $-d+c\sqrt{-1}$, which is also prime and is so closely related to the preceding one that knowing the properties of one suffices to judge those of the other.

We conclude these preliminaries by proving a theorem that we shall need later. Suppose that the real terms $A$ and $B$ of the complex number $A+B\sqrt{-1}$ are relatively prime (which excludes the case in which one is zero), and that $g+h\sqrt{-1}$ is any complex number. I say that there always exists a real integer $s$ such that
\[s\equiv g+h\sqrt{-1}\Dmod{A+B\sqrt{-1}}.\]
Indeed, the congruence in question amounts to the equation
\[s-g-h\sqrt{-1}=(\varphi+\psi\sqrt{-1})(A+B\sqrt{-1})\]
or to the equations
\[s-g=A\varphi-B\psi,\quad -h=A\psi+B\varphi.\]
The last can evidently be solved because $A$ and $B$ have no common divisor, and it is equally clear that the first will then give an integer value for $s$.

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 2.
\end{center}

With these preliminaries in place we come to the actual subject of this memoir, which is to consider complex numbers according as they are or are not quadratic residues of one another. According to the familiar definition, the number $\alpha+\beta\sqrt{-1}$ is or is not a quadratic residue of $A+B\sqrt{-1}$ according as there exists or does not exist an expression $x+y\sqrt{-1}$ such that $(x+y\sqrt{-1})^2-\alpha-\beta\sqrt{-1}$ is divisible by $A+B\sqrt{-1}$. To decide whether a%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{199}{XI}{179}\DHead{179}{\footnotesize THAT HOLDS BETWEEN ANY TWO PRIME NUMBERS.}\DSig{}{23\textsuperscript{*}}}%
\Folio{L0199}{Volume I\enspace / \enspace XI}{contents-a}{\PrintNumber{L0199}{179}}%
complex number is a quadratic residue of a composite complex number, it is enough, just as in the case of real numbers, to consider the various prime factors of the divisor. We shall therefore suppose in what follows that the divisor or modulus $A+B\sqrt{-1}$ is a prime. To begin with the simplest case, let us consider a prime $q$ of the first kind and seek to determine whether $\alpha+\beta\sqrt{-1}$, an expression that we suppose is indivisible by $q$ and in which $\beta$ may be zero, is a quadratic residue of $q$. In the expression $t+u\sqrt{-1}$, assign each of the letters $t$ and $u$ the values $0$, $1$, $2$, $3$, $\Ddots{3}$, $q-1$, and exclude the combination $0$, $0$. We shall have $q^2-1$ numbers whose totality we shall denote by $(k)$. This being so, let us distinguish two cases according as $\alpha+\beta\sqrt{-1}$ is or is not a residue\DMark{*)}\PrintNote{L0199-1}{179}{\DMark{*)}\, Since quadratic residues, or residues of the second degree, are the only ones considered in this memoir, we shall omit the word quadratic for brevity.} of $q$, and begin by examining the latter. The set $(k)$ can in this case be partitioned into groups each consisting of two numbers whose product is $\equiv\alpha+\beta\sqrt{-1}\Dmod{q}$. Indeed, let $r+s\sqrt{-1}$ be any one of the numbers $(k)$ and let $r'+s'\sqrt{-1}$ be the one that is to form a group with it. We must therefore have
\[(r+s\sqrt{-1})(r'+s'\sqrt{-1})\equiv\alpha+\beta\sqrt{-1}\Dmod{q},\]
that is,
\[rr'-ss'\equiv\alpha,\quad rs'+sr'\equiv\beta\Dmod{q}.\]
These congruences can be replaced by
\[(r^2+s^2)r'\equiv\alpha r+\beta s,\quad(r^2+s^2)s'\equiv\beta r-\alpha s\Dmod{q}.\]
Since $r^2+s^2$ cannot be divisible by $q$, which is a prime $4n+3$, these congruences can be solved, and their solution will give for $r'$ and $s'$ a unique system of positive values less than $q$. It is also evident from our assumption that we can have neither $r'=0$ and $s'=0$ together nor $r'=r$ and $s'=s$ together. This suffices to show that the sequence $(k)$ can be partitioned into groups of the kind we have defined. Now the number of these groups, each consisting of two numbers whose product is $\equiv\alpha+\beta\sqrt{-1}\Dmod{q}$, is evidently $\frac{1}{2}(q^2-1)$. It follows that the product of the numbers $(k)$, which we shall denote by $K$, satisfies the congruence
\[(\alpha+\beta\sqrt{-1})^{\frac{1}{2}(q^2-1)}\equiv K\Dmod{q}.\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{200}{XI}{180}\DHead{180}{\footnotesize PROOF OF A PROPERTY ANALOGOUS TO THE LAW OF RECIPROCITY}}%
\Folio{L0200}{Volume I\enspace / \enspace XI}{contents-a}{\PrintNumber{L0200}{180}}%
Let us now come to the case in which $\alpha+\beta\sqrt{-1}$ is a residue of $q$. There are then two numbers in the sequence $(k)$ such that the square of each is $\equiv\alpha+\beta\sqrt{-1}\Dmod{q}$. If we denote one of them by $r+s\sqrt{-1}$, the other will be $q-r+(q-s)\sqrt{-1}$. Having removed these two numbers from the sequence $(k)$, we can partition the remaining numbers into groups, from which we conclude that their product is $\equiv(\alpha+\beta\sqrt{-1})^{\frac{1}{2}(q^2-3)}\Dmod{q}$. Since, on the other hand, we have
\[(r+s\sqrt{-1})(q-r+(q-s)\sqrt{-1})\equiv-(r+s\sqrt{-1})^2\equiv-(\alpha+\beta\sqrt{-1})\Dmod{q},\]
on multiplying we obtain
\[(\alpha+\beta\sqrt{-1})^{\frac{1}{2}(q^2-1)}\equiv-K\Dmod{q}.\]
The two cases we have just considered are covered by the following statement.

“We have
\[(\alpha+\beta\sqrt{-1})^{\frac{1}{2}(q^2-1)}\equiv\mp K\Dmod{q},\]
the upper or lower sign applying according as $\alpha+\beta\sqrt{-1}$ is or is not a residue of $q$.”

The upper sign must evidently be chosen when $\alpha=1$ and $\beta=0$, so it follows that we have
\[K\equiv-1\Dmod{q},\]
which is analogous to \textsc{Wilson}'s theorem. We can therefore replace $K$ by $-1$ in the penultimate congruence, which gives this very simple statement.

I.\quad “We have
\[(\alpha+\beta\sqrt{-1})^{\frac{1}{2}(q^2-1)}\equiv+1\quad\text{or}\quad(\alpha+\beta\sqrt{-1})^{\frac{1}{2}(q^2-1)}\equiv-1\Dmod{q}\]
according as $\alpha+\beta\sqrt{-1}$ is or is not a residue of $q$.”

If we denote by $\alpha'+\beta'\sqrt{-1}$ a second expression indivisible by $q$, we conclude immediately from this theorem that the product
\[(\alpha+\beta\sqrt{-1})(\alpha'+\beta'\sqrt{-1})\]
is a residue of $q$ when its two factors are both residues or both non-residues, and that this product is instead a non-residue when its factors are one a residue and the other a non-residue of $q$. Extending this result to a larger number of factors, we find the following proposition.

II.\quad “The product of any number of factors is or is not a residue of the prime $q$ according as there is an even or an odd number of non-residues of $q$ among these factors.”%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{201}{XI}{181}\DHead{181}{\footnotesize THAT HOLDS BETWEEN ANY TWO PRIME NUMBERS.}}%
\Folio{L0201}{Volume I\enspace / \enspace XI}{contents-a}{\PrintNumber{L0201}{181}}%
This theorem also holds for primes of the second kind, as will be seen below.

There is a simpler theorem than theorem I which serves the same purpose. To establish it, let us consider in turn the two cases in which $\alpha+\beta\sqrt{-1}$ is or is not a residue of $q$. In the first of these cases we have
\[\alpha+\beta\sqrt{-1}\equiv(t+u\sqrt{-1})^2\Dmod{q}\]
and consequently also
\[\alpha-\beta\sqrt{-1}\equiv(t-u\sqrt{-1})^2\Dmod{q}\]
from which we conclude, on multiplying and then raising to the power $\frac{1}{2}(q-1)$, that
\[(\alpha^2+\beta^2)^{\frac{1}{2}(q-1)}\equiv(t^2+u^2)^{q-1}\equiv1\Dmod{q}\]
or equivalently, using the very convenient sign employed by Mr. \textsc{Legendre},
\[\Dleg{\alpha^2+\beta^2}{q}=1.\]

Suppose secondly that $\alpha+\beta\sqrt{-1}$ is a non-residue of $q$. We shall then take two (real) numbers $\alpha'$ and $\beta'$ such that $\alpha'^2+\beta'^2+1$ is divisible by $q$. (The existence of such numbers follows from a known theorem of \textsc{Euler}. \textit{Théorie des nombres}. 3\textsuperscript{rd} ed. vol. I. p. 213.)

This being so, we shall have
\[\alpha'^2+\beta'^2\equiv-1\Dmod{q},\]
and consequently
\[\Dleg{\alpha'^2+\beta'^2}{q}=-1.\]
From this we conclude that $\alpha'+\beta'\sqrt{-1}$ is a non-residue of $q$, for if it were a residue, what we saw in the first case would require that
\[\Dleg{\alpha'^2+\beta'^2}{q}=1.\]
The product
\[(\alpha+\beta\sqrt{-1})(\alpha'+\beta'\sqrt{-1})=\alpha\alpha'-\beta\beta'+(\alpha\beta'+\beta\alpha')\sqrt{-1}\]
will therefore be a residue, and we shall have
\[\Dleg{(\alpha\alpha'-\beta\beta')^2+(\alpha\beta'+\beta\alpha')^2}{q}=1.\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{202}{XI}{182}\DHead{182}{\footnotesize PROOF OF A PROPERTY ANALOGOUS TO THE LAW OF RECIPROCITY}}%
\Folio{L0202}{Volume I\enspace / \enspace XI}{contents-a}{\PrintNumber{L0202}{182}}%
\noindent Now this expression can be put in the form
\[\Dleg{\alpha^2+\beta^2}{q}\Dleg{\alpha'^2+\beta'^2}{q}=1,\]
from which, on taking account of the equation
\[\Dleg{\alpha'^2+\beta'^2}{q}=-1,\]
we conclude that
\[\Dleg{\alpha^2+\beta^2}{q}=-1.\]
The two results we have just obtained can be combined in the following statement.

III.\quad “The expression $\alpha+\beta\sqrt{-1}$, which is supposed indivisible by the prime $q$ (of the first kind), is or is not a residue of $q$ according as we have
\[\Dleg{\alpha^2+\beta^2}{q}=+1\quad\text{or}\quad\Dleg{\alpha^2+\beta^2}{q}=-1.\text{”}\]
As a corollary, on setting $\beta=0$, $\alpha=0$ in turn, it follows that every real number $\alpha$ is a residue of $q$, as is every imaginary expression of the form $\beta\sqrt{-1}$.

\par\Needspace{6\baselineskip}%
\begin{center}\S. 3.\end{center}

We pass to moduli that are primes of the second kind. Let $A+B\sqrt{-1}$ denote such a number (with $B$ even), let $\alpha+\beta\sqrt{-1}$ denote any number indivisible by $A+B\sqrt{-1}$, and write for short
\[A^2+B^2=P,\]
where $P$ denotes a real prime $4n+1$.

Since by the very definition of a quadratic residue, $\alpha+\beta\sqrt{-1}$ is said to be a residue or a non-residue of $A+B\sqrt{-1}$ according as there exists or does not exist an expression $t+u\sqrt{-1}$ such that
\[(t+u\sqrt{-1})^2\equiv\alpha+\beta\sqrt{-1}\Dmod{A+B\sqrt{-1}},\]
and since, on the other hand, we can always find a real number $s$ satisfying the congruence
\[s\equiv t+u\sqrt{-1}\Dmod{A+B\sqrt{-1}},\]
we see that to decide whether $\alpha+\beta\sqrt{-1}$ is or is not a residue of $A+B\sqrt{-1}$,%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{203}{XI}{183}\DHead{183}{\footnotesize THAT HOLDS BETWEEN ANY TWO PRIME NUMBERS.}}%
\Folio{L0203}{Volume I\enspace / \enspace XI}{contents-a}{\PrintNumber{L0203}{183}}%
it suffices to determine whether the congruence
\[s^2\equiv\alpha+\beta\sqrt{-1}\Dmod{A+B\sqrt{-1}},\]
admits a solution. To see what its solvability depends on, let us replace it by the equivalent equation
\[s^2-\alpha-\beta\sqrt{-1}=(A+B\sqrt{-1})(\varphi+\psi\sqrt{-1}),\]
or, what comes to the same thing, by the equations
\[s^2-\alpha=A\varphi-B\psi,\quad-\beta=A\psi+B\varphi.\]
Multiplying the two equations by $A$ and $B$, respectively, and adding, we obtain
\[As^2-A\alpha-B\beta=P\varphi\]
from which we conclude
\[\Dleg{A\alpha+B\beta}{P}=\Dleg{A}{P}.\]

Conversely, we can prove that if the condition
\[\Dleg{A\alpha+B\beta}{P}=\Dleg{A}{P}\]
holds, $\alpha+\beta\sqrt{-1}$ is necessarily a residue of $A+B\sqrt{-1}$. In fact, it is easy to see that the condition assumed entails the equation
\[As^2-A\alpha-B\beta=P\varphi=(A^2+B^2)\varphi\DMark{*)}.\]\PrintNote{L0203-1}{183}{\DMark{*)}\, \textit{Théorie des nombres} vol. I. p. 240.}
Now this equation can be put in the form
\[A(s^2-A\varphi-\alpha)=B(B\varphi+\beta),\]
and since the numbers $A$, $B$ have no common divisor, $B\varphi+\beta$ must be divisible by $A$. Let us therefore put
\[B\varphi+\beta=-A\psi.\]
Substituting this expression into the last equation then gives
\[s^2-\alpha=A\varphi-B\psi.\]
This shows that the two equations necessary and sufficient for $\alpha+\beta\sqrt{-1}$ to be a residue of $A+B\sqrt{-1}$ follow from the condition
\[\Dleg{A\alpha+B\beta}{P}=\Dleg{A}{P}.\]

Having thus proved that if $\alpha+\beta\sqrt{-1}$ is a residue of $A+B\sqrt{-1}$ we have
\[\Dleg{A\alpha+B\beta}{P}=\Dleg{A}{P},\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{204}{XI}{184}\DHead{184}{\footnotesize PROOF OF A PROPERTY ANALOGOUS TO THE LAW OF RECIPROCITY}}%
\Folio{L0204}{Volume I\enspace / \enspace XI}{contents-a}{\PrintNumber{L0204}{184}}%
\noindent and that the converse holds as well, we can conclude that we have
\[\Dleg{A\alpha+B\beta}{P}=+\Dleg{A}{P}\quad\text{or}\quad\Dleg{A\alpha+B\beta}{P}=-\Dleg{A}{P}\]
according as $\alpha+\beta\sqrt{-1}$ is or is not a residue of $A+B\sqrt{-1}$.

This result can be simplified by observing that we always have
\[\Dleg{A}{P}=1.\]
To see this, consider the equation
\[P=A^2+B^2,\]
and decompose $A$ into its prime factors by setting
\[A=g\pdot g'\pdot g''\Ddots{3},\]
where the letters $g$, $g'$, $g''$, \Ddots{3} denote odd real primes, positive or negative. It follows directly from the preceding equation that we have
\[\Dleg{P}{g}=1,\]
from which, applying a known theorem and recalling that $P$ is of the form $4n+1$, we conclude that
\[\Dleg{g}{P}=1.\]
Similarly, we have
\[\Dleg{g'}{P}=1,\quad\Dleg{g''}{P}=1,\quad\Ddots{3},\]
and from this by multiplying we obtain
\[\Dleg{g\pdot g'\pdot g''\Ddots{3}}{P}=\Dleg{A}{P}=1,\]
as was to be proved. Taking advantage of this observation, we can recast the result obtained above as follows.

IV.\quad “Suppose that the number $\alpha+\beta\sqrt{-1}$ is indivisible by the prime of the second kind $A+B\sqrt{-1}$. If we set
\[A^2+B^2=P,\]
I say that $\alpha+\beta\sqrt{-1}$ will or will not be a residue of $A+B\sqrt{-1}$ according as we have
\[\Dleg{A\alpha+B\beta}{P}=+1\quad\text{or}\quad\Dleg{A\alpha+B\beta}{P}=-1.\text{”}\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{205}{XI}{185}\DHead{185}{\footnotesize THAT HOLDS BETWEEN ANY TWO PRIME NUMBERS.}\DSig{G. Lejeune Dirichlet’s Works.}{24}}%
\Folio{L0205}{Volume I\enspace / \enspace XI}{contents-a}{\PrintNumber{L0205}{185}}%
\noindent If we put
\[\Dleg{A\alpha+B\beta}{P}=\varepsilon,\quad\Dleg{A\alpha'+B\beta'}{P}=\varepsilon',\]
then by this theorem $\varepsilon$ will be $+1$ or $-1$ according as $\alpha+\beta\sqrt{-1}$ is or is not a residue of $A+B\sqrt{-1}$, and $\varepsilon'$ will have the same meaning with respect to $\alpha'+\beta'\sqrt{-1}$. Multiplying these expressions together, replacing $B^2$ by $P-A^2$, and taking account of the fact that
\[\Dleg{A}{P}=1,\]
we obtain
\[\varepsilon\varepsilon'=\Dleg{A(\alpha\alpha'-\beta\beta')+B(\alpha\beta'+\beta\alpha')}{P}.\]
Now this last expression corresponds to the product
\[(\alpha+\beta\sqrt{-1})(\alpha'+\beta'\sqrt{-1})=\alpha\alpha'-\beta\beta'+(\alpha\beta'+\beta\alpha')\sqrt{-1},\]
so it is easy to see that theorem II holds for primes of the second kind as well.

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 4.
\end{center}

Having established above the conditions under which a complex number is or is not a quadratic residue of any given prime, we shall show how to deduce from them the simplest expression for the distinguishing characteristics of the primes of which a given complex number is a residue. First, however, we observe that we may confine ourselves to the case in which the given number is prime. For if it is composite, it follows from theorem II, proved above, that its relation to any prime depends upon the relations of its prime factors to the same prime.

We begin with the prime $1+\sqrt{-1}$. By theorem III this number will or will not be a residue of a prime of the first kind $q$ according as we have
\[\Dleg{2}{q}=1\quad\text{or}\quad\Dleg{2}{q}=-1.\]
On the other hand, it is known that the first or the second case will occur according as $q$, taken positively, is of the form $8n+7$ or $8n+3$. Thus $1+\sqrt{-1}$%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{206}{XI}{186}\DHead{186}{\footnotesize PROOF OF A PROPERTY ANALOGOUS TO THE LAW OF RECIPROCITY}}%
\Folio{L0206}{Volume I\enspace / \enspace XI}{contents-a}{\PrintNumber{L0206}{186}}%
will be a residue of every prime of the form $8n+7$ and a non-residue of primes of the form $8n+3$. We pass to primes of the second kind. To decide whether $1+\sqrt{-1}$ is or is not a residue of such a number $A+B\sqrt{-1}$, it suffices by theorem IV to know whether
\[\Dleg{A+B}{P}=+1\quad\text{or}\quad\Dleg{A+B}{P}=-1,\]
where, as above, we have put
\[P=A^2+B^2.\]
Multiplying both sides of this equation by 2 gives the equation
\[2P=(A+B)^2+(A-B)^2.\]
Let us decompose the odd number $A+B$ into positive or negative prime factors $g$, $g'$, $g''$, \Ddots{3}, so that
\[A+B=g\pdot g'\pdot g''\Ddots{4}\]
We shall evidently have
\[\Dleg{2}{g}=\Dleg{P}{g}\]
and hence by the law of reciprocity,
\[\Dleg{2}{g}=\Dleg{g}{P}.\]
On the other hand, it follows from a known theorem that the left-hand side is $+1$ or $-1$ according as $g$ is of the form $8n\pm1$ or $8n\pm3$. Similarly, we have
\[\Dleg{2}{g'}=\Dleg{g'}{P},\quad\Dleg{2}{g''}=\Dleg{g''}{P},\quad\Ddots{4}\]
Taking the product, we obtain the equation
\[\Dleg{g\pdot g'\pdot g''\Ddots{3}}{P}=\Dleg{A+B}{P}=\pm1,\]
where the upper or lower sign is to be taken according as there is an even or an odd number of factors among $g$, $g'$, $g''$, \Ddots{3} of the form $8n\pm3$. Now it is evident that the product
\[A+B=g\pdot g'\pdot g''\Ddots{3}\]
will be of the form $8n\pm1$ or $8n\pm3$ according as the number of factors of the latter form is even or odd. From this and from what we saw above, the following theorem follows.

“$1+\sqrt{-1}$ is a quadratic residue or non-residue of the prime $A+B\sqrt{-1}$ according as we have $A+B\equiv\pm1$ or $A+B\equiv\pm3\Dmod{8}$.”%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{207}{XI}{187}\DHead{187}{\footnotesize THAT HOLDS BETWEEN ANY TWO PRIME NUMBERS.}\DSig{}{24\textsuperscript{*}}}%
\Folio{L0207}{Volume I\enspace / \enspace XI}{contents-a}{\PrintNumber{L0207}{187}}%
It may be observed that this statement includes what we found above concerning the relation of $1+\sqrt{-1}$ to primes of the first kind. The relation of $1-\sqrt{-1}$ to the various primes follows immediately from the preceding theorem.

Having finished with the number $1\pm\sqrt{-1}$, we shall turn to the other primes. Let $\alpha+\beta\sqrt{-1}$ denote a prime of the second kind (with $\beta$ even), and let $A+B\sqrt{-1}$ denote another prime of the same kind (with $B$ also even). Our aim is to determine the relation of the first to the second.

This relation is determined by a very simple theorem, namely that the first is or is not a residue of the second according as the second is or is not a residue of the first. To prove this theorem, let us write for short
\[\alpha^2+\beta^2=p,\quad A^2+B^2=P.\]
It follows from theorem IV that $\alpha+\beta\sqrt{-1}$ is or is not a residue of $A+B\sqrt{-1}$ according as we have
\[\Dleg{A\alpha+B\beta}{P}=+1\quad\text{or}\quad\Dleg{A\alpha+B\beta}{P}=-1.\]
Interchanging the numbers $\alpha+\beta\sqrt{-1}$ and $A+B\sqrt{-1}$, which does not change the expression $A\alpha+B\beta$, we conclude from the same proposition that $A+B\sqrt{-1}$ is or is not a residue of $\alpha+\beta\sqrt{-1}$ according as we have
\[\Dleg{A\alpha+B\beta}{p}=+1\quad\text{or}\quad\Dleg{A\alpha+B\beta}{P}=-1.\]
This shows that the proof of the theorem stated above reduces to showing that the equation
\[\Dleg{A\alpha+B\beta}{P}=\Dleg{A\alpha+B\beta}{p}\]
always holds. For this purpose we take the product of $p$ and $P$ and thus find
\[(A\alpha+B\beta)^2+(A\beta-B\alpha)^2=pP.\]
Since by hypothesis $A$ and $\alpha$ are odd and $B$ and $\beta$ even, $A\alpha+B\beta$ will be odd. Denoting its prime factors by $g$, $g'$, $g''$, \Ddots{3}, we have
\[A\alpha+B\beta=g\pdot g'\pdot g''\Ddots{3}\]
and the preceding equation immediately gives
\[\Dleg{p}{g}=\Dleg{P}{g},\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{208}{XI}{188}\DHead{188}{\footnotesize PROOF OF A PROPERTY ANALOGOUS TO THE LAW OF RECIPROCITY.}}%
\Folio{L0208}{Volume I\enspace / \enspace XI}{contents-a}{\PrintNumber{L0208}{188}}%
\noindent from which, by a known theorem, we conclude that
\[\Dleg{g}{p}=\Dleg{g}{P}.\]
Similarly, we have
\[\Dleg{g'}{p}=\Dleg{g'}{P},\quad\Dleg{g''}{p}=\Dleg{g''}{P},\quad\Ddots{3},\]
from which by multiplying we obtain
\[\Dleg{g\pdot g'\pdot g''\Ddots{3}}{p}=\Dleg{g\pdot g'\pdot g''\Ddots{3}}{P}\quad\text{or}\quad\Dleg{A\alpha+B\beta}{p}=\Dleg{A\alpha+B\beta}{P},\]
as was to be proved.

An analogous reciprocity holds when the two primes do not both belong to the second kind. To see this, let $q$ and $A+B\sqrt{-1}$ be two primes of the first and second kinds respectively. By theorem III the second will or will not be a residue of the first according as we have
\[\Dleg{A^2+B^2}{q}=\Dleg{P}{q}=+1\quad\text{or}\quad\Dleg{A^2+B^2}{q}=\Dleg{P}{q}=-1.\]
On the other hand, it follows from theorem IV that the first will or will not be a residue of the second according as
\[\Dleg{qA}{P}=\Dleg{q}{P}=+1\quad\text{or}\quad\Dleg{qA}{P}=\Dleg{q}{P}=-1.\]
These two results, combined with the equality
\[\Dleg{P}{q}=\Dleg{q}{P}\]
which follows from a known theorem, suffice to establish the reciprocity stated above. There remains only the case of two primes of the first kind. In this third case the reciprocity is evident, since we saw above that any real number is always a residue of every prime of the first kind. As the three cases we have just examined lead to the same result, we can state the following theorem, which is the one mentioned in the introduction to this memoir.

“Let $\alpha+\beta\sqrt{-1}$ and $A+B\sqrt{-1}$ (with $\beta$ and $B$ even and possibly zero) denote two complex primes. The first will or will not be a quadratic residue of the second according as the second is or is not a quadratic residue of the first.”

Berlin, in the month of September 1832.

\DRule%
\par\endgroup%
\Needspace{.49\textheight}\bigskip%
\DMarkPage{L0209}{XII. Fourteenth powers}%
\begingroup%
\PrintInfo{\DPage{209}{XII}{189}\DHead{}{}}%
\PrintInfo{\DPage{210}{XII}{190}\DHead{}{}}%
\Folio{L0209}{Volume I\enspace / \enspace XII}{contents-a}{\PrintNumber{L0209}{189}--\PrintNumber{L0210}{190}}%
\begin{center}
{\Large\bfseries PROOF OF FERMAT'S THEOREM\\
FOR THE CASE OF 14\textsuperscript{TH} POWERS.\par}
\end{center}

\begin{center}
{\small BY}
\end{center}

\begin{center}
MR. G. LEJEUNE DIRICHLET,\\
{\scriptsize PROF. OF MATH. IN BERLIN.}
\end{center}

\DBand{\textls{Crelle}, Journal für die reine und angewandte Mathematik, vol. 9 pp. 390---393.}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{211}{XII}{191}\DHead{}{}}%
\Folio{L0211}{Volume I\enspace / \enspace XII}{contents-a}{\PrintNumber{L0211}{191}}%
\begin{center}
{\large\bfseries PROOF OF FERMAT'S THEOREM FOR THE CASE\\
OF 14\textsuperscript{TH} POWERS.\par}
\end{center}
\DRule

If there are integers $t$, $u$, $v$ that satisfy the equation
\begin{equation*}\tag*{(1)}
t^{14}=u^{14}+v^{14},
\end{equation*}
it is clear that any common factor $\delta$ of two of them must also divide the third. We can therefore divide each by $\delta$ without changing the form of the equation in any way. It follows that in order to prove the impossibility of equation (1), we may regard the integers $t$, $u$, $v$ taken in pairs as free of any common factor. This being so, we must evidently suppose one of the integers even and the others odd, and the even number will be one of those on the right-hand side. We also see that if one of these numbers is divisible by $7$, it cannot be $t$, since $7$ can never divide the sum of two relatively prime squares. Since the equation is symmetric in $u$ and $v$, we may suppose that if one of these numbers is a multiple of $7$, it is $v$. Transposing the term in $u$ changes the equation to
\begin{equation*}\tag*{(2)}
t^{14}-u^{14}=v^{14}
\end{equation*}
which can be put in the form
\begin{equation*}\tag*{(3)}
(t^2-u^2)[(t^2-u^2)^6+7t^2u^2(t^4-t^2u^2+u^4)^2]=v^{14}.
\end{equation*}
Since the numbers $t$, $u$ were supposed relatively prime, $t^2-u^2$ and $tu$ likewise have no common divisor. The same holds for $t^2-u^2$ and $t^4-t^2u^2+u^4$, for any prime that divided both would divide
\[
t^4-t^2u^2+u^4-(t^2-u^2)^2=t^2u^2,
\]
and consequently also $tu$. The numbers $tu$ and $t^2-u^2$ would therefore have this same common divisor, contrary to what we have just proved. It follows, if we put for short
\[
t^2-u^2=\varphi,\quad tu(t^4-t^2u^2+u^4)=\psi,
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{212}{XII}{192}\DHead{192}{\footnotesize PROOF OF FERMAT'S THEOREM}}%
\Folio{L0212}{Volume I\enspace / \enspace XII}{contents-a}{\PrintNumber{L0212}{192}}%
\noindent that $\varphi$ and $\psi$, one of which is evidently even and the other odd, have no common divisor, and we shall have
\begin{equation*}\tag*{(4)}
\varphi((\varphi^3)^2+7\psi^2)=v^{14}.
\end{equation*}
We now distinguish two cases according as $v$ is or is not divisible by $7$. If we first suppose $v$ indivisible by $7$, the same will be true of $\varphi$. It follows from this and from the fact that $\varphi$ and $\psi$ are relatively prime that the two factors on the left-hand side are also relatively prime and consequently are both equal to 14\textsuperscript{th} powers. On the other hand, we conclude from a known theorem that the root of the odd 14\textsuperscript{th} power $(\varphi^3)^2+7\psi^2$ has the same form, $g^2+7h^2$, and we easily prove\DMark{*)}\PrintNote{L0212-1}{192}{\DMark{*)}\, To prove the assertion in question, we can proceed in much the same way as in our proof of an analogous theorem (vol. III of this Journal, pp. 359, 360). Theorems I (p. 355) and III (p. 358), together with their proofs, also hold when $a$ is negative. Supposing then that $a=-7$, the proof is completed as in the passage cited. It is even simpler, since we need not consider the infinite number of solutions of the equation $t^2-au^2=1$, which has only one when $a$ is negative.\DMark{\textsuperscript{1})}}\PrintNote{L0212-2}{192}{\DMark{\textsuperscript{1})}\, Of the passages cited, the first is found on pp. 28, 29, the second on p. 24, and the third on p. 27 of this edition of G. Lejeune Dirichlet’s Works.\hfill K.} that the integers $g$, $h$ satisfy the equation
\[
\varphi^3+\psi\sqrt{-7}=(g+h\sqrt{-7})^{14}
\]
in which the real parts and the coefficients of $\sqrt{-7}$ must be equated separately. Without expanding this expression, it is evident that the value it gives for $\psi$ is divisible by $7$. But $\psi$, being equal to
\[
tu(t^4-t^2u^2+u^4)=tu((t^2-u^2)^2+t^2u^2)
\]
cannot be divisible by $7$ unless $t$ or $u$ is, which would be contrary to the assumption made above. We have therefore proved that the case in which $v$ is assumed indivisible by $7$, as are $t$ and $u$, cannot occur. It remains to show that equation (2) cannot hold either if we take $v$ to be a multiple of $7$. On putting
\[
v=7w
\]
it becomes
\[
t^{14}-u^{14}=7^{14}w^{14}.
\]
This is the equation whose impossibility is to be proved. Without complicating the proof, we can replace the preceding equation by the more general equation
\begin{equation*}\tag*{(5)}
t^{14}-u^{14}=2^m7^{1+n}w^{14}
\end{equation*}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{213}{XII}{193}\DHead{193}{\footnotesize FOR THE CASE OF 14\textsuperscript{TH} POWERS.}\DSig{G. Lejeune Dirichlet’s Works.}{25}}%
\Folio{L0213}{Volume I\enspace / \enspace XII}{contents-a}{\PrintNumber{L0213}{193}}%
\noindent where the numbers $t$, $u$ are still supposed to have no common divisor, and $m$, $n$ denote positive integers (zero included).

Retaining all the previous designations, we can put the equation in the form
\[
\varphi((\varphi^3)^2+7\psi^2)=2^m7^{1+n}w^{14}.
\]
Since it evidently requires $\varphi$ to be divisible by $7$, let us put $\varphi=7\chi$. We shall thus have
\[
7^2\chi(\psi^2+7(7^2\chi^3)^2)=2^m7^{1+n}w^{14}.
\]
It is easy to see that the two factors $7^2\chi$ and $\psi^2+7(7^2\chi^3)^2$, the second of which is odd, have no common divisor. It follows that the preceding equation can hold only if, of $\psi^2+7(7^2\chi^3)^2$ and $7^2\chi$, the first is a 14\textsuperscript{th} power and the second is the product of such a power by $2^m7^{1+n}$. As for the first of these conditions, it requires, in view of what we saw above, that
\[
\psi+7^2\chi^3\sqrt{-7}=(r+s\sqrt{-7})^{14},
\]
that is,
\[
7^2\chi^3=\frac{(r+s\sqrt{-7})^{14}-(r-s\sqrt{-7})^{14}}{2\sqrt{-7}},
\]
where the integers $r$, $s$ are relatively prime, one even and the other odd, and the first is also indivisible by $7$. We can subject this expression to a transformation like the one we carried out on the left-hand side of equation (2). For this purpose it suffices to replace $t$ and $u$ on the left-hand side of equation (3) by $r+s\sqrt{-7}$ and $r-s\sqrt{-7}$ respectively. Proceeding in this way and writing for short
\[
(r^2+7s^2)(r^4-2\pdot7^2r^2s^2+7^2s^4)=R,
\]
we obtain
\[
7^2\chi^3=2\pdot7\pdot rs[R^2-(7\pdot4^3r^3s^3)^2]
\]
or equivalently, multiplying both sides by $7^4$,
\[
7^6\chi^3=2\pdot7^5rs(R+7(4rs)^3)(R-7(4rs)^3).
\]
It is easy to see that the three factors $2\pdot7^5rs$, $R+7(4rs)^3$, $R-7(4rs)^3$, taken in pairs, have no common divisor. It is evident first that if there is a common divisor, it can be neither $2$ nor $7$, since the last two numbers in question are odd and indivisible by $7$. Secondly, let $p$ be an odd prime different from $7$, and suppose that it is a%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{214}{XII}{194}\DHead{194}{\footnotesize PROOF OF FERMAT'S THEOREM FOR THE CASE OF 14\textsuperscript{TH} POWERS.}}%
\Folio{L0214}{Volume I\enspace / \enspace XII}{contents-a}{\PrintNumber{L0214}{194}}%
common divisor of two of the expressions in question. Mere inspection shows that $p$ will be a common factor of $rs$ and $R$. Then, on considering how the expression $R$ is formed from $r$ and $s$, it is evident that $p$ must divide both $r$ and $s$, which is absurd since $r$ and $s$ are relatively prime. We saw above that $7^2\chi$ had to be a 14\textsuperscript{th} power multiplied by $2^m7^{1+n}$. The left-hand side $7^6\chi^3$ of the last equation will therefore be the product of a power of the same degree and $2^{3m}7^{3+3n}$. It follows from this and from the fact that the three factors on the right-hand side are relatively prime that the last two are 14\textsuperscript{th} powers, and that the first is the product of such a power and $2^{3m}7^{3+3n}$. Thus we shall have
\[
2\pdot7^5rs=2^{3m}7^{3+3n}v'^{14},\quad R+7(4rs)^3=t'^{14},\quad R-7(4rs)^3=u'^{14}.
\]
It is easy to see that the right-hand side of the first of these equations can be put in the form $2^{3m}7^{6+n'}v'^{14}$, where $n'$ denotes a positive integer or zero. When $n$ is different from zero this is evident. If $n=0$, then for the right-hand side to equal the left-hand side, which is divisible by $7^5$, $v'$ must be a multiple of $7$. Accordingly, substituting $7v'$ for $v'$, the right-hand side again takes the required form. We can therefore replace the first of the preceding equations by
\[
4rs=2^{3m+1}7^{1+n'}v'^{14}.
\]
Taking the difference of the last two, comparing, and putting $v'^3=w'$ for short, we obtain
\[
t'^{14}-u'^{14}=2^{9m+4}7^{3n'+4}w'^{14}.
\]
This equation, in which $t'$ and $u'$ have no common divisor, is entirely similar to equation (5) from which it is derived. The integers $t'$, $u'$ that occur in it, however, are much smaller than their counterparts $t$, $u$ in equation (5). In the usual way we may conclude that equation (5), and consequently equation (1), cannot hold.

Berlin, in the month of October 1832.

\DRule%
\par\endgroup%
\Needspace{.49\textheight}\bigskip%
\DMarkPage{L0215}{XIII. Quadratic forms}%
\begingroup%
\PrintInfo{\DPage{215}{XIII}{195}\DHead{}{}\DSig{}{25\textsuperscript{*}}}%
\PrintInfo{\DPage{216}{XIII}{196}\DHead{}{}}%
\Folio{L0215}{Volume I\enspace / \enspace XIII}{contents-a}{\PrintNumber{L0215}{195}--\PrintNumber{L0216}{196}}%
\begin{center}
{\Large INVESTIGATIONS ON THE THEORY OF\\
QUADRATIC FORMS.}

\smallskip

{\footnotesize BY}

\smallskip

G. LEJEUNE DIRICHLET.
\end{center}

\DBand{Abhandlungen der Königlich Preussischen Akademie der Wissenschaften 1833, pp. 101---121.}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{217}{XIII}{197}\DHead{}{}}%
\Folio{L0217}{Volume I\enspace / \enspace XIII}{contents-a}{\PrintNumber{L0217}{197}}%
\begin{center}
{\large INVESTIGATIONS\\
ON THE THEORY OF QUADRATIC FORMS.}\\
{\small [Read before the Academy of Sciences on 15 August 1833.]}
\end{center}
\DRule

Among the properties of numbers discovered by \textsc{Fermat} and handed down without proof, the connection between certain forms of the first and second degrees is particularly noteworthy. The propositions he formulated about it became the chief impetus for the development of the theory of numbers. It seems to be a peculiarity of this part of mathematics that great advances in it are almost always prompted by attempts to establish the truth of individual propositions found by induction. In all other branches of analysis, important results tend to follow from new points of view, to which their discoverers are led far less often by a desire to bring scattered propositions together than by the need they feel when dealing with questions beyond the reach of known methods. In this sense \textsc{Fermat}, through the numerous propositions he discovered, became the founder of the theory of numbers, although virtually none of his proofs have come down to us. The great difficulties with which the mathematicians who attempted to prove \textsc{Fermat}'s propositions had to contend have occasionally prompted the conjecture that \textsc{Fermat} may have been mistaken when he repeatedly and expressly declared that he possessed very simple proofs of his propositions. Without examining the likelihood of this conjecture more closely, I would only draw attention to how much harder it is to explain such self-deception in a mathematician of \textsc{Fermat}'s unquestionable depth in a century still wholly accustomed to the rigour the Greeks had made a duty in arithmetical investigations and in geometry alike than it would be in a later age, when the ease and uniformity of the new methods of analysis sometimes allowed the treatment of%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{218}{XIII}{198}\DHead{198}{\footnotesize INVESTIGATIONS ON THE THEORY OF QUADRATIC FORMS.}}%
\Folio{L0218}{Volume I\enspace / \enspace XIII}{contents-a}{\PrintNumber{L0218}{198}}%
mathematical subjects to degenerate into a mechanical routine, which was followed with the greatest confidence without so much as considering the possibility that the results obtained might be subject to some restriction.

In any case it has been an advantage to science that \textsc{Fermat} presented his propositions as having rigorous proofs, in addition to having been found by induction. It thereby became a point of honour of sorts for the mathematicians of the last century to keep pace in this respect with a predecessor since whose appearance all the other parts of the science had made such great strides. \textsc{Euler}, the first after \textsc{Fermat} to turn his attention to the properties of numbers, was especially concerned with the connection mentioned above between forms of the first and second degrees. Its simplest case is expressed in the proposition that every prime of the form $4n+1$, that is, every prime that leaves a remainder of unity on division by 4, is the sum of two squares or, equivalently, is contained in the form $t^2+u^2$. To his efforts we owe the proof of this beautiful proposition and the further result that each prime of the linear form mentioned can be written as a sum of two squares in only one way. The untiring endeavours of this great investigator were similarly successful for several related propositions of \textsc{Fermat}, whose number he also considerably increased by induction.

\textsc{Lagrange}, who took up the same subject soon after \textsc{Euler}, drew from the investigation begun by him a new point of view, as simple as it was fruitful, from which a comprehensive theory soon took shape. His method consists essentially in considering the prime divisors of the quadratic form $t^2+cu^2$, in which $c$ denotes a given positive or negative integer, and $t$ and $u$ denote indeterminate integers. Every divisor of such a form is contained in a trinomial form
\[gt^2+2htu+ku^2\]
whose coefficients $g$, $2h$ and $k$ stand to $c$ in the relation expressed by the equation $gk-h^2=c$\DMark{*)}\PrintNote{L0218-1}{198}{\DMark{*)}\, \textit{Théorie des Nombres} no. 138. (Third edition.)}. This dependence of the%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{219}{XIII}{199}\DHead{199}{\footnotesize INVESTIGATIONS ON THE THEORY OF QUADRATIC FORMS.}}%
\Folio{L0219}{Volume I\enspace / \enspace XIII}{contents-a}{\PrintNumber{L0219}{199}}%
coefficients, which follows directly from the supposition that one form is numerically divisible by the other, permits infinitely many forms for the divisor for a given value of $c$. But these forms are not all essentially distinct. Some are transformed into one another on introducing other indeterminate numbers in place of $t$ and $u$, without altering their degree of generality at all. In this way they reduce to a finite number of forms that cannot be transformed into one another and of which none contains a prime that can be represented by one of the others. This reduction of trinomial forms or quadratic divisors to a finite number of essentially distinct ones is a very difficult problem, especially when $c$ denotes a negative number. Its complete solution required the use of an analysis that \textsc{Lagrange} had already employed on a related subject. Further investigation of the reduced quadratic forms showed that certain expressions of the first degree correspond to them, so that one of the corresponding linear forms belongs to every prime contained in a quadratic form. The converse, however, that every prime contained in one of the linear forms can be represented by one of the corresponding quadratic forms, does not follow from this approach. To prove the converse it is necessary to show that such a prime really is a divisor of the formula $t^2+cu^2$. For primes of the form $4n+3$ the matter could be settled fairly easily, since it was shown that they always belong as divisors to one of the two forms
\[t^2+cu^2,\quad t^2-cu^2,\]
and to exactly one. It follows that in this case one need only establish that such a prime is excluded by the linear forms for the divisors of one of them to conclude that it is a divisor of the other. For primes of the form $4n+1$ the question presented considerable difficulties that \textsc{Lagrange} managed to overcome only in particular cases. I quote his own words on this point, which are of interest to the history of science because they show that he recognized the converse in its full generality as true, even though his method did not suffice for a complete proof.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{220}{XIII}{200}\DHead{200}{\footnotesize INVESTIGATIONS ON THE THEORY OF QUADRATIC FORMS.}}%
\Folio{L0220}{Volume I\enspace / \enspace XIII}{contents-a}{\PrintNumber{L0220}{200}}%
\begin{quote}
“\textit{Now although induction seems to show that the primes of the forms appropriate to divisors of $t^2\pm au^2$ can always actually be divisors of such numbers, this proposition admits a rigorous proof for primes $4n+1$ in only a very small number of cases. At any rate, all my attempts to achieve this have so far been unsuccessful, and I shall therefore confine myself here to reporting the results of my investigations in a few particular cases in which I have succeeded in finding a proof of the proposition in question.}”\DMark{*)}\PrintNote{L0220-1}{200}{\DMark{*)}\, \textit{Mémoires de l’Académie de Berlin.} Year 1775 p. 350.}
\end{quote}

Thus \textsc{Lagrange}'s great discovery still lacked an essential element needed to complete the series of propositions formulated by \textsc{Fermat}, or rather to extend it indefinitely.

\textsc{Legendre}, who resumed \textsc{Lagrange}'s investigations a few years later, showed that the proposition just mentioned depended on another, equally remarkable for its simplicity and fruitfulness, which has since become famous under the name of the law of reciprocity. Despite its simplicity, the proof presented very great difficulties, which \textsc{Legendre}, by the most ingenious considerations, was able to remove only in part. At last \textsc{Gauss} gave two proofs in his “\textit{disquisitiones arithmeticae},” which appeared in 1801. Later memoirs by this great mathematician contain several further proofs, two of which in particular, proceeding from the same principle, are so simple that nothing more can now be desired even for an account of this theory suitable for an elementary textbook.

Thus completed and in a certain sense brought to a conclusion, the theory of quadratic forms and of the corresponding linear forms of the numbers they represent, prepared by \textsc{Fermat} and \textsc{Euler} and recognized in its full scope by \textsc{Lagrange}, still presents several questions. I shall attempt to treat one of them in the memoir I have the honour of presenting to the Academy.

To specify the subject of this question more closely, it is necessary to state a few particular results of the theory whose gradual historical development I have just outlined. I shall%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{221}{XIII}{201}\DHead{201}{\footnotesize INVESTIGATIONS ON THE THEORY OF QUADRATIC FORMS.}\DSig{G. Lejeune Dirichlet’s Works.}{26}}%
\Folio{L0221}{Volume I\enspace / \enspace XIII}{contents-a}{\PrintNumber{L0221}{201}}%
confine myself to the case in which the number previously called $c$ is a prime, since the question then presents itself in its simplest form. With this assumption, the linear forms appropriate to the prime divisors of $t^2+cu^2$ constitute one or two groups according as $c$, taken with its sign, leaves a remainder of negative or positive unity on division by 4. Now if in the former case several quadratic forms correspond to these linear forms, or if in the latter case several correspond to one or to each of their two groups, distinguished by the fact that one contains only primes of the form $4n+1$ and the other only primes of the form $4n+3$, there is a gap in the theory mentioned above. It shows that as soon as a prime is contained in one of the linear forms, it must be representable by one of the corresponding quadratic forms, but gives no means of determining \textit{a priori} which quadratic form it belongs to. Guided by analogy, one easily comes to suspect that the entire set of linear forms of a group to which several quadratic forms correspond might split into several subdivisions, each belonging to just one quadratic form. This conjecture, however, is not borne out, for it is soon found that every quadratic form represents primes of every one of the linear forms. It is clear from this that the characteristic properties of the individual quadratic forms belonging to a group cannot be expressed by the linear forms appropriate to the primes they contain, and must depend on some other element hitherto absent from the theory. An inquiry undertaken several years ago, whose subject seems to have no connection at all with the question raised above, led me to some propositions which in particular cases reveal the characteristic properties of the primes contained in the different quadratic forms and at the same time indicate the direction in which induction should proceed toward more general propositions. Although the results I have found are not restricted to the case in which the number denoted above by $c$ is prime, this case, being the simpler, will be the only one considered in this memoir.\DMark{*)}\PrintNote{L0221-1}{201}{\DMark{*)}\, The method developed below remains applicable almost without modification when $a$ is a composite number.}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{222}{XIII}{202}\DHead{202}{\footnotesize INVESTIGATIONS ON THE THEORY OF QUADRATIC FORMS.}}%
\Folio{L0222}{Volume I\enspace / \enspace XIII}{contents-a}{\PrintNumber{L0222}{202}}%
\par\Needspace{6\baselineskip}%
\begin{center}
\S.~1.
\end{center}

We shall frequently use a sign introduced by \textsc{Legendre}, whose meaning must therefore be established first of all. If $p$ is an odd prime and $k$ is any number indivisible by $p$, then $k^{\frac{p-1}{2}}$ leaves the remainder $+1$ or $-1$ on division by $p$. The former or the latter occurs, as is well known, according as $k$ is a quadratic residue or non-residue of $p$. We shall follow \textsc{Legendre} in denoting this remainder $\pm1$ by
\[\Dleg{k}{p}\]
From the meaning of this sign it is clear that
\[\Dleg{k}{p}\Dleg{k}{p}=1\quad\text{and}\quad\Dleg{k}{p}\Dleg{l}{p}=\Dleg{kl}{p}\]
where $l$, like $k$, denotes a number indivisible by $p$. It also follows from known propositions\DMark{*)}\PrintNote{L0222-1}{202}{\DMark{*)}\, \textit{Théorie des Nombres}, no. 150.} that $\Dleg{2}{p}=1$ if $p$ is of the form $8n\pm1$, whereas $\Dleg{2}{p}=-1$ if $p$ is contained in the form $8n\pm5$. The law of reciprocity that holds between any two odd primes\DMark{**)}\PrintNote{L0222-2}{202}{\DMark{**)}\, \textit{Théorie des Nombres}, no. 166.} can be expressed very simply by means of this sign. If $k$ also denotes an odd prime, the law is contained in the equation
\[\Dleg{k}{p}=\pm\Dleg{p}{k}\]
in which the lower sign is to be taken when both odd primes are of the form $4n+3$, and the upper sign when both or even just one is of the form $4n+1$. With this in place we turn to the considerations announced in the introduction.

\par\Needspace{6\baselineskip}%
\begin{center}
\S.~2.
\end{center}

Let $a$ be a prime of the form $8n+1$ and $p$, $q$ two other primes of the form $4n+1$ such that
\[\Dleg{a}{p}=1\quad\text{and}\quad\Dleg{a}{q}=1.\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{223}{XIII}{203}\DHead{203}{\footnotesize INVESTIGATIONS ON THE THEORY OF QUADRATIC FORMS.}\DSig{}{26\textsuperscript{*}}}%
\Folio{L0223}{Volume I\enspace / \enspace XIII}{contents-a}{\PrintNumber{L0223}{203}}%
\noindent Under these conditions, the number $p$ is contained in one of the quadratic divisors $4n+1$\DMark{*)}\PrintNote{L0223-1}{203}{\DMark{*)}\, For brevity we use this expression to denote a quadratic divisor that represents no odd numbers except those of the form $4n+1$.} of the formula $t^2+au^2$ and, since it is prime, in only one of them\DMark{**)}\PrintNote{L0223-2}{203}{\DMark{**)}\, \textit{Théorie des Nombres}, no. 234.}. The same holds for the number $q$. We now make the further assumption that the two primes $p$, $q$ are represented by the same quadratic divisor, from which it follows by a known proposition\DMark{***)}\PrintNote{L0223-3}{203}{\DMark{***)}\, \textit{Théorie des Nombres}, no. 233.} that the product $pq$ is contained in the formula $t^2+au^2$ itself. We therefore have the equation
\begin{equation*}\tag*{(1)}
t^2+au^2=pq,
\end{equation*}
in which the numbers $t$, $u$ evidently have no common factor. It is also clear that one of these numbers will be even and the other odd. We now distinguish two cases according as $p$, $q$, each of which can leave the remainder 1 or the remainder 5 on division by 8, leave the same or different remainders.

{\leftskip=2.6em\parindent=4em \textls{First case}. The primes $p$ and $q$ are either both of the form $8n+1$ or both of the form $8n+5$, that is, their product $pq$ is of the form $8n+1$.\par}

We shall split this first case into two subdivisions according as $t$ or $u$ is odd. If $t$ is odd, and hence $u$ even, put
\[t=gg'g''\Ddots{3},\quad u=2^\beta hh'h''\Ddots{3},\]
where $g$, $g'$, $g''$, \Ddots{3}, $h$, $h'$, $h''$, \Ddots{3} denote odd primes. Equation (1) gives directly
\[\Dleg{a}{g}=\Dleg{pq}{g}=\Dleg{p}{g}\Dleg{q}{g},\]
and, applying the law of reciprocity since $a$, $p$, $g$ are primes of the form $4n+1$, we have
\[\Dleg{g}{a}=\Dleg{g}{p}\Dleg{g}{q}.\]
Forming similar equations for $g'$, $g''$, \Ddots{3}, and multiplying, we obtain
\[\Dleg{gg'g''\Ddots{3}}{a}=\Dleg{gg'g''\Ddots{3}}{p}\Dleg{gg'g''\Ddots{3}}{q},\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{224}{XIII}{204}\DHead{204}{\footnotesize INVESTIGATIONS ON THE THEORY OF QUADRATIC FORMS.}}%
\Folio{L0224}{Volume I\enspace / \enspace XIII}{contents-a}{\PrintNumber{L0224}{204}}%
\noindent or
\begin{equation*}\tag*{(2)}
\Dleg{t}{a}=\Dleg{t}{p}\Dleg{t}{q}.
\end{equation*}
Similarly, it follows from equation (1) that
\[1=\Dleg{pq}{h}=\Dleg{p}{h}\Dleg{q}{h},\quad\text{or}\quad\Dleg{h}{p}\Dleg{h}{q}=1.\]
Multiplying this equation by the similar ones for $h'$, $h''$, \Ddots{3}, and by the equation $\Dleg{2^\beta}{p}\Dleg{2^\beta}{q}=1$, which follows from $\Dleg{2}{p}=\Dleg{2}{q}$, we obtain
\begin{equation*}\tag*{(3)}
\Dleg{u}{p}\Dleg{u}{q}=1.
\end{equation*}
To pass to the other subdivision, suppose $t$ even and $u$ odd, and put
\[t=2^{\alpha}gg'g''\Ddots{3},\quad u=hh'h''\Ddots{3},\]
where $g$, $g'$, $g''$, \Ddots{3} and $h$, $h'$, $h''$, \Ddots{3} again denote odd primes. We easily obtain from (1)
\[\Dleg{g}{a}=\Dleg{g}{p}\Dleg{g}{q}\]
and by multiplying this equation by the analogous ones for $g'$, $g''$, \Ddots{3}, and by the equation that follows readily from the assumptions made about $a$, $p$, $q$, namely $\Dleg{2^{\alpha}}{a}=\Dleg{2^{\alpha}}{p}\Dleg{2^{\alpha}}{q}$, we obtain
\[\Dleg{t}{a}=\Dleg{t}{p}\Dleg{t}{q},\]
which agrees with (2). In the same way we find that equation (3) also holds.

{\leftskip=2.6em\parindent=4em \textls{Second case}. Of the primes $p$, $q$, one has the form $8n+1$ and the other the form $8n+5$, that is, $pq$ is of the form $8n+5$.\par}

Since $a$ and every odd square are of the form $8n+1$, it follows from equation (1), whose right-hand side is of the form $8n+5$, that the even term on the left-hand side cannot be divisible by 8. Whichever of the numbers $t$, $u$ is even is therefore divisible by 2 but not by 4. Taking $t$ to be odd first, we have
\[t=gg'g''\Ddots{3},\quad u=2hh'h''\Ddots{3},\]
where $g$, $g'$, $g''$, \Ddots{3}, $h$, $h'$, $h''$, \Ddots{3} are again odd primes. The%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{225}{XIII}{205}\DHead{205}{\footnotesize INVESTIGATIONS ON THE THEORY OF QUADRATIC FORMS.}}%
\Folio{L0225}{Volume I\enspace / \enspace XIII}{contents-a}{\PrintNumber{L0225}{205}}%
equation (1) again gives directly
\[\Dleg{a}{g}=\Dleg{pq}{g}=\Dleg{p}{g}\Dleg{q}{g},\]
from which it follows by the law of reciprocity that
\[\Dleg{g}{a}=\Dleg{g}{p}\Dleg{g}{q}.\]
Multiplying this equation by the similar ones for $g'$, $g''$, \Ddots{3} gives, as above,
\[\Dleg{t}{a}=\Dleg{t}{p}\Dleg{t}{q}.\]

Similarly, it follows from (1) that
\[1=\Dleg{pq}{h}=\Dleg{p}{h}\Dleg{q}{h},\quad\text{or}\quad\Dleg{h}{p}\Dleg{h}{q}=1,\]
from which, again by multiplying by the analogous equations involving $h'$, $h''$, \Ddots{3}, the relation
\[\Dleg{hh'h''\Ddots{3}}{p}\Dleg{hh'h''\Ddots{3}}{q}=1\]
follows. Now of the primes $p$ and $q$, one is of the form $8n+1$ and the other of the form $8n+5$, so of the expressions $\Dleg{2}{p}$ and $\Dleg{2}{q}$, one has the value $+1$ and the other the value $-1$. Their product $\Dleg{2}{p}\Dleg{2}{q}$ thus has the value $-1$, and on multiplying once more we obtain
\[\Dleg{u}{p}\Dleg{u}{q}=-1.\]
If now we take $t$ to be even and put
\[t=2gg'g''\Ddots{3},\quad u=hh'h''\Ddots{3},\]
equation (1) gives, on applying the law of reciprocity,
\[\Dleg{gg'g''\Ddots{3}}{a}=\Dleg{gg'g''\Ddots{3}}{p}\Dleg{gg'g''\Ddots{3}}{q},\]
from which, on observing that $\Dleg{2}{a}=1$ and $\Dleg{2}{p}\Dleg{2}{q}=-1$, the equation
\[\Dleg{t}{a}=-\Dleg{t}{p}\Dleg{t}{q}\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{226}{XIII}{206}\DHead{206}{\footnotesize INVESTIGATIONS ON THE THEORY OF QUADRATIC FORMS.}}%
\Folio{L0226}{Volume I\enspace / \enspace XIII}{contents-a}{\PrintNumber{L0226}{206}}%
\noindent follows. We likewise obtain readily the relation
\[\Dleg{u}{p}\Dleg{u}{q}=1.\]

Summing up the preceding results, we see that if the primes $p$ and $q$ are both of the form $8n+1$, or both of the form $8n+5$, then the two equations
\[\Dleg{t}{a}=\Dleg{t}{p}\Dleg{t}{q},\quad\Dleg{u}{p}\Dleg{u}{q}=1\]
hold. If, on the other hand, one of these numbers is contained in the form $8n+1$ and the other in the form $8n+5$, then either both equations
\[\Dleg{t}{a}=\Dleg{t}{p}\Dleg{t}{q}\quad\text{and}\quad\Dleg{u}{p}\Dleg{u}{q}=-1\]
or both equations
\[\Dleg{t}{a}=-\Dleg{t}{p}\Dleg{t}{q}\quad\text{and}\quad\Dleg{u}{p}\Dleg{u}{q}=+1\]
hold. We obtain a simpler result by multiplying the equations that go together.

It is evidently the case that
\[\Dleg{t}{a}\Dleg{u}{p}\Dleg{u}{q}=\Dleg{t}{p}\Dleg{t}{q}\quad\text{or}\quad\Dleg{t}{a}\Dleg{u}{p}\Dleg{u}{q}=-\Dleg{t}{p}\Dleg{t}{q},\]
according as $p$ and $q$ leave the same or different remainders on division by 8. Expressed in symbols alone, this gives
\begin{equation*}\tag*{(4)}
\Dleg{t}{a}\Dleg{u}{p}\Dleg{u}{q}=(-1)^{\frac{p+q-2}{4}}\Dleg{t}{p}\Dleg{t}{q}.
\end{equation*}

\par\Needspace{6\baselineskip}%
\begin{center}\S. 3.\end{center}

Returning now to equation (1), we obtain directly
\[t^2\equiv-au^2\Dmod{p},\]
and, raising to the power $\frac{p-1}{4}$,
\[t^{\frac{p-1}{2}}\equiv(-a)^{\frac{p-1}{4}}u^{\frac{p-1}{2}}\Dmod{p}.\]
In just the same way we obtain
\[t^{\frac{q-1}{2}}\equiv(-a)^{\frac{q-1}{4}}u^{\frac{q-1}{2}}\Dmod{q}.\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{227}{XIII}{207}\DHead{207}{\footnotesize INVESTIGATIONS ON THE THEORY OF QUADRATIC FORMS.}}%
\Folio{L0227}{Volume I\enspace / \enspace XIII}{contents-a}{\PrintNumber{L0227}{207}}%
\noindent If we put for short
\[a^{\frac{p-1}{4}}\equiv\varepsilon\Dmod{p},\]
where $\varepsilon$ has the value $+1$ or $-1$ according as $a$ is a biquadratic residue or non-residue of $p$, and similarly put
\[a^{\frac{q-1}{4}}\equiv\varepsilon'\Dmod{q},\]
then the two preceding congruences can be replaced by the equations
\[\Dleg{t}{p}=\varepsilon\Dleg{u}{p}(-1)^{\frac{p-1}{4}},\quad\Dleg{t}{q}=\varepsilon'\Dleg{u}{q}(-1)^{\frac{q-1}{4}},\]
from which, on multiplying and comparing with (4), it follows that
\begin{equation*}\tag*{(5)}
\Dleg{t}{a}=\varepsilon\varepsilon'.
\end{equation*}
On the other hand, we also obtain readily from (1)
\[t^{\frac{a-1}{2}}\equiv p^{\frac{a-1}{4}}q^{\frac{a-1}{4}}\Dmod{a}.\]
If we put for short
\[p^{\frac{a-1}{4}}\equiv\delta\Dmod{a},\]
where again $\delta=+1$ or $=-1$ according as $p$ is a biquadratic residue or non-residue of $a$, and similarly put
\[q^{\frac{a-1}{4}}\equiv\delta'\Dmod{a},\]
then the above congruence can be put in the form
\[\Dleg{t}{a}=\delta\delta'\]
from which, finally, comparison with (5) yields the following result.
\begin{equation*}\tag*{(6)}
\varepsilon\varepsilon'=\delta\delta'.
\end{equation*}
Recalling that $\varepsilon$, $\varepsilon'$, $\delta$, $\delta'$ are equal to unity apart from their signs, we see at once that either both equations
\[\varepsilon=\delta\quad\text{and}\quad\varepsilon'=\delta',\]
or both equations
\[\varepsilon=-\delta\quad\text{and}\quad\varepsilon'=-\delta'\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{228}{XIII}{208}\DHead{208}{\footnotesize INVESTIGATIONS ON THE THEORY OF QUADRATIC FORMS.}}%
\Folio{L0228}{Volume I\enspace / \enspace XIII}{contents-a}{\PrintNumber{L0228}{208}}%
\noindent hold. By the foregoing, the equation $\varepsilon=\delta$ means that either $a$ is a biquadratic residue of $p$ and $p$ a biquadratic residue of $a$, or $a$ is a biquadratic non-residue of $p$ and $p$ a biquadratic non-residue of $a$. If we call this relation between the primes $p$ and $a$ biquadratic reciprocity, and call the opposite relation expressed by the equation $\varepsilon=-\delta$ biquadratic non-reciprocity, where one of the two primes is a biquadratic residue of the other while the latter is a biquadratic non-residue of the former, then result (6) can be stated as follows.

\begin{quote}
“The primes $p$ and $q$ are either both in biquadratic reciprocity with $a$ or both in biquadratic non-reciprocity with it.”
\end{quote}

Now, by the assumptions made in \S. 2, $p$ and $q$ denote any two primes $4n+1$ that can be represented by the same quadratic divisor of $t^2+au^2$. The result just obtained is therefore equivalent to the following proposition.

\begin{quote}
“If $a$ denotes a prime of the form $8n+1$, then all primes contained in the same quadratic divisor $4n+1$ of $t^2+au^2$ either stand in biquadratic reciprocity with $a$ or all stand in the opposite relation.”
\end{quote}

Thus the quadratic divisors $4n+1$ of the form $t^2+au^2$ (where $a$ is a prime $8n+1$) fall into two classes. One, which we shall call the first, consists entirely of quadratic forms representing only primes in biquadratic reciprocity with $a$, while the forms of the second class represent only primes of the opposite kind.

\par\Needspace{6\baselineskip}%
\begin{center}\S. 4.\end{center}

Take as an example the case in which $a=17$. In this case there are the following two quadratic divisors $4n+1$\DMark{*)}\PrintNote{L0228-1}{208}{\DMark{*)}\, \textit{Théorie des Nombres}, Tab.~IV.}.
\[t^2+17u^2,\quad 2t^2+2tu+9u^2.\]
Each of them constitutes a class. On assigning particular values to $t$ and $u$, for example $t=6$, $u=1$ in the first form and $t=1$, $u=1$ in the second, we obtain the primes 53 and 13, which%
\endgroup\ifhmode\space\fi%
\begingroup%
\newcommand{\Deqgtr}{\mathrel{\vcenter{\offinterlineskip\hbox{$=$}\kern.1ex\hbox{$>$}}}}%
\PrintInfo{\DPage{229}{XIII}{209}\DHead{209}{\footnotesize INVESTIGATIONS ON THE THEORY OF QUADRATIC FORMS.}\DSig{G. Lejeune Dirichlet’s Works.}{27}}%
\Folio{L0229}{Volume I\enspace / \enspace XIII}{contents-a}{\PrintNumber{L0229}{209}}%
are in biquadratic reciprocity and non-reciprocity with 17 respectively. We thus see readily that in this particular case the first and second classes reduce respectively to the forms $t^2+17u^2$ and $2t^2+2tu+9u^2$. If we also observe that
\[2(2t^2+2tu+9u^2)=(2t+u)^2+17u^2\]
that is, that the second form, multiplied by 2, coincides with the first, we can state the result simply as follows.

\begin{quote}
“Every prime of the form $4n+1$ that divides the formula $t^2+17u^2$\DMark{*)}\PrintNote{L0229-1}{209}{\DMark{*)}\, This twofold condition is equivalent to being contained in one of the linear forms $68n+1$, 9, 13, 21, 25, 33, 49, 53. \textit{Théorie des Nombres}, Tab.~IV.}, taken singly or doubled, is contained in that same form $t^2+17u^2$ according as it is in biquadratic reciprocity or non-reciprocity with 17.”
\end{quote}

In all cases like this example, where there are only two quadratic divisors $4n+1$, each forming a class of its own, the above proposition gives the characteristic properties of the primes contained in each.

If, however, a class consists of two or more forms, our proposition does not show how the primes contained in any one of them differ from those represented by the others.

Without attempting to treat this undoubtedly very difficult question, we shall in the following sections merely make some further inquiries into how all the quadratic divisors $4n+1$ are distributed between the two classes established above.

\par\Needspace{6\baselineskip}%
\begin{center}\S. 5.\end{center}

The clearest way to present all the quadratic divisors of $t^2+au^2$ (where $a$, as before, denotes a prime of the form $8n+1$) is to put each divisor in the form
\[2\alpha t^2+2\beta tu+\gamma u^2,\]
where $\alpha$, $\beta$, $\gamma$ are odd positive numbers for which the equation
\[a=2\alpha\gamma-\beta^2\]
and, in addition, the inequalities
\[\alpha\Deqgtr\beta\quad\text{and}\quad\gamma\Deqgtr\beta\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{230}{XIII}{210}\DHead{210}{\footnotesize INVESTIGATIONS ON THE THEORY OF QUADRATIC FORMS.}}%
\Folio{L0230}{Volume I\enspace / \enspace XIII}{contents-a}{\PrintNumber{L0230}{210}}%
\noindent hold\DMark{*)}\PrintNote{L0230-1}{210}{\DMark{*)}\, \textit{Théorie des Nombres}, no.~217, 218.}. All forms satisfying these conditions are essentially distinct and, because of the symmetric way in which $\alpha$ and $\gamma$ enter the conditions, correspond in pairs such as the following
\[2\alpha t^2+2\beta tu+\gamma u^2,\quad\alpha t^2+2\beta tu+2\gamma u^2,\]
which we shall call conjugate divisors. They evidently have the property that every odd number representable by one of them, when doubled, is contained in the other. Since the first form represents the odd number $\gamma$ and the second $\alpha$, and since $\alpha$ and $\gamma$, by the equation
\[a=2\alpha\gamma-\beta^2,\]
in which $a$ and $\beta^2$ are of the form $8n+1$, are either both contained in the form $4n+1$ or both in the form $4n+3$, we see that the two conjugate divisors are either both of the form $4n+1$ or both of the form $4n+3$. One may ask whether a divisor can be conjugate to itself. From the foregoing, the conditions for the existence of such a divisor are that both $a=2\alpha^2-\beta^2$ and $\alpha>\beta$ must hold. As is well known, this equation admits infinitely many solutions, but it is easy to see that only the one expressed in the smallest numbers satisfies the condition $\alpha>\beta$, while for all the others $\beta>\alpha$. Thus there is always exactly one self-conjugate divisor. It will be of the form $4n+1$ or $4n+3$, according as the number $\alpha$ that it represents is of one form or the other.

\par\Needspace{6\baselineskip}%
\begin{center}\S. 6.\end{center}

Among the quadratic divisors $4n+1$ of the form $t^2+au^2$ there is always $t^2+au^2$ itself. With the convention established in the preceding section for representing the quadratic divisors, we should properly introduce in its place the modified form
\[t^2+2tu+(a+1)u^2\]
but for simplicity in this particular case we retain $t^2+au^2$. As for this quadratic divisor, it is easy to show that it always belongs to the first class.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{231}{XIII}{211}\DHead{211}{\footnotesize INVESTIGATIONS ON THE THEORY OF QUADRATIC FORMS.}\DSig{}{27\textsuperscript{*}}}%
\Folio{L0231}{Volume I\enspace / \enspace XIII}{contents-a}{\PrintNumber{L0231}{211}}%
To prove this, consider the equation
\begin{equation*}
t^2+au^2=p,\tag*{(7)}
\end{equation*}
in which $p$ denotes a prime $4n+1$. If we first suppose $t$ odd and hence $u$ even, and put
\[t=gg'g''\Ddots{3},\quad u=2^\beta hh'h''\Ddots{3},\]
we obtain
\[\Dleg{a}{g}=\Dleg{p}{g}\quad\text{or}\quad\Dleg{g}{a}=\Dleg{g}{p},\]
from which, on multiplication by the similar equations for $g'$, $g''$, \Ddots{3}, the relation
\begin{equation*}
\Dleg{t}{a}=\Dleg{t}{p}\tag*{(8)}
\end{equation*}
follows. Likewise we obtain
\[\Dleg{p}{h}=1,\quad\text{or}\quad\Dleg{h}{p}=1,\]
and from this it follows that
\begin{equation*}
\Dleg{hh'h''\Ddots{3}}{p}=1.\tag*{(8*)}
\end{equation*}

If $p$ is of the form $8n+1$, we have, as is well known, $\Dleg{2}{p}=1$ and hence also $\Dleg{2^\beta}{p}=1$. If, however, $p$ has the form $8n+5$, it follows from equation (7) that $u$ is divisible only by the first power of 2, that is, that $\beta=1$. On the other hand, in this case we have, as is well known, $\Dleg{2}{p}=-1$ or, equivalently, $\Dleg{2^\beta}{p}=-1$. Both cases are contained in the formula
\[\Dleg{2^\beta}{p}=(-1)^{\frac{p-1}{4}}\]
which, multiplied by equation (8*), gives the result
\begin{equation*}
\Dleg{u}{p}=(-1)^{\frac{p-1}{4}}.\tag*{(9)}
\end{equation*}
A similar investigation of the case in which $t$ is even and $u$ odd gives the following two equations in place of (8) and (9).
\[\Dleg{t}{a}=\Dleg{t}{p}(-1)^{\frac{p-1}{4}}\quad\text{and}\quad\Dleg{u}{p}=1.\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{232}{XIII}{212}\DHead{212}{\footnotesize INVESTIGATIONS ON THE THEORY OF QUADRATIC FORMS.}}%
\Folio{L0232}{Volume I\enspace / \enspace XIII}{contents-a}{\PrintNumber{L0232}{212}}%
\noindent Combining these equations, and likewise equations (8) and (9) with each other, gives a result common to both cases.
\begin{equation*}
\Dleg{t}{a}=\Dleg{t}{p}\Dleg{u}{p}(-1)^{\frac{p-1}{4}}.\tag*{(10)}
\end{equation*}
From (7) it follows readily that
\[t^{\frac{p-1}{2}}\equiv(-a)^{\frac{p-1}{4}}u^{\frac{p-1}{2}}\Dmod{p},\]
or
\[\Dleg{t}{p}=\varepsilon\Dleg{u}{p}(-1)^{\frac{p-1}{4}},\]
where $\varepsilon$ again has the same meaning as above. Similarly, we obtain
\[t^{\frac{a-1}{2}}\equiv p^{\frac{a-1}{4}}\Dmod{a}\]
or
\[\Dleg{t}{a}=\delta.\]
Multiplying these expressions for $\Dleg{t}{a}$ and $\Dleg{t}{p}$ and comparing with (10), we obtain
\[\delta=\varepsilon,\]
an equation that justifies the assertion that the form $t^2+au^2$ belongs to the first class.

\par\Needspace{6\baselineskip}%
\begin{center}
\S.~7.
\end{center}

We now turn to conjugate divisors to investigate when they belong to the same class and when to opposite classes. For this purpose let $p$ and $q$ be two primes $4n+1$ that can be represented by two conjugate divisors respectively.

By the property of such divisors observed above, $p$ and $2q$ will belong to the same divisor, and consequently their product $2pq$ will be contained in the form $t^2+au^2$. We therefore have the equation
\begin{equation*}
t^2+au^2=2pq,\tag*{(11)}
\end{equation*}
in which $t$ and $u$ are odd.

If we decompose $t$ and $u$ into primes and put
\[t=gg'g''\Ddots{3},\quad u=hh'h''\Ddots{3},\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{233}{XIII}{213}\DHead{213}{\footnotesize INVESTIGATIONS ON THE THEORY OF QUADRATIC FORMS.}}%
\Folio{L0233}{Volume I\enspace / \enspace XIII}{contents-a}{\PrintNumber{L0233}{213}}%
\noindent we obtain readily from (11)
\[\Dleg{a}{g}=\Dleg{2pq}{g}=\Dleg{2}{g}\Dleg{p}{g}\Dleg{q}{g}{\cdot}\]

Applying the law of reciprocity and another known proposition gives
\[\Dleg{g}{a}=\pm\Dleg{g}{p}\Dleg{g}{q},\]
where the upper or lower sign is to be taken according as $g$ is of the form $8n\pm1$ or of the form $8n\pm5$. Multiplying this equation by the analogous ones for $g'$, $g''$, \Ddots{3}, we obtain
\[\Dleg{t}{a}=\pm\Dleg{t}{p}\Dleg{t}{q},\]
where the upper or lower sign applies according as there is an even or an odd number of prime factors of $t$ of the form $8n\pm5$ or, equivalently, according as $t$ is of the form $8n\pm1$ or of the form $8n\pm5$. Since squaring $8n\pm1$ and $8n\pm5$ gives the forms $16n+1$ and $16n+9$ respectively, the double sign can be expressed by $(-1)^{\frac{t^2-1}{8}}$, and thus we have
\[\Dleg{t}{a}=\Dleg{t}{p}\Dleg{t}{q}(-1)^{\frac{t^2-1}{8}}.\]
In an entirely similar way we obtain from (11)
\[\Dleg{u}{p}\Dleg{u}{q}=(-1)^{\frac{u^2-1}{8}}.\]
Combining these equations by multiplication gives
\begin{equation*}
\Dleg{t}{a}\Dleg{u}{p}\Dleg{u}{q}=\Dleg{t}{p}\Dleg{t}{q}(-1)^{\frac{t^2+u^2-2}{8}}.\tag*{(12)}
\end{equation*}
On the other hand (11) gives
\[t^2\equiv-au^2\Dmod{pq},\]
and from this we obtain
\[t^{\frac{p-1}{2}}\equiv(-a)^{\frac{p-1}{4}}u^{\frac{p-1}{2}}\Dmod{p},\qquad t^{\frac{q-1}{2}}\equiv(-a)^{\frac{q-1}{4}}u^{\frac{q-1}{2}}\Dmod{q}.\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{234}{XIII}{214}\DHead{214}{\footnotesize INVESTIGATIONS ON THE THEORY OF QUADRATIC FORMS.}}%
\Folio{L0234}{Volume I\enspace / \enspace XIII}{contents-a}{\PrintNumber{L0234}{214}}%
\noindent If we again introduce $\varepsilon$ and $\varepsilon'$ for brevity as above, so that
\[a^{\frac{p-1}{4}}\equiv\varepsilon\Dmod{p},\quad a^{\frac{q-1}{4}}\equiv\varepsilon'\Dmod{q},\]
these congruences can be written as equations as follows.
\begin{equation*}
\Dleg{t}{p}=\varepsilon\Dleg{u}{p}(-1)^{\frac{p-1}{4}},\quad\Dleg{t}{q}=\varepsilon'\Dleg{u}{q}(-1)^{\frac{q-1}{4}}.\tag*{(13)}
\end{equation*}
We also readily conclude from (11) that
\[t^2\equiv2pq,\quad t^{\frac{a-1}{2}}\equiv2^{\frac{a-1}{4}}p^{\frac{a-1}{4}}q^{\frac{a-1}{4}}\Dmod{a}.\]
If we put, as before,
\[p^{\frac{a-1}{4}}\equiv\delta,\quad q^{\frac{a-1}{4}}\equiv\delta'\Dmod{a},\]
and in a similar sense,
\[2^{\frac{a-1}{4}}\equiv\varrho\Dmod{a},\]
the previous congruence becomes
\[\Dleg{t}{a}=\delta\delta'\varrho.\]
Substituting this expression for $\Dleg{t}{a}$ and expressions (13) for $\Dleg{t}{p}$ and $\Dleg{t}{q}$ in (12), we obtain
\[\delta\delta'\varrho=\varepsilon\varepsilon'(-1)^{\frac{p-1}{4}+\frac{q-1}{4}+\frac{t^2+u^2-2}{8}}.\]
To simplify this equation, observe that the evidently even number
\[\frac{p-1}{2}\,\frac{q-1}{2}\quad\text{or}\quad\frac{pq-1}{4}-\frac{p-1}{4}-\frac{q-1}{4}\]
may be added to the exponent. Thus we also have
\[\delta\delta'\varrho=\varepsilon\varepsilon'(-1)^{\frac{pq-1}{4}+\frac{t^2+u^2-2}{8}}\]
or, substituting from (11)
\[t^2=2pq-au^2\]
we have
\[\delta\delta'\varrho=\varepsilon\varepsilon'(-1)^{\frac{pq-1}{2}-\frac{a-1}{8}u^2},\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{235}{XIII}{215}\DHead{215}{\footnotesize INVESTIGATIONS ON THE THEORY OF QUADRATIC FORMS.}}%
\Folio{L0235}{Volume I\enspace / \enspace XIII}{contents-a}{\PrintNumber{L0235}{215}}%
\noindent or finally, since $\frac{pq-1}{2}$ is even and $u^2$ odd,
\[\delta\delta'\varrho=\varepsilon\varepsilon'(-1)^{\frac{a-1}{8}}.\]
From this equation it follows that either both equations
\[\delta\delta'=\varepsilon\varepsilon'\quad\text{and}\quad\varrho(-1)^{\frac{a-1}{8}}=1,\]
or both equations
\[\delta\delta'=-\varepsilon\varepsilon'\quad\text{and}\quad\varrho(-1)^{\frac{a-1}{8}}=-1\]
hold. This shows that the two conjugate forms belong to the same or different classes according as
\[\varrho(-1)^{\frac{a-1}{8}}=1\quad\text{or}\quad\varrho(-1)^{\frac{a-1}{8}}=-1\]
holds. Recalling that $\varrho=+1$ or $\varrho=-1$ according as 2 is a biquadratic residue or non-residue of $a$, we see that the decision depends mainly on whether 2 is a biquadratic residue or non-residue of $a$. The following proposition holds for every prime $a$ of the form $8n+1$.

\begin{quote}
“If we put $a=\varphi^2+\psi^2$ (where $\psi$ is assumed even), then 2 is a biquadratic residue or non-residue of $a$ according as $\psi$ is contained in the form $8n$ or in the form $8n+4$.”\DMark{*)}\PrintNote{L0235-1}{215}{\DMark{*)}\, \textit{Theoria residuorum biquadraticorum by} C. F. \textsc{Gauss}. \textit{Comment. prima art.} 23. I, or \textsc{Crelle} Journal vol. III p. 41\,\DMark{\textsuperscript{1})}.}\PrintNote{L0235-2}{215}{\DMark{\textsuperscript{1})}\, p. 70 of this edition of G. Lejeune Dirichlet’s Works.\hfill K.}
\end{quote}

By virtue of this proposition, we thus have $\varrho=(-1)^{\frac{1}{4}\psi}$ or, since $\varphi$ is odd, $\varrho=(-1)^{\frac{1}{4}\varphi\psi}$. Substituting this expression and $a=\varphi^2+\psi^2$ into the last result obtained, we find that conjugate forms belong to the same class or to opposite classes according as
\[(-1)^{\frac{(\varphi+\psi)^2-1}{8}}=+1,\quad\text{or}\quad(-1)^{\frac{(\varphi+\psi)^2-1}{8}}=-1,\]
or, equivalently, as $\frac{(\varphi+\psi)^2-1}{8}$ is even or odd. Now $\varphi+\psi$, being odd, is contained in one of the forms $8n\pm1$ and $8n\pm5$, which on squaring yield $16n+1$ and $16n+9$ respectively. Substituting these in turn in the expression $\frac{(\varphi+\psi)^2-1}{8}$, we arrive at the following proposition.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{236}{XIII}{216}\DHead{216}{\footnotesize INVESTIGATIONS ON THE THEORY OF QUADRATIC FORMS.}}%
\Folio{L0236}{Volume I\enspace / \enspace XIII}{contents-a}{\PrintNumber{L0236}{216}}%
\begin{quote}
“If we put $a=\varphi^2+\psi^2$, then any two conjugate divisors $4n+1$ of the form $t^2+au^2$ belong to the same class or to opposite classes according as $\varphi+\psi$ is contained in the form $8n\pm1$ or in the form $8n\pm5$.”
\end{quote}

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 8.
\end{center}

Finally, we shall seek a criterion for deciding whether the self-conjugate divisor
\[\alpha t^2+2\beta tu+2\alpha u^2\]
is of the form $4n+1$ or $4n+3$. When conjugate forms belong to different classes, the question presents no difficulty at all. The self-conjugate divisor must clearly be of the form $4n+3$, since it would have to possess contradictory properties if it were contained in the form $4n+1$. But when conjugate divisors are in the same class, the matter requires a separate investigation. As a starting point, we observe that in every case, by what was said at the end of \S. 5, everything depends on whether $\alpha$ in the equation
\begin{equation*}
2\alpha^2-\beta^2=a\tag*{(14)}
\end{equation*}
is of the form $4n+1$ or $4n+3$.

If we put
\[\alpha=gg'g''\Ddots{3},\quad\beta=hh'h''\Ddots{3},\]
where $g$, $g'$, \Ddots{3}, $h$, $h'$, \Ddots{3} are odd primes, then we first have
\[\Dleg{a}{g}=\Dleg{-1}{g}\]
and hence by known propositions,
\[\Dleg{g}{a}=\pm1,\]
where the upper or lower sign applies according as $g$ is of the form $4n+1$ or $4n+3$. Multiplying all the similar equations together gives
\[\Dleg{\alpha}{a}=\pm1,\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{237}{XIII}{217}\DHead{217}{\footnotesize INVESTIGATIONS ON THE THEORY OF QUADRATIC FORMS.}\DSig{G. Lejeune Dirichlet’s Works.}{28}}%
\Folio{L0237}{Volume I\enspace / \enspace XIII}{contents-a}{\PrintNumber{L0237}{217}}%
\noindent where the upper or lower sign applies according as among the prime factors $g$, $g'$, \Ddots{3} of $\alpha$ there is an even or an odd number contained in the form $4n+3$, or according as $\alpha$ itself is of the form $4n+1$ or $4n+3$. From the preceding observation, our question thus reduces to determining $\Dleg{\alpha}{a}$.

Returning to equation (14), we also obtain
\[\Dleg{a}{h}=\Dleg{2}{h}\quad\text{or}\quad\Dleg{h}{a}=\pm1,\]
where the upper or lower sign applies according as $h$ is contained in the form $8n\pm1$ or $8n\pm5$. Multiplication gives, as in previous similar cases,
\[\Dleg{\beta}{a}=(-1)^{\frac{\beta^2-1}{8}}.\]
It also follows readily from (14) that
\[2^{\frac{a-1}{4}}\alpha^{\frac{a-1}{2}}\equiv\beta^{\frac{a-1}{2}}\Dmod{a},\]
or, multiplying both sides by $2^{\frac{a-1}{4}}$, putting $\varrho\equiv2^{\frac{a-1}{4}}\Dmod{a}$ as before, and recalling that $\Dleg{2}{a}=1$,
\[\Dleg{\alpha}{a}=\varrho\Dleg{\beta}{a},\]
or, substituting for $\Dleg{\beta}{a}$ its value,
\[\Dleg{\alpha}{a}=\varrho(-1)^{\frac{\beta^2-1}{8}}.\]
Substituting $\beta^2=2\alpha^2-a$ from (14) gives
\[\Dleg{\alpha}{a}=\varrho(-1)^{\frac{\alpha^2-1}{4}-\frac{a-1}{8}},\]
or equivalently, since $\frac{\alpha^2-1}{4}$ is even,
\[\Dleg{\alpha}{a}=\varrho(-1)^{\frac{a-1}{8}}.\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{238}{XIII}{218}\DHead{218}{\footnotesize INVESTIGATIONS ON THE THEORY OF QUADRATIC FORMS.}}%
\Folio{L0238}{Volume I\enspace / \enspace XIII}{contents-a}{\PrintNumber{L0238}{218}}%
This value of $\Dleg{\alpha}{a}$ agrees exactly with the expression on which the decision in \S. 7 depended as to whether conjugate divisors belong to the same or different classes. We can therefore apply to the present question the criterion derived there from further consideration of this expression, and then obtain the following new proposition.

\begin{quote}
“If we put $a=\varphi^2+\psi^2$ (where $a$ is a prime $8n+1$), then the self-conjugate quadratic divisor of $t^2+au^2$ is of the form $4n+1$ or $4n+3$ according as $\varphi+\psi$ is contained in the form $8n\pm1$ or in the form $8n\pm5$.”
\end{quote}

\DRule%
\par\endgroup%
\Needspace{.49\textheight}\bigskip%
\DMarkPage{L0239}{XIV. Indeterminate equations}%
\begingroup%
\PrintInfo{\DPage{239}{XIV}{219}\DHead{}{}\DSig{}{28\textsuperscript{*}}}%
\PrintInfo{\DPage{240}{XIV}{220}\DHead{}{}}%
\Folio{L0239}{Volume I\enspace / \enspace XIV}{contents-a}{\PrintNumber{L0239}{219}--\PrintNumber{L0240}{220}}%
\begin{center}
{\Large SOME NEW PROPOSITIONS\\
ON INDETERMINATE EQUATIONS.}
\end{center}

\begin{center}
{\footnotesize BY}
\end{center}

\begin{center}
G. LEJEUNE DIRICHLET.
\end{center}

\DBand{Abhandlungen der Königlich Preussischen Akademie der Wissenschaften for 1834, pp.~649---664.}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{241}{XIV}{221}\DHead{}{}}%
\Folio{L0241}{Volume I\enspace / \enspace XIV}{contents-a}{\PrintNumber{L0241}{221}}%
\begin{center}
{\large SOME NEW PROPOSITIONS ON INDETERMINATE EQUATIONS.}

[Read before the Academy of Sciences on 19 June 1834.]
\end{center}

\DRule

The methods for solving indeterminate equations of the second degree in two unknowns, which we owe to \textsc{Lagrange}, leave nothing to be desired when such an equation with given numerical coefficients is actually to be solved, whether we require only rational values for the unknowns or impose the more restrictive condition that they be integers. But there is an essential difference between the two cases if we only wish to decide whether the given equation admits a solution without actually exhibiting one. In the first case, in which the unknowns need only take rational values, the transformations required to solve the equation are so simple that close consideration of them has yielded a proposition by which the solvability of the equation can be judged directly from its coefficients. If, on the other hand, integer values are required for the unknowns, then, unless the coefficients are such that the equation does not admit even a rational solution, deciding its solvability requires carrying out all the calculations needed to solve it.

This will occasion little surprise when one considers that in this case the prescribed operations include converting the root of a quadratic equation into a continued fraction, and that the connection between the terms of such a fraction and the coefficients of the equation from which it arose is still quite obscure. For some equations of a special form, however, there are criteria for deciding whether they can be solved without the entire series of transformations required by the general method of solution being%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{242}{XIV}{222}\DHead{222}{\footnotesize SOME NEW PROPOSITIONS ON INDETERMINATE EQUATIONS.}}%
\Folio{L0242}{Volume I\enspace / \enspace XIV}{contents-a}{\PrintNumber{L0242}{222}}%
carried out. I have had occasion to add to the few known propositions that afford this simplification, and I have the honour of presenting these additions to the Academy in this memoir.

The propositions just mentioned are most closely connected with the equation
\[t^2-Au^2=1,\]
which plays so important a part in the theory of indeterminate equations of the second degree. Proposed by \textsc{Fermat} to the English mathematicians in accordance with the fashion of the time, it occupied \textsc{Pell} and Lord \textsc{Brounker} in particular, and their solutions passed into the algebra textbooks of \textsc{Wallis} and \textsc{Euler}. This equation acquired its true importance, however, only with \textsc{Euler}'s observation that it can be used to derive infinitely many new solutions of an equation of the second degree from a known solution. This property (which in all probability was already known to \textsc{Fermat} and may have led him to the equation itself) made it necessary for the further development of this part of analysis to give a rigorous proof of what had hitherto been tacitly assumed, namely that the above equation admits a solution for every nonsquare value of $A$. For although the method of \textsc{Brounker} and \textsc{Pell} led to the solution in every particular case, and, as we now know, had to do so (since it is not essentially different from the method now in use), this necessity did not follow immediately from the nature of the method itself. It might therefore rightly be doubted whether the equation was always solvable under the restriction stated above. \textsc{Lagrange} removed all doubt by applying the theory of continued fractions to the question, thus laying the foundations for a complete treatment of indeterminate equations of the second degree.

As for the criteria mentioned earlier, which \textsc{Legendre} derived from the solvability of \textsc{Fermat}'s equation for every $A$, they also shed light in several cases on a question important in some investigations, namely for which values of $A$ the equation
\[t^2-Au^2=-1\]
admits a solution. \textsc{Lagrange} had, in%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{243}{XIV}{223}\DHead{223}{\footnotesize SOME NEW PROPOSITIONS ON INDETERMINATE EQUATIONS.}}%
\Folio{L0243}{Volume I\enspace / \enspace XIV}{contents-a}{\PrintNumber{L0243}{223}}%
his first memoir on indeterminate equations\DMark{*)}\PrintNote{L0243-1}{223}{\DMark{*)}\, \textit{Mélanges de Turin. Vol. IV, second part}, p.~88.}, been led by an induction not pursued far enough to conjecture that the preceding equation was always solvable whenever $A$ contained no odd prime factors other than those of the form $4n+1$. This condition is necessary, since otherwise $A$ could not be a divisor of $t^2+1$ as the equation requires, but it does not suffice. For instance, it is satisfied for $A=5\pdot41$ and yet the equation admits no solution. Several conditions can indeed be found that imply the solvability of the equation, but they do not exhaust all the cases, and it seems a very difficult task to give the complete criterion by which all values of $A$ for which the equation is solvable can be recognized.

\DRule

\par\Needspace{6\baselineskip}%
\begin{center}
\S.~1.
\end{center}

We begin with a brief account of \textsc{Legendre}'s method\DMark{**)}\PrintNote{L0243-2}{223}{\DMark{**)}\, \textit{Théorie des Nombres, first part}, \S.~VII.}. Let $A$ denote a given positive number with no square factor, that is, one whose prime factors are all distinct, and let $p$ and $q$ be the least values (excluding the pair $p=1$, $q=0$) that satisfy the equation, which is known to be always solvable,
\begin{equation*}
\tag*{(1)} p^2-Aq^2=1
\end{equation*}
If we put it in the form $(p+1)(p-1)=Aq^2$ and observe that $p+1$ and $p-1$ are relatively prime or have only the common factor 2 according as $p$ is even or odd, we see at once that in the first case equation (1) entails the equations
\[p+1=Mr^2,\quad p-1=Ns^2,\quad A=MN,\quad q=rs,\]
and likewise in the second case,
\[p+1=2Mr^2,\quad p-1=2Ns^2,\quad A=MN,\quad q=2rs,\]
where $M$, $N$ and hence $r$, $s$ are fully determined by $p$. Indeed, $M$, $N$ in the first case are respectively the greatest common divisors of $A$ with $p+1$ and of $A$ with $p-1$, and in the second case of $A$ with $\frac{p+1}{2}$ and of $A$ with $\frac{p-1}{2}$. From these equations it follows, for the first and second cases respectively, that
\begin{equation*}
\tag*{(2)} Mr^2-Ns^2=2,\quad Mr^2-Ns^2=1.
\end{equation*}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{244}{XIV}{224}\DHead{224}{\footnotesize SOME NEW PROPOSITIONS ON INDETERMINATE EQUATIONS.}}%
\Folio{L0244}{Volume I\enspace / \enspace XIV}{contents-a}{\PrintNumber{L0244}{224}}%
If equation (1) has not actually been solved, so that $p$ is unknown, all we know is that one of these equations must hold. Since under this assumption $M$ and $N$ are not individually given, each of equations (2) comprises several particular equations, obtained by taking for $M$ in turn all the factors of $A$ (including 1 and $A$) and putting $N=\frac{A}{M}$. \textsc{Legendre}'s procedure consists in showing that one or more of these equations are impossible. If after this exclusion only one remains, its solvability has been demonstrated. Otherwise, it remains undecided which of the equations that have not been excluded holds\DMark{*)}\PrintNote{L0244-1}{224}{\DMark{*)}\, All that follows from the foregoing is that, of all equations (2) (which are obtained from all possible decompositions of $A$ into two factors $M$ and $N$), only one ever follows from (1). One might therefore conjecture that if all these equations were considered independently of their origin in (1), that is, if $r$ and $s$ in them were regarded as wholly indeterminate numbers, several could be solvable. In this case the solvable equations would have to remain after applying any method of exclusion, provided the equations were likewise considered in their own right in that method. All uncertainty is easily removed, however, for it can be proved (see the end of the memoir) that of equations (2), even if we leave $r$ and $s$ in them wholly indeterminate, only one is solvable in addition to $r^2-As^2=1$, which is always among them and can no longer be excluded. If, therefore, \textsc{Legendre}'s procedure and the method developed below leave more than one equation in addition to this one, the resulting uncertainty does not lie in the nature of the matter, and new criteria are required to recognize which equation alone admits a solution.}. One equation that has to be excluded can always be given generally, that is, for every $A$. It is the one represented by the second of equations (2) when we put $M=1$. For since this equation has the same form as (1) and since $r$ and $s$ are obviously smaller than $p$ and $q$ respectively, it would follow, contrary to our assumption, that we had not begun with the solution of equation (1) expressed in the smallest numbers.

\par\Needspace{6\baselineskip}%
\begin{center}
\S.~2.
\end{center}

To apply the procedure just outlined, let $A$ first be an odd prime. Equations (2) then reduce to the following.
\[r^2-As^2=2,\quad Ar^2-s^2=2,\quad Ar^2-s^2=1.\]

If $A$ has the form $4n+1$, the first two are impossible, since in%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{245}{XIV}{225}\DHead{225}{\footnotesize SOME NEW PROPOSITIONS ON INDETERMINATE EQUATIONS.}\DSig{G. Lejeune Dirichlet’s Works.}{29}}%
\Folio{L0245}{Volume I\enspace / \enspace XIV}{contents-a}{\PrintNumber{L0245}{225}}%
both of them the left-hand side is evidently even only when divisible by 4. Thus only the third remains, and we obtain the proposition.

“For every prime $A$ of the form $4n+1$ the equation $t^2-Au^2=-1$ is solvable.”

If $A$ is of the form $4n+3$, which splits into the two subdivisions $8n+3$, $8n+7$, then the third equation is inadmissible since according to it $A$ would have to divide $s^2+1$, a property that no prime of this form possesses. It is clear at the same time that since in the first two equations $r$ and $s$ must be assumed odd and every odd square is contained in the form $8n+1$, their left-hand sides will respectively take the forms $8n+6$, $8n+2$ or the forms $8n+2$, $8n+6$ according as $A$ is contained in the form $8n+3$ or in the form $8n+7$. Comparing these forms with the value of the right-hand side gives the proposition.

“For every prime $A$ of the form $8n+7$ the equation $t^2-Au^2=2$ is solvable, whereas for every prime $A$ of the form $8n+3$ the equation $t^2-Au^2=-2$ is solvable.”

We thus see that when $A$ is prime there is never any uncertainty as to which equation holds. The matter is different when $A$ has several prime factors. If we put $A=2a$, where $a$ denotes any odd prime, then $p$ is odd, and we obtain from the second of equations (2)
\[2r^2-as^2=1.\quad ar^2-2s^2=1,\quad 2ar^2-s^2=1.\]

If $a$ has the form $4n+3$, the last must again be excluded, since $a$ cannot divide $s^2+1$. If $a=8n+3$, the first is also impossible, since the left-hand side, if it is to be odd, can take only one of the forms $8n+5$, $8n+7$. In just the same way, the second is to be excluded for $a=8n+7$. Thus we obtain the proposition.

“The equation $2t^2-au^2=1$ has a solution for every prime $a$ of the form $8n+7$, whereas the equation $2t^2-au^2=-1$ has a solution for every prime $a$ of the form $8n+3$.”

If we now investigate the case in which $a=4n+1$, the third equation can no longer be excluded. If $a$ has the more specific form $8n+5$, then the first two are impossible, for in each the left-hand side, if it is to remain odd, can take only one of the forms $8n+3$, $8n+5$. We therefore have the proposition.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{246}{XIV}{226}\DHead{226}{\footnotesize SOME NEW PROPOSITIONS ON INDETERMINATE EQUATIONS.}}%
\Folio{L0246}{Volume I\enspace / \enspace XIV}{contents-a}{\PrintNumber{L0246}{226}}%
“If $a$ is a prime of the form $8n+5$, then the equation $t^2-2au^2=-1$ always has a solution.”

In the case, however, where we assign $a$ the form $8n+1$, this method of exclusion gives no result, and it remains completely undecided which of the three equations must hold. We shall now apply to this case the method which is the main subject of this memoir. We shall show that as soon as $a$ satisfies certain conditions, the first two equations to be examined, which for ease of reference we combine in the double equation
\[2t^2-au^2=\pm1\]
cannot hold. We take the upper sign first and thus have the equation
\begin{equation*}2t^2-au^2=1\tag*{(3)}\end{equation*}
to examine. If we decompose $u$, which is evidently odd, into its prime factors $h$, $h'$, $h''$, $\Ddots{3}$, so that $u=hh'h''\Ddots{3}$, then this equation gives at once, using the sign introduced by \textsc{Legendre},
\[\Dleg{2}{h}=1,\quad\Dleg{2}{h'}=1,\quad\Dleg{2}{h''}=1,\quad\Ddots{4}\]
By known propositions, each of the primes $h$, $h'$, $h''$, is therefore contained in one of the forms $8n+1$, $8n-1$, and the same consequently holds for their product $u$.

From the form of $u$ found above, namely $8n\pm1$, we see that $u^2$ has the form $16n+1$. Since $t$ is evidently odd and hence $2t^2$ is contained in the form $16n+2$, we see at once that the left-hand side of (3) has either the form $16n+1$ or $16n+9$ according as $a=16n+1$ or $=16n+9$. In the latter case equation (3) is therefore impossible.

Taking the lower sign now, we have the following equation to consider
\begin{equation*}2t^2-au^2=-1,\tag*{(4)}\end{equation*}
in which $t$ must be assumed even. If we put $t=2^rgg'g''\Ddots{3}$, where $g$, $g'$, $g''$, $\Ddots{3}$ denote odd primes, then it follows from (4) that
\[\Dleg{a}{g}=1,\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{247}{XIV}{227}\DHead{227}{\footnotesize SOME NEW PROPOSITIONS ON INDETERMINATE EQUATIONS.}\DSig{}{29\textsuperscript{*}}}%
\Folio{L0247}{Volume I\enspace / \enspace XIV}{contents-a}{\PrintNumber{L0247}{227}}%
\noindent and hence by the law of reciprocity, since $a=4n+1$,
\[\Dleg{g}{a}=1,\]
and similarly
\[\Dleg{g'}{a}=1,\quad\Dleg{g''}{a}=1,\quad\Ddots{4}\]
At the same time, since $a$ is of the form $8n+1$, we have $\Dleg{2^r}{a}=1$. Thus on multiplying, we obtain
\[\Dleg{t}{a}=1.\]

From (4), on raising to the power $\frac{a-1}{4}$ and taking account of the fact that $a$ is of the form $8n+1$, we obtain $2^{\frac{a-1}{4}}t^{\frac{a-1}{2}}\equiv1\Dmod{a}$ or, on comparing with the result found above,
\[2^{\frac{a-1}{4}}\equiv1\Dmod{a}.\]
Therefore, if $2^{\frac{a-1}{4}}\equiv-1\Dmod{a}$, equation (4) cannot hold.

If the two conditions which entail the impossibility of (3) and (4) respectively are both fulfilled, only the first equation remains, and we thus obtain the following proposition.

“If $a$ is a prime of the form $16n+9$, and if at the same time $2^{\frac{a-1}{4}}\equiv-1\Dmod{a}$, then the equation $t^2-2au^2=-1$ is always solvable.”

By a known proposition, the sign in $2^{\frac{a-1}{4}}\equiv\pm1\Dmod{a}$ can be determined by decomposing $a$ into two squares. If we put $a=\varphi^2+\psi^2$ (with $\psi$ assumed even), the upper or lower sign applies according as $\psi$ has the form $8n$ or $8n+4$.

Take, for instance,
\[a=761=16\pdot47+9=\overline{19}^2+\overline{20}^2.\]
The equation $t^2-1522u^2=-1$ is therefore solvable.

The two conditions are not necessary for the solvability of the equation $t^2-2au^2=-1$, however, and it may admit a solution even if neither of them is fulfilled. For instance, $15^2-2\pdot113\pdot1^2=-1$, and yet $113$ is of the form $16n+1$ and at the same time $2^{\frac{113-1}{4}}\equiv1\Dmod{113}$. For primes $8n+1$ that do not satisfy both conditions at once,%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{248}{XIV}{228}\DHead{228}{\footnotesize SOME NEW PROPOSITIONS ON INDETERMINATE EQUATIONS.}}%
\Folio{L0248}{Volume I\enspace / \enspace XIV}{contents-a}{\PrintNumber{L0248}{228}}%
new criteria are therefore required, and the procedure used here appears ill suited to their discovery.

\par\Needspace{6\baselineskip}%
\begin{center}\S. 3.\end{center}

We now treat the case in which $A$ is the product of two odd primes $a$, $b$ which are either both of the form $4n+1$ or both of the form $4n+3$. The equations in this case are
\[
\begin{array}{l@{\quad}l@{\quad}l@{\quad}l}
r^2-abs^2=2, & ar^2-bs^2=2, & br^2-as^2=2, & abr^2-s^2=2,\\
 & ar^2-bs^2=1, & br^2-as^2=1, & abr^2-s^2=1.
\end{array}
\]

The first four are inadmissible because under the assumptions made the left-hand side of each of them, if it is even, is divisible by 4. If $a$ and $b$ are both $4n+3$, then $abr^2-s^2=1$ must also be excluded, and it can be decided at once which of the other two holds, for the first requires the condition $\Dleg{a}{b}=1$ and the second similarly requires $\Dleg{-a}{b}=1$ or, equivalently, $\Dleg{a}{b}=-1$.

Thus the following proposition holds.

“If $a$ and $b$ are two primes $4n+3$, then the equation $at^2-bu^2=\pm1$ is always solvable, where the sign agrees with that of the expression $\Dleg{a}{b}=\pm1$.”

If $a$ and $b$ have the form $4n+1$, the last equation can no longer be excluded. For the first to hold, the conditions $\Dleg{a}{b}=1$ and $\Dleg{-b}{a}=\Dleg{b}{a}=1$ must be fulfilled. By the law of reciprocity these reduce to either one of the two, since for primes of the form mentioned we always have $\Dleg{a}{b}=\Dleg{b}{a}$. The same condition $\Dleg{a}{b}=\Dleg{b}{a}=1$ is necessary for the solvability of the second equation. Hence the following proposition.

“If $a$ and $b$ are two primes $4n+1$ and if also $\Dleg{a}{b}=-1$, then the equation $t^2-abu^2=-1$ is always solvable.”

If, however, $\Dleg{a}{b}=\Dleg{b}{a}=1$, this leaves undecided which of the three remaining equations admits a solution. In order to find criteria for%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{249}{XIV}{229}\DHead{229}{\footnotesize SOME NEW PROPOSITIONS ON INDETERMINATE EQUATIONS.}}%
\Folio{L0249}{Volume I\enspace / \enspace XIV}{contents-a}{\PrintNumber{L0249}{229}}%
this case, we apply the foregoing procedure to the first two of these equations and, for greater uniformity of notation, combine them in the following.
\[at^2-bu^2=\pm1.\]

If we take the upper sign first, so that we have the equation
\begin{equation*}
\tag*{(5)}
at^2-bu^2=1
\end{equation*}
to examine, then $t$ and $u$ must be assumed odd and even respectively. Put $u=2^\nu hh'h''\Ddots{3}$, where $h$, $h'$, $h''$, \Ddots{3} denote odd primes. From (5) it follows readily that
\[\Dleg{a}{h}=1,\]
and hence by the law of reciprocity,
\[\Dleg{h}{a}=1.\]
Multiplying this equation by the similar ones for $h'$, $h''$, \Ddots{3} gives
\[\Dleg{hh'h''\Ddots{3}}{a}=1.\]
The number $a$ has one of the two forms $8n+1$, $8n+5$. In the first case $\Dleg{2}{a}=1$, and hence also $\Dleg{2^\nu}{a}=1$. For $a=8n+5$, $at^2$ has the same form (since $t^2=8n+1$), and it is easy to see from (5) that $u$ is not divisible by 4. We therefore have $\Dleg{2^\nu}{a}=\Dleg{2}{a}=-1$. Both results are contained in the formula
\[\Dleg{2^\nu}{a}=(-1)^{\frac{a-1}{4}}\]
and multiplying by the formula found above gives
\begin{equation*}
\tag*{(6)}
\Dleg{u}{a}=(-1)^{\frac{a-1}{4}}.
\end{equation*}

On the other hand, it follows from (5), on raising to the power $\frac{a-1}{4}$, that
\[b^{\frac{a-1}{4}}u^{\frac{a-1}{2}}\equiv(-1)^{\frac{a-1}{4}}\Dmod{a},\]
or, comparing this with result (6) just obtained, that
\[b^{\frac{a-1}{4}}\equiv1\Dmod{a}.\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{250}{XIV}{230}\DHead{230}{\footnotesize SOME NEW PROPOSITIONS ON INDETERMINATE EQUATIONS.}}%
\Folio{L0250}{Volume I\enspace / \enspace XIV}{contents-a}{\PrintNumber{L0250}{230}}%
This condition must therefore be fulfilled for equation (5) to be solvable. Thus if $b^{\frac{a-1}{4}}\equiv-1\Dmod{a}$, this equation is to be excluded. Similarly, we find (without any further computation, simply by interchanging $a$ and $b$) that the equation $at^2-bu^2=-1$ is impossible if $a^{\frac{b-1}{4}}\equiv-1\Dmod{b}$. Supposing both conditions to hold at once, we therefore obtain the following proposition\DMark{*)}\PrintNote{L0250-1}{230}{\DMark{*)}\, For brevity, here and in what follows I use a sign quite similar to \textsc{Legendre}'s. Let $c$ be any prime $4n+1$ and $k$ a number indivisible by $c$ for which $\Dleg{k}{c}=1$, that is, $k^{\frac{c-1}{2}}\equiv1\Dmod{c}$. Then we have either $k^{\frac{c-1}{4}}\equiv+1$ or $k^{\frac{c-1}{4}}\equiv-1\Dmod{c}$. I shall denote this remainder $+1$ or $-1$ by $\Dleg{k}{c}_4$.}.

\begin{quote}
“If $a$ and $b$ are two primes $4n+1$ for which $\Dleg{a}{b}=1$, and also $\Dleg{a}{b}_4=-1$, $\Dleg{b}{a}_4=-1$, then the equation $t^2-abu^2=-1$ is always solvable.”
\end{quote}

If we put, for example, $a=5$, $b=89$, all the conditions are fulfilled. The equation $t^2-5\pdot89u^2=-1$ thus admits a solution, and in fact we find for the least values of $t$ and $u$
\[t=4662,\quad u=221.\]

The observation made earlier applies here too. The equation may well be solvable even if neither or only one of the conditions $\Dleg{a}{b}_4=-1$ and $\Dleg{b}{a}_4=-1$ is fulfilled.

For example, for $a=5$, $b=521$ we have $\Dleg{a}{b}_4=1$ and $\Dleg{b}{a}_4=1$, and yet the equation $t^2-5\pdot521u^2=-1$ is solvable, for we find $t=66402$, $u=1301$. A second example is given by the equation
\[1040^2-617\pdot1753\pdot1^2=-1,\quad\Dleg{1753}{617}_4=1.\]

\par\Needspace{6\baselineskip}%
\begin{center}
\S.\ 4.
\end{center}

We leave to the reader the treatment of the case in which $A=ab$ and one of the numbers $a$ and $b$ has the form $4n+1$ and the other the form $4n+3$, as well as that of the case in which $A=2ab$ and $a$, $b$ denote odd primes. As a last example of the application of our method, we choose the case in which%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{251}{XIV}{231}\DHead{231}{\footnotesize SOME NEW PROPOSITIONS ON INDETERMINATE EQUATIONS.}}%
\Folio{L0251}{Volume I\enspace / \enspace XIV}{contents-a}{\PrintNumber{L0251}{231}}%
$A$ is the product of three primes $a$, $b$, $c$, all three of which are contained in the form $4n+1$. Those of equations (2) whose right-hand side is 2 must then be excluded, since in them the left-hand side, if even, evidently has the factor 4. The remaining ones can be written as follows.
\begin{equation*}
\tag*{(7)}
\left\{\begin{aligned}
at^2-bcu^2&=\pm1, & bt^2-acu^2&=\pm1,\\
ct^2-abu^2&=\pm1, & t^2-abcu^2&=-1.
\end{aligned}\right.
\end{equation*}
If of the three expressions
\[\Dleg{a}{b}=\Dleg{b}{a},\quad\Dleg{a}{c}=\Dleg{c}{a},\quad\Dleg{b}{c}=\Dleg{c}{b},\]
none or only one has the value $+1$, then all three double equations are impossible. For example, $\Dleg{a}{b}=\Dleg{b}{a}=-1$ makes the first and second impossible, and likewise $\Dleg{a}{c}=\Dleg{c}{a}=-1$ makes the third impossible.

\begin{quote}
“If $a$, $b$, $c$ are primes of the form $4n+1$, and if at the same time none or only one of the residues $\Dleg{a}{b}$, $\Dleg{b}{c}$, $\Dleg{c}{a}$ is $+1$, then the equation $t^2-abcu^2=-1$ is always solvable.”
\end{quote}

For the other two cases, in which all or two of the residues $\Dleg{a}{b}$, $\Dleg{b}{c}$, $\Dleg{c}{a}$ have the value $+1$, a further investigation is therefore necessary. We begin with the second case, that is, we start from the following assumptions.
\[\Dleg{a}{b}=1,\quad\Dleg{b}{c}=-1,\quad\Dleg{c}{a}=1.\]
The second and third double equations evidently cannot then hold, and only the first remains to be examined. Taking the upper sign first, so that
\begin{equation*}
\tag*{(8)}
at^2-bcu^2=1
\end{equation*}
we must assume $t$ and $u$ odd and even respectively.

If we put $u=2^\nu hh'h''\Ddots{3}$, where $h$, $h'$, $h''$, \Ddots{3} again denote odd primes, it follows from (8) that
\[\Dleg{a}{h}=1\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{252}{XIV}{232}\DHead{232}{\footnotesize SOME NEW PROPOSITIONS ON INDETERMINATE EQUATIONS.}}%
\Folio{L0252}{Volume I\enspace / \enspace XIV}{contents-a}{\PrintNumber{L0252}{232}}%
\noindent and, by the law of reciprocity,
\[\Dleg{h}{a}=1.\]
Multiplying this equation by the similar ones for $h'$, $h''$, \Ddots{3} gives
\[\Dleg{hh'h''\Ddots{3}}{a}=1.\]
If the prime $a$ has the form $8n+1$, then $\Dleg{2}{a}=1$ and hence also $\Dleg{2^\nu}{a}=1$. If, on the other hand, $a=8n+5$, then $\Dleg{2}{a}=-1$. In this case it is evident from (8) that $u$ cannot be divisible by 4. Thus $\boldsymbol{\nu}=1$, that is, $\Dleg{2^\nu}{a}=\Dleg{2}{a}=-1$. Both cases are comprised in the expression
\[\Dleg{2^\nu}{a}=(-1)^{\frac{a-1}{4}},\]
and if we multiply it by the preceding result, we obtain
\[\Dleg{u}{a}=(-1)^{\frac{a-1}{4}}.\]

From (8) it follows, on raising to the power $\frac{a-1}{4}$, that
\[\Dleg{bc}{a}_4\Dleg{u}{a}=(-1)^{\frac{a-1}{4}}\]
and consequently
\[\Dleg{bc}{a}_4=1.\]

This condition must therefore be fulfilled for equation (8) to be solvable, and this equation is to be excluded as soon as $\Dleg{bc}{a}_4=-1$ or, equivalently, $\Dleg{b}{a}_4=-\Dleg{c}{a}_4$.

Taking the other sign now, the equation to be examined is
\begin{equation*}
\tag*{(9)}
at^2-bcu^2=-1,
\end{equation*}
where $t$ and $u$ are to be assumed even and odd respectively. Put
\[t=2^\mu gg'g''\Ddots{3},\]
and we obtain at once
\[\Dleg{bc}{g}=\Dleg{b}{g}\Dleg{c}{g}=1\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{253}{XIV}{233}\DHead{233}{\footnotesize SOME NEW PROPOSITIONS ON INDETERMINATE EQUATIONS.}\DSig{G. Lejeune Dirichlet’s Works.}{30}}%
\Folio{L0253}{Volume I\enspace / \enspace XIV}{contents-a}{\PrintNumber{L0253}{233}}%
\noindent and by the law of reciprocity,
\[\Dleg{g}{b}\Dleg{g}{c}=1.\]
This equation, multiplied by the similar ones for $g'$, $g''$, \Ddots{3}, leads to the result
\[\Dleg{gg'g''\Ddots{3}}{b}\Dleg{gg'g''\Ddots{3}}{c}=1.\]

If the numbers $b$ and $c$ are both of the form $8n+1$ or both of the form $8n+5$, then $\Dleg{2}{b}\Dleg{2}{c}=1$ and hence also $\Dleg{2^\mu}{b}\Dleg{2^\mu}{c}=1$. If, however, one of them is of the form $8n+1$ while the other is of the form $8n+5$, we have $\Dleg{2}{b}\Dleg{2}{c}=-1$. At the same time it is clear from (9) that $\mu=1$ in this case. Thus in this case we have $\Dleg{2^\mu}{b}\Dleg{2^\mu}{c}=-1$. Multiplying the formula
\[\Dleg{2^\mu}{b}\Dleg{2^\mu}{c}=(-1)^{\frac{b+c-2}{4}},\]
which combines both results, by the one found previously, we obtain
\[\Dleg{t}{b}\Dleg{t}{c}=(-1)^{\frac{b+c-2}{4}}.\]

On the other hand, it readily follows from (9), on raising both sides to the powers $\frac{b-1}{4}$ and $\frac{c-1}{4}$ for the moduli $b$ and $c$, respectively, that
\[\Dleg{a}{b}_4\Dleg{t}{b}=(-1)^{\frac{b-1}{4}},\qquad\Dleg{a}{c}_4\Dleg{t}{c}=(-1)^{\frac{c-1}{4}}.\]

Comparing the product of these expressions with that previously obtained, we reach the necessary condition for equation (9) to be solvable.
\[\Dleg{a}{b}_4\Dleg{a}{c}_4=1.\]

We thus know that equation (9) is inadmissible as soon as $\Dleg{a}{b}_4\Dleg{a}{c}_4=-1$. Combining these results, we obtain the proposition.

\hspace*{\parindent}“If $a$, $b$, $c$ are primes $4n+1$ such that
\[\Dleg{b}{a}=\Dleg{c}{a}=1,\quad\Dleg{b}{c}=-1,\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{254}{XIV}{234}\DHead{234}{\footnotesize SOME NEW PROPOSITIONS ON INDETERMINATE EQUATIONS.}}%
\Folio{L0254}{Volume I\enspace / \enspace XIV}{contents-a}{\PrintNumber{L0254}{234}}%
\noindent\hspace*{\parindent}and at the same time
\[\Dleg{bc}{a}_4=-1\quad\text{and}\quad\Dleg{a}{b}_4\Dleg{a}{c}_4=-1,\]
\hspace*{\parindent}then the equation $t^2-abcu^2=-1$ is solvable.”

All the conditions are fulfilled if we take $a=5$, $b=41$, $c=109$, for we have
\begin{gather*}
\Dleg{41}{5}=1,\quad\Dleg{109}{5}=1,\quad\Dleg{109}{41}=-1,\\
\Dleg{41}{5}_4=1,\quad\Dleg{109}{5}_4=-1,\quad\Dleg{5}{41}_4=-1,\quad\Dleg{5}{109}_4=1.
\end{gather*}
The equation $t^2-5\pdot41\pdot109u^2=-1$ is therefore solvable. The same holds for the equation $t^2-5\pdot29\pdot101u^2=-1$.

The other case, namely that in which the residues $\Dleg{a}{b}$, $\Dleg{b}{c}$, $\Dleg{c}{a}$ are all $+1$, admits a similar treatment. The two additional double equations from (7) are of the same form as the one just examined, and applying the results found above to them by simply interchanging $a$, $b$, $c$ gives a proposition that can be stated as follows.

\hspace*{\parindent}“If $a$, $b$, $c$ are primes $4n+1$ satisfying the conditions
\begin{gather*}
\Dleg{a}{b}=\Dleg{b}{c}=\Dleg{c}{a}=1,\\
\Dleg{bc}{a}_4=\Dleg{ac}{b}_4=\Dleg{ab}{c}_4=\Dleg{a}{b}_4\Dleg{a}{c}_4=\Dleg{b}{a}_4\Dleg{b}{c}_4=\Dleg{c}{a}_4\Dleg{c}{b}_4=-1
\end{gather*}
\hspace*{\parindent}then the equation $t^2-abcu^2=-1$ is always solvable.”

\noindent For example, the equation $t^2-5\pdot41\pdot409u^2=-1$ is solvable, for we have
\[\Dleg{41}{5}=\Dleg{409}{5}=\Dleg{409}{41}=1,\]
and
\begin{gather*}
\Dleg{41}{5}_4=1,\quad\Dleg{409}{5}_4=-1,\quad\Dleg{409}{41}_4=1,\\
\Dleg{5}{41}_4=-1,\quad\Dleg{5}{409}_4=1,\quad\Dleg{41}{409}_4=-1.
\end{gather*}

\par\Needspace{6\baselineskip}%
\begin{center}
\S.~5.
\end{center}

It remains to justify the claim made above in the note to \S.~1. For this purpose, observe that the procedure used in that section need not start with the solution expressed in the%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{255}{XIV}{235}\DHead{235}{\footnotesize SOME NEW PROPOSITIONS ON INDETERMINATE EQUATIONS.}\DSig{}{30\textsuperscript{*}}}%
\Folio{L0255}{Volume I\enspace / \enspace XIV}{contents-a}{\PrintNumber{L0255}{235}}%
smallest numbers for equation (1). We may just as well begin with any other solution. Taking $P$, $Q$ to be any two values satisfying the equation, so that
\begin{equation*}
P^2-AQ^2=1, \tag*{(10)}
\end{equation*}
while retaining $p$, $q$ as before to denote the least values, we deduce from (10) in exactly the same way one of the equations
\begin{align*}
M'R^2-N'S^2&=2, \tag*{(11)}\\
M'R^2-N'S^2&=1, \tag*{(12)}
\end{align*}
where $M'$, $N'$ carry primes to distinguish them from $M$, $N$ in (2). We always have $M'N'=A$, and the first or the second equation holds according as $P$ is even or odd. The numbers $M'$, $N'$ in the first case are the greatest common divisors of $P+1$ with $A$ and of $P-1$ with $A$, and in the second case of $\frac{P+1}{2}$ with $A$ and of $\frac{P-1}{2}$ with $A$. Conversely, every solution of one of equations (11) and (12) leads to a solution of (10). For if (11) holds, we need only put $P=M'R^2-1$ and $Q=RS$. If, on the other hand, (12) holds, put $P=2M'R^2-1$ and $Q=2RS$.

It follows that we shall obtain all solutions of the equations of form (11) as well as those of form (12) if we consider in turn all values $P$, $Q$ satisfying (10). If we only wish to decide which equations comprised in (11) and (12) are solvable without exhibiting all these solutions, we need only determine whether $P$ is even or odd and find $M'$. According as $P$ is even or odd the corresponding equation belongs to (11) or (12), and the greatest common divisor of $A$ and $P+1$ in the first case and of $A$ and $\frac{P+1}{2}$ in the second gives the value of $M'$. Now, to include all solutions of (10) at once, recall that all values of $P$ are given by the equation
\[P=\frac{(p+q\sqrt{A})^n+(p-q\sqrt{A})^n}{2}\]
in which $n$ denotes any integer.

On expanding, all terms except the first, $p^n$, acquire the factor $A$. We therefore have
\begin{equation*}
P\equiv p^n\Dmod{A}. \tag*{(13)}
\end{equation*}

First suppose $n$ odd. It is easy to see that $P$%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{256}{XIV}{236}\DHead{236}{\footnotesize SOME NEW PROPOSITIONS ON INDETERMINATE EQUATIONS.}}%
\Folio{L0256}{Volume I\enspace / \enspace XIV}{contents-a}{\PrintNumber{L0256}{236}}%
will be even or odd according as $p$ is even or odd. For even $p$ it follows from \S.~1 that
\[p\equiv-1\Dmod{M},\qquad p\equiv1\Dmod{N}\]
and hence
\[p^n\equiv-1\Dmod{M},\qquad p^n\equiv1\Dmod{N},\]
or, taking account of the congruence (13) and the equation $A=MN$,
\[P\equiv-1\Dmod{M},\qquad P\equiv1\Dmod{N},\]
that is, $P+1$ is a multiple of $M$, and $P-1$ a multiple of $N$. Thus, since $P+1$ and $P-1$ are relatively prime and their product is divisible by $M'N'=MN$, we must have $M'=M$ and $N'=N$. The equation following from (10) in this case is therefore $MR^2-NS^2=2$, that is, it has the same coefficients $M$, $-N$, $2$ as the one derived from (1).

If $p$ is odd, we have by \S.~1
\[p\equiv1\Dmod{2M},\qquad p\equiv1\Dmod{2N}\]
and consequently
\[p^n\equiv-1\Dmod{2M},\qquad p^n\equiv1\Dmod{2N},\]
from which, on taking account of congruence (13), it follows that $\frac{P+1}{2}$ is a multiple of $M$ and $\frac{P-1}{2}$ is a multiple of $N$. As before we conclude $M'=M$, $N'=N$, so the equation $MR^2-NS^2=1$ derived from (10) has the same form as the one following from (1). We see, then, that if we begin with any solution of (10) corresponding to an odd $n$, the resulting equation (11) or (12) is of the same form as the one in (2) derived from (1). It would remain to consider the solutions of (10) corresponding to even $n$. Without dwelling on this case, however, we merely observe that by similar considerations, or still more directly from the general expression for $P$, it is easy to show that we then obtain as the derived equation $R^2-AS^2=1$, which has the same form as (10). Thus we have proved that in the system of equations (2), when $M$ and $N$ are subject to the condition $A=MN$ and $r$ and $s$ are taken as indeterminate integers, only one equation besides $r^2-As^2=1$, which is always among them, admits a solution.

\DRule%
\par\endgroup%
\Needspace{.49\textheight}\bigskip%
\DMarkPage{L0257}{XV. Summation by definite integrals}%
\begingroup%
\PrintInfo{\DPage{257}{XV}{237}\DHead{}{}}%
\PrintInfo{\DPage{258}{XV}{238}\DHead{}{}}%
\Folio{L0257}{Volume I\enspace / \enspace XV}{contents-a}{\PrintNumber{L0257}{237}--\PrintNumber{L0258}{238}}%
\begin{center}
{\Large ON A NEW APPLICATION\\
OF DEFINITE INTEGRALS TO THE SUMMATION\\
OF FINITE OR INFINITE SERIES.\par}

\smallskip{}
{\scriptsize BY\par}

\smallskip{}
G. LEJEUNE DIRICHLET.
\end{center}

\smallskip{}
\DBand{Abhandlungen der Königlich Preussischen Akademie der Wissenschaften for 1835, pp. 391---407.}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{259}{XV}{239}\DHead{}{}}%
\Folio{L0259}{Volume I\enspace / \enspace XV}{contents-a}{\PrintNumber{L0259}{239}}%
\begin{center}
\textbf{\large ON A NEW APPLICATION OF DEFINITE INTEGRALS\\
TO THE SUMMATION OF FINITE OR INFINITE SERIES.}

{\small [Read before the Academy of Sciences on June 25, 1835.]\par}
\end{center}
\DRule

Among the numerous and surprising consequences that \textsc{Gauss} drew from his method for solving binomial equations, or, as it is commonly called in view of its geometrical application, his theory of the division of the circle, the determination of certain finite series is particularly remarkable on account of the peculiar difficulties that arise in it. If $p$ denotes any prime number and $\pi$, as usual, half the circumference of a circle of radius 1, then, according as $p$ has the form $4\mu+1$ or the form $4\mu+3$, the sum of the series:
\[
\cos0^2\frac{2\pi}{p}+\cos1^2\frac{2\pi}{p}+\cos2^2\frac{2\pi}{p}+\Dcdots{3}+\cos(p-1)^2\frac{2\pi}{p}
\]
or that of the series:
\[
\sin0^2\frac{2\pi}{p}+\sin1^2\frac{2\pi}{p}+\sin2^2\frac{2\pi}{p}+\Dcdots{3}+\sin(p-1)^2\frac{2\pi}{p}
\]
can be expressed in a very simple way in terms of $p$. The method just mentioned shows that this sum is a root of the pure quadratic equation $x^2=p$, and is therefore $+\sqrt{p}$ or $-\sqrt{p}$. Since the sum has only one value for each prime number $p$, all that remains is to decide which sign to give the radical. An ambiguity like the one encountered here occurs very often, but it can usually be removed easily, since the nature of the quantity to be determined readily shows whether it takes the positive or the negative sign. In the present case, however, there are great obstacles to this decision, because the terms%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{260}{XV}{240}\DHead{240}{\footnotesize ON A NEW APPLICATION OF DEFINITE INTEGRALS}}%
\Folio{L0260}{Volume I\enspace / \enspace XV}{contents-a}{\PrintNumber{L0260}{240}}%
of the series are partly positive and partly negative, and in general it is hard to tell whether the one kind or the other predominates. For particular values of $p$ the question is of course easily settled by means of the values of the trigonometric functions obtained from tables, and one finds in this way that the positive sign must be taken in every case. This does little to settle the general question, however, and the theory of the division of the circle seems to afford no means of establishing in all cases the result found by induction. \textsc{Gauss} did not go into the determination of the sign in his \textit{Disquisitiones arithmeticae}, but later made it the subject of a separate memoir\DMark{*)}\PrintNote{L0260-1}{240}{\DMark{*)}\, Summatio quarumdam serierum singularium. Comment. recent. Societ. Gottg. vol. I.\DMark{\textsuperscript{1})}}\PrintNote{L0260-2}{240}{\DMark{\textsuperscript{1})}\, \textls{Gauss’} Werke, vol. II, p. 9.\quad K.}. The procedure followed there, as simple in conception as it is ingenious in execution, consists in transforming the above series, or rather the general expressions of the same form in which an arbitrary integer $n$ has been put in place of the prime number $p$, into a product of sines whose arcs proceed in arithmetic progression. After this transformation, the sign can be determined at once, since the number of negative factors is found to be even. The difficulty of seeing clearly a priori, that is, before carrying out all the calculations, why the way taken by the great geometer leads to such a remarkable transformation made me wish to treat the question in a different and perhaps more transparent way. I believe I may lay the result of my efforts before the Academy, since experience has often shown that, in investigations of such difficulty, science may gain from considering the same problem from very different points of view.

A new solution of the problem mentioned above may be of some interest, all the more because the beautiful analysis given by \textsc{Gauss} is so far the only one that removes the peculiar ambiguity arising from the double sign. \textsc{Libri} has also worked on the summation of these series, but his method, ingenious as it is, does not seem suited to overcoming the difficulty just described, inasmuch as, like the division of the circle, it leads to a quadratic%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{261}{XV}{241}\DHead{241}{\footnotesize TO THE SUMMATION OF FINITE OR INFINITE SERIES.}\DSig{G. Lejeune Dirichlet’s Works.}{31}}%
\Folio{L0261}{Volume I\enspace / \enspace XV}{contents-a}{\PrintNumber{L0261}{241}}%
equation. To determine the sign, the author is obliged to have recourse to the series transformed into a product of sines, without indicating in any way how one can establish the equality of the two expressions\DMark{*)}\PrintNote{L0261-1}{241}{\DMark{*)}\, Journal für Mathematik, edited by \textsc{Crelle}, vol. IX, p. 187.}. But it is in precisely this step, as already remarked, that the real difficulty of the question lies. Once the step has been taken, every other consideration is superfluous, for the product obtained by the transformation is among those long known, which \textsc{Euler} already evaluated in a very simple way in his \textit{Introductio in analysin infinitorum}.

\DRule

\par\Needspace{6\baselineskip}%
\begin{center}
\S.~1.
\end{center}

The investigations contained in this memoir rest on the following two propositions. They are suggested by considering series that proceed in sines and cosines of multiples of a variable and represent an arbitrarily given function of that variable over a certain interval.

“If $c$ denotes a constant satisfying the double condition $0<c\mathrel{\overset{=}{<}}\frac{\pi}{2}$, and $f(\beta)$ remains continuous from $\beta=0$ to $\beta=c$ as a function of $\beta$, then the integral:
\[
\int_0^c f(\beta)\,\frac{\sin(2k+1)\beta}{\sin\beta}\,d\beta
\]
approaches the limit $\frac{\pi}{2}f(0)$ as the positive integer $k$ occurring in it becomes infinite.”

“If $b$ and $c$ are constants such that $0<b<c\mathrel{\overset{=}{<}}\frac{\pi}{2}$, and the function $f(\beta)$ remains continuous from $\beta=b$ to $\beta=c$, then the integral:
\[
\int_b^c f(\beta)\,\frac{\sin(2k+1)\beta}{\sin\beta}\,d\beta
\]
approaches the limit zero as $k$ increases without bound.”%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{262}{XV}{242}\DHead{242}{\footnotesize ON A NEW APPLICATION OF DEFINITE INTEGRALS}}%
\Folio{L0262}{Volume I\enspace / \enspace XV}{contents-a}{\PrintNumber{L0262}{242}}%
In earlier memoirs on the theory of the series mentioned above\DMark{*)}\PrintNote{L0262-1}{242}{\DMark{*)}\, Journal für Mathematik, edited by \textsc{Crelle}, vol. IV, p. 157, or Repertorium der Physik, edited by \textsc{Dove} and \textsc{Moser}\DMark{\textsuperscript{1})}.}\PrintNote{L0262-2}{242}{\DMark{\textsuperscript{1})}\, Pp. 117 and 133 of this edition of G. Lejeune Dirichlet’s Works.\quad K.}, I have shown how these two propositions can be established in a way that is both simple and rigorous if it is assumed at first that the function $f(\beta)$ does not pass from decreasing to increasing or the reverse within the limits of the integration to which it is subjected. To pass from this special case to the more general one in which the function has any number of maxima and minima between the limits of integration, it is only necessary to split the integrals into others whose limits are given by the values of $\beta$ for which a maximum or a minimum occurs.

To show this for the first proposition, let $e_1,\ e_2,\ \Ddots{3},\ e_h$, arranged in order of magnitude, be the values between 0 and $c$ taken by $\beta$ at a maximum or a minimum of $f(\beta)$. If we now split the integral:
\[
\int_0^c f(\beta)\,\frac{\sin(2k+1)\beta}{\sin\beta}\,d\beta
\]
into $h+1$ others, whose limits are 0 and $e_1$, $e_1$ and $e_2$, $\Ddots{3}$, $e_h$ and $c$, the above propositions, assumed to have been proved in the special case just mentioned, apply to these new integrals. We see that all these integrals except the first vanish for $k=\infty$, while the first in the same case takes the value $\frac{\pi}{2}f(0)$, which is therefore also the limit of the integral:
\[
\int_0^c f(\beta)\,\frac{\sin(2k+1)\beta}{\sin\beta}\,d\beta
\]
as $k$ increases without bound. The second proposition is proved in quite a similar way.

By means of the above propositions it is easy to determine the limit of the integral:
\[
\int_0^c f(\beta)\,\frac{\sin(2k+1)\beta}{\sin\beta}\,d\beta
\]
for $k=\infty$, if $c$ now denotes an arbitrary positive constant. If $l\pi$ denotes the greatest multiple of $\pi$ not exceeding $c$, split the%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{263}{XV}{243}\DHead{243}{\footnotesize TO THE SUMMATION OF FINITE OR INFINITE SERIES.}\DSig{}{31\textsuperscript{*}}}%
\Folio{L0263}{Volume I\enspace / \enspace XV}{contents-a}{\PrintNumber{L0263}{243}}%
preceding integral into the following two:
\[
\int\limits_{0}^{l\pi}f(\beta)\,\frac{\sin(2k+1)\beta}{\sin\beta}\,d\beta,\qquad
\int\limits_{l\pi}^{c}f(\beta)\,\frac{\sin(2k+1)\beta}{\sin\beta}\,d\beta.
\]

The first can be split into $2l$ integrals taken between the respective limits:
\[
0\text{ and }\frac{\pi}{2},\quad
\frac{\pi}{2}\text{ and }2\cdot\frac{\pi}{2},\quad
2\cdot\frac{\pi}{2}\text{ and }3\cdot\frac{\pi}{2},\quad
\Ddots{3},\quad
(2l-1)\frac{\pi}{2}\text{ and }2l\cdot\frac{\pi}{2}
\]
If in them one writes in place of $\beta$, in order:
\[
\beta,\quad \pi-\beta,\quad \pi+\beta,\quad 2\pi-\beta,\quad \Ddots{3},\quad (l-1)\pi-\beta,\quad (l-1)\pi+\beta,\quad l\pi-\beta
\]
and then applies to the 2\textsuperscript{nd}, 4\textsuperscript{th}, 6\textsuperscript{th}, \Ddots{3} the equation
\[
\int\limits_{g}^{h}\psi(\beta)d\beta=-\int\limits_{h}^{g}\psi(\beta)d\beta
\]
they all extend from $\beta=0$ to $\beta=\frac{\pi}{2}$. They can therefore be combined into a single integral which, since $k$ is an integer, evidently has the form:
\[
\int\limits_{0}^{\frac{\pi}{2}}[f(\beta)+f(\pi-\beta)+f(\pi+\beta)+\Dcdots{3}+f((l-1)\pi-\beta)+f((l-1)\pi+\beta)+f(l\pi-\beta)]\,\frac{\sin(2k+1)\beta}{\sin\beta}\,d\beta
\]
and in which, by the first proposition, for $k=\infty$ the value:
\[
\pi(\tfrac{1}{2}f(0)+f(\pi))+\Dcdots{3}+f((l-1)\pi)+\tfrac{1}{2}f(l\pi))
\]
is attained.

As for the other integral:
\[
\int\limits_{l\pi}^{c}f(\beta)\,\frac{\sin(2k+1)\beta}{\sin\beta}\,d\beta
\]
it is zero when $c=l\pi$. In all other cases, put it in the form:
\[
\int\limits_{0}^{c-l\pi}f(l\pi+\beta)\,\frac{\sin(2k+1)\beta}{\sin\beta}\,d\beta,
\]
by substituting $l\pi+\beta$ for $\beta$. If $c-l\pi$ is no greater than $\frac{\pi}{2}$, it follows from the first proposition that for $k=\infty$ the integral becomes $\frac{\pi}{2}f(l\pi)$. If, on the other hand, $c-l\pi$ lies between $\frac{\pi}{2}$ and $\pi$, split it into two others,%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{264}{XV}{244}\DHead{244}{\footnotesize ON A NEW APPLICATION OF DEFINITE INTEGRALS}}%
\Folio{L0264}{Volume I\enspace / \enspace XV}{contents-a}{\PrintNumber{L0264}{244}}%
whose limits are 0 and $\frac{\pi}{2}$, $\frac{\pi}{2}$ and $c-l\pi$. For $k=\infty$ the first takes the value $\frac{\pi}{2}f(l\pi)$, whereas the other, which on substituting $\pi-\beta$ for $\beta$ becomes:
\[
\int\limits_{(l+1)\pi-c}^{\frac{\pi}{2}}f((l+1)\pi-\beta)\,\frac{\sin(2k+1)\beta}{\sin\beta}\,d\beta
\]
vanishes for $k=\infty$ by the second proposition.

The foregoing shows that the integral:
\[
\int\limits_{0}^{c}f(\beta)\,\frac{\sin(2k+1)\beta}{\sin\beta}\,d\beta,
\]
as the positive integer $k$ that it contains increases without bound, always approaches the limit:
\[
\pi(\tfrac{1}{2}f(0)+f(\pi)+\Dcdots{3}+f(l\pi))=\frac{\pi}{2}f(0)+\pi\Dsum\limits_{s=1}^{s=l}f(s\pi)
\]
where $l$ denotes the greatest integer not exceeding $\frac{c}{\pi}$. If $c$ is a multiple of $\pi$, the last term $\pi f(l\pi)$ of the preceding sum is to be taken at half its value.

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 2.
\end{center}

Consider the two integrals:
\[
\int\limits_{-\infty}^{\infty}\cos(\alpha^2)d\alpha=a,\qquad
\int\limits_{-\infty}^{\infty}\sin(\alpha^2)d\alpha=b\DMark{*)}.
\]\PrintNote{L0264-1}{244}{\DMark{*)}\, It is sometimes asserted that integrals taken between the limits $-\infty$ and $\infty$ necessarily become indeterminate whenever the function under the sign does not vanish at those limits. The integrands considered here do not vanish at those limits, yet the integrals have quite definite values, as is immediately seen when they are put in the form:
\[
\int\limits_{0}^{\infty}\frac{\cos\beta}{\sqrt{\beta}}\,d\beta,\qquad
\int\limits_{0}^{\infty}\frac{\sin\beta}{\sqrt{\beta}}\,d\beta
\]
Each of the integrals:
\[
\int\limits_{-p}^{p}\cos(\alpha^2)\,d\alpha,\qquad
\int\limits_{-p}^{p}\sin(\alpha^2)\,d\alpha
\]
therefore approaches a definite limit when the positive quantity $p$ is allowed to increase without bound, whether this increase takes place continuously or, as in what follows, by jumps according to any arbitrary law.}%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{265}{XV}{245}\DHead{245}{\footnotesize TO THE SUMMATION OF FINITE OR INFINITE SERIES.}}%
\Folio{L0265}{Volume I\enspace / \enspace XV}{contents-a}{\PrintNumber{L0265}{245}}%
Although it has been known since \textsc{Euler} that the constants $a$ and $b$ both have the value $\sqrt{\frac{\pi}{2}}$, we need not assume this, since these values follow of themselves from our analysis.

Put:
\[
\alpha=\frac{\beta}{2}\sqrt{\frac{n}{2\pi}},
\]
where $\beta$ denotes a new variable and $n$ a positive integer. We then obtain:
\[
\int\limits_{-\infty}^{\infty}\cos\frac{n\beta^2}{8\pi}\,d\beta=2a\sqrt{\frac{2\pi}{n}},\qquad
\int\limits_{-\infty}^{\infty}\sin\frac{n\beta^2}{8\pi}\,d\beta=2b\sqrt{\frac{2\pi}{n}}.
\]
We first suppose that these two integrals are taken from $-(2k+1)\pi$ to $(2k+1)\pi$, where $k$ is a positive \textls{integer}, and afterwards put $k=\infty$. If each of the two integrals is split into $2k+1$ new ones whose limits:
\begin{multline*}
-(2k+1)\pi\text{ and }-(2k-1)\pi,\quad -(2k-1)\pi\text{ and }-(2k-3)\pi,\quad \Ddots{3}\\
\Ddots{3},\quad (2k-3)\pi\text{ and }(2k-1)\pi,\quad (2k-1)\pi\text{ and }(2k+1)\pi
\end{multline*}
are as shown, and if in these new integrals one writes in place of $\beta$, in order:
\[
-2k\pi+\gamma,\quad -2(k-1)\pi+\gamma,\quad \Ddots{3},\quad 2(k-1)\pi+\gamma,\quad 2k\pi+\gamma,
\]
they all acquire the limits $-\pi$ and $+\pi$, and we find:
\[
\int\limits_{-\pi}^{+\pi}d\gamma\Dsum\limits_{h=-k}^{h=k}\cos\frac{n}{8\pi}(\gamma+2h\pi)^2,\qquad
\int\limits_{-\pi}^{+\pi}d\gamma\Dsum\limits_{h=-k}^{h=k}\sin\frac{n}{8\pi}(\gamma+2h\pi)^2.
\]
The number $n$ may have one of the following four forms: $4\mu$, $4\mu+1$, $4\mu+2$, $4\mu+3$. If the first case holds, that is, if $n$ is divisible by 4, we can omit $\frac{n}{2}h^2\pi$ from the argument of the trigonometric function, since it is a multiple of $2\pi$, and we have:
\[
\Dsum\limits_{h=-k}^{h=k}\cos\frac{n}{8\pi}(\gamma+2h\pi)^2=\Dsum\limits_{h=-k}^{h=k}\cos\left(\frac{n\gamma^2}{8\pi}+\frac{hn\gamma}{2}\right),
\]
for which one can also write, on combining the terms corresponding to opposite values of $h$ and using a well-known summation formula:%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{266}{XV}{246}\DHead{246}{\footnotesize ON A NEW APPLICATION OF DEFINITE INTEGRALS}}%
\Folio{L0266}{Volume I\enspace / \enspace XV}{contents-a}{\PrintNumber{L0266}{246}}%
\begin{multline*}
\cos\frac{n\gamma^2}{8\pi}+\Dsum\limits_{h=1}^{h=k}\left[\cos\left(\frac{n\gamma^2}{8\pi}+\frac{hn\gamma}{2}\right)+\cos\left(\frac{n\gamma^2}{8\pi}-\frac{hn\gamma}{2}\right)\right]\\
=\left(1+2\Dsum\limits_{h=1}^{h=k}\cos\frac{hn\gamma}{2}\right)\cos\frac{n\gamma^2}{8\pi}=\cos\frac{n\gamma^2}{8\pi}\,\frac{\sin(2k+1)\dfrac{n\gamma}{4}}{\sin\dfrac{n\gamma}{4}}.
\end{multline*}
In the same way, for the sum contained in the second integral one finds:
\[
\sin\frac{n\gamma^2}{8\pi}\,\frac{\sin(2k+1)\dfrac{n\gamma}{4}}{\sin\dfrac{n\gamma}{4}}.
\]
Substituting these values and using $\frac{n\gamma}{4}=\beta$ to define a new variable $\beta$, we obtain the integrals in the form:
\[
\frac{4}{n}\int\limits_{-\frac{n\pi}{4}}^{\frac{n\pi}{4}}\cos\left(\frac{2\beta^2}{n\pi}\right)\frac{\sin(2k+1)\beta}{\sin\beta}\,d\beta,\qquad
\frac{4}{n}\int\limits_{-\frac{n\pi}{4}}^{\frac{n\pi}{4}}\sin\left(\frac{2\beta^2}{n\pi}\right)\frac{\sin(2k+1)\beta}{\sin\beta}\,d\beta.
\]
Since the functions under the integral sign have the same value for $\beta$ and $-\beta$, one can also integrate from $\beta=0$ to $\beta=\frac{n\pi}{4}$ and double the results. In this way we obtain:
\[
\frac{8}{n}\int\limits_{0}^{\frac{n\pi}{4}}\cos\left(\frac{2\beta^2}{n\pi}\right)\frac{\sin(2k+1)\beta}{\sin\beta}\,d\beta,\qquad
\frac{8}{n}\int\limits_{0}^{\frac{n\pi}{4}}\sin\left(\frac{2\beta^2}{n\pi}\right)\frac{\sin(2k+1)\beta}{\sin\beta}\,d\beta.
\]

By the foregoing, these expressions become, respectively, for $k=\infty$:
\[
2a\sqrt{\frac{2\pi}{n}},\quad 2b\sqrt{\frac{2\pi}{n}}.
\]
On the other hand, the values corresponding to the assumption $k=\infty$ also follow directly from the proposition stated at the end of the preceding section. In applying it one must bear in mind that the exceptional case mentioned there occurs here, since $\frac{n}{4}$ is an integer. Comparison thus leads to the results:
\begin{align*}
\tfrac{1}{2}+\cos1^2\frac{2\pi}{n}+\cos2^2\frac{2\pi}{n}+\Dcdots{3}+\cos\left(\frac{n}{4}-1\right)^2\frac{2\pi}{n}+\tfrac{1}{2}\cos\left(\frac{n}{4}\right)^2\frac{2\pi}{n}&=\frac{a}{2}\sqrt{\frac{n}{2\pi}},\\
\sin1^2\frac{2\pi}{n}+\sin2^2\frac{2\pi}{n}+\Dcdots{3}+\sin\left(\frac{n}{4}-1\right)^2\frac{2\pi}{n}+\tfrac{1}{2}\sin\left(\frac{n}{4}\right)^2\frac{2\pi}{n}&=\frac{b}{2}\sqrt{\frac{n}{2\pi}}.
\end{align*}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{267}{XV}{247}\DHead{247}{\footnotesize TO THE SUMMATION OF FINITE OR INFINITE SERIES.}}%
\Folio{L0267}{Volume I\enspace / \enspace XV}{contents-a}{\PrintNumber{L0267}{247}}%
\noindent To determine the constants $a$, $b$, give $n$ a particular value, for example 4. We then obtain:
\[
\tfrac{1}{2}+\tfrac{1}{2}\cos\frac{\pi}{2}=\frac{a}{2}\sqrt{\frac{2}{\pi}},\qquad
\tfrac{1}{2}\sin\frac{\pi}{2}=\frac{b}{2}\sqrt{\frac{2}{\pi}}
\]
and consequently:
\[
a=\sqrt{\frac{\pi}{2}},\qquad b=\sqrt{\frac{\pi}{2}}.
\]
If this value is substituted for $a$ in the first equation and its terms, except the first and the last, are transformed by the formula made evident by the assumption $n=4\mu$:
\[
\cos s^2\frac{2\pi}{n}=\tfrac{1}{2}\cos s^2\frac{2\pi}{n}+\tfrac{1}{2}\cos\left(\frac{n}{2}-s\right)^2\frac{2\pi}{n},
\]
the equation becomes:
\[
1+\cos1^2\frac{2\pi}{n}+\cos2^2\frac{2\pi}{n}+\Dcdots{3}+\cos\left(\frac{n}{2}-1\right)^2\frac{2\pi}{n}=\tfrac{1}{2}\sqrt{n},
\]
or, on writing $\tfrac{1}{2}+\tfrac{1}{2}\cos\left(\frac{n}{2}\right)^2\frac{2\pi}{n}$ for the first term 1 and transforming the others with the aid of the equation:
\[
\cos s^2\frac{2\pi}{n}=\tfrac{1}{2}\cos s^2\frac{2\pi}{n}+\tfrac{1}{2}\cos(n-s)^2\frac{2\pi}{n}
\]
it becomes:
\[
1+\cos1^2\frac{2\pi}{n}+\cos2^2\frac{2\pi}{n}+\Dcdots{3}+\cos(n-1)^2\frac{2\pi}{n}=\sqrt{n}.
\]
In exactly the same way it follows from the second of the equations obtained above that:
\[
\sin1^2\frac{2\pi}{n}+\sin2^2\frac{2\pi}{n}+\Dcdots{3}+\sin(n-1)^2\frac{2\pi}{n}=\sqrt{n}.
\]

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 3.
\end{center}

The cases in which $n$ is not divisible by 4 but has one of the forms $4\mu+1$, $4\mu+2$, $4\mu+3$ can be treated in a similar way. Since, however, the results do not appear at once in their simplest form, we turn to a somewhat modified procedure that gives more general results.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{268}{XV}{248}\DHead{248}{\footnotesize ON A NEW APPLICATION OF DEFINITE INTEGRALS}}%
\Folio{L0268}{Volume I\enspace / \enspace XV}{contents-a}{\PrintNumber{L0268}{248}}%
In the equation obtained above:
\[\int_{-\infty}^{\infty}\cos(\alpha^2)d\alpha=\sqrt{\frac{\pi}{2}}\]
if one puts $\alpha=\beta+g$, where $\beta$ denotes a new variable and $g$ a real constant, one obtains:
\[\int_{-\infty}^{\infty}\cos(\beta+g)^2d\beta=\sqrt{\frac{\pi}{2}},\]
or, on expanding:
\[\int_{-\infty}^{\infty}\cos(\beta^2+g^2)\cos2g\beta\,d\beta-\int_{-\infty}^{\infty}\sin(\beta^2+g^2)\sin2g\beta\,d\beta=\sqrt{\frac{\pi}{2}}.\]
The second integral is evidently zero, and the equation may be put in the following form:
\[\cos(g^2)\int_{-\infty}^{\infty}\cos(\beta^2)\cos2g\beta\,d\beta-\sin(g^2)\int_{-\infty}^{\infty}\sin(\beta^2)\cos2g\beta\,d\beta=\sqrt{\frac{\pi}{2}}.\]
From the equation:
\[\int_{-\infty}^{\infty}\sin(\alpha^2)d\alpha=\sqrt{\frac{\pi}{2}}\]
it follows in the same way that:
\[\sin(g^2)\int_{-\infty}^{\infty}\cos(\beta^2)\cos2g\beta\,d\beta+\cos(g^2)\int_{-\infty}^{\infty}\sin(\beta^2)\cos2g\beta\,d\beta=\sqrt{\frac{\pi}{2}},\]
and by combining this with the preceding result one immediately obtains the familiar equations:
\begin{align*}
\int_{-\infty}^{\infty}\cos(\beta^2)\cos2g\beta\,d\beta&=\sqrt{\frac{\pi}{2}}\,(\cos(g^2)+\sin(g^2)),\\
\int_{-\infty}^{\infty}\sin(\beta^2)\cos2g\beta\,d\beta&=\sqrt{\frac{\pi}{2}}\,(\cos(g^2)-\sin(g^2)).
\end{align*}
Put:
\[\beta=\frac{\alpha}{2}\sqrt{\frac{n}{2\pi}}\quad\text{and}\quad g=i\sqrt{\frac{2\pi}{n}},\]
where $\alpha$ denotes a new variable and $n$, $i$ positive constants to be treated%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{269}{XV}{249}\DHead{249}{\footnotesize TO THE SUMMATION OF FINITE OR INFINITE SERIES.}\DSig{G. Lejeune Dirichlet’s Works.}{32}}%
\Folio{L0269}{Volume I\enspace / \enspace XV}{contents-a}{\PrintNumber{L0269}{249}}%
as integers in what follows. Then:
\begin{align*}
\int_{-\infty}^{\infty}\cos\left(\frac{n\alpha^2}{8\pi}\right)\cos i\alpha\,d\alpha&=\frac{2\pi}{\sqrt{n}}\left(\cos\frac{2i^2\pi}{n}+\sin\frac{2i^2\pi}{n}\right),\\
\int_{-\infty}^{\infty}\sin\left(\frac{n\alpha^2}{8\pi}\right)\cos i\alpha\,d\alpha&=\frac{2\pi}{\sqrt{n}}\left(\cos\frac{2i^2\pi}{n}-\sin\frac{2i^2\pi}{n}\right).
\end{align*}

Now let:
\begin{equation*}
\tag*{(1)}F(\alpha)=b_0+b_1\cos\alpha+b_2\cos2\alpha+\Dcdots{3}=\Dsum b_i\cos i\alpha
\end{equation*}
be any finite or infinite series whose coefficients are independent of $\alpha$. In the latter case we assume only that the series converges and that the function of $\alpha$ it represents is continuous.

If one multiplies the preceding equations by $b_i$ and sums from $i=0$ to the same limit as in (1), one obtains:
\begin{equation*}
\tag*{(2)}\left\{\begin{aligned}
&\int_{-\infty}^{\infty}\cos\frac{n\alpha^2}{8\pi}F(\alpha)d\alpha=\frac{2\pi}{\sqrt{n}}\Dsum b_i\left(\cos\frac{2i^2\pi}{n}+\sin\frac{2i^2\pi}{n}\right)=\frac{2\pi}{\sqrt{n}}(G+H),\\
&\int_{-\infty}^{\infty}\sin\frac{n\alpha^2}{8\pi}F(\alpha)d\alpha=\frac{2\pi}{\sqrt{n}}\Dsum b_i\left(\cos\frac{2i^2\pi}{n}-\sin\frac{2i^2\pi}{n}\right)=\frac{2\pi}{\sqrt{n}}(G-H),
\end{aligned}\right.
\end{equation*}
where, for brevity, we put:
\[\Dsum b_i\cos\frac{2i^2\pi}{n}=G\quad\text{and}\quad\Dsum b_i\sin\frac{2i^2\pi}{n}=H\]
To find these two integrals we first suppose them taken from $-(4k+1)\pi$ to $(4k+1)\pi$, where $k$ denotes a positive integer, and afterwards let $k$ become infinite. Split each of these integrals into $4k+1$ others, whose limits are given by the two expressions $(2h-1)\pi$ and $(2h+1)\pi$ when $h$ is given all integer values from $-2k$ to $2k$ inclusive, and introduce into these integrals a new variable, defined for each of them by the equation $\alpha=\gamma+2h\pi$ and denoted by $\gamma$. They now all have the limits $-\pi$ and $+\pi$, and, observing that by (1) we evidently have $F(\gamma+2h\pi)=F(\gamma)$, one obtains:
\[\int_{-\pi}^{+\pi}d\gamma\,F(\gamma)\Dsum\cos\frac{n}{8\pi}(\gamma+2h\pi)^2,\qquad\int_{-\pi}^{+\pi}d\gamma\,F(\gamma)\Dsum\sin\frac{n}{8\pi}(\gamma+2h\pi)^2,\]
where the summations extend from $h=-2k$ to $h=2k$. On combining the terms corresponding to opposite values of $h$,%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{270}{XV}{250}\DHead{250}{\footnotesize ON A NEW APPLICATION OF DEFINITE INTEGRALS}}%
\Folio{L0270}{Volume I\enspace / \enspace XV}{contents-a}{\PrintNumber{L0270}{250}}%
one obtains for the sum in the first integral:
\begin{multline*}
\cos\frac{n\gamma^2}{8\pi}+\Dsum\limits_{h=1}^{h=2k}\left(\cos\frac{n}{8\pi}(\gamma+2h\pi)^2+\cos\frac{n}{8\pi}(\gamma-2h\pi)^2\right)\\
=\cos\frac{n\gamma^2}{8\pi}+2\Dsum\limits_{h=1}^{h=2k}\cos\frac{n}{8\pi}(\gamma^2+4h^2\pi^2)\cos\frac{hn\gamma}{2}.
\end{multline*}
The factor:
\[\cos\frac{n}{8\pi}(\gamma^2+4h^2\pi^2)\quad\text{or}\quad\cos\left(nh^2\frac{\pi}{2}+\frac{n\gamma^2}{8\pi}\right)\]
under the summation sign has only two distinct values and is evidently:
\[\cos\frac{n\gamma^2}{8\pi}\quad\text{or}\quad\cos\left(\frac{n\pi}{2}+\frac{n\gamma^2}{8\pi}\right),\]
according as $h$ is even or odd. Thus, on separating the terms corresponding to an even value of $h$ from those corresponding to an odd value of $h$, one finds:
\begin{gather*}
\cos\frac{n\gamma^2}{8\pi}(1+2\cos n\gamma+2\cos2n\gamma+\Dcdots{3}+2\cos kn\gamma)\\
+\cos\left(\frac{n\pi}{2}+\frac{n\gamma^2}{8\pi}\right)\left(2\cos\frac{n\gamma}{2}+2\cos\frac{3n\gamma}{2}+\Dcdots{3}+2\cos(2k-1)\frac{n\gamma}{2}\right),
\end{gather*}
or, on substituting for the two series their known values:
\[\frac{\sin(2k+1)\dfrac{n\gamma}{2}}{\sin\dfrac{n\gamma}{2}},\qquad\frac{\sin(4k+1)\dfrac{n\gamma}{4}}{\sin\dfrac{n\gamma}{4}}-\frac{\sin(2k+1)\dfrac{n\gamma}{2}}{\sin\dfrac{n\gamma}{2}}\]
one obtains:
\[\frac{\sin(4k+1)\dfrac{n\gamma}{4}}{\sin\dfrac{n\gamma}{4}}\cos\left(\frac{n\pi}{2}+\frac{n\gamma^2}{8\pi}\right)+\frac{\sin(2k+1)\dfrac{n\gamma}{2}}{\sin\dfrac{n\gamma}{2}}\left(\cos\frac{n\gamma^2}{8\pi}-\cos\left(\frac{n\pi}{2}+\frac{n\gamma^2}{8\pi}\right)\right).\]
In exactly the same way one obtains for the sum in the second integral the value:
\[\frac{\sin(4k+1)\dfrac{n\gamma}{4}}{\sin\dfrac{n\gamma}{4}}\sin\left(\frac{n\pi}{2}+\frac{n\gamma^2}{8\pi}\right)+\frac{\sin(2k+1)\dfrac{n\gamma}{2}}{\sin\dfrac{n\gamma}{2}}\left(\sin\frac{n\gamma^2}{8\pi}-\sin\left(\frac{n\pi}{2}+\frac{n\gamma^2}{8\pi}\right)\right).\]
The preceding expressions are unchanged when $\gamma$ is replaced by $-\gamma$. The same holds by (1) for $F(\gamma)$. We may therefore take the integrals from $\gamma=0$%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{271}{XV}{251}\DHead{251}{\footnotesize TO THE SUMMATION OF FINITE OR INFINITE SERIES.}\DSig{}{32\textsuperscript{*}}}%
\Folio{L0271}{Volume I\enspace / \enspace XV}{contents-a}{\PrintNumber{L0271}{251}}%
to $\gamma=\pi$ and put the factor 2 before them. In this way we obtain:
\begin{gather*}
\begin{aligned}&2\int_0^{\pi}\frac{\sin(4k+1)\dfrac{n\gamma}{4}}{\sin\dfrac{n\gamma}{4}}\cos\left(\frac{n\pi}{2}+\frac{n\gamma^2}{8\pi}\right)F(\gamma)d\gamma\\
&\qquad{}+2\int_0^{\pi}\frac{\sin(2k+1)\dfrac{n\gamma}{2}}{\sin\dfrac{n\gamma}{2}}\left(\cos\frac{n\gamma^2}{8\pi}-\cos\left(\frac{n\pi}{2}+\frac{n\gamma^2}{8\pi}\right)\right)F(\gamma)d\gamma,\end{aligned}\\[1ex]
\begin{aligned}&2\int_0^{\pi}\frac{\sin(4k+1)\dfrac{n\gamma}{4}}{\sin\dfrac{n\gamma}{4}}\sin\left(\frac{n\pi}{2}+\frac{n\gamma^2}{8\pi}\right)F(\gamma)d\gamma\\
&\qquad{}+2\int_0^{\pi}\frac{\sin(2k+1)\dfrac{n\gamma}{2}}{\sin\dfrac{n\gamma}{2}}\left(\sin\frac{n\gamma^2}{8\pi}-\sin\left(\frac{n\pi}{2}+\frac{n\gamma^2}{8\pi}\right)\right)F(\gamma)d\gamma.\end{aligned}
\end{gather*}
On putting in the first and third integrals $\beta=\frac{n\gamma}{4}$ and in the second and fourth $\beta=\frac{n\gamma}{2}$, these two expressions become:
\begin{gather*}
\begin{aligned}&\frac{8}{n}\int_0^{\frac{n\pi}{4}}\frac{\sin(4k+1)\beta}{\sin\beta}\cos\left(\frac{n\pi}{2}+\frac{2\beta^2}{n\pi}\right)F\left(\frac{4\beta}{n}\right)d\beta\\
&\qquad{}+\frac{4}{n}\int_0^{\frac{n\pi}{2}}\frac{\sin(2k+1)\beta}{\sin\beta}\left(\cos\frac{\beta^2}{2n\pi}-\cos\left(\frac{n\pi}{2}+\frac{\beta^2}{2n\pi}\right)\right)F\left(\frac{2\beta}{n}\right)d\beta,\end{aligned}\\[1ex]
\begin{aligned}&\frac{8}{n}\int_0^{\frac{n\pi}{4}}\frac{\sin(4k+1)\beta}{\sin\beta}\sin\left(\frac{n\pi}{2}+\frac{2\beta^2}{n\pi}\right)F\left(\frac{4\beta}{n}\right)d\beta\\
&\qquad{}+\frac{4}{n}\int_0^{\frac{n\pi}{2}}\frac{\sin(2k+1)\beta}{\sin\beta}\left(\sin\frac{\beta^2}{2n\pi}-\sin\left(\frac{n\pi}{2}+\frac{\beta^2}{2n\pi}\right)\right)F\left(\frac{2\beta}{n}\right)d\beta.\end{aligned}
\end{gather*}
The proposition proved in the first section at once gives the limits to which these expressions tend as the integer $k$ contained in them increases. Thus, denoting the series in (2) for brevity, as before, by $G$ and $H$, and multiplying both sides by $\frac{\sqrt{n}}{2\pi}$, we have:
\begin{align*}
G+H&=\frac{1}{\sqrt{n}}\left(1+\cos\frac{n\pi}{2}\right)F(0)+\frac{4}{\sqrt{n}}\Dsum\cos\left(\frac{n\pi}{2}+\frac{2s^2\pi}{n}\right)F\left(\frac{4s\pi}{n}\right)\\
&\qquad+\frac{2}{\sqrt{n}}\Dsum\left(\cos\frac{s^2\pi}{2n}-\cos\left(\frac{n\pi}{2}+\frac{s^2\pi}{2n}\right)\right)F\left(\frac{2s\pi}{n}\right),\\
G-H&=\frac{1}{\sqrt{n}}\sin\frac{n\pi}{2}F(0)+\frac{4}{\sqrt{n}}\Dsum\sin\left(\frac{n\pi}{2}+\frac{2s^2\pi}{n}\right)F\left(\frac{4s\pi}{n}\right)\\
&\qquad+\frac{2}{\sqrt{n}}\Dsum\left(\sin\frac{s^2\pi}{2n}-\sin\left(\frac{n\pi}{2}+\frac{s^2\pi}{2n}\right)\right)F\left(\frac{2s\pi}{n}\right).
\end{align*}

Of the two summations in each of these equations, the first extends from $s=1$ to the greatest integer not exceeding $\frac{n}{4}$, and the second from $s=1$ to the greatest integer not exceeding $\frac{n}{2}$. It should also%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{272}{XV}{252}\DHead{252}{\footnotesize ON A NEW APPLICATION OF DEFINITE INTEGRALS}}%
\Folio{L0272}{Volume I\enspace / \enspace XV}{contents-a}{\PrintNumber{L0272}{252}}%
be noted that the last term of the second sum is to be taken at half its value when $\frac{n}{2}$ is an integer, and that the same holds for the last term of the first if $\frac{n}{4}$ is likewise an integer.

The equations just found, which reduce the determination of the finite or infinite series $G$ and $H$ to that of other finite series, contain as special cases the summations mentioned in the introduction. If we reduce the series (1) to $n$ terms and set all its coefficients equal to unity, we have:
\[F(\alpha)=1+\cos\alpha+\cos2\alpha+\Dcdots{3}+\cos(n-1)\alpha=\tfrac{1}{2}+\tfrac{1}{2}\frac{\sin(2n-1)\dfrac{\alpha}{2}}{\sin\dfrac{\alpha}{2}},\]
and evidently $F\left(\frac{2t\pi}{n}\right)=0$ whenever $n$ \textls{does not divide} the integer $t$. Thus all the terms of the above sums vanish on account of the factors $F\left(\frac{4s\pi}{n}\right)$, $F\left(\frac{2s\pi}{n}\right)$, and since $F(0)=n$, we simply obtain:
\[G+H=\left(1+\cos\frac{n\pi}{2}\right)\sqrt{n},\qquad G-H=\sin\frac{n\pi}{2}\sqrt{n}\]
and consequently:
\[G=\tfrac{1}{2}\left(1+\cos\frac{n\pi}{2}+\sin\frac{n\pi}{2}\right)\sqrt{n},\qquad H=\tfrac{1}{2}\left(1+\cos\frac{n\pi}{2}-\sin\frac{n\pi}{2}\right)\sqrt{n}.\]
If in turn we give the integer $n$ the 4 forms $4\mu$, $4\mu+1$, $4\mu+2$, $4\mu+3$ and restore the series denoted by $G$ and $H$, we obtain:
\begin{alignat*}{3}
\Dsum\cos\frac{2i^2\pi}{n}&=\sqrt{n},&\quad\Dsum\sin\frac{2i^2\pi}{n}&=\sqrt{n},&\quad n&=4\mu,\\
\Dsum\cos\frac{2i^2\pi}{n}&=\sqrt{n},&\quad\Dsum\sin\frac{2i^2\pi}{n}&=0,&\quad n&=4\mu+1,\\
\Dsum\cos\frac{2i^2\pi}{n}&=0,&\quad\Dsum\sin\frac{2i^2\pi}{n}&=0,&\quad n&=4\mu+2,\\
\Dsum\cos\frac{2i^2\pi}{n}&=0,&\quad\Dsum\sin\frac{2i^2\pi}{n}&=\sqrt{n},&\quad n&=4\mu+3,
\end{alignat*}
where the summations extend from $i=0$ to $i=n-1$.%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{273}{XV}{253}\DHead{253}{\footnotesize TO THE SUMMATION OF FINITE OR INFINITE SERIES.}}%
\Folio{L0273}{Volume I\enspace / \enspace XV}{contents-a}{\PrintNumber{L0273}{253}}%
\par\Needspace{6\baselineskip}%
\begin{center}\S. 4.\end{center}

In conclusion, following \textsc{Gauss}, we shall show how the fundamental theorem of the theory of quadratic residues may be derived in a very simple way from the expressions for the sums just obtained.

If $p$ denotes an odd prime number, the remainder on dividing any square that is not divisible by $p$ by $p$ is evidently one of those given by the series $1^2$, $2^2$, $3^2$, $\Ddots{3}$, $\left(\frac{p-1}{2}\right)^2$. It is easily proved that these remainders, to be denoted in some order by:
\begin{equation*}
a_1,\ \ a_2,\ \ a_3,\ \ \Ddots{3},\ \ a_{\frac{p-1}{2}}
\tag*{(I.)}
\end{equation*}
are all distinct. Further, let:
\begin{equation*}
b_1,\ \ b_2,\ \ b_3,\ \ \Ddots{3},\ \ b_{\frac{p-1}{2}}
\tag*{(II.)}
\end{equation*}
be those numbers of the series $1$, $2$, $3$, $\Ddots{3}$, $p-1$ which do not occur in (I.). This being understood, a number not divisible by $p$, say $q$, is, as is well known, called a quadratic residue or non-residue modulo $p$ according as the remainder left by $q$ on division by $p$ belongs to (I.) or to (II.). It is easy to prove that, according as the first or the second case holds, the remainders of $1^2q$, $2^2q$, $3^2q$, $\Ddots{3}$, $\left(\frac{p-1}{2}\right)^2q$ coincide, apart from order, with (I.) or (II.)\DMark{*)}\PrintNote{L0273-1}{253}{\DMark{*)}\, Disquisitiones arithmeticae. Sect. IV.}.

Consider the sum:
\[
M=\Dsum\limits_{s=0}^{s=p-1}e^{s^2\frac{2q\pi}{p}\sqrt{-1}},
\]
where $e$ denotes, as usual, the base of natural logarithms. Separating the term corresponding to $s=0$ from the rest and combining the others in pairs, taking account of the evident equation:
\[
e^{s^2\frac{2q\pi}{p}\sqrt{-1}}=e^{(p-s)^2\frac{2q\pi}{p}\sqrt{-1}},
\]
we obtain:
\[
M=1+2\Dsum\limits_{s=1}^{s=\frac{p-1}{2}}e^{s^2\frac{2q\pi}{p}\sqrt{-1}},
\]
or if, in place of the numbers $1^2q$, $2^2q$, $\Ddots{3}$, $\left(\frac{p-1}{2}\right)^2q$, one puts the remainders%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{274}{XV}{254}\DHead{254}{\footnotesize ON A NEW APPLICATION OF DEFINITE INTEGRALS}}%
\Folio{L0274}{Volume I\enspace / \enspace XV}{contents-a}{\PrintNumber{L0274}{254}}%
that they leave on division by $p$, which has no effect except to omit multiples of $2\pi\sqrt{-1}$ from the exponent, one obtains:
\[
M=1+2\Dsum\limits_{s=1}^{s=\frac{p-1}{2}}e^{a_s\frac{2\pi}{p}\sqrt{-1}},\quad\text{or}\quad M=1+2\Dsum\limits_{s=1}^{s=\frac{p-1}{2}}e^{b_s\frac{2\pi}{p}\sqrt{-1}},
\]
according as $q$ is a quadratic residue or a non-residue modulo $p$. Since evidently:
\[
\Dsum\limits_{s=1}^{s=\frac{p-1}{2}}e^{a_s\frac{2\pi}{p}\sqrt{-1}}+\Dsum\limits_{s=1}^{s=\frac{p-1}{2}}e^{b_s\frac{2\pi}{p}\sqrt{-1}}=\Dsum\limits_{s=1}^{s=p-1}e^{s\frac{2\pi}{p}\sqrt{-1}}=-1
\]
the equation that holds in the latter case can also be written:
\[
M=-1-2\Dsum\limits_{s=1}^{s=\frac{p-1}{2}}e^{a_s\frac{2\pi}{p}\sqrt{-1}}.
\]
The two cases are therefore combined in the equation:
\[
\Dsum\limits_{s=0}^{s=p-1}e^{s^2\frac{2q\pi}{p}\sqrt{-1}}=\delta(1+2\Dsum\limits_{s=1}^{s=\frac{p-1}{2}}e^{a_s\frac{2\pi}{p}\sqrt{-1}})
\]
if $\delta$ denotes unity taken positively or negatively according as $q$ is a quadratic residue or a non-residue modulo $p$. The equation holds for every number that is not divisible by $p$, say $q$. To obtain the expression in parentheses, which is independent of $q$, put $q=1$. Then $\delta=1$ and consequently:
\[
\Dsum\limits_{s=0}^{s=p-1}e^{s^2\frac{2\pi}{p}\sqrt{-1}}=1+2\Dsum\limits_{s=1}^{s=\frac{p-1}{2}}e^{a_s\frac{2\pi}{p}\sqrt{-1}}.
\]
The value of the left-hand side follows at once from the expressions in the preceding section. Since $p$ is odd, it is $\sqrt{p}$ or $\sqrt{p}\sqrt{-1}$ according as $p$ has the form $4\mu+1$ or the form $4\mu+3$. Both values are contained in the expression $\sqrt{p}(\sqrt{-1})^{\left(\frac{p-1}{2}\right)^2}$, so:
\[
1+2\Dsum\limits_{s=1}^{s=\frac{p-1}{2}}e^{a_s\frac{2\pi}{p}\sqrt{-1}}=\sqrt{p}(\sqrt{-1})^{\left(\frac{p-1}{2}\right)^2}.
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{275}{XV}{255}\DHead{255}{\footnotesize TO THE SUMMATION OF FINITE OR INFINITE SERIES.}}%
\Folio{L0275}{Volume I\enspace / \enspace XV}{contents-a}{\PrintNumber{L0275}{255}}%
\noindent The equation above thus becomes:
\[
\Dsum\limits_{s=0}^{s=p-1}e^{s^2\frac{2q\pi}{p}\sqrt{-1}}=\delta\sqrt{p}(\sqrt{-1})^{\left(\frac{p-1}{2}\right)^2}.
\]
If we now assume that $q$ is likewise an odd prime number, we obtain by a simple interchange:
\[
\Dsum\limits_{t=0}^{t=q-1}e^{t^2\frac{2p\pi}{q}\sqrt{-1}}=\varepsilon\sqrt{q}(\sqrt{-1})^{\left(\frac{q-1}{2}\right)^2},
\]
where $\varepsilon=+1$ or $-1$ according as $p$ is a quadratic residue or a non-residue modulo $q$. On multiplying the two equations together we obtain:
\[
\Dsum\limits_{t=0}^{t=q-1}\;\;\Dsum\limits_{t=0}^{s=p-1}e^{(q^2s^2+p^2t^2)\frac{2\pi}{pq}\sqrt{-1}}=\delta\varepsilon\sqrt{pq}(\sqrt{-1})^{\left(\frac{p-1}{2}\right)^2+\left(\frac{q-1}{2}\right)^2},
\]
or, what comes to the same thing, adding $4st\pi\sqrt{-1}$ to the exponent of $e$:
\[
\Dsum\limits_{t=0}^{t=q-1}\;\;\Dsum\limits_{s=0}^{s=p-1}e^{(qs+pt)^2\frac{2\pi}{pq}\sqrt{-1}}=\delta\varepsilon\sqrt{pq}(\sqrt{-1})^{\left(\frac{p-1}{2}\right)^2+\left(\frac{q-1}{2}\right)^2}.
\]
Within the limits of summation the expression $qs+pt$ evidently never leaves the same remainder twice on division by $pq$. Indeed, if the remainders corresponding to $qs+pt$ and $qs'+pt'$ were equal, $q(s-s')+p(t-t')$ would be divisible by $pq$. Consequently, since $p$ and $q$ denote distinct prime numbers, $s-s'$ would be divisible by $p$, and $t-t'$ by $q$. Given the limits imposed on $s$, $s'$ and $t$, $t'$, this is possible only if both $s=s'$ and $t=t'$. The remainders of $qs+pt$ with respect to the divisor $pq$ are therefore $0$, $1$, $2$, $3$, $\Ddots{3}$, $pq-1$, and these remainders can be substituted for the values that $qs+pt$ assumes successively in the double summation, since all that is dropped from the exponent in doing so is multiples of $2\pi\sqrt{-1}$. We thus obtain:
\[
\Dsum\limits_{s=0}^{s=pq-1}e^{s^2\frac{2\pi}{pq}\sqrt{-1}}=\delta\varepsilon\sqrt{pq}(\sqrt{-1})^{\left(\frac{p-1}{2}\right)^2+\left(\frac{q-1}{2}\right)^2},
\]
or, on putting for the left-hand side its value $\sqrt{pq}(\sqrt{-1})^{\left(\frac{pq-1}{2}\right)^2}$ as given by the preceding section and removing the common factor $\sqrt{pq}$:
\[
\delta\varepsilon=(\sqrt{-1})^{\left(\frac{pq-1}{2}\right)^2-\left(\frac{p-1}{2}\right)^2-\left(\frac{q-1}{2}\right)^2}.
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{276}{XV}{256}\DHead{256}{\footnotesize ON A NEW APPLICATION OF DEFINITE INTEGRALS.}}%
\Folio{L0276}{Volume I\enspace / \enspace XV}{contents-a}{\PrintNumber{L0276}{256}}%
\noindent The exponent of $\sqrt{-1}$ can be put in the form:
\[
\tfrac{1}{2}(p-1)(q-1)+(p-1)(q-1)\left(\frac{(p+1)}{2}\,\frac{(q+1)}{2}-1\right)
\]
in which the second part can be omitted because it is divisible by $4$. Thus we have:
\[
\delta\varepsilon=(-1)^{\frac{p-1}{2}\frac{q-1}{2}}.
\]
This equation expresses the law of reciprocity mentioned above, since it follows from it that, when $p$ and $q$ both have the form $4\mu+3$, then $\delta=-\varepsilon$, whereas in all other cases $\delta=\varepsilon$.

\DRule%
\par\endgroup%
\Needspace{.49\textheight}\bigskip%
\DMarkPage{L0277}{XVI. Summation by definite integrals}%
\begingroup%
\PrintInfo{\DPage{277}{XVI}{257}\DHead{}{}\DSig{G. Lejeune Dirichlet’s Works.}{33}}%
\PrintInfo{\DPage{278}{XVI}{258}\DHead{}{}}%
\Folio{L0277}{Volume I\enspace / \enspace XVI}{contents-a}{\PrintNumber{L0277}{257}--\PrintNumber{L0278}{258}}%
\begin{center}
{\Large ON THE USE OF DEFINITE INTEGRALS\\
IN THE SUMMATION OF\\
FINITE OR INFINITE SERIES.\par}

\smallskip

{\footnotesize BY}

\smallskip

MR. G. LEJEUNE DIRICHLET.
\end{center}

\smallskip{}

\DBand{\textls{Crelle}, Journal für die reine und angewandte Mathematik, vol. 17 pp. 57---67.}

\smallskip{}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{279}{XVI}{259}\DHead{}{}\DSig{}{33\textsuperscript{*}}}%
\Folio{L0279}{Volume I\enspace / \enspace XVI}{contents-a}{\PrintNumber{L0279}{259}}%
\begin{center}
{\large ON THE USE OF DEFINITE INTEGRALS\\
IN THE SUMMATION OF FINITE OR INFINITE SERIES.\par}

{[}Read before the Academy of Sciences in Berlin on June 25, 1835.{]}

\textls{(Extract.)}
\end{center}
\DRule

Among the numerous and unexpected consequences that Mr. \textsc{Gauss} drew from his beautiful theory of binomial equations, there is one with a very remarkable peculiarity. Let $p$ denote a prime number of the form $4m+1$, and $q$ a prime number of the form $4m+3$. It follows from this theory that the two expressions:
\[
s=\Dsum\limits_{i=0}^{i=p-1}\cos\frac{2i^2\pi}{p},\qquad t=\Dsum\limits_{i=0}^{i=q-1}\sin\frac{2i^2\pi}{q}
\]
are given by the two quadratic equations: $s^2=p$, $t^2=q$. From these one concludes that $s=\pm\sqrt{p}$, $t=\pm\sqrt{q}$, and it remains only to fix the sign, which must be unique in each case because the preceding sums are completely determined. By giving particular values to the numbers $p$ and $q$ one always finds that the upper sign must apply, but it is very difficult to prove that this result suggested by induction holds in general. In his “\textit{Disquisitiones arithmeticae}” Mr. \textsc{Gauss} did not set out to remove this singular difficulty, but he returned to it in a separate memoir\DMark{*)}\PrintNote{L0279-1}{259}{\DMark{*)}\, Summatio quarumdam serierum singularium. Comment. recent. societ. Gotting. vol. I.\DMark{\textsuperscript{1})}}\PrintNote{L0279-2}{259}{\DMark{\textsuperscript{1})}\, Gauss Werke, vol. II, p. 9. \quad K.} which geometers regard as one of the finest productions of that profound analyst. The method he uses there consists in transforming the preceding sums, or rather the more general expressions derived from them by replacing the primes $p$ and $q$ with an arbitrary integer $n$, into products of sines of arcs in arithmetic progression. The products are very easy to evaluate and no longer present any ambiguity of sign. The difficulty of seeing clearly why the subtle considerations by%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{280}{XVI}{260}\DHead{260}{\footnotesize ON THE USE OF DEFINITE INTEGRALS}}%
\Folio{L0280}{Volume I\enspace / \enspace XVI}{contents-a}{\PrintNumber{L0280}{260}}%
which the illustrious author effects this ingenious transformation succeed led me to investigate whether the same question could be solved without recourse to it. I arrived at the following theorem, which comprises the preceding summations:

“Given the sum of the finite or infinite series:
\[
F(\alpha)=c_0+c_1\cos\alpha+c_2\cos2\alpha+\Dcdots{3}
\]
one can always express, by means of the function $F(\alpha)$, the new series:
\begin{gather*}
c_0+c_1\cos1^2\cdot\frac{2\pi}{n}+c_2\cos2^2\cdot\frac{2\pi}{n}+\Dcdots{3},\\
c_1\sin1^2\cdot\frac{2\pi}{n}+c_2\sin2^2\cdot\frac{2\pi}{n}+\Dcdots{3},
\end{gather*}
which have the same coefficients as the preceding series.”

I venture to hope that this new way of arriving at Mr. \textsc{Gauss}’s remarkable results may be of some interest. The history of the theory of numbers shows by numerous examples that it is especially in this part of science that there is an advantage in considering the same question from very different points of view. Mr. \textsc{Gauss}’s method has hitherto been the only means of overcoming the difficulty described, which consists in the ambiguity of the sign. Mr. \textsc{Libri}’s method, ingenious though it is, does not seem suited to resolving this difficulty, since it makes the sums sought depend on a quadratic equation. To eliminate the ambiguity that this gives rise to\DMark{*)}\PrintNote{L0280-1}{260}{\DMark{*)}\, See vol. IX of \textsc{Crelle}’s Journal, p. 187.}, the learned author resorts to the expression transformed into a product, without indicating any way of arriving at that transformed expression. But this passage from the sum to the product is the whole question in itself, for once it is effected all further analysis is unnecessary, the expression as a product being among those that \textsc{Euler} long ago determined by the simplest considerations.

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 1.
\end{center}

The analysis we shall use rests on these two theorems:

“If the constant $c$ satisfies the double condition $0<c\mathrel{\overset{=}{<}}\frac{1}{2}\pi$ and the function $f(\beta)$ is continuous from $\beta=0$ to $\beta=c$, the integral%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{281}{XVI}{261}\DHead{261}{\footnotesize IN THE SUMMATION OF FINITE OR INFINITE SERIES.}}%
\Folio{L0281}{Volume I\enspace / \enspace XVI}{contents-a}{\PrintNumber{L0281}{261}}%
$\displaystyle\int_0^c\frac{\sin(2k+1)\beta}{\sin\beta}f(\beta)d\beta$ will converge to the limit $\frac{1}{2}\pi f(0)$ as the positive integer $k$ increases without bound.”

“If the constants $b$ and $c$ are such that $0<b<c\mathrel{\overset{=}{<}}\frac{1}{2}\pi$ and the function $f(\beta)$ is assumed continuous from $\beta=b$ to $\beta=c$, the integral $\displaystyle\int_b^c\frac{\sin(2k+1)\beta}{\sin\beta}f(\beta)d\beta$ will in the same circumstances converge to the limit zero.”

These theorems are easily proved, as I have shown in a previous memoir\DMark{*)}\PrintNote{L0281-1}{261}{\DMark{*)}\, See \textsc{Crelle}’s Journal, vol. IV, p. 157, or “Repertorium der Physik, edited by \textsc{Dove} and \textsc{Moser}”, where the same proof is simplified in some respects.\DMark{\textsuperscript{1})}}\PrintNote{L0281-2}{261}{\DMark{\textsuperscript{1})}\, Pp. 117 and 133 of this edition of G. Lejeune Dirichlet’s Works. \quad K.}, by initially supposing the function $f(\beta)$ either always increasing or always decreasing between the limits of integration. To pass to the general case in which this function has several maxima and minima between those limits, it is enough to split the integrals into others between whose limits the function $f(\beta)$ is no longer alternately increasing and decreasing.

By means of these theorems one readily determines the limit to which the integral:
\[
\int_0^a\frac{\sin(2k+1)\beta}{\sin\beta}f(\beta)d\beta,
\]
converges, where $a$ denotes an arbitrary positive constant and the function $f(\beta)$ is continuous from $\beta=0$ to $\beta=a$. Let $l\pi$ be the greatest multiple of $\pi$ not exceeding $a$. The preceding integral will be the sum of these two:
\[
\int_0^{l\pi}\frac{\sin(2k+1)\beta}{\sin\beta}f(\beta)d\beta,\quad\int_{l\pi}^a\frac{\sin(2k+1)\beta}{\sin\beta}f(\beta)d\beta.
\]

After splitting the first into $2l$ others, taken between the respective limits:
\[
0\text{ and }\tfrac{1}{2}\pi,\quad\tfrac{1}{2}\pi\text{ and }2\pdot\tfrac{1}{2}\pi,\quad2\pdot\tfrac{1}{2}\pi\text{ and }3\pdot\tfrac{1}{2}\pi,\quad\Ddots{3},\quad(2l-1)\pdot\tfrac{1}{2}\pi\text{ and }2l\pdot\tfrac{1}{2}\pi,
\]
if in these new integrals one writes in place of $\beta$:
\[
\beta,\quad\pi-\beta,\quad\pi+\beta,\quad2\pi-\beta,\quad\Ddots{3},\quad l\pi-\beta,
\]
and then transforms the integrals in even positions,%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{282}{XVI}{262}\DHead{262}{\footnotesize ON THE USE OF DEFINITE INTEGRALS}}%
\Folio{L0282}{Volume I\enspace / \enspace XVI}{contents-a}{\PrintNumber{L0282}{262}}%
by the formula:
\[
\int_g^h\psi(\beta)d\beta=-\int_h^g\psi(\beta)d\beta,
\]
all these integrals will extend from $\beta=0$ to $\beta=\frac{1}{2}\pi$. Combining them, therefore, and taking into account that $k$ is an integer, we obtain:
\[
\int_0^{\frac{1}{2}\pi}[f(\beta)+f(\pi-\beta)+f(\pi+\beta)+\Dcdots{3}+f((l-1)\pi+\beta)+f(l\pi-\beta)]\,\frac{\sin(2k+1)\beta}{\sin\beta}d\beta,
\]
an expression which, by the first of the preceding theorems, will converge for increasing values of $k$ to the limit:
\[
\pi(\tfrac{1}{2}f(0)+f(\pi)+f(2\pi)+\Dcdots{3}+\tfrac{1}{2}f(l\pi)).
\]

The second integral:
\[
\int_{l\pi}^a\frac{\sin(2k+1)\beta}{\sin\beta}f(\beta)d\beta,
\]
evidently zero when $a=l\pi$, becomes in general:
\[
\int_0^{a-l\pi}\frac{\sin(2k+1)\beta}{\sin\beta}f(l\pi+\beta)d\beta,
\]
when $\beta$ is replaced by $l\pi+\beta$. When $a-l\pi$ does not exceed $\frac{1}{2}\pi$, it follows from the first theorem that it converges to the limit $\frac{1}{2}\pi f(l\pi)$. If $a-l\pi$ lies between $\frac{1}{2}\pi$ and $\pi$, split the preceding integral into two others, one taken from $\beta=0$ to $\beta=\frac{1}{2}\pi$, the other from $\beta=\frac{1}{2}\pi$ to $\beta=a-l\pi$. The first will always become $\frac{1}{2}\pi f(l\pi)$ for $k=\infty$, while the second, which by the change of $\beta$ into $\pi-\beta$ takes the form:
\[
\int_{(l+1)\pi-a}^{\frac{1}{2}\pi}\frac{\sin(2k+1)\beta}{\sin\beta}f((l+1)\pi-\beta)d\beta,
\]
converges to the limit zero by virtue of the second theorem.

Putting the foregoing together, we see that the integral:
\[
\int_0^a\frac{\sin(2k+1)\beta}{\sin\beta}f(\beta)d\beta,
\]
whenever the positive integer $k$ contained in it becomes infinite, takes the value:
\[
\pi(\tfrac{1}{2}f(0)+f(\pi)+f(2\pi)+\Dcdots{3}+f(l\pi))=\tfrac{1}{2}\pi f(0)+\pi\Dsum\limits_{s=1}^{s=l}f(s\pi),
\]
where $l\pi$ denotes the greatest multiple of $\pi$ not exceeding $a$. The only exception is when $a$ is an exact multiple of $\pi$, in which case the last term $\pi f(l\pi)$ is to be reduced to half its value.%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{283}{XVI}{263}\DHead{263}{\footnotesize IN THE SUMMATION OF FINITE OR INFINITE SERIES.}}%
\Folio{L0283}{Volume I\enspace / \enspace XVI}{contents-a}{\PrintNumber{L0283}{263}}%
\par\Needspace{6\baselineskip}%
\begin{center}
\S. 2.
\end{center}

Consider the two integrals:
\[
\int_{-\infty}^{\infty}\cos(\alpha^2)d\alpha=a,\qquad\int_{-\infty}^{\infty}\sin(\alpha^2)d\alpha=b\DMark{*)}.
\]\PrintNote{L0283-1}{263}{\DMark{*)}\, It may be worth anticipating a difficulty to which the use of these two integrals might give rise. Some authors have stated that an integral taken between infinite limits necessarily becomes indeterminate when the function under the sign does not vanish at those two limits. The integrands we are considering do not vanish at those limits, yet the integrals are completely determined, as can be seen at once by putting them in the following form:
\[
\int_0^{\infty}\frac{\cos\beta}{\sqrt{\beta}}d\beta,\ \int_0^{\infty}\frac{\sin\beta}{\sqrt{\beta}}d\beta.
\]
It follows that the integrals $\int\cos(\alpha^2)\,d\alpha$, $\int\sin(\alpha^2)\,d\alpha$, taken from $\alpha=-p$ to $\alpha=p$, both converge to a fixed limit as the positive quantity $p$ increases without bound, whether this increase takes place continuously or, as in what follows, by jumps in accordance with any law. The same would not hold for the integral $\int\cos\alpha\,d\alpha$, which is sometimes supposed equal to zero and which is essentially indeterminate, at least when considered by itself.}

Although it is known that $a=\sqrt{\tfrac{1}{2}\pi}$, $b=\sqrt{\tfrac{1}{2}\pi}$, we need not assume the values of these two constants known, as they arise of themselves in the analysis that we are about to develop. If we put in the first integral $\alpha=\beta+g$, where $\beta$ denotes a new variable and $g$ is an arbitrary real constant, we obtain:
\[
\int_{-\infty}^{\infty}\cos(\beta+g)^2d\beta=\int_{-\infty}^{\infty}\cos(\beta^2+g^2)\cos2g\beta\pdot d\beta-\int_{-\infty}^{\infty}\sin(\beta^2+g^2)\sin2g\beta\pdot d\beta=a.
\]
The second integral is evidently zero, so the equation takes the form:
\[
\cos(g^2)\int_{-\infty}^{\infty}\cos(\beta^2)\cos2g\beta\pdot d\beta-\sin(g^2)\int_{-\infty}^{\infty}\sin(\beta^2)\cos2g\beta\pdot d\beta=a.
\]
In quite the same way one finds:
\[
\sin(g^2)\int_{-\infty}^{\infty}\cos(\beta^2)\cos2g\beta\pdot d\beta+\cos(g^2)\int_{-\infty}^{\infty}\sin(\beta^2)\cos2g\beta\pdot d\beta=b.
\]
Eliminating each of these two integrals in turn gives the familiar equations:
\begin{align*}
\int_{-\infty}^{\infty}\cos(\beta^2)\cos2g\beta\pdot d\beta&=a\cos(g^2)+b\sin(g^2),\\
\int_{-\infty}^{\infty}\sin(\beta^2)\cos2g\beta\pdot d\beta&=b\cos(g^2)-a\sin(g^2).
\end{align*}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{284}{XVI}{264}\DHead{264}{\footnotesize ON THE USE OF DEFINITE INTEGRALS}}%
\Folio{L0284}{Volume I\enspace / \enspace XVI}{contents-a}{\PrintNumber{L0284}{264}}%
If we put:
\[
\beta=\tfrac{1}{2}\alpha\sqrt{\frac{n}{2\pi}},\qquad g=i\sqrt{\frac{2\pi}{n}},
\]
where $\alpha$ is a new variable, and $n$ and $i$ denote positive constants which will be regarded as integers in what follows, we obtain:
\begin{gather*}
\int_{-\infty}^{\infty}\cos\left(\frac{n\alpha^2}{8\pi}\right)\cos i\alpha\,d\alpha=2\sqrt{\frac{2\pi}{n}}\cdot\left(a\cos\frac{2i^2\pi}{n}+b\sin\frac{2i^2\pi}{n}\right),\\
\int_{-\infty}^{\infty}\sin\left(\frac{n\alpha^2}{8\pi}\right)\cos i\alpha\,d\alpha=2\sqrt{\frac{2\pi}{n}}\cdot\left(b\cos\frac{2i^2\pi}{n}-a\sin\frac{2i^2\pi}{n}\right).
\end{gather*}
This being established, let:
\begin{equation*}
\tag*{(1)}
F(\alpha)=c_0+c_1\cos\alpha+c_2\cos2\alpha+\Dcdots{3}=\Dsum c_i\cos i\alpha
\end{equation*}
be a finite or infinite series of cosines. We assume only that when the series is carried to infinity it converges and expresses a continuous function of $\alpha$. On multiplying the preceding equations by $c_i$ and then summing between the same limits as in equation (1), we obtain:
\begin{equation*}
\tag*{(2)}
\left\{\begin{aligned}
&\int_{-\infty}^{\infty}\cos\frac{n\alpha^2}{8\pi}F(\alpha)d\alpha=2\sqrt{\frac{2\pi}{n}}(aG+bH),\\
&\int_{-\infty}^{\infty}\sin\frac{n\alpha^2}{8\pi}F(\alpha)d\alpha=2\sqrt{\frac{2\pi}{n}}(bG-aH),
\end{aligned}\right.
\end{equation*}
where, for brevity, I have put:
\begin{equation*}
\tag*{(3)}
\Dsum c_i\cos\frac{2i^2\pi}{n}=G,\qquad\Dsum c_i\sin\frac{2i^2\pi}{n}=H.
\end{equation*}
To obtain the preceding integrals, first suppose them taken from $\alpha=-(4k+1)\pi$ to $\alpha=(4k+1)\pi$, with $k$ denoting an arbitrary positive integer that we shall afterwards regard as infinite. Split each of these two integrals into $4k+1$ new ones whose limits are given by the expressions $(2h-1)\pi$ and $(2h+1)\pi$ when we give $h$ all the integer values from $h=-2k$ to $h=2k$. If we then put $\beta=2h\pi+\gamma$ in each of these new integrals, observing that by equation (1) we have $F(2h\pi+\gamma)=F(\gamma)$, we obtain:
\[
\int_{-\pi}^{+\pi}d\gamma F(\gamma)\Dsum\cos\frac{n}{8\pi}(\gamma+2h\pi)^2,\quad\int_{-\pi}^{+\pi}d\gamma F(\gamma)\Dsum\sin\frac{n}{8\pi}(\gamma+2h\pi)^2,
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{285}{XVI}{265}\DHead{265}{\footnotesize IN THE SUMMATION OF FINITE OR INFINITE SERIES.}\DSig{G. Lejeune Dirichlet’s Works.}{34}}%
\Folio{L0285}{Volume I\enspace / \enspace XVI}{contents-a}{\PrintNumber{L0285}{265}}%
\noindent the summations extending from $h=-2k$ to $h=2k$. On combining the terms of the first sum corresponding to opposite values of $h$, this sum takes the following form:
\begin{gather*}
\cos\frac{n\gamma^2}{8\pi}+\Dsum\limits_{h=1}^{h=2k}\biggl(\cos\frac{n}{8\pi}(\gamma+2h\pi)^2+\cos\frac{n}{8\pi}(\gamma-2h\pi)^2\biggr)\\
=\cos\frac{n\gamma^2}{8\pi}+2\Dsum\limits_{h=1}^{h=2k}\cos\frac{n}{8\pi}(\gamma^2+4h^2\pi^2)\cos\frac{hn\gamma}{2}.
\end{gather*}
The factor $\cos\frac{n}{8\pi}(\gamma^2+4h^2\pi^2)$ evidently has only two distinct values, namely:
\[
\cos\left(\frac{n\gamma^2}{8\pi}\right)\quad\text{or}\quad\cos\left(\frac{n\gamma^2}{8\pi}+\frac{n\pi}{2}\right),
\]
according as $h$ is even or odd, since $h^2$ has the form $4\mu$ in the first case, and the form $4\mu+1$ in the second. Combining separately the terms for which $h$ is even and those for which $h$ is odd, we therefore obtain:
\begin{gather*}
\cos\frac{n\gamma^2}{8\pi}(1+2\cos n\gamma+2\cos2n\gamma+\Dcdots{3}+2\cos kn\gamma)\\
+\cos\left(\tfrac{1}{2}n\pi+\frac{n\gamma^2}{8\pi}\right)[2\cos\tfrac{1}{2}n\gamma+2\cos3(\tfrac{1}{2}n\gamma)+\Dcdots{3}+2\cos(2k-1)(\tfrac{1}{2}n\gamma)].
\end{gather*}
Substituting for these two series the known expressions:
\[
\frac{\sin(2k+1)\frac{1}{2}n\gamma}{\sin\frac{1}{2}n\gamma},\quad\frac{\sin(4k+1)\frac{1}{4}n\gamma}{\sin\frac{1}{4}n\gamma}-\frac{\sin(2k+1)\frac{1}{2}n\gamma}{\sin\frac{1}{2}n\gamma},
\]
we obtain:
\[
\frac{\sin(4k+1)\frac{1}{4}n\gamma}{\sin\frac{1}{4}n\gamma}\cos\left(\tfrac{1}{2}n\pi+\frac{n\gamma^2}{8\pi}\right)+\frac{\sin(2k+1)\frac{1}{2}n\gamma}{\sin\frac{1}{2}n\gamma}\left[\cos\frac{n\gamma^2}{8\pi}-\cos\left(\tfrac{1}{2}n\pi+\frac{n\gamma^2}{8\pi}\right)\right].
\]
Similarly the sum contained in the second integral is:
\[
\frac{\sin(4k+1)\frac{1}{4}n\gamma}{\sin\frac{1}{4}n\gamma}\sin\left(\tfrac{1}{2}n\pi+\frac{n\gamma^2}{8\pi}\right)+\frac{\sin(2k+1)\frac{1}{2}n\gamma}{\sin\frac{1}{2}n\gamma}\left[\sin\frac{n\gamma^2}{8\pi}-\sin\left(\tfrac{1}{2}n\pi+\frac{n\gamma^2}{8\pi}\right)\right].
\]
Since these expressions have the same value for $\gamma$ and $-\gamma$, and the same holds for $F(\gamma)$ by equation (1), we may extend the integrations only from $\gamma=0$ to $\gamma=\pi$ and double the results. In this way we find the two expressions:%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{286}{XVI}{266}\DHead{266}{\footnotesize ON THE USE OF DEFINITE INTEGRALS}}%
\Folio{L0286}{Volume I\enspace / \enspace XVI}{contents-a}{\PrintNumber{L0286}{266}}%
\begin{gather*}
2\int_0^{\pi}\frac{\sin(4k+1)\frac{1}{4}n\gamma}{\sin\frac{1}{4}n\gamma}\cos\left(\tfrac{1}{2}n\pi+\frac{n\gamma^2}{8\pi}\right)F(\gamma)d\gamma\\
+2\int_0^{\pi}\frac{\sin(2k+1)\frac{1}{2}n\gamma}{\sin\frac{1}{2}n\gamma}\left[\cos\frac{n\gamma^2}{8\pi}-\cos\left(\tfrac{1}{2}n\pi+\frac{n\gamma^2}{8\pi}\right)\right]F(\gamma)d\gamma,\\
2\int_0^{\pi}\frac{\sin(4k+1)\frac{1}{4}n\gamma}{\sin\frac{1}{4}n\gamma}\sin\left(\tfrac{1}{2}n\pi+\frac{n\gamma^2}{8\pi}\right)F(\gamma)d\gamma\\
+2\int_0^{\pi}\frac{\sin(2k+1)\frac{1}{2}n\gamma}{\sin\frac{1}{2}n\gamma}\left[\sin\frac{n\gamma^2}{8\pi}-\sin\left(\tfrac{1}{2}n\pi+\frac{n\gamma^2}{8\pi}\right)\right]F(\gamma)d\gamma.
\end{gather*}
If we put $\frac{1}{4}n\gamma=\beta$ in the first and third integrals and $\frac{1}{2}n\gamma=\beta$ in the second and fourth, these expressions take the form:
\begin{gather*}
\frac{8}{n}\int_0^{\frac{n\pi}{4}}\frac{\sin(4k+1)\beta}{\sin\beta}\cos\left(\tfrac{1}{2}n\pi+\frac{2\beta^2}{n\pi}\right)F\left(\frac{4\beta}{n}\right)d\beta\\
+\frac{4}{n}\int_0^{\frac{n\pi}{2}}\frac{\sin(2k+1)\beta}{\sin\beta}\left[\cos\frac{\beta^2}{2n\pi}-\cos\left(\tfrac{1}{2}n\pi+\frac{\beta^2}{2n\pi}\right)\right]F\left(\frac{2\beta}{n}\right)d\beta,\\
\frac{8}{n}\int_0^{\frac{n\pi}{4}}\frac{\sin(4k+1)\beta}{\sin\beta}\sin\left(\tfrac{1}{2}n\pi+\frac{2\beta^2}{n\pi}\right)F\left(\frac{4\beta}{n}\right)d\beta\\
+\frac{4}{n}\int_0^{\frac{n\pi}{2}}\frac{\sin(2k+1)\beta}{\sin\beta}\left[\sin\frac{\beta^2}{2n\pi}-\sin\left(\tfrac{1}{2}n\pi+\frac{\beta^2}{2n\pi}\right)\right]F\left(\frac{2\beta}{n}\right)d\beta.
\end{gather*}

The limits of these expressions corresponding to $k=\infty$ follow immediately from the theorem stated at the end of the first section. On substituting these values in equations (2) and multiplying by $\frac{1}{2}\sqrt{\frac{n}{2\pi}}$, we obtain:
\begin{align*}
aG+bH&=\sqrt{\frac{\pi}{2n}}\cdot\left(1+\cos\frac{n\pi}{2}\right)F(0)+4\sqrt{\frac{\pi}{2n}}\cdot\Dsum\cos\left(\frac{n\pi}{2}+\frac{2s^2\pi}{n}\right)F\left(\frac{4s\pi}{n}\right)\\
&\quad+2\sqrt{\frac{\pi}{2n}}\cdot\Dsum\left[\cos\frac{s^2\pi}{2n}-\cos\left(\frac{n\pi}{2}+\frac{s^2\pi}{2n}\right)\right]F\left(\frac{2s\pi}{n}\right),\\
bG-aH&=\sqrt{\frac{\pi}{2n}}\cdot\sin\frac{n\pi}{2}F(0)+4\sqrt{\frac{\pi}{2n}}\cdot\Dsum\sin\left(\frac{n\pi}{2}+\frac{2s^2\pi}{n}\right)F\left(\frac{4s\pi}{n}\right)\\
&\quad+2\sqrt{\frac{\pi}{2n}}\cdot\Dsum\left[\sin\frac{s^2\pi}{2n}-\sin\left(\frac{n\pi}{2}+\frac{s^2\pi}{2n}\right)\right]F\left(\frac{2s\pi}{n}\right).
\end{align*}
In each of these two equations, the first sum extends from $s=1$ to the greatest integer not exceeding $\frac{1}{4}n$, and the second from $s=1$ to the%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{287}{XVI}{267}\DHead{267}{\footnotesize IN THE SUMMATION OF FINITE OR INFINITE SERIES.}\DSig{}{34\textsuperscript{*}}}%
\Folio{L0287}{Volume I\enspace / \enspace XVI}{contents-a}{\PrintNumber{L0287}{267}}%
greatest integer not exceeding $\frac{1}{2}n$. The last term of the second sum is to be reduced by half when $\frac{1}{2}n$ is an integer, and the same holds for the first sum when $\frac{1}{4}n$ is also an integer.

To deduce from these equations the summations discussed in the introduction to this memoir, suppose that the series (1) consists of $n$ terms and that all its coefficients are equal to unity. We then have:
\[F(\alpha)=1+\cos\alpha+\cos2\alpha+\Dcdots{3}+\cos(n-1)\alpha=\frac{1}{2}+\frac{\sin(n-\frac{1}{2})\alpha}{2\sin\frac{1}{2}\alpha},\]
and the function $F\left(\frac{2t\pi}{n}\right)$ is evidently zero whenever $t$ is an integer \textit{not divisible} by $n$. It follows, in view of the limits of the preceding summations, that all their terms vanish, and since we also have $F(0)=n$, we obtain simply:
\[aG+bH=(1+\cos\tfrac{1}{2}n\pi)\cdot\sqrt{\tfrac{1}{2}n\pi},\quad bG-aH=\sin\tfrac{1}{2}n\pi\cdot\sqrt{\tfrac{1}{2}n\pi}.\]
To determine the two quantities $a$ and $b$, which are independent of $n$, it suffices to give $n$ a particular value. Putting $n=1$, for example, we have $G=1$, $H=0$, and the preceding equations become $a=\sqrt{\frac{1}{2}\pi}$, $b=\sqrt{\frac{1}{2}\pi}$. Thus in general, whatever $n$ may be, we have:
\[G+H=(1+\cos\tfrac{1}{2}n\pi)\cdot\sqrt{n},\quad G-H=\sin\tfrac{1}{2}n\pi\cdot\sqrt{n},\]
and consequently:
\[G=\tfrac{1}{2}(1+\cos\tfrac{1}{2}n\pi+\sin\tfrac{1}{2}n\pi)\sqrt{n},\quad H=\tfrac{1}{2}(1+\cos\tfrac{1}{2}n\pi-\sin\tfrac{1}{2}n\pi)\sqrt{n}.\]
On giving $n$ successively the 4 forms $4\mu$, $4\mu+1$, $4\mu+2$, $4\mu+3$ and putting back in place of $G$ and $H$ the series that these letters represent by equations (3), we obtain:
\begin{align*}
&\Dsum\cos\frac{2i^2\pi}{n}=\sqrt{n}, &&\Dsum\sin\frac{2i^2\pi}{n}=\sqrt{n}, &&n=4\mu,\\
&\Dsum\cos\frac{2i^2\pi}{n}=\sqrt{n}, &&\Dsum\sin\frac{2i^2\pi}{n}=0, &&n=4\mu+1,\\
&\Dsum\cos\frac{2i^2\pi}{n}=0, &&\Dsum\sin\frac{2i^2\pi}{n}=0, &&n=4\mu+2,\\
&\Dsum\cos\frac{2i^2\pi}{n}=0, &&\Dsum\sin\frac{2i^2\pi}{n}=\sqrt{n}, &&n=4\mu+3,
\end{align*}
the summations extending from $i=0$ to $i=n-1$.%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{288}{XVI}{268}\DHead{268}{\footnotesize ON THE USE OF DEFINITE INTEGRALS}}%
\Folio{L0288}{Volume I\enspace / \enspace XVI}{contents-a}{\PrintNumber{L0288}{268}}%
\par\Needspace{6\baselineskip}%
\begin{center}\S. 3.\end{center}

I shall end this extract by recalling the very simple considerations by which Mr. \textsc{Gauss}, in the memoir already cited, deduced from the preceding expressions the law of reciprocity that holds between any two odd prime numbers.

Taking the odd prime $p$ as divisor, the remainder arising from any square not divisible by $p$ will evidently be among those given by the series:
\[1^2,\quad 2^2,\quad 3^2,\quad\Ddots{3},\quad\left(\frac{p-1}{2}\right)^2;\]
and it is easily proved that these remainders, which I shall denote by:
\begin{equation*}\tag*{(I)}
a_1,\quad a_2,\quad a_3,\quad\Ddots{3},\quad a_{\frac{p-1}{2}},
\end{equation*}
in any order, are all distinct. Further, let:
\begin{equation*}\tag*{(II)}
b_1,\quad b_2,\quad b_3,\quad\Ddots{3},\quad b_{\frac{p-1}{2}}
\end{equation*}
be those of the numbers $1$, $2$, $3$, \Ddots{3}, $p-1$ that the series (I) does not contain. This being understood, any number $q$ not divisible by $p$ is called a quadratic residue or non-residue with respect to the divisor $p$ according as the remainder of $q$ belongs to series (I) or series (II). It is easily verified that the remainders of:
\[1^2\pdot q,\quad 2^2\pdot q,\quad 3^2\pdot q,\quad\Ddots{3},\quad\left(\frac{p-1}{2}\right)^2q,\]
irrespective of order, coincide with (I) or (II) according as the first or the second of these two cases holds\DMark{*)}\PrintNote{L0288-1}{268}{\DMark{*)}\, Disquisitiones arithmeticae. Sect. IV.}.

Consider the sum $\Dsum\limits_{s=0}^{s=p-1}e^{s^2\pdot\frac{2\pi}{p}\sqrt{-1}}$, in which $e$ denotes as usual the base of natural logarithms. Since $p$ is odd, it follows from the expressions of the preceding section that this sum is $\sqrt{p}$ or $\sqrt{p}\pdot\sqrt{-1}$ according as $p$ has the form $4\mu+1$ or the form $4\mu+3$. Since these two values are given by the single formula $\sqrt{p}(\sqrt{-1})^{\left(\frac{p-1}{2}\right)^2}$, we have:
\[\Dsum\limits_{s=0}^{s=p-1}e^{s^2\pdot\frac{2\pi}{p}\sqrt{-1}}=\sqrt{p}(\sqrt{-1})^{\left(\frac{p-1}{2}\right)^2}.\]
If we set aside the first term and combine in pairs the terms corresponding to $s$ and $p-s$, taking into account the evident equation:
\[e^{s^2\pdot\frac{2\pi}{p}\sqrt{-1}}=e^{(p-s)^2\frac{2\pi}{p}\sqrt{-1}},\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{289}{XVI}{269}\DHead{269}{\footnotesize IN THE SUMMATION OF FINITE OR INFINITE SERIES.}}%
\Folio{L0289}{Volume I\enspace / \enspace XVI}{contents-a}{\PrintNumber{L0289}{269}}%
\noindent we obtain:
\[1+2\Dsum\limits_{s=1}^{s=\frac{p-1}{2}}e^{s^2\pdot\frac{2\pi}{p}\sqrt{-1}}=\sqrt{p}(\sqrt{-1})^{\left(\frac{p-1}{2}\right)^2},\]
or, what comes to the same thing, omitting the multiples of $2\pi\sqrt{-1}$ from the exponent:
\[1+2\Dsum\limits_{s=1}^{s=\frac{p-1}{2}}e^{a_s\cdot\frac{2\pi}{p}\sqrt{-1}}=\sqrt{p}(\sqrt{-1})^{\left(\frac{p-1}{2}\right)^2}.\]
Similarly we have:
\[P=\Dsum\limits_{s=0}^{s=p-1}e^{s^2\cdot\frac{2q\pi}{p}\sqrt{-1}}=1+2\Dsum\limits_{s=1}^{s=\frac{p-1}{2}}e^{s^2\cdot\frac{2q\pi}{p}\sqrt{-1}},\]
and since the remainders of the series $1^2\pdot q$, $2^2\pdot q$, $3^2\pdot q$, \Ddots{3}, $\left(\frac{p-1}{2}\right)^2\cdot q$ coincide with (I) or (II) according as $q$ is or is not a quadratic residue modulo $p$, we have in these two cases, respectively, still disregarding the multiples of $2\pi\sqrt{-1}$ in the exponent:
\[P=1+2\Dsum\limits_{s=1}^{s=\frac{p-1}{2}}e^{a_s\cdot\frac{2\pi}{p}\sqrt{-1}}\quad\text{or}\quad P=1+2\Dsum\limits_{s=1}^{s=\frac{p-1}{2}}e^{b_s\cdot\frac{2\pi}{p}\sqrt{-1}},\]
the second of which, by the evident equation:
\[\Dsum\limits_{s=1}^{s=\frac{p-1}{2}}e^{a_s\cdot\frac{2\pi}{p}\sqrt{-1}}+\Dsum\limits_{s=1}^{s=\frac{p-1}{2}}e^{b_s\cdot\frac{2\pi}{p}\sqrt{-1}}=\Dsum\limits_{s=1}^{s=p-1}e^{s\cdot\frac{2\pi}{p}\sqrt{-1}}=-1,\]
becomes:
\[P=-1-2\Dsum\limits_{s=1}^{s=\frac{p-1}{2}}e^{a_s\cdot\frac{2\pi}{p}\sqrt{-1}}.\]
If, then, we denote by $\delta$ unity taken positively or negatively according as $q$ is or is not a quadratic residue modulo $p$, we obtain the equation comprising the two cases:
\[\Dsum\limits_{s=0}^{s=p-1}e^{s^2\cdot\frac{2q\pi}{p}\sqrt{-1}}=\delta\left(1+2\Dsum\limits_{s=1}^{s=\frac{p-1}{2}}e^{a_s\cdot\frac{2\pi}{p}\sqrt{-1}}\right)=\delta\sqrt{p}(\sqrt{-1})^{\left(\frac{p-1}{2}\right)^2}.\]
If we suppose that $q$ is likewise an odd prime number, we obtain by a simple interchange:
\[\Dsum\limits_{t=0}^{t=q-1}e^{t^2\cdot\frac{2p\pi}{q}\sqrt{-1}}=\varepsilon\sqrt{q}(\sqrt{-1})^{\left(\frac{q-1}{2}\right)^2},\]
where $\varepsilon=+1$ or $=-1$ according as $p$ is or is not a quadratic residue modulo $q$.%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{290}{XVI}{270}\DHead{270}{\footnotesize ON THE USE OF DEFINITE INTEGRALS.}}%
\Folio{L0290}{Volume I\enspace / \enspace XVI}{contents-a}{\PrintNumber{L0290}{270}}%
Multiplying the preceding equations together gives:
\[\Dsum\limits_{t=0}^{t=q-1}\;\Dsum\limits_{s=0}^{s=p-1}e^{(q^2s^2+p^2t^2)\frac{2\pi}{pq}\sqrt{-1}}=\delta\varepsilon\sqrt{pq}(\sqrt{-1})^{\left(\frac{p-1}{2}\right)^2+\left(\frac{q-1}{2}\right)^2},\]
or, what is the same thing, adding $4st\pi\sqrt{-1}$ to the exponent:
\[\Dsum\limits_{t=0}^{t=q-1}\;\Dsum\limits_{s=0}^{s=p-1}e^{(qs+pt)^2\frac{2\pi}{pq}\sqrt{-1}}=\delta\varepsilon\sqrt{pq}(\sqrt{-1})^{\left(\frac{p-1}{2}\right)^2+\left(\frac{q-1}{2}\right)^2}.\]
It is easy to see that within the limits of the double summation $qs+pt$ cannot give the same remainder twice with respect to the divisor $pq$. For if the remainders given by $qs+pt$ and $qs'+pt'$ were equal, $q(s-s')+p(t-t')$ would be divisible by $pq$. Given that $s$, $s'$ lie between $0$ and $p-1$, and $t$, $t'$ between $0$ and $q-1$, this requires both $s=s'$ and $t=t'$. These remainders are therefore $0$, $1$, $2$, \Ddots{3}, $pq-1$, and may be put in place of the series of values furnished by the expression $qs+pt$, this change evidently consisting in disregarding multiples of $2\pi\sqrt{-1}$ in the exponent. We thus have:
\[\Dsum\limits_{s=0}^{s=pq-1}e^{s^2\cdot\frac{2\pi}{pq}\sqrt{-1}}=\delta\varepsilon\sqrt{pq}(\sqrt{-1})^{\left(\frac{p-1}{2}\right)^2+\left(\frac{q-1}{2}\right)^2},\]
or, replacing the left-hand side by its value as given by the expressions in the preceding section:
\[\sqrt{pq}(\sqrt{-1})^{\left(\frac{pq-1}{2}\right)^2}=\delta\varepsilon\sqrt{pq}(\sqrt{-1})^{\left(\frac{p-1}{2}\right)^2+\left(\frac{q-1}{2}\right)^2},\]
and consequently:
\[\delta\varepsilon=(\sqrt{-1})^{\left(\frac{pq-1}{2}\right)^2-\left(\frac{p-1}{2}\right)^2-\left(\frac{q-1}{2}\right)^2},\]
and since the exponent is equivalent to the expression:
\[\tfrac{1}{2}(p-1)(q-1)+(p-1)(q-1)\left(\frac{(p+1)(q+1)}{4}-1\right),\]
whose second term can be disregarded as divisible by 4, we get:
\[\delta\varepsilon=(-1)^{\frac{p-1}{2}\cdot\frac{q-1}{2}}.\]
This equation contains the law of reciprocity, for it follows from it that $\delta=\varepsilon$ when $p$ and $q$ are both of the form $4\mu+1$, or when one is of the form $4\mu+1$ and the other of the form $4\mu+3$, and that, on the other hand, $\delta=-\varepsilon$ when $p$ and $q$ are both of the form $4\mu+3$.

\DRule%
\par\endgroup%
\Needspace{.49\textheight}\bigskip%
\DMarkPage{L0291}{XVII. Eulerian integrals}%
\begingroup%
\PrintInfo{\DPage{291}{XVII}{271}\DHead{}{}}%
\PrintInfo{\DPage{292}{XVII}{272}\DHead{}{}}%
\Folio{L0291}{Volume I\enspace / \enspace XVII}{contents-a}{\PrintNumber{L0291}{271}--\PrintNumber{L0292}{272}}%
\begin{center}
{\LARGE ON THE EULERIAN INTEGRALS.}

\smallskip

{\small BY}

\smallskip

MR. G. LEJEUNE DIRICHLET.
\end{center}

\smallskip{}

\DBand{\textls{Crelle}, Journal für die reine und angewandte Mathematik, vol. 15 pp. 258---263.}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{293}{XVII}{273}\DHead{}{}\DSig{G. Lejeune Dirichlet’s Works.}{35}}%
\Folio{L0293}{Volume I\enspace / \enspace XVII}{contents-a}{\PrintNumber{L0293}{273}}%
\begin{center}
{\Large ON THE EULERIAN INTEGRALS.}
\end{center}
\DRule

The integrals that \textsc{Legendre} called Eulerian integrals of the first and second kinds are those contained in the equations:
\begin{align*}
&\int_0^1(1-x)^{a-1}x^{b-1}dx=\int_0^\infty\frac{y^{a-1}dy}{(1+y)^{a+b}}=\Dleg{b}{a},\tag*{(1)}\\
&\int_0^1\left(\log\frac{1}{x}\right)^{a-1}dx=\int_0^\infty e^{-y}y^{a-1}dy=\varGamma(a),\tag*{(2)}
\end{align*}
in which the constants $a$ and $b$, or at least their real parts, must be assumed positive if the integrals are to remain finite. \textsc{Euler} showed that the following very simple relation holds between these two transcendental functions:
\begin{equation*}
\Dleg{b}{a}=\frac{\varGamma(a)\varGamma(b)}{\varGamma(a+b)}.\tag*{(3)}
\end{equation*}
This equation, which expresses an integral of the first kind in terms of three integrals of the second kind, also contains one of the chief properties of the function $\varGamma(a)$. Indeed, on supposing $a+b=1$ in it and taking into account the evident equation $\varGamma(1)=1$, we find:
\[
\varGamma(a)\varGamma(1-a)=\int_0^\infty\frac{y^{a-1}dy}{1+y}.
\]
Now this last integral has the very simple value $\frac{\pi}{\sin a\pi}$, as \textsc{Euler} found by integrating a rational fraction and as has been verified in various ways. Thus we finally have:
\begin{equation*}
\varGamma(a)\varGamma(1-a)=\frac{\pi}{\sin a\pi}.\tag*{(4)}
\end{equation*}
To establish equation (3) and the other properties of the Eulerian integrals, geometers have used quite different procedures. Mr. \textsc{Gauss} starts from the equation:
\begin{equation*}
\varGamma(a)=\frac{1\pdot2\pdot3\Ddots{3}k}{a(a+1)(a+2)\Ddots{3}(a+k-1)}k^{a-1},\quad(k=\infty),\tag*{(5)}
\end{equation*}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{294}{XVII}{274}\DHead{274}{\footnotesize ON THE EULERIAN INTEGRALS.}}%
\Folio{L0294}{Volume I\enspace / \enspace XVII}{contents-a}{\PrintNumber{L0294}{274}}%
\noindent which agrees with the formula given by \textsc{Laplace} for expressing the approximate value of the product $a(a+1)\Ddots{3}(a+k-1)$ when $k$ is supposed very large. After showing that the expression (5) converges to a definite limit when the positive integer $k$ is made to increase without bound, Mr. \textsc{Gauss} takes this limit as the definition of $\varGamma(a)$ and hence deduces by means of infinite series and products all the theorems concerning the Eulerian transcendental functions, including equations (1), (2) and (3). This procedure, quite natural with this starting point, is less so when these transcendental functions are defined by equations (1) and (2), that is, as integrals. In that case it seems simpler and more in keeping with their definition to derive everything from the integral calculus. Equation (3), which includes formula (4), has already been proved by Messrs. \textsc{Poisson} and \textsc{Jacobi}\DMark{*)}\PrintNote{L0294-1}{274}{\DMark{*)}\, Journal de l’École Polyt., 19\textsuperscript{th} issue, p. 477. Mr. \textsc{Crelle}’s Journal, vol. XI. p. 307.} through a transformation of the integrals occurring in it. Thus to make the theory of the Eulerian integrals more uniform, it remains to prove by integration the other formulas pertaining to them, and particularly the remarkable equation:
\begin{equation*}
\varGamma(a)\varGamma\left(a+\frac{1}{n}\right)\varGamma\left(a+\frac{2}{n}\right)\Ddots{3}\varGamma\left(a+\frac{n-1}{n}\right)=(2\pi)^{\frac{n-1}{2}}n^{\frac{1}{2}-na}\varGamma(na),\tag*{(6)}
\end{equation*}
which was given by Messrs. \textsc{Gauss} and \textsc{Legendre}, but which to my knowledge has yet to be proved without recourse to infinite expansions\DMark{**)}\PrintNote{L0294-2}{274}{\DMark{**)}\, On this point see Comment. Gottg. rec. vol. II., the Traité des fonctions elliptiques vol. II., the Exercices of Mr. \textsc{Cauchy}, 19\textsuperscript{th} installment, and a memoir by Mr. \textsc{Crelle}, vol. VII. p. 375 of his Journal.}. This I shall do in a few words.

By a simple change of variable, equation (2) gives:
\begin{equation*}
\int_0^\infty e^{-sy}y^{a-1}dy=\frac{\varGamma(a)}{s^a},\tag*{(7)}
\end{equation*}
where $s$ is a positive constant.

If we suppose $a=1$ and integrate with respect to $s$ between the limits 1 and $s$, we obtain the familiar formula:
\begin{equation*}
\int_0^\infty(e^{-y}-e^{-sy})\frac{dy}{y}=\log(s).\tag*{(8)}
\end{equation*}
If we now differentiate equation (2) with respect to $a$ after replacing $y$ by $s$, we obtain:
\begin{equation*}
\int_0^\infty e^{-s}s^{a-1}\log(s)ds=\varGamma'(a),\tag*{(9)}
\end{equation*}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{295}{XVII}{275}\DHead{275}{\footnotesize ON THE EULERIAN INTEGRALS.}\DSig{}{35\textsuperscript{*}}}%
\Folio{L0295}{Volume I\enspace / \enspace XVII}{contents-a}{\PrintNumber{L0295}{275}}%
\noindent where for brevity we have put:
\[
\frac{d\varGamma(a)}{da}=\varGamma'(a).
\]

Substituting for $\log(s)$ the integral (8) and reversing the order of integrations gives:
\[
\int_0^\infty\frac{dy}{y}\left(e^{-y}\int_0^\infty e^{-s}s^{a-1}ds-\int_0^\infty e^{-(1+y)s}s^{a-1}ds\right)=\varGamma'(a),
\]
or, by equations (2) and (7), on putting $\varGamma(a)$, $\frac{\varGamma(a)}{(1+y)^a}$ in place of the two integrals with respect to $s$:
\begin{equation*}
\varGamma(a)\int_0^\infty\frac{dy}{y}\left(e^{-y}-\frac{1}{(1+y)^a}\right)=\varGamma'(a),\tag*{(10)}
\end{equation*}
which can be put in the following form by introducing a new variable $x$ such that $x=\frac{1}{1+y}$:
\begin{equation*}
\int_0^1\left(e^{1-\frac{1}{x}}-x^a\right)\frac{dx}{x(1-x)}=\frac{\varGamma'(a)}{\varGamma(a)}=\frac{d\log\varGamma(a)}{da}.\tag*{(11)}
\end{equation*}
On putting $a$, $a+\frac{1}{n}$, $a+\frac{2}{n}$, $\Ddots{3}$, $a+\frac{n-1}{n}$, where $n$ denotes a positive integer independent of $a$, in place of $a$ and summing all these equations, we obtain:
\[
\int_0^1\left[ne^{1-\frac{1}{x}}-x^a\left(1+x^{\frac{1}{n}}+x^{\frac{2}{n}}+\Dcdots{3}+x^{\frac{n-1}{n}}\right)\right]\frac{dx}{x(1-x)}=S,
\]
if, for brevity, we put:
\[
S=\frac{d\log\varGamma(a)}{da}+\frac{d\log\varGamma\left(a+\frac{1}{n}\right)}{da}+\Dcdots{3}+\frac{d\log\varGamma\left(a+\frac{n-1}{n}\right)}{da},
\]
or, equivalently:
\[
\int_0^1\left(\frac{ne^{1-\frac{1}{x}}}{1-x}-\frac{x^a}{1-x^{\frac{1}{n}}}\right)\frac{dx}{x}=S.
\]
Replacing $x$ by $x^n$, this equation becomes:
\[
n\int_0^1\left(\frac{ne^{1-\frac{1}{x^n}}}{1-x^n}-\frac{x^{na}}{1-x}\right)\frac{dx}{x}=S.
\]
Subtract from this equation equation (11) after multiplying the latter by $n$ and replacing $a$ in it by $na$. On restoring the value of $S$ and observing that $n\frac{\varGamma'(na)}{\varGamma(na)}=\frac{d\log\varGamma(na)}{da}$, we find:%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{296}{XVII}{276}\DHead{276}{\footnotesize ON THE EULERIAN INTEGRALS.}}%
\Folio{L0296}{Volume I\enspace / \enspace XVII}{contents-a}{\PrintNumber{L0296}{276}}%
\[
n\int_0^1\left(\frac{ne^{1-\frac{1}{x^n}}}{1-x^n}-\frac{e^{1-\frac{1}{x}}}{1-x}\right)\frac{dx}{x}=\frac{d}{da}\log\left(\frac{\varGamma(a)\varGamma\left(a+\frac{1}{n}\right)\Ddots{3}\varGamma\left(a+\frac{n-1}{n}\right)}{\varGamma(na)}\right).
\]
Denote by $\log(p)$ the left-hand side of this equation, which does not depend on $a$. Integrating with respect to $a$ and passing from logarithms to numbers, we obtain:
\begin{equation*}
\tag*{(12)}
\varGamma(a)\varGamma\left(a+\frac{1}{n}\right)\Ddots{3}\varGamma\left(a+\frac{n-1}{n}\right)=qp^a\varGamma(na),
\end{equation*}
where $q$ is the constant introduced by integration. To determine the quantities $p$ and $q$, both independent of $a$, change $a$ into $a+\frac{1}{n}\cdot$ Dividing the equation resulting from this change by equation (12), we obtain:
\[
\frac{\varGamma(a+1)}{\varGamma(a)}=p^{\frac{1}{n}}\frac{\varGamma(na+1)}{\varGamma(na)},
\]
whence, by the familiar equation $\varGamma(b+1)=b\varGamma(b)$, we conclude that:
\[
p=n^{-n}.
\]
Equation (12) thus becomes:
\[
\varGamma(a)\varGamma\left(a+\frac{1}{n}\right)\Ddots{3}\varGamma\left(a+\frac{n-1}{n}\right)=qn^{-na}\varGamma(na).
\]
To determine $q$, put $a=\frac{1}{n}$, which gives:
\[
\varGamma\left(\frac{1}{n}\right)\varGamma\left(\frac{2}{n}\right)\Ddots{3}\varGamma\left(\frac{n-1}{n}\right)=\frac{1}{n}q.
\]
If we write this equation a second time with the order of the factors reversed and then multiply the two equations, evaluating the product of two factors in the same position by means of formula (4), we obtain:
\[
\frac{\pi}{\sin\frac{\pi}{n}}\cdot\frac{\pi}{\sin\frac{2\pi}{n}}\Dcdots{3}\frac{\pi}{\sin\frac{(n-1)\pi}{n}}=\frac{1}{n^2}q^2;
\]
substituting its known value for the left-hand side, we conclude that:
\[
q=(2\pi)^{\frac{n-1}{2}}\sqrt{n}.
\]
Thus we finally have:
\[
\varGamma(a)\varGamma\left(a+\frac{1}{n}\right)\varGamma\left(a+\frac{2}{n}\right)\Ddots{3}\varGamma\left(a+\frac{n-1}{n}\right)=(2\pi)^{\frac{n-1}{2}}n^{\frac{1}{2}-na}\varGamma(na),
\]
which agrees with equation (6).

Equation (11) differs somewhat in form from the familiar equation:
\begin{equation*}
\tag*{(13)}
\int_0^1\left(\frac{1}{\log\left(\frac{1}{x}\right)}-\frac{x^{a-1}}{1-x}\right)dx=\frac{d\log\varGamma(a)}{da}\cdot
\end{equation*}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{297}{XVII}{277}\DHead{277}{\footnotesize ON THE EULERIAN INTEGRALS.}}%
\Folio{L0297}{Volume I\enspace / \enspace XVII}{contents-a}{\PrintNumber{L0297}{277}}%
\noindent To obtain the latter, the two parts of integral (10) must be transformed differently. Put $x=\frac{1}{1+y}$ in the second, as above. In the first, which contains the exponential $e^{-y}$, one must replace $y$ by $\log\left(\frac{1}{x}\right)\cdot$ But this procedure is not free from difficulty, for it is well known that in general different substitutions cannot be used in two parts of an integral when they are separately infinite. To see that in the present case the result reached by proceeding as just described is nevertheless correct, observe that since the function under the integral sign in integral (10) does not become infinite for $y=0$, the difference between this integral and the expression:
\begin{equation*}
\tag*{(14)}
\int_\varepsilon^\infty\left(e^{-y}-\frac{1}{(1+y)^a}\right)\frac{dy}{y}
\end{equation*}
becomes less than any assignable quantity as the positive number $\varepsilon$ is made to tend to zero. Performing the two substitutions specified in integral (14) puts it in the form:
\[
\int_0^{e^{-\varepsilon}}\frac{dx}{\log\left(\frac{1}{x}\right)}-\int_0^{\frac{1}{1+\varepsilon}}\frac{x^{a-1}dx}{1-x},
\]
or, equivalently, adding and subtracting the integral $\displaystyle\int_{e^{-\varepsilon}}^{\frac{1}{1+\varepsilon}}\frac{dx}{\log\left(\frac{1}{x}\right)}$:
\begin{equation*}
\tag*{(15)}
\int_0^{\frac{1}{1+\varepsilon}}\left(\frac{1}{\log\left(\frac{1}{x}\right)}-\frac{x^{a-1}}{1-x}\right)dx-\int_{e^{-\varepsilon}}^{\frac{1}{1+\varepsilon}}\frac{dx}{\log\left(\frac{1}{x}\right)}\cdot
\end{equation*}
The function under the integral sign in the latter of these two integrals, which belongs to the kind that Mr. \textsc{Cauchy} calls singular, increases as $x$ goes from the lower limit to the upper. This integral is therefore evidently less than the quantity:
\[
\left(\frac{1}{1+\varepsilon}-e^{-\varepsilon}\right)\frac{1}{\log(1+\varepsilon)},
\]
which becomes infinitely small together with $\varepsilon$. It follows from this and the foregoing that the first of the integrals (15) will ultimately differ from integral (10) by less than any assignable quantity. On the other hand, since%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{298}{XVII}{278}\DHead{278}{\footnotesize ON THE EULERIAN INTEGRALS.}}%
\Folio{L0298}{Volume I\enspace / \enspace XVII}{contents-a}{\PrintNumber{L0298}{278}}%
the function $\displaystyle\frac{1}{\log\left(\frac{1}{x}\right)}-\frac{x^{a-1}}{1-x}$ has a finite value at $x=1$, this same integral (15) also converges for decreasing values of $\varepsilon$ to the limit:
\[
\int_0^1\left(\frac{1}{\log\left(\frac{1}{x}\right)}-\frac{x^{a-1}}{1-x}\right)dx,
\]
which must therefore coincide with integral (10). This shows that equations (10) and (13) agree.

I shall also remark that if in equation (3) we replace $\left(\frac{b}{a}\right)$ by integral (1) and then differentiate logarithmically with respect to $b$, we first obtain:
\[
\int_0^1(1-x)^{a-1}x^{b-1}\log(x)dx=\left(\frac{\varGamma'(b)}{\varGamma(b)}-\frac{\varGamma'(a+b)}{\varGamma(a+b)}\right)\int_0^1(1-x)^{a-1}x^{b-1}dx,
\]
and hence, taking equation (11) into account:
\[
\int_0^1(1-x)^{a-1}x^{b-1}\log\left(\frac{1}{x}\right)dx=\int_0^1x^{b-1}\frac{(1-x^a)}{1-x}dx\pdot\int_0^1(1-x)^{a-1}x^{b-1}dx,
\]
a known theorem that \textsc{Euler} deduced by considering a product composed of infinitely many factors.

In conclusion I shall prove an equation that includes formula (3). Putting $c+z$ in place of $s$ in equation (7) gives:
\[
\int_0^\infty e^{-(c+z)y}y^{a-1}dy=\frac{\varGamma(a)}{(c+z)^a}\mathpunct{\cdot}
\]
Multiplying this by $e^{-kz}z^{b-1}dz$, where $b$ and $k$, like $a$ and $c$, denote positive constants, and integrating from $z=0$ to $z=\infty$, we obtain:
\[
\int_0^\infty e^{-cy}y^{a-1}dy\int_0^\infty e^{-(k+y)z}z^{b-1}dz=\varGamma(a)\int_0^\infty\frac{e^{-kz}z^{b-1}}{(c+z)^a}dz,
\]
an equation which takes the following form if we substitute for the integral with respect to $z$ on the left-hand side its value given by formula (7):
\[
\varGamma(b)\int_0^\infty\frac{e^{-cy}y^{a-1}}{(k+y)^b}dy=\varGamma(a)\int_0^\infty\frac{e^{-kz}z^{b-1}}{(c+z)^a}dz.
\]
This relation between two transcendental functions of the same form reduces to equation (3) when we put $c=0$, $k=1$. In that case, so that neither side becomes infinite, we must assume $b>a$. Putting $a+b$ in place of $b$ thus gives precisely equation (3).

\DRule%
\par\endgroup%
\Needspace{.49\textheight}\bigskip%
\DMarkPage{L0299}{XVIII. Least squares}%
\begingroup%
\PrintInfo{\DPage{299}{XVIII}{279}\DHead{}{}}%
\PrintInfo{\DPage{300}{XVIII}{280}\DHead{}{}}%
\Folio{L0299}{Volume I\enspace / \enspace XVIII}{contents-a}{\PrintNumber{L0299}{279}--\PrintNumber{L0300}{280}}%
\begin{center}
{\Large ON}\\[2pt]
{\Large THE METHOD OF LEAST SQUARES.}

\smallskip\smallskip

{\footnotesize BY}

\smallskip\smallskip

G. LEJEUNE DIRICHLET.
\end{center}

\smallskip\smallskip

\DBand{Bericht über die Verhandlungen der Königl.\ Preuss.\ Akademie der Wissenschaften. 1836\ issue, pp.~67---68.}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{301}{XVIII}{281}\DHead{}{}\DSig{G. Lejeune Dirichlet’s Works.}{36}}%
\Folio{L0301}{Volume I\enspace / \enspace XVIII}{contents-a}{\PrintNumber{L0301}{281}}%
\begin{center}
{\large ON THE METHOD OF LEAST SQUARES.}
\end{center}

{\small\noindent [Extract from a memoir read before the Academy of Sciences on July 28, 1836, “on the question of how far, for very numerous observations, the method of least squares can be regarded as the most advantageous means of determining unknown elements among all linear combinations of the equations of condition”.]\par}

\DRule

The proof given by \textsc{Laplace} in his “Théorie analytique des probabilités” rests essentially on the assumption that the various systems of factors among which one must choose do not depend on the constant terms in the equations. If this restriction is removed, one can give systems of factors quite different from the one corresponding to the method of least squares and warranting, in general, the expectation of just as much accuracy. The simplest example of this kind is furnished by the well-known procedure for determining the value of a constant that is the immediate subject of observation. One arranges by magnitude the values given by a large odd number of observations and takes the middle one for the unknown quantity. If one seeks the bounds within which the error of the value so determined lies with a given probability, and compares these with the bounds corresponding to the arithmetic mean, to which the result of the method of least squares reduces in the present case, one finds that, at the same probability, the error bounds for the two methods are proportional to the constants:
\[
\frac{1}{\sqrt{2}f(0)}\qquad\text{and}\qquad2\sqrt{\int_0^a x^2f(x)dx}
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{302}{XVIII}{282}\DHead{282}{\footnotesize ON THE METHOD OF LEAST SQUARES.}}%
\Folio{L0302}{Volume I\enspace / \enspace XVIII}{contents-a}{\PrintNumber{L0302}{282}}%
\noindent respectively. The function $f(x)$, which is subject to the condition $f(-x)=f(x)$, expresses the law of the errors of observation, which are always assumed to lie between $-a$ and $+a$. It is clear that in general, that is, as long as no assumption is made concerning the function $f(x)$, it cannot be decided which of those constants is greater. It thus remains uncertain whether the arithmetic mean or the other procedure is preferable.

\DRule%
\par\endgroup%
\Needspace{.49\textheight}\bigskip%
\DMarkPage{L0303}{XIX. Series in two angles}%
\begingroup%
\PrintInfo{\DPage{303}{XIX}{283}\DHead{}{}\DSig{}{36\textsuperscript{*}}}%
\PrintInfo{\DPage{304}{XIX}{284}\DHead{}{}}%
\Folio{L0303}{Volume I\enspace / \enspace XIX}{contents-b}{\PrintNumber{L0303}{283}--\PrintNumber{L0304}{284}}%
\begin{center}
{\Large ON SERIES WHOSE GENERAL TERM\\
DEPENDS ON TWO ANGLES AND WHICH SERVE\\
TO EXPRESS ARBITRARY FUNCTIONS\\
BETWEEN GIVEN LIMITS.\par}
\smallskip\smallskip

{\footnotesize BY}
\smallskip\smallskip

G. LEJEUNE DIRICHLET,\\
{\scriptsize PROF. AT THE UNIVERSITY OF BERLIN.}
\end{center}
\smallskip

\DBand{\textls{Crelle}, Journal für die reine und angewandte Mathematik, vol. 17 pp. 35---56.}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{305}{XIX}{285}\DHead{}{}}%
\Folio{L0305}{Volume I\enspace / \enspace XIX}{contents-b}{\PrintNumber{L0305}{285}}%
\begin{center}
{\large ON SERIES\\
WHOSE GENERAL TERM DEPENDS ON TWO ANGLES\\
AND WHICH SERVE TO EXPRESS ARBITRARY FUNCTIONS\\
BETWEEN GIVEN LIMITS.\par}
\end{center}
\DRule

The series we propose to consider in this memoir are arranged in functions of a particular form, which \textsc{Legendre} first used in his beautiful investigations on the attraction of ellipsoids of revolution and on the figure of the planets. These functions possess a great number of remarkable properties, and series formed from them are suited to representing arbitrary functions between certain limits. The generality of this last proposition was not considered sufficiently established\DMark{*)}\PrintNote{L0305-1}{285}{\DMark{*)}\, Mécanique céleste, vol. II. p. 72.} by the considerations that lead to expansions of this kind in the theory of the attraction of spheroids, and accordingly a direct proof independent of that theory has been sought.

If $P_n$ denotes the coefficient of $\alpha^n$ in the expansion of the radical:
\[\frac{1}{\sqrt{1-2\alpha(\cos\theta\cos\theta'+\sin\theta\sin\theta'\cos(\varphi'-\varphi))+\alpha^2}},\]
the proposition in question is expressed by the equation:
\begin{equation*}\tag*{($a$)}
f(\theta,\varphi)=\frac{1}{4\pi}\Dsum\limits_{n=0}^{n=\infty}(2n+1)\int_0^\pi d\theta'\sin\theta'\int_0^{2\pi}P_nf(\theta',\varphi')d\varphi',
\end{equation*}
which holds for all values of $\theta$ and $\varphi$ between the limits $\theta=0$ and $\theta=\pi$, $\varphi=0$ and $\varphi=2\pi$, the function $f(\theta,\varphi)$ remaining entirely arbitrary between these limits and subject only to remaining finite. From the way $P_n$ is obtained, it can be proved that this coefficient, regarded as a function of the two angles $\theta$ and $\varphi$, is a rational integral expression of degree $n$ in the three quantities $\cos\theta$, $\sin\theta\cos\varphi$, $\sin\theta\sin\varphi$, and that it satisfies%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{306}{XIX}{286}\DHead{286}{\footnotesize ON SERIES WHOSE GENERAL TERM DEPENDS ON TWO ANGLES,}}%
\Folio{L0306}{Volume I\enspace / \enspace XIX}{contents-b}{\PrintNumber{L0306}{286}}%
the partial differential equation:
\begin{equation*}\tag*{($b$)}
\frac{1}{\sin\theta}\cdot\frac{\partial\left(\sin\theta\,\frac{\partial P_n}{\partial\theta}\right)}{\partial\theta}+\frac{1}{\sin^2\theta}\cdot\frac{\partial^2P_n}{\partial\varphi^2}+n(n+1)P_n=0.
\end{equation*}

Since the integrations in equation ($a$) are taken between constant limits and with respect to variables independent of $\theta$ and $\varphi$, it is evident that the general term:
\[X_n=\frac{2n+1}{4\pi}\int_0^\pi d\theta'\sin\theta'\int_0^{2\pi}P_nf(\theta',\varphi')d\varphi'\]
will likewise be a rational integral function of degree $n$ in $\cos\theta$, $\sin\theta\cos\varphi$, $\sin\theta\sin\varphi$, and will also satisfy the equation:
\begin{equation*}\tag*{($c$)}
\frac{1}{\sin\theta}\cdot\frac{\partial\left(\sin\theta\,\frac{\partial X_n}{\partial\theta}\right)}{\partial\theta}+\frac{1}{\sin^2\theta}\cdot\frac{\partial^2X_n}{\partial\varphi^2}+n(n+1)X_n=0.
\end{equation*}
Thus the proposition cited amounts to saying that an arbitrary function $f(\theta,\varphi)$ of two variables can be expressed, for all values of $\theta$ and $\varphi$ between the specified limits, by a series of the form:
\[f(\theta,\varphi)=X_0+X_1+X_2+\Dcdots{3}+X_n+\Dcdots{3},\]
in which $X_n$ is a rational integral function of degree $n$ in $\cos\theta$, $\sin\theta\cos\varphi$, $\sin\theta\sin\varphi$, such that equation ($c$) holds. Mr. \textsc{Poisson}, who applied series ($a$) to very varied questions in physics and mechanics, gave a proof of it that amounts approximately to the following\DMark{*)}\PrintNote{L0306-1}{286}{\DMark{*)}\, Journal de l’École Polyt., 19\textsuperscript{th} issue, p. 145: Additions à la connaissance des temps pour l’an 1829 et pour l’an 1831. Théorie math. de la chaleur, p. 212.}. He supposes that the terms of this series are multiplied by successive powers of a positive fraction $\alpha$, that is, he considers the series:
\[\frac{1}{4\pi}\int\!\int f(\theta',\varphi')\sin\theta'\,d\theta'\,d\varphi'\,\Dsum(2n+1)P_n\alpha^n.\]
Carrying out the operation indicated by the sign $\Dsum$, he shows that the double integral expressing the sum of the series thus modified converges to the limit $f(\theta,\varphi)$ as the fraction $\alpha$ converges to unity. From this result, which \textsc{Lagrange} had already obtained in another way\DMark{**)}\PrintNote{L0306-2}{286}{\DMark{**)}\, Journal de l’École Polyt., 15\textsuperscript{th} issue, p. 66.}, he concludes equation ($a$) by putting $\alpha=1$. We see that this procedure implicitly%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{307}{XIX}{287}\DHead{287}{\footnotesize AND WHICH SERVE TO EXPRESS ARBITRARY FUNCTIONS BETWEEN GIVEN LIMITS.}}%
\Folio{L0307}{Volume I\enspace / \enspace XIX}{contents-b}{\PrintNumber{L0307}{287}}%
makes two assumptions. It is assumed that the preceding series, whose convergence is evident as long as the quantity $\alpha$ remains less than unity, continues to converge for $\alpha=1$. It is further assumed that the value of the series corresponding to $\alpha=1$ is indeed the limit of the value it has for a fraction supposed to converge to unity. This second assumption must not be regarded as evident, for there are series whose terms are continuous functions of one and the same variable $\alpha$ and which nevertheless change by a finite amount when the variable varies by an infinitely small amount. But this cannot happen in the present case, for it can be proved generally that series proceeding in powers of a variable $\alpha$ are necessarily continuous functions of that variable as long as they remain convergent\DMark{*)}\PrintNote{L0307-1}{287}{\DMark{*)}\, On this point see a memoir by the illustrious \textsc{Abel}. Vol. I. p. 314 of \textsc{Crelle}’s Journal.\DMark{\textsuperscript{1})}}. Thus everything reduces to proving that series ($a$) converges.

To establish this essential point, the illustrious author transforms the general term by applying integration by parts twice to each of the variables $\theta'$, $\varphi'$ and taking equation ($b$) into account. Since the terms brought outside the integral sign by this double operation cancel at the limits, he introduces into the transformed integral the approximate expression given by \textsc{Laplace} for $P_n$ when the index $n$ is very large, and concludes that the very distant terms of series ($a$) ultimately become smaller than $\dfrac{A}{n\sqrt{n}}$, where $A$ denotes a constant\DMark{**)}\PrintNote{L0307-2}{287}{\DMark{**)}\, Connaissance des temps pour 1831.}\PrintNote{L0307-3}{287}{\DMark{\textsuperscript{1})}\, Oeuvres complètes de NIELS HENRIK ABEL, 1881. Vol. I. p. 223. \quad K.}. If this result is assumed to hold, the convergence of the series follows rigorously. But to arrive at it Mr. \textsc{Poisson} is obliged to make several assumptions that may fail. He supposes the first and second derivatives of $f(\theta',\varphi')$ with respect to each of the variables to remain finite. He further supposes that the function $f(\theta',\varphi')$ becomes independent of $\varphi'$ on putting $\theta'=0$. Besides these restrictions, which Mr. \textsc{Poisson} states, there are others that are equally necessary for the success of his analysis. The function $f(\theta',\varphi')$ and its two derivatives $\dfrac{\partial f(\theta',\varphi')}{\partial\theta'}$, $\dfrac{\partial f(\theta',\varphi')}{\partial\varphi'}$ must also be continuous, for otherwise the terms that integration by parts brings outside the integral sign would persist even though they disappear at the limits of integration.%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{308}{XIX}{288}\DHead{288}{\footnotesize ON SERIES WHOSE GENERAL TERM DEPENDS ON TWO ANGLES,}}%
\Folio{L0308}{Volume I\enspace / \enspace XIX}{contents-b}{\PrintNumber{L0308}{288}}%
The various circumstances that the transformation just described requires to be absent can all occur together in very simple cases. Suppose, for example, that the function $f(\theta',\varphi')$ contains only $\theta'$ and is expressed by $\cos^k\theta'$ (where $k$ denotes a positive constant less than unity) as long as $\theta'<\frac{1}{2}\pi$, and is equal to zero when $\theta'>\frac{1}{2}\pi$. In this example, to which Mr. \textsc{Poisson} applied series ($a$)\DMark{*)}\PrintNote{L0308-1}{288}{\DMark{*)}\, Connaissance des temps pour 1829 p. 348.}, the function $f(\theta')$ is continuous, but its derivative is not. It becomes infinite for $\theta'=\frac{1}{2}\pi$ and then changes abruptly to zero, which it retains throughout the interval between $\theta'=\frac{1}{2}\pi$ and $\theta'=\pi$. In this particular case the transformed general term appears as the difference of two infinite quantities.

A general remark should also be made about series ($a$), which applies equally to all other forms of expansion suited to representing arbitrary functions, that is, functions subject to no analytical law. Series of this kind, although always convergent when the function they expand does not become infinite, do not always owe this property solely to the decrease of their terms. There are cases in which convergence results from the way successive terms partly cancel through opposition of sign, so that the terms taken in absolute value would form a divergent series. Any difficulty in a complete proof of the convergence of such expansions is due chiefly to the possibility of such cases. In any event, it follows at least from this very simple remark, which would be easy to support by numerous examples, that any method of proof that took account only of the decrease of the terms is necessarily incomplete and cannot embrace all cases.

There is another procedure that can be applied to questions of this kind, free from the difficulties just described and arising naturally from the notion of the sum of an infinite sequence. Since such a sum is simply the limit to which the sum of the first $n$ terms converges when $n$ is made larger and larger, a complete proof can be obtained by determining that limit. This is the procedure I have already used to prove the%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{309}{XIX}{289}\DHead{289}{\footnotesize AND WHICH SERVE TO EXPRESS ARBITRARY FUNCTIONS BETWEEN GIVEN LIMITS.}\DSig{G. Lejeune Dirichlet’s Works.}{37}}%
\Folio{L0309}{Volume I\enspace / \enspace XIX}{contents-b}{\PrintNumber{L0309}{289}}%
formula that expresses an arbitrary function by a series arranged in sines and cosines of multiples of the variable\DMark{*)}\PrintNote{L0309-1}{289}{\DMark{*)}\, \textsc{Crelle}’s Journal, vol. IV, p. 157.\DMark{\textsuperscript{1})}}\PrintNote{L0309-2}{289}{\DMark{\textsuperscript{1})}\, P. 117 of this edition of G. Lejeune Dirichlet’s Works.\quad K.}.

Applying the same method of proof to series $(a)$ is less easy, both because the terms of this series are given by a double integration and chiefly because the function $P_n$ is more complicated than a simple sine or cosine, so that a new integral expression must be introduced in order to carry out the finite-difference integration over an undetermined number of terms. Nevertheless, if $P_n$ is put in a suitable form as a definite integral, the sum of the first $n$ terms of the series takes a fairly simple form, and the limit to which this sum converges, for increasing values of $n$, follows from the same theorem which I have already used in the memoir cited. I begin with some preliminary investigations on the coefficient $P_n$.

\par\Needspace{6\baselineskip}%
\begin{center}\S. 1.\end{center}

Let $\gamma$ denote a real angle, which we suppose to lie between 0 and $\pi$, and $\alpha$ a positive or negative fraction. The radical $\dfrac{1}{\sqrt{1-2\alpha\cos\gamma+\alpha^2}}$ can be expanded in positive powers of $\alpha$:
\begin{equation*}
\tag*{(1)}\frac{1}{\sqrt{1-2\alpha\cos\gamma+\alpha^2}}=P_0+P_1\alpha+P_2\alpha^2+\Dcdots{3}+P_n\alpha^n+\Dcdots{3}.
\end{equation*}
The coefficient $P_n$ is, as is well known, a rational integral function of $\cos\gamma$, given by:
\begin{multline*}
\tag*{(2)}P_n=\frac{1\pdot3\pdot5\Ddots{3}(2n-1)}{1\pdot2\pdot3\Ddots{3}n}\biggl[\cos^n\gamma-\frac{n(n-1)}{2(2n-2)}\cos^{n-2}\gamma\\
+\frac{n(n-1)(n-2)(n-3)}{2\pdot4(2n-1)(2n-3)}\cos^{n-4}\gamma-\Dcdots{3}\biggr].
\end{multline*}
I observe in passing that we also have:
\begin{multline*}
P_n=1-\frac{(n+1)n}{1^2}\sin^2\frac{\gamma}{2}+\frac{(n+2)(n+1)n(n-1)}{1^2\pdot2^2}\sin^4\frac{\gamma}{2}\\
-\frac{(n+3)(n+2)\Ddots{3}(n-2)}{1^2\pdot2^2\pdot3^2}\sin^6\frac{\gamma}{2}+\Dcdots{3}
\end{multline*}
\begin{multline*}
P_n=(-1)^n\biggl[1-\frac{(n+1)n}{1^2}\cos^2\frac{\gamma}{2}+\frac{(n+2)(n+1)n(n-1)}{1^2\pdot2^2}\cos^4\frac{\gamma}{2}\\
-\frac{(n+3)(n+2)\Ddots{3}(n-2)}{1^2\pdot2^2\pdot3^2}\cos^6\frac{\gamma}{2}+\Dcdots{3}\biggr],
\end{multline*}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{310}{XIX}{290}\DHead{290}{\footnotesize ON SERIES WHOSE GENERAL TERM DEPENDS ON TWO ANGLES,}}%
\Folio{L0310}{Volume I\enspace / \enspace XIX}{contents-b}{\PrintNumber{L0310}{290}}%
\begin{multline*}
P_n=\cos^{2n}\frac{\gamma}{2}\biggl[1-\Bigl(\frac{n}{1}\Bigr)^2\operatorname{tang}^2\frac{\gamma}{2}+\biggl(\frac{n(n-1)}{1\pdot2}\biggr)^2\operatorname{tang}^4\frac{\gamma}{2}\\
-\biggl(\frac{n(n-1)(n-2)}{1\pdot2\pdot3}\biggr)^2\operatorname{tang}^6\frac{\gamma}{2}+\Dcdots{3}\biggr].
\end{multline*}
These very simple expressions, which are easily proved, do not appear to have been noticed.

The same coefficient can be expanded in cosines of multiples of $\gamma\DMark{*)}$\PrintNote{L0310-1}{290}{\DMark{*)}\, Exercices de calcul intégral, vol. II. p. 248.}:
\begin{align*}
\tfrac{1}{2}P_n=\frac{1\pdot3\Ddots{3}(2n-1)}{2\pdot4\Ddots{3}2n}\cos n\gamma&+\frac{1\pdot3\Ddots{3}(2n-3)}{2\pdot4\Ddots{3}(2n-2)}\cdot\frac{1}{2}\cos(n-2)\gamma\\
&+\frac{1\pdot3\Ddots{3}(2n-5)}{2\pdot4\Ddots{3}(2n-4)}\cdot\frac{1\pdot3}{2\pdot4}\cos(n-4)\gamma+\Dcdots{3},
\end{align*}
an expression that has the advantage of showing that the absolute value of $P_n$ never exceeds unity. Indeed, the coefficients of $\cos n\gamma$, $\cos(n-2)\gamma$, \Ddots{3} are all positive, so it is evident that the absolute value of $P_n$ corresponding to any value of $\gamma$ cannot exceed the value it takes for $\gamma=0$. On the other hand, it follows from equation (1) that in this particular case $P_n$ reduces to unity.

\textsc{Laplace} showed that $P_n$ can be expressed by this definite integral\DMark{**)}\PrintNote{L0310-2}{290}{\DMark{**)}\, Mécanique céleste, vol. V. p. 32.}:
\[
P_n=\frac{1}{\pi}\int_0^\pi[\cos\gamma-\sin\gamma\cos\psi\sqrt{-1}]^n\,d\psi.
\]
It was from this expression for $P_n$ that the illustrious geometer deduced the approximate value mentioned above\DMark{***)}\PrintNote{L0310-3}{290}{\DMark{***)}\, Mécanique céleste, vol. V. p. 33. See also the supplement to vol. V. p. 2.}. He arrived at it by the beautiful method that analysis owes to him, whose object is to obtain the limiting values of definite integrals containing under the integral sign exponents assumed to increase without bound.

The object of this memoir requires that we express $P_n$ in the form of a definite integral. The preceding expression does not lend itself well to the calculations we have to make, because of the imaginary quantities it contains, which cannot be removed without the integer $n$ appearing both as an exponent and as a factor under the trigonometric sign. We shall therefore seek another integral better suited to the investigation at hand. To obtain this%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{311}{XIX}{291}\DHead{291}{\footnotesize AND WHICH SERVE TO EXPRESS ARBITRARY FUNCTIONS BETWEEN GIVEN LIMITS.}\DSig{}{37\textsuperscript{*}}}%
\Folio{L0311}{Volume I\enspace / \enspace XIX}{contents-b}{\PrintNumber{L0311}{291}}%
new expression for $P_n$, replace in equation (1) $\alpha$ by $e^{\psi\sqrt{-1}}$, where $\psi$ denotes an angle independent of $\gamma$ and lying, like it, between 0 and $\pi$.

The right-hand side of this equation takes the form $G+H\sqrt{-1}$ if, for brevity, we put:
\begin{align*}
G&=P_0+P_1\cos\psi+P_2\cos2\psi+\Dcdots{3}+P_n\cos n\psi+\Dcdots{3},\\
H&=\phantom{P_0+{}}P_1\sin\psi+P_2\sin2\psi+\Dcdots{3}+P_n\sin n\psi+\Dcdots{3}.
\end{align*}
As for the left-hand side, we find that its real part has a different expression according as $\psi$ is less than or greater than $\gamma$, and that the same is true of the coefficient of $\sqrt{-1}$. Since this real part is $\dfrac{\cos\frac{1}{2}\psi}{\sqrt{2(\cos\psi-\cos\gamma)}}$ in the first case and $\dfrac{\sin\frac{1}{2}\psi}{\sqrt{2(\cos\gamma-\cos\psi)}}$ in the second, we have:
\[
G=\frac{\cos\frac{1}{2}\psi}{\sqrt{2(\cos\psi-\cos\gamma)}}\quad\text{or}\quad G=\frac{\sin\frac{1}{2}\psi}{\sqrt{2(\cos\gamma-\cos\psi)}},
\]
according as $\psi<\gamma$ or $\psi>\gamma$. Similarly we find:
\[
H=\frac{-\sin\frac{1}{2}\psi}{\sqrt{2(\cos\psi-\cos\gamma)}}\quad\text{or}\quad H=\frac{\cos\frac{1}{2}\psi}{\sqrt{2(\cos\gamma-\cos\psi)}},
\]
according as $\psi<\gamma$ or $\psi>\gamma$.

On the other hand, by the familiar theory of series of sines and cosines, we have:
\[
P_n=\frac{2}{\pi}\int_0^\pi G\cos n\psi\,d\psi\quad\text{and}\quad P_n=\frac{2}{\pi}\int_0^\pi H\sin n\psi\,d\psi.
\]
If we split each of these integrals into two others taken between the limits 0 and $\gamma$, $\gamma$ and $\pi$, and then substitute for $G$ and $H$ their values given above, we obtain:
\begin{align*}
\tag*{(3)}P_n&=\phantom{-}\frac{2}{\pi}\int_0^\gamma\frac{\cos n\psi\cos\frac{1}{2}\psi\,d\psi}{\sqrt{2(\cos\psi-\cos\gamma)}}+\frac{2}{\pi}\int_\gamma^\pi\frac{\cos n\psi\sin\frac{1}{2}\psi\,d\psi}{\sqrt{2(\cos\gamma-\cos\psi)}},\\
\tag*{(4)}P_n&=-\frac{2}{\pi}\int_0^\gamma\frac{\sin n\psi\sin\frac{1}{2}\psi\,d\psi}{\sqrt{2(\cos\psi-\cos\gamma)}}+\frac{2}{\pi}\int_\gamma^\pi\frac{\sin n\psi\cos\frac{1}{2}\psi\,d\psi}{\sqrt{2(\cos\gamma-\cos\psi)}},
\end{align*}
It is essential to note that, by the theory cited, the right-hand side of equation (3) must be reduced to half when $n=0$, and equation (4) does not apply to this case, since $P_0$ does not occur in the series $H$.

The procedure that has just led us to this double expression for $P_n$ lacks rigor in that we have not proved that the series $G$ and%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{312}{XIX}{292}\DHead{292}{\footnotesize ON SERIES WHOSE GENERAL TERM DEPENDS ON TWO ANGLES,}}%
\Folio{L0312}{Volume I\enspace / \enspace XIX}{contents-b}{\PrintNumber{L0312}{292}}%
$H$ converge. They do in fact converge except when $\psi=\gamma$, in which case the functions of $\psi$ represented by these series become infinite. But as considering these series would require too much detail, we shall pass over them and show a posteriori, by a very simple calculation, that the preceding integrals do indeed express the coefficients in the expansion of the radical:
\[
\frac{1}{\sqrt{1-2\alpha\cos\gamma+a^2}}.
\]
Denoting by $Q_n$ the first of the two integrals in equation (3), we have:
\[
Q_n=\frac{2}{\pi}\int_0^\gamma\frac{\cos n\psi\cos\frac{1}{2}\psi}{\sqrt{2(\cos\psi-\cos\gamma)}}\,d\psi
\]
and the absolute value of $Q_n$ is evidently less than:
\[
\frac{2}{\pi}\int_0^\gamma\frac{\cos\frac{1}{2}\psi\,d\psi}{\sqrt{2(\cos\psi-\cos\gamma)}}=1.
\]
The series:
\[
\tfrac{1}{2}Q_0+Q_1\alpha+Q_2\alpha^2+\Dcdots{3}+Q_n\alpha^n+\Dcdots{3}
\]
in which $\alpha$ denotes a positive or negative fraction, therefore converges. To obtain its sum, put in place of $Q_0$, $Q_1$, $Q_2$, \Ddots{3} the expressions denoted by these letters. This gives:
\[
\frac{2}{\pi}\int_0^\gamma\frac{\cos\frac{1}{2}\psi\,d\psi}{\sqrt{2(\cos\psi-\cos\gamma)}}\,(\tfrac{1}{2}+\alpha\cos\psi+\alpha^2\cos2\psi+\Dcdots{3})
\]
or, on replacing the convergent series under the integral sign by its known value $\tfrac{1}{2}\cdot\dfrac{1-\alpha^2}{1-2\alpha\cos\psi+\alpha^2}$:
\[
\frac{1-\alpha^2}{\pi}\int_0^\gamma\frac{\cos\frac{1}{2}\psi\,d\psi}{\sqrt{2(\cos\psi-\cos\gamma)}}\cdot\frac{1}{1-2\alpha\cos\psi+\alpha^2}.
\]
The introduction of a new variable $s$ such that $s\sin\dfrac{\gamma}{2}=\sin\dfrac{\psi}{2}$ changes the integral into:
\[
\frac{1-\alpha^2}{\pi}\int_0^1\frac{ds}{\sqrt{1-s^2}}\cdot\frac{1}{(1-\alpha)^2+4\alpha s^2\sin^2\frac{1}{2}\gamma}.
\]
Carrying out the integration by the known methods, we find:
\[
\tfrac{1}{2}\cdot\frac{1+\alpha}{\sqrt{1-2\alpha\cos\gamma+\alpha^2}}=\tfrac{1}{2}Q_0+Q_1\alpha+Q_2\alpha^2+\Dcdots{3}+Q_n\alpha^n+\Dcdots{3}.
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{313}{XIX}{293}\DHead{293}{\footnotesize AND WHICH SERVE TO EXPRESS ARBITRARY FUNCTIONS BETWEEN GIVEN LIMITS.}}%
\Folio{L0313}{Volume I\enspace / \enspace XIX}{contents-b}{\PrintNumber{L0313}{293}}%
\noindent One could obtain in a similar manner the sum of the series:
\[
\tfrac{1}{2}R_0+R_1\alpha+R_2\alpha^2+\Dcdots{3}+R_n\alpha^n+\Dcdots{3},
\]
where $R_n$ denotes for brevity the second of the integrals (3). But we can reach it more simply by the following consideration. The general term:
\[
R_n\alpha^n=\frac{2}{\pi}\alpha^n\int_\gamma^\pi\frac{\cos n\psi\sin\frac{1}{2}\psi\,d\psi}{\sqrt{2(\cos\gamma-\cos\psi)}}
\]
takes the following form if we replace $\psi$ by $\pi-\psi$ and observe that $\cos n(\pi-\psi)=(-1)^n\cos n\psi$:
\[
\frac{2}{\pi}(-\alpha)^n\int_0^{\pi-\gamma}\frac{\cos n\psi\cos\frac{1}{2}\psi\,d\psi}{\sqrt{2(\cos\psi-\cos(\pi-\gamma))}}.
\]
In this form it is evident that this general term follows from the one in the series already summed, namely:
\[
Q_n\alpha^n=\frac{2}{\pi}\alpha^n\int_0^\gamma\frac{\cos n\psi\cos\frac{1}{2}\psi\,d\psi}{\sqrt{2(\cos\psi-\cos\gamma)}}
\]
on changing simultaneously $\alpha$ to $-\alpha$ and $\gamma$ to $\pi-\gamma$. Making this double change in the expression for the sum of the first series, we find for the sum of the second:
\[
\tfrac{1}{2}\cdot\frac{1-\alpha}{\sqrt{1-2\alpha\cos\gamma+\alpha^2}}=\tfrac{1}{2}R_0+R_1\alpha+R_2\alpha^2+\Dcdots{3}+R_n\alpha^n+\Dcdots{3}.
\]
Adding the two series gives:
\[
\frac{1}{\sqrt{1-2\alpha\cos\gamma+\alpha^2}}=\tfrac{1}{2}P_0+P_1\alpha+P_2\alpha^2+\Dcdots{3}+P_n\alpha^n+\Dcdots{3},
\]
where $P_n$ denotes in general the expression (3), which is what we had to show.

To verify equation (4), which does not hold for $n=0$, consider first the series whose general term is the product of $\alpha^n$ and the first of the integrals occurring in it. This general term is:
\[
-\frac{2}{\pi}\alpha^n\int_0^\gamma\frac{\sin n\psi\sin\frac{1}{2}\psi\,d\psi}{\sqrt{2(\cos\psi-\cos\gamma)}}.
\]
Giving $n$ all integer values starting from $n=1$ and taking the%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{314}{XIX}{294}\DHead{294}{\footnotesize ON SERIES WHOSE GENERAL TERM DEPENDS ON TWO ANGLES,}}%
\Folio{L0314}{Volume I\enspace / \enspace XIX}{contents-b}{\PrintNumber{L0314}{294}}%
sum, we obtain:
\begin{align*}
&-\frac{2}{\pi}\int_0^\gamma\frac{\sin\tfrac12\psi\,d\psi}{\sqrt{2(\cos\psi-\cos\gamma)}}(\alpha\sin\psi+\alpha^2\sin2\psi+\Dcdots{3})\\
={}&-\frac{2}{\pi}\int_0^\gamma\frac{\sin\tfrac12\psi\,d\psi}{\sqrt{2(\cos\psi-\cos\gamma)}}\cdot\frac{\alpha\sin\psi}{1-2\alpha\cos\psi+\alpha^2}.
\end{align*}

\noindent Observing that:
\[
\frac{\alpha\sin\psi\sin\tfrac12\psi}{1-2\alpha\cos\psi+\alpha^2}=\tfrac12\cos\tfrac12\psi-\tfrac12\cdot\frac{(1-\alpha)^2\cos\tfrac12\psi}{1-2\alpha\cos\psi+\alpha^2},
\]
the preceding expression becomes:
\[
-\frac{1}{\pi}\int_0^\gamma\frac{\cos\tfrac12\psi\,d\psi}{\sqrt{2(\cos\psi-\cos\gamma)}}+\frac{(1-\alpha)^2}{\pi}\int_0^\gamma\frac{\cos\tfrac12\psi\,d\psi}{\sqrt{2(\cos\psi-\cos\gamma)}}\cdot\frac{1}{1-2\alpha\cos\psi+\alpha^2}.
\]
Substituting their values for these two integrals, the second of which already occurred above when we summed the series $\tfrac12Q_0+Q_1\alpha+\Dcdots{3}$, gives:
\[
-\frac{1}{2}+\frac{1}{2}\,\frac{1-\alpha}{\sqrt{1-2\alpha\cos\gamma+\alpha^2}}.
\]
If we consider next the series whose general term is equal to the second of the integrals (4) multiplied by $\alpha^n$, we see, as above, that this series follows from the one just summed by changing simultaneously $\alpha$ to $-\alpha$ and $\gamma$ to $\pi-\gamma$. The sum of this new series is therefore:
\[
-\frac{1}{2}+\frac{1}{2}\,\frac{1+\alpha}{\sqrt{1-2\alpha\cos\gamma+\alpha^2}}.
\]
Combining the two results, we obtain the equation:
\[
\frac{1}{\sqrt{1-2\alpha\cos\gamma+\alpha^2}}-1=P_1\alpha+P_2\alpha^2+\Dcdots{3}+P_n\alpha^n+\Dcdots{3},
\]
in which $P_n$ is given by equation (4), which is thus verified.

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 2.
\end{center}

After these preliminaries, we shall consider the series:
\begin{equation*}\tag*{(5)}
\frac{1}{4\pi}\Dsum(2n+1)\int_0^\pi d\theta'\sin\theta'\int_0^{2\pi}P_nf(\theta',\varphi')d\varphi',
\end{equation*}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{315}{XIX}{295}\DHead{295}{\footnotesize AND WHICH SERVE TO EXPRESS ARBITRARY FUNCTIONS BETWEEN GIVEN LIMITS.}}%
\Folio{L0315}{Volume I\enspace / \enspace XIX}{contents-b}{\PrintNumber{L0315}{295}}%
\noindent the summation sign extending to every integer value of $n$ from zero to infinity, and the function $f(\theta',\varphi')$ being given arbitrarily from $\theta'=0$, $\varphi'=0$ to $\theta'=\pi$, $\varphi'=2\pi$. The only assumption is that this function does not become infinite between these limits. As for $P_n$, it is the coefficient of $\alpha^n$ in the expansion of the radical:
\[
\frac{1}{\sqrt{1-2\alpha(\cos\theta\cos\theta'+\sin\theta\sin\theta'\cos(\varphi'-\varphi))+\alpha^2}}.
\]
This coefficient is obtained by supposing:
\[
\cos\gamma=\cos\theta\cos\theta'+\sin\theta\sin\theta'\cos(\varphi'-\varphi)
\]
in one of the expressions for $P_n$ obtained in the preceding section.

To sum series (5) we shall consider the sum of its first $n+1$ terms and show that this sum converges to a limit as the integer $n$ is increased without bound. Suppose first that $\theta=0$, a case to which that of any value of this variable will then be very easy to reduce. We have $\cos\gamma=\cos\theta'$, and $P_n$ does not contain the variable $\varphi'$. If for brevity we put:
\[
\frac{1}{2\pi}\int_0^{2\pi}f(\theta',\varphi')d\varphi'=F(\theta')
\]
and write $\gamma$ in place of $\theta'$, the sum of the first $n+1$ terms of the series becomes:
\[
S=\tfrac12\int_0^\pi[P_0+3P_1+5P_2+\Dcdots{3}+(2n+1)P_n]F(\gamma)\sin\gamma\,d\gamma.
\]
With the letter $\theta'$ replaced by $\gamma$, the expressions of $P_0$, $P_1$, $P_2$, \Ddots{3} are precisely those given by equations (3) and (4), without any change.

The preceding sum can be split into the following two:
\begin{align*}
T&=\tfrac12\int_0^\pi(P_0+P_1+P_2+\Dcdots{3}+P_n)F(\gamma)\sin\gamma\,d\gamma,\\
U&=\phantom{\tfrac12}\int_0^\pi(P_1+2P_2+\Dcdots{3}+nP_n)F(\gamma)\sin\gamma\,d\gamma,
\end{align*}
which we shall examine one after the other. On introducing into the first the expressions for $P_0$, $P_1$, \Ddots{3}, $P_n$ given by equation (3), and taking into account%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{316}{XIX}{296}\DHead{296}{\footnotesize ON SERIES WHOSE GENERAL TERM DEPENDS ON TWO ANGLES,}}%
\Folio{L0316}{Volume I\enspace / \enspace XIX}{contents-b}{\PrintNumber{L0316}{296}}%
the familiar formula:
\[
1+2\cos\psi+2\cos2\psi+\Dcdots{3}+2\cos n\psi=\frac{\sin\tfrac12(2n+1)\psi}{\sin\tfrac12\psi},
\]
we obtain:
\begin{align*}
T=\frac{1}{2\pi}\int_0^\pi d\gamma\,F(\gamma)\sin\gamma\biggl(&\int_0^\gamma\frac{\cos\tfrac12\psi}{\sqrt{2(\cos\psi-\cos\gamma)}}\cdot\frac{\sin\tfrac12(2n+1)\psi\,d\psi}{\sin\tfrac12\psi}\\
&+\int_\gamma^\pi\frac{\sin\tfrac12\psi}{\sqrt{2(\cos\gamma-\cos\psi)}}\cdot\frac{\sin\tfrac12(2n+1)\psi\,d\psi}{\sin\tfrac12\psi}\biggr).
\end{align*}
Although the integrations with respect to $\psi$ must be taken between limits depending on the variable $\gamma$ with respect to which the other integration is taken, one can easily reverse the order of the two integrations. For this it is enough to use the formula:
\begin{equation*}\tag*{(6)}
\int_0^a dx\int_0^x\varphi(x,y)dy=\int_0^a dy\int_y^a\varphi(x,y)dx,
\end{equation*}
which is very easy to prove and becomes quite evident when considered geometrically. Indeed, if we take $x$, $y$, $\varphi(x,y)$ as the rectangular coordinates of an arbitrary point of a curved surface, we see at once that both of the preceding integrals represent the portion of space bounded by this surface, the plane of $x$, $y$, and the three planes perpendicular to the latter whose equations are $y=0$, $x=a$, and $y=x$.

The first part of $T$ is transformed by identifying it with the left-hand side of the preceding equality and replacing that side by the right-hand side. We proceed in the reverse direction for the second part of $T$. In this way we find:
\[
T=\frac{1}{2\pi}\int_0^\pi\frac{\sin\tfrac12(2n+1)\psi}{\sin\tfrac12\psi}\varPi(\psi)d\psi,
\]
where, for brevity, we put:
\[
\varPi(\psi)=\cos\tfrac12\psi\int_\psi^\pi\frac{F(\gamma)\sin\gamma\,d\gamma}{\sqrt{2(\cos\psi-\cos\gamma)}}+\sin\tfrac12\psi\int_0^\psi\frac{F(\gamma)\sin\gamma\,d\gamma}{\sqrt{2(\cos\gamma-\cos\psi)}}.
\]
The expression $\varPi(\psi)$ is a function of $\psi$ that remains finite for every value of $\psi$ between 0 and $\pi$. Indeed, if we denote by $M$ the largest value in absolute magnitude of $F(\gamma)$ from $\gamma=0$ to $\gamma=\pi$, it is evident that the%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{317}{XIX}{297}\DHead{297}{\footnotesize AND WHICH SERVE TO EXPRESS ARBITRARY FUNCTIONS BETWEEN GIVEN LIMITS.}\DSig{G. Lejeune Dirichlet’s Works.}{38}}%
\Folio{L0317}{Volume I\enspace / \enspace XIX}{contents-b}{\PrintNumber{L0317}{297}}%
absolute value of the integral:
\[
\int_\psi^\pi\frac{F(\gamma)\sin\gamma\,d\gamma}{\sqrt{2(\cos\psi-\cos\gamma)}}
\]
is less than:
\[
M\int_\psi^\pi\frac{\sin\gamma\,d\gamma}{\sqrt{2(\cos\psi-\cos\gamma)}}=2M\cos\tfrac12\psi.
\]
The other integral is less than $2M\sin\tfrac12\psi$, and consequently $\varPi(\psi)$ is less than $2M$.

Since $\varPi(\psi)$ does not become infinite, one readily determines the limit to which $T$ converges by means of a theorem arising in the theory of series of sines and cosines. Putting $\psi=2\beta$ gives:
\[
T=\frac{1}{\pi}\int_0^{\frac{\pi}{2}}\frac{\sin(2n+1)\beta}{\sin\beta}\varPi(2\beta)d\beta
\]
and we conclude immediately from this theorem (see the note at the end of the memoir) that the limit of $T$ for indefinitely increasing values of $n$ equals $\tfrac12\varPi(0)$. Taking into account what $\varPi(\psi)$ represents, one finds:
\[
\varPi(0)=\int_0^\pi F(\gamma)\cos\tfrac12\gamma\,d\gamma.
\]
The limit to which $T$ converges is therefore $\tfrac12\int_0^\pi F(\gamma)\cos\tfrac12\gamma\,d\gamma$.

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 3.
\end{center}

We now turn to $U$. Substituting for $P_1$, $P_2$, \Ddots{3}, $P_n$ the expressions given by equation (4), and then reversing the order of integrations by means of formula (6), we obtain:
\begin{equation*}\tag*{(7)}
U=\frac{2}{\pi}\int_0^\pi\varTheta(\psi)(\sin\psi+2\sin2\psi+\Dcdots{3}+n\sin n\psi)d\psi,
\end{equation*}
where for brevity we put:
\[
\varTheta(\psi)=-\sin\tfrac12\psi\int_\psi^\pi\frac{F(\gamma)\sin\gamma\,d\gamma}{\sqrt{2(\cos\psi-\cos\gamma)}}+\cos\tfrac12\psi\int_0^\psi\frac{F(\gamma)\sin\gamma\,d\gamma}{\sqrt{2(\cos\gamma-\cos\psi)}}.
\]
Since the two integrals contained in $\varTheta(\psi)$ are the same as those occurring in $\varPi(\psi)$, we conclude, as before, that the function $\varTheta(\psi)$ does not become infinite. But we must also prove that $\varTheta(\psi)$ is a continuous function, that is, that it changes by imperceptible degrees as $\psi$%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{318}{XIX}{298}\DHead{298}{\footnotesize ON SERIES WHOSE GENERAL TERM DEPENDS ON TWO ANGLES,}}%
\Folio{L0318}{Volume I\enspace / \enspace XIX}{contents-b}{\PrintNumber{L0318}{298}}%
is made to increase in like manner from $\psi=0$ to $\psi=\pi$. This property holds even if the function $F(\gamma)$ that enters into the composition of $\varTheta(\psi)$ is discontinuous, that is, even if the curve whose abscissa is $\gamma$ and whose ordinate is $F(\gamma)$ consists of noncontiguous parts. It is still understood that $F(\gamma)$ must remain finite, a condition evidently satisfied whenever it holds for the function $f(\theta',\varphi')$ from which $F(\gamma)$ is derived. The same property belongs also to $\varPi(\psi)$, but there was no need to take it into account in examining $T$.

To prove the property stated, it plainly suffices to show that it holds for each of the integrals contained in $\varTheta(\psi)$. If in the second of these two integrals $\psi$ increases by the positive quantity $\varepsilon$, the increment of the integral will be
\[
\int_0^{\psi+\varepsilon}\frac{F(\gamma)\sin\gamma\,d\gamma}{\sqrt{2(\cos\gamma-\cos(\psi+\varepsilon))}}-\int_0^\psi\frac{F(\gamma)\sin\gamma\,d\gamma}{\sqrt{2(\cos\gamma-\cos\psi)}}.
\]
This difference can be written in the form:
\[
-\int_0^\psi F(\gamma)\biggl[\frac{\sin\gamma}{\sqrt{2(\cos\gamma-\cos\psi)}}-\frac{\sin\gamma}{\sqrt{2(\cos\gamma-\cos(\psi+\varepsilon))}}\biggr]d\gamma+\int_\psi^{\psi+\varepsilon}\frac{F(\gamma)\sin\gamma\,d\gamma}{\sqrt{2(\cos\gamma-\cos(\psi+\varepsilon))}}.
\]
Since the factor multiplying $F(\gamma)$ in the first of these two integrals evidently stays positive throughout the limits of integration, it is plain that the integral is less in absolute value than the integral of this factor taken between the same limits and multiplied by the largest absolute value of $F(\gamma)$, which we denote by $M$ as above.

When the integration is carried out, we find that the absolute value of the integral cannot exceed:
\[
2M[\sin\tfrac12\psi-\sin\tfrac12(\psi-\varepsilon)+\sqrt{\sin\tfrac12\varepsilon\sin(\psi+\tfrac12\varepsilon)}].
\]
Similarly we find that the absolute value of the second integral is less than:
\[
2M\sqrt{\sin\tfrac12\varepsilon\sin(\psi+\tfrac12\varepsilon)}.
\]
Since the preceding expressions vanish with $\varepsilon$, it follows that the increment of the integral:
\[
\int_0^\psi\frac{F(\gamma)\sin\gamma\,d\gamma}{\sqrt{2(\cos\gamma-\cos\psi)}},
\]
corresponding to an infinitely small increase in the variable $\psi$, is%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{319}{XIX}{299}\DHead{299}{\footnotesize AND WHICH SERVE TO EXPRESS ARBITRARY FUNCTIONS BETWEEN GIVEN LIMITS.}\DSig{}{38\textsuperscript{*}}}%
\Folio{L0319}{Volume I\enspace / \enspace XIX}{contents-b}{\PrintNumber{L0319}{299}}%
itself an infinitely small quantity. This integral is therefore a continuous function of $\psi$.

The same reasoning applies to the other integral contained in $\varTheta(\psi)$ and establishes the continuity of this function.

It is evident from inspection of the expression for this function alone that it vanishes at the two limits $\psi=0$ and $\psi=\pi$, that is, that we have the two equations:
\begin{equation*}
\varTheta(0)=0,\qquad\varTheta(\pi)=0.\tag*{(8)}
\end{equation*}

Put for brevity $\frac{d\varTheta(\psi)}{d\psi}=\varTheta'(\psi)$, and let us see what value $\varTheta'(\psi)$ takes when $\psi$ takes the particular value 0. If for a moment we denote by $r$ and $s$ the two integrals contained in $\varTheta(\psi)$, we have:
\[
\varTheta(\psi)=-r\sin\tfrac{1}{2}\psi+s\cos\tfrac{1}{2}\psi,
\]
and on differentiating:
\[
\varTheta'(\psi)=-\tfrac{1}{2}r\cos\tfrac{1}{2}\psi-\tfrac{1}{2}s\sin\tfrac{1}{2}\psi-\frac{dr}{d\psi}\sin\tfrac{1}{2}\psi+\frac{ds}{d\psi}\cos\tfrac{1}{2}\psi.
\]
For $\psi=0$, we evidently have:
\[
r=\int_0^{\pi}F(\gamma)\cos\tfrac{1}{2}\gamma\,d\gamma,\qquad s=0.
\]
To determine $\frac{ds}{d\psi}$ in the same case, observe that since $s=0$, $\frac{ds}{d\psi}$ is evidently the limit of the ratio:
\[
\frac{1}{\varepsilon}\int_0^{\varepsilon}\frac{F(\gamma)\sin\gamma\,d\gamma}{\sqrt{2(\cos\gamma-\cos\varepsilon)}},
\]
as the positive quantity $\varepsilon$ decreases indefinitely. This ratio lies between the two quantities:
\[
\frac{g}{\varepsilon}\int_0^{\varepsilon}\frac{\sin\gamma\,d\gamma}{\sqrt{2(\cos\gamma-\cos\varepsilon)}}\quad\text{and}\quad\frac{h}{\varepsilon}\int_0^{\varepsilon}\frac{\sin\gamma\,d\gamma}{\sqrt{2(\cos\gamma-\cos\varepsilon)}},
\]
or, equivalently, between these two:
\[
g\,\frac{\sin\frac{1}{2}\varepsilon}{\frac{1}{2}\varepsilon}\quad\text{and}\quad h\,\frac{\sin\frac{1}{2}\varepsilon}{\frac{1}{2}\varepsilon},
\]
where $g$ and $h$ denote the extreme values of $F(\gamma)$ in the interval of integration. Since the preceding expressions converge to the limit $F(0)$, we have $\frac{ds}{d\psi}=F(0)$ for the particular value $\psi=0$. Similarly one could find the value of $\frac{dr}{d\psi}$ corresponding to $\psi=0$, a value that we need only in order to make sure it cannot be infinite. From the foregoing%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{320}{XIX}{300}\DHead{300}{\footnotesize ON SERIES WHOSE GENERAL TERM DEPENDS ON TWO ANGLES,}}%
\Folio{L0320}{Volume I\enspace / \enspace XIX}{contents-b}{\PrintNumber{L0320}{300}}%
determinations, we conclude:
\begin{equation*}
\varTheta'(0)=F(0)-\tfrac{1}{2}\int_0^{\pi}F(\gamma)\cos\tfrac{1}{2}\gamma\,d\gamma.\tag*{(9)}
\end{equation*}
This established, return to expression (7) for $U$. If the sequence:
\[
\sin\psi+2\sin2\psi+\Dcdots{3}+n\sin n\psi
\]
is put in the form:
\[
-\frac{d}{d\psi}(\tfrac{1}{2}+\cos\psi+\cos2\psi+\Dcdots{3}+\cos n\psi)=-\tfrac{1}{2}\,\frac{d}{d\psi}\,\frac{\sin(2n+1)\frac{1}{2}\psi}{\sin\frac{1}{2}\psi},
\]
we have:
\[
U=-\frac{1}{\pi}\int_0^{\pi}\varTheta(\psi)\frac{d}{d\psi}\,\frac{\sin(2n+1)\frac{1}{2}\psi}{\sin\frac{1}{2}\psi}\,d\psi.
\]
Integrating by parts, we find:
\[
U=\frac{1}{\pi}\int_0^{\pi}\varTheta'(\psi)\,\frac{\sin(2n+1)\frac{1}{2}\psi}{\sin\frac{1}{2}\psi}\,d\psi,
\]
the term:
\[
-\varTheta(\psi)\,\frac{\sin(2n+1)\frac{1}{2}\psi}{\sin\frac{1}{2}\psi}
\]
brought outside the integral sign by this operation vanishing. This follows 1\textsuperscript{st} from the two equations (8), by which $\varTheta(\psi)$ vanishes at the limits, and 2\textsuperscript{nd} from the fact that the function $\varTheta(\psi)$ remains continuous throughout the interval of integration, as we showed above.

In this form it is evident from the theorem already cited (see the note at the end of the memoir) that $U$ converges to the limit $\varTheta'(0)$, or, equivalently by equation (9), to the limit:
\[
F(0)-\tfrac{1}{2}\int_0^{\pi}F(\gamma)\cos\tfrac{1}{2}\gamma\,d\gamma.
\]
It is essential to observe that this result remains correct even if the function $\varTheta'(\psi)$ becomes infinite for certain particular values of $\psi$. Although $\varTheta(\psi)$ always remains finite, the same is not always true of the derived function $\varTheta'(\psi)$. Indeed, it would be easy to verify that $\varTheta'(\psi)$ necessarily becomes infinite for certain particular values of the variable $\psi$ whenever the function $F(\gamma)$, on which $\varTheta(\psi)$ depends, is discontinuous.

But, as already stated, this circumstance does not prevent the theorem in the note from applying, since the condition required by this theorem, namely that the integral $\int_0^{\psi}\varTheta'(\psi)\,d\psi=\varTheta(\psi)$ remain finite, is evidently satisfied.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{321}{XIX}{301}\DHead{301}{\footnotesize AND WHICH SERVE TO EXPRESS ARBITRARY FUNCTIONS BETWEEN GIVEN LIMITS.}}%
\Folio{L0321}{Volume I\enspace / \enspace XIX}{contents-b}{\PrintNumber{L0321}{301}}%
Combining the results just obtained, we conclude that the sum $S=T+U$ converges to the limit $F(0)$ for increasing values of $n$. It follows that series (5), on supposing $\theta=0$, converges and has sum $F(0)$, and since we have put above:
\[
F(\theta')=\frac{1}{2\pi}\int_0^{2\pi}f(\theta',\varphi')\,d\varphi',
\]
this sum is given by the integral $\frac{1}{2\pi}\int_0^{2\pi}f(0,\varphi')\,d\varphi'$.

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 4.
\end{center}

To pass more easily to the general case, in which $\theta$ and $\varphi$ are given arbitrary values in series (5), it is convenient to present in geometrical form the result just reached. For this, consider a spherical surface of radius unity. Draw through a fixed point of this surface a great-circle arc, which we also regard as fixed and as extended on one side only. The position of any point of the surface will be determined as soon as one knows the great-circle arc between that point and the fixed point, and the spherical angle that this arc makes with the fixed arc. Denote these two spherical polar coordinates by $\theta'$ and $\varphi'$. Evidently one covers the entire surface by giving $\theta'$ all the values from $\theta'=0$ to $\theta'=\pi$, and $\varphi'$ all the values from $\varphi'=0$ to $\varphi'=2\pi$, and it is equally evident that the surface element in these coordinates is expressed by $\sin\theta'\,d\theta'\,d\varphi'$. Since the function $f(\theta',\varphi')$ is thus given for the entire surface, we see that the integral:
\[
F(\theta')=\frac{1}{2\pi}\int_0^{2\pi}f(\theta',\varphi')\,d\varphi'
\]
is the mean of all values of this function corresponding to the various points on the circumference of a small circle drawn with the origin as center and with spherical radius equal to $\theta'$. If the function $f(\theta',\varphi')$ becomes independent of the angle $\varphi'$ on putting $\theta'=0$, we have:
\[
F(0)=\frac{1}{2\pi}\int_0^{2\pi}f(0,\varphi')\,d\varphi'=f(0,\varphi'),
\]
and the sum of series (5) will coincide with the value of the function at the origin of coordinates. But in the general case, where putting $\theta'=0$ does not eliminate $\varphi'$, the function $f(\theta',\varphi')$ will have infinitely many different values at this origin and will be discontinuous in all directions around%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{322}{XIX}{302}\DHead{302}{\footnotesize ON SERIES WHOSE GENERAL TERM DEPENDS ON TWO ANGLES,}}%
\Folio{L0322}{Volume I\enspace / \enspace XIX}{contents-b}{\PrintNumber{L0322}{302}}%
this point. Since the sum of the series is always expressed by $\frac{1}{2\pi}\int_0^{2\pi}f(0,\varphi')\,d\varphi'$, it will then be the mean of all these infinitely many values. We may therefore say generally that series (5), on putting $\theta=0$, has for its sum the mean of all the values of $f(\theta',\varphi')$ on the circumference of an infinitely small circle centered at the origin of coordinates.

To pass from the case $\theta=0$ to the case where $\theta$ and $\varphi$ are arbitrary but less than $\pi$ and $2\pi$, respectively, one could transfer the origin to the point whose spherical coordinates are $\theta$ and $\varphi$. But we can dispense with this calculation by carefully examining the general term in the two cases.

In both cases the general term is expressed by a double integral over the whole spherical surface, whose element is the product of two factors. The first:
\[
f(\theta',\varphi')\sin\theta'\,d\theta'\,d\varphi'
\]
expressing the surface element multiplied by the value of $f(\theta',\varphi')$ at that element, is the same in both cases, and only the other factor $P_n$ differs. In the first case, this factor $P_n$ is a certain function of the spherical distance $\theta'$ from the surface element to the origin of coordinates, and in the second, $P_n$ is the same function of $\gamma$, with $\gamma$ given by the equation:
\[
\cos\gamma=\cos\theta\cos\theta'+\sin\theta\sin\theta'\cos(\varphi'-\varphi).
\]
Now we know from trigonometry that $\gamma$ is the distance between the two points having coordinates $\theta$, $\varphi$ and $\theta'$, $\varphi'$. It is therefore evident that the two cases differ only in that the origin from which distances are measured, which in the first case coincides with the origin of coordinates, is in the second case at the arbitrary point $(\theta,\varphi)$. The series is thus of the same kind in both cases, and since we have proved convergence of the series in the first case and at the same time obtained its sum, we can transfer the result found above to the general case. We thus find that series (5) converges and that its sum is expressed by the mean of all the values of the function $f(\theta',\varphi')$ corresponding to the different points on the circumference of an infinitely small circle centered at $(\theta,\varphi)$. This statement embraces all cases.

If the point $(\theta,\varphi)$ is not one of those around which the function given arbitrarily over the whole spherical surface is discontinuous, the preceding mean will coincide with $f(\theta,\varphi)$, which is then the sum of series (5), as we had to show.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{323}{XIX}{303}\DHead{303}{\footnotesize AND WHICH SERVE TO EXPRESS ARBITRARY FUNCTIONS BETWEEN GIVEN LIMITS.}}%
\Folio{L0323}{Volume I\enspace / \enspace XIX}{contents-b}{\PrintNumber{L0323}{303}}%
To clarify this statement by a very simple example, suppose we draw an arbitrary spherical polygon and take the arbitrary function $f(\theta',\varphi')$ to be equal to unity at all points in the interior of the polygon and to zero at all exterior points. Thus in series (5) we have to replace $f(\theta',\varphi')$ by unity and extend the double integration only over the surface of the polygon. Once the terms of the series are completely determined in this way, if we substitute any values of $\theta$ and $\varphi$ into the series, its corresponding value is unity or zero according as the point whose coordinates are $\theta$, $\varphi$ lies inside or outside the polygon. In the intermediate case, when the point $(\theta,\varphi)$ belongs to the boundary of the polygon, the mean of all the values of $f(\theta',\varphi')$ corresponding to the various points on the circumference of the infinitely small circle is evidently $\frac{1}{2}$, which is therefore also the value of the series. But this result itself ceases to be correct when the point $(\theta,\varphi)$ belongs to two different parts of the boundary, that is, when the coordinates $\theta$, $\varphi$ are those of a vertex of the polygon. It follows from the general statement that the sum of the series is then equal to the angle at that vertex divided by four right angles.

\par\Needspace{6\baselineskip}%
\begin{center}
\S.~5.
\end{center}

Having proved that a function $f(\theta,\varphi)$, given arbitrarily from $\theta=0$, $\varphi=0$ to $\theta=\pi$, $\varphi=2\pi$, can be expressed by a convergent series whose general term $X_n$ is a rational integral expression of degree $n$ in the quantities $\cos\theta$, $\sin\theta\cos\varphi$, $\sin\theta\sin\varphi$, such that equation ($c$) is satisfied, we still have to show that the same function admits only one expansion of this kind. For this it suffices to prove that, if $Y_m$ is an expression of the same kind as $X_n$ and of degree $m$, we always have\DMark{*)}\PrintNote{L0323-1}{303}{\DMark{*)}\, Mécanique céleste. Vol. II. p. 31.}:
\begin{equation*}
\tag*{($d$)}
\int\!\int X_nY_m\sin\theta\,d\theta\,d\varphi=0,
\end{equation*}
where the integrations extend from $\theta=0$, $\varphi=0$ to $\theta=\pi$, $\varphi=2\pi$, and the indices $n$ and $m$ are assumed distinct. First replace $X_n$ in the preceding integral by the two terms equivalent to it by equation ($c$). If we eliminate by integration by parts the derivatives thereby introduced and then take account of the partial differential equation which $Y_m$ is assumed to%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{324}{XIX}{304}\DHead{304}{\footnotesize ON SERIES WHOSE GENERAL TERM DEPENDS ON TWO ANGLES,}}%
\Folio{L0324}{Volume I\enspace / \enspace XIX}{contents-b}{\PrintNumber{L0324}{304}}%
satisfy, we obtain:
\[
[n(n+1)-m(m+1)]\int\!\int X_nY_m\sin\theta\,d\theta\,d\varphi=0,
\]
a result which agrees with equation ($d$).

This being established, if the function $f(\theta,\varphi)$, supposed completely given for all values of $\theta$ and $\varphi$ between $\theta=0$, $\varphi=0$ and $\theta=\pi$, $\varphi=2\pi$, admitted two different expansions, we would have between those limits:
\[
Y_0+Y_1+Y_2+\Dcdots{3}+Y_n+\Dcdots{3}=Z_0+Z_1+Z_2+\Dcdots{3}+Z_n+\Dcdots{3},
\]
where $Z_n$ denotes an expression of the same kind as $Y_n$. Putting $X_n=Y_n-Z_n$, the expression $X_n$ is evidently still of the same kind, and we conclude that:
\[
X_0+X_1+X_2+\Dcdots{3}+X_n+\Dcdots{3}=0.
\]

Since this equality holds between the specified limits, if we integrate it between the same limits after multiplying it by $X_n\sin\theta\,d\theta\,d\varphi$, all terms except one disappear by virtue of equation ($d$), and we obtain:
\[
\int\!\int X_n^2\sin\theta\,d\theta\,d\varphi=0,
\]
whence it follows that $X_n=0$ identically, as we had to prove.

It may be worth pointing out that the important property just recalled does not belong exclusively to series whose general terms satisfy equation ($c$), as some seem to have thought. On the contrary, it holds for every other form of expansion suited to expressing an arbitrary function. The terms of such an expansion are always completely determined when the function is given over the entire interval on which it can be chosen at will. Thus, for example, a function $f(x)$ given from $x=0$ to $x=\pi$ admits only one expansion of the form:
\[
a_1\sin x+a_2\sin2x+\Dcdots{3}+a_n\sin nx+\Dcdots{3},
\]
and we necessarily have $a_n=\frac{2}{\pi}\int_0^{\pi}\sin nx\,f(x)\,dx$.

Since $P_n$, considered with respect to the variables $\theta$, $\varphi$, is of the same kind as $X_n$, we have by equation ($d$):
\[
\int\!\int P_nY_m\sin\theta\,d\theta\,d\varphi=0,
\]
where $n$ is still assumed distinct from $m$. Let $Y'_m$ be what $Y_m$ becomes when $\theta$, $\varphi$ are replaced in it by $\theta'$, $\varphi'$. On putting $\theta'$, $\varphi'$%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{325}{XIX}{305}\DHead{305}{\footnotesize AND WHICH SERVE TO EXPRESS ARBITRARY FUNCTIONS BETWEEN GIVEN LIMITS.}\DSig{G. Lejeune Dirichlet’s Works.}{39}}%
\Folio{L0325}{Volume I\enspace / \enspace XIX}{contents-b}{\PrintNumber{L0325}{305}}%
in place of $\theta$, $\varphi$, and at the same time putting the unprimed pair in place of the primed pair, which leaves the coefficient $P_n$ unchanged, the preceding equation gives:
\[
\int\!\int P_nY'_m\sin\theta'\,d\theta'\,d\varphi'=0.
\]
This being established, if we suppose the function in equation ($a$), namely $f(\theta,\varphi)$, to reduce to $Y_m$, every term on the right-hand side except the one with index $m$ vanishes by virtue of the preceding equation, and we obtain:
\begin{equation*}
\tag*{($e$)}
Y_m=\frac{2m+1}{4\pi}\int_0^{\pi}d\theta'\sin\theta'\int_0^{2\pi}P_mY'_m\,d\varphi',
\end{equation*}
a remarkable result that one often has occasion to use.

\par\Needspace{9\baselineskip}%
\begin{center}
\textbf{\Large Addition to the preceding memoir.}
\end{center}

We have the following two theorems:

“If the function $f(\beta)$ remains finite from $\beta=0$ to $\beta=h$ (where $0<h\overset{=}{<}\frac{1}{2}\pi$), the integral $\int_0^h f(\beta)\frac{\sin k\beta}{\sin\beta}\,d\beta$ converges to $\frac{1}{2}\pi f(0)$ if the positive quantity $k$ becomes infinite.”

“If the function $f(\beta)$ remains finite from $\beta=g$ to $\beta=h$ (where $0<g<h\overset{=}{<}\frac{1}{2}\pi$), the integral $\int_g^h f(\beta)\frac{\sin k\beta}{\sin\beta}\,d\beta$ vanishes for $k=\infty$.”

These two theorems, the first of which is the one we used in the preceding memoir, are demonstrated very simply by supposing first that the function $f(\beta)$ remains continuous and either always increasing or always decreasing between the limits of integration\DMark{*)}\PrintNote{L0325-1}{305}{\DMark{*)}\, \textsc{Crelle}’s Journal. Vol. IV, p. 165.\DMark{\textsuperscript{1})}}\PrintNote{L0325-2}{305}{\DMark{\textsuperscript{1})}\, P. 128 of this edition of G. Lejeune Dirichlet’s Works.\qquad K.}, and then passing to the general case in which this function is discontinuous and alternately increasing and decreasing between those limits. This is done by splitting the integrals into others between whose limits neither of these circumstances occurs, and whose values corresponding to $k=\infty$ therefore follow immediately from the first case.

To complete the analysis by which we determined the limit of the expression $U$ (\S.~3), it is essential to observe that the first of the preceding theorems remains correct even if the function $f(\beta)$ becomes infinite for one or more values of $\beta$ different from zero and lying between $\beta=0$ and $\beta=h$, provided that in this case the integral $\int_0^{\beta}f(\beta)\,d\beta=F(\beta)$ remains finite and continuous from $\beta=0$ to $\beta=h$.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{326}{XIX}{306}\DHead{306}{\footnotesize ON SERIES WHOSE GENERAL TERM DEPENDS ON TWO ANGLES ETC.}}%
\Folio{L0326}{Volume I\enspace / \enspace XIX}{contents-b}{\PrintNumber{L0326}{306}}%
To see this, suppose that $f(\beta)$ becomes infinite only for $\beta=c$. The same reasoning extends without difficulty to more values. Denote by $\varepsilon$ a positive quantity that we shall suppose fixed while $k$ increases without bound, and split the integral $\int_0^h f(\beta)\frac{\sin k\beta}{\sin\beta}\,d\beta$ into four others, having the respective limits:
\[
0\text{ and }c-\varepsilon,\quad c-\varepsilon\text{ and }c,\quad c\text{ and }c+\varepsilon,\quad c+\varepsilon\text{ and }h.
\]

Since the function $f(\beta)$ does not become infinite between the limits of the first and fourth of these new integrals, these integrals become respectively $\frac{1}{2}\pi f(0)$ and $0$ for $k=\infty$. As for the other two, observe that the arbitrary quantity $\varepsilon$ can be chosen so small that $f(\beta)$ always keeps the same sign from $\beta=c-\varepsilon$ to $\beta=c$ and that the same holds for the interval between $\beta=c$ and $\beta=c+\varepsilon$. The latter sign may, moreover, differ from the former, since $f(\beta)$ can change sign on passing through infinity.

(This would happen, for example, if $f(\beta)=-\frac{1}{2\sqrt{c-\beta}}$ as long as $\beta<c$, and $f(\beta)=\frac{1}{2\sqrt{\beta-c}}$ when $\beta>c$. In that case $F(\beta)$ would be $\sqrt{c-\beta}-\sqrt{c}$ or $\sqrt{\beta-c}-\sqrt{c}$ according as $\beta<c$ or $\beta>c$, and would therefore satisfy the condition stated above, since the preceding expressions are continuous functions of $\beta$ and coincide for $\beta=c$.)

This being established, it is evident that the second and third integrals will be, in absolute value and \textls{for every value of} $k$, less than the respective quantities:
\[
\frac{F(c)-F(c-\varepsilon)}{\sin(c-\varepsilon)},\quad\frac{F(c+\varepsilon)-F(c)}{\sin c}.
\]

Since $F(\beta)$ is by hypothesis a continuous function of $\beta$, and since $c$ differs from zero and from every other multiple of $\pi$ (for $c<\frac{1}{2}\pi$), we see that the preceding values can be made smaller than any given quantity by choosing $\varepsilon$ sufficiently small.

On the other hand, we have seen that however small the fixed quantity $\varepsilon$ is supposed to be, the sum of the other two integrals always converges for increasing values of $k$ to the limit $\frac{1}{2}\pi f(0)$. This will therefore also be the limit of the integral $\int_0^h f(\beta)\frac{\sin k\beta}{\sin\beta}\,d\beta$ for $k=\infty$, as we had to prove.

\DRule%
\par\endgroup%
\Needspace{.49\textheight}\bigskip%
\DMarkPage{L0327}{XX. Arithmetic progression, notice}%
\begingroup%
\PrintInfo{\DPage{327}{XX}{307}\DHead{}{}\DSig{}{39\textsuperscript{*}}}%
\PrintInfo{\DPage{328}{XX}{308}\DHead{}{}}%
\Folio{L0327}{Volume I\enspace / \enspace XX}{contents-b}{\PrintNumber{L0327}{307}--\PrintNumber{L0328}{308}}%
\begin{center}
{\Large PROOF OF A THEOREM\\
ON ARITHMETIC PROGRESSIONS.}

\smallskip

{\footnotesize BY}

\smallskip

G. LEJEUNE DIRICHLET.
\end{center}

\smallskip{}

\DBand{Bericht über die Verhandlungen der Königl. Preuss. Akademie der Wissenschaften.\ \ 1837 issue, pp. 108---110.}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{329}{XX}{309}\DHead{}{}}%
\Folio{L0329}{Volume I\enspace / \enspace XX}{contents-b}{\PrintNumber{L0329}{309}}%
\begin{center}
{\large PROOF OF A THEOREM\\
ON ARITHMETIC PROGRESSIONS.}
\end{center}

\begingroup\small\noindent [Extract from a memoir read before the Academy of Sciences on July 27, 1837, “on the theorem that every arithmetic progression whose first term and common difference have no common factor contains infinitely many prime numbers.”]\par\endgroup

\DRule

Until now there has been no rigorous proof of the theorem

\begingroup\leftskip=2.2em\noindent that every arithmetic progression whose first term and common difference have no common factor contains infinitely many prime numbers.\par\endgroup

\noindent This theorem is of some importance for higher arithmetic, both because it can be used as a lemma in various investigations and because it is to be regarded as the complement of one of the most beautiful theories in this part of science, namely the theory of the linear forms of the prime divisors of quadratic expressions. If, for example, we infer from the fundamental theorem of this theory, the so-called law of reciprocity, that the expression $x^2+7$ has as divisors all the primes of the three forms $7n+1$, $7n+2$, $7n+4$, and only those, the distribution of these prime divisors among those forms remains entirely undecided. Until the theorem mentioned above is proved, it is conceivable that one or two of the forms named contain no prime numbers at all.

As for the proof of the theorem on arithmetic progressions, only a brief indication can be given here for the case in which the common difference of the progression is an odd prime number $p$. For this case the proof, which bears a certain analogy to the considerations%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{330}{XX}{310}\DHead{310}{\footnotesize PROOF OF A THEOREM ON ARITHMETIC PROGRESSIONS.}}%
\Folio{L0330}{Volume I\enspace / \enspace XX}{contents-b}{\PrintNumber{L0330}{310}}%
developed by \textsc{Euler} in the chapter \textit{de seriebus ex evolutione productorum ortis} of his \textit{Introductio in analysin infinitorum}\DMark{*)}\PrintNote{L0330-1}{310}{\DMark{*)}\, Vol. I, Ch. XV.}, takes essentially the following form:

If $\alpha$ is a primitive root modulo the prime $p$, the remainders:
\[
a_0,\quad a_1,\quad a_2,\quad \Ddots{3},\quad a_{p-2}
\]
of the powers:
\[
\alpha^0,\quad \alpha^1,\quad \alpha^2,\quad \Ddots{3},\quad \alpha^{p-2},
\]
coincide, apart from order, with the numbers:
\[
1,\quad 2,\quad 3,\quad \Ddots{3},\quad p-1
\]
and the proof of the theorem mentioned requires showing in this case that each of the $p-1$ forms:
\[
np+a_0,\quad np+a_1,\quad np+a_2,\quad \Ddots{3},\quad np+a_{p-2}
\]
contains infinitely many prime numbers.

Let $q$ be any prime number distinct from $p$, whose index shall be called $\mu$, so that:
\[
a^\mu\equiv q\Dmod{p},
\]
further, let $\omega$ be a root of the equation:
\begin{equation*}
\tag*{(1)}
\omega^{p-1}-1=0,
\end{equation*}
and form the geometric series:
\[
\frac{1}{1-\omega^\mu\,\frac{1}{q^s}}=1+\omega^\mu\,\frac{1}{q^s}+\omega^{2\mu}\,\frac{1}{q^{2s}}+\Dcdots{3},
\]
in which $s$ is positive and greater than \textit{one}. If we multiply together the similar equations corresponding to all $q$, that is, to all primes with the sole exception of $p$, then take natural logarithms of both sides, and finally expand the logarithms on the left-hand side in powers of $\omega$, omitting throughout by (1) the multiples of $p-1$ from the exponents of these powers, we obtain:
\[
G_0+H_0+(G_1+H_1)\omega+\Dcdots{3}+(G_{p-2}+H_{p-2})\omega^{p-2}=\log L,
\]
where $L$ denotes the infinite series:%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{331}{XX}{311}\DHead{311}{\footnotesize PROOF OF A THEOREM ON ARITHMETIC PROGRESSIONS.}}%
\Folio{L0331}{Volume I\enspace / \enspace XX}{contents-b}{\PrintNumber{L0331}{311}}%
\[
\Dsum\limits_{n=0}^{n=\infty}\left(\frac{1}{(np+1)^s}+\frac{1}{(np+a_1)^s}\,\omega+\Dcdots{3}+\frac{1}{(np+a_{p-2})^s}\,\omega^{p-2}\right),
\]
\noindent and $G_m$ denotes the sum obtained by raising to the power $-s$ each prime of the form $np+a_m$. The rule for forming $H_m$ is also easy to discern. This equation holds for all the roots of equation (1), which, as is well known, if $\omega$ is suitably chosen, can be represented by:
\[
1,\quad \omega,\quad \omega^2,\quad \Ddots{3},\quad \omega^{p-2}
\]
and it therefore represents $p-1$ distinct equations corresponding to these roots.

Solving for $G_m+H_m$ from these equations gives:
\[
G_m+H_m=\frac{1}{p-1}\,(\log L_0+\omega^{-m}\log L_1+\omega^{-2m}\log L_2+\Dcdots{3}+\omega^{-(p-2)m}\log L_{p-2}),
\]
where:
\[
L_0,\quad L_1,\quad \Ddots{3},\quad L_{p-2}
\]
are, at the respective roots:
\[
1,\quad \omega,\quad \Ddots{3},\quad \omega^{p-2}
\]
the values of $L$.

If now $s$ is made to decrease and to approach unity indefinitely, $L_0$ and therefore $\log L_0$ grow beyond all bounds, while:
\[
L_1,\quad L_2,\quad \Ddots{3},\quad L_{p-2}
\]
approach finite limits. Thus:
\[
\log L_1,\quad \log L_2,\quad \Ddots{3},\quad \log L_{p-2}
\]
remain finite for $s=1$ if the values that:
\[
L_1,\quad L_2,\quad \Ddots{3},\quad L_{p-2}
\]
take for $s=1$ are all different from zero. It is easy to prove that this is the case for all of them except $L_{\frac{p-1}{2}}$, which requires a detailed investigation. This investigation shows that the limiting value of $L_{\frac{p-1}{2}}$, when $p$ has the form $4\nu+3$, is expressed by:
\[
\frac{\pi}{p\sqrt{p}}\,(B-A)
\]
where $\pi$ denotes half the circumference for radius \textit{one}, and $A$, $B$ denote the sums, respectively, of the quadratic residues and non-residues modulo $p$%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{332}{XX}{312}\DHead{312}{\footnotesize PROOF OF A THEOREM ON ARITHMETIC PROGRESSIONS.}}%
\Folio{L0332}{Volume I\enspace / \enspace XX}{contents-b}{\PrintNumber{L0332}{312}}%
that are less than $p$. It is easily proved that $B>A$ always holds. If $p$ has the form $4\nu+1$, the limiting value of $L_{\frac{p-1}{2}}$, which in this case too is different from zero, is given by a logarithm and is related to the least numbers $g$, $h$ that satisfy the equation $g^2-ph^2=1$.

It follows that as $s$ approaches unity, the first term $\log L_0$ on the right-hand side of the preceding equation, and it alone, increases without bound. The whole right-hand side therefore does so, and the left-hand side $G_m+H_m$ also becomes infinite for $s=1$. But it is easy to see that $H_m$ remains finite in this case, whence it follows at once that the sum of the reciprocals of the primes of the form $np+a_m$ is infinite and consequently that there are infinitely many primes of this form.

\DRule%
\par\endgroup%
\Needspace{.58\textheight}\bigskip%
\DMarkPage{L0333}{XXI. Primes in arithmetic progressions}%
\begingroup%
\PrintInfo{\DPage{333}{XXI}{313}\DHead{}{}\DSig{G. Lejeune Dirichlet’s Works.}{40}}%
\PrintInfo{\DPage{334}{XXI}{314}\DHead{}{}}%
\Folio{L0333}{Volume I\enspace / \enspace XXI}{contents-b}{\PrintNumber{L0333}{313}--\PrintNumber{L0334}{314}}%
\begin{center}
{\Large\textbf{PROOF OF THE THEOREM THAT EVERY INFINITE\\
ARITHMETIC PROGRESSION WHOSE FIRST\\
TERM AND COMMON DIFFERENCE ARE INTEGERS\\
WITH NO COMMON FACTOR\\
CONTAINS INFINITELY MANY PRIMES.}\par}

\smallskip

{\small BY\par}

\smallskip

G. LEJEUNE DIRICHLET.
\end{center}

\DBand{Abhandlungen der Königlich Preussischen Akademie der Wissenschaften for 1837, pp. 45---81.}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{335}{XXI}{315}\DHead{}{}\DSig{}{40\textsuperscript{*}}}%
\Folio{L0335}{Volume I\enspace / \enspace XXI}{contents-b}{\PrintNumber{L0335}{315}}%
\newcommand{\turnedc}{\leavevmode\hbox{\pdfsave\pdfsetmatrix{-1 0 0 -1}\llap{\lower1ex\hbox{c}}\pdfrestore\phantom{c}}}
\begin{center}
{\large\textbf{PROOF OF THE THEOREM\\
THAT EVERY INFINITE ARITHMETIC PROGRESSION\\
WHOSE FIRST TERM AND COMMON DIFFERENCE ARE INTEGERS\\
WITH NO COMMON FACTOR CONTAINS INFINITELY\\
MANY PRIMES.}\par}

{\small [Read before the Academy of Sciences on 27 July 1837.]\par}
\end{center}
\DRule

A careful examination of the natural sequence of primes reveals many properties whose general validity can be made as probable as one wishes by continued induction, although finding a proof that meets every demand of rigour presents the greatest difficulties. One of the most remarkable results of this kind appears when all the terms of the sequence are divided by one and the same number, which may otherwise be chosen arbitrarily. Apart from the primes that divide the divisor and hence occur among the initial terms of the sequence, all the other primes leave a remainder relatively prime to the divisor. What emerges as the division continues is that every remainder of this kind recurs without end. In fact, if for any two such remainders we count how often each has appeared up to a given term, the ratio of those counts tends to unity as the division is continued further. If we set aside the increasing uniformity with which the individual remainders occur and restrict the observation to the unceasing recurrence of each, it can be expressed in the proposition “that every infinite arithmetic progression whose first term and common difference have no common factor contains infinitely many primes.”%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{336}{XXI}{316}\DHead{316}{\footnotesize PROOF OF A THEOREM ON THE NUMBER OF PRIMES,}}%
\Folio{L0336}{Volume I\enspace / \enspace XXI}{contents-b}{\PrintNumber{L0336}{316}}%
Until now there has been no satisfactory proof of this simple proposition, desirable as such a proof was in view of the numerous applications that can be made of it. The only mathematician who, to my knowledge, has attempted to establish this theorem is \textsc{Legendre}\DMark{*)}\PrintNote{L0336-1}{316}{\DMark{*)}\, Théorie des Nombres. 4\textsuperscript{th} Part. \S. IX.}. For him, besides the attraction that lay in the difficulty of the subject, this investigation must have had a particular interest because he had used the stated property of an arithmetic progression as a lemma in earlier work. \textsc{Legendre} makes the proposition to be proved depend on the problem of finding the greatest number of consecutive terms of an arithmetic progression that can be divisible by given primes, but solves this problem by induction alone. When one attempts to prove the solution to this maximum problem which he found in this way, and which is remarkable for the simplicity of its form, one encounters great difficulties which I have been unable to overcome. Only after abandoning entirely the path taken by \textsc{Legendre} did I arrive at a fully rigorous proof of the theorem on arithmetic progressions. The proof I have found, which I have the honour of presenting to the Academy in this memoir, is not purely arithmetical, but rests in part on the consideration of continuously varying quantities. In view of the novelty of the principles used, it seemed advisable to treat the special case in which the common difference of the progression is an odd prime before proving the theorem in full generality.

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 1.
\end{center}

Let $p$ be an odd prime and $c$ a primitive root of it, so that the remainders of the powers
\[c^0,\quad c^1,\quad c^2,\quad \Ddots{3},\quad c^{p-2},\]
on division by $p$ coincide, apart from their order, with the numbers
\[1,\quad 2,\quad 3,\quad \Ddots{3},\quad p-1.\]
If $n$ is a number not divisible by $p$, then, following \textsc{Gauss}, we shall call the exponent $\gamma<p-1$ that satisfies the congruence $c^\gamma\equiv n\Dmod{p}$%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{337}{XXI}{317}\DHead{317}{\footnotesize CONTAINED IN INFINITE ARITHMETIC PROGRESSIONS.}}%
\Folio{L0337}{Volume I\enspace / \enspace XXI}{contents-b}{\PrintNumber{L0337}{317}}%
the index of $n$ and, if necessary, denote it by $\gamma_n$. The choice of primitive root $c$ is immaterial, provided that we keep the one first chosen. For the indices just defined, the following proposition is easy to prove. The index of a product is the remainder on dividing the sum of the indices of its factors by $p-1$. Note also that we always have $\gamma_1=0$, $\gamma_{p-1}=\frac{1}{2}(p-1)$ and that $\gamma_n$ is even or odd according as $n$ is a quadratic residue or a quadratic non-residue of $p$, or, using \textsc{Legendre}’s notation, according as
\[\Dleg{n}{p}=+1\quad\text{or}\quad\Dleg{n}{p}=-1\]
holds.

Now let $q$ be any prime other than $p$ (including 2) and let $s$ be a positive quantity greater than unity. Denote by $\omega$ any root of the equation
\begin{equation*}\tag*{(1)}
\omega^{p-1}-1=0
\end{equation*}
and form the geometric series
\begin{equation*}\tag*{(2)}
\frac{1}{1-\omega^\gamma\frac{1}{q^s}}=1+\omega^\gamma\frac{1}{q^s}+\omega^{2\gamma}\frac{1}{q^{2s}}+\omega^{3\gamma}\frac{1}{q^{3s}}+\Dcdots{3},
\end{equation*}
in which $\gamma$ denotes the index of $q$. Suppose we substitute for $q$ all primes other than $p$ and multiply together the equations so obtained. We then obtain a series on the right whose law of formation is easily recognised. Indeed, if $n$ is any integer not divisible by $p$ and we set $n=q'^{m'}q''^{m''}\Ddots{3}$, where $q'$, $q''$, \Ddots{3} denote distinct primes, the general term will have the form
\[\omega^{m'\gamma_{q'}+m''\gamma_{q''}+\Dcdots{3}}\frac{1}{n^s}.\]
Now we have
\[m'\gamma_{q'}+m''\gamma_{q''}+\Dcdots{3}\equiv\gamma_n\Dmod{p-1},\]
and consequently by (1)
\[\omega^{m'\gamma_{q'}+m''\gamma_{q''}+\Dcdots{3}}=\omega^{\gamma_n}.\]

Thus we have the equation
\begin{equation*}\tag*{(3)}
\Dprod\frac{1}{1-\omega^\gamma\frac{1}{q^s}}=\Dsum\omega^\gamma\frac{1}{n^s}=L,
\end{equation*}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{338}{XXI}{318}\DHead{318}{\footnotesize PROOF OF A THEOREM ON THE NUMBER OF PRIMES,}}%
\Folio{L0338}{Volume I\enspace / \enspace XXI}{contents-b}{\PrintNumber{L0338}{318}}%
\noindent where the product extends over the entire sequence of primes with the sole exception of $p$, while the sum extends over all integers from 1 to $\infty$ that are not divisible by $p$. The letter $\gamma$ stands for $\gamma_q$ on the left and $\gamma_n$ on the right.

The equation just obtained represents $p-1$ distinct equations, which we obtain by giving $\omega$ its $p-1$ values. As is well known, these $p-1$ distinct values can be expressed as powers of one of them, $\varOmega$, when this is suitably chosen. They are then
\[\varOmega^0,\quad \varOmega^1,\quad \varOmega^2,\quad \Ddots{3},\quad \varOmega^{p-2}.\]

In keeping with this representation, we shall write the different values $L$ of the series or product as
\begin{equation*}\tag*{(4)}
L_0,\quad L_1,\quad L_2,\quad \Ddots{3},\quad L_{p-2}
\end{equation*}
and it is evident that $L_0$ and $L_{\frac{1}{2}(p-1)}$ have a meaning independent of the choice of $\varOmega$ and correspond respectively to $\omega=1$ and $\omega=-1$.

Before proceeding, we must explain why we assumed above that $s>1$. The necessity of this restriction becomes clear when we consider the essential difference between two kinds of infinite series. If we replace each term by its absolute value, or by its modulus if it is imaginary, two cases can arise. Either there is a finite quantity that always exceeds the sum of any number of these absolute values or moduli, however many are taken, or no finite number, however large, satisfies this condition. In the first case the series always converges and has a definite sum entirely independent of the arrangement of its terms, whether these proceed in only one dimension or in two or more dimensions and form what is called a double or multiple series. In the second case the series \textls{may} still converge, but this property, as well as the sum of the series, will depend essentially on the order in which the terms follow one another. If the series converges for a given order, a change in that order may destroy its convergence or, if it does not, the sum of the series may become quite different. For example, of%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{339}{XXI}{319}\DHead{319}{\footnotesize CONTAINED IN INFINITE ARITHMETIC PROGRESSIONS.}}%
\Folio{L0339}{Volume I\enspace / \enspace XXI}{contents-b}{\PrintNumber{L0339}{319}}%
the two series made up of the same terms,
\begin{gather*}
1-\frac{1}{\sqrt{2}}+\frac{1}{\sqrt{3}}-\frac{1}{\sqrt{4}}+\frac{1}{\sqrt{5}}-\frac{1}{\sqrt{6}}+\Dcdots{3},\\
1+\frac{1}{\sqrt{3}}-\frac{1}{\sqrt{2}}+\frac{1}{\sqrt{5}}+\frac{1}{\sqrt{7}}-\frac{1}{\sqrt{4}}+\Dcdots{3}
\end{gather*}
only the first converges, whereas the following series
\begin{gather*}
1-\frac{1}{2}+\frac{1}{3}-\frac{1}{4}+\frac{1}{5}-\frac{1}{6}+\Dcdots{3},\\
1+\frac{1}{3}-\frac{1}{2}+\frac{1}{5}+\frac{1}{7}-\frac{1}{4}+\Dcdots{3}
\end{gather*}
both converge but have quite different sums.

As for our infinite series $L$, it is easy to see that it belongs to the first of the two classes just distinguished only if we assume $s>1$. Under this assumption, if we write $L=\lambda+\mu\sqrt{-1}$, the values $\lambda$ and $\mu$ are finite and completely determined. If we now denote by
\[
f_m+g_m\sqrt{-1}
\]
the product of the first $m$ factors of the form
\[
\frac{1}{1-\omega^{\gamma}\frac{1}{q^s}},
\]
taking these factors in any order, we can always choose $m$ large enough for these first $m$ factors to include all those for which $q<h$, where $h$ denotes any integer. Once $m$ has reached this size, each of the two differences $f_m-\lambda$ and $g_m-\mu$ will evidently remain in absolute value smaller than
\[
\frac{1}{h^s}+\frac{1}{(h+1)^s}+\Dcdots{3},
\]
however much further $m$ increases. Under the assumption $s>1$, the expression
\[
\frac{1}{h^s}+\frac{1}{(h+1)^s}+\Dcdots{3}
\]
can be made as small as desired by taking $h$ sufficiently large. This proves that the infinite product in (3) has a value independent of the order of its factors and equal to the series $L$. If, on the other hand, $s=1$ or $s<1$,%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{340}{XXI}{320}\DHead{320}{\footnotesize PROOF OF A THEOREM ON THE NUMBER OF PRIMES,}}%
\Folio{L0340}{Volume I\enspace / \enspace XXI}{contents-b}{\PrintNumber{L0340}{320}}%
this proof ceases to apply, and in fact the infinite product in this case no longer has, in general, any definite value independent of the order of its factors. If one could prove the existence of a limiting value for the indefinitely continued multiplication with a given order of factors, equation (3), properly understood, would still hold, but would no longer be of essential use in determining this value. Indeed, if $q'$, $q''$, $q'''$, \Ddots{3} are the values of $q$ corresponding to the assumed order, one would have to regard the series $L$ as a multiple series. It would have to be arranged by taking first the terms in which $n$ contains only the prime factor $q'$, then those of the remaining terms in which $n$ contains no prime factors other than $q'$ and $q''$, and so on. The necessity of giving the terms this particular order would make summing the series as difficult as investigating the product itself. The series has an advantage over the product in simplicity only if the order of its terms is arbitrary, or at least does not depend on the prime factors in $n$.

\par\Needspace{6\baselineskip}%
\begin{center}
\S.~2.
\end{center}

If we set $s=1+\varrho$, equation (3) remains valid however small we take the positive quantity $\varrho$. We shall now examine how the series $L$ in this equation varies when $\varrho$ is made infinitely small. In this respect the series behaves quite differently according as $\omega$ is equal to positive unity or takes some other value. To begin with the first case, namely the investigation of $L_0$, consider the sum
\[
S=\frac{1}{k^{1+\varrho}}+\frac{1}{(k+1)^{1+\varrho}}+\frac{1}{(k+2)^{1+\varrho}}+\Dcdots{3},
\]
in which $k$ denotes a positive constant. If in the well-known formula
\[
\int_0^1 x^{k-1}\log^{\varrho}\left(\frac{1}{x}\right)dx=\frac{\varGamma(1+\varrho)}{k^{1+\varrho}}
\]
we replace $k$ successively by $k$, $k+1$, $k+2$, \Ddots{3} and add, we obtain
\[
S=\frac{1}{\varGamma(1+\varrho)}\int_0^1\log^{\varrho}\left(\frac{1}{x}\right)\frac{x^{k-1}}{1-x}\,dx.
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{341}{XXI}{321}\DHead{321}{\footnotesize CONTAINED IN INFINITE ARITHMETIC PROGRESSIONS.}\DSig{G. Lejeune Dirichlet’s Works.}{41}}%
\Folio{L0341}{Volume I\enspace / \enspace XXI}{contents-b}{\PrintNumber{L0341}{321}}%
\noindent If we add $\frac{1}{\varrho}$ while subtracting
\[
\frac{1}{\varrho}=\frac{\varGamma(\varrho)}{\varGamma(1+\varrho)}=\frac{1}{\varGamma(1+\varrho)}\int_0^1\log^{\varrho-1}\left(\frac{1}{x}\right)dx,
\]
this equation becomes
\[
S=\frac{1}{\varrho}+\frac{1}{\varGamma(1+\varrho)}\int_0^1\left(\frac{x^{k-1}}{1-x}-\frac{1}{\log\left(\frac{1}{x}\right)}\right)\log^{\varrho}\left(\frac{1}{x}\right)dx,
\]
where for an infinitely small $\varrho$ the finite limit
\[
\int_0^1\left(\frac{x^{k-1}}{1-x}-\frac{1}{\log\left(\frac{1}{x}\right)}\right)dx
\]
is approached by the second term.

If instead of the series $S$ we consider the more general series containing two positive constants $a$ and $b$,
\[
\frac{1}{b^{1+\varrho}}+\frac{1}{(b+a)^{1+\varrho}}+\frac{1}{(b+2a)^{1+\varrho}}+\Dcdots{3},
\]
we need only put it in the form
\[
\frac{1}{a^{1+\varrho}}\left(\frac{1}{\left(\frac{b}{a}\right)^{1+\varrho}}+\frac{1}{\left(\frac{b}{a}+1\right)^{1+\varrho}}+\frac{1}{\left(\frac{b}{a}+2\right)^{1+\varrho}}+\Dcdots{3}\right)
\]
and compare it with $S$ to see at once that it equals an expression of the form
\[
\frac{1}{a}\cdot\frac{1}{\varrho}+\varphi(\varrho),
\]
where $\varphi(\varrho)$ approaches a finite limit as $\varrho$ becomes infinitely small.

The series $L_0$ under investigation consists of $p-1$ partial series of the form
\[
\frac{1}{m^{1+\varrho}}+\frac{1}{(p+m)^{1+\varrho}}+\frac{1}{(2p+m)^{1+\varrho}}+\Dcdots{3},
\]
where we must substitute successively
\[
m=1,\quad 2,\quad \Ddots{3},\quad p-1
\]
We therefore have
\begin{equation*}
L_0=\frac{p-1}{p}\cdot\frac{1}{\varrho}+\varphi(\varrho),\tag*{(5)}
\end{equation*}
where again $\varphi(\varrho)$ is a function of $\varrho$ which for an infinitely small $\varrho$ takes a%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{342}{XXI}{322}\DHead{322}{\footnotesize PROOF OF A THEOREM ON THE NUMBER OF PRIMES,}}%
\Folio{L0342}{Volume I\enspace / \enspace XXI}{contents-b}{\PrintNumber{L0342}{322}}%
finite value. From the preceding discussion it could easily be expressed by a definite integral, but this is unnecessary for our purpose. Equation (5) shows that $L_0$, for an infinitely small $\varrho$, takes the value $\infty$ in such a way that $L_0-\frac{p-1}{p}\cdot\frac{1}{\varrho}$ remains finite.

\par\Needspace{6\baselineskip}%
\begin{center}
\S.~3.
\end{center}

Now that we have found how our series varies when $\omega=1$ and $s$ decreases towards unity, we must extend the same investigation to the remaining roots $\omega$ of the equation $\omega^{p-1}-1=0$. Although the sum of the series $L$ is independent of the order of its terms as long as $s>1$, it will be advantageous for this investigation to imagine the terms following one another in increasing order of $n$. Under this assumption,
\[
\Dsum\omega^{\gamma}\frac{1}{n^s}
\]
is a function of $s$ that remains continuous and finite for all positive values of $s$. In particular, if we set $s=1+\varrho$ and let $\varrho$ become infinitely small, the limit approached by the value of the series, which is independent of the order of the terms, is expressed by
\[
\Dsum\omega^{\gamma}\frac{1}{n}
\]
which would not necessarily be so with another ordering, since then $\Dsum\omega^{\gamma}\frac{1}{n}$ can differ from $\Dsum\omega^{\gamma}\frac{1}{n^{1+\varrho}}$ by a finite quantity or can even have no value at all.

To prove the assertion just made, let $h$ be any positive integer and express the sum of the first $h(p-1)$ terms of the series
\[
\Dsum\omega^{\gamma}\frac{1}{n^s}
\]
using the formula, already used above and valid for every positive $s$,
\[
\int_0^1 x^{n-1}\log^{s-1}\left(\frac{1}{x}\right)dx=\frac{\varGamma(s)}{n^s}
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{343}{XXI}{323}\DHead{323}{\footnotesize CONTAINED IN INFINITE ARITHMETIC PROGRESSIONS.}\DSig{}{41\textsuperscript{*}}}%
\Folio{L0343}{Volume I\enspace / \enspace XXI}{contents-b}{\PrintNumber{L0343}{323}}%
\noindent by a definite integral. We thus obtain for this sum
\[
\frac{1}{\varGamma(s)}\int_0^1\frac{\frac{1}{x}f(x)}{1-x^p}\log^{s-1}\left(\frac{1}{x}\right)dx-\frac{1}{\varGamma(s)}\int_0^1\frac{\frac{1}{x}f(x)}{1-x^p}x^{hp}\log^{s-1}\left(\frac{1}{x}\right)dx,
\]
where, for brevity, we have set
\[
f(x)=\omega^{\gamma_1}x+\omega^{\gamma_2}x^2+\Dcdots{3}+\omega^{\gamma_{p-1}}x^{p-1}.
\]
If, as we assume, $\omega$ is not $=1$, the polynomial $\frac{1}{x}f(x)$ is divisible by $1-x$, for we have
\[
f(1)=\omega^{\gamma_1}+\omega^{\gamma_2}+\Dcdots{3}+\omega^{\gamma_{p-1}}=1+\omega+\Dcdots{3}+\omega^{p-2}=0.
\]
If we therefore cancel the common factor $1-x$ from the numerator and denominator of the fraction under the integral sign, that fraction becomes
\[
\frac{t+u\sqrt{-1}}{1+x+x^2+\Dcdots{3}+x^{p-1}},
\]
where $t$ and $u$ denote polynomials with real coefficients. If $T$ and $U$ are the greatest absolute values of $t$ and $u$ between $x=0$ and $x=1$, then the real and imaginary parts of the second integral
\[
\frac{1}{\varGamma(s)}\int_0^1\frac{\frac{1}{x}f(x)}{1-x^p}x^{hp}\log^{s-1}\left(\frac{1}{x}\right)dx
\]
are evidently smaller respectively than
\begin{align*}
\frac{T}{\varGamma(s)}\int_0^1 x^{hp}\log^{s-1}\left(\frac{1}{x}\right)dx&=\frac{T}{(hp+1)^s},\\
\frac{U}{\varGamma(s)}\int_0^1 x^{hp}\log^{s-1}\left(\frac{1}{x}\right)dx&=\frac{U}{(hp+1)^s},
\end{align*}
and the integral therefore vanishes for $h=\infty$. Hence the series
\[
\Dsum\omega^{\gamma}\frac{1}{n^s}
\]
converges with the assumed ordering of its terms, and its sum is given by the expression
\[
\Dsum\omega^{\gamma}\frac{1}{n^s}=\frac{1}{\varGamma(s)}\int_0^1\frac{\frac{1}{x}f(x)}{1-x^p}\log^{s-1}\left(\frac{1}{x}\right)dx.
\]
This function of $s$, as long as $s>0$, is itself continuous and%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{344}{XXI}{324}\DHead{324}{\footnotesize PROOF OF A THEOREM ON THE NUMBER OF PRIMES,}}%
\Folio{L0344}{Volume I\enspace / \enspace XXI}{contents-b}{\PrintNumber{L0344}{324}}%
finite, and its derivative with respect to $s$ has the same properties. To see this it is enough to differentiate with respect to $s$ and to note that $\varGamma(s)$ and $\frac{d\varGamma(s)}{ds}$ are likewise continuous and finite, and that $\varGamma(s)$ does not vanish as long as $s$ remains positive.

Let us therefore set
\[
\frac{1}{\varGamma(s)}\int_0^1\frac{\frac{1}{x}f(x)}{1-x^p}\log^{s-1}\left(\frac{1}{x}\right)dx=\psi(s)+\chi(s)\sqrt{-1},
\]
where $\psi(s)$ and $\chi(s)$ denote real functions. By a well-known theorem we have, for positive $\varrho$,
\begin{equation*}
\psi(1+\varrho)=\psi(1)+\varrho\psi'(1+\delta\varrho),\quad\chi(1+\varrho)=\chi(1)+\varrho\chi'(1+\varepsilon\varrho),\tag*{(6)}
\end{equation*}
where for brevity we have written
\[
\psi'(s)=\frac{d\psi(s)}{ds},\quad\chi'(s)=\frac{d\chi(s)}{ds}
\]
and $\delta$ and $\varepsilon$ denote positive fractions depending on $\varrho$.

Of course for $\omega=-1$ we have
\[
\chi(s)=0
\]
and when we pass from an imaginary root $\omega$ to its conjugate $\frac{1}{\omega}$, $\psi(s)$ keeps the same value while $\chi(s)$ takes the opposite value.

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 4.
\end{center}

We must now show that the finite limit which
\[
\Dsum\omega^\gamma\frac{1}{n^{1+\varrho}},
\]
approaches under the assumption that $\omega$ does not denote the root 1, as the positive quantity $\varrho$ is made infinitely small, is nonzero. According to the preceding section, this limit is
\[
\Dsum\omega^\gamma\frac{1}{n}
\]
and it is given by the integral
\[
\Dsum\omega^\gamma\frac{1}{n}=-\int_0^1\frac{\frac{1}{x}f(x)}{x^p-1}dx
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{345}{XXI}{325}\DHead{325}{\footnotesize CONTAINED IN INFINITE ARITHMETIC PROGRESSIONS.}}%
\Folio{L0345}{Volume I\enspace / \enspace XXI}{contents-b}{\PrintNumber{L0345}{325}}%
\noindent which can easily be expressed in logarithms and trigonometric functions.

Any linear factor of the denominator $x^p-1$ has the form
\[
x-e^{\frac{2m\pi}{p}\sqrt{-1}},
\]
where $m$ is to be taken from the sequence 0, 1, 2, \Ddots{3}, $p-1$. If we decompose
\[
\frac{\frac{1}{x}f(x)}{x^p-1}
\]
into partial fractions, then by the familiar formulas the numerator of the fraction
\[
\frac{A_m}{x-e^{\frac{2m\pi}{p}\sqrt{-1}}}
\]
is given by the expression
\[
\frac{\frac{1}{x}f(x)}{px^{p-1}}
\]
in which we must set $x=e^{\frac{2m\pi}{p}\sqrt{-1}}$. Thus we have
\[
A_m=\frac{1}{p}f\left(e^{\frac{2m\pi}{p}\sqrt{-1}}\right).
\]
Substituting this value and noting that $A_0=0$, we obtain
\[
\Dsum\omega^\gamma\frac{1}{n}=-\frac{1}{p}\Dsum f\left(e^{\frac{2m\pi}{p}\sqrt{-1}}\right)\int_0^1\frac{dx}{x-e^{\frac{2m\pi}{p}\sqrt{-1}}},
\]
where the sum on the right extends from $m=1$ to $m=p-1$.

The function
\[
f\left(e^{\frac{2m\pi}{p}\sqrt{-1}}\right)
\]
is the familiar one that occurs in the division of the circle, and it can easily be reduced to
\[
f\left(e^{\frac{2\pi}{p}\sqrt{-1}}\right)
\]
Indeed, we have
\[
f\left(e^{\frac{2m\pi}{p}\sqrt{-1}}\right)=\Dsum\omega^{\gamma_g}e^{gm\frac{2\pi}{p}\sqrt{-1}},
\]
where the sum extends from $g=1$ to $g=p-1$. If we replace $gm$ by its remainder $h$ modulo $p$, then 1, 2, \Ddots{3}, $p-1$ are the distinct%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{346}{XXI}{326}\DHead{326}{\footnotesize PROOF OF A THEOREM ON THE NUMBER OF PRIMES,}}%
\Folio{L0346}{Volume I\enspace / \enspace XXI}{contents-b}{\PrintNumber{L0346}{326}}%
values of $h$, and by $gm\equiv h\Dmod{p}$ we have
\[
\gamma_g\equiv\gamma_h-\gamma_m\Dmod{p-1}.
\]
If at the same time we write $\gamma_h-\gamma_m$ for $\gamma_g$, as we may by the equation $\omega^{p-1}-1=0$, we obtain
\[
f\left(e^{\frac{2m\pi}{p}\sqrt{-1}}\right)=\omega^{-\gamma_m}\Dsum\omega^{\gamma_h}e^{h\frac{2\pi}{p}\sqrt{-1}}=\omega^{-\gamma_m}f\left(e^{\frac{2\pi}{p}\sqrt{-1}}\right).
\]
The equation above thus becomes
\[
\Dsum\omega^\gamma\frac{1}{n}=-\frac{1}{p}f\left(e^{\frac{2\pi}{p}\sqrt{-1}}\right)\Dsum\omega^{-\gamma_m}\int_0^1\frac{dx}{x-e^{\frac{2m\pi}{p}\sqrt{-1}}}.
\]
Now for a positive fraction $\alpha$ we have
\[
\int_0^1\frac{dx}{x-e^{2\alpha\pi\sqrt{-1}}}=\log(2\sin\alpha\pi)+\frac{\pi}{2}(1-2\alpha)\sqrt{-1},
\]
and consequently
\[
\Dsum\omega^\gamma\frac{1}{n}=-\frac{1}{p}f\left(e^{\frac{2\pi}{p}\sqrt{-1}}\right)\Dsum\omega^{-\gamma_m}\left(\log\left(2\sin\frac{m\pi}{p}\right)+\frac{\pi}{2}\left(1-\frac{2m}{p}\right)\sqrt{-1}\right).
\]

Simple as this expression for $\Dsum\omega^\gamma\frac{1}{n}$ is, we cannot in general conclude from it that $\Dsum\omega^\gamma\frac{1}{n}$ has a nonzero value. We still lack satisfactory principles for determining the conditions under which transcendental expressions containing indeterminate integers can vanish. The required proof can, however, be given in the special case $\omega=-1$. For imaginary values of $\omega$ we shall give another procedure in the following section, which does not apply to the special case just mentioned.

Suppose that $\omega=-1$. Taking account of the fact that $\gamma_m$ is even or odd according as
\[
\Dleg{m}{p}=+1\quad\text{or}\quad=-1,
\]
and hence that
\[
(-1)^{-\gamma_m}=\Dleg{m}{p}
\]
and also that
\[
(-1)^{\gamma_n}=\Dleg{n}{p},
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{347}{XXI}{327}\DHead{327}{\footnotesize CONTAINED IN INFINITE ARITHMETIC PROGRESSIONS.}}%
\Folio{L0347}{Volume I\enspace / \enspace XXI}{contents-b}{\PrintNumber{L0347}{327}}%
\noindent we obtain as the limit of $L_{\frac{1}{2}(p-1)}$ when $\varrho$ becomes infinitely small
\[
\Dsum\Dleg{n}{p}\frac{1}{n}=-\frac{1}{p}f\left(e^{\frac{2\pi}{p}\sqrt{-1}}\right)\Dsum\Dleg{m}{p}\left(\log\left(2\sin\frac{m\pi}{p}\right)+\frac{\pi}{2}\left(1-\frac{2m}{p}\right)\sqrt{-1}\right),
\]
or more simply, since $\Dsum\Dleg{m}{p}=0$ when the summation runs from $m=1$ to $m=p-1$,
\[
\Dsum\Dleg{n}{p}\frac{1}{n}=-\frac{1}{p}f\left(e^{\frac{2\pi}{p}\sqrt{-1}}\right)\Dsum\Dleg{m}{p}\left(\log\left(2\sin\frac{m\pi}{p}\right)-\frac{\pi}{p}m\sqrt{-1}\right).
\]

We must now distinguish two cases according as the prime $p$ has the form $4\mu+3$ or $4\mu+1$. In the former, for two values such as $m$ and $p-m$ that add to $p$ we have
\[
\Dleg{m}{p}=-\Dleg{p-m}{p}\quad\text{and}\quad\sin\frac{m\pi}{p}=\sin\frac{(p-m)\pi}{p}.
\]
Hence the real part of the sum vanishes. If we denote by $a$ the values of $m$ for which $\Dleg{m}{p}=1$ and by $b$ those for which $\Dleg{m}{p}=-1$, or in other words if $a$ and $b$ denote the quadratic residues and non-residues of $p$ that are less than $p$, we obtain
\[
\Dsum\Dleg{n}{p}\frac{1}{n}=\frac{\pi}{p^2}f\left(e^{\frac{2\pi}{p}\sqrt{-1}}\right)(\Dsum a-\Dsum b)\sqrt{-1}.
\]
If $p=4\mu+1$, the imaginary part of the sum vanishes, since in this case $\Dleg{m}{p}=\Dleg{p-m}{p}$, and we obtain
\[
\Dsum\Dleg{n}{p}\frac{1}{n}=\frac{1}{p}f\left(e^{\frac{2\pi}{p}\sqrt{-1}}\right)\log\frac{\Dprod\sin\frac{b\pi}{p}}{\Dprod\sin\frac{a\pi}{p}},
\]
where the multiplication indicated by $\Dprod$ extends over all $a$ or all $b$.

Under our present assumption $\omega=-1$, we see from the familiar formulas\DMark{*)}\PrintNote{L0347-1}{327}{\DMark{*)}\, Comment. Gotting. rec. Vol. I or the Abhandlungen of our Academy for 1835\,\DMark{\textsuperscript{1})}.}\PrintNote{L0347-2}{327}{\DMark{\textsuperscript{1})}\, p. 9, vol. II of Gauss’ Works, or p. 254 and p. 268 of this edition of G. Lejeune Dirichlet’s Works.\quad K.} that
\[
f\left(e^{\frac{2\pi}{p}\sqrt{-1}}\right)\quad\text{is in the former case}\quad\sqrt{p}\sqrt{-1},\quad\text{in the latter}\quad\sqrt{p}
\]
and hence we obtain, respectively,
\[
\Dsum\Dleg{n}{p}\frac{1}{n}=\frac{\pi}{p\sqrt{p}}(\Dsum b-\Dsum a),\quad\Dsum\Dleg{n}{p}\frac{1}{n}=\frac{1}{\sqrt{p}}\log\frac{\Dprod\sin\frac{b\pi}{p}}{\Dprod\sin\frac{a\pi}{p}}.
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{348}{XXI}{328}\DHead{328}{\footnotesize PROOF OF A THEOREM ON THE NUMBER OF PRIMES.}}%
\Folio{L0348}{Volume I\enspace / \enspace XXI}{contents-b}{\PrintNumber{L0348}{328}}%
In the case $p=4\mu+3$ we see at once that $\Dsum\Dleg{n}{p}\frac{1}{n}$ is nonzero, since $\Dsum a+\Dsum b=\frac{1}{2}p(p-1)$ is odd and hence $\Dsum a=\Dsum b$ cannot hold. To prove the same for $p=4\mu+1$, we make use of the equations familiar from the division of the circle\DMark{*)}\PrintNote{L0348-1}{328}{\DMark{*)}\, Disq. arith. art. 357.}:
\[
2\Dprod\left(x-e^{\frac{2a\pi}{p}\sqrt{-1}}\right)=Y-Z\sqrt{p},\quad2\Dprod\left(x-e^{\frac{2b\pi}{p}\sqrt{-1}}\right)=Y+Z\sqrt{p},
\]
where $Y$ and $Z$ denote polynomials with integer coefficients. If in these equations and in the equation that follows from them,
\[
4\frac{x^p-1}{x-1}=Y^2-pZ^2
\]
we set $x=1$ and call $g$ and $h$ the integers to which $Y$ and $Z$ reduce, then after a few easy reductions we obtain
\[
2^{\frac{p+1}{2}}\Dprod\sin\frac{a\pi}{p}=g-h\sqrt{p},\quad2^{\frac{p+1}{2}}\Dprod\sin\frac{b\pi}{p}=g+h\sqrt{p},\quad g^2-ph^2=4p.
\]
From the last equation it follows that $g$ is divisible by $p$. If we therefore set $g=pk$ and divide the second equation by the first, we obtain
\[
\frac{\Dprod\sin\frac{b\pi}{p}}{\Dprod\sin\frac{a\pi}{p}}=\frac{k\sqrt{p}+h}{k\sqrt{p}-h},\quad h^2-pk^2=-4.
\]

By the second of these equations, $h$ cannot be zero. Hence the two sides of the first are different from unity, and in view of the expression obtained above it immediately follows that $\Dsum\Dleg{n}{p}\frac{1}{n}$ cannot have the value zero, as was to be proved.

It may be added that the sum $\Dsum\Dleg{n}{p}\frac{1}{n}$, being the limiting value of a product consisting entirely of positive factors, namely of
\[
\Dprod\frac{1}{1-\Dleg{q}{p}\frac{1}{q^{1+\varrho}}},
\]
as $\varrho$ becomes infinitely small, cannot be negative either and so must be positive.

From this observation there follow immediately two important propositions that would probably be very difficult to prove by%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{349}{XXI}{329}\DHead{329}{\footnotesize CONTAINED IN INFINITE ARITHMETIC PROGRESSIONS.}\DSig{G. Lejeune Dirichlet’s Works.}{42}}%
\Folio{L0349}{Volume I\enspace / \enspace XXI}{contents-b}{\PrintNumber{L0349}{329}}%
another route. The proposition for the case $p=4\mu+3$ states that for a prime of this form we always have $\Dsum b>\Dsum a$. We shall not dwell here on these consequences of our method, since we shall have occasion to return to the subject in another investigation.

\par\Needspace{6\baselineskip}%
\begin{center}\S.~5.\end{center}

To show that the limit of $L_m$, when $m$ is neither 0 nor $\frac12(p-1)$, is nonzero for an infinitely small $\varrho$, take the logarithm of
\[\Dprod\frac{1}{1-\omega^\gamma\frac{1}{q^{1+\varrho}}}\]
and expand the logarithm of each factor by the formula
\[-\log(1-x)=x+\tfrac12x^2+\tfrac13x^3+\Dcdots{3}.\]
We thus find
\[\Dsum\omega^\gamma\frac{1}{q^{1+\varrho}}+\tfrac12\Dsum\omega^{2\gamma}\frac{1}{(q^2)^{1+\varrho}}+\tfrac13\Dsum\omega^{3\gamma}\frac{1}{(q^3)^{1+\varrho}}+\Dcdots{3}=\log L,\]
where the summations extend over $q$ and $\gamma$ denotes the index of $q$. Substitute successively for $\omega$ its values
\[1,\quad\varOmega,\quad\varOmega^2,\quad\Ddots{3},\quad\varOmega^{p-2},\]
add, and take account of the fact that the sum
\[1+\varOmega^{h\gamma}+\varOmega^{2h\gamma}+\Dcdots{3}+\varOmega^{(p-2)h\gamma}\]
always vanishes except when $h\gamma$ is divisible by $p-1$, in which case its value is $p-1$, and that the condition $h\gamma\equiv0\Dmod{p-1}$ is equivalent to $q^h\equiv1\Dmod{p}$. This gives
\[(p-1)\left(\Dsum\frac{1}{q^{1+\varrho}}+\tfrac12\Dsum\frac{1}{q^{2+2\varrho}}+\tfrac13\Dsum\frac{1}{q^{3+3\varrho}}+\Dcdots{3}\right)=\log(L_0L_1\Ddots{3}L_{p-2}),\]
where the first, second, \Ddots{3} sums extend respectively over the values of $q$ whose first, second, \Ddots{3} powers are of the form $\mu p+1$. Since the left-hand side is real, the product under the logarithm is positive, as is also evident on other grounds, and we must take the unambiguous arithmetic value of the logarithm. The series on the left always remains positive. We shall now show that in contradiction to this the right-hand side would, for an infinitely small $\varrho$, take the value $-\infty$ if the limit of $L_m$ were supposed to vanish. The%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{350}{XXI}{330}\DHead{330}{\footnotesize PROOF OF A THEOREM ON THE NUMBER OF PRIMES,}}%
\Folio{L0350}{Volume I\enspace / \enspace XXI}{contents-b}{\PrintNumber{L0350}{330}}%
right-hand side can be put in the form
\[\log L_0+\log L_{\frac12(p-1)}+\log L_1L_{p-2}+\log L_2L_{p-3}+\Dcdots{3},\]
where by (5) $\log L_0$ equals
\[\log\left(\frac{p-1}{p}\cdot\frac{1}{\varrho}+\varphi(\varrho)\right)\]
or
\[\log\left(\frac{1}{\varrho}\right)+\log\left(\frac{p-1}{p}+\varrho\varphi(\varrho)\right)\]
whose second term approaches the finite limit $\log\left(\frac{p-1}{p}\right)$. Likewise $\log L_{\frac12(p-1)}$ remains finite, since by \S.~4 the limiting value of $L_{\frac12(p-1)}$ is nonzero. Any one of the remaining logarithms, such as $\log L_mL_{p-1-m}$, is by \S.~3
\[\log(\psi^2(1+\varrho)+\chi^2(1+\varrho)),\]
an expression which, if $L_m$ and hence also $L_{p-1-m}$ had limit zero, so that both $\psi(1)=0$ and $\chi(1)=0$ held, would become
\[\log(\varrho^2(\psi'^2(1+\delta\varrho)+\chi'^2(1+\varepsilon\varrho)))\]
or
\[-2\log\left(\frac{1}{\varrho}\right)+\log(\psi'^2(1+\delta\varrho)+\chi'^2(1+\varepsilon\varrho)).\]
Combining the term $-2\log\left(\frac{1}{\varrho}\right)$ with the first term of $\log L_0$ leaves $-\log\left(\frac{1}{\varrho}\right)$, which for an infinitely small $\varrho$ becomes $-\infty$. It is clear that this infinitely large negative value cannot be cancelled by
\[\log(\psi'^2(1+\delta\varrho)+\chi'^2(1+\varepsilon\varrho))\]
for this expression either remains finite or itself becomes $-\infty$, namely if both $\psi'(1)=0$ and $\chi'(1)=0$ were to hold. It is equally clear that if, besides $L_m$ and $L_{p-1-m}$, we took one or more other pairs of corresponding $L$ to vanish, the contradiction would only be strengthened. We have thus proved that the limit corresponding to an infinitely small $\varrho$ of $L_m$, for $m>0$, is finite and nonzero, and that $L_0$ becomes $\infty$ in the same case. It follows at once that the series
\begin{equation*}\tag*{(7)}\Dsum\omega^\gamma\frac{1}{q^{1+\varrho}}+\tfrac12\Dsum\omega^{2\gamma}\frac{1}{q^{2+2\varrho}}+\tfrac13\Dsum\omega^{3\gamma}\frac{1}{q^{3+3\varrho}}+\Dcdots{3}=\log L\end{equation*}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{351}{XXI}{331}\DHead{331}{\footnotesize CONTAINED IN INFINITE ARITHMETIC PROGRESSIONS.}\DSig{}{42\textsuperscript{*}}}%
\Folio{L0351}{Volume I\enspace / \enspace XXI}{contents-b}{\PrintNumber{L0351}{331}}%
\noindent always approaches a finite limit provided that $\omega=1$ does not hold, but for $\omega=1$ it grows infinitely large as $\varrho$ becomes infinitely small.

If we wanted this finite limit itself, although it is not needed for our purpose, if $\omega$ is not $-1$, determining it from the expression $\log(\psi(1)+\chi(1)\sqrt{-1})$ would involve an ambiguity. In each particular case, that is, as soon as $p$ and $\omega$ are given numerically, the ambiguity is easily removed. Set series (7) equal to $u+v\sqrt{-1}$, so that
\[u+v\sqrt{-1}=\log L=\log(\psi(1+\varrho)+\chi(1+\varrho)\sqrt{-1}),\]
then we have
\begin{gather*}
u=\tfrac12\log(\psi^2(1+\varrho)+\chi^2(1+\varrho)),\\
\cos v=\frac{\psi(1+\varrho)}{\sqrt{\psi^2(1+\varrho)+\chi^2(1+\varrho)}},\quad\sin v=\frac{\chi(1+\varrho)}{\sqrt{\psi^2(1+\varrho)+\chi^2(1+\varrho)}},
\end{gather*}
and consequently the unambiguous limit of $u$ is
\[\tfrac12\log(\psi^2(1)+\chi^2(1)).\]
To obtain that of $v$ in the same way, observe that the series varies continuously with $\varrho$ however small it may be, as can readily be shown, and that $v$ must therefore also be a continuous function of $\varrho$. Now $\psi(1)=0$ and $\chi(1)=0$ cannot both hold, so the expressions for $\psi(1+\varrho)$ and $\chi(1+\varrho)$ given above in the form of definite integrals always yield a finite positive value $R$ such that at least one of the functions $\psi(1+\varrho)$ and $\chi(1+\varrho)$ keeps the same sign for every $\varrho$ smaller than $R$. It follows that one of $\cos v$ and $\sin v$ will no longer change sign once a decreasing $\varrho$ has become smaller than $R$, and therefore the continuously varying angle $v$ cannot increase or decrease by $\pi$ any further. Determine now the finite value corresponding to $\varrho=R$ of $v$, which we shall call $V$. It can easily be found numerically from series (7) itself, since for each finite value of $\varrho$ that series belongs to the first of the classes distinguished in \S.~1 and hence has a completely definite sum. The limiting value $v_0$ of $v$ is then completely determined by the equations
\[\cos v_0=\frac{\psi(1)}{\sqrt{\psi^2(1)+\chi^2(1)}},\quad\sin v_0=\frac{\chi(1)}{\sqrt{\psi^2(1)+\chi^2(1)}},\]
together with the condition that the difference $V-v_0$ must be smaller in absolute value than $\pi$.%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{352}{XXI}{332}\DHead{332}{\footnotesize PROOF OF A THEOREM ON THE NUMBER OF PRIMES,}}%
\Folio{L0352}{Volume I\enspace / \enspace XXI}{contents-b}{\PrintNumber{L0352}{332}}%
\par\Needspace{6\baselineskip}%
\begin{center}\S.~6.\end{center}

We can now prove that every arithmetic progression whose common difference is $p$ and whose first term is not divisible by $p$ contains infinitely many primes. In other words, there are infinitely many primes of the form $\mu p+m$, where $\mu$ is an indeterminate integer and $m$ is one of the numbers 1, 2, 3, \Ddots{3}, $p-1$. If we take the equations contained in equation (7) in the order in which they correspond to the roots\DMark{*)}\PrintNote{L0352-1}{332}{\DMark{*)}\, Cf. p. 318.\qquad K.}
\[1,\quad\varOmega,\quad\varOmega^2,\quad\Ddots{3},\quad\varOmega^{p-2}\]
and multiply them by
\[1,\quad\varOmega^{-\gamma_m},\quad\varOmega^{-2\gamma_m},\quad\Ddots{3},\quad\varOmega^{-(p-2)\gamma_m}\quad.\]
and add, we obtain on the left
\begin{align*}
&\Dsum(1+\varOmega^{\gamma-\gamma_m}+\varOmega^{2(\gamma-\gamma_m)}+\Dcdots{3}+\varOmega^{(p-2)(\gamma-\gamma_m)})\frac{1}{q^{1+\varrho}}\\
+\tfrac12&\Dsum(1+\varOmega^{2\gamma-\gamma_m}+\varOmega^{2(2\gamma-\gamma_m)}+\Dcdots{3}+\varOmega^{(p-2)(2\gamma-\gamma_m)})\frac{1}{q^{2+2\varrho}}\\
+\tfrac13&\Dsum(1+\varOmega^{3\gamma-\gamma_m}+\varOmega^{2(3\gamma-\gamma_m)}+\Dcdots{3}+\varOmega^{(p-2)(3\gamma-\gamma_m)})\frac{1}{q^{3+3\varrho}}\\
+\Dcdots{3},&
\end{align*}
where the summations extend over $q$ and $\gamma$ denotes the index of $q$. Now
\[1+\varOmega^{h\gamma-\gamma_m}+\varOmega^{2(h\gamma-\gamma_m)}+\Dcdots{3}+\varOmega^{(p-2)(h\gamma-\gamma_m)}=0,\]
except when $h\gamma-\gamma_m\equiv0\Dmod{p-1}$, in which case the sum equals $p-1$. But this congruence is equivalent to $q^h\equiv m\Dmod{p}$. We therefore have the equation
\begin{align*}
&\Dsum\frac{1}{q^{1+\varrho}}+\tfrac12\Dsum\frac{1}{q^{2+2\varrho}}+\tfrac13\Dsum\frac{1}{q^{3+3\varrho}}+\Dcdots{3}\\
&\qquad\qquad=\frac{1}{p-1}(\log L_0+\varOmega^{-\gamma_m}\log L_1+\varOmega^{-2\gamma_m}\log L_2+\Dcdots{3}+\varOmega^{-(p-2)\gamma_m}\log L_{p-2}),
\end{align*}
where the first sum is over all primes $q$ of the form $\mu p+m$, the second over all primes $q$ whose squares, the third over all primes $q$ whose cubes, and so on, are of that same form. If we now let $\varrho$ become infinitely small, the term $\log L_0$ causes the right-hand side to%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{353}{XXI}{333}\DHead{333}{\footnotesize CONTAINED IN INFINITE ARITHMETIC PROGRESSIONS.}}%
\Folio{L0353}{Volume I\enspace / \enspace XXI}{contents-b}{\PrintNumber{L0353}{333}}%
grow infinitely large. The left-hand side must therefore also become infinite. On that side, however, the sum of all terms except the first remains finite, since it is well known that
\[\tfrac12\Dsum\frac{1}{q^2}+\tfrac13\Dsum\frac{1}{q^3}+\Dcdots{3}\]
is still finite if $q$ ranges over all integers greater than 1 instead of only certain primes as it does here. Consequently the series
\[\Dsum\frac{1}{q^{1+\varrho}}\]
must grow beyond every positive bound and thus contain infinitely many terms. That is, there are infinitely many primes $q$ of the form $\mu p+m$, as was to be proved.

\par\Needspace{6\baselineskip}%
\begin{center}\S.~7.\end{center}

To extend the proof just given to an arithmetic progression whose common difference is any composite number, we need some propositions from the theory of power residues. We shall collect them here briefly so that we can refer to them more easily later. The proofs of these results may be found in the \textit{Disq. arith. sect. III.}, where this subject is treated in detail.

I. Primitive roots exist not only for odd primes $p$ but also for every power $p^\pi$ of such a prime. If $c$ is a primitive root for the modulus $p^\pi$, then the residues modulo it of the powers
\[c^0,\quad c^1,\quad c^2,\quad\Ddots{3},\quad c^{(p-1)p^{\pi-1}-1}\]
are all distinct and coincide with the sequence of numbers less than $p^\pi$ and relatively prime to $p^\pi$. If $p$ does not divide the number $n$, the exponent $\gamma_n<(p-1)p^{\pi-1}$ that satisfies the congruence
\[c^{\gamma_n}\equiv n\;\Dmod{p^\pi}\]
is completely determined and shall be called the index of $n$. For such indices we again have the easily proved propositions that the index of a product equals the sum of the indices of its factors diminished by the greatest multiple of $(p-1)p^{\pi-1}$ not exceeding that sum, and that $\gamma_n$ is even or odd according as $\Dleg{n}{p}=+1$ or $-1$.%
\par\endgroup%
\begingroup%
\providecommand{\Deqgtr}{\mathrel{\vcenter{\offinterlineskip\hbox{$=$}\vskip-.2ex\hbox{$>$}}}}%
\PrintInfo{\DPage{354}{XXI}{334}\DHead{334}{\footnotesize PROOF OF A THEOREM ON THE NUMBER OF PRIMES,}}%
\Folio{L0354}{Volume I\enspace / \enspace XXI}{contents-b}{\PrintNumber{L0354}{334}}%
II. In the theory of primitive roots, the prime 2 behaves essentially differently from the odd primes. The following observations apply to this prime, leaving aside the first power of 2, which does not concern us here.

1) For the modulus $2^2$ we have the primitive root $-1$. If we denote the index of any odd number $n$ by $\alpha_n$, so that
\[(-1)^{\alpha_n}\equiv n\Dmod{4},\]
then $\alpha_n=0$ or $\alpha_n=1$ according as $n$ has the form $4\mu+1$ or $4\mu+3$, and the index of a product is obtained by subtracting from the sum of the indices of its factors the greatest multiple of 2 not exceeding the sum.

2) If the modulus has the form $2^\lambda$, where $\lambda\Deqgtr3$, there is no longer a primitive root. That is, no number has a period of power residues modulo $2^\lambda$ that contains all odd numbers less than $2^\lambda$. Only half these numbers can be represented as such residues. If we choose any number of the form $8\mu+5$, or in particular 5, as the base, then the residues modulo $2^\lambda$ of the powers
\[5^0,\quad 5^1,\quad 5^2,\quad \Ddots{3},\quad 5^{2^{\lambda-2}-1}\]
are all distinct and coincide with the numbers of the form $4\mu+1$ that are less than $2^\lambda$. Therefore if $n$ is of the form $4\mu+1$, the congruence
\[5^{\beta_n}\equiv n\Dmod{2^\lambda}\]
can always be satisfied by exactly one exponent or index $\beta_n$ if it is required to be less than $2^{\lambda-2}$. If $n$ has the form $4\mu+3$, this congruence is impossible. Since, however, $-n$ then has the form $4\mu+1$, we shall in general understand by the index of an odd number $n$ the uniquely determined exponent $\beta_n$ that is less than $2^{\lambda-2}$ and satisfies the congruence
\[5^{\beta_n}\equiv\pm n\Dmod{2^\lambda}\]
in which the upper or lower sign is to be taken according as $n$ has the form $4\mu+1$ or $4\mu+3$. Because of this double sign, the residue of $n$ modulo $2^\lambda$ is no longer completely determined by the index $\beta_n$, since the same index corresponds to two residues whose sum is $2^\lambda$. For indices thus defined, it is evident that the index of a product equals the sum of the indices of its factors diminished by the greatest%
\endgroup\ifhmode\space\fi%
\begingroup%
\providecommand{\Deqgtr}{\mathrel{\vcenter{\offinterlineskip\hbox{$=$}\vskip-.2ex\hbox{$>$}}}}%
\PrintInfo{\DPage{355}{XXI}{335}\DHead{335}{\footnotesize CONTAINED IN INFINITE ARITHMETIC PROGRESSIONS.}}%
\Folio{L0355}{Volume I\enspace / \enspace XXI}{contents-b}{\PrintNumber{L0355}{335}}%
multiple of $2^{\lambda-2}$ not exceeding that sum, and that $\beta_n$ is even or odd according as $n$ has the form $8\mu\pm1$ or $8\mu\pm5$. To remove the ambiguity mentioned above, it suffices to consider, besides the index $\beta_n$ for modulus $2^\lambda$ and base 5, the index $\alpha_n$ corresponding to modulus 4 and base $-1$. Then, according as $\alpha_n=0$ or $\alpha_n=1$, the upper or lower sign in
\[5^{\beta_n}\equiv\pm n\Dmod{2^\lambda}\]
must be taken. One may also, if desired, combine the two indices in a single formula and write
\[(-1)^{\alpha_n}5^{\beta_n}\equiv n\Dmod{2^\lambda}\]
a congruence that completely determines the residue of $n$ modulo $2^\lambda$.

III. Now let
\[k=2^\lambda p^\pi p'^{\pi'}\Ddots{3},\]
where, as in II. 2, $\lambda\Deqgtr3$, and $p$, $p'$, \Ddots{3} denote distinct odd primes. If no prime among 2, $p$, $p'$, \Ddots{3} divides a number $n$, and we know the indices corresponding to the moduli
\[4,\quad 2^\lambda,\quad p^\pi,\quad p'^{\pi'},\quad \Ddots{3}\]
and their primitive roots
\[-1,\quad 5,\quad c,\quad c',\quad \Ddots{3}\]
namely
\[\alpha_n,\quad \beta_n,\quad \gamma_n,\quad \gamma'_n,\quad \Ddots{3},\]
then we have the congruences
\begin{gather*}
(-1)^{\alpha_n}=n\Dmod{4},\qquad 5^{\beta_n}\equiv\pm n\Dmod{2^\lambda},\\
c^{\gamma_n}\equiv n\Dmod{p^\pi},\quad c'^{\gamma'_n}\equiv n\Dmod{p'^{\pi'}},\quad \Ddots{3},
\end{gather*}
which together completely determine the residue of $n$ modulo $k$. This follows at once from well-known propositions if we note that the double sign in the second of these congruences is fixed by the first. We shall call the indices $\alpha_n$, $\beta_n$, $\gamma_n$, $\gamma'_n$, \Ddots{3}, or $\alpha$, $\beta$, $\gamma$, $\gamma'$, \Ddots{3}, the system of indices of the number $n$. Since the indices
\[\alpha,\quad \beta,\quad \gamma,\quad \gamma',\quad \Ddots{3}\]
can take, respectively,
\[2,\quad 2^{\lambda-2},\quad (p-1)p^{\pi-1},\quad (p'-1)p'^{\pi'-1},\quad \Ddots{3}\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{356}{XXI}{336}\DHead{336}{\footnotesize PROOF OF A THEOREM ON THE NUMBER OF PRIMES,}}%
\Folio{L0356}{Volume I\enspace / \enspace XXI}{contents-b}{\PrintNumber{L0356}{336}}%
\noindent distinct values, we have
\begin{equation*}
2\pdot2^{\lambda-2}(p-1)p^{\pi-1}\pdot(p'-1)p'^{\pi'-1}\Dcdots{3}=k\left(1-\frac{1}{2}\right)\left(1-\frac{1}{p}\right)\left(1-\frac{1}{p'}\right)\Dcdots{3}=K \tag*{(8)}
\end{equation*}
for the number of all possible systems of this kind. This agrees with the well-known proposition that $K$ denotes the number of positive integers less than $k$ and relatively prime to $k$.

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 8.
\end{center}

We now pass to the proof of the theorem on arithmetic progressions in full generality. Without any loss of generality, we may assume that the common difference $k$ of the progression is divisible by 8 and therefore of the form in \S. 7, III. If the theorem is proved under this assumption, it will evidently apply all the more when the common difference is odd or has 2 or 4 as the highest power of 2 dividing it. Let $\theta$, $\varphi$, $\omega$, $\omega'$, \Ddots{3} be any roots of the equations
\begin{equation*}
\theta^2-1=0,\quad \varphi^{2^{\lambda-2}}-1=0,\quad \omega^{(p-1)p^{\pi-1}}-1=0,\quad \omega'^{(p'-1)p'^{\pi'-1}}-1=0,\quad \Ddots{3} \tag*{(9)}
\end{equation*}
and let $q$ be any prime other than 2, $p$, $p'$, \Ddots{3}. Form the equation
\[\frac{1}{1-\theta^\alpha\varphi^\beta\omega^\gamma\omega'^{\gamma'}\Dcdots{3}\,\dfrac{1}{q^s}}=1+\theta^\alpha\varphi^\beta\omega^\gamma\omega'^{\gamma'}\Dcdots{3}\,\frac{1}{q^s}+\theta^{2\alpha}\varphi^{2\beta}\omega^{2\gamma}\omega'^{2\gamma'}\Dcdots{3}\,\frac{1}{q^{2s}}+\Dcdots{3},\]
in which $s>1$ and the system of indices $\alpha$, $\beta$, $\gamma$, $\gamma'$, \Ddots{3} belongs to $q$, and multiply together all the equations of this form obtained by substituting for $q$ all primes other than 2, $p$, $p'$, \Ddots{3}. Taking account of the properties of indices mentioned above and of equations (9), we obtain
\begin{equation*}
\Dprod\frac{1}{1-\theta^\alpha\varphi^\beta\omega^\gamma\omega'^{\gamma'}\Dcdots{3}\,\dfrac{1}{q^s}}=\Dsum\theta^\alpha\varphi^\beta\omega^\gamma\omega'^{\gamma'}\Dcdots{3}\,\frac{1}{n^s}=L, \tag*{(10)}
\end{equation*}
where the product extends over the entire sequence of primes except for 2, $p$, $p'$, \Ddots{3}, and the sum over all positive integers divisible by none of the primes 2, $p$, $p'$, \Ddots{3}. The system of indices $\alpha$, $\beta$, $\gamma$, $\gamma'$, \Ddots{3} corresponds to $q$ on the left and to $n$ on the right. The general equation (10), in%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{357}{XXI}{337}\DHead{337}{\footnotesize CONTAINED IN INFINITE ARITHMETIC PROGRESSIONS.}\DSig{G. Lejeune Dirichlet’s Works.}{43}}%
\Folio{L0357}{Volume I\enspace / \enspace XXI}{contents-b}{\PrintNumber{L0357}{337}}%
which the different roots $\theta$, $\varphi$, $\omega$, $\omega'$, \Ddots{3} can be combined in any way, evidently comprises $K$ particular equations. To give a convenient designation to the series $L$ corresponding to each combination, we can represent the roots of each of equations (9) as powers of one of them. If $\varTheta=-1$, $\varPhi$, $\varOmega$, $\varOmega'$, \Ddots{3} are suitable roots for this purpose, we may set
\[\theta=\varTheta^{\mathfrak{a}},\quad \varphi=\varPhi^{\mathfrak{b}},\quad \omega=\varOmega^{\mathfrak{c}},\quad \omega'=\varOmega'^{\mathfrak{c}'},\quad \Ddots{3},\]
where
\[\mathfrak{a}<2,\quad \mathfrak{b}<2^{\lambda-2},\quad \mathfrak{c}<(p-1)p^{\pi-1},\quad \mathfrak{c}'<(p'-1)p'^{\pi'-1},\quad \Ddots{3},\]
and, in keeping with this representation, use for the series $L$
\begin{equation*}
L_{\mathfrak{a},\,\mathfrak{b},\,\mathfrak{c},\,\mathfrak{c}',\,\Dcdots{3}} \tag*{(11)}
\end{equation*}
as its designation. The assumption $s>1$ in equation (10) is necessary for the reasons already given in \S. 1.

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 9.
\end{center}

The series denoted by $L_{\mathfrak{a},\,\mathfrak{b},\,\mathfrak{c},\,\mathfrak{c}',\,\Ddots{3}}$, whose number is $K$, may be divided into the following three classes according to the different combinations of roots $\theta$, $\varphi$, $\omega$, $\omega'$, \Ddots{3} to which they correspond. The first class contains just one series, namely $L_{0,\,0,\,0,\,0,\,\Ddots{3}}$, that in which
\[\theta=1,\quad \varphi=1,\quad \omega=1,\quad \omega'=1,\quad \Ddots{3}\]
holds. The second class is to contain all the remaining series in which only real roots of equations (9) occur. Thus, to obtain these series, we must combine the signs in
\[\theta=\pm1,\quad \varphi=\pm1,\quad \omega=\pm1,\quad \omega'=\pm1,\quad \Ddots{3}\]
in every possible way, excluding only the single combination of signs belonging to the first class. Finally the third class is to contain all series $L$ in which at least one of the roots $\varphi$, $\omega$, $\omega'$, \Ddots{3} is imaginary. The series in this class are evidently associated in pairs, since the two combinations of roots
\[\theta,\quad \varphi,\quad \omega,\quad \omega',\quad \Ddots{3};\qquad \frac{1}{\theta},\quad \frac{1}{\varphi},\quad \frac{1}{\omega},\quad \frac{1}{\omega'},\quad \Ddots{3}\]
under the assumption just stated, are evidently distinct from%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{358}{XXI}{338}\DHead{338}{\footnotesize PROOF OF A THEOREM ON THE NUMBER OF PRIMES,}}%
\Folio{L0358}{Volume I\enspace / \enspace XXI}{contents-b}{\PrintNumber{L0358}{338}}%
one another. We must now investigate the behaviour of these series when we set $s=1+\varrho$ and let the positive quantity $\varrho$ become infinitely small. Consider first the one series that constitutes the first class. It can clearly be regarded as the sum of $K$ partial series, each of the form
\[\frac{1}{m^{1+\varrho}}+\frac{1}{(k+m)^{1+\varrho}}+\frac{1}{(2k+m)^{1+\varrho}}+\Dcdots{3},\]
where $m<k$ and the number is relatively prime to $k$. Consequently, by \S. 2 the series of this class equals
\begin{equation*}
\frac{K}{k}\cdot\frac{1}{\varrho}+\varphi(\varrho) \tag*{(12)}
\end{equation*}
with $\varphi(\varrho)$ remaining finite for an infinitely small $\varrho$.

For series in the second and third classes, arrange the terms in increasing order of $n$ and set $s>0$. We then find the equation
\begin{equation*}
\Dsum\theta^\alpha\varphi^\beta\omega^\gamma\omega'^{\gamma'}\Dcdots{3}\,\frac{1}{n^s}=\frac{1}{\varGamma(s)}\int_0^1\frac{\Dsum\theta^\alpha\varphi^\beta\omega^\gamma\omega'^{\gamma'}\Ddots{3}x^{n-1}}{1-x^k}\log^{s-1}\left(\frac{1}{x}\right)dx, \tag*{(13)}
\end{equation*}
where on the right the symbol $\Dsum$ extends over all positive integers $n$ less than $k$ and relatively prime to $k$, and the list $\alpha$, $\beta$, $\gamma$, $\gamma'$, \Ddots{3} is the system of indices of $n$. It is easily proved that the right-hand side has a finite value. We need only note that the polynomial $\Dsum\theta^\alpha\varphi^\beta\omega^\gamma\omega'^{\gamma'}\Ddots{3}x^{n-1}$ contains the factor $1-x$, as is immediately seen by setting $x=1$, which turns this polynomial into the product
\[(1+\theta)(1+\varphi+\Dcdots{3}+\varphi^{2^{\lambda-2}-1})\bigl(1+\omega+\Dcdots{3}+\omega^{(p-1)p^{\pi-1}-1}\bigr)\bigl(1+\omega'+\Dcdots{3}+\omega'^{(p'-1)p'^{\pi'-1}-1}\bigr)\Ddots{3}\]
at least one of whose factors vanishes, since the combination of roots
\[\theta=1,\quad \varphi=1,\quad \omega=1,\quad \omega'=1,\quad \Ddots{3},\]
is excluded because it belongs to the first class. It is equally easy to see that the right-hand side of equation (13) and its derivative with respect to $s$ are continuous functions of $s$. It follows at once that as $\varrho$ becomes infinitely small, each series of the second and third classes has the expression
\begin{equation*}
\Dsum\theta^\alpha\varphi^\beta\omega^\gamma\omega'^{\gamma'}\Dcdots{3}\,\frac{1}{n}=\int_0^1\frac{\Dsum\theta^\alpha\varphi^\beta\omega^\gamma\omega'^{\gamma'}\Ddots{3}x^{n-1}}{1-x^k}dx \tag*{(14)}
\end{equation*}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{359}{XXI}{339}\DHead{339}{\footnotesize CONTAINED IN INFINITE ARITHMETIC PROGRESSIONS.}\DSig{}{43\textsuperscript{*}}}%
\Folio{L0359}{Volume I\enspace / \enspace XXI}{contents-b}{\PrintNumber{L0359}{339}}%
\noindent for its finite limit. It remains to prove that this limit is always nonzero.

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 10.
\end{center}

The limit of an $L$ of the second or third class can easily be expressed in logarithms and trigonometric functions, as in \S. 4, but this representation is of no use in the required proof, even if $L$ belongs to the second class, although that case otherwise bears a strong resemblance to the one considered in the latter half of \S. 4. Let us suppose for the moment that the property in question has been proved for every $L$ in the second class and show how the same requirement can be met for an $L$ of the third class. To this end take the logarithms of both sides of equation (10) and expand. We thus obtain
\[
\Dsum\theta^{\alpha}\varphi^{\beta}\omega^{\gamma}\omega'^{\gamma'}\Dcdots{3}\frac{1}{q^{1+\varrho}}+\tfrac{1}{2}\Dsum\theta^{2\alpha}\varphi^{2\beta}\omega^{2\gamma}\omega'^{2\gamma'}\Dcdots{3}\frac{1}{q^{2+2\varrho}}+\Dcdots{3}=\log L,
\]
where the indices $\alpha$, $\beta$, $\gamma$, $\gamma'$, \Ddots{3} belong to $q$ and the symbol $\Dsum$ likewise extends over $q$. If we represent the roots $\theta$, $\varphi$, $\omega$, $\omega'$, \Ddots{3} in the manner described in \S. 8 and set
\[
\theta=\varTheta^{\mathfrak{a}},\quad \varphi=\varPhi^{\mathfrak{b}},\quad \omega=\varOmega^{\mathfrak{c}},\quad \omega'=\varOmega'^{\mathfrak{c}'},\quad \Ddots{3},
\]
the general term on the left becomes
\[
\frac{1}{h}\Dsum\varTheta^{h\alpha\mathfrak{a}}\varPhi^{h\beta\mathfrak{b}}\varOmega^{h\gamma\mathfrak{c}}\varOmega'^{h\gamma'\mathfrak{c}'}\Dcdots{3}\frac{1}{q^{h+h\varrho}},
\]
while on the right, by (11),
\[
\log L_{\mathfrak{a},\,\mathfrak{b},\,\mathfrak{c},\,\mathfrak{c}',\,\Ddots{3}}
\]
is to be written.

Now let $m$ be any integer less than $k$ that has no common factor with $k$. Multiply both sides by
\[
\varTheta^{-\alpha_m\mathfrak{a}}\varPhi^{-\beta_m\mathfrak{b}}\varOmega^{-\gamma_m\mathfrak{c}}\varOmega'^{-\gamma'_m\mathfrak{c}'}\Ddots{3}
\]
and, for brevity, write only the general term on the left. This gives
\begin{multline*}
\Dcdots{3}+\frac{1}{h}\Dsum\varTheta^{(h\alpha-\alpha_m)\mathfrak{a}}\varPhi^{(h\beta-\beta_m)\mathfrak{b}}\varOmega^{(h\gamma-\gamma_m)\mathfrak{c}}\varOmega'^{(h\gamma'-\gamma'_m)\mathfrak{c}'}\Dcdots{3}\frac{1}{q^{h+h\varrho}}+\Dcdots{3}\\
=\varTheta^{-\alpha_m\mathfrak{a}}\varPhi^{-\beta_m\mathfrak{b}}\varOmega^{-\gamma_m\mathfrak{c}}\varOmega'^{-\gamma'_m\mathfrak{c}'}\Ddots{3}\log L_{\mathfrak{a},\,\mathfrak{b},\,\mathfrak{c},\,\mathfrak{c}',\,\Ddots{3}}.
\end{multline*}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{360}{XXI}{340}\DHead{340}{\footnotesize PROOF OF A THEOREM ON THE NUMBER OF PRIMES,}}%
\Folio{L0360}{Volume I\enspace / \enspace XXI}{contents-b}{\PrintNumber{L0360}{340}}%
\noindent Now to include all combinations of roots, sum from
\[
\mathfrak{a}=0,\quad \mathfrak{b}=0,\quad \mathfrak{c}=0,\quad \mathfrak{c}'=0,\quad \Ddots{3}
\]
to
\[
\mathfrak{a}=1,\quad \mathfrak{b}=2^{\lambda-2}-1,\quad \mathfrak{c}=(p-1)p^{\pi-1}-1,\quad \mathfrak{c}'=(p'-1)p'^{\pi'-1}-1,\quad \Ddots{3},
\]
The general term on the left is then
\[
\frac{1}{h}\Dsum W\frac{1}{q^{h+h\varrho}},
\]
in which the sign $\Dsum$ extends over the primes $q$, and $W$ denotes the product of the sums taken over $\mathfrak{a}$, $\mathfrak{b}$, $\mathfrak{c}$, $\mathfrak{c}'$, \Ddots{3}, respectively, between the stated limits:
\[
\Dsum\varTheta^{(h\alpha-\alpha_m)\mathfrak{a}},\quad \Dsum\varPhi^{(h\beta-\beta_m)\mathfrak{b}},\quad \Dsum\varOmega^{(h\gamma-\gamma_m)\mathfrak{c}},\quad \Dsum\varOmega'^{(h\gamma'-\gamma'_m)\mathfrak{c}'},\quad \Ddots{3}.
\]
Now from \S. 7 it is easy to see that the first of these sums is 2 or 0 according as the congruence $h\alpha-\alpha_m\equiv0\Dmod{2}$, or equivalently the congruence $q^h\equiv m\Dmod{4}$, holds or fails to hold. The second is $2^{\lambda-2}$ or 0 according as the congruence $h\beta-\beta_m\equiv0\Dmod{2^{\lambda-2}}$, or equivalently the congruence $q^h\equiv\pm m\Dmod{2^{\lambda}}$, holds or fails to hold. The third is $(p-1)p^{\pi-1}$ or 0 according as the congruence $h\gamma-\gamma_m\equiv0\Dmod{(p-1)p^{\pi-1}}$, or equivalently the congruence $q^h\equiv m\Dmod{p^{\pi}}$, holds or fails to hold, and so forth. Thus $W$ always vanishes except when the congruence $q^h\equiv m$ holds for each of the moduli $2^{\lambda}$, $p^{\pi}$, $p'^{\pi'}$, \Ddots{3}, that is, when $q^h\equiv m\Dmod{k}$, in which case $W=K$. Our equation therefore becomes
\begin{equation*}
\tag*{(15)}
\left\{\begin{aligned}
&\Dsum\frac{1}{q^{1+\varrho}}+\tfrac{1}{2}\Dsum\frac{1}{q^{2+2\varrho}}+\tfrac{1}{3}\Dsum\frac{1}{q^{3+3\varrho}}+\Dcdots{3}\\
&\hspace{6em}=\frac{1}{K}\Dsum\varTheta^{-\alpha_m\mathfrak{a}}\varPhi^{-\beta_m\mathfrak{b}}\varOmega^{-\gamma_m\mathfrak{c}}\varOmega'^{-\gamma'_m\mathfrak{c}'}\Ddots{3}\log L_{\mathfrak{a},\,\mathfrak{b},\,\mathfrak{c},\,\mathfrak{c}',\,\Ddots{3}},
\end{aligned}\right.
\end{equation*}
where the sums on the left are respectively over all primes $q$ whose first, second, and third powers are of the form $\mu k+m$, while the sum on the right is to be taken over $\mathfrak{a}$, $\mathfrak{b}$, $\mathfrak{c}$, $\mathfrak{c}'$, \Ddots{3} between the limits already given. In the case $m=1$ we have $\alpha_m=0$, $\beta_m=0$, $\gamma_m=0$, $\gamma'_m=0$, \Ddots{3}, and the right-hand side reduces to
\[
\frac{1}{K}\Dsum\log L_{\mathfrak{a},\,\mathfrak{b},\,\mathfrak{c},\,\mathfrak{c}',\,\Ddots{3}}.
\]
Of the terms in this sum, the one corresponding to the $L$ of the first class, $L_{0,\,0,\,0,\,0,\,\Ddots{3}}$, contains $\log\left(\frac{1}{\varrho}\right)$ by the expression designated (12). The terms corresponding to the various $L$ of the second%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{361}{XXI}{341}\DHead{341}{\footnotesize CONTAINED IN INFINITE ARITHMETIC PROGRESSIONS.}}%
\Folio{L0361}{Volume I\enspace / \enspace XXI}{contents-b}{\PrintNumber{L0361}{341}}%
class will, on the assumption that the proof required above has been supplied, remain finite for an infinitely small $\varrho$. If the limit of some $L$ in the third class were zero, then as in \S. 5, continuity of expression (13) would give, for the logarithm of this $L$ combined with that of the corresponding $L$, the term
\[
-2\log\left(\frac{1}{\varrho}\right)
\]
Combining it with $\log\left(\frac{1}{\varrho}\right)$ in $\log L_{0,\,0,\,0,\,0,\,\Ddots{3}}$ would still leave $-\log\left(\frac{1}{\varrho}\right)$, which for an infinitely small $\varrho$ takes the value $-\infty$, while the left-hand side consists entirely of positive terms. Thus no $L$ of the third class can have limit zero. It follows, subject to the proof still to be given for the series of the second class, that
\[
\log L_{\mathfrak{a},\,\mathfrak{b},\,\mathfrak{c},\,\mathfrak{c}',\,\Ddots{3}}
\]
always approaches a finite limit as $\varrho$ becomes infinitely small, except when $\mathfrak{a}=0$, $\mathfrak{b}=0$, $\mathfrak{c}=0$, $\mathfrak{c}'=0$, \Ddots{3} all hold, in which case this logarithm becomes infinitely large.

Applying this result to the general equation (15), we see at once that its right-hand side becomes infinite for an infinitely small $\varrho$, owing to the term $\frac{1}{K}\log L_{0,\,0,\,0,\,0,\,\Ddots{3}}$, which grows beyond every bound while all the others remain finite. The left-hand side must therefore also exceed every finite bound, from which it follows, as in \S. 6, that the series $\Dsum\frac{1}{q^{1+\varrho}}$ contains infinitely many terms. In other words, the number of primes $q$ of the form $k\mu+m$, where $\mu$ denotes an indeterminate integer and $m$ a given number having no common factor with $k$, is infinite, as was to be proved.

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 11.
\end{center}

As for the demonstration still needed to complete the proof just given, the expression in (14) for the limit of an $L$ of the second or third class reduces it to showing that for any combination of roots of the form
\[
\pm1,\quad \pm1,\quad \pm1,\quad \pm1,\quad \Ddots{3},
\]
with the sole exception of the following one,
\[
+1,\quad +1,\quad +1,\quad +1,\quad \Ddots{3},
\]%
\par\endgroup%
\begingroup%
\newcommand{\Deqgtr}{\mathrel{\vcenter{\offinterlineskip\hbox{$=$}\kern.15ex\hbox{$>$}}}}%
\PrintInfo{\DPage{362}{XXI}{342}\DHead{342}{\footnotesize PROOF OF A THEOREM ON THE NUMBER OF PRIMES.}}%
\Folio{L0362}{Volume I\enspace / \enspace XXI}{contents-b}{\PrintNumber{L0362}{342}}%
\noindent the sum
\begin{equation*}
\tag*{(16)}
\Dsum(\pm1)^{\alpha}(\pm1)^{\beta}(\pm1)^{\gamma}(\pm1)^{\gamma'}\Dcdots{3}\frac{1}{n},
\end{equation*}
in which the list $\alpha$, $\beta$, $\gamma$, $\gamma'$, \Ddots{3} is the system of indices of $n$, and $n$ is to take in increasing order all positive integer values divisible by none of the primes 2, $p$, $p'$, $p''$, \Ddots{3}, has a nonzero value. In the memoir as originally submitted to the Academy I established this property by indirect and fairly complicated considerations. I have since realised that the same end can be reached much more briefly by another route. The principles from which we started can be applied to several other problems whose connection with the subject treated here would at first scarcely be suspected. In particular, with the help of these principles one can solve the very interesting problem of determining the number of different quadratic forms corresponding to any positive or negative determinant. One finds that this number can be expressed as a product of two factors, which is not the final form of the result of that investigation. The first is a very simple function of the determinant and has a finite value for every determinant, while the other is expressed by a series that coincides with (16) above. It follows immediately from this result that sum (16) can never be zero, since otherwise the number of quadratic forms for the corresponding determinant would be reduced to zero, whereas this number is in fact always $\Deqgtr1$.

For this reason I shall omit my earlier proof of the stated property of series (16) and refer the reader on this point to the investigation mentioned above on the number of quadratic forms\DMark{*)}\PrintNote{L0362-1}{342}{\DMark{*)}\, A preliminary note on this subject may be found in \textsc{Crelle}’s Journal, vol. XVIII, under the title Sur l’usage des séries infinies dans la théorie des nombres.\DMark{\textsuperscript{1})}}\PrintNote{L0362-2}{342}{\DMark{\textsuperscript{1})}\, p. 357 of this edition of G. Lejeune Dirichlet’s Works.\qquad K.}, which will appear shortly. From it, as already remarked, the proposition needed to complete the present memoir follows as a mere corollary.
\DRule%
\par\endgroup%
\Needspace{.49\textheight}\bigskip%
\DMarkPage{L0363}{XXII. Indeterminate equation and circular functions}%
\begingroup%
\PrintInfo{\DPage{363}{XXII}{343}\DHead{}{}}%
\PrintInfo{\DPage{364}{XXII}{344}\DHead{}{}}%
\Folio{L0363}{Volume I\enspace / \enspace XXII}{contents-b}{\PrintNumber{L0363}{343}--\PrintNumber{L0364}{344}}%
\begin{center}
{\Large\textbf{ON SOLVING\\
THE EQUATION $\boldsymbol{t^2-pu^2=1}$\\
BY MEANS OF TRIGONOMETRIC FUNCTIONS.}}

\smallskip

{\footnotesize BY}

\smallskip

M. G. LEJEUNE DIRICHLET.
\end{center}

\DBand{\textls{Crelle}, Journal für die reine und angewandte Mathematik, vol.~17 pp.~286---290.}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{365}{XXII}{345}\DHead{}{}\DSig{G. Lejeune Dirichlet’s Works.}{44}}%
\Folio{L0365}{Volume I\enspace / \enspace XXII}{contents-b}{\PrintNumber{L0365}{345}}%
\begin{center}
\textbf{ON SOLVING THE EQUATION $t^2-pu^2=1$\\
BY MEANS OF TRIGONOMETRIC FUNCTIONS.}
\end{center}

\DRule

In a memoir I read before the Berlin Academy of Sciences, an extract from which appears in the proceedings for last July, I set out to prove rigorously that every infinite arithmetic progression whose first term and common difference are integers with no common divisor necessarily contains infinitely many primes. In seeking a complete proof of this proposition, which can be used to advantage in various questions concerning numbers, I was led to notice a rather remarkable connection between two theories that had hitherto shown no point of contact.

It is known that the equation $t^2-pu^2=1$, in which $p$ denotes a positive nonsquare integer, can always be solved in integers, and that this fundamental proposition in the theory of indeterminate equations of the second degree was deduced by \textsc{Lagrange} from the periodic continued fraction obtained on expanding the radical $\sqrt{p}$. Remarkably, the solution of this equation can also be connected with the theory of binomial equations, which we owe to M. \textsc{Gauss}. It follows from that theory that the equation $t^2-pu^2=1$ can always be solved, and we can even derive general formulas expressing the unknowns $t$ and $u$ in terms of trigonometric functions.

Although this way of treating the equation in question applies to all cases, in this note I shall confine myself to developing the case in which $p$ is prime, as this suffices to convey the idea of the method. It is hardly necessary to add that the method of solution to be described%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{366}{XXII}{346}\DHead{346}{\footnotesize ON SOLVING THE EQUATION $t^2-pu^2=1$}}%
\Folio{L0366}{Volume I\enspace / \enspace XXII}{contents-b}{\PrintNumber{L0366}{346}}%
here is far less suited to numerical calculation than the method using continued fractions, so that this new way of solving the equation $t^2-pu^2=1$ should be viewed solely from a theoretical standpoint, as a connection between two branches of number theory.

Let $p$ be an odd prime and consider the equation
\begin{equation*}
\frac{x^p-1}{x-1}=X=0. \tag*{(1)}
\end{equation*}
Its roots are given by the expression $e^{m\frac{2\pi}{p}\sqrt{-1}}$, in which $e$ and $\pi$ have their usual meanings and $m$ denotes an integer in the sequence
\[1,\quad 2,\quad 3,\quad \Ddots{3},\quad p-1.\]
Among these integers there are $\frac{1}{2}(p-1)$ quadratic residues and as many quadratic non-residues of $p$, which we shall denote respectively, taking them in any order, by
\[a_1,\quad a_2,\quad \Ddots{3},\quad a_{\frac{1}{2}(p-1)}\qquad\text{and}\qquad b_1,\quad b_2,\quad \Ddots{3},\quad b_{\frac{1}{2}(p-1)}.\]
With this notation, it follows from the theory of M. \textsc{Gauss}\DMark{*)}\PrintNote{L0366-1}{346}{\DMark{*)}\, Disquisitiones arithmeticae. Art. 357.} that we have these two equations:
\begin{equation*}
\left\{
\begin{aligned}
Y+Z\sqrt{\pm p} &= 2\left(x-e^{a_1\frac{2\pi}{p}\sqrt{-1}}\right)\left(x-e^{a_2\frac{2\pi}{p}\sqrt{-1}}\right)\Ddots{3}\left(x-e^{a_{\frac{1}{2}(p-1)}\frac{2\pi}{p}\sqrt{-1}}\right),\\
Y-Z\sqrt{\pm p} &= 2\left(x-e^{b_1\frac{2\pi}{p}\sqrt{-1}}\right)\left(x-e^{b_2\frac{2\pi}{p}\sqrt{-1}}\right)\Ddots{3}\left(x-e^{b_{\frac{1}{2}(p-1)}\frac{2\pi}{p}\sqrt{-1}}\right),
\end{aligned}
\right.
\tag*{(2)}
\end{equation*}
the upper or lower signs applying according as $p$ has the form $4\mu+1$ or $4\mu+3$, and $Y$ and $Z$ being polynomials in $x$ with integer coefficients. Multiplying the preceding equations together gives
\begin{equation*}
4X = Y^2\mp pZ^2. \tag*{(3)}
\end{equation*}
Since the numbers
\[a_1,\quad a_2,\quad \Ddots{3},\quad a_{\frac{1}{2}(p-1)},\]
apart from their order, are the remainders obtained from the squares
\[1^2,\quad 2^2,\quad \Ddots{3},\quad (\tfrac{1}{2}(p-1))^2\]
on division by $p$, the first of equations (2) can evidently be replaced by
\begin{equation*}
Y+Z\sqrt{\pm p} = 2\left(x-e^{1^2\frac{2\pi}{p}\sqrt{-1}}\right)\left(x-e^{2^2\frac{2\pi}{p}\sqrt{-1}}\right)\Ddots{3}\left(x-e^{\left(\frac{p-1}{2}\right)^2\frac{2\pi}{p}\sqrt{-1}}\right). \tag*{(4)}
\end{equation*}

Let us now distinguish the two possible cases for $p$ and suppose first that $p$ is of the form $4\mu+1$. Setting $x=1$ in equations (3) and (4) and denoting by $g$ and $h$ the integer values of $Y$ and $Z$ corresponding to%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{367}{XXII}{347}\DHead{347}{\footnotesize BY MEANS OF TRIGONOMETRIC FUNCTIONS.}\DSig{}{44\textsuperscript{*}}}%
\Folio{L0367}{Volume I\enspace / \enspace XXII}{contents-b}{\PrintNumber{L0367}{347}}%
this assumption, we obtain
\begin{gather*}
g^2-ph^2 = 4p, \tag*{(5)}\\
g+h\sqrt{p} = 2\left(1-e^{1^2\cdot\frac{2\pi}{p}\sqrt{-1}}\right)\left(1-e^{2^2\cdot\frac{2\pi}{p}\sqrt{-1}}\right)\Ddots{3}\left(1-e^{\left(\frac{p-1}{2}\right)^2\frac{2\pi}{p}\sqrt{-1}}\right).
\end{gather*}
Since we can write
\[1-e^{s^2\cdot\frac{2\pi}{p}\sqrt{-1}} = -2\sqrt{-1}\pdot\sin s^2\frac{\pi}{p}\cdot e^{s^2\cdot\frac{\pi}{p}\sqrt{-1}},\]
the last equation takes the form
\[g+h\sqrt{p} = 2^{\frac{1}{2}(p+1)}(-1)^{\frac{1}{4}(p-1)}\sin 1^2\frac{\pi}{p}\cdot\sin 2^2\frac{\pi}{p}\Dcdots{3}\sin(\tfrac{1}{2}(p-1))^2\frac{\pi}{p}\cdot e^{[1^2+2^2+\Ddots{3}(\frac{1}{2}(p-1))^2]\frac{\pi}{p}\sqrt{-1}}.\]
On the other hand, we have
\[1+2^2+\Dcdots{3}+(\tfrac{1}{2}(p-1))^2 = p\,\frac{p^2-1}{24},\]
where $\dfrac{p^2-1}{24}$ is evidently an even or an odd integer according as $p$ has the form $8\mu+1$ or $8\mu+5$. In these two cases the exponential factor is thus $+1$ or $-1$ and can therefore be expressed by $(-1)^{\frac{1}{4}(p-1)}$. Substituting this expression into the preceding equation and recalling that $\frac{1}{2}(p-1)$ is even, we obtain
\[g+h\sqrt{p} = 2^{\frac{1}{2}(p+1)}\sin 1^2\frac{\pi}{p}\cdot\sin 2^2\frac{\pi}{p}\Dcdots{3}\sin(\tfrac{1}{2}(p-1))^2\frac{\pi}{p}\mathpunct{\cdot}\]
It follows from equation (5) that the integer $g$ is divisible by $p$. Thus, putting $pk$ in place of $g$, we have
\begin{gather*}
h^2-pk^2 = -4, \tag*{(6)}\\
h+k\sqrt{p} = \frac{2^{\frac{1}{2}(p+1)}}{\sqrt{p}}\sin 1^2\frac{\pi}{p}\cdot\sin 2^2\frac{\pi}{p}\Dcdots{3}\sin(\tfrac{1}{2}(p-1))^2\frac{\pi}{p} = \alpha.
\end{gather*}
We see, then, that there are integers $h$ and $k$ such that
\[h^2-pk^2 = -4,\]
and that these integers can in general be expressed by trigonometric functions, for it easily follows from the preceding equations that
\[h=\frac{\alpha}{2}-\frac{2}{\alpha},\qquad k=\frac{1}{\sqrt{p}}\left(\frac{\alpha}{2}+\frac{2}{\alpha}\right)\mathpunct{\cdot}\]
To pass to the equation
\[t^2-pu^2 = 1,\]
we must distinguish the case in which $p$ is of the form $8\mu+1$ from the case $p=8\mu+5$.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{368}{XXII}{348}\DHead{348}{\footnotesize ON SOLVING THE EQUATION $t^2-pu^2=1$}}%
\Folio{L0368}{Volume I\enspace / \enspace XXII}{contents-b}{\PrintNumber{L0368}{348}}%
In the first of these two cases, $h$ and $k$ will evidently both be even, and we have
\[\left(\frac{h}{2}\right)^2-p\left(\frac{k}{2}\right)^2=-1,\]
from which we deduce
\[\left(\frac{h}{2}+\frac{k}{2}\sqrt{p}\right)^2=t+u\sqrt{p},\]
on equating separately the rational parts and the coefficients of $\sqrt{p}$.

When $p$ is of the form $8\mu+5$, $h$ and $k$ are both odd. Setting
\[(h+k\sqrt{p})^3=h'+k'\sqrt{p}\]
and consequently
\[h'=h^3+3phk^2,\quad k'=3h^2k+pk^3,\]
we obtain the equation
\[h'^2-pk'^2=-4^3.\]
It is easy to see that both numbers $h'$ and $k'$ are divisible by 8. To see this it is enough to use equation (6) to write them in the alternative form
\[h'=4h(pk^2-1),\qquad k'=4k(h^2+1).\]
The preceding equation therefore becomes
\[\left(\frac{h'}{8}\right)^2-p\left(\frac{k'}{8}\right)^2=-1,\]
from which we deduce the solution of the equation $t^2-pu^2=1$ by setting, as above,
\[\left(\frac{h'}{8}+\frac{k'}{8}\sqrt{p}\right)^2=t+u\sqrt{p}.\]

Let us now consider the second case, where $p$ is of the form $4\mu+3$. In this case the coefficients of terms at equal distances from the extremal terms $2x^{\frac{1}{2}(p-1)}$ and $-2$ of the polynomial $Y$ have equal absolute values but opposite signs, so that the polynomial can be written in the form
\[Y=2(x^m-1)+ax(x^{m-2}-1)+bx^2(x^{m-4}-1)+\Dcdots{3},\]
where for brevity we set $m=\frac{1}{2}(p-1)$.

And since, on giving the indeterminate $x$ the particular value $\sqrt{-1}$, we have
\begin{align*}
x^m-1&=-(1+\sqrt{-1}), & x(x^{m-2}-1)&=-(1+\sqrt{-1}),\\
x^2(x^{m-4}-1)&=1+\sqrt{-1}, & x^3(x^{m-6}-1)&=1+\sqrt{-1},\quad\text{etc.}
\end{align*}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{369}{XXII}{349}\DHead{349}{\footnotesize BY MEANS OF TRIGONOMETRIC FUNCTIONS.}}%
\Folio{L0369}{Volume I\enspace / \enspace XXII}{contents-b}{\PrintNumber{L0369}{349}}%
\noindent or
\begin{align*}
x^m-1&=-(1-\sqrt{-1}), & x(x^{m-2}-1)&=1-\sqrt{-1},\\
x^2(x^{m-4}-1)&=1-\sqrt{-1}, & x^3(x^{m-6}-1)&=-(1-\sqrt{-1}),\quad\text{etc.}
\end{align*}
according as $m$ has the form $4\mu+3$ or $4\mu+1$, that is, according as $p$ has the form $8\mu+7$ or $8\mu+3$, we see that the polynomial $Y$ becomes, in the two cases,
\[g(1+\sqrt{-1})\quad\text{or}\quad g(1-\sqrt{-1}),\]
with $g$ denoting a real integer. For the other polynomial $Z$, whose coefficients at equal distances from the beginning and the end are equal, we similarly find that at $x=\sqrt{-1}$ it reduces to the form $h(1-\sqrt{-1})$ or $h(1+\sqrt{-1})$ according as $p=8\mu+7$ or $p=8\mu+3$, with $h$ likewise denoting a real integer.

It follows from this, and from the fact that clearly $X=\sqrt{-1}$ at $x=\sqrt{-1}$, that the equation
\[4X=Y^2+pZ^2\]
becomes, under the same assumption,
\[g^2(1\pm\sqrt{-1})^2+ph^2(1\mp\sqrt{-1})^2=4\sqrt{-1},\]
the upper or lower signs applying according as $p$ has the form $8\mu+7$ or $8\mu+3$.

The preceding equation is equivalent to
\begin{equation*}
g^2-ph^2=\pm2,\tag*{(7)}
\end{equation*}
which is therefore always solvable and from which we easily pass to the equation $t^2-pu^2=1$ by putting
\[(g+h\sqrt{p})^2=2t+2u\sqrt{p},\]
where $t$ and $u$ will be integers, since $g$ and $h$ are evidently odd. To express $g$ and $h$ in trigonometric functions, we then put $x=\sqrt{-1}$ in equation (4) and combine the result of that substitution with equation (7).

We see that the solution just given is a very simple corollary of the theorem due to M. \textsc{Gauss} according to which the polynomial $4X$ can always be written in the form $Y^2\mp pZ^2$ when $p$ is prime. To extend this solution to the general case in which $p$ is composite, one must extend the theorem just cited. This generalisation presents no difficulty and may be deduced from the principles on which%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{370}{XXII}{350}\DHead{350}{\footnotesize ON SOLVING THE EQUATION $t^2-pu^2=1$ ETC.}}%
\Folio{L0370}{Volume I\enspace / \enspace XXII}{contents-b}{\PrintNumber{L0370}{350}}%
the analysis of M. \textsc{Gauss} rests. I shall therefore confine myself to stating the result for a number composed of two prime factors.

With $p$ and $q$ denoting two distinct odd primes, one finds that the polynomial
\begin{equation*}
4\,\frac{(x^{pq}-1)(x-1)}{(x^p-1)(x^q-1)}\tag*{(8)}
\end{equation*}
can again be put in the form
\[Y^2\mp pqZ^2,\]
with $Y$ and $Z$ still denoting polynomials with integer coefficients, and with the upper or lower sign applying according as the product $pq$ has the form $4\mu+1$ or $4\mu+3$. This decomposition arises, as in the special case of a single prime, by dividing into two groups the roots of the equation obtained by setting expression (8) equal to zero.

Here is an example of this decomposition. Putting $p=3$ and $q=11$, we obtain
\begin{gather*}
4\,\frac{(x^{33}-1)(x-1)}{(x^3-1)(x^{11}-1)}=Y^2-33Z^2,\\
\begin{aligned}
Y&=2x^{10}-x^9+8x^8+5x^7+2x^6+14x^5+2x^4+5x^3+8x^2-x+2,\\
Z&=x^9+x^7+2x^6+2x^4+x^3+x.
\end{aligned}
\end{gather*}

\DRule%
\par\endgroup%
\Needspace{.49\textheight}\bigskip%
\DMarkPage{L0371}{XXIII. Asymptotic laws}%
\begingroup%
\PrintInfo{\DPage{371}{XXIII}{351}\DHead{}{}}%
\PrintInfo{\DPage{372}{XXIII}{352}\DHead{}{}}%
\Folio{L0371}{Volume I\enspace / \enspace XXIII}{contents-b}{\PrintNumber{L0371}{351}--\PrintNumber{L0372}{352}}%
\begin{center}
ON\\
THE DETERMINATION OF ASYMPTOTIC LAWS\\
IN NUMBER THEORY.

\smallskip

{\small BY}

\smallskip

G. LEJEUNE DIRICHLET.
\end{center}

\smallskip

\DBand{Bericht über die Verhandlungen der Königl. Preuss. Akademie der Wissenschaften.\quad 1838, pp. 13---15.}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{373}{XXIII}{353}\DHead{}{}\DSig{G. Lejeune Dirichlet’s Works.}{45}}%
\Folio{L0373}{Volume I\enspace / \enspace XXIII}{contents-b}{\PrintNumber{L0373}{353}}%
\begin{center}
\textbf{ON THE DETERMINATION OF ASYMPTOTIC LAWS}\\
\textbf{IN NUMBER THEORY.}

{\small [Extract from a memoir read before the Academy of Sciences\\
on 8 February 1838.]}
\end{center}

\DRule

It is a familiar analytical phenomenon that functions whose form becomes more complicated as their independent variable takes larger values nevertheless often vary with increasing regularity despite this apparently ceaseless growth in complication. There is then a simple expression that follows such a function ever more closely and describes its course much as an asymptote describes the course of a curve. On the strength of the geometrical analogy, we may call such a simple function, whose behaviour is easy to grasp, the asymptotic law of the more complicated one. The word “asymptotic” must be understood in the broader sense and referred to the ratio of the two functions, which approaches unity without ceasing, while their difference need not become arbitrarily small.

The oldest example of such an asymptotic law is the remarkable expression
\[\frac{2^{2n}}{\sqrt{n\pi}}\]
which \textsc{Stirling} derived from the infinite product for $\pi$ previously found by \textsc{Wallis}, in order to approximate the middle binomial coefficient of a very high even power. Later investigations have yielded many similar results, which have become particularly important for the theory of probability.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{374}{XXIII}{354}\DHead{354}{\footnotesize ON THE DETERMINATION OF ASYMPTOTIC LAWS IN NUMBER THEORY.}}%
\Folio{L0374}{Volume I\enspace / \enspace XXIII}{contents-b}{\PrintNumber{L0374}{354}}%
Asymptotic laws are not confined to analytical functions. They can occur even where an analytical expression is wholly lacking, as is usually the case with functions that concern properties of numbers. In particular, by induction \textsc{Legendre} found a remarkable formula giving a close approximation to the number of primes not exceeding a given bound. The \textit{Disquisitiones arithmeticae} likewise contains several very interesting expressions of a similar kind, belonging to the theory of quadratic forms and giving the mean numbers of classes and orders of such forms as functions of the determinant. No proof of these expressions has so far become known, any more than for \textsc{Legendre}’s formula.

The purpose of the memoir submitted to the Academy is to develop several methods that can often be used with success in investigations of this kind. Their application gives, besides several other results, \textsc{Legendre}’s formula and some of those communicated by \textsc{Gauss}. In this extract we must confine ourselves to illustrating one of these methods with a problem that has not been treated before and concerns the theory of divisors.

If $b_n$ denotes the number of divisors of $n$ (counting 1 and $n$ itself), then $b_n$ is a function of $n$ that varies very irregularly. Although on the whole it grows beyond every bound with $n$, it still takes very small values such as 2, 3, \Ddots{3} infinitely often. But if instead of this function we consider its mean value, taking that expression in the sense defined in the \textit{Disq. arith.} p. 515\DMark{\textsuperscript{1})}\PrintNote{L0374-1}{354}{\DMark{\textsuperscript{1})}\, Gauss’ Works, vol. I, p. 363.\quad K.}, the irregularity disappears and the mean value admits an asymptotic law.

To determine this law, consider the infinite series
\[b_1\varrho+b_2\varrho^2+\Dcdots{3}+b_n\varrho^n+\Dcdots{3}=f(\varrho),\]
which, as \textsc{Lambert} already observed, can also be written in the form
\[\frac{\varrho}{1-\varrho}+\frac{\varrho^2}{1-\varrho^2}+\Dcdots{3}+\frac{\varrho^m}{1-\varrho^m}+\Dcdots{3}=f(\varrho).\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{375}{XXIII}{355}\DHead{355}{\footnotesize ON THE DETERMINATION OF ASYMPTOTIC LAWS IN NUMBER THEORY.}\DSig{}{45\textsuperscript{*}}}%
\Folio{L0375}{Volume I\enspace / \enspace XXIII}{contents-b}{\PrintNumber{L0375}{355}}%
The sum of this series remains finite as long as $\varrho$ is a proper fraction, and grows beyond every bound as $\varrho$, which is taken positive, approaches unity. If we set
\[\varrho=e^{-\alpha}\]
and express the series by a definite integral, we readily find that for infinitely small positive values of $\alpha$ it is represented by the simple expression
\[\frac{1}{\alpha}\log\left(\frac{1}{\alpha}\right)+\frac{C}{\alpha}\]
where $C$ denotes the familiar constant of \textsc{Euler}, and
\[0{,}5772156649\Ddots{5}\]
is its value.\DMark{*)}\PrintNote{L0375-1}{355}{\DMark{*)}\, Institutiones calculi differentialis, Caput VI, 143, p. 444.}

It is soon apparent that there is a necessary connection between the preceding expression, which conveys the rate of growth of the function
\[b_1e^{-\alpha}+b_2e^{-2\alpha}+\Dcdots{3}+b_ne^{-n\alpha}+\Dcdots{3}\]
and may be regarded as its asymptotic law for decreasing values of $\alpha$, and the mean value of the general coefficient $b_n$. A more precise investigation, based on the properties of the familiar integrals
\[\varGamma(k)=\int\limits_0^{\infty}e^{-x}x^{k-1}dx,\quad\varGamma'(k)=\int\limits_0^{\infty}e^{-x}x^{k-1}\log x\,dx\]
then gives for the asymptotic law of $b_n$ the expression
\[\log n+2C.\]
Summing this from $n=1$ to $n=n$, we obtain for the asymptotic law of the sum
\[b_1+b_2+\Dcdots{3}+b_n\]
the formula
\[(n+\tfrac{1}{2})\log n+n+2Cn,\]
which gives a very close approximation.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{376}{XXIII}{356}\DHead{356}{\footnotesize ON THE DETERMINATION OF ASYMPTOTIC LAWS IN NUMBER THEORY.}}%
\Folio{L0376}{Volume I\enspace / \enspace XXIII}{contents-b}{\PrintNumber{L0376}{356}}%
For example, for $n=100$ we obtain
\[b_1+b_2+\Dcdots{3}+b_n=482\]
and
\[(n+\tfrac{1}{2})\log n+n+2Cn=478{,}2,\]
and for $n=200$ we have
\[b_1+b_2+\Dcdots{3}+b_n=1098\]
and
\[(n+\tfrac{1}{2})\log n+n+2Cn=1093{,}2.\]

If one wished to determine the mean sum of the divisors of $n$ in place of their mean number, one would have to consider the following series in place of \textsc{Lambert}’s:
\[\frac{\varrho}{(1-\varrho)^2}+\frac{\varrho^2}{(1-\varrho^2)^2}+\Dcdots{3}+\frac{\varrho^m}{(1-\varrho^m)^2}+\Dcdots{3}\]
which, on expansion in powers of $\varrho$, has in its general term
\[c_n\varrho^n\]
the sum of the divisors of $n$ as the coefficient. Similar considerations give for the mean value of this coefficient the asymptotic expression
\[\tfrac{1}{6}\pi^2n-\tfrac{1}{2}.\]

\DRule%
\par\endgroup%
\Needspace{.49\textheight}\bigskip%
\DMarkPage{L0377}{XXIV. Infinite series in number theory}%
\begingroup%
\PrintInfo{\DPage{377}{XXIV}{357}\DHead{}{}}%
\PrintInfo{\DPage{378}{XXIV}{358}\DHead{}{}}%
\Folio{L0377}{Volume I\enspace / \enspace XXIV}{contents-b}{\PrintNumber{L0377}{357}--\PrintNumber{L0378}{358}}%
\begin{center}
\Large ON THE USE OF INFINITE SERIES\\
IN NUMBER THEORY.
\end{center}

\begin{center}
\footnotesize BY
\end{center}

\begin{center}
M. G. LEJEUNE DIRICHLET,\\
{\scriptsize PROFESSOR AT THE UNIVERSITY OF BERLIN.}
\end{center}

\DBand{\textls{Crelle}, Journal für die reine und angewandte Mathematik, vol. 18 pp. 259---274.}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{379}{XXIV}{359}\DHead{}{}}%
\Folio{L0379}{Volume I\enspace / \enspace XXIV}{contents-b}{\PrintNumber{L0379}{359}}%
\begin{center}
\large ON THE USE OF INFINITE SERIES\\
IN NUMBER THEORY.
\end{center}
\DRule

That every arithmetic progression whose first term and common difference are integers with no common divisor contains infinitely many primes is a proposition that suggests itself, so to speak, yet its rigorous proof presents great difficulties. The illustrious \textsc{Legendre}, who used it as a lemma in various investigations and particularly in establishing the beautiful law of reciprocity that he had discovered between any two odd primes, also sought to prove it. A proof was indeed desirable in view of the numerous applications of the proposition. His proof, although based on a very ingenious principle, does not seem complete. On close examination we find that he uses a theorem founded on induction alone, which may be no easier to prove than the proposition he deduces from it. At least, my attempts to complete \textsc{Legendre}’s investigation failed, and I was obliged to resort to entirely different means. I succeeded in establishing the proposition in question by relying on the properties of a class of infinite series closely analogous to those considered by \textsc{Euler} in chap. XV of his Introd. à l’Anal. de l’inf. Since writing the memoir that contains this proof\DMark{*)}\PrintNote{L0379-1}{359}{\DMark{*)}\, p. 313 of this edition of G. Lejeune Dirichlet’s Works.\qquad K.}, and which will appear in the volume of the Berlin Academy now in press, I have continued to investigate in greater depth the properties of the series I used there. These further investigations have led me to see that considering such series provides a very fruitful method of indeterminate analysis applicable to a great variety of questions. Until I can complete a more extensive work on this subject, I shall briefly indicate some%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{380}{XXIV}{360}\DHead{360}{\footnotesize ON THE USE OF INFINITE SERIES IN NUMBER THEORY.}}%
\Folio{L0380}{Volume I\enspace / \enspace XXIV}{contents-b}{\PrintNumber{L0380}{360}}%
new applications of this kind of analysis. What seems particularly to commend the method to attention is the connection it establishes between infinitesimal analysis and transcendental arithmetic. In this respect I hope it may interest even geometers who are not specifically concerned with questions about the properties of numbers.

\DRule

Let the letter $q$ denote a positive prime of the form $4\nu+3$. The positive odd primes different from $q$ fall into two kinds. For those of the first kind, which we shall generally denote by $f$, we have, using a familiar notation and theorem,
\[\Dleg{-q}{f}=\Dleg{f}{q}=1,\]
whereas those of the second kind, denoted by $g$, are such that
\[\Dleg{-q}{g}=\Dleg{g}{q}=-1.\]
Further let $s$ be a continuous positive variable required to remain greater than unity. This being understood, we plainly have these three equations:
\begin{equation*}
\left\{\begin{aligned}
&\Dprod\frac{1}{1-\dfrac{1}{f^s}}\cdot\Dprod\frac{1}{1-\dfrac{1}{g^s}}=\Dsum\frac{1}{n^s},\\
&\Dprod\frac{1}{1-\dfrac{1}{f^s}}\cdot\Dprod\frac{1}{1+\dfrac{1}{g^s}}=\Dsum\Dleg{n}{q}\frac{1}{n^s},\\
&\Dprod\frac{1}{1-\dfrac{1}{f^{2s}}}\cdot\Dprod\frac{1}{1-\dfrac{1}{g^{2s}}}=\Dsum\frac{1}{n^{2s}},
\end{aligned}\right.
\tag*{(1)}
\end{equation*}
where the product sign refers to all values of $f$ or $g$, and the sum sign to all values of $n$ that are positive, odd, and not divisible by $q$. From the preceding equations we deduce
\begin{equation*}
\Dprod\frac{1+\dfrac{1}{f^s}}{1-\dfrac{1}{f^s}}=\frac{\Dsum\dfrac{1}{n^s}\cdot\Dsum\Dleg{n}{q}\dfrac{1}{n^s}}{\Dsum\dfrac{1}{n^{2s}}}.
\tag*{(2)}
\end{equation*}
Since we have
\[\frac{1+\dfrac{1}{f^s}}{1-\dfrac{1}{f^s}}=1+\frac{2}{f^s}+\frac{2}{f^{2s}}+\frac{2}{f^{3s}}+\Dcdots{3},\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{381}{XXIV}{361}\DHead{361}{\footnotesize ON THE USE OF INFINITE SERIES IN NUMBER THEORY.}\DSig{G. Lejeune Dirichlet’s Works.}{46}}%
\Folio{L0381}{Volume I\enspace / \enspace XXIV}{contents-b}{\PrintNumber{L0381}{361}}%
\noindent it is easy to see that the left-hand side of equation (2) can be expanded in a series of the form
\begin{equation*}
\Dsum\frac{2^\mu}{m^s},
\tag*{(3)}
\end{equation*}
where the sign $\Dsum$ refers to all positive odd values of $m$ whose prime factors are all of kind $f$, and $\mu$ is the number of distinct prime divisors of $m$.

Let us now consider the different quadratic forms whose determinant is $-q$. Let
\begin{equation*}
ax^2+2bxy+cy^2,\quad a'x^2+2b'xy+c'y^2,\quad \Ddots{3}
\tag*{(4)}
\end{equation*}
be these forms, the extreme coefficients being positive and never both even, that is, the forms that constitute what M. \textsc{Gauss} calls the \textit{genus positivum proprie primitivum}.

In enumerating the quadratic forms, we adopt the classification of M. \textsc{Gauss}. That is, we regard as different two forms which have only what the illustrious author of the \textit{Disquisitiones arithmeticae} calls improper equivalence. \textsc{Lagrange}, who first showed that there are only finitely many distinct forms for a given determinant, considers two expressions such as
\[ax^2+2bxy+cy^2,\quad a'x'^2+2b'x'y'+c'y'^2,\]
equivalent when one can pass from one to the other by a substitution of the form
\[x=\alpha x'+\beta y',\quad y=\gamma x'+\delta y',\]
where the integers $\alpha$, $\beta$, $\gamma$, $\delta$ satisfy $\alpha\delta-\beta\gamma=\pm1$. This condition is indeed sufficient for the two forms to represent the same numbers. It is nevertheless advantageous to regard the forms as completely equivalent only when there is a transformation of one into the other for which $\alpha\delta-\beta\gamma=+1$. Adopting this notion of proper equivalence considerably simplifies many investigations and keeps many statements concise which would otherwise be burdened with restrictions. Indeed, some theorems appear isolated and restricted to determinants satisfying particular conditions under the ordinary way of considering quadratic forms. From M. \textsc{Gauss}’s point of view, they are simply special cases of general properties shared by forms of any one determinant. We see a%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{382}{XXIV}{362}\DHead{362}{\footnotesize ON THE USE OF INFINITE SERIES IN NUMBER THEORY.}}%
\Folio{L0382}{Volume I\enspace / \enspace XXIV}{contents-b}{\PrintNumber{L0382}{362}}%
striking example by comparing the theorem proved in Théorie des nombres, 4th part, \S. VI, with that of art. 252 of the \textit{Disq. arith.}

It is, moreover, easy to pass from \textsc{Legendre}’s classification to that of M. \textsc{Gauss}. The passage simply consists in giving the middle coefficients each of the two signs, with the exception of a few particular forms which do not give two forms and which are precisely those that interfere with the concision of the propositions.

Suppose that in any one of the forms (4) we give the indeterminates $x$ and $y$ positive or negative values, relatively prime to one another and such that the corresponding value $m$ of the trinomial is odd and not divisible by $q$. It follows from known theorems that $m$ has only prime divisors of kind $f$. Conversely, any number $m$ having only such divisors can always be expressed by one or more of the forms (4), with $x$ and $y$ taking values with no common divisor. Across all these forms it is represented $2^{\mu+1}$ times, where $\mu$ denotes, as above, the number of distinct prime divisors of $m$. To verify this, it is enough to compare arts. 180 I., 155, 156 and 105 of the \textit{Disq. arithm.} We deduce the equation
\[2\Dsum\frac{2^\mu}{m^s}=\Dsum\frac{1}{(ax^2+2bxy+cy^2)^s}+\Dsum\frac{1}{(a'x^2+2b'xy+c'y^2)^s}+\Dcdots{3},\]
where each of the sums indicated on the right extends over all pairs of positive or negative values of $x$ and $y$ that are relatively prime and make the trinomial in which they are substituted odd and not divisible by $q$. Comparing the preceding equation with equations (2) and (3), we obtain
\begin{equation*}
2\Dsum\frac{1}{n^s}\cdot\Dsum\Dleg{n}{q}\frac{1}{n^s}=\Dsum\frac{1}{n^{2s}}\cdot\Dsum\frac{1}{(ax^2+2bxy+cy^2)^s}+\Dcdots{4}
\tag*{(5)}
\end{equation*}
The terms on the right-hand side can be put in a simpler form. The first, for example, is evidently equivalent to the expression
\[\Dsum\nolimits'\frac{1}{(ax^2+2bxy+cy^2)^s},\]
where the double summation indicated by $\Dsum\nolimits'$ extends over all pairs of positive or negative values of $x$ and $y$ satisfying the sole condition of making the trinomial odd and not divisible by $q$.

This double summation cannot be carried out while the variable $s$ remains indeterminate, but the result becomes extremely simple when this%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{383}{XXIV}{363}\DHead{363}{\footnotesize ON THE USE OF INFINITE SERIES IN NUMBER THEORY.}\DSig{}{46\textsuperscript{*}}}%
\Folio{L0383}{Volume I\enspace / \enspace XXIV}{contents-b}{\PrintNumber{L0383}{363}}%
variable exceeds unity by an infinitely small amount. Setting $s=1+\varrho$, with $\varrho$ positive and infinitely small, and expressing the double series by a definite integral, we find fairly easily, especially with the help of geometrical considerations, that the value of the series is
\[\frac{(q-1)}{2q\sqrt{q}}\cdot\frac{\pi}{\varrho},\]
that is, the ratio of the series to the preceding expression tends to unity as $\varrho$ tends to zero. This result is independent of the coefficients $a$, $b$, $c$ and involves only the determinant common to all the forms (4). We denote the number of these forms by $h$. We conclude that the right-hand side of equation (5) is equivalent to
\[h\,\frac{(q-1)}{2q\sqrt{q}}\cdot\frac{\pi}{\varrho},\]
with $\varrho$ still regarded as infinitely small. On the other hand, we readily see that the factor $\Dsum\frac{1}{n^s}$ on the left has the value
\[\frac{q-1}{2q}\cdot\frac{1}{\varrho},\]
while the other factor converges to the finite limit $\Dsum\Dleg{n}{q}\frac{1}{n}$. We therefore have the equality
\[h=\frac{2\sqrt{q}}{\pi}\Dsum\Dleg{n}{q}\frac{1}{n}=\frac{2\sqrt{q}}{\pi}S.\]
To obtain the number $h$, it thus remains only to determine $S$. To this end multiply by $\dfrac{1}{1-\Dleg{2}{q}\frac{1}{2}}$, which gives
\[\frac{1}{1-\Dleg{2}{q}\dfrac{1}{2}}S=\Dsum\Dleg{n}{q}\frac{1}{n},\]
where the sign now extends over all integer values of $n$, even or odd, starting at $n=1$, except those divisible by $q$. To carry out this summation, we shall use the beautiful formulas of M. \textsc{Gauss}. Denoting generally by $a$ and $b$ (it is hardly necessary to warn against confusing the meaning of the letters $a$ and $b$ with that previously given to them) the quadratic residues and non-residues of $q$ smaller than that number, and by $n$ any integer not divisible by $q$, we have%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{384}{XXIV}{364}\DHead{364}{\footnotesize ON THE USE OF INFINITE SERIES IN NUMBER THEORY.}}%
\Folio{L0384}{Volume I\enspace / \enspace XXIV}{contents-b}{\PrintNumber{L0384}{364}}%
\[\Dsum\sin\frac{2an\pi}{q}-\Dsum\sin\frac{2bn\pi}{q}=\Dleg{n}{q}\sqrt{q}\DMark{*)},\]\PrintNote{L0384-1}{364}{\DMark{*)}\, This theorem and the analogous theorems we shall use below were stated in the \textit{Disq. arithm.} art. 356, but the complete proof, which presented great difficulties because of the ambiguity in the sign of the radical, was only given later by the illustrious author in a separate memoir. Comment. societ. Gotting. recentiores. Vol. I\DMark{\textsuperscript{1})}. I have given another proof, founded on entirely different principles. See the Mémoires de Berlin for 1835, or the Journal de \textsc{Crelle}, vol. XVII.\DMark{\textsuperscript{2})} The many applications we shall make of these formulas will show how important it was to remove the ambiguity of sign, which would otherwise affect every result obtained with the help of these formulas.}\PrintNote{L0384-2}{364}{\DMark{\textsuperscript{1})}\, Gauss’ Works, vol. II, p. 9.\qquad\DMark{\textsuperscript{2})}\,p. 237 and p. 257 of this edition of G. Lejeune Dirichlet’s Works.\qquad K.}
where the sums extend over all values of $a$ or $b$. Introducing this expression for $\Dleg{n}{q}$ into the previous equation gives
\[\frac{\sqrt{q}}{1-\Dleg{2}{q}\dfrac{1}{2}}S=\Dsum\Dsum\frac{1}{n}\sin\frac{2an\pi}{q}-\Dsum\Dsum\frac{1}{n}\sin\frac{2bn\pi}{q}.\]
One summation is over $a$ or $b$, the other over $n$. We no longer need to exclude the values of $n$ divisible by $q$, since the sine vanishes for these particular values of $n$. Starting with the summation over $n$, which can be carried out by the well-known equation
\[\frac{\pi-z}{2}=\Dsum\frac{1}{n}\sin nz,\]
valid as long as $z$ lies between $0$ and $2\pi$, we obtain
\[\frac{\sqrt{q}}{1-\Dleg{2}{q}\dfrac{1}{2}}S=\Dsum\left(\frac{\pi}{2}-\frac{a\pi}{q}\right)-\Dsum\left(\frac{\pi}{2}-\frac{b\pi}{q}\right)\]
and consequently, noting that there are as many values of $a$ as of $b$,
\[S=\left[1-\Dleg{2}{q}\frac{1}{2}\right]\frac{\pi}{q\sqrt{q}}(\Dsum b-\Dsum a).\]
The expression for $h$ therefore becomes
\[h=2\left[1-\Dleg{2}{q}\frac{1}{2}\right]\frac{\Dsum b-\Dsum a}{q}.\]
There are two possibilities for the prime $q$. If it is of the form $8\nu+3$, we have $\Dleg{2}{q}=-1$, and if it is of the form $8\nu+7$, then $\Dleg{2}{q}=+1$. Thus for the number $h$ of distinct quadratic forms with determinant $-q$ we have
\[h=3\,\frac{\Dsum b-\Dsum a}{q},\quad q=8v+3\quad\text{or}\quad h=\frac{\Dsum b-\Dsum a}{q},\quad q=8v+7.\]

This twofold result agrees with the elegant theorem that M. \textsc{Jacobi}%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{385}{XXIV}{365}\DHead{365}{\footnotesize ON THE USE OF INFINITE SERIES IN NUMBER THEORY.}}%
\Folio{L0385}{Volume I\enspace / \enspace XXIV}{contents-b}{\PrintNumber{L0385}{365}}%
stated several years ago\DMark{*)}\PrintNote{L0385-1}{365}{\DMark{*)}\, Observatio arithmetica etc. Vol. IX of the Journal de \textsc{Crelle}. See also the proceedings of the Berlin Academy, Oct. 1837, as well as the \textit{Disq. arithm.} art. 306, X and especially the note to this article at the end of the work, where M. \textsc{Gauss} announces investigations on the same subject that have still not been published.}. To make the two results agree, first observe that the illustrious geometer adopted \textsc{Legendre}’s classification, so that the number of forms he denotes by $N$ is such that $h=2N-1$. Indeed, of the forms with determinant $-q$, there is only one ambiguous form, namely $x^2+qy^2$, which does not give two forms in passing from \textsc{Legendre}’s classification to that of M. \textsc{Gauss}. Second, observe that when $q$ is of the form $8\nu+3$, M. \textsc{Jacobi} considers forms with an odd middle coefficient, as \textsc{Legendre} had already done in his Table. This reduces the number of forms to one third.

If we sum the series $S$ without introducing the factor $\dfrac{1}{1-\Dleg{2}{q}\frac{1}{2}}$, we arrive at this other result, which is simpler than the preceding one:
\[h=A-B=2A-\tfrac{1}{2}(q-1),\]
where $A$ and $B$ denote respectively how many quadratic residues and non-residues of $q$ are less than $\frac{1}{2}q$.

Let $p$ be a prime of the form $4\nu+1$, excluding unity, and divide the odd primes different from $p$ into two classes. Denote generally by $f$ those for which
\[\Dleg{-p}{f}=\Dleg{f}{p}(-1)^{\frac{f-1}{2}}=1,\]
and by $g$ those satisfying the condition
\[\Dleg{-p}{g}=\Dleg{g}{p}(-1)^{\frac{g-1}{2}}=-1.\]
Then, as in the case already considered, we have
\begin{align*}
\Dprod\frac{1}{1-\dfrac{1}{f^s}}\cdot\Dprod\frac{1}{1-\dfrac{1}{g^s}}&=\Dsum\frac{1}{n^s},\\
\Dprod\frac{1}{1-\dfrac{1}{f^s}}:\Dprod\frac{1}{1+\dfrac{1}{g^s}}&=\Dsum(-1)^{\frac{n-1}{2}}\Dleg{n}{p}\frac{1}{n^s},\\
\Dprod\frac{1}{1-\dfrac{1}{f^{2s}}}\cdot\Dprod\frac{1}{1-\dfrac{1}{g^{2s}}}&=\Dsum\frac{1}{n^{2s}},
\end{align*}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{386}{XXIV}{366}\DHead{366}{\footnotesize ON THE USE OF INFINITE SERIES IN NUMBER THEORY.}}%
\Folio{L0386}{Volume I\enspace / \enspace XXIV}{contents-b}{\PrintNumber{L0386}{366}}%
\noindent and consequently
\[\Dsum\frac{1}{n^{2s}}\cdot\Dprod\frac{1+\dfrac{1}{f^s}}{1-\dfrac{1}{f^s}}=\Dsum\frac{1}{n^s}\cdot\Dsum(-1)^{\frac{n-1}{2}}\Dleg{n}{p}\frac{1}{n^s},\]
where the sign $\Dsum$ refers to the odd values of $n$ not divisible by $p$, starting with $n=1$. As before, this equation takes the form
\begin{equation*}
\tag*{(6)}\Dsum\frac{1}{n^{2s}}\cdot\Dsum\frac{2^{\mu}}{m^s}=\Dsum\frac{1}{n^s}\cdot\Dsum(-1)^{\frac{n-1}{2}}\Dleg{n}{p}\frac{1}{n^s},
\end{equation*}
where $m$ ranges over all odd numbers whose prime divisors are all of kind $f$, and $\mu$ is the number of these distinct prime divisors. We consequently have
\begin{equation*}
\tag*{(7)}\Dsum\nolimits'\frac{1}{(ax^2+2bxy+cy^2)^s}+\Dsum\nolimits'\frac{1}{(a'x^2+2b'xy+c'y^2)^s}+\Dcdots{3}=2\Dsum\frac{1}{n^s}\cdot\Dsum(-1)^{\frac{n-1}{2}}\Dleg{n}{p}\frac{1}{n^s},
\end{equation*}
where the left-hand side has as many terms as there are forms with determinant $-p$, and the sums denoted by $\Dsum\nolimits'$ extend over all pairs of positive or negative values of $x$ and $y$ that make the trinomial under the sum sign relatively prime to $2p$. Setting $s=1+\varrho$ and denoting the number of forms by $h$, the left-hand side becomes
\[\frac{h(p-1)}{2p\sqrt{p}}\cdot\frac{\pi}{\varrho}\]
and at the same time we have
\[\Dsum\frac{1}{n^s}=\frac{p-1}{2p}\cdot\frac{1}{\varrho}.\]
We deduce from this that
\[h=\frac{2\sqrt{p}}{\pi}\Dsum(-1)^{\frac{n-1}{2}}\Dleg{n}{p}\frac{1}{n}=\frac{2\sqrt{p}}{\pi}S.\]
To obtain the series entering this expression for $h$, we shall use M. \textsc{Gauss}’s formula
\[\Dsum\cos\frac{2an\pi}{p}-\Dsum\cos\frac{2bn\pi}{p}=\Dleg{n}{p}\sqrt{p},\]
in which $n$ is any number not divisible by $p$, and the summations extend over all quadratic residues $a$ or all quadratic non-residues $b$ of $p$ that are less than this prime. This theorem gives
\[\sqrt{p}\pdot S=\Dsum\Dsum(-1)^{\frac{n-1}{2}}\frac{1}{n}\cos\frac{2an\pi}{p}-\Dsum\Dsum(-1)^{\frac{n-1}{2}}\frac{1}{n}\cos\frac{2bn\pi}{p},\]
where it is permissible to include the values of $n$ divisible by $p$, since it is%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{387}{XXIV}{367}\DHead{367}{\footnotesize ON THE USE OF INFINITE SERIES IN NUMBER THEORY.}}%
\Folio{L0387}{Volume I\enspace / \enspace XXIV}{contents-b}{\PrintNumber{L0387}{367}}%
easy to see that this introduces the same extraneous terms into each of the two double series that are preceded by opposite signs. The summation over $n$ can be carried out by the well-known formula
\[
\varphi(z)=\Dsum(-1)^{\frac{n-1}{2}}\frac{\cos nz}{n}\DMark{*)},
\]\PrintNote{L0387-1}{367}{\DMark{*)}\, Théorie analytique de la chaleur, p. 175.}
whose left-hand side is a discontinuous function of $z$ and has the respective values $\frac{1}{4}\pi$, $-\frac{1}{4}\pi$, and $\frac{1}{4}\pi$ according as $z$ lies between $0$ and $\frac{1}{2}\pi$, between $\frac{1}{2}\pi$ and $\frac{3}{2}\pi$, or between $\frac{3}{2}\pi$ and $2\pi$. If we therefore let $A$, $A'$, $A''$ be the counts of values of $a$ between $0$ and $\frac{1}{4}p$, $\frac{1}{4}p$ and $\frac{3}{4}p$, and $\frac{3}{4}p$ and $p$, respectively, and $B$, $B'$, $B''$ be the analogous counts for the values of $b$, the expression for $S$ becomes
\[
S=\frac{\pi}{4\sqrt{p}}(A-A'+A''-B+B'-B''),
\]
and since, by well-known properties of the prime $p$, we have
\[
A=A'',\quad B=B'',\quad A+A'+A''=B+B'+B''=\tfrac{1}{2}(p-1),
\]
we deduce
\[
S=\frac{\pi}{\sqrt{p}}(A-B).
\]
Thus we have this very simple formula for determining the number $h$ of quadratic forms whose determinant is $-p$:
\[
h=2(A-B)=4A-\tfrac{1}{2}(p-1).
\]
These forms are known to be of two kinds, some representing only odd numbers $4\nu+1$ and the rest representing only odd numbers $4\nu+3$. Denote by $k$ and $l$ the numbers of forms that belong respectively to the first and to the second of these two genera. To determine $k$ and $l$, observe that equality (6) remains valid if its signs are modified as follows:
\[
\Dsum\frac{1}{n^{2s}}\cdot\Dsum(-1)^{\frac{m-1}{2}}\frac{2^{\mu}}{m^{s}}=\Dsum(-1)^{\frac{n-1}{2}}\frac{1}{n^{s}}\cdot\Dsum\Dleg{n}{p}\frac{1}{n^{s}}\mathpunct{\cdot}
\]
The equation deduced from this and analogous to equation (7) differs from the latter only in that the double series denoted by $\Dsum'$ are preceded by a minus sign whenever the quadratic form under the sum sign $\Dsum'$ belongs to the second genus. Thus again setting $s=1+\varrho$, we have
\[
(k-l)\frac{(p-1)}{2p\sqrt{p}}\cdot\frac{\pi}{\varrho}
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{388}{XXIV}{368}\DHead{368}{\footnotesize ON THE USE OF INFINITE SERIES IN NUMBER THEORY.}}%
\Folio{L0388}{Volume I\enspace / \enspace XXIV}{contents-b}{\PrintNumber{L0388}{368}}%
\noindent for the value of the left-hand side. As the right-hand side clearly remains finite, we conclude that
\[
k-l=0,
\]
which gives
\[
k=l=A-B=2A-\tfrac{1}{4}(p-1).
\]
Thus the two genera contain the same number of forms.

This result includes the theorem already cited from the Théorie des Nombres. Indeed, when $p$ is of the form $8\nu+1$, the two ambiguous forms
\[
x^2+py^2,\quad 2x^2+2xy+\tfrac{1}{2}(p+1)y^2,
\]
which do not give two forms in passing to M. \textsc{Gauss}’s classification, both belong to the first genus. Thus \textsc{Legendre}’s symbols and those we have just used are related by
\[
k=2(M-2)+2,\quad l=2N,
\]
from which we conclude that $M=N+1$.

By an analysis just like the one applied above to the determinants $-q$ and $-p$, we can obtain the number of quadratic forms whose determinant is any number, positive or negative, prime or composite. We thus find the following theorems:

“With $q$ still a prime of the form $4\nu+3$, let $A$ and $B$ denote respectively the numbers of quadratic residues and non-residues of $q$ between the bounds $\frac{1}{8}q$ and $\frac{3}{8}q$. Then the number of forms with determinant $-2q$ is expressed by
\[
2(A-B),
\]
these forms being equally distributed between the two genera that exist in this case.”

“With $p$ a prime of the form $4\nu+1$, let $A$ and $B$ be the respective numbers of quadratic residues and non-residues between $0$ and $\frac{1}{8}p$. Likewise let $A'$ and $B'$ be the numbers of residues and non-residues lying between $\frac{3}{8}p$ and $\frac{1}{2}p$. Then the number of quadratic forms with determinant $-2p$ is expressed by
\[
2(A-B-A'+B'),
\]
these forms being equally distributed between the two genera.”

“With the letters $p$ and $q$ retaining their preceding meanings, denote generally by $a$ the numbers less than and relatively prime to $pq$ for which $\Dleg{a}{p}=\Dleg{a}{q}$, and by $b$ the analogous numbers satisfying the condition%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{389}{XXIV}{369}\DHead{369}{\footnotesize ON THE USE OF INFINITE SERIES IN NUMBER THEORY.}\DSig{G. Lejeune Dirichlet’s Works.}{47}}%
\Folio{L0389}{Volume I\enspace / \enspace XXIV}{contents-b}{\PrintNumber{L0389}{369}}%
$\Dleg{b}{p}=-\Dleg{b}{q}\mathpunct{\cdot}$ The number of quadratic forms whose determinant is $-pq$ is then
\[
\frac{\Dsum b-\Dsum a}{pq}\quad\text{or}\quad 3\,\frac{\Dsum b-\Dsum a}{pq}\,,
\]
according as $pq\equiv7$ or $\equiv3\Dmod{8}$, these forms again being equally divided between the two genera.” (This theorem can be stated in another, simpler form, like the statement given above for determinant $-q$.)

And so on.

When the determinant is a positive number $D$, the analysis giving the number of distinct quadratic forms requires particular care because of the new conditions to be observed in the double sums we denoted by $\Dsum'$. These conditions are added to those that apply to negative determinants. They are, 1\textsuperscript{st}, that the values of $x$ and $y$ must be chosen so as to make the trinomial $ax^2+2bxy+cy^2$ positive, and 2\textsuperscript{nd}, that one must use only one of the infinitely many pairs of values of $x$ and $y$ derived from one another by the formulas
\[
x'=xt-(bx+cy)u,\quad y'=yt+(ax+by)u,
\]
where $t$ and $u$ denote all positive or negative numbers satisfying the equation
\begin{equation*}\tag*{(8)}
t^2-Du^2=1.
\end{equation*}

This introduces into the expression for the double series the factor
\[
\log(T+U\sqrt{D}),
\]
where $T$ and $U$ denote the components of the least solution of the preceding equation after excluding the pair $(1,0)$, so that this logarithm plays the same role here as the number $\pi$ in the case of negative determinants. On the other hand, the series analogous to those we designated by
\[
\Dsum\Dleg{n}{q}\frac{1}{n}\quad\text{and}\quad\Dsum(-1)^{\frac{1}{2}(n-1)}\Dleg{n}{p}\frac{1}{n},
\]
and which appears on the other side of the equation, is likewise expressed by a logarithm such as $\log(T'+U'\sqrt{D})$, where $T'$ and $U'$ are the solution of equation (8) obtained by applying trigonometric functions.\DMark{*)}\PrintNote{L0389-1}{369}{\DMark{*)}\, p. 343 of this edition of Lejeune Dirichlet’s Works.\quad K.} Now by a well-known%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{390}{XXIV}{370}\DHead{370}{\footnotesize ON THE USE OF INFINITE SERIES IN NUMBER THEORY.}}%
\Folio{L0390}{Volume I\enspace / \enspace XXIV}{contents-b}{\PrintNumber{L0390}{370}}%
theorem we have
\[
T'+U'\sqrt{D}=(T+U\sqrt{D})^{\lambda},
\]
where $\lambda$ is an integer and consequently
\[
\lambda=\frac{\log(T'+U'\sqrt{D})}{\log(T+U\sqrt{D})}.
\]

It is therefore on this integer $\lambda$ that the number of forms depends, but the expression of that dependence differs slightly according to the different forms the determinant $D$ can take.

Besides determining the number of forms, the analysis we have just outlined has the advantage of greatly simplifying several important theories already known but previously established only by very complicated methods. These include the theories summed up in the beautiful theorems proved by M. \textsc{Gauss} in arts. 252, 261 and 287, III of the Disq. arith., the last of which in particular has hitherto required many extensive investigations. (See the end of art. 287.) The same theorem also follows from a very simple combination of the law of reciprocity with the proposition on arithmetic progressions. But this proof does not differ essentially from the one just outlined, at least if, to establish that every arithmetic progression contains infinitely many primes, we use series as in the memoir cited above.

The theorems that determine the number of quadratic forms implicitly contain many propositions that can be stated independently of the theory of these forms and might be very difficult to prove without the combined aid of our series and M. \textsc{Gauss}’s formulas. It follows, for example, from what we saw above that for a prime $q=4\nu+3$ the sum of the quadratic non-residues always exceeds that of the residues\DMark{*)}\PrintNote{L0390-1}{370}{\DMark{*)}\, We also have $A>B$, where $A$ and $B$ denote, as above, the numbers of residues and non-residues of $q$ below $\frac{1}{2}q$. In an article in the Bulletin de M. \textsc{de Férussac} (March 1831, p. 137), in which M. \textsc{Cauchy} states a remarkable theorem on primes $4\nu+3$, that celebrated analyst distinguishes two cases according as $A>B$ or $A<B$. What we have proved above shows that the second case cannot occur and removes the indeterminacy that M. \textsc{Cauchy}’s theorem seemed to present.}, and that for a prime $p=4\nu+1$ among the positive integers less than $\frac{1}{4}p$ there are always more residues than non-residues, and so forth. We can further increase the number of these propositions, since the series%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{391}{XXIV}{371}\DHead{371}{\footnotesize ON THE USE OF INFINITE SERIES IN NUMBER THEORY.}\DSig{}{47\textsuperscript{*}}}%
\Folio{L0391}{Volume I\enspace / \enspace XXIV}{contents-b}{\PrintNumber{L0391}{371}}%
we have considered can in several cases be summed without assuming $s=1$. This occurs, for example, for the series $\Dsum\Dleg{n}{p}\frac{1}{n^2}$, where the symbol $\Dsum$ refers to all integer values of $n$ beginning with $n=1$, except those divisible by $p$. Carrying out this summation, we conclude that for a prime $p=4\nu+1$ we always have $\Dsum a^2>\Dsum b^2$.

Similar considerations can be used to remove the indeterminacy in the formulas that M. \textsc{Jacobi} and I published for obtaining a solution of $t^2-Du^2=1$ by means of trigonometric functions\DMark{*)}\PrintNote{L0391-1}{371}{\DMark{*)}\, Compte rendu de l’Académie de Berlin, October 1837. Vol. XVII of the Journal de \textsc{Crelle}.\DMark{\textsuperscript{1})}}\PrintNote{L0391-2}{371}{\DMark{\textsuperscript{3})}\, p. 343 of this edition of G. Lejeune Dirichlet’s Works.\quad K.}. As an example, suppose $D=p$. Then we have
\begin{align*}
k\sqrt{p}+h&=\frac{2}{\sqrt{p}}\Dprod\left(1-e^{\frac{2a\pi}{p}\sqrt{-1}}\right)=\frac{2^{\frac{1}{2}(p+1)}}{\sqrt{p}}\Dprod\sin\frac{a\pi}{p},\\
k\sqrt{p}-h&=\frac{2}{\sqrt{p}}\Dprod\left(1-e^{\frac{2b\pi}{p}\sqrt{-1}}\right)=\frac{2^{\frac{1}{2}(p+1)}}{\sqrt{p}}\Dprod\sin\frac{b\pi}{p},
\end{align*}
where the sign $\Dprod$ applies to all values of $a$ or $b$, and where the integers $h$ and $k$ satisfy the equation
\[h^2-pk^2=-4.\]
Some questions require us to know the signs of the values of $k$ and $h$ obtained from the preceding equations.

The value of $k$ is evidently positive, but the sign of $h$ is difficult to determine. To determine it, note that $h$ will be positive or negative according as the ratio
\[\frac{k\sqrt{p}+h}{k\sqrt{p}-h}\]
is greater or less than unity. It all comes down, then, to seeing whether
\[\log\left(\frac{k\sqrt{p}+h}{k\sqrt{p}-h}\right)\]
is positive or negative. Expansion in a series gives
\[\log\left(\frac{k\sqrt{p}+h}{k\sqrt{p}-h}\right)=-\Dsum\frac{1}{n}\left(\Dsum e^{\frac{2an\pi}{p}\sqrt{-1}}-\Dsum e^{\frac{2bn\pi}{p}\sqrt{-1}}\right),\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{392}{XXIV}{372}\DHead{372}{\footnotesize ON THE USE OF INFINITE SERIES IN NUMBER THEORY.}}%
\Folio{L0392}{Volume I\enspace / \enspace XXIV}{contents-b}{\PrintNumber{L0392}{372}}%
\noindent where the summation over $n$ extends over all positive integer values. Now the difference
\[\Dsum e^{\frac{2an\pi}{p}\sqrt{-1}}-\Dsum e^{\frac{2bn\pi}{p}\sqrt{-1}}\]
vanishes when $n$ is divisible by $p$. In the other cases it becomes $\Dleg{n}{p}\sqrt{p}$ by M. \textsc{Gauss}’s formulas. Thus we simply have
\[\log\left(\frac{k\sqrt{p}+h}{k\sqrt{p}-h}\right)=-\sqrt{p}\Dsum\Dleg{n}{p}\frac{1}{n},\]
where the values of $n$ divisible by $p$ must be excluded.

The series on the right is the limit of $\Dsum\Dleg{n}{p}\frac{1}{n^s}$ as $s$ tends to unity, and the latter can be decomposed into infinitely many factors, all positive, as follows:
\[\frac{1}{1-\Dleg{2}{p}\frac{1}{2^s}}\cdot\frac{1}{1-\Dleg{3}{p}\frac{1}{3^s}}\cdot\frac{1}{1-\Dleg{5}{p}\frac{1}{5^s}}\Dcdots{3}\]
where the entire sequence of primes enters with only $p$ excepted. We conclude that $\Dsum\Dleg{n}{p}\frac{1}{n}$ is positive and consequently that the sign of $h$ we wanted to determine is negative.

I shall close this note by showing how the preceding series can be used to determine limiting expressions for the mean values of certain very irregular functions relating to properties of numbers. (For the definition of mean values of such functions, see the Disq. arithm. art. 301.) In a memoir recently read before the Berlin Academy\DMark{*)}\PrintNote{L0392-1}{372}{\DMark{*)}\, Compte rendu for February 1838.\DMark{\textsuperscript{1})}}, I set out to establish some principles from which these limiting expressions, or ultimate laws, can be deduced, and which are very useful in various investigations. I applied these principles to proving the remarkable formula\DMark{**)}\PrintNote{L0392-2}{372}{\DMark{**)}\, which is exact only in its first term, the true limiting expression being $\Dsum\frac{1}{\log(n)}$\,\DMark{\textsuperscript{2})}.}\PrintNote{L0392-3}{372}{\DMark{\textsuperscript{1})}\, p. 351 of this edition of G. Lejeune Dirichlet’s Works.\qquad\textsuperscript{2}) Note in Lejeune Dirichlet’s hand in the copy sent to Gauss.\quad K.} given by \textsc{Legendre} for closely approximating the number of primes below any very large bound, and to other questions of the same kind. I found, for example, that the very simple formula
\[\log n+2C,\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{393}{XXIV}{373}\DHead{373}{\footnotesize ON THE USE OF INFINITE SERIES IN NUMBER THEORY.}}%
\Folio{L0393}{Volume I\enspace / \enspace XXIV}{contents-b}{\PrintNumber{L0393}{373}}%
\noindent where $C$ denotes a well-known constant (\textsc{Euleri} Calc. diff. p. 444), gives, with increasing accuracy as $n$ grows, the mean number of divisors of the integer $n$, and that we likewise have for the mean sum of these divisors
\[\tfrac{1}{6}\pi^2n-\tfrac{1}{2}.\]

These results were deduced from \textsc{Lambert}’s familiar series and from another analogous series. They could also be deduced from the series considered above. Here is a new result derived from these latter series. Let $f(n)$ be the function of $n$ giving the number of ways in which the number $n$ can be decomposed into two relatively prime factors. As is well known, we have $f(n)=2^\lambda$, where $\lambda$ denotes the number of distinct prime divisors of $n$. This being understood, we easily find
\[\Dsum\frac{f(n)}{n^s}=\frac{\varphi^2(s)}{\varphi(2s)},\]
where we have set $\varphi(s)=1+\frac{1}{2^s}+\frac{1}{3^s}+\Dcdots{3}$ and the summation extends over all integer values of $n$ beginning with $n=1$. Setting $s=1+\varrho$ as above and expanding the right-hand side in ascending powers of $\varrho$ gives
\[\Dsum\frac{f(n)}{n^{1+\varrho}}=\frac{6}{\pi^2}\left[\frac{1}{\varrho^2}+\left(\frac{12C'}{\pi^2}+2C\right)\frac{1}{\varrho}+\Dcdots{3}\right].\]
The constant $C$ is the same as above, and $C'$ denotes the series
\[\frac{\log2}{2^2}+\frac{\log3}{3^2}+\frac{\log4}{4^2}+\Dcdots{3}.\]
By the method developed in the memoir cited, we find at once that the limiting expression for the mean value of $f(n)$ is
\[\frac{6}{\pi^2}\left(\log n+\frac{12C'}{\pi^2}+2C\right).\]

The remarkable formulas which M. \textsc{Gauss} gave in art. 301 and the following articles of his fine work can be obtained by a similar analysis. Suppose, for example, that we wish to obtain the mean number of genera for determinant $-n$. Write $F(n)$ for the number of genera for that determinant. Compare art. 231, where all complete characters assignable \textit{a priori} are enumerated, with arts. 261 and 287, where the illustrious author shows that only half these characters correspond to genera that actually exist. We readily obtain the five equations that%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{394}{XXIV}{374}\DHead{374}{\footnotesize ON THE USE OF INFINITE SERIES IN NUMBER THEORY.}}%
\Folio{L0394}{Volume I\enspace / \enspace XXIV}{contents-b}{\PrintNumber{L0394}{374}}%
follow and in which, for brevity, we have set
\[\psi(s)=1+\frac{1}{3^s}+\frac{1}{5^s}+\Dcdots{3},\quad\chi(s)=1-\frac{1}{3^s}+\frac{1}{5^s}-\frac{1}{7^s}+\Dcdots{3}:\]
\[\left\{\begin{aligned}
\frac{2}{8^s-4^s}\cdot\frac{\psi^2(s)}{\psi(2s)}&=\Dsum\frac{F(n)}{n^s},&\quad n&=8v,\\
\frac{1}{4^s}\cdot\frac{\psi^2(s)}{\psi(2s)}&=\Dsum\frac{F(n)}{n^s},&\quad n&=8v+4,\\
\frac{1}{2^s}\cdot\frac{\psi^2(s)}{\psi(2s)}&=\Dsum\frac{F(n)}{n^s},&\quad n&=4v+2,\\
\frac{1}{2}\cdot\frac{\psi^2(s)+\chi^2(s)}{\psi(2s)}&=\Dsum\frac{F(n)}{n^s},&\quad n&=4v+1,\\
\frac{1}{4}\cdot\frac{\psi^2(s)-\chi^2(s)}{\psi(2s)}&=\Dsum\frac{F(n)}{n^s},&\quad n&=4v+3,
\end{aligned}\right.\]
where the sums extend over all positive integer values of $n$ of the linear form indicated alongside. Setting $s=1+\varrho$ as above, we find the following limiting expressions for the mean value of $F(n)$, one for each of the five forms just enumerated
\begin{gather*}
\frac{8}{\pi^2}\left(\log n+\frac{12C'}{\pi^2}+2C-\tfrac{8}{3}\log2\right),\\
\frac{4}{\pi^2}\left(\log n+\frac{12C'}{\pi^2}+2C-\tfrac{2}{3}\log2\right),\\
\frac{4}{\pi^2}\left(\log n+\frac{12C'}{\pi^2}+2C+\tfrac{1}{3}\log2\right),\\
\frac{4}{\pi^2}\left(\log n+\frac{12C'}{\pi^2}+2C+\tfrac{4}{3}\log2\right),\\
\frac{2}{\pi^2}\left(\log n+\frac{12C'}{\pi^2}+2C+\tfrac{4}{3}\log2\right),
\end{gather*}
and since among any eight consecutive integers there are respectively
\[1,\ \ 1,\ \ 2,\ \ 2,\ \ 2,\]
of these five forms
\[8v,\ \ 8v+4,\ \ 4v+2,\ \ 4v+1,\ \ 4v+3,\]
it follows that the limiting expression for the mean number of genera for a determinant $-n$ whose linear form is unspecified is the sum of the preceding expressions weighted respectively by the fractions $\tfrac{1}{8}$, $\tfrac{1}{8}$, $\tfrac{2}{8}$, $\tfrac{2}{8}$, $\tfrac{2}{8}$. We thus find
\[\frac{4}{\pi^2}\left(\log n+\frac{12C'}{\pi^2}+2C-\tfrac{1}{6}\log2\right),\]
which coincides with M. \textsc{Gauss}’s result.

Berlin, May 1838.

\DRule%
\par\endgroup%
\Needspace{.49\textheight}\bigskip%
\DMarkPage{L0395}{XXV. Multiple integrals, French account}%
\begingroup%
\PrintInfo{\DPage{395}{XXV}{375}\DHead{}{}}%
\PrintInfo{\DPage{396}{XXV}{376}\DHead{}{}}%
\Folio{L0395}{Volume I\enspace / \enspace XXV}{contents-b}{\PrintNumber{L0395}{375}--\PrintNumber{L0396}{376}}%
\begin{center}
{\Large ON A NEW METHOD\\
FOR EVALUATING\\
MULTIPLE INTEGRALS.\par}

\smallskip

{\footnotesize BY}

\smallskip

{\large G. LEJEUNE DIRICHLET.\par}
\end{center}

\DBand{Comptes rendus hebdomadaires des séances de l’Académie des Sciences, vol. VIII, pp. 156---160.}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{397}{XXV}{377}\DHead{}{}\DSig{G. Lejeune Dirichlet’s Works.}{48}}%
\Folio{L0397}{Volume I\enspace / \enspace XXV}{contents-b}{\PrintNumber{L0397}{377}}%
\begin{center}
ON A NEW METHOD\\
FOR EVALUATING MULTIPLE INTEGRALS.\\
{\small [Communication made at the session on Monday, 4 February 1839.]}
\end{center}

\DRule

It is well known that the evaluation or even the reduction of multiple integrals generally presents very great difficulties when the inequalities defining the range of integration involve several of the variables at once. In studying some questions of mathematical physics which ultimately depend on evaluating a class of multiple integrals of arbitrary order, I was led to a method that seems in many cases to lessen the difficulties just mentioned. The method consists simply in multiplying the expression to be integrated by a factor whose value is unity throughout the region of integration and which vanishes outside that region. The differential expression thus modified may be integrated between very simple constant limits, such as 0 and $\infty$, or $-\infty$ and $\infty$, and the question will usually be much easier to treat. I shall apply this procedure to some particular problems. As the first example, I choose the celebrated problem of the attraction of homogeneous ellipsoids. What is remarkable about this method when applied to the problem is that the two cases of an exterior and an interior point are solved by one and the same analysis. Previously the exterior case was always reduced to the interior one, or the two were treated by quite different means. The analysis extends in general to every law of attraction proportional to any integral or fractional power of the distance. The same analysis reduces the problem to quadratures when the density, instead of being constant, is any integral rational function of the three rectangular coordinates. For simplicity, however, I shall assume the density constant and equal to unity.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{398}{XXV}{378}\DHead{378}{\footnotesize ON A NEW METHOD}}%
\Folio{L0398}{Volume I\enspace / \enspace XXV}{contents-b}{\PrintNumber{L0398}{378}}%
Let $x$, $y$, $z$ be the coordinates of any point of the attracting mass, and $a$, $b$, $c$ those of the point attracted. Set $\varrho^2=(x-a)^2+(y-b)^2+(z-c)^2$ and let the law of attraction be $\frac{1}{\varrho^p}$, with the constant $p$ assumed to lie between 2 and 3, a case to which all the others may easily be reduced. With this understood, the question reduces to determining the triple integral
\begin{equation*}
-\frac{1}{p-1}\int\!\int\!\int\frac{dx\,dy\,dz}{\varrho^{p-1}}\qquad\Bigl(\bigl(\tfrac{x}{\alpha}\bigr)^2+\bigl(\tfrac{y}{\beta}\bigr)^2+\bigl(\tfrac{z}{\gamma}\bigr)^2<1\Bigr)\tag*{(1)}
\end{equation*}

\noindent whose derivative with respect to $a$ gives the component of attraction parallel to the axis of $x$. I shall denote this component by $A$. Now, since the integral
\[
\frac{2}{\pi}\int_0^\infty\frac{\sin\varphi}{\varphi}\cos g\varphi\,d\varphi
\]

\noindent equals unity or zero according as the positive constant $g$ is less than or greater than unity, it follows that integral (1) is the real part of
\[
-\frac{2}{\pi(p-1)}\int_0^\infty\frac{\sin\varphi}{\varphi}\,d\varphi\int\!\int\!\int e^{\left[\left(\frac{x}{\alpha}\right)^2+\left(\frac{y}{\beta}\right)^2+\left(\frac{z}{\gamma}\right)^2\right]\varphi\sqrt{-1}}\,\frac{dx\,dy\,dz}{\varrho^{p-1}},
\]

\noindent where the integrations with respect to $x$, $y$, $z$ can now extend from $-\infty$ to $\infty$. To obtain the triple integral in these variables, express the fraction $\frac{1}{\varrho^{p-1}}$ or $\frac{1}{(\varrho^2)^{\frac{1}{2}(p-1)}}$ by a definite integral using the familiar formula of \textsc{Euler},
\begin{equation*}
\int_0^\infty e^{q\psi\sqrt{-1}}\,\psi^{r-1}\,d\psi=\frac{\varGamma(q)e^{\frac{1}{2}r\pi\sqrt{-1}}}{q^r}\tag*{(2)}
\end{equation*}

\noindent which M. \textsc{Poisson} proved, and which assumes that the constants $q$ and $r$ are positive and that $r<1$. Replacing $\varrho^2$ by its value yields
\[
-\frac{2}{\pi}\,\frac{e^{-\frac{1}{4}(p-1)\pi\sqrt{-1}}}{(p-1)\varGamma(\tfrac{1}{2}(p-1))}\int_0^\infty\frac{\sin\varphi}{\varphi}\,d\varphi\int_0^\infty\psi^{\frac{1}{2}(p-1)-1}\,e^{(a^2+b^2+c^2)\psi}\,d\psi\pdot U,
\]

\noindent where, for brevity, $U$ denotes the product of three single integrals. The one in $x$ is, by a familiar formula derived from equation (2),
\[
\int_{-\infty}^{+\infty}e^{\left[\left(\psi+\frac{\varphi}{\alpha^2}\right)x^2-2a\psi x\right]\sqrt{-1}}\,dx=\frac{1+\sqrt{-1}}{\sqrt{2}}\cdot\sqrt{\frac{\alpha^2\pi}{\alpha^2\psi+\varphi}}\,e^{-\frac{\alpha^2a^2\psi^2}{\alpha^2\psi+\varphi}\sqrt{-1}}.
\]

\noindent Substituting this value and the values of the other two analogous integrals, then replacing the variable $\psi$ by another variable $s$ such that $\psi=\frac{\varphi}{s}$, differentiating with respect to $a$, and noting that%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{399}{XXV}{379}\DHead{379}{\footnotesize FOR EVALUATING MULTIPLE INTEGRALS.}\DSig{}{48\textsuperscript{*}}}%
\Folio{L0399}{Volume I\enspace / \enspace XXV}{contents-b}{\PrintNumber{L0399}{379}}%
\[
\left(\frac{1+\sqrt{-1}}{\sqrt{2}}\right)^3=\sqrt{-1}\,e^{\frac{1}{4}\pi\sqrt{-1}},
\]

\noindent we find
\[
\begin{aligned}&\frac{4a}{\alpha^2}\,\frac{\sqrt{\pi}}{\varGamma(\tfrac{1}{2}(p-1))}\,\frac{e^{-\frac{1}{4}(p-2)\pi\sqrt{-1}}}{p-1}\int_0^\infty\frac{s^{1-\frac{1}{2}p}\,ds}{\sqrt{\left(1+\frac{s}{\alpha^2}\right)^3\left(1+\frac{s}{\beta^2}\right)\left(1+\frac{s}{\gamma^2}\right)}}\\
&\qquad{}\int_0^\infty\frac{\sin\varphi}{\varphi^{2-\frac{1}{2}p}}\,e^{\varphi\left(\frac{a^2}{\alpha^2+s}+\frac{b^2}{\beta^2+s}+\frac{c^2}{\gamma^2+s}\right)\sqrt{-1}}\,d\varphi.\end{aligned}
\]

\noindent To reduce this expression to its real part, it is enough to find that of
\[
e^{-\frac{1}{4}(p-2)\pi\sqrt{-1}}\int_0^\infty\frac{\sin\varphi}{\varphi^{2-\frac{1}{2}p}}\,e^{\sigma\varphi\sqrt{-1}}\,d\varphi,
\]

\noindent where, for brevity, we have set
\[
\sigma=\frac{a^2}{\alpha^2+s}+\frac{b^2}{\beta^2+s}+\frac{c^2}{\gamma^2+s}.
\]

\noindent If we replace $\sin\varphi$ by imaginary exponentials, this integral is given immediately by equation (2), provided we remember that the right-hand side of that equation must be replaced by
\[
\frac{\varGamma(r)e^{-\frac{1}{2}r\pi\sqrt{-1}}}{(-q)^r},
\]

\noindent when $q$ is negative. We thus find that the required real part is zero or
\[
-\frac{\varGamma(\tfrac{1}{2}p-1)\sin\tfrac{1}{2}p\pi}{2(1-\sigma)^{\frac{1}{2}p-1}}=\frac{\pi}{2\varGamma(2-\tfrac{1}{2}p)}\cdot\frac{1}{(1-\sigma)^{\frac{1}{2}p-1}},
\]

\noindent according as $\sigma>1$ or $\sigma<1$.

I. If the point is interior, we have
\[
\frac{a^2}{\alpha^2}+\frac{b^2}{\beta^2}+\frac{c^2}{\gamma^2}<1,
\]

\noindent and consequently $\sigma<1$ as well, since the variable $s$ is positive. We therefore obtain
\[
\begin{aligned}&A=\frac{2a\pi^{\frac{3}{2}}}{(p-1)\alpha^2\varGamma(\tfrac{1}{2}(p-1))\varGamma(2-\tfrac{1}{2}p)}\int_0^\infty\frac{s^{1-\frac{1}{2}p}\,ds}{\sqrt{\left(1+\frac{s}{\alpha^2}\right)^3\left(1+\frac{s}{\beta^2}\right)\left(1+\frac{s}{\gamma^2}\right)}}\\
&\qquad{}\left(1-\frac{a^2}{\alpha^2+s}-\frac{b^2}{\beta^2+s}-\frac{c^2}{\gamma^2+s}\right)^{1-\frac{1}{2}p}.\end{aligned}
\]

II. If the point is exterior, determine the unique positive root $\lambda$ of the equation $\sigma=1$. We evidently have $\sigma>1$ or $\sigma<1$, according as $s<\lambda$ or $s>\lambda$. The expression for $A$ in this case is therefore
\[
\begin{aligned}&A=\frac{2a\pi^{\frac{3}{2}}}{(p-1)\alpha^2\varGamma(\tfrac{1}{2}(p-1))\varGamma(2-\tfrac{1}{2}p)}\int_\lambda^\infty\frac{s^{1-\frac{1}{2}p}\,ds}{\sqrt{\left(1+\frac{s}{\alpha^2}\right)^3\left(1+\frac{s}{\beta^2}\right)\left(1+\frac{s}{\gamma^2}\right)}}\\
&\qquad{}\left(1-\frac{a^2}{\alpha^2+s}-\frac{b^2}{\beta^2+s}-\frac{c^2}{\gamma^2+s}\right)^{1-\frac{1}{2}p}.\end{aligned}
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{400}{XXV}{380}\DHead{380}{\footnotesize ON A NEW METHOD FOR EVALUATING MULTIPLE INTEGRALS.}}%
\Folio{L0400}{Volume I\enspace / \enspace XXV}{contents-b}{\PrintNumber{L0400}{380}}%
\noindent If in this last expression we write $\lambda+s$ in place of $s$ and set
\[
\alpha^2+\lambda=\alpha'^2,\quad a'=\frac{a\alpha}{\alpha'},\quad \beta^2+\lambda=\beta'^2,\quad b'=\frac{b\beta}{\beta'},\quad \gamma^2+\lambda=\gamma'^2,\quad c'=\frac{c\gamma}{\gamma'},
\]

\noindent it takes the same form as in the case of the interior point. This is as it should be by M. \textsc{Ivory}’s theorem on corresponding points, which, as M. \textsc{Poisson} has already remarked, extends to every law of attraction depending on distance. It is hardly necessary to add that the analysis just developed applies to any integral of the same form as integral (1), however many variables it may contain.

As a second example I shall give the integral
\[
V=\int x^{a-1}y^{b-1}z^{c-1}\Ddots{3}\,dx\,dy\,dz\Ddots{3},
\]

\noindent which is to extend over all positive values of $x$, $y$, $z$, \Ddots{3} such that
\[
\left(\frac{x}{\alpha}\right)^p+\left(\frac{y}{\beta}\right)^q+\left(\frac{z}{\gamma}\right)^r+\Dcdots{3}<1,
\]

\noindent the constants $a$, $b$, $c$, \Ddots{3} $p$, $q$, $r$, \Ddots{3} $\alpha$, $\beta$, $\gamma$, \Ddots{3} being likewise positive. An entirely similar analysis leads to the following very simple expression, which can also be obtained by other means and contains many results concerning volumes, centres of gravity, moments of inertia, and so on:
\[
V=\frac{\alpha^a\beta^b\gamma^c\Ddots{3}}{pqr\Ddots{3}}\,\frac{\varGamma\left(\frac{a}{p}\right)\varGamma\left(\frac{b}{q}\right)\varGamma\left(\frac{c}{r}\right)\Dcdots{3}}{\varGamma\left(1+\frac{a}{p}+\frac{b}{q}+\frac{c}{r}+\Dcdots{3}\right)}.
\]

In closing I note that the transformed integral obtained by the procedure indicated can in many cases become indeterminate because of the infinite limits. To avoid the difficulties and even inaccuracies that might arise from this circumstance, one should use the ingenious device employed by MM. \textsc{Poisson} and \textsc{Cauchy} in various investigations. It consists in replacing the proposed integral by another of which the first can be regarded as the limit and which remains completely determinate when treated by the method we have just illustrated.

\DRule%
\par\endgroup%
\Needspace{.49\textheight}\bigskip%
\DMarkPage{L0401}{XXVI. Multiple integrals, German notice}%
\begingroup%
\PrintInfo{\DPage{401}{XXVI}{381}\DHead{}{}}%
\PrintInfo{\DPage{402}{XXVI}{382}\DHead{}{}}%
\Folio{L0401}{Volume I\enspace / \enspace XXVI}{contents-b}{\PrintNumber{L0401}{381}--\PrintNumber{L0402}{382}}%
\begin{center}
{\Large ON A NEW METHOD\\
FOR EVALUATING MULTIPLE INTEGRALS.}

\smallskip

BY

\smallskip

G. LEJEUNE DIRICHLET.
\end{center}

\DBand{Bericht über die Verhandlungen der Königl. Preuss. Akademie der Wissenschaften.\ \ Year 1839, pp. 18---25.}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{403}{XXVI}{383}\DHead{}{}}%
\Folio{L0403}{Volume I\enspace / \enspace XXVI}{contents-b}{\PrintNumber{L0403}{383}}%
\begin{center}
\textbf{ON A NEW METHOD\\
FOR EVALUATING MULTIPLE INTEGRALS.}

\smallskip

{\small [Extract from a memoir read at the Academy of Sciences\\
on 14 February 1839.]}
\end{center}
\DRule

As is well known, evaluating a multiple integral, or even reducing it to another of lower order, is generally among the more difficult problems, especially when the limits of integration for the individual variables depend on one another instead of being constant, so that the domain of integration is expressed by one or more inequalities involving more than one variable. In treating certain physical problems that ultimately come down to evaluating a class of multiple integrals of unspecified order, the author was led to the method that is the subject of the memoir. It gives the values of the integrals needed in that investigation and proves applicable to many other integrals of widely different forms. The method is at once so fruitful and so simple that one can indeed wonder why it was never applied earlier to similar investigations. The principle of this method for treating multiple integrals with variable limits rests on the known property of certain definite integrals that they depend on the constants they contain in different ways on different intervals, or, in other words, that they are discontinuous functions of these%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{404}{XXVI}{384}\DHead{384}{\footnotesize ON A NEW METHOD FOR EVALUATING MULTIPLE INTEGRALS.}}%
\Folio{L0404}{Volume I\enspace / \enspace XXVI}{contents-b}{\PrintNumber{L0404}{384}}%
constants. It is known, for example, that the simple expression
\[\frac{2}{\pi}\int_0^\infty\cos g\varphi\,\frac{\sin\varphi}{\varphi}\,d\varphi\]
\noindent equals unity as long as $g$ lies between $-1$ and $+1$, but vanishes when $g$ lies outside that interval. Suppose now that we have a triple integral --- we refrain from choosing one of higher order solely because, with three variables, the procedure still admits a geometrical interpretation that makes its course easy to describe --- to be extended over a given region, for instance the region bounded by an ellipsoidal surface. We need only observe that when $\alpha$, $\beta$, $\gamma$ denote the principal semiaxes of this surface, whose directions are to coincide with the coordinate axes, the expression
\[\left(\frac{x}{\alpha}\right)^2+\left(\frac{y}{\beta}\right)^2+\left(\frac{z}{\gamma}\right)^2\]
\noindent is less than or greater than unity according as the point $(x,\ y,\ z)$ lies inside or outside that region. We then see at once that the definite integral
\[\frac{2}{\pi}\int_0^\infty\frac{\sin\varphi}{\varphi}\cos\left(\left(\frac{x}{\alpha}\right)^2+\left(\frac{y}{\beta}\right)^2+\left(\frac{z}{\gamma}\right)^2\right)\varphi\,d\varphi\]
\noindent has the value unity within the ellipsoid and vanishes outside it. Thus, if we multiply the given differential expression $Pdx\,dy\,dz$, where $P$ denotes any function of $x$, $y$, $z$, by the preceding integral, we no longer have to take account of the original limits when integrating. That is, the integrations with respect to the variables $x$, $y$, $z$ can be carried out between the constant limits $-\infty$ and $\infty$, since the discontinuous factor that has been introduced plainly causes the elements over which the integration is not to extend to drop out of their own accord. The procedure just described can be summed up briefly as follows. Every integral to be extended over a given part of space, or, if one wishes, over a mass bounded on all sides, can at once be transformed into another that extends over the whole of infinite space and will therefore in most cases be much easier to treat. To do so, we let the density vanish outside the given%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{405}{XXVI}{385}\DHead{385}{\footnotesize ON A NEW METHOD FOR EVALUATING MULTIPLE INTEGRALS.}\DSig{G. Lejeune Dirichlet’s Works.}{49}}%
\Folio{L0405}{Volume I\enspace / \enspace XXVI}{contents-b}{\PrintNumber{L0405}{385}}%
region, a condition that can always be met easily by means of a discontinuous factor. It is surprising how greatly this transformation, from which at first sight one is inclined to expect little, simplifies the most difficult integrations, and how easily it solves problems that otherwise require subtle devices or extensive calculations, using only a few long-known definite integrals.

Of the applications of this method given in the memoir, only a few of the simpler ones can be indicated briefly here. As a first example we choose the attraction of ellipsoids, a problem that has occupied mathematicians in so many ways and more than any other in the integral calculus.

As is well known, in this problem the case of an exterior point has always been reduced to the less difficult case of an interior point except where the two cases have been solved independently, with quite different means used for each.

The procedure above allows both cases to be treated in the same way and independently. They need only be distinguished when the result of the investigation is to be expressed in its final and simplest form. Furthermore, the procedure is applicable when the attraction is inversely proportional to any other integral or fractional power of the distance, as well as when it is inversely proportional to the square. Likewise, the density of the attracting mass need not be assumed constant, and may be expressed by any polynomial in the three coordinates $x$, $y$, $z$. For simplicity, however, the density will here be assumed constant and equal to unity.

Let $\alpha$, $\beta$, $\gamma$ be the semiaxes of the ellipsoid, $a$, $b$, $c$ the coordinates of the point attracted, and $x$, $y$, $z$ those of any point of the attracting mass. Let
\[\varrho^2=(x-a)^2+(y-b)^2+(z-c)^2\]
\noindent and let $\frac{1}{\varrho^p}$ be the law of attraction. Here $p$ is assumed to lie between 2 and 3, since outside these limits the procedure requires a few minor%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{406}{XXVI}{386}\DHead{386}{\footnotesize ON A NEW METHOD FOR EVALUATING MULTIPLE INTEGRALS.}}%
\Folio{L0406}{Volume I\enspace / \enspace XXVI}{contents-b}{\PrintNumber{L0406}{386}}%
modifications. Now, as is well known, the component of the attraction parallel to the axis of $x$, namely $A$, is equal to the derivative with respect to $a$ of the following integral, which is to be extended over the whole ellipsoid:
\[-\frac{1}{p-1}\int\frac{dx\,dy\,dz}{\varrho^{p-1}},\]
\noindent and by what was said above this integral becomes
\[-\frac{2}{\pi(p-1)}\int_0^\infty\frac{\sin\varphi}{\varphi}\,d\varphi\int\cos\left(\left(\frac{x}{\alpha}\right)^2+\left(\frac{y}{\beta}\right)^2+\left(\frac{z}{\gamma}\right)^2\right)\varphi\,\frac{dx\,dy\,dz}{\varrho^{p-1}},\]
\noindent where the integrations with respect to $x$, $y$, $z$ can now be extended from $-\infty$ to $\infty$. The calculation is greatly simplified by considering the following integral, whose real part coincides with the one to be found:
\[-\frac{2}{\pi(p-1)}\int_0^\infty\frac{\sin\varphi}{\varphi}\,d\varphi\int e^{\left(\left(\frac{x}{\alpha}\right)^2+\left(\frac{y}{\beta}\right)^2+\left(\frac{z}{\gamma}\right)^2\right)\varphi\sqrt{-1}}\,\frac{dx\,dy\,dz}{\varrho^{p-1}},\]
\noindent The integrations with respect to $x$, $y$, $z$ cannot be performed in this form, but they become easy to carry out if we express the factor $\frac{1}{\varrho^{p-1}}$ by means of a definite integral in such a way that the coordinates contained in $\varrho$, namely $x$, $y$, $z$, occur only in the exponent, as they do in the other factor. For this purpose we can use \textsc{Euler}’s well-known formula:
\begin{equation*}\tag*{(1)}
\int_0^\infty e^{q\psi\sqrt{-1}}\,\psi^{r-1}d\psi=\frac{\varGamma(r)}{(\pm q)^r}\,e^{\pm\frac{1}{2}r\pi\sqrt{-1}},
\end{equation*}
\noindent in which $r$ must be positive and $<1$, and the upper or lower signs apply according as $q$ is positive or negative. By this formula we therefore have
\[\frac{1}{\varrho^{p-1}}=\frac{1}{(\varrho^2)^{\frac{1}{2}(p-1)}}=\frac{e^{-\frac{1}{4}(p-1)\pi\sqrt{-1}}}{\varGamma(\tfrac{1}{2}(p-1))}\int_0^\infty e^{\varrho^2\psi\sqrt{-1}}\,\psi^{\frac{1}{2}(p-3)}\,d\psi.\]
\noindent Substituting this expression, replacing $\varrho^2$ by its value, and taking account of the fact that
\[\tfrac{1}{2}(p-1)\varGamma(\tfrac{1}{2}(p-1))=\varGamma(\tfrac{1}{2}(p+1))\]
\noindent we obtain
\[-\frac{1}{\pi\varGamma(\tfrac{1}{2}(p+1))}\,e^{\frac{1}{4}(1-p)\pi\sqrt{-1}}\int_0^\infty\!\!\int_0^\infty\frac{\sin\varphi}{\varphi}\,\psi^{\frac{1}{2}(p-3)}\,e^{(a^2+b^2+c^2)\psi\sqrt{-1}}\,Ud\varphi\,d\psi,\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{407}{XXVI}{387}\DHead{387}{\footnotesize ON A NEW METHOD FOR EVALUATING MULTIPLE INTEGRALS.}\DSig{}{49\textsuperscript{*}}}%
\Folio{L0407}{Volume I\enspace / \enspace XXVI}{contents-b}{\PrintNumber{L0407}{387}}%
where $U$ is used for brevity to denote the product of three simple integrals taken with respect to $x$, $y$, $z$ respectively. The first of them,
\[\int\limits_{-\infty}^{\infty}e^{\left(\left(\psi+\frac{\varphi}{\alpha^2}\right)x^2-2a\psi x\right)\sqrt{-1}}dx\]
has, by a well-known formula that follows easily from (1), the value
\[\sqrt{\frac{\pi}{2}}\,\frac{1+\sqrt{-1}}{\sqrt{\psi+\frac{\varphi}{\alpha^2}}}\,e^{-\frac{a^2\alpha^2\psi^2\sqrt{-1}}{\alpha^2\psi+\varphi}}.\]
Substituting this expression and the other two of the same form, and taking account of the fact that
\[\left(\frac{1+\sqrt{-1}}{\sqrt{2}}\right)^3=\sqrt{-1}\,e^{\frac{1}{4}\pi\sqrt{-1}}\]
we obtain
\begingroup\small
\[-\frac{\sqrt{\pi}\sqrt{-1}}{\varGamma(\tfrac{1}{2}(p+1))}\,e^{\frac{1}{4}(2-p)\pi\sqrt{-1}}\int\limits_0^\infty\!\int\limits_0^\infty\frac{\psi^{\frac{1}{2}(p-3)}\sin\varphi}{\varphi\sqrt{\left(\psi+\frac{\varphi}{\alpha^2}\right)\left(\psi+\frac{\varphi}{\beta^2}\right)\left(\psi+\frac{\varphi}{\gamma^2}\right)}}\,e^{\varphi\psi\left(\frac{a^2}{\varphi+\alpha^2\psi}+\frac{b^2}{\varphi+\beta^2\psi}+\frac{c^2}{\varphi+\gamma^2\psi}\right)\sqrt{-1}}d\varphi\,d\psi.\]
\endgroup
Since the expressions in the exponent and under the radical are homogeneous functions of $\varphi$, $\psi$, we see at once that the integral will be simplified if, in place of one of the variables $\varphi$, $\psi$, say $\psi$, we introduce the ratio between that variable and the other, $\varphi$. Thus, put
\[\psi=\frac{\varphi}{s},\]
where $s$ denotes the new variable. Its limits then become $\infty$ and $0$, and we may take $0$ and $\infty$ instead if we place a minus sign before the whole expression. Thus, if for brevity we put
\begin{equation*}\tag*{(2)}
S=\frac{a^2}{\alpha^2+s}+\frac{b^2}{\beta^2+s}+\frac{c^2}{\gamma^2+s}
\end{equation*}
we obtain
\[-\frac{\sqrt{\pi}\sqrt{-1}}{\varGamma(\tfrac{1}{2}(p+1))}\,e^{\frac{1}{4}(2-p)\pi\sqrt{-1}}\int\limits_0^\infty\!\int\limits_0^\infty\frac{\varphi^{\frac{1}{2}p-3}s^{1-\frac{1}{2}p}\sin\varphi}{\sqrt{\left(1+\frac{s}{\alpha^2}\right)\left(1+\frac{s}{\beta^2}\right)\left(1+\frac{s}{\gamma^2}\right)}}\,e^{\varphi S\sqrt{-1}}d\varphi\,ds.\]
Differentiating with respect to $a$ gives the expression
\[\frac{2a}{\alpha^2}\,\frac{\sqrt{\pi}}{\sqrt{\tfrac{1}{2}(p+1)}}\,e^{\frac{1}{4}(2-p)\pi\sqrt{-1}}\int\limits_0^\infty\frac{s^{1-\frac{1}{2}p}}{\sqrt{\left(1+\frac{s}{\alpha^2}\right)^3\left(1+\frac{s}{\beta^2}\right)\left(1+\frac{s}{\gamma^2}\right)}}\,ds\int\limits_0^\infty\varphi^{\frac{1}{2}p-2}\,e^{\varphi S\sqrt{-1}}\sin\varphi\,d\varphi,\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{408}{XXVI}{388}\DHead{388}{\footnotesize ON A NEW METHOD FOR EVALUATING MULTIPLE INTEGRALS.}}%
\Folio{L0408}{Volume I\enspace / \enspace XXVI}{contents-b}{\PrintNumber{L0408}{388}}%
\noindent whose real part, by what was said above, represents the required component $A$. To obtain this real part, we need only find that of
\[e^{\frac{1}{4}(2-p)\pi\sqrt{-1}}\int\limits_0^\infty\varphi^{\frac{1}{2}p-2}\,e^{\varphi S\sqrt{-1}}\sin\varphi\,d\varphi\]
which is found at once by expressing $\sin\varphi$ in terms of exponentials and then comparing with (1). In this way we find that the real part of this expression is zero or
\[\tfrac{1}{2}\varGamma(\tfrac{1}{2}p-1)\sin(\tfrac{1}{2}p-1)\pi\pdot(1-S)^{1-\frac{1}{2}p}=\frac{\pi}{2\varGamma(2-\frac{1}{2}p)}(1-S)^{1-\frac{1}{2}p}\]
according as $S>1$ or $S<1$.

To write down the final result, we must distinguish whether the point attracted, $(a,b,c)$, is an interior or an exterior point.

I. For an interior point we have
\[\frac{a^2}{\alpha^2}+\frac{b^2}{\beta^2}+\frac{c^2}{\gamma^2}<1,\]
and hence also
\[S=\frac{a^2}{\alpha^2+s}+\frac{b^2}{\beta^2+s}+\frac{c^2}{\gamma^2+s}<1,\]
since $s$ is positive. We thus obtain
\[A=\frac{a}{\alpha^2}\,\frac{\pi^{\frac{3}{2}}}{\varGamma(\tfrac{1}{2}(p+1))\varGamma(2-\tfrac{1}{2}p)}\int\limits_0^\infty\frac{s^{1-\frac{1}{2}p}}{\sqrt{\left(1+\frac{s}{\alpha^2}\right)^3\left(1+\frac{s}{\beta^2}\right)\left(1+\frac{s}{\gamma^2}\right)}}(1-S)^{1-\frac{1}{2}p}ds.\]

II. If the point is an exterior point, we have
\[\frac{a^2}{\alpha^2}+\frac{b^2}{\beta^2}+\frac{c^2}{\gamma^2}>1.\]
The expression $S$ is therefore $>1$ for $s=0$. Since it evidently decreases as $s$ increases and vanishes for $s=\infty$, there is one and only one positive value $\sigma$ of $s$ for which $S=1$. As long as $s<\sigma$, we clearly have $S>1$, whereas if $s>\sigma$ we have $S<1$. Consequently the integral with respect to $s$ must be taken only from
\[s=\sigma\quad\text{to}\quad s=\infty\]
and we obtain
\[A=\frac{a}{\alpha^2}\,\frac{\pi^{\frac{3}{2}}}{\varGamma(\tfrac{1}{2}(p+1))\varGamma(2-\tfrac{1}{2}p)}\int\limits_\sigma^\infty\frac{s^{1-\frac{1}{2}p}}{\sqrt{\left(1+\frac{s}{\alpha^2}\right)^3\left(1+\frac{s}{\beta^2}\right)\left(1+\frac{s}{\gamma^2}\right)}}(1-S)^{1-\frac{1}{2}p}ds.\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{409}{XXVI}{389}\DHead{389}{\footnotesize ON A NEW METHOD FOR EVALUATING MULTIPLE INTEGRALS.}}%
\Folio{L0409}{Volume I\enspace / \enspace XXVI}{contents-b}{\PrintNumber{L0409}{389}}%
\noindent For $p=2$ these results coincide with the known results for \textsc{Newton}’s law.

Another example of the application of our method is the integral
\[\int x^{a-1}y^{b-1}z^{c-1}\Ddots{3}dx\,dy\,dz\Ddots{3},\]
which is to be extended over all elements satisfying the conditions
\[x>0,\quad y>0,\quad z>0,\quad\Ddots{3},\quad\left(\frac{x}{\alpha}\right)^p+\left(\frac{y}{\beta}\right)^q+\left(\frac{z}{\gamma}\right)^r+\Dcdots{3}<1,\]
and in which $a$, $b$, $c$, \Ddots{3}, $\alpha$, $\beta$, $\gamma$, \Ddots{3}, $p$, $q$, $r$, \Ddots{3} denote positive constants. By a similar but much simpler calculation, we find for this integral the expression
\[\frac{\alpha^a\beta^b\gamma^c\Ddots{3}}{pqr\Ddots{3}}\,\frac{\varGamma\left(\frac{a}{p}\right)\varGamma\left(\frac{b}{q}\right)\varGamma\left(\frac{c}{r}\right)\Ddots{3}}{\varGamma\left(1+\frac{a}{p}+\frac{b}{q}+\frac{c}{r}+\Dcdots{3}\right)}.\]
It is clear that this result reduces the determination of the volume, centre of gravity and moment of inertia of a large number of bodies to simple quadratures.

Finally, it should be observed that certain modifications can extend the scope of the procedure described above or make it easier to apply. One of these modifications, which suggests itself readily and concerns the case in which the expression to be integrated splits into factors, consists in including one of them in the discontinuous factor.

If, for instance, we wish to determine the value of the integral
\[\int\frac{dx\,dy\,dz\Ddots{3}}{S^pT^q}\]
in which
\[S=1+\left(\frac{x}{a}\right)^2+\left(\frac{y}{b}\right)^2+\Dcdots{3},\quad T=1-\left(\frac{x}{\alpha}\right)^2-\left(\frac{y}{\beta}\right)^2-\Dcdots{3}\]
and the integration is to be extended over all elements for which $T$ is%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{410}{XXVI}{390}\DHead{390}{\footnotesize ON A NEW METHOD FOR EVALUATING MULTIPLE INTEGRALS.}}%
\Folio{L0410}{Volume I\enspace / \enspace XXVI}{contents-b}{\PrintNumber{L0410}{390}}%
positive, we can easily use equation (1) to express the factor
\[\frac{1}{T^q}\]
by a definite integral that vanishes for negative $T$, thus already meeting the condition on the domain of integration. We find in this way that the integral (which for the special case of two variables $x$ and $y$ and the values
\[p=-\tfrac{1}{2},\quad q=\tfrac{1}{2}\]
determines the surface area of the ellipsoid) can \textls{always} be reduced to quadratures.

\DRule%
\par\endgroup%
\Needspace{.49\textheight}\bigskip%
\DMarkPage{L0411}{XXVII. Multiple integrals, Academy memoir}%
\begingroup%
\PrintInfo{\DPage{411}{XXVII}{391}\DHead{}{}}%
\PrintInfo{\DPage{412}{XXVII}{392}\DHead{}{}}%
\Folio{L0411}{Volume I\enspace / \enspace XXVII}{contents-b}{\PrintNumber{L0411}{391}--\PrintNumber{L0412}{392}}%
\begin{center}
{\Large ON A NEW METHOD\\
FOR EVALUATING MULTIPLE INTEGRALS.\par}

\smallskip
{\footnotesize BY\par}

\smallskip
{\large G. LEJEUNE DIRICHLET.\par}
\end{center}

\smallskip
\DBand{Abhandlungen der Königlich Preussischen Akademie der Wissenschaften for 1839, pp. 61---79.}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{413}{XXVII}{393}\DHead{}{}\DSig{G. Lejeune Dirichlet’s Works.}{50}}%
\Folio{L0413}{Volume I\enspace / \enspace XXVII}{contents-b}{\PrintNumber{L0413}{393}}%
\begin{center}
{\Large ON A NEW METHOD\\
FOR EVALUATING MULTIPLE INTEGRALS.\par}
\smallskip
{\small [Read at the Academy of Sciences on 14 February 1839.]\par}
\end{center}
\DRule

As is well known, evaluating a multiple integral, or even reducing it to another of lower order, is generally among the more difficult problems, especially when the limits of integration for the individual variables depend on one another instead of being constant, so that the domain of integration is expressed by one or more inequalities involving several variables at once. In treating certain problems that ultimately come down to evaluating a class of multiple integrals of unspecified order, I was led to the method that is the subject of this memoir. It gives the values of the integrals needed in that investigation and proves applicable to many other integrals of the most varied forms. The method is at once so fruitful and so simple that one can indeed wonder why it was never applied earlier to similar investigations. The principle of this method for treating multiple integrals whose individual integrations are not to be carried out between constant limits rests on the possibility of expressing discontinuous functions by definite integrals. It is known, for example, that the expression
\[
\frac{2}{\pi}\int_0^{\infty}\frac{\sin\varphi}{\varphi}\cos g\varphi\,d\varphi
\]
equals unity as long as the absolute value of the constant $g$ is less than unity, but vanishes when that absolute value exceeds unity. Now suppose that we have a triple integral --- our reason for choosing%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{414}{XXVII}{394}\DHead{394}{\footnotesize ON A NEW METHOD FOR EVALUATING MULTIPLE INTEGRALS.}}%
\Folio{L0414}{Volume I\enspace / \enspace XXVII}{contents-b}{\PrintNumber{L0414}{394}}%
it instead of one of arbitrary order is that with three variables the procedure still admits a geometrical interpretation that makes its nature easy to explain --- and that this integral is to be extended over a given region, for instance the region bounded by an ellipsoid. We need then only observe that when $\alpha$, $\beta$, $\gamma$ denote the principal semiaxes of the bounding surface and coincide in direction with the coordinate axes, the expression
\[
\left(\frac{x}{\alpha}\right)^2+\left(\frac{y}{\beta}\right)^2+\left(\frac{z}{\gamma}\right)^2
\]
is less than or greater than unity according as the point $(x, y, z)$ is in the interior or exterior region. We then see at once that the integral
\[
\frac{2}{\pi}\int_0^{\infty}\frac{\sin\varphi}{\varphi}\cos\left[\left(\frac{x}{\alpha}\right)^2+\left(\frac{y}{\beta}\right)^2+\left(\frac{z}{\gamma}\right)^2\right]\varphi\,d\varphi
\]
has the value unity inside and vanishes outside. Thus if we multiply the given differential expression
\[
P\,dx\,dy\,dz,
\]
where $P$ denotes any function of $x$, $y$, $z$, by the preceding integral, we no longer have to take account of the original limits when integrating. That is, we can carry out the integrations with respect to $x$, $y$, $z$ between the limits $-\infty$ and $\infty$, since the discontinuous factor that has been introduced plainly causes the elements over which the integration is not to extend to drop out of their own accord. The procedure just described can be summed up briefly as follows. Every integral to be extended over a given part of infinite space, or, if one wishes, over a mass bounded on all sides, can at once be transformed into another that extends over the whole of infinite space and will therefore in most cases be easier to treat. To do so, we let the density vanish in the exterior region, a condition that can always be met easily by means of a discontinuous factor. It is surprising how greatly this transformation, from which at first sight one is inclined to expect little, simplifies the most difficult integrations, and how problems that otherwise require subtle devices or extensive calculations can be solved without difficulty%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{415}{XXVII}{395}\DHead{395}{\footnotesize ON A NEW METHOD FOR EVALUATING MULTIPLE INTEGRALS.}\DSig{}{50\textsuperscript{*}}}%
\Folio{L0415}{Volume I\enspace / \enspace XXVII}{contents-b}{\PrintNumber{L0415}{395}}%
and with the help of only a few definite integrals that have long since entered the elementary treatises on account of their importance and frequent occurrence.

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 1.
\end{center}

Before we proceed to apply the method described in the introduction for evaluating or reducing multiple integrals to examples, it will be useful to make a few general remarks about certain difficulties that can sometimes arise in applying it. If
\[
\int P\,dx\,dy\Ddots{3}
\]
is a multiple integral in which $P$ represents any function of the variables $x$, $y$, \Ddots{3} and whose domain we suppose to be determined by inequalities between them or in some other way, two essentially different cases can arise, much like those that occur with infinite series. If we replace the function by its numerical or absolute value, the integral so modified, taken over the same domain, will either have a finite value or become infinite. In the first case the original integral has a completely determinate finite value, which is independent of the order in which the integrations are carried out and remains the same if we introduce any new variables in place of $x$, $y$, \Ddots{3}\DMark{*)}\PrintNote{L0415-1}{395}{\DMark{*)}\, Here we speak only of introducing new variables in the usual sense of the term. In that operation the original variables $x$, $y$, \Ddots{3} are replaced by an equal number of others $p$, $q$, \Ddots{3}, which are determinate functions of the former. If instead, by introducing new integrals, we split each element of the given integral into infinitely many new elements, the resulting integral of higher order may of course become indeterminate even though the original integral had a completely determinate finite value. It depends only on whether the new integrals introduced into the given integral are themselves completely determinate.}. The second case is quite different: the integral is then essentially indeterminate or infinite. If it takes a determinate finite value for a certain order of the individual integrations, a value of this kind can cease to exist when the order is changed or new variables are introduced. Even if such a value still exists, it can differ from the value corresponding to the original order of%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{416}{XXVII}{396}\DHead{396}{\footnotesize ON A NEW METHOD FOR EVALUATING MULTIPLE INTEGRALS.}}%
\Folio{L0416}{Volume I\enspace / \enspace XXVII}{contents-b}{\PrintNumber{L0416}{396}}%
integration. It follows that if an integral of the second kind, with the integrations in a specified order, is the subject of investigation, we cannot make any of the changes mentioned above without first making sure that it has no effect on the result. We will usually achieve this by introducing in place of the function $P$ a more general one $P_\varepsilon$ that contains a new constant $\varepsilon$ and, for $\varepsilon=0$, reduces to $P$. If the integral $\int P_\varepsilon\,dx\,dy\Ddots{3}$, taken between the same limits, is then completely determinate as long as $\varepsilon$ is nonzero, and if it can also be shown that the difference between the integrals
\[
\int P\,dx\,dy\Ddots{3},\qquad\int P_\varepsilon\,dx\,dy\Ddots{3}
\]
before and after the intended change becomes infinitely small for an infinitely small $\varepsilon$, we can infer that the integral $\int P\,dx\,dy\Ddots{3}$ is likewise unaffected by this change. This procedure is quite analogous to the one already used by several mathematicians, particularly \textsc{Poisson} and \textsc{Cauchy}, to prevent similar indeterminacies. No general rules can be given for the choice of the function $P_\varepsilon$. In particular cases, however, substantial difficulties in this respect will arise only very rarely. With a little practice one will readily be able to tell, simply by looking at the given function $P$, whether the integral in question admits the intended transformation, without actually using the procedure outlined above.

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 2.
\end{center}

As a first example of the application of the method described above, we choose the integral
\begin{equation*}\tag*{(1)}
\int\!\int\Ddots{3}e^{-k(x+y+\Dcdots{3})}x^{a-1}dx\pdot y^{b-1}dy\Ddots{3},
\end{equation*}
in which $k$, $a$, $b$, \Ddots{3} denote positive constants, and which is to be extended over all positive values of the variables satisfying the condition
\begin{equation*}\tag*{(2)}
\sigma=x+y+\Dcdots{3}<1
\end{equation*}
As always in similar cases, it is assumed that the%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{417}{XXVII}{397}\DHead{397}{\footnotesize ON A NEW METHOD FOR EVALUATING MULTIPLE INTEGRALS.}}%
\Folio{L0417}{Volume I\enspace / \enspace XXVII}{contents-b}{\PrintNumber{L0417}{397}}%
increments $dx$, $dy$, \Ddots{3} are to be positive. If we multiply the element of this multiple integral by
\[\frac{2}{\pi}\int_0^\infty\frac{\sin\varphi}{\varphi}\cos\sigma\varphi\,d\varphi,\]
the property of this expression noted above allows us to carry out the integrations with respect to the individual variables $x$, $y$, \Ddots{3} between the limits 0 and $\infty$. We thus obtain
\begin{equation*}\tag*{(3)}
\frac{2}{\pi}\int\!\int\!\int\Ddots{3}e^{-k\sigma}x^{a-1}dx\pdot y^{b-1}dy\Ddots{3}\frac{\sin\varphi}{\varphi}\cos\sigma\varphi\,d\varphi.
\end{equation*}

This new integral is not completely determinate, and we must investigate whether its value is unaffected if, instead of integrating first with respect to $\varphi$ and then with respect to $x$, $y$, \Ddots{3}, as we properly should, but which would take us back to integral (1), we let the integrations with respect to $x$, $y$, \Ddots{3} precede that with respect to $\varphi$. To see that the changed order of operations has no effect on the result in this case, we need only multiply the integrand by $e^{-\varepsilon\varphi}$. As long as the positive constant $\varepsilon$ is nonzero, the integral so modified remains completely determinate, and we see at once that as $\varepsilon$ becomes infinitely small its value tends to integral (3), whether in that integral we start with the integration with respect to $\varphi$ or with those with respect to $x$, $y$, \Ddots{3}. We may therefore integrate first with respect to $x$, $y$, \Ddots{3} in integral (3). We thus see, if we also introduce in place of $\cos\sigma\varphi$ the imaginary exponential $e^{-\sigma\varphi i}$, where $i$ denotes $\sqrt{-1}$ as usual, that integral (3) coincides with the real part of the following:
\[\frac{2}{\pi}\int_0^\infty\frac{\sin\varphi}{\varphi}\,Q\,d\varphi,\]
where $Q$ denotes, for brevity, a product of simple integrals to be taken with respect to $x$, $y$, \Ddots{3}, of which the one with respect to $x$ has the form
\[\int_0^\infty e^{-(k+\varphi i)x}x^{a-1}dx,\]
and by a well-known formula first found by \textsc{Euler} by induction, the expression
\[\frac{\varGamma(a)}{(k+\varphi i)^a}\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{418}{XXVII}{398}\DHead{398}{\footnotesize ON A NEW METHOD FOR EVALUATING MULTIPLE INTEGRALS.}}%
\Folio{L0418}{Volume I\enspace / \enspace XXVII}{contents-b}{\PrintNumber{L0418}{398}}%
\noindent gives its value. As is also well known, the power in this expression is in general multivalued and is to be determined by the equation
\[(k+\varphi i)^a=(k^2+\varphi^2)^{\frac{1}{2}a}e^{ia\,\mathrm{arc\,tg}\frac{\varphi}{k}}\]
in which $\mathrm{arctg}$ is to be taken in the interval between $-\frac{1}{2}\pi$ and $\frac{1}{2}\pi$.

Substituting this value and the values of like form for the other integrals, we obtain
\[\frac{2}{\pi}\varGamma(a)\varGamma(b)\Ddots{3}\int_0^\infty\frac{\sin\varphi}{\varphi}\,\frac{1}{(k+\varphi i)^{a+b+\Dcdots{3}}}\,d\varphi,\]
so that the given multiple integral (1) is reduced to the real part of this simple integral. The latter can be given another form. Indeed, the result just obtained holds for arbitrarily many variables $x$, $y$, \Ddots{3}. If we assume that there is only \textls{one} variable $x$ and at the same time change the constant $a$ to $a+b+\Dcdots{3}$, the integral
\[\int_0^1 e^{-kx}x^{a+b+\Dcdots{3}-1}dx\]
is seen to be equal to the real part of the expression
\[\frac{2}{\pi}\varGamma(a+b+\Dcdots{3})\int_0^\infty\frac{\sin\varphi}{\varphi}\,\frac{1}{(k+\varphi i)^{a+b+\Dcdots{3}}}\,d\varphi\]
Thus, if we introduce the integral $\int_0^1 e^{-kx}x^{a+b+\Dcdots{3}-1}dx$ in the general result in place of this real part, we obtain
\[\int\!\int\Ddots{3}e^{-k(x+y+\Dcdots{3})}x^{a-1}dx\pdot y^{b-1}dy\Dcdots{3}=\frac{\varGamma(a)\varGamma(b)\Ddots{3}}{\varGamma(a+b+\Dcdots{3})}\int_0^1 e^{-kx}x^{a+b+\Dcdots{3}-1}dx,\]
where the multiple integral extends over all positive values satisfying condition (2). We see at once that this equation remains valid when we let the constant $k$, which has so far been assumed positive, tend to zero. We thus obtain
\[\int\!\int\Ddots{3}x^{a-1}dx\pdot y^{b-1}dy\Dcdots{3}=\frac{\varGamma(a)\varGamma(b)\Ddots{3}}{(a+b+\Dcdots{3})\varGamma(a+b+\Dcdots{3})}=\frac{\varGamma(a)\varGamma(b)\Ddots{3}}{\varGamma(1+a+b+\Dcdots{3})}.\]

When there are only two variables, the equation just obtained becomes the one that reduces the \textsc{Euler} integrals of the first kind to those of the second.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{419}{XXVII}{399}\DHead{399}{\footnotesize ON A NEW METHOD FOR EVALUATING MULTIPLE INTEGRALS.}}%
\Folio{L0419}{Volume I\enspace / \enspace XXVII}{contents-b}{\PrintNumber{L0419}{399}}%
We can introduce a larger number of constants into the general equation by putting in place of $x$, $y$, \Ddots{3}, respectively,
\[\left(\frac{x}{\alpha}\right)^p,\ \left(\frac{y}{\beta}\right)^q,\ \Ddots{3}\]
where $\alpha$, $\beta$, \Ddots{3}, $p$, $q$, \Ddots{3} denote new positive constants. The multiple integral thus becomes
\[\frac{p}{\alpha}\,\frac{q}{\beta}\Dcdots{3}\int\!\int\Dcdots{3}\left(\frac{x}{\alpha}\right)^{ap-1}dx\cdot\left(\frac{y}{\beta}\right)^{bq-1}dy\Ddots{3}\]
with the limiting condition
\[\left(\frac{x}{\alpha}\right)^p+\left(\frac{y}{\beta}\right)^q+\Dcdots{3}<1.\]
If we also write $\frac{a}{p}$, $\frac{b}{q}$, \Ddots{3} in place of $a$, $b$, \Ddots{3}, the equation becomes
\[\int\!\int\Ddots{3}x^{a-1}dx\pdot y^{b-1}dy\Dcdots{3}=\frac{\alpha^a\beta^b\Ddots{3}}{pq\Ddots{3}}\,\frac{\varGamma\left(\frac{a}{p}\right)\varGamma\left(\frac{b}{q}\right)\Ddots{3}}{\varGamma\left(1+\frac{a}{p}+\frac{b}{q}+\Dcdots{3}\right)};\]
where the domain of integration is determined by the inequality given above.

It is clear that this result, when restricted to three variables, reduces the determination of the volume, centre of gravity and moment of inertia of a large number of bodies to the \textsc{Euler} integrals. For example, on putting $a=b=c=1$, we see that
\[\frac{\alpha\beta\gamma}{pqr}\,\frac{\varGamma\left(\frac{1}{p}\right)\varGamma\left(\frac{1}{q}\right)\varGamma\left(\frac{1}{r}\right)}{\varGamma\left(1+\frac{1}{p}+\frac{1}{q}+\frac{1}{r}\right)}\]
expresses the volume bounded by the parts of the coordinate planes lying between the positive coordinate axes and by the surface
\[\left(\frac{x}{\alpha}\right)^p+\left(\frac{y}{\beta}\right)^q+\left(\frac{z}{\gamma}\right)^r=1,\]
If $p$, $q$, $r$ are even numbers or fractions that%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{420}{XXVII}{400}\DHead{400}{\footnotesize ON A NEW METHOD FOR EVALUATING MULTIPLE INTEGRALS.}}%
\Folio{L0420}{Volume I\enspace / \enspace XXVII}{contents-b}{\PrintNumber{L0420}{400}}%
in lowest terms have even numerators, the volume enclosed by the surface alone is eight times the expression just found.

In particular, the volume enclosed by the surface
\[\left(\frac{x}{\alpha}\right)^4+\left(\frac{y}{\beta}\right)^4+\left(\frac{z}{\gamma}\right)^4=1\]
is therefore
\[\tfrac{1}{6}\alpha\beta\gamma\,\frac{\varGamma(\frac{1}{4})^3}{\varGamma(\frac{3}{4})},\]
and, by the known properties of the function $\varGamma$, depends only on the integral $\int_0^1\frac{dx}{\sqrt{1-x^4}}$, which expresses the length of the lemniscate.

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 3.
\end{center}

In the case just treated, after introducing the discontinuous factor, the integrations with respect to the original variables could be performed without difficulty simply by reversing the order of integration. For other forms of the given integral, it can be necessary to transform it further to reduce it to the lowest order possible. In addition to introducing new variables, one of the most effective transformations of this kind consists in splitting the element to be integrated into infinitely many new elements of higher order or, equivalently, introducing new integral signs under those already present. If we resort to this transformation, it will almost always be advantageous to combine it with the introduction of the discontinuous factor in a single operation. We choose the integrals to be introduced so that they satisfy the limiting conditions of their own accord and thus make the discontinuous factor altogether unnecessary. Suppose, for example, that the element of the original integral contains the factor $\frac{1}{\sigma^q}$, where $q$ denotes a positive constant not exceeding unity and $\sigma$ denotes any function of the variables, and that the integrations with respect to these variables are to extend only over values corresponding to a positive $\sigma$. We can then easily represent the factor $\frac{1}{\sigma^q}$ by a definite integral that gives its value only for a positive $\sigma$ and vanishes for a negative $\sigma$.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{421}{XXVII}{401}\DHead{401}{\footnotesize ON A NEW METHOD FOR EVALUATING MULTIPLE INTEGRALS.}\DSig{G. Lejeune Dirichlet’s Works.}{51}}%
\Folio{L0421}{Volume I\enspace / \enspace XXVII}{contents-b}{\PrintNumber{L0421}{401}}%
For this purpose we can use the equation
\[\int_0^\infty e^{\sigma\psi i}\psi^{q-1}d\psi=\frac{\varGamma(q)}{(\pm\sigma)^q}e^{\pm\frac{1}{2}q\pi i}\]
which is a special case of the one already used in the preceding section, and in which the upper or lower signs apply according as $\sigma$ is positive or negative. It resolves into the following two equations:
\[\int_0^\infty\cos\sigma\psi\,\psi^{q-1}d\psi=\frac{\varGamma(q)\cos\frac{1}{2}q\pi}{(\pm\sigma)^q},\quad\int_0^\infty\sin\sigma\psi\,\psi^{q-1}d\psi=\pm\frac{\varGamma(q)\sin\frac{1}{2}q\pi}{(\pm\sigma)^q}.\]
Multiplying these respectively by $\sin\frac{1}{2}q\pi$ and $\cos\frac{1}{2}q\pi$ and adding, we obtain
\[\int_0^\infty\sin(\tfrac{1}{2}q\pi+\sigma\psi)\psi^{q-1}d\psi=\frac{\varGamma(q)\sin\frac{1}{2}(q\pi\pm q\pi)}{(\pm\sigma)^q},\]
and therefore
\[\frac{1}{\varGamma(q)\sin q\pi}\int_0^\infty\sin(\tfrac{1}{2}q\pi+\sigma\psi)\psi^{q-1}d\psi=\frac{1}{\sigma^q}\quad\text{or}\quad=0\]
according as $\sigma$ is positive or negative.

With the aid of this formula, for example, the integral
\[U=\int\!\int\Dcdots{3}\frac{1}{(\lambda+\alpha x+\beta y+\Dcdots{3})^p}\,\frac{1}{(1-x-y-\Dcdots{3})^q}x^{a-1}dx\pdot y^{b-1}dy\Ddots{3}\qquad{\scriptstyle(x+y+\Dcdots{3}<1)}\]
as well as the integral
\[V=\int\!\int\Dcdots{3}\frac{1}{(\lambda+\alpha x+\beta y+\Dcdots{3})^p}\,\frac{1}{(-1+x+y+\Dcdots{3})^q}x^{a-1}dx\pdot y^{b-1}dy\Ddots{3}\qquad{\scriptstyle(x+y+\Dcdots{3}>1}\]
can be reduced to simple quadratures.

To do so as briefly as possible, we will consider a somewhat more general integral that includes both.

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 4.
\end{center}

If for brevity we put
\[\lambda+\alpha x+\beta y+\Dcdots{3}=\varrho,\quad1-x-y-\Dcdots{3}=\sigma,\]
where $\lambda$, $\alpha$, $\beta$, \Ddots{3} denote positive constants, and if $\varepsilon$, $p$, $q$, $a$, $b$, \Ddots{3} are also positive constants satisfying the condition
\[p+q>a+b+\Dcdots{3}\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{422}{XXVII}{402}\DHead{402}{\footnotesize ON A NEW METHOD FOR EVALUATING MULTIPLE INTEGRALS.}}%
\Folio{L0422}{Volume I\enspace / \enspace XXVII}{contents-b}{\PrintNumber{L0422}{402}}%
\noindent just stated, then, as is easy to see, the multiple integral
\[W=\int\!\int\Dcdots{3}\frac{1}{\varrho^p}\,\frac{1}{(\varepsilon+\sigma i)^q}\,x^{a-1}dx\pdot y^{b-1}dy\Ddots{3},\]
is completely determinate. It is to be extended over all positive values of the variables, and the power with an imaginary base is understood in the same sense as in \S. 2.

Since $\varrho$ and $\varepsilon$ are positive, we have
\[\int_0^\infty e^{-\varrho\varphi}\varphi^{p-1}d\varphi=\frac{\varGamma(p)}{\varrho^p},\quad\int_0^\infty e^{-(\varepsilon+\sigma i)\psi}\psi^{q-1}d\psi=\frac{\varGamma(q)}{(\varepsilon+\sigma i)^q}.\]
By the remark above, the integral will remain completely determinate after substituting these values. We may therefore take the integrations with respect to $x$, $y$, \Ddots{3} to be performed first, and then we have
\[W=\frac{1}{\varGamma(p)\varGamma(q)}\int_0^\infty\!\int_0^\infty e^{-\lambda\varphi-(\varepsilon+i)\psi}\varphi^{p-1}\psi^{q-1}Q\,d\varphi\,d\psi,\]
where $Q$ denotes a product of simple integrals. Of these, the one with respect to $x$
\[\int_0^\infty e^{-(\alpha\varphi-\psi i)x}x^{a-1}dx=\frac{\varGamma(a)}{(\alpha\varphi-\psi i)^a}\]
has the value displayed on the right.

Substituting this expression and the others of like form gives
\[W=\frac{\varGamma(a)\varGamma(b)\Ddots{3}}{\varGamma(p)\varGamma(q)}\int_0^\infty\!\int_0^\infty e^{-\lambda\varphi-(\varepsilon+i)\psi}\varphi^{p-1}\psi^{q-1}\,\frac{1}{(\alpha\varphi-\psi i)^a}\,\frac{1}{(\beta\varphi-\psi i)^b}\Dcdots{3}d\varphi\,d\psi.\]

On examining this double integral carefully, we see at once that one of the two integrations can be carried out if we replace one of the variables, say $\psi$, by its ratio to the other, taking that ratio as the new variable. Thus if we put $\psi=\varphi s$, $d\psi=\varphi\,ds$ and then integrate with respect to $\varphi$, we obtain
\[W=\frac{\varGamma(m)\varGamma(a)\varGamma(b)\Ddots{3}}{\varGamma(p)\varGamma(q)}\int_0^\infty\frac{s^{q-1}}{(\lambda+(\varepsilon+i)s)^m}\,\frac{1}{(\alpha-si)^a}\,\frac{1}{(\beta-si)^b}\Dcdots{3}ds,\]
where $m$ has been put for $p+q-a-b-\Dcdots{3}$ for brevity.

The multiple integral $W$ is thus reduced by this equation to a simple integral. Since the result holds for every positive value of $\varepsilon$,%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{423}{XXVII}{403}\DHead{403}{\footnotesize ON A NEW METHOD FOR EVALUATING MULTIPLE INTEGRALS.}\DSig{}{51\textsuperscript{*}}}%
\Folio{L0423}{Volume I\enspace / \enspace XXVII}{contents-b}{\PrintNumber{L0423}{403}}%
we may regard $\varepsilon$ as infinitely small. If, however, we add to the existing assumptions about the constants the assumption that the value of $q$ is a proper fraction, both sides of the equation, as $\varepsilon$ becomes infinitely small, differ only by an infinitely small amount from the value corresponding to $\varepsilon=0$. The equation therefore still holds for $\varepsilon=0$. This is clear for the integral on the right, and for the multiple integral it is also easy to see that the assertion is correct by breaking it up into three others, $W_1$, $W_2$, $W_3$, extending respectively over the values of the variables satisfying the conditions
\[\sigma>k,\quad -k<\sigma<k,\quad \sigma<-k\]
in which $k$ denotes a constant positive fraction. Clearly, the integrals $W_1$ and $W_3$, as $\varepsilon$ decreases indefinitely, have as their limits the integrals of like form in which we simply put $\varepsilon=0$. As for the second integral $W_2$, it is just as easy to see that each of the real and imaginary parts of this integral lies below a certain bound both for $\varepsilon=0$ and for an infinitely small $\varepsilon$. That bound can be made arbitrarily small by choosing the constant $k$ sufficiently small. The assertion then follows at once.

If we now take account of the fact that the expression
\[\frac{1}{(\varepsilon+\sigma i)^q}\]
in the sense in which it is to be taken here, for $\varepsilon=0$ becomes
\[\frac{1}{\sigma^q}\,e^{-\frac{1}{2}q\pi i}\quad\text{or}\quad\frac{1}{(-\sigma)^q}\,e^{\frac{1}{2}q\pi i}\]
according as $\sigma$ is positive or negative, we see that the element of the multiple integral takes a different form in the two cases, and that the integral $W$ therefore splits of its own accord into two others. We thus obtain the equation
\[e^{-\frac{1}{2}q\pi i}\,U+e^{\frac{1}{2}q\pi i}\,V=\frac{\varGamma(m)\varGamma(a)\varGamma(b)\Ddots{3}}{\varGamma(p)\varGamma(q)}\int_0^\infty\frac{s^{q-1}ds}{(\lambda+si)^m}\,\frac{1}{(\alpha-si)^a}\,\frac{1}{(\beta-si)^b}\Dcdots{3},\]
in which $U$ and $V$ denote the same integrals, between the same limits, as in the previous section. Since this equation contains the imaginary%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{424}{XXVII}{404}\DHead{404}{\footnotesize ON A NEW METHOD FOR EVALUATING MULTIPLE INTEGRALS.}}%
\Folio{L0424}{Volume I\enspace / \enspace XXVII}{contents-b}{\PrintNumber{L0424}{404}}%
quantity $i$, it immediately gives two others that serve to determine the two integrals $U$ and $V$. By differentiating or integrating with respect to the constants in these equations, we can derive the values of other multiple integrals. These integrals, some differing in form from $U$ and $V$ and others agreeing in form with them, are free of some of the restrictions to which the constants in $U$ and $V$ were subject. We pass over these consequences, however, since our only purpose is to show by a few examples how the method described above can be applied.

\par\Needspace{6\baselineskip}%
\begin{center}\S. 5.\end{center}

To conclude, we will determine the attraction of a homogeneous ellipsoid, a problem that, as is well known, has occupied mathematicians more than any other in the integral calculus.

Let $\alpha$, $\beta$, $\gamma$ be the semiaxes of the ellipsoid, $a$, $b$, $c$ the coordinates of the point attracted, and $x$, $y$, $z$ those of any point of the attracting mass. Let
\[\varrho^2=(x-a)^2+(y-b)^2+(z-c)^2,\]
and let $\frac{1}{\varrho^p}$ be the law of attraction. Here $p$ is assumed to lie between 2 and 3, since outside these limits the procedure requires a few minor modifications. Then, as is well known, the component of the attraction parallel to the axis of $x$ and counted as positive in the direction in which $x$ decreases, namely $A$, is equal to the partial derivative with respect to $a$ of the triple integral to be extended over the whole ellipsoidal body:
\begin{equation*}\tag*{(1)}
-\frac{1}{p-1}\int\frac{dx\,dy\,dz}{\varrho^{p-1}}.
\end{equation*}

By the preceding remarks, this integral becomes
\[-\frac{2}{\pi(p-1)}\int_0^\infty\frac{\sin\varphi}{\varphi}\,d\varphi\int\cos\left(\frac{x^2}{\alpha^2}+\frac{y^2}{\beta^2}+\frac{z^2}{\gamma^2}\right)\varphi\,\frac{dx\,dy\,dz}{\varrho^{p-1}},\]
where the integrations with respect to $x$, $y$, $z$ may now extend from $-\infty$ to $\infty$. The calculation is greatly simplified by considering the following integral, whose real part coincides with the preceding one:
\[-\frac{2}{\pi(p-1)}\int_0^\infty\frac{\sin\varphi}{\varphi}\,d\varphi\int e^{\left(\frac{x^2}{\alpha^2}+\frac{y^2}{\beta^2}+\frac{z^2}{\gamma^2}\right)\varphi i}\,\frac{dx\,dy\,dz}{\varrho^{p-1}}.\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{425}{XXVII}{405}\DHead{405}{\footnotesize ON A NEW METHOD FOR EVALUATING MULTIPLE INTEGRALS.}}%
\Folio{L0425}{Volume I\enspace / \enspace XXVII}{contents-b}{\PrintNumber{L0425}{405}}%
\noindent The integrations with respect to $x$, $y$, $z$ cannot be performed in this form, but they become easy to carry out if we express the factor $\frac{1}{\varrho^{p-1}}$ by a definite integral using the equation already cited in \S. 3. Since $\varrho^2$ is positive, we have
\[\int_0^\infty e^{\varrho^2\psi i}\psi^{\frac{1}{2}(p-3)}d\psi=\frac{\varGamma(\tfrac{1}{2}(p-1))}{\varrho^{p-1}}\,e^{\frac{1}{4}(p-1)\pi i}.\]

Substituting this value and taking account of the fact that
\[\tfrac{1}{2}(p-1)\varGamma(\tfrac{1}{2}(p-1))=\varGamma(\tfrac{1}{2}(p+1))\]
we obtain
\begin{equation*}\tag*{(2)}
-\frac{1}{\pi\varGamma(\tfrac{1}{2}(p+1))}\,e^{\frac{1}{4}(1-p)\pi i}\int_0^\infty\!\int_0^\infty\frac{\sin\varphi}{\varphi}\,\psi^{\frac{1}{2}(p-3)}\,e^{(a^2+b^2+c^2)\psi i}\,Q\,d\varphi\,d\psi,
\end{equation*}
where $Q$ denotes a product of three simple integrals taken with respect to $x$, $y$, $z$ respectively, of which the first,
\[\int_{-\infty}^\infty e^{\left(\psi+\frac{\varphi}{\alpha^2}\right)x^2i-2a\psi xi}dx,\]
has the expression
\[\frac{e^{\frac{1}{4}\pi i}\sqrt{\pi}}{\sqrt{\psi+\frac{\varphi}{\alpha^2}}}\,e^{\frac{-a^2\alpha^2\psi^2i}{\varphi+\alpha^2\psi}}\]
as its value, as follows from a well-known formula. Indeed, we have
\[\int_{-\infty}^\infty e^{(lx^2+2mx)i}\,dx=\sqrt{\frac{\pi}{l}}\,e^{\frac{\pi}{4}i}\,e^{-\frac{m^2}{l}i},\]
if $l$ is positive, as it is here. This equation follows very simply from the equation already cited in \S. 3 and from the fact that $\varGamma(\frac{1}{2})=\sqrt{\pi}$.

If we substitute this expression and the other two of exactly the same form, and at the same time put $ie^{\frac{1}{4}\pi i}$ in place of $e^{\frac{3}{4}\pi i}$, we obtain
\begin{equation*}\tag*{(3)}
-\frac{i\sqrt{\pi}}{\varGamma(\tfrac{1}{2}(p+1))}\,e^{(2-p)\frac{\pi}{4}i}\int_0^\infty\!\int_0^\infty\frac{\sin\varphi}{\varphi}\,\psi^{\frac{1}{2}(p-3)}\,\frac{e^{S\varphi i}}{\sqrt{\left(\psi+\frac{\varphi}{\alpha^2}\right)\left(\psi+\frac{\varphi}{\beta^2}\right)\left(\psi+\frac{\varphi}{\gamma^2}\right)}}\,d\varphi\,d\psi,
\end{equation*}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{426}{XXVII}{406}\DHead{406}{\footnotesize ON A NEW METHOD FOR EVALUATING MULTIPLE INTEGRALS.}}%
\Folio{L0426}{Volume I\enspace / \enspace XXVII}{contents-b}{\PrintNumber{L0426}{406}}%
\noindent where for brevity
\[S=\left(\frac{a^2}{\varphi+\alpha^2\psi}+\frac{b^2}{\varphi+\beta^2\psi}+\frac{c^2}{\varphi+\gamma^2\psi}\right)\psi\]
has been put.

Since the exponent $S\varphi$ and the expression under the radical are homogeneous functions of $\varphi$ and $\psi$, we see at once that the integral will be simplified if we replace one of the variables, say $\psi$, by the ratio between the two, taking that ratio as the new variable. Thus put
\[\psi=\frac{\varphi}{s},\]
where $s$ denotes the new variable. The limits for this variable then become $\infty$ and 0, and we can take 0 and $\infty$ instead if we reverse the sign of the integral. We thus obtain
\begin{equation*}\tag*{(4)}
-\frac{i\sqrt{\pi}}{\varGamma(\tfrac{1}{2}(p+1))}\,e^{\frac{1}{4}(2-p)\pi i}\int_0^\infty\!\int_0^\infty\frac{s^{1-\frac{1}{2}p}\,\varphi^{\frac{1}{2}p-3}\sin\varphi}{\sqrt{\left(1+\frac{s}{\alpha^2}\right)\left(1+\frac{s}{\beta^2}\right)\left(1+\frac{s}{\gamma^2}\right)}}\,e^{S\varphi i}\,d\varphi\,ds,
\end{equation*}
where $S$ now depends only on $s$ and has the form
\[S=\frac{a^2}{\alpha^2+s}+\frac{b^2}{\beta^2+s}+\frac{c^2}{\gamma^2+s}.\]

To avoid interrupting the calculation, we have so far omitted to show what permits us to reverse the order of operations in integral (2). In that integral, according to the considerations that led to it, the two independent integrations with respect to $\varphi$ and $\psi$ should precede those with respect to $x$, $y$, $z$. To verify that this change is permissible, we multiply the function under the five integral signs in integral (2) by
\[e^{-\varepsilon\varrho^2(\varphi+\psi)}\]
where $\varepsilon$ denotes a positive constant, which makes the integral completely determinate. First, it is clear that the integral so modified, in which the integrations with respect to $\varphi$ and $\psi$ can easily be performed, has integral (2), taken as it properly should be, as its limit for infinitely small values of $\varepsilon$. If instead we start in the modified integral with the integrations with respect to $x$, $y$, $z$, which are also%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{427}{XXVII}{407}\DHead{407}{\footnotesize ON A NEW METHOD FOR EVALUATING MULTIPLE INTEGRALS.}}%
\Folio{L0427}{Volume I\enspace / \enspace XXVII}{contents-b}{\PrintNumber{L0427}{407}}%
easy to carry out, we see without difficulty that the resulting double integral has expression (3), which is free of any indeterminacy, as its limit. This proves what was required. The details of the calculation just indicated are too easy to require further explanation.

If we now differentiate integral (4) with respect to $a$, a constant that occurs only in $S$, and bring the factor $e^{\frac{1}{4}(2-p)\pi i}$ under the integral sign pertaining to the variable $s$, we obtain
\[
\frac{2a}{\alpha^2}\,\frac{\sqrt{\pi}}{\varGamma(\frac{1}{2}(p+1))}\int_0^\infty\frac{s^{1-\frac{1}{2}p}}{\sqrt{\left(1+\frac{s}{\alpha^2}\right)^3\left(1+\frac{s}{\beta^2}\right)\left(1+\frac{s}{\gamma^2}\right)}}\,R\,ds,
\]
where for brevity
\[
R=e^{\frac{1}{4}(2-p)\pi i}\int_0^\infty\sin\varphi\,e^{S\varphi i}\,\varphi^{\frac{1}{2}p-2}\,d\varphi
\]
has been put. Since the real part of this double integral represents the required component $A$, all that remains is to obtain the real part of $R$. The latter is found at once by expressing $\sin\varphi$ in terms of imaginary exponentials and then comparing the two integrals into which $R$ splits on this substitution with the equation of \S.~3 already often cited. The result is that the real part of $R$ is zero or
\[
\tfrac{1}{2}\varGamma(\tfrac{1}{2}p-1)\sin(\tfrac{1}{2}p-1)\pi\pdot(1-S)^{1-\frac{1}{2}p}=\frac{\pi}{2\varGamma(2-\frac{1}{2}p)}(1-S)^{1-\frac{1}{2}p}
\]
according as $S>1$ or $S<1$.

To obtain the result in its final form, we must distinguish whether the point attracted lies in the interior or exterior region.

I. For an interior point we have
\[
\frac{a^2}{\alpha^2}+\frac{b^2}{\beta^2}+\frac{c^2}{\gamma^2}<1,
\]
and hence also
\[
S=\frac{a^2}{\alpha^2+s}+\frac{b^2}{\beta^2+s}+\frac{c^2}{\gamma^2+s}<1,
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{428}{XXVII}{408}\DHead{408}{\footnotesize ON A NEW METHOD FOR EVALUATING MULTIPLE INTEGRALS.}}%
\Folio{L0428}{Volume I\enspace / \enspace XXVII}{contents-b}{\PrintNumber{L0428}{408}}%
\noindent since $s$ takes only positive values. We therefore have
\[
A=\frac{a}{\alpha^2}\,\frac{\pi^{\frac{3}{2}}}{\varGamma(\frac{1}{2}(p+1))\varGamma(2-\frac{1}{2}p)}\int_0^\infty\frac{s^{1-\frac{1}{2}p}}{\sqrt{\left(1+\frac{s}{\alpha^2}\right)^3\left(1+\frac{s}{\beta^2}\right)\left(1+\frac{s}{\gamma^2}\right)}}(1-S)^{1-\frac{1}{2}p}\,ds.
\]

II. If the point is an exterior point, we have
\[
\frac{a^2}{\alpha^2}+\frac{b^2}{\beta^2}+\frac{c^2}{\gamma^2}>1,
\]
that is, $S>1$ for $s=0$. Now $S$ clearly decreases as $s$ increases and vanishes for $s=\infty$, so there is one and only one positive value of $s$ for which $S=1$. If we call this value $s_1$, that is, the positive root of the equation
\[
\frac{a^2}{\alpha^2+s}+\frac{b^2}{\beta^2+s}+\frac{c^2}{\gamma^2+s}=1,
\]
then we have $S>1$ or $<1$, according as $s<s_1$ or $s>s_1$. The integral therefore extends only from $s=s_1$ to $s=\infty$, and we obtain
\[
A=\frac{a}{\alpha^2}\,\frac{\pi^{\frac{3}{2}}}{\varGamma(\frac{1}{2}(p+1))\varGamma(2-\frac{1}{2}p)}\int_{s_1}^\infty\frac{s^{1-\frac{1}{2}p}}{\sqrt{\left(1+\frac{s}{\alpha^2}\right)^3\left(1+\frac{s}{\beta^2}\right)\left(1+\frac{s}{\gamma^2}\right)}}(1-S)^{1-\frac{1}{2}p}\,ds.
\]

III. To make the calculation somewhat easier, we performed the differentiation on expression (4) before it had been reduced to a simple integral. If instead the differentiation had been performed only after the integration with respect to $\varphi$, the same results would have been obtained. This somewhat longer route has the advantage of giving the original integral (1) itself, though its derivatives alone are required to determine the components of attraction. Since the value of this integral may sometimes be needed, we add it here for completeness, as it emerges from the calculation indicated. We find
\[
\int\frac{dx\,dy\,dz}{\varrho^{p-1}}=\frac{\pi^{\frac{3}{2}}}{\varGamma(\frac{1}{2}(p-1))\varGamma(3-\frac{1}{2}p)}\int^\infty\frac{s^{1-\frac{1}{2}p}}{\sqrt{\left(1+\frac{s}{\alpha^2}\right)\left(1+\frac{s}{\beta^2}\right)\left(1+\frac{s}{\gamma^2}\right)}}(1-S)^{2-\frac{1}{2}p}\,ds,
\]
where the lower limit, which is not given, has the value zero or $s_1$ according as the point attracted is an interior or an exterior point.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{429}{XXVII}{409}\DHead{409}{\footnotesize ON A NEW METHOD FOR EVALUATING MULTIPLE INTEGRALS.}\DSig{G. Lejeune Dirichlet’s Works.}{52}}%
\Folio{L0429}{Volume I\enspace / \enspace XXVII}{contents-b}{\PrintNumber{L0429}{409}}%
{\centering \S.~6.\DMark{*)}\PrintNote{L0429-1}{409}{\DMark{*)}\, This last section did not appear in the original memoir and was added only while it was being printed.}\par}

Among the problems not treated above to which the same method applies, those arising in the theory of attraction when both mutually acting masses are considered extended deserve special mention. Let $dv$ and $dv'$ be any two volume elements of the two masses, which are assumed to be homogeneous. If $\varrho$ denotes the distance between these elements and $f(\varrho)$ a function determined by the law of attraction, then, as is well known, complete knowledge of the action of the masses on one another depends on the sixfold integral
\[
\int f(\varrho)\,dv\,dv',
\]
which is to be extended over both masses. The six quantities needed to determine that action are readily expressed by the derivatives with respect to the six constants contained in the limits of the integral, which concern the relative positions of the two masses. The sixfold integral can in general be reduced to a fourfold integral\DMark{**)}\PrintNote{L0429-2}{409}{\DMark{**)}\, Principia generalia theoriae figurae fluidorum in statu aequilibrii, by C. F. \textsc{Gauss}, art.~6 et seq.} extending over the surfaces of the two bodies, provided that certain simple integrals depending on the function $f(\varrho)$ are assumed known. A further reduction of the fourfold integral will only be possible for bodies of a particular shape and for a particular law of the action between elements. But even in such special cases the known integration methods will be very difficult to apply, unless the cases belong to the simplest ones, as for instance when one of the masses is assumed to be spherical. One case for which the ordinary means seem to promise little success is that of two ellipsoids in quite arbitrary positions, whose elements attract one another according to the law assumed in the previous section. If, however, we apply our method to this problem, we readily find that the sixfold integral can be reduced to a double integral. It is capable of widely different forms, depending partly on the auxiliary integrals introduced into the original expression and partly%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{430}{XXVII}{410}\DHead{410}{\footnotesize ON A NEW METHOD FOR EVALUATING MULTIPLE INTEGRALS.}}%
\Folio{L0430}{Volume I\enspace / \enspace XXVII}{contents-b}{\PrintNumber{L0430}{410}}%
also on the choice of coordinates in terms of which the elements $dv$ and $dv'$ are to be expressed. The simplest and most symmetrical form of the final result seems to follow from the choice of a suitable system of oblique coordinates. According to a well-known theorem due to \textsc{Monge} and first proved by \textsc{Chasles}\DMark{*)}\PrintNote{L0430-1}{410}{\DMark{*)}\, Correspondance sur l’École Polytechnique, vol. III, p. 328.}, two surfaces of the second degree with centres always have systems of conjugate diameters with common directions. If we take the axes parallel to these diameters and place the origin at the midpoint of the line joining the two centres, the equations of the ellipsoids are
\[
\left(\frac{x+a}{\alpha}\right)^2+\left(\frac{y+b}{\beta}\right)^2+\left(\frac{z+c}{\gamma}\right)^2=1,\quad\left(\frac{x'-a}{\alpha'}\right)^2+\left(\frac{y'-b}{\beta'}\right)^2+\left(\frac{z'-c}{\gamma'}\right)^2=1,
\]
and the calculation takes exactly symmetrical form for the two. Since the result corresponding to this choice of starting point seems to be of some interest by virtue of its form, we may perhaps develop the calculations leading to it in detail on another occasion.
\DRule%
\par\endgroup%
\Needspace{.49\textheight}\bigskip%
\DMarkPage{L0431}{XXVIII. Analysis applied to number theory}%
\begingroup%
\PrintInfo{\DPage{431}{XXVIII}{411}\DHead{}{}\DSig{}{52\textsuperscript{*}}}%
\PrintInfo{\DPage{432}{XXVIII}{412}\DHead{}{}}%
\Folio{L0431}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0431}{411}--\PrintNumber{L0432}{412}}%
\begin{center}
{\Large INVESTIGATIONS ON VARIOUS APPLICATIONS\\
OF INFINITESIMAL ANALYSIS\\
TO NUMBER THEORY.}

\smallskip{}
{\footnotesize BY}

\smallskip{}
MR. G. LEJEUNE DIRICHLET.
\end{center}

\smallskip{}

\DBand{\textls{Crelle}, Journal für die reine und angewandte Mathematik, vol.~19, pp.~324---369,\\
vol.~21, pp.~1---12 and pp.~134---155.}

\smallskip{}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{433}{XXVIII}{413}\DHead{}{}}%
\Folio{L0433}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0433}{413}}%
\begin{center}
{\large INVESTIGATIONS ON VARIOUS APPLICATIONS OF INFINITESIMAL\\
ANALYSIS TO NUMBER THEORY.}
\end{center}
\DRule

Two years ago\DMark{*)}\PrintNote{L0433-1}{413}{\DMark{*)}\, The memoir that I read on this question at the Academy of Berlin has just appeared in the Academy’s proceedings for 1837.\DMark{\textsuperscript{1})}}, in setting out to prove rigorously for the first time that every infinite arithmetic progression whose terms do not all have a common divisor contains infinitely many primes, I was led to consider a great many questions about numbers from an entirely new point of view. It connects them with the principles of infinitesimal analysis and with the remarkable properties of a class of infinite series and products closely analogous to the expressions that the illustrious \textsc{Euler} considered in the chapter of his Introduction à l’analyse de l’infini entitled “De seriebus ex evolutione factorum ortis.” In a note published in \textsc{Crelle}’s Journal\DMark{**)}\PrintNote{L0433-2}{413}{\DMark{**)}\, Vol. XVIII, p. 259.\DMark{\textsuperscript{2})}}\PrintNote{L0433-3}{413}{\DMark{\textsuperscript{1})}\, P. 313 of this edition of G. Lejeune Dirichlet’s Works.\quad\DMark{\textsuperscript{2})}\,P. 357 of this edition of G. Lejeune Dirichlet’s Works.\hfill K.}, I have already indicated several of the questions to which this kind of analysis can be applied. I now propose to set out my investigations on this subject with all the necessary details in a series of memoirs. The one I submit today to the judgment of mathematicians will be devoted especially to a question that has not yet been solved: to determine the number of distinct quadratic forms whose determinant $D$ is an arbitrary positive or negative integer, or, equivalently, the number of quadratic divisors belonging to the expression $x^2-Dy^2$. As the analysis leads us to the complete solution of this interesting question, it will also give us, as it were in passing, new and very simple proofs of several beautiful theorems due to Mr. \textsc{Gauss}, which that illustrious geometer%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{434}{XXVIII}{414}\DHead{414}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}}%
\Folio{L0434}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0434}{414}}%
had established only by means of very complicated considerations in the second part of the 5\textsuperscript{th} section of his Disquisitiones arithmeticae.

This section of Mr. \textsc{Gauss}’s work, which is devoted to the theory of quadratic forms, comprises two quite distinct parts. The first, ending at art.~223, can be regarded as an exposition of the elementary part of this theory. It contains all the results previously given by \textsc{Euler}, \textsc{Lagrange} and \textsc{Legendre}, supplemented and extended in many respects and derived, moreover, from new principles. The second part, which properly begins at art.~234 (arts.~223---233 contain definitions and lemmas that serve as an introduction to the second part), consists almost entirely of investigations of the author’s own. These investigations, remarkable both for the depth of the methods and for the number and variety of the results, are undoubtedly the most difficult part of the entire work to study. They are accordingly very little known to mathematicians, and it is to them in particular that we should refer what \textsc{Legendre} says in the preface to the second edition of his Théorie des Nombres, where, after indicating which of Mr. \textsc{Gauss}’s discoveries he had incorporated into his work, he adds:

\begin{quote}
\hspace*{2em}“One would have wished to enrich this Essay with more of the excellent material of which Mr. \textsc{Gauss}’s work consists. But the methods of this author are so peculiar to him that one could not have drawn on his other discoveries without taking very long detours and submitting to the mere role of translator.”
\end{quote}

I therefore venture to hope that, in addition to the new results it makes known, my work will also contribute to the advancement of science by establishing on new foundations, and bringing within the reach of elementary methods, beautiful and important theories that until now have been accessible only to the few mathematicians capable of the concentration needed to follow the thread of ideas through a long series of very intricate calculations and arguments.

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 1.
\end{center}

Let the letters $k$ and $\varrho$ denote two positive quantities, the first constant and the second variable, and consider the sum of the infinite series
\begin{equation*}
\tag*{(1)}
\frac{1}{k^{1+\varrho}}+\frac{1}{(k+1)^{1+\varrho}}+\frac{1}{(k+2)^{1+\varrho}}+\Dcdots{4}
\end{equation*}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{435}{XXVIII}{415}\DHead{415}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}}%
\Folio{L0435}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0435}{415}}%
\noindent Since this sum grows beyond every finite bound as the variable $\varrho$ becomes infinitely small, let us see what is the simplest function of $\varrho$ that can serve as a measure of this increase, or, in other words, whose ratio to the preceding expression converges to unity as $\varrho$ converges to zero. To this end we will use the known formula
\[
\int_0^1 x^{k-1}\log^{\varrho}\left(\frac{1}{x}\right)dx=\frac{\varGamma(1+\varrho)}{k^{1+\varrho}}.
\]
\noindent Substituting $k$, $k+1$, $k+2$, \Ddots{3} successively in place of $k$ and adding all these equations, we find the series (1) expressed as follows:
\[
\frac{1}{\varGamma(1+\varrho)}\int_0^1\frac{x^{k-1}}{1-x}\log^{\varrho}\left(\frac{1}{x}\right)dx.
\]
\noindent If we add $\frac{1}{\varrho}$ to this expression and subtract the equal quantity
\[
\frac{\varGamma(\varrho)}{\varGamma(1+\varrho)}=\frac{1}{\varGamma(1+\varrho)}\int_0^1\log^{\varrho-1}\left(\frac{1}{x}\right)dx,
\]
\noindent it becomes
\[
\frac{1}{\varrho}+\frac{1}{\varGamma(1+\varrho)}\int_0^1\left[\frac{x^{k-1}}{1-x}-\frac{1}{\log\left(\frac{1}{x}\right)}\right]\log^{\varrho}\left(\frac{1}{x}\right)dx.
\]
\noindent Since the second term converges to the finite limit
\[
\int_0^1\left[\frac{x^{k-1}}{1-x}-\frac{1}{\log\left(\frac{1}{x}\right)}\right]dx,
\]
\noindent with $k$ being $>0$, we conclude that the ratio of the sum (1) to the fraction $\frac{1}{\varrho}$ tends to unity as the positive variable $\varrho$ becomes smaller than any given quantity.

By means of the preceding result we can easily prove the following theorem, of which we will make very frequent use in our investigations.

“Let
\begin{equation*}
\tag*{(2)}
l_1,\quad l_2,\quad l_3,\quad \Ddots{3},\quad l_n,\quad \Ddots{3}
\end{equation*}
\noindent be infinitely many positive nonzero constants, unequal or in part equal, and let $f(t)$ be a discontinuous function of the positive variable $t$ giving the number of terms in sequence (2) whose value does not exceed $t$. Then, if the function $f(t)$ can be put in%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{436}{XXVIII}{416}\DHead{416}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}}%
\Folio{L0436}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0436}{416}}%
the form
\begin{equation*}
\tag*{(3)}
f(t)=ct+t^{\gamma}\psi(t),
\end{equation*}
\noindent where $c$ and $\gamma$ denote positive constants of which the second is less than unity, and the absolute value of the new function $\psi(t)$ remains less, however large the variable $t$ may be, than the positive constant $C$, I say that the sum
\begin{equation*}
\tag*{(4)}
\varphi(\varrho)=\frac{1}{l_1^{1+\varrho}}+\frac{1}{l_2^{1+\varrho}}+\frac{1}{l_3^{1+\varrho}}+\Dcdots{3},
\end{equation*}
\noindent in which $\varrho$ denotes a positive variable, is such that for an infinitely small value of $\varrho$ we have
\begin{equation*}
\tag*{(5)}
\varphi(\varrho)=\frac{c}{\varrho},
\end{equation*}
\noindent that is, the ratio of the sum $\varphi(\varrho)$ to the fraction $\frac{c}{\varrho}$ converges to unity as $\varrho$ becomes smaller than any given quantity.”

The number of terms in sequence (2) not exceeding unity is finite (it is equal to $c+\psi(1)$), and since none of these terms has value zero, the nature of the proposition to be established makes it clear that we may omit the part of the expression $\varphi(\varrho)$ corresponding to these terms. Still denoting the remainder by $\varphi(\varrho)$, let us choose a constant $\delta$ greater than $\frac{1}{1-\gamma}$ and divide the sum $\varphi(\varrho)$ into infinitely many partial sums, including in the $m$\textsuperscript{th} of these partial sums all the terms that satisfy the twofold condition
\[
m^{\delta}<l_n\leqq(m+1)^{\delta},
\]
\noindent and hence the following:
\[
\frac{1}{m^{\delta(1+\varrho)}}>\frac{1}{l_n^{1+\varrho}}\geqq\frac{1}{(m+1)^{\delta(1+\varrho)}}.
\]
\noindent The number of these terms is evidently
\[
f((m+1)^{\delta})-f(m^{\delta}).
\]
\noindent Since the absolute value of $t^{\gamma}\psi(t)$, when we take $t=m^{\delta}$ and $t=(m+1)^{\delta}$ in turn, is less than $C(m+1)^{\gamma\delta}$, we have the two inequalities
\begin{align*}
f((m+1)^{\delta})-f(m^{\delta})&<c((m+1)^{\delta}-m^{\delta})+2C(m+1)^{\gamma\delta}\\
f((m+1)^{\delta})-f(m^{\delta})&>c((m+1)^{\delta}-m^{\delta})-2C(m+1)^{\gamma\delta}.
\end{align*}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{437}{XXVIII}{417}\DHead{417}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}\DSig{G. Lejeune Dirichlet’s Works.}{53}}%
\Folio{L0437}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0437}{417}}%
\noindent Combining these inequalities with those we have just written, we conclude that the partial sum in question is less than the first and greater than the second of the quantities
\[
c\,\frac{(m+1)^{\delta}-m^{\delta}}{m^{\delta(1+\varrho)}}+2C\,\frac{(m+1)^{\gamma\delta}}{m^{\delta(1+\varrho)}},\quad c\,\frac{(m+1)^{\delta}-m^{\delta}}{(m+1)^{\delta(1+\varrho)}}-2C\,\frac{(m+1)^{\gamma\delta}}{(m+1)^{\delta(1+\varrho)}}.
\]
It follows that
\[
\varphi(\varrho)<c\Dsum\frac{(m+1)^{\delta}-m^{\delta}}{m^{\delta(1+\varrho)}}+2C\Dsum\frac{(m+1)^{\gamma\delta}}{m^{\delta(1+\varrho)}},
\]
where the sum sign $\Dsum$ extends from $m=1$ to $m=\infty$.

Since, by a known theorem,
\[
(m+1)^{\delta}-m^{\delta}=\delta m^{\delta-1}+\frac{\delta(\delta-1)}{2}(m+\varepsilon_m)^{\delta-2},
\]
where $\varepsilon_m$ denotes a positive fraction, the preceding inequality can be put in the form
\[
\varphi(\varrho)<c\delta\Dsum\frac{1}{m^{1+\delta\varrho}}+\tfrac{1}{2}c\delta(\delta-1)\Dsum\left(1+\frac{\varepsilon_m}{m}\right)^{\delta}\frac{1}{m^{\delta\varrho}(m+\varepsilon_m)^{2}}+2C\Dsum\left(1+\frac{1}{m}\right)^{\gamma\delta}\frac{1}{m^{\delta(1-\gamma)+\delta\varrho}}.
\]
Now, as $\varrho$ becomes infinitely small, the last two sums remain finite, for they are always less than the following:
\[
\Dsum\left(1+\frac{1}{m}\right)^{\delta}\frac{1}{m^{2}},\quad\Dsum\left(1+\frac{1}{m}\right)^{\gamma\delta}\frac{1}{m^{\delta(1-\gamma)}},
\]
which are themselves finite, as is easy to see by known principles if we recall that the assumption on the constant $\delta$ gives $\delta(1-\gamma)>1$. As for the first sum, since it is of like form to expression (1) considered above, it will evidently be $\frac{1}{\delta\varrho}$ when $\varrho$ is assumed infinitely small. We thus see that the upper bound for $\varphi(\varrho)$ takes the form $\frac{c}{\varrho}$ as $\varrho$ becomes smaller than any given quantity. The same argument applies to the lower bound and leads to the same result, which establishes the stated proposition.

The theorem just proved could be made much more general, but since the theorem as stated suffices for the applications we have in view for the present, we will not pause over this generalization, which presents no difficulty.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{438}{XXVIII}{418}\DHead{418}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}}%
\Folio{L0438}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0438}{418}}%
We will also need two other lemmas that, like the preceding one, belong to infinitesimal analysis. The first of these new lemmas is so simple that we will merely state it, as its proof is very easily supplied.

With all points of an infinite plane referred to two rectangular axes $x$ and $y$, imagine in this plane a closed curve that may or may not obey the same analytical law in all its parts. Suppose that the dimensions of this curve increase beyond all bounds, but in such a way that the variable curve always remains similar to itself, and denote by $\sigma$ the likewise variable area of which the curve is the boundary.

Let $a$, $b$, $\alpha$, $\beta$ now be four constants, the first two of which have positive values, and suppose we construct all the points whose coordinates $x$ and $y$ have the form
\begin{equation*}
\tag*{(6)}
x=av+\alpha,\quad y=bw+\beta,
\end{equation*}
where $v$ and $w$ denote all integers from $-\infty$ to $\infty$. If we denote by $F(\sigma)$ the number of these points lying inside the curve, we clearly have for infinite values of $\sigma$:
\[
F(\sigma)=\frac{1}{ab}\,\sigma,
\]
that is, the ratio of the two sides of this equation converges to unity as $\sigma$ grows beyond every positive bound. It is equally easy to see that the difference $F(\sigma)-\frac{\sigma}{ab}$ grows less rapidly than the power $\sigma^{\gamma}$, the exponent $\gamma$ being assumed $>\frac{1}{2}$. We may therefore put
\begin{equation*}
\tag*{(7)}
F(\sigma)=\frac{1}{ab}\,\sigma+\sigma^{\gamma}\psi(\sigma),
\end{equation*}
where $\frac{1}{2}<\gamma<1$, and we can be sure that the absolute value of the function $\psi(\sigma)$ always remains less than a certain finite constant $C$.

The last of the lemmas we will borrow from infinitesimal analysis concerns the theory of series. Convergent infinite series, as is well known, are of two quite different kinds. Series of the first kind converge independently of the signs of their terms, while those of the second kind converge only because the terms partly cancel through the opposition of their signs.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{439}{XXVIII}{419}\DHead{419}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}\DSig{}{53\textsuperscript{*}}}%
\Folio{L0439}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0439}{419}}%
The convergence of a series of the first kind persists, and its sum always retains the same value, whatever order is assigned to its terms. Series of the second kind behave quite differently. A series of this kind that converges for a certain arrangement of its terms may lose this property when the order is changed. It may also happen that the series still converges after the change, but its sum has changed along with the order of its terms. These remarks are closely connected with our subject, as will be seen below, and they are also of some importance for other investigations. It follows, for example, to say in passing, that if one succeeds in summing a series of the second kind and finds a completely determinate value for the sum without the assumed order of the terms entering as an essential element into the analysis employed, the method of summation must contain some hidden flaw, or at least needs to be supplemented by some consideration that clearly indicates the arrangement of the terms to which the sum obtained corresponds.

To return to our subject, let $s$ be a positive variable and consider the series whose general term is
\[
c_n\frac{1}{n^{s}},
\]
the integer $n$ taking all values from $n=1$ to $n=\infty$. If we assume that the absolute value of $c_n$ is, for every index $n$, less than the constant $C$, our series belongs to the first kind as long as $s>1$. Putting $s=1+\varrho$, where $\varrho$ is a positive variable as small as we please, the sum
\[
\psi(1+\varrho)=\Dsum c_n\frac{1}{n^{1+\varrho}}
\]
has a unique value entirely independent of the arrangement of its terms. Suppose now that we wish to obtain the limit to which the function $\psi(1+\varrho)$, evidently continuous as long as the variable $\varrho$ remains positive, converges as $\varrho$ becomes smaller than any given quantity, assuming, however, that such a limit exists, which need not be the case. In view of the remarks made above, we would not be justified in saying that this limit%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{440}{XXVIII}{420}\DHead{420}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}}%
\Folio{L0440}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0440}{420}}%
is expressed by
\[
\Dsum c_n\frac{1}{n},
\]
with the order of the terms arbitrary, for the latter series clearly belongs to the second kind and therefore has no determinate sum.

Retaining the assumptions stated above, let $k$ be a positive integer and suppose that $c_n$ satisfies the equation
\begin{equation*}
\tag*{(8)}
c_{n+k}=c_n,
\end{equation*}
or, in other words, that the sequence
\[
c_1,\quad c_2,\quad\Ddots{3},\quad c_k;\quad c_{k+1},\quad c_{k+2},\quad\Ddots{3},\quad c_{2k};\quad c_{2k+1},\quad\Ddots{3}
\]
is periodic, the number of terms making up a period being $k$. Suppose also that the sum of these terms is zero, that is, that
\begin{equation*}
\tag*{(9)}
c_1+c_2+\Dcdots{3}+c_k=0.
\end{equation*}
Then I say that the sum
\[
\Dsum c_n\frac{1}{n^{1+\varrho}}
\]
which does not depend on the order of the terms, converges to a finite limit given by the expression
\[
\Dsum c_n\frac{1}{n},
\]
in which the terms are assumed to follow one another in their natural order, that is, in such a way that the values of $n$ increase steadily from $n=1$ to $n=\infty$. To prove this assertion it will evidently suffice to show that the series
\[
\Dsum c_n\frac{1}{n^{s}},
\]
with the terms arranged in the indicated order, remains convergent and expresses a continuous function of $s$ from $s=\infty$ to $s=1$ \textls{inclusive}. It is easy to prove that these two properties hold between those limits and, more generally, as long as $s$ remains greater than zero. Indeed, with $h$ an arbitrary positive integer, let us express the sum of the first $hk$ terms of the preceding series by a definite integral. Using%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{441}{XXVIII}{421}\DHead{421}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}}%
\Folio{L0441}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0441}{421}}%
the formula
\[
\int_0^1 x^{n-1}\log^{s-1}\left(\frac{1}{x}\right)dx=\frac{\varGamma(s)}{n^{s}},
\]
and taking account of equation (8), we find for this sum
\[
\frac{1}{\varGamma(s)}\int_0^1\frac{\Dsum c_nx^{n-1}}{1-x^{k}}\log^{s-1}\left(\frac{1}{x}\right)dx-\frac{1}{\varGamma(s)}\int_0^1\frac{\Dsum c_nx^{n-1}}{1-x^{k}}\,x^{hk}\log^{s-1}\left(\frac{1}{x}\right)dx,
\]
where the sum sign extends from $n=1$ to $n=k$. Since the polynomial $\Dsum c_nx^{n-1}$ is divisible by $1-x$, as we see from equation (9), the algebraic fraction under the integral sign remains finite. Let $K$ be the greatest absolute value of this fraction from $x=0$ to $x=1$. The second integral will therefore be less than
\[
\frac{K}{\varGamma(s)}\int_0^1 x^{kh}\log^{s-1}\left(\frac{1}{x}\right)dx=\frac{K}{(hk+1)^{s}},
\]
and will vanish for $h=\infty$. It follows that the series continued to infinity is convergent, and we see just as easily that its sum, expressed by the first integral, is a function of $s$ that varies continuously with that variable as long as $s>0$.

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 2.
\end{center}

Let $p$ be a positive or negative odd prime number, and let $k$ be an integer not divisible by $p$, which may likewise be positive or negative. Following \textsc{Legendre}, we denote by $\Dleg{k}{p}$ unity with the plus or minus sign according as $k$ is or is not a quadratic residue with respect to $p$. The illustrious author defines the symbol $\Dleg{k}{p}$ as the remainder obtained when the power $k^{\frac{1}{2}(p-1)}$ is divided by $p$. The preceding definition, though fundamentally the same, is preferable for our purpose because it does not assume that $p$ is positive. If we denote by $l$ a second integer not divisible by $p$ and by $q$ an odd prime whose absolute value differs from that of $p$, we have, in the preceding notation:
\begin{equation*}
\tag*{(1)}
\left\{\begin{array}{c}
\displaystyle\Dleg{k}{p}\Dleg{l}{p}=\Dleg{kl}{p},\quad\Dleg{-1}{p}=(-1)^{\frac{1}{2}(p-1)},\quad\Dleg{2}{p}=(-1)^{\frac{1}{8}(p^{2}-1)},\\[2ex]
\displaystyle\Dleg{q}{p}=\Dleg{p}{q}(-1)^{\frac{1}{2}(p-1)\cdot\frac{1}{2}(q-1)}.
\end{array}\right.
\end{equation*}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{442}{XXVIII}{422}\DHead{422}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}}%
\Folio{L0442}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0442}{422}}%
\noindent These equations contain the whole theory of quadratic residues. In addition, the second assumes that $p$ is positive, and the fourth that $p$ and $q$ are not both negative.

Let the integers $k$ and $P$, positive or negative, have no common divisor. Decompose the second, $P$, which we suppose odd, into its prime factors $p$, $p'$, $p''$, \Ddots{3}, which may be equal or unequal, so that $P=pp'p''\Ddots{3}$. We will often have to distinguish whether there are an even or an odd number of the primes $p$, $p'$, $p''$, \Ddots{3} with respect to which $k$ is a quadratic non-residue, or equivalently whether the product
\[
\Dleg{k}{p}\Dleg{k}{p'}\Dleg{k}{p''}\Dcdots{3}
\]
\noindent has the value $+1$ or $-1$. Mr. \textsc{Jacobi} has proposed extending \textsc{Legendre}’s notation to such products and writing
\[
\Dleg{k}{P}=\Dleg{k}{p}\Dleg{k}{p'}\Dleg{k}{p''}\Dcdots{4}
\]
\noindent This generalization of \textsc{Legendre}’s notation, of which the illustrious mathematician just cited has made ingenious applications\DMark{*)}\PrintNote{L0442-1}{422}{\DMark{*)}\, Compte rendu des séances de l’Académie de Berlin, Oct. 1837.}, is well suited to simplify formulas and shorten proofs. We therefore adopt it in what follows. In this notation we have
\begin{equation*}
\left\{
\begin{gathered}
\Dleg{k}{P}\Dleg{l}{P}=\Dleg{kl}{P},\quad\Dleg{k}{P}\Dleg{k}{Q}=\Dleg{k}{PQ},\quad\Dleg{-1}{P}=(-1)^{\frac{1}{2}(P-1)},\\
\Dleg{2}{P}=(-1)^{\frac{1}{8}(P^2-1)},\quad\Dleg{Q}{P}=\Dleg{P}{Q}(-1)^{\frac{1}{2}(P-1)\cdot\frac{1}{2}(Q-1)},
\end{gathered}
\right.
\tag*{(2)}
\end{equation*}
\noindent assuming that the integers $k$ and $l$ have no common divisor with the odd numbers $P$ and $Q$, that $P$ is positive in the third equation, and finally that $P$ and $Q$ are relatively prime and are not both negative in the last equation. All these equations are either evident or easily deduced from relations (1). There is all the less reason to pause to prove them since the theorems they express already appear, apart from the notation, in Mr. \textsc{Gauss}’s work, art. 133. To avoid needless distinctions it will be convenient to include the case in which $P$ in the symbol $\Dleg{k}{P}$ has the value $\pm1$, taking $\Dleg{k}{\pm1}=1$. This%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{443}{XXVIII}{423}\DHead{423}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}}%
\Folio{L0443}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0443}{423}}%
new convention is evidently compatible with the preceding equations. On adopting it, the third of those equations is included in the fifth and corresponds to $Q=-1$.

We conclude this section by writing the following obvious equations, in which $k$ and $l$ denote odd numbers and $\delta$ the value $\pm1$:
\begin{equation*}
\delta^{\frac{1}{2}(k-1)}\delta^{\frac{1}{2}(l-1)}=\delta^{\frac{1}{2}(kl-1)},\quad\delta^{\frac{1}{8}(k^2-1)}\delta^{\frac{1}{8}(l^2-1)}=\delta^{\frac{1}{8}((kl)^2-1)}.
\tag*{(3)}
\end{equation*}

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 3.
\end{center}

We must now recall a few known results relating to the theory of quadratic forms. Let $D$ denote a positive or negative integer (the case $D=0$ being excluded). Following Mr. \textsc{Gauss}, we call a form of determinant $D$ any expression such as
\[
ax^2+2bxy+cy^2,
\]
\noindent where $a$, $b$, $c$ are given integers connected by the condition $b^2-ac=D$, and $x$ and $y$ denote integer indeterminates. When the determinant $D$ is a negative number, the outer coefficients always have the same sign. In this case we consider only forms for which this sign is $+$, that is, forms representing only positive numbers. Mr. \textsc{Gauss} arranges the forms belonging to the same determinant in different orders, placing in the same order all those for which the greatest common divisor of $a$, $b$, $c$ has the same value. We always suppose that there is no such divisor, or rather that it equals unity, since the other cases can be reduced immediately to this one. The forms in question, which together constitute the order called primitive, can in turn present two cases. Either $a$ and $c$ are both even or this condition does not hold. In the second case the forms constitute what Mr. \textsc{Gauss} calls the properly primitive order, the other case being that of the improperly primitive order. When we speak of quadratic forms without further specification, we always understand them to belong to the properly primitive order. As is well known, the improperly primitive order exists only when $D\equiv1\Dmod{4}$.

Two forms
\[
ax^2+2bxy+cy^2,\quad a'x'^2+2b'x'y'+c'y'^2
\]
\noindent such that the first is transformed into the second by the%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{444}{XXVIII}{424}\DHead{424}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}}%
\Folio{L0444}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0444}{424}}%
substitution
\[
x=\alpha x'+\beta y',\quad y=\gamma x'+\delta y',
\]
\noindent where
\[
\alpha\delta-\beta\gamma=\pm1,
\]
\noindent are said to be equivalent, and the equivalence is called proper or improper according as the upper or lower sign applies. This distinction, which Mr. \textsc{Gauss} introduced into the theory of quadratic forms, is analogous to the one made in geometry between equality by superposition and equality by symmetry\DMark{*)}\PrintNote{L0444-1}{424}{\DMark{*)}\, On this remarkable analogy one may consult an article that Mr. \textsc{Gauss} published in the Göttingen literary notices. After reviewing a work by Mr. \textsc{Seeber} on quadratic forms in three indeterminates, the illustrious author discusses in very interesting detail how the properties of forms of the second degree with two or three integer indeterminates can be represented geometrically.\DMark{\textsuperscript{1})}}\PrintNote{L0444-2}{424}{\DMark{\textsuperscript{1})}\, Gauss’ Werke, vol. II, pp. 188--196.\quad K.}. It is of great importance because it preserves a simplicity in the theory of quadratic forms that the theory would be far from possessing without it. We will not need to consider improper equivalence. Therefore, whenever we simply say that two forms are equivalent, proper equivalence is understood.

The (positive and properly primitive) forms whose determinant is a given number $D$, which are always infinitely many, can be distributed into a finite number of classes. Two forms are placed in the same class or in different classes according as they are equivalent or inequivalent. Choosing any one form from each class gives what we will call the complete system of distinct forms, or, more simply, the distinct forms of determinant $D$. Once the system is constructed, every form with determinant $D$ clearly has exactly one equivalent form in it. It is just as easy to see that if a similar system is constructed for the order of improperly primitive forms, it will have the same property with respect to every form belonging to that order.

The distinct forms corresponding to an arbitrary determinant $D$ are divided by Mr. \textsc{Gauss} into genera, which are analogous to what \textsc{Legendre} calls groups of quadratic divisors. The difference in this respect between the two illustrious mathematicians just cited arises solely because \textsc{Legendre} excludes determinants with square divisors, which Mr. \textsc{Gauss}%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{445}{XXVIII}{425}\DHead{425}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}\DSig{G. Lejeune Dirichlet’s Works.}{54}}%
\Folio{L0445}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0445}{425}}%
does not do, nor shall we, since determinants of this kind are indispensable in various investigations. Here are the easily established principles on which the division into genera rests. (Disq. arithm. art. 229 and following.)

I. If $l$ is an odd prime dividing $D$, the integers $m$ not divisible by $l$ that can be represented by one and the same form of determinant $D$ are either all such that $\Dleg{m}{l}=1$ or all such that $\Dleg{m}{l}=-1$.

II. When $D\equiv3\Dmod{4}$, the odd numbers $m$ that can be represented by the same form are either all such that $(-1)^{\frac{1}{2}(m-1)}=1$ or all such that $(-1)^{\frac{1}{2}(m-1)}=-1$.

III. When $D\equiv2\Dmod{8}$, the odd numbers $m$ that can be represented by the same form are either all such that $(-1)^{\frac{1}{8}(m^2-1)}=1$ or all such that $(-1)^{\frac{1}{8}(m^2-1)}=-1$.

IV. When $D\equiv6\Dmod{8}$, the odd numbers $m$ that can be represented by the same form are either all such that $(-1)^{\frac{1}{2}(m-1)+\frac{1}{8}(m^2-1)}=1$ or all such that $(-1)^{\frac{1}{2}(m-1)+\frac{1}{8}(m^2-1)}=-1$.

V. When $D\equiv4\Dmod{8}$, the odd numbers $m$ that can be represented by the same form are either all such that $(-1)^{\frac{1}{2}(m-1)}=1$ or all such that $(-1)^{\frac{1}{2}(m-1)}=-1$.

VI. When $D\equiv0\Dmod{8}$, the odd numbers $m$ that can be represented by the same form all belong to just one of these four forms $8\mu+1$, $3$, $5$, $7$. Equivalently, we have both $(-1)^{\frac{1}{2}(m-1)}=\pm1$ and $(-1)^{\frac{1}{8}(m^2-1)}=\pm1$, each of the two ambiguous signs remaining fixed for the same form.

Every property of the kind expressed in the preceding statements is what Mr. \textsc{Gauss} calls a particular character of the form to which that property belongs. Thus the particular characters of the form $5x^2+4xy+14y^2$, whose determinant is $-66=-2\pdot3\pdot11$, are contained in the equations
\[
\Dleg{m}{3}=-1,\quad\Dleg{m}{11}=1,\quad(-1)^{\frac{1}{2}(m-1)+\frac{1}{8}(m^2-1)}=-1.
\]

Taken together, the particular characters of a form constitute its complete character, and the distribution of forms into genera consists in placing in the%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{446}{XXVIII}{426}\DHead{426}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}}%
\Folio{L0446}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0446}{426}}%
same genus forms with the same complete character, and in different genera those whose complete characters differ. Generally speaking, the number of distinct genera, or equivalently of distinct complete characters, is smaller than the number of combinations that can be made from the distinct particular characters. For, with one exceptional case, there is always a relation between the particular characters of the same quadratic form, which follows from the theorems (2) of the preceding section. To see what this relation is, let $S^2$ be the greatest square dividing $D$, and denote by $P$ or $2P$ the quotient $\frac{D}{S^2}$ according as it is odd or even. We therefore have in the two cases
\[
D=PS^2,\quad\text{or}\quad D=2PS^2,
\]
\noindent and when the odd number $P$ is decomposed into its prime factors $p$, $p'$, $p''$, \Ddots{3}:
\[
P=pp'p''\Ddots{3},
\]
\noindent these factors will all be distinct. If we now consider any properly primitive form of determinant $D$, we can always assign relatively prime values to the indeterminates $x$ and $y$ such that the corresponding value $m$ of the form is positive, odd and relatively prime to $D$. Then $D$ is a quadratic residue with respect to $m$ and hence also with respect to all the prime factors of $m$. (Disq. arithm. art. 154.) We thus have $\Dleg{D}{m}=1$, and consequently, in the two cases just distinguished,
\[
\Dleg{P}{m}=1,\quad\text{or}\quad\Dleg{2P}{m}=\Dleg{2}{m}\Dleg{P}{m}=1.
\]
\noindent On the other hand, since $m$ is positive, it follows from equations (2) of \S.~2 that
\[
\Dleg{P}{m}=\Dleg{m}{P}(-1)^{\frac{1}{2}(P-1)\cdot\frac{1}{2}(m-1)}.
\]
\noindent Now the power $(-1)^{\frac{1}{2}(P-1)\cdot\frac{1}{2}(m-1)}$ equals $1$ or $(-1)^{\frac{1}{2}(m-1)}$ according as $P\equiv1$ or $P\equiv3\Dmod{4}$. If we write $\Dleg{m}{p}\Dleg{m}{p'}\Ddots{3}$ in place of $\Dleg{m}{P}$ and $(-1)^{\frac{1}{8}(m^2-1)}$ in place of $\Dleg{2}{m}$, we obtain the following results:%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{447}{XXVIII}{427}\DHead{427}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}\DSig{}{54\textsuperscript{*}}}%
\Folio{L0447}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0447}{427}}%
\[
\begin{array}{@{}r@{\;\;}l@{}}
D=\phantom{2}PS^2, & \left\{\begin{array}{@{}l@{\qquad}r@{}}
P\equiv1\Dmod{4}, & \Dleg{m}{p}\Dleg{m}{p'}\Dcdots{3}=1,\\[2ex]
P\equiv3\Dmod{4}, & (-1)^{\frac{1}{2}(m-1)}\Dleg{m}{p}\Dleg{m}{p'}\Dcdots{3}=1,
\end{array}\right.\\[5ex]
D=2PS^2, & \left\{\begin{array}{@{}l@{\qquad}r@{}}
P\equiv1\Dmod{4}, & (-1)^{\frac{1}{8}(m^2-1)}\Dleg{m}{p}\Dleg{m}{p'}\Dcdots{3}=1,\\[2ex]
P\equiv3\Dmod{4}, & (-1)^{\frac{1}{2}(m-1)+\frac{1}{8}(m^2-1)}\Dleg{m}{p}\Dleg{m}{p'}\Dcdots{3}=1.
\end{array}\right.
\end{array}
\]
As regards the particular characters that do not enter into these relations, there is no condition on them, or, to speak more precisely and not go beyond what has been proved, no condition on them follows from the theorems (2) of \S. 2 that we have just used. By means of the preceding results and the theorems stated above, it is easy to construct the following table, which can be used in each case to give a complete enumeration of the distinct genera corresponding to the determinant $D$. In the table,
\[
r,\quad r',\quad r'',\quad \Ddots{3}
\]
denote the distinct odd primes dividing $D$ without dividing $P$.

\par\Needspace{9\baselineskip}%
\begin{center}
\textls{First case.}\quad $D=PS^2$,\quad $P\equiv1\Dmod{4}$.
\end{center}
\[
\begin{array}{l|r|r}
S\equiv1\Dmod{2}, & \Dleg{m}{p},\ \Dleg{m}{p'},\ \Ddots{3} & \Dleg{m}{r},\ \Dleg{m}{r'},\ \Ddots{3}\\[1ex]
S\equiv2\Dmod{4}, & \Dleg{m}{p},\ \Dleg{m}{p'},\ \Ddots{3} & (-1)^{\frac{1}{2}(m-1)},\ \Dleg{m}{r},\ \Dleg{m}{r'},\ \Ddots{3}\\[1ex]
S\equiv0\Dmod{4}, & \Dleg{m}{p},\ \Dleg{m}{p'},\ \Ddots{3} & (-1)^{\frac{1}{2}(m-1)},\ (-1)^{\frac{1}{8}(m^2-1)},\ \Dleg{m}{r},\ \Dleg{m}{r'},\ \Ddots{3}
\end{array}
\]
\par\Needspace{9\baselineskip}%
\begin{center}
\textls{Second case.}\quad $D=PS^2$,\quad $P\equiv3\Dmod{4}$.
\end{center}
\[
\begin{array}{l|r|r}
S\equiv1\Dmod{2}, & (-1)^{\frac{1}{2}(m-1)},\ \Dleg{m}{p},\ \Dleg{m}{p'},\ \Ddots{3} & \Dleg{m}{r},\ \Dleg{m}{r'},\ \Ddots{3}\\[1ex]
S\equiv2\Dmod{4}, & (-1)^{\frac{1}{2}(m-1)},\ \Dleg{m}{p},\ \Dleg{m}{p'},\ \Ddots{3} & \Dleg{m}{r},\ \Dleg{m}{r'},\ \Ddots{3}\\[1ex]
S\equiv0\Dmod{4}, & (-1)^{\frac{1}{2}(m-1)},\ \Dleg{m}{p},\ \Dleg{m}{p'},\ \Ddots{3} & (-1)^{\frac{1}{8}(m^2-1)},\ \Dleg{m}{r},\ \Dleg{m}{r'},\ \Ddots{3}
\end{array}
\]
\par\Needspace{9\baselineskip}%
\begin{center}
\textls{Third case.}\quad $D=2PS^2$,\quad $P\equiv1\Dmod{4}$.
\end{center}
\[
\begin{array}{l|r|r}
S\equiv1\Dmod{2}, & (-1)^{\frac{1}{8}(m^2-1)},\ \Dleg{m}{p},\ \Dleg{m}{p'},\ \Ddots{3} & \Dleg{m}{r},\ \Dleg{m}{r'},\ \Ddots{3}\\[1ex]
S\equiv0\Dmod{2}, & (-1)^{\frac{1}{8}(m^2-1)},\ \Dleg{m}{p},\ \Dleg{m}{p'},\ \Ddots{3} & (-1)^{\frac{1}{2}(m-1)},\ \Dleg{m}{r},\ \Dleg{m}{r'},\ \Ddots{3}
\end{array}
\]%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{448}{XXVIII}{428}\DHead{428}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}}%
\Folio{L0448}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0448}{428}}%
\par\Needspace{9\baselineskip}%
\begin{center}
\textls{Fourth case.}\quad $D=2PS^2$,\quad $P\equiv3\Dmod{4}$.
\end{center}
\[
\begin{array}{l|r|r}
S\equiv1\Dmod{2}, & (-1)^{\frac{1}{2}(m-1)+\frac{1}{8}(m^2-1)},\ \Dleg{m}{p},\ \Dleg{m}{p'},\ \Ddots{3} & \Dleg{m}{r},\ \Dleg{m}{r'},\ \Ddots{3}\\[1ex]
S\equiv0\Dmod{2}, & (-1)^{\frac{1}{2}(m-1)},\ (-1)^{\frac{1}{8}(m^2-1)},\ \Dleg{m}{p},\ \Dleg{m}{p'},\ \Ddots{3} & \Dleg{m}{r},\ \Dleg{m}{r'},\ \Ddots{4}
\end{array}
\]

To enumerate the complete characters, that is, the distinct genera that can occur for a given determinant, we must write in succession all the expressions that make up the horizontal row for that determinant in the table, after setting each expression equal to $\pm1$. We then vary the ambiguous signs in all possible ways, subject to the condition that the product of the right-hand sides of the equations corresponding to the first part of the row must be 1. This condition coincides with the one whose necessity was established above. For example, let $D=2\pdot3\pdot5^2$. Since this determinant belongs to the first subdivision of the fourth case, we obtain the following 4 complete characters:
\begingroup\small
\[
\begin{array}{@{}l@{\;\;}l@{\;\;}l@{\;\;}l@{\;\;}l@{\;\;}l@{}}
(-1)^{\frac{1}{2}(m-1)+\frac{1}{8}(m^2-1)}=1, & \Dleg{m}{3}=1, & \Dleg{m}{5}=1; & (-1)^{\frac{1}{2}(m-1)+\frac{1}{8}(m^2-1)}=1, & \Dleg{m}{3}=1, & \Dleg{m}{5}=-1;\\[2ex]
(-1)^{\frac{1}{2}(m-1)+\frac{1}{8}(m^2-1)}=-1, & \Dleg{m}{3}=-1, & \Dleg{m}{5}=1; & (-1)^{\frac{1}{2}(m-1)+\frac{1}{8}(m^2-1)}=-1, & \Dleg{m}{3}=-1, & \Dleg{m}{5}=-1.
\end{array}
\]
\endgroup
In Mr. \textsc{Gauss}’s notation these genera would be characterized as follows:
\[
\begin{array}{@{}l@{\qquad}l@{}}
1\ \text{and}\ 3,\ 8;\ \ R3;\ \ R5{:} & 1\ \text{and}\ 3,\ 8;\ \ R3;\ \ N5;\\
5\ \text{and}\ 7,\ 8;\ \ N3;\ \ R5; & 5\ \text{and}\ 7,\ 8;\ \ N3;\ \ N5.
\end{array}
\]

It is important to observe that the preceding considerations in no way prove that the genera compatible with the stated condition actually exist. They show only that there can be no others. The question 1\textsuperscript{st}. whether for every determinant there are forms that belong to each of the genera thus enumerated, and 2\textsuperscript{nd}. how the distinct forms are distributed among the genera that actually exist, is a very difficult one. It is one of the principal subjects of the second part of the 5\textsuperscript{th} section of Mr. \textsc{Gauss}’s work, and below we too will give its solution by means of our principles.

Before going further, we also observe that if $\lambda$ denotes the number of expressions in the same horizontal row of the preceding table, the number of genera enumerated in the indicated manner is%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{449}{XXVIII}{429}\DHead{429}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}}%
\Folio{L0449}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0449}{429}}%
evidently given by $2^{\lambda-1}$. There is only one exception to this general rule. It occurs when the first part of the row, which is subject to a condition that halves the number of combinations, does not exist. A glance at the table shows that this can happen only when the determinant falls under the first case and at the same time $P$ contains no prime factors $p$, $p'$, \Ddots{4} Then, since on the one hand $P\equiv1\Dmod{4}$ and on the other $P=\pm1$, and hence $P=1$, we see that this case occurs only when the determinant is a positive square, and that the number of genera is then $2^{\lambda}$.

All that precedes concerns properly primitive forms. It remains to consider the case of forms belonging to the improperly primitive order, which can represent only even numbers. This case can occur only when $D\equiv1\Dmod{4}$, and hence $P\equiv1\Dmod{4}$, $S\equiv1\Dmod{2}$. If $m$ denotes a positive odd integer relatively prime to $D$ whose double can be represented by such a form, it is easy to construct the following table, which is used in exactly the same way as the one given above:
\[
\begin{gathered}
D=PS^2,\quad P\equiv1\Dmod{4},\quad S\equiv1\Dmod{2},\\
\begin{array}{r|l}
\Dleg{m}{p},\ \Dleg{m}{p'},\ \Ddots{3} & \Dleg{m}{r},\ \Dleg{m}{r'},\ \Ddots{4}
\end{array}
\end{gathered}
\]

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 4.
\end{center}

We must now examine under what conditions and in how many different ways a number $m$, which I assume to be positive, odd and relatively prime to $D$, or its double, can be represented by the forms of determinant $D$, supposing that the positive or negative values assigned for this purpose to the indeterminates $x$ and $y$ must be relatively prime. For such a representation to be possible, $D$ must be a quadratic residue with respect to $m$ or $2m$ (Disq. arithm. 154). The second of these conditions is equivalent to the first. Now for $D$ to be a quadratic residue with respect to $m$, it is necessary and sufficient that for every prime divisor $f$ of $m$ (art. 105) we have
\begin{equation*}
\Dleg{D}{f}=1.
\tag*{(1)}
\end{equation*}
Assuming $f$ positive and distinguishing, as in the preceding section, the%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{450}{XXVIII}{430}\DHead{430}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}}%
\Folio{L0450}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0450}{430}}%
following four cases for the determinant $D$:
\[
D=PS^2,\ \ P\equiv1\ \ \text{or}\ \ 3\Dmod{4},\quad D=2PS^2,\ \ P\equiv1\ \ \text{or}\ \ 3\Dmod{4},
\]
we can replace the condition in question, by the theorems (2) of \S. 2 and according to the particular case, by one of the following:
\begin{equation*}
\Dleg{f}{P}=1,\ (-1)^{\frac{1}{2}(f-1)}\Dleg{f}{P}=1,\ (-1)^{\frac{1}{8}(f^2-1)}\Dleg{f}{P}=1,\ (-1)^{\frac{1}{2}(f-1)+\frac{1}{8}(f^2-1)}\Dleg{f}{P}=1.
\tag*{(2)}
\end{equation*}

This being so, let
\begin{equation*}
ax^2+2bxy+cy^2,\quad a'x^2+2b'xy+c'y^2,\quad \Ddots{3}
\tag*{(3)}
\end{equation*}
be the complete system of distinct (properly primitive) forms of negative determinant $D$, and let us see how many times the number $m$, each prime divisor $f$ of which is assumed to satisfy condition (1), can be represented in the manner indicated by all these forms taken together. If $\mu$ denotes the number of distinct prime divisors $f$ of $m$, the congruence
\[
z^2\equiv D\Dmod{m}
\]
will have exactly $2^{\mu}$ distinct roots (art. 105). Let
\[
l,\quad l',\quad l'',\quad \Ddots{3}
\]
be these roots, and, following the rules of art. 180, let us seek the representations belonging to each root. To obtain those corresponding to $z=l$, we must see whether there is among the forms (3) one equivalent to
\[
mx^2+2lxy+\frac{l^2-D}{m}\,y^2.
\]
Now, since $m$ is odd and relatively prime to $D$, the latter form is properly primitive. There is therefore always a form equivalent to it in system (3), by which $m$ can be represented in two ways. The same argument applies to all the other roots $l'$, $l''$, \Ddots{3}. We thus see that $m$ can be represented by the forms (3), taken together, in $2^{\mu+1}$ different ways. Two representations are considered different when they are made by different forms, or when they are made by the same form and, denoting the simultaneous values of the indeterminates by $x$, $y$ and by $x'$, $y'$, we do not have both $x=x'$ and $y=y'$.

If the complete system (3) is that of the improperly primitive order, and the number to be represented by these forms is%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{451}{XXVIII}{431}\DHead{431}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}}%
\Folio{L0451}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0451}{431}}%
$2m$, we arrive at the same conclusion. We need only note that the number of roots of the congruence $z^2\equiv D\Dmod{2m}$ is likewise $2^{\mu}$, and that if any one of these roots is denoted by $l$, the form
\[
2mx^2+2lxy+\frac{l^2-D}{2m}\,y^2
\]
is improperly primitive. This follows because $m$ is odd and relatively prime to $D$, and because, with $l^2$ and $D$ of the form $4\nu+1$, the coefficient of $y^2$ is even. We thus have the following theorem, which combines the two cases in one statement:

\begin{center}
\textls{Theorem I.}
\end{center}

Let
\[
ax^2+2bxy+cy^2,\quad a'x^2+2b'xy+c'y^2,\quad \Ddots{3}
\]
be the distinct properly (improperly) primitive forms with the negative integer $D$ as determinant. Let $m$ also be a positive odd number relatively prime to $D$, all of whose prime divisors $f$ satisfy that one of conditions (2) which applies to the given number $D$, and let $\mu$ denote the number of distinct prime factors of $m$. Then I say that, if the indeterminates $x$ and $y$ are required to have no common divisor, the integer $m$ ($2m$) is always represented by all these forms taken together in $2^{\mu+1}$ different ways.

\textls{Remark.} The preceding theorem has two exceptions, the first occurring when $D=-1$ and the second when $D=-3$ and the forms belong to the improperly primitive order. It follows from the article already cited in Mr. \textsc{Gauss}’s work that in these cases the number of representations is respectively $2^{\mu+2}$ or $3\pdot2^{\mu+1}$.

To prove the theorem we are about to state, which concerns the case in which $D$ is a positive (\textit{non-square}) number\DMark{*)}\PrintNote{L0451-1}{431}{\DMark{*)}\, Forms whose determinant is a positive square, and which always decompose into two linear factors, are not true quadratic forms. We will therefore always exclude them in what follows.}, nothing in the preceding considerations needs to be changed except that, instead of relying on art. 180 of Disq. arithm., we must turn to art. 205 of the same work. To combine the cases of properly primitive and improperly primitive forms in a single statement, we have used the letter $\omega$, which denotes the number 1 or 2 in the two cases respectively.%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{452}{XXVIII}{432}\DHead{432}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}}%
\Folio{L0452}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0452}{432}}%
\begin{center}\textls{Theorem} II.\end{center}

Let
\[
ax^2+2bxy+cy^2,\quad a'x^2+2b'xy+c'y^2,\quad \Ddots{3}
\]
be the distinct properly (improperly) primitive forms with the positive integer $D$ as determinant. Let $m$ also be a positive odd number relatively prime to $D$, all of whose prime factors $f$ satisfy that one of conditions (2) which applies to the given number $D$, and let $\mu$ denote the number of distinct prime factors of $m$. Then, if the indeterminates $x$ and $y$ are required to have no common divisor, I say that the representations of $\omega m$ by all these forms can always be distributed into $2^\mu$ distinct groups. Two representations such as
\[
ax^2+2bxy+cy^2=\omega m,\quad ax'^2+2bx'y'+cy'^2=\omega m,
\]
are put in the same group when they are made by the same quadratic form and the values $x$, $y$ and $x'$, $y'$ of the indeterminates are related by the equations
\[
x=\frac{1}{\omega}(x't-(bx'+cy')u),\quad y=\frac{1}{\omega}(y't+(ax'+by')u),
\]
where $t$ and $u$ denote any positive or negative integers such that
\begin{equation*}
t^2-Du^2=\omega^2.\tag*{(4)}
\end{equation*}

[It may be observed that the statement would remain correct if the condition that $D$ must be positive were removed, and would then include Theorem I with its two exceptions. Indeed, if $D$ is assumed negative, equation (4) generally has only the two solutions $t=\pm\omega$, $u=0$, giving two representations for each group, so that the total number of representations, finite in this case, becomes $2^{\mu+1}$ as in Theorem I. The only exceptions are when $D=-1$, $\omega=1$, or when $D=-3$, $\omega=2$, in which cases the numbers of solutions of equation (4) are respectively 4 and 6, in agreement with the exceptions given above. While noting what the cases of positive $D$ and negative $D$ have in common, we have thought it best to give two separate statements, since in other respects the cases are very different and must be treated separately. This will make it easier to apply the preceding results, which we will often have occasion to use.]

It is easy to see that the representations, or, equivalently,%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{453}{XXVIII}{433}\DHead{433}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}\DSig{G. Lejeune Dirichlet’s Works.}{55}}%
\Folio{L0453}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0453}{433}}%
the solutions of the equation
\begin{equation*}
ax^2+2bxy+cy^2=\omega m,\tag*{(5)}
\end{equation*}
that belong to the same group can always all be deduced from any one of them, $x=\alpha$, $y=\gamma$, by the formulas
\begin{equation*}
x=\frac{1}{\omega}(\alpha t-(b\alpha+c\gamma)u),\quad y=\frac{1}{\omega}(\gamma t+(a\alpha+b\gamma)u),\tag*{(6)}
\end{equation*}
by assigning to $t$ and $u$ all the integer values, positive and negative, that satisfy equation (4).

We will now show that there are certain very simple bounds between which there is always one of these infinitely many solutions and between which there cannot be more than one. To avoid distinctions unnecessary for our purpose, we will assume that in each of the given forms
\[
ax^2+2bxy+cy^2,\quad a'x^2+2b'xy+c'y^2,\quad \Ddots{3}
\]
the coefficients of $x^2$ and $xy$ are positive and that of $y^2$ is negative. The legitimacy of this assumption is readily seen. We need only note that among the forms comprising a class, any of which may be chosen to construct what we have called the complete system of distinct forms, there is always at least one satisfying the stated conditions. Indeed, the period of the reduced forms that belong to a given class of positive determinant always contains at least two forms (Disq. arithm. art. 187), and of any two adjacent forms in this period one clearly satisfies
\begin{equation*}
a>0,\quad b>0,\quad c<0.\tag*{(7)}
\end{equation*}
When these conditions hold, it is easy to see that equation (5) has no solution in which $x$ is zero, since that assumption would give $cy^2=\omega m$, which is impossible because $c$ and $m$ have opposite signs. Thus the particular value $\alpha$ is also nonzero, and we note that it can always be assumed positive. This follows because the solution $x=\alpha$, $y=\gamma$, from which we obtain all solutions belonging to the same group, may be chosen at will in that group, and because the group containing the solution $x=\alpha$, $y=\gamma$ clearly also contains $x=-\alpha$, $y=-\gamma$. The latter is deduced from the former by formulas (6) on putting $t=-\omega$, $u=0$.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{454}{XXVIII}{434}\DHead{434}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}}%
\Folio{L0454}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0454}{434}}%
The infinitely many solutions that form a group and are given by equations (6) can be divided into two parts. The first includes all those for which $x>0$, while those of the second satisfy the condition $x<0$.

We will now show that in the first of these parts the values of $y$ extend from $-\infty$ to $\infty$ and this indeterminate cannot have the same value in two distinct solutions. The solution for which $y$ has the smallest positive nonzero value satisfies very simple inequalities by which it can readily be distinguished from all the others. We can thus reduce each group to a single representation, making Theorem II entirely analogous to Theorem I for negative determinants. For the purpose in view, we observe that from the equation
\[
a\alpha^2+2b\alpha\gamma+c\gamma^2=\omega m,
\]
put in the form
\[
(b\alpha+c\gamma)^2-D\alpha^2=\omega cm,
\]
and from the fact that $\omega cm$ is negative, it follows that, taking both sides in absolute value,
\[
\alpha\sqrt{D}>b\alpha+c\gamma,
\]
and since likewise by equation (4)
\[
\frac{t}{\omega}>\frac{u}{\omega}\sqrt{D},
\]
we conclude, still comparing absolute values, that
\[
\alpha t>(b\alpha+c\gamma)u.
\]
It follows from this and from the assumption $\alpha>0$ that, to cover all the representations in equations (6) for which $x$ is positive, we need use only those solutions of equation (4) in which $t$ has the plus sign. Now it follows from a known theorem that all solutions meeting this condition are given by the formulas
\begin{align*}
t_n&=\frac{\omega}{2}\left\{\left(\frac{T}{\omega}+\frac{U}{\omega}\sqrt{D}\right)^n+\left(\frac{T}{\omega}-\frac{U}{\omega}\sqrt{D}\right)^n\right\},\\
u_n&=\frac{\omega}{2\sqrt{D}}\left\{\left(\frac{T}{\omega}+\frac{U}{\omega}\sqrt{D}\right)^n-\left(\frac{T}{\omega}-\frac{U}{\omega}\sqrt{D}\right)^n\right\},
\end{align*}
in which $T$ and $U$ denote the smallest positive numbers (other than%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{455}{XXVIII}{435}\DHead{435}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}\DSig{}{55\textsuperscript{*}}}%
\Folio{L0455}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0455}{435}}%
$\omega$ and 0) satisfying equation (4), and $n$ is to take in turn all integer values from $-\infty$ to $\infty$. We therefore have, for the part of the group in which $x$ is positive, distinguishing the different solutions of this group by the index $n$ already used in the preceding equations:
\[
x_n=\frac{1}{\omega}(\alpha t_n-(\alpha b+\gamma c)u_n),\quad y_n=\frac{1}{\omega}(\gamma t_n+(\alpha a+\gamma b)u_n).
\]
Substituting the expressions for $t_n$, $u_n$, the second of these equations becomes
\[
y_n=\left(\frac{\gamma\sqrt{D}+\alpha a+\gamma b}{2\sqrt{D}}\right)\left(\frac{T}{\omega}+\frac{U}{\omega}\sqrt{D}\right)^n+\left(\frac{\gamma\sqrt{D}-\alpha a-\gamma b}{2\sqrt{D}}\right)\left(\frac{T}{\omega}-\frac{U}{\omega}\sqrt{D}\right)^n.
\]
It is easy to see that of the quantities
\[
\gamma\sqrt{D}+\alpha a+\gamma b,\quad \gamma\sqrt{D}-\alpha a-\gamma b
\]
the first is positive and the second negative. To verify this, it suffices to show that $\alpha a+\gamma b$ is positive and its absolute value exceeds that of $\gamma\sqrt{D}$. The first of these assertions is proved by putting the equation
\[
a\alpha^2+2b\alpha\gamma+c\gamma^2=\omega m
\]
in the form
\[
(\alpha a+\gamma b)^2-D\gamma^2=\omega am,
\]
and observing that the right-hand side is positive. To justify the second assertion, note that since the absolute value of $\alpha a+\gamma b$ exceeds that of $\gamma\sqrt{D}$, it exceeds \textit{a fortiori} that of $\gamma b$, since $b$ is $<\sqrt{D}$. From this and from the fact that $\alpha a$ is positive, we conclude that $\alpha a+\gamma b$ is also positive.

In view of the above, of the coefficients in the expression for $y_n$ the first is positive and the second negative. On the other hand, of the positive quantities
\[
\frac{T}{\omega}+\frac{U}{\omega}\sqrt{D},\quad \frac{T}{\omega}-\frac{U}{\omega}\sqrt{D},
\]
whose product is 1, the first is evidently greater than unity and the second less. It is readily seen that each of the two terms making up $y_n$ increases with the index $n$. Hence, whatever the index,
\[
y_n>y_{n-1},
\]
which proves, as we asserted above, that the indeterminate $y$ cannot take the same value twice in the part of the group in which $x$ is positive. We also see that $y$ must pass from negative to positive, for we plainly%
\endgroup\ifhmode\space\fi%
\begingroup%
\newcommand{\DEqLess}{\mathrel{\overset{=}{<}}}%
\PrintInfo{\DPage{456}{XXVIII}{436}\DHead{436}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}}%
\Folio{L0456}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0456}{436}}%
have $y_{-\infty}=-\infty$, $y_\infty=\infty$. To obtain the desired solution, in which $y_n$ has the smallest positive nonzero value, we must impose these two conditions:
\[
y_n>0,\quad y_{n-1}\DEqLess0.
\]
If we note that by the expressions for $x_n$, $y_n$, $t_n$, $u_n$ given above, we have the relation
\[
y_{n-1}=\frac{1}{\omega}(y_nT-(ax_n+by_n)U),
\]
then the second of these conditions takes the form
\[
(T-bU)y_n\leqq aUx_n.
\]
Since $T>U\sqrt{D}$, $b<\sqrt{D}$, and hence $T-bU>0$, the preceding inequality is equivalent to
\[
y_n\leqq\frac{aU}{T-bU}x_n.
\]
It follows that among the infinitely many representations forming the same group, all given by equations (6), there is always one that satisfies these three conditions:
\begin{equation*}
x>0,\quad y>0,\quad y\leqq\frac{aU}{T-bU}x.\tag*{(8)}
\end{equation*}

These inequalities were deduced from the definition of the particular solution we wished to distinguish from all the others in the same group. By that definition, the solution in question had to belong to the first of the two parts and correspond there to the least positive value of $y$. Conversely, every solution for which the preceding inequalities hold must be the one to which the preceding definition applies among all the solutions making up its full group. To prove this it suffices to retrace the arguments just given in reverse order. Thus Theorem II can be replaced by another theorem, stated as follows.

\begin{center}\textls{Theorem} III.\end{center}

Retaining the assumptions of Theorem II, suppose in addition that the coefficients and indeterminates of the form $ax^2+2bxy+cy^2$ satisfy conditions (7) and (8) and that all the other forms are subject to%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{457}{XXVIII}{437}\DHead{437}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}}%
\Folio{L0457}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0457}{437}}%
analogous conditions. Then I say that the number of distinct representations of the integer $\omega m$ obtainable by means of the given forms is given by the power $2^\mu$.

To make the applications of the preceding theorem easier, it is convenient to put the result on which it is based in geometrical form. Let $OX$, $OY$ be two rectangular axes for $x$ and $y$, directed in the sense of the positive coordinates, the first horizontally and the second vertically upwards. If the variables $x$ and $y$ in the equation
\[ax^2+2bxy+cy^2=\omega m\]
are considered continuous, the equation represents a hyperbola, and from conditions $a>0$, $b>0$, $c<0$ we easily deduce that the axis of $y$ separates the two infinite branches of the curve. If we call the first branch the one on which the abscissa $x$ is everywhere positive, the first of the two parts distinguished above corresponds to this branch. The geometrical interpretation of the result established above is therefore that among the infinitely many solutions forming the same full group, all of which are included in equations (6), there is exactly one represented by a point on the arc of the first branch intercepted by the axis $OX$ on one side and by the line whose equation is
\[y=\frac{aU}{T-bU}x;\]
with the further proviso that the solution corresponding to the lower endpoint of the arc must always be excluded.

\par\Needspace{6\baselineskip}%
\begin{center}\S.~5.\end{center}

One last preliminary question remains to be solved before we come to the true object of this memoir. The question is to assign all simultaneous values of the indeterminates $x$ and $y$ that, when substituted in a given form of determinant $D$, make the value of the form relatively prime to $D$ and also odd or oddly even, according as the form is properly or improperly primitive. We denote by $D_1$ the absolute value of $D$, and will begin by examining the case in which the given form belongs to the properly primitive order. This case is itself divided%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{458}{XXVIII}{438}\DHead{438}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}}%
\Folio{L0458}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0458}{438}}%
according as $D$ is even or odd. First let $D$ be odd. If the indeterminates $x$ and $y$ are put in the form
\[2D_1v+\alpha,\quad 2D_1w+\gamma,\]
where $v$, $w$ denote arbitrary positive or negative integers and $\alpha$, $\gamma$ are both taken from the sequence
\[0,\ \ 1,\ \ 2,\ \ \Ddots{3},\ \ 2D_1-1,\]
we evidently have
\[ax^2+2bxy+cy^2\equiv a\alpha^2+2b\alpha\gamma+c\gamma^2\Dmod{2D_1}.\]

Thus the question comes down to determining for which pairs $\alpha$, $\gamma$, or rather for how many of these pairs (for we need only know their number), the right-hand side is relatively prime to $2D_1$. First, we note that without any loss of generality we can assume one of the outer coefficients, say the first, $a$, to have no common divisor with $2D_1$. Indeed, if the given form does not satisfy this condition it can always be transformed into another that does. Let $a'x'^2+2b'x'y'+c'y'^2$ be the new form equivalent to the first, and let
\[x=px'+qy',\ \ y=rx'+sy',\ \ ps-qr=1\]
be the equations corresponding to the transformation. If now in the congruences
\[\alpha\equiv p\alpha'+q\gamma',\quad \gamma\equiv r\alpha'+s\gamma'\Dmod{2D_1}\]
the numbers $\alpha'$, $\gamma'$, each taken from the sequence
\[0,\ \ 1,\ \ 2,\ \ \Ddots{3},\ \ 2D_1-1,\]
are combined in every possible way and $\alpha$, $\gamma$ are determined so that they lie between the same limits, then to every pair $\alpha'$, $\gamma'$ there corresponds a pair $\alpha$, $\gamma$, and conversely, as we see by putting the preceding congruences in the form
\[\alpha'\equiv s\alpha-q\gamma,\quad \gamma'\equiv -r\alpha+p\gamma\Dmod{2D_1}.\]
From this, and from the obvious fact that
\[a\alpha^2+2b\alpha\gamma+c\gamma^2\equiv a'\alpha'^2+2b'\alpha'\gamma'+c'\gamma'^2\Dmod{2D_1},\]
we conclude that there are equally many pairs $\alpha$, $\gamma$ and $\alpha'$, $\gamma'$ for which the respective expressions
\[a\alpha^2+2b\alpha\gamma+c\gamma^2\quad\text{and}\quad a'\alpha'^2+2b'\alpha'\gamma'+c'\gamma'^2\]
are relatively prime to $2D_1$. This conclusion justifies the assertion made%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{459}{XXVIII}{439}\DHead{439}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}}%
\Folio{L0459}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0459}{439}}%
above, so we may regard $a$ as relatively prime to $2D_1$. Then for the trinomial
\[a\alpha^2+2b\alpha\gamma+c\gamma^2\]
to have no common divisor with $2D_1$, it is necessary and sufficient that the product
\[a(a\alpha^2+2b\alpha\gamma+c\gamma^2)=(a\alpha+b\gamma)^2-D\gamma^2\]
have the same property. Consequently, $a\alpha+b\gamma$ must be relatively prime to $2D_1$ when $\gamma$ is even, or $a\alpha+b\gamma$ must be even and relatively prime to $D_1$ when $\gamma$ is odd. Now for a fixed value of $\gamma$, the values of the expression $a\alpha+b\gamma$ obtained by putting successively
\[\alpha=0,\ \ 1,\ \ 2,\ \ \Ddots{3},\ \ 2D_1-1,\]
coincide, apart from multiples of $2D_1$, with the same sequence. Thus for even $\gamma$ it all comes down to finding how many terms of the preceding sequence are relatively prime to $2D_1$, and for odd $\gamma$, how many terms of the same sequence are both even and relatively prime to $D_1$. If $\varDelta$ denotes the number of positive integers not exceeding\DMark{*)}\PrintNote{L0459-1}{439}{\DMark{*)}\, I say not exceeding on purpose, so that the case $D_1=1$ is no exception.} $D_1$ that have no common divisor with $D$, the number of terms in question in either case is $\varDelta$. On the other hand, since $\gamma$ can take $2D_1$ distinct values, we see that the pairs $\alpha$, $\gamma$ giving
\[a\alpha^2+2b\alpha\gamma+c\gamma^2\]
a value relatively prime to $2D_1$ are $2D_1\varDelta$ in number. An entirely similar discussion applied to the case where $D$ is even shows that the number of pairs is then $4D_1\varDelta$.

Lastly let us consider the case where the given form
\[ax^2+2bxy+cy^2\]
belongs to the improperly primitive order. If we put
\[\tfrac{1}{2}a=a',\ \ \tfrac{1}{2}c=c'\]
and, as before,
\[x=2D_1v+\alpha,\ \ y=2D_1w+\gamma,\]
we have
\[a'x^2+bxy+c'y^2\equiv a'\alpha^2+b\alpha\gamma+c'\gamma^2\Dmod{2D_1},\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{460}{XXVIII}{440}\DHead{440}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}}%
\Folio{L0460}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0460}{440}}%
\noindent and the question is how many pairs $\alpha$, $\gamma$ give an odd right-hand side relatively prime to $D_1$. To proceed in the simplest way we will assume, as we may, that $a'$ has no common divisor with $2D_1$. Then we must distinguish the case $D\equiv1$ from the case $D\equiv5\Dmod{8}$. In the first of these two cases, since $b$ is odd, it follows from the equation
\[D=b^2-ac=b^2-4a'c',\]
that $c'$ is even, and in the second we likewise see that $c'$ is odd. We conclude that
\[a'\alpha^2+b\alpha\gamma+c'\gamma^2\]
cannot be odd in the first case unless of the numbers $\alpha$, $\gamma$ the first is odd and the second even, or in the second case unless of $\alpha$, $\gamma$ one is even and the other odd, or both are odd. To account for the other condition, under which
\[a'\alpha^2+b\alpha\gamma+c'\gamma^2\]
must be relatively prime to $D_1$, we note that this is the case if and only if the product
\[4a'(a'\alpha^2+b\alpha\gamma+c'\gamma^2)=(a\alpha+b\gamma)^2-D\gamma^2\]
has the same property. That being so, if we first assume $D\equiv1\Dmod{8}$, then, after assigning to $\gamma$ a fixed even value, we must set $\alpha$ equal to each term of the sequence
\[1,\ \ 3,\ \ 5,\ \ \Ddots{3},\ \ 2D_1-1,\]
and see how many times $a\alpha+b\gamma$ or, equivalently, the remainder of this expression with respect to the divisor $D_1$, is relatively prime to $D_1$. Now it is easy to see that the remainders for $a\alpha+b\gamma$ are, aside from order,
\[0,\ \ 1,\ \ 2,\ \ \Ddots{3},\ \ D_1-1;\]
We conclude that to every value of $\gamma$ there correspond $\varDelta$ odd values of $\alpha$ such that
\[a'\alpha^2+b\alpha\gamma+c'\gamma^2\]
is odd and relatively prime to $D$. Since $\gamma$ can itself take $D_1$ distinct values, it follows that the number of pairs $\alpha$, $\gamma$ giving the expression
\[\tfrac{1}{2}(a\alpha^2+2b\alpha\gamma+c\gamma^2)\]
an odd value relatively prime to $D$ is $D_1\varDelta$. If we now consider%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{461}{XXVIII}{441}\DHead{441}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}\DSig{G. Lejeune Dirichlet’s Works.}{56}}%
\Folio{L0461}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0461}{441}}%
the second case, where $D\equiv5\Dmod{8}$, we find, as in the preceding case, that for every even value of $\gamma$ the number of admissible values of $\alpha$ equals $\varDelta$, since for even $\gamma$, $\alpha$ must be odd. This changes when the fixed value assigned to $\gamma$ is odd, since $\alpha$ can then be even or odd. In the latter case we must set $\alpha$ in the expression $a\alpha+b\gamma$ equal to each of the numbers
\[0,\ \ 1,\ \ 2,\ \ \Ddots{3},\ \ 2D_1-1.\]
The values of $a\alpha+b\gamma$ corresponding to these numbers, reduced by the multiples of $D_1$ that they contain, evidently coincide with the sequence
\[0,\ \ 1,\ \ 2,\ \ \Ddots{3},\ \ D_1-1,\]
where each term of the sequence is taken twice. Thus the admissible values of $\alpha$ for a given odd value of $\gamma$ are always $2\varDelta$ in number. If we now note that of the values
\[0,\ \ 1,\ \ 2,\ \ \Ddots{3},\ \ 2D_1-1\]
that $\gamma$ can take, $D_1$ are even and as many are odd, we see that in the case $D\equiv5\Dmod{8}$ the number of pairs $\alpha$, $\gamma$ that make the trinomial
\[\tfrac{1}{2}(a\alpha^2+2b\alpha\gamma+c\gamma^2)\]
odd and relatively prime to $D$ is $3D_1\varDelta$.

Let us summarize the results established in this section. Denote the absolute value of the determinant $D$ by $D_1$ and let $\varDelta$ denote the number of terms of the sequence
\[1,\ \ 2,\ \ \Ddots{3},\ \ D_1\]
that have no common divisor with $D_1$. The simultaneous values of $x$ and $y$ that make any form of this determinant, or half of the form if it belongs to the improperly primitive order, odd and relatively prime to $D$ can always be distributed into systems of the form
\[x=2D_1v+\alpha,\quad y=2D_1w+\gamma,\]
where $v$ and $w$ denote indeterminate positive or negative integers, while $\alpha$ and $\gamma$ are both included in the sequence
\[0,\ \ 1,\ \ 2,\ \ \Ddots{3},\ \ 2D_1-1;\]
As for the number of systems with the stated property, for a properly primitive form it is $2D_1\varDelta$ or $4D_1\varDelta$ according as%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{462}{XXVIII}{442}\DHead{442}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}}%
\Folio{L0462}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0462}{442}}%
$D$ is odd or even, and for an improperly primitive form it is $D_1\varDelta$ or $3D_1\varDelta$ according as $D\equiv1$ or $D\equiv5\Dmod{8}$.

We will conclude the preliminaries by proving the following lemma. “Let $K=kk'k''\Ddots{3}$ be the product of the distinct positive odd primes $k$, $k'$, $k''$, \Ddots{3}, and let $L$ denote any integer dividing $K$. Also put $\theta=\pm1$, $\eta=\pm1$, the ambiguous signs being arbitrary and independent of one another. Then I say that the expression
\[\Dsum\theta^{\frac{1}{2}(n-1)}\eta^{\frac{1}{8}(n^2-1)}\Dleg{n}{L},\]
where the sum sign extends over all integers $n$ relatively prime to $2K$ from $n=1$ to $n=8K-1$, always equals zero unless $\theta=1$, $\eta=1$ and $L=1$ all hold at once.”

Let $a$ denote any one of the numbers $1$, $2$, \Ddots{3}, $k-1$, let $a'$ denote any one of the numbers $1$, $2$, \Ddots{3}, $k'-1$, and so on. Let $b$ also be any one of the numbers $1$, $3$, $5$, $7$. We then readily see that all the values $n$ must take in the preceding sum are obtained by determining, for each combination $a$, $a'$, \Ddots{3}; $b$, the number $n$ less than $8K$ that satisfies the simultaneous congruences
\[n\equiv a\Dmod{k},\quad n\equiv a'\Dmod{k'},\quad\Ddots{3},\quad n\equiv b\Dmod{8}.\]
From these congruences we conclude that
\[\Dleg{n}{k}=\Dleg{a}{k},\quad\Dleg{n}{k'}=\Dleg{a'}{k'},\quad\Ddots{3},\quad\theta^{\frac{1}{2}(n-1)}=\theta^{\frac{1}{2}(b-1)},\quad\eta^{\frac{1}{8}(n^2-1)}=\eta^{\frac{1}{8}(b^2-1)}.\]

If we now denote those of the primes $k$, $k'$, \Ddots{3} occurring in $L$ by $k_0$, $k'_0$, \Ddots{3}, and the others by $k_1$, $k'_1$, \Ddots{3}, the sum in the lemma
\[\Dsum\theta^{\frac{1}{2}(n-1)}\eta^{\frac{1}{8}(n^2-1)}\Dleg{n}{L}\quad\text{or}\quad\Dsum\theta^{\frac{1}{2}(n-1)}\eta^{\frac{1}{8}(n^2-1)}\Dleg{n}{k_0}\Dleg{n}{k'_0}\Ddots{3},\]
is expressed by the product\DMark{*)}\PrintNote{L0462-1}{442}{\DMark{*)}\, The individual factors of the product are given in the original text. For clarity I added the formula and accordingly made a few further changes.\quad K.}:
\begin{gather*}
(k_1-1)(k'_1-1)\Ddots{3}\Dsum\limits_{a}\Dleg{a}{k_0}\Dsum\limits_{a'}\Dleg{a'}{k'_0}\Ddots{3}\Dsum\limits_{b}\theta^{\frac{1}{2}(b-1)}\eta^{\frac{1}{8}(b^2-1)}\\
\scriptstyle(a=1,\,2,\,\Ddots{3},\,k_0-1;\quad a'=1,\,2,\,\Ddots{3},\,k'_0-1;\quad\Ddots{3};\quad b=1,\,3,\,5,\,7)
\end{gather*}
whose factors
\[\Dsum\limits_{a}\Dleg{a}{k_0},\quad\Dsum\limits_{a'}\Dleg{a'}{k'_0},\quad\Ddots{3}\]
evidently vanish. Since we also have
\[\Dsum\limits_{b}\theta^{\frac{1}{2}(b-1)}\eta^{\frac{1}{8}(b^2-1)}=0\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{463}{XXVIII}{443}\DHead{443}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}\DSig{}{56\textsuperscript{*}}}%
\Folio{L0463}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0463}{443}}%
\noindent in the three cases $\theta=1$, $\eta=-1$; $\theta=-1$, $\eta=1$; $\theta=-1$, $\eta=-1$, it follows that the expression
\[\Dsum\theta^{\frac{1}{2}(n-1)}\eta^{\frac{1}{8}(n^2-1)}\Dleg{n}{L}\]
always vanishes unless $\theta=1$, $\eta=1$ and $L=1$ all hold at once. This is what was to be proved.

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 6.
\end{center}

Turning now to the questions indicated in the preamble of this memoir, we retain the notation used in \S\S. 3, 4 and 5. We therefore put
\begin{equation*}
D=PS^2,\quad\text{or}\quad D=2PS^2,\tag*{(1)}
\end{equation*}
where $S^2$ is again the greatest square dividing $D$, and
\begin{equation*}
P=pp'p''\Ddots{3},\tag*{(2)}
\end{equation*}
with $p$, $p'$, $p''$, \Ddots{3} positive or negative odd primes, all different from one another. We also put
\begin{equation*}
R=rr'r''\Ddots{3},\tag*{(3)}
\end{equation*}
where, as above, $r$, $r'$, $r''$, \Ddots{3} denote the distinct odd prime factors contained in $S$ but not in $P$. Let $q$ be any positive odd prime contained in neither $P$ nor $R$, and decompose each of these products arbitrarily into two factors, allowing one of the factors to equal unity. That is, write the two equations
\begin{equation*}
P=P_1P_2,\quad R=R_1R_2.\tag*{(4)}
\end{equation*}
Finally, put
\begin{equation*}
\delta=\pm1,\quad\varepsilon=\pm1,\quad\theta=\pm1,\quad\eta=\pm1,\tag*{(5)}
\end{equation*}
the signs being arbitrary and independent of one another. Then, with $s$ denoting a positive continuous variable required to remain greater than unity, we have by expansion into a series, taking account of equations (2) and (3) of \S. 2,
\[\frac{1}{1-\theta^{\frac{1}{2}(q-1)}\eta^{\frac{1}{8}(q^2-1)}\Dleg{q}{P_2R_1}\frac{1}{q^s}}=1+\Dcdots{3}+\theta^{\frac{1}{2}(q^l-1)}\eta^{\frac{1}{8}(q^{2l}-1)}\Dleg{q^l}{P_2R_1}\frac{1}{(q^l)^s}+\Dcdots{3},\]
where for brevity only the general term has been written on the right, and in it $l$ is to take in turn all integer values from $l=0$ to $l=\infty$.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{464}{XXVIII}{444}\DHead{444}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}}%
\Folio{L0464}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0464}{444}}%
Suppose now that in the preceding equation we take for $q$ all possible values, that is, all positive odd primes not dividing $D$, and that we form the product of all these equations. The product of the right-hand sides forms a series whose law is easily recognized, if we recall the known theorem that a composite number can result from multiplication of prime factors in only one way, and continue to take account of the theorems cited from \S. 2. We thus obtain the equation
\begin{equation*}
\Dprod\frac{1}{1-\theta^{\frac{1}{2}(q-1)}\eta^{\frac{1}{8}(q^2-1)}\Dleg{q}{P_2R_1}\frac{1}{q^s}}=\Dsum\theta^{\frac{1}{2}(n-1)}\eta^{\frac{1}{8}(n^2-1)}\Dleg{n}{P_2R_1}\frac{1}{n^s},\tag*{(6)}
\end{equation*}
where the product sign $\Dprod$ refers to all values of $q$ previously defined, and the sum sign extends over all integers from $n=1$ to $n=\infty$ that satisfy the two conditions of being odd and relatively prime to $D$, or more simply that are relatively prime to $2D$.

Before going further, we ought to show why the assumption above that $s>1$ is necessary. It is easily understood when we note that the sum of the preceding series is independent of the arrangement of its terms only if $s>1$, and that likewise the value of the product is independent of the order of its factors only when the same condition is satisfied. There seems all the less need to go into further detail here since I have already discussed this point at length in the proof of the theorem on arithmetic progressions cited above, which rests on an equation of the same kind but more general than the preceding one.

If in equation (6) we replace $\theta$, $\eta$ respectively by $\delta\theta$, $\varepsilon\eta$ and at the same time change $P_2$ to $P_1$, it becomes
\begin{equation*}
\Dprod\frac{1}{1-(\delta\theta)^{\frac{1}{2}(q-1)}(\varepsilon\eta)^{\frac{1}{8}(q^2-1)}\Dleg{q}{P_1R_1}\frac{1}{q^s}}=\Dsum(\delta\theta)^{\frac{1}{2}(n-1)}(\varepsilon\eta)^{\frac{1}{8}(n^2-1)}\Dleg{n}{P_1R_1}\frac{1}{n^s}.\tag*{(7)}
\end{equation*}
Likewise, on putting $\theta=1$, $\eta=1$, $P_2=1$, $R_1=1$ and replacing $s$ by $2s$ in it, we obtain
\begin{equation*}
\Dprod\frac{1}{1-\frac{1}{q^{2s}}}=\Dsum\frac{1}{n^{2s}},\tag*{(8)}
\end{equation*}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{465}{XXVIII}{445}\DHead{445}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}}%
\Folio{L0465}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0465}{445}}%
\noindent with the product and sum signs still extending over the values of $q$ and $n$ previously defined. If the product of equations (6) and (7) is divided by equation (8), the general factor on the left is
\[\frac{\left(1+\frac{1}{q^s}\right)\left(1-\frac{1}{q^s}\right)}{\left(1-(\delta\theta)^{\frac{1}{2}(q-1)}(\varepsilon\eta)^{\frac{1}{8}(q^2-1)}\Dleg{q}{P_1R_1}\frac{1}{q^s}\right)\left(1-\theta^{\frac{1}{2}(q-1)}\eta^{\frac{1}{8}(q^2-1)}\Dleg{q}{P_2R_1}\frac{1}{q^s}\right)}.\]
Since the numerator of this fraction is evidently equivalent to
\[\left(1+\theta^{\frac{1}{2}(q-1)}\eta^{\frac{1}{8}(q^2-1)}\Dleg{q}{P_2R_1}\frac{1}{q^s}\right)\left(1-\theta^{\frac{1}{2}(q-1)}\eta^{\frac{1}{8}(q^2-1)}\Dleg{q}{P_2R_1}\frac{1}{q^s}\right),\]
the fraction can be put in the simpler form
\[\frac{1+\theta^{\frac{1}{2}(q-1)}\eta^{\frac{1}{8}(q^2-1)}\Dleg{q}{P_2R_1}\frac{1}{q^s}}{1-(\delta\theta)^{\frac{1}{2}(q-1)}(\varepsilon\eta)^{\frac{1}{8}(q^2-1)}\Dleg{q}{P_1R_1}\frac{1}{q^s}}.\]
The preceding expression presents two distinct cases, according as
\[\delta^{\frac{1}{2}(q-1)}\varepsilon^{\frac{1}{8}(q^2-1)}\Dleg{q}{P_1P_2}=\delta^{\frac{1}{2}(q-1)}\varepsilon^{\frac{1}{8}(q^2-1)}\Dleg{q}{P}=-1\quad\text{or}\quad+1.\]
In the first of these cases it equals unity and can be omitted from the product. In the second it can be given the form
\[\frac{1+\theta^{\frac{1}{2}(q-1)}\eta^{\frac{1}{8}(q^2-1)}\Dleg{q}{P_2R_1}\frac{1}{q^s}}{1-\theta^{\frac{1}{2}(q-1)}\eta^{\frac{1}{8}(q^2-1)}\Dleg{q}{P_2R_1}\frac{1}{q^s}}.\]
The two signs in each of the values $\delta=\pm1$, $\varepsilon=\pm1$ occurring in equation (7) have been entirely arbitrary until now. From now on we assume that, according to the four cases distinguished in \S\S. 3 and 4 for the determinant $D$, namely
\[D=PS^2,\quad P\equiv1\quad\text{or}\quad3\Dmod{4};\quad D=2PS^2,\quad P\equiv1\quad\text{or}\quad3\Dmod{4},\]
the signs are respectively
\begin{equation*}
\delta=1,\quad\varepsilon=1;\quad\delta=-1,\quad\varepsilon=1;\quad\delta=1,\quad\varepsilon=-1;\quad\delta=-1,\quad\varepsilon=-1.\tag*{(9)}
\end{equation*}
The condition
\[\delta^{\frac{1}{2}(q-1)}\varepsilon^{\frac{1}{8}(q^2-1)}\Dleg{q}{P}=1\]
then coincides with the one of the four conditions (2) of \S. 4 that corresponds to each of the preceding cases. Accordingly, denoting the positive primes $q$%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{466}{XXVIII}{446}\DHead{446}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}}%
\Folio{L0466}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0466}{446}}%
that are odd, do not divide $D$, and satisfy this condition by $f$, this letter has the same meaning as in \S. 4. That is, we have
\begin{equation*}
\delta^{\frac{1}{2}(f-1)}\varepsilon^{\frac{1}{8}(f^2-1)}\Dleg{f}{P}=1,\tag*{(10)}
\end{equation*}
and the left-hand side of the equation whose origin was indicated above is
\[\Dprod\frac{1+\theta^{\frac{1}{2}(f-1)}\eta^{\frac{1}{8}(f^2-1)}\Dleg{f}{P_2R_1}\frac{1}{f^s}}{1-\theta^{\frac{1}{2}(f-1)}\eta^{\frac{1}{8}(f^2-1)}\Dleg{f}{P_2R_1}\frac{1}{f^s}},\]
the sign $\Dprod$ extending over all values of $f$. By means of the equation
\[\frac{1+z}{1-z}=1+2z+2z^2+2z^3+\Dcdots{3}\]
and taking account of equations (2) and (3) of \S. 2, the general factor of the preceding product may be expanded in a series whose $(l+1)$\textsuperscript{th} term is
\[2\theta^{\frac{1}{2}(f^l-1)}\eta^{\frac{1}{8}(f^{2l}-1)}\Dleg{f^l}{P_2R_1}\frac{1}{(f^l)^s}.\]
The first term, corresponding to $l=0$, is an exception to this law and has value unity. It follows readily from this, again taking account of the equations cited from \S. 2, that the preceding product can itself take the form of a series with general term
\[\theta^{\frac{1}{2}(m-1)}\eta^{\frac{1}{8}(m^2-1)}\Dleg{m}{P_2R_1}\frac{2^\mu}{m^s},\]
where $m$ in general denotes all positive odd integers relatively prime to $D$ whose prime divisors $f$ all satisfy condition (10), and where $\mu$ denotes, as in \S. 4, the number of distinct prime divisors of $m$, with the divisor 1 excluded. Note that the term corresponding to $m=1$ is no exception to the general law, the preceding expression reducing to unity in this case. We thus have the equation
\begin{equation*}
\left\{\begin{array}{c}
\displaystyle\Dsum\frac{1}{n^{2s}}\cdot\Dsum\theta^{\frac{1}{2}(m-1)}\eta^{\frac{1}{8}(m^2-1)}\Dleg{m}{P_2R_1}\frac{2^\mu}{m^s}\\[2ex]
\displaystyle{}=\Dsum(\delta\theta)^{\frac{1}{2}(n-1)}(\varepsilon\eta)^{\frac{1}{8}(n^2-1)}\Dleg{n}{P_1R_1}\frac{1}{n^s}\cdot\Dsum\theta^{\frac{1}{2}(n-1)}\eta^{\frac{1}{8}(n^2-1)}\Dleg{n}{P_2R_1}\frac{1}{n^s},
\end{array}\right.\tag*{(11)}
\end{equation*}
in which the summations are to be extended over all integers $n$ or $m$ previously defined. Recall that the values $\delta=\pm1$, $\varepsilon=\pm1$ are fixed by conditions (9), whereas the signs in equations $\theta=\pm1$, $\eta=\pm1$ remain arbitrary.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{467}{XXVIII}{447}\DHead{447}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}}%
\Folio{L0467}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0467}{447}}%
On putting $\theta=1$, $\eta=1$, $P_2=1$, $R_1=1$, and hence $P_1=P$, the preceding equation becomes
\begin{equation*}\tag*{(12)}
\Dsum\frac{1}{n^{2s}}\cdot\Dsum\frac{2^\mu}{m^s}=\Dsum\frac{1}{n^s}\cdot\Dsum\delta^{\frac{1}{2}(n-1)}\,\varepsilon^{\frac{1}{8}(n^2-1)}\Dleg{n}{P}\frac{1}{n^s}.
\end{equation*}
This particular equation will serve to determine the number of distinct forms corresponding to an arbitrary positive or negative determinant. In this investigation we must treat the cases of positive $D$ and negative $D$ separately, and subdivide each again according as the forms are properly or improperly primitive. As the analysis of these four cases nevertheless has a part in common, it will be convenient, to avoid presenting the same considerations twice, to deal first with that part of the discussion. Its object is to see what form the right-hand side of equation (12) takes if we put $s=1+\varrho$ and consider the positive variable $\varrho$ as becoming smaller than any given quantity.

To begin the examination with the first of the two factors on the right, let $e$, $e'$, $e''$, \Ddots{3} be those of the numbers
\[
1,\quad 2,\quad 3,\quad \Ddots{3},\quad 2D_1-1
\]
that have no common divisor with $2D_1$. We can then clearly decompose the sum $\Dsum\frac{1}{n^{1+\varrho}}$, where $n$ is to take only positive values relatively prime to $2D_1$, into as many partial sums of the form
\[
\frac{1}{e^{1+\varrho}}+\frac{1}{(2D_1+e)^{1+\varrho}}+\frac{1}{(4D_1+e)^{1+\varrho}}+\Dcdots{3}
\]
as there are terms in the sequence $e$, $e'$, $e''$, \Ddots{3} On the other hand, it easily follows from the result obtained above for series (1) of \S.~1 that each of these partial sums takes the form $\frac{1}{2D_1}\cdot\frac{1}{\varrho}$. Moreover, the number of these partial sums, or equivalently the number of terms $e$, $e'$, $e''$, \Ddots{3}, is clearly $\varDelta$ or $2\varDelta$ according as $D$ is odd or even, the letter $\varDelta$ having the same meaning as in \S.~5. We thus have in the two cases
\begin{equation*}\tag*{(13)}
\Dsum\frac{1}{n^{1+\varrho}}=\frac{\varDelta}{2D_1}\cdot\frac{1}{\varrho},\qquad\text{or}\qquad\Dsum\frac{1}{n^{1+\varrho}}=\frac{\varDelta}{D_1}\cdot\frac{1}{\varrho},
\end{equation*}
the variable $\varrho$ still being assumed infinitely small. If we consider%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{468}{XXVIII}{448}\DHead{448}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}}%
\Folio{L0468}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0468}{448}}%
next the other factor on the right, it is easy to see that this factor is a special case of the series dealt with in the third lemma of \S.~1. To obtain it from the general series of that lemma, we suppose
\[
c_n=\delta^{\frac{1}{2}(n-1)}\,\varepsilon^{\frac{1}{8}(n^2-1)}\Dleg{n}{P},\quad\text{or}\quad c_n=0,
\]
according as $n$ is or is not relatively prime to $2D_1$. The lemma assumes two conditions, 1\textsuperscript{st}. that $c_n$ is a periodic function of the index $n$, and 2\textsuperscript{nd}. that the sum of the terms making up a period is zero. It is easy to verify that both conditions hold. The first is evident. To see that the second also holds, it suffices to use the lemma at the end of \S.~5 and observe that we cannot simultaneously have $\delta=1$, $\varepsilon=1$, $P=\pm1$. Indeed, it follows from conditions (9) that these equations are compatible only when $P=1$. They then refer to the case we have excluded, where the determinant is a positive square. It follows that the sum
\[
\Dsum\delta^{\frac{1}{2}(n-1)}\,\varepsilon^{\frac{1}{8}(n^2-1)}\Dleg{n}{P}\frac{1}{n^{1+\varrho}},
\]
when we let the positive variable become infinitely small, converges to a finite limit given by
\begin{equation*}\tag*{(14)}
\Dsum\delta^{\frac{1}{2}(n-1)}\,\varepsilon^{\frac{1}{8}(n^2-1)}\Dleg{n}{P}\frac{1}{n},
\end{equation*}
in which the values of $n$ must be taken in their natural order, that is, so as to form an increasing sequence.

I. Returning now to equation (12), let us first consider the case where $D$ is negative, so that $D=-D_1$. Let
\begin{equation*}\tag*{(15)}
ax^2+2bxy+cy^2,\quad a'x^2+2b'xy+c'y^2,\quad \Ddots{3}
\end{equation*}
be the distinct properly primitive forms of determinant $D$, whose number I denote by $h$. We then have the equality
\begin{equation*}\tag*{(16)}
\Dsum\frac{2^{\mu+1}}{m^s}=\Dsum\frac{1}{(ax^2+2bxy+cy^2)^s}+\Dsum\frac{1}{(a'x^2+2b'xy+c'y^2)^s}+\Dcdots{3},
\end{equation*}
where the right-hand side contains as many terms as there are forms (15), and where the double summation in each term is to be extended to all pairs of integer values of $x$ and $y$ between $-\infty$ and $\infty$ that satisfy%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{469}{XXVIII}{449}\DHead{449}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}\DSig{G. Lejeune Dirichlet’s Works.}{57}}%
\Folio{L0469}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0469}{449}}%
the two conditions of having no common divisor and giving a value relatively prime to $2D$ when substituted into the form. This follows 1\textsuperscript{st}. because each of the integers $m$ on the left can, by Theorem I of \S.~4, be represented in the indicated manner by the forms (15) taken together exactly $2^{\mu+1}$ times, and 2\textsuperscript{nd}. because conversely every value relatively prime to $2D$ that any of forms (15) can take when $x$ and $y$ are assigned values without a common divisor coincides, by the known results recalled at the beginning of that section, with one of the integers denoted by $m$. If we now substitute the expression for $\Dsum\frac{2^{\mu+1}}{m^s}$ given by the preceding equation into equation (12), we obtain
\begin{gather*}
\Dsum\frac{1}{n^{2s}}\cdot\Dsum\frac{1}{(ax^2+2bxy+cy^2)^s}+\Dsum\frac{1}{n^{2s}}\cdot\Dsum\frac{1}{(a'x^2+2b'xy+c'y^2)^s}+\Dcdots{3}\\
=2\Dsum\frac{1}{n^s}\cdot\Dsum\delta^{\frac{1}{2}(n-1)}\,\varepsilon^{\frac{1}{8}(n^2-1)}\Dleg{n}{P}\frac{1}{n^s}.
\end{gather*}

Each term on the left can readily be put in a simpler form. The first term is clearly equivalent to the expression
\[
\Dsum'\frac{1}{(ax^2+2bxy+cy^2)^s},
\]
where the simultaneous values of $x$ and $y$ in the double sum are now subject only to the single condition of making the trinomial into which they are substituted odd and relatively prime to $D$. Giving this meaning to the sign $\Dsum'$, we have
\begin{equation*}\tag*{(17)}
\left\{\begin{aligned}
&\Dsum'\frac{1}{(ax^2+2bxy+cy^2)^s}+\Dsum'\frac{1}{(a'x^2+2b'xy+c'y^2)^s}+\Dcdots{3}\\
&\qquad\qquad=2\Dsum\frac{1}{n^s}\cdot\Dsum\delta^{\frac{1}{2}(n-1)}\,\varepsilon^{\frac{1}{8}(n^2-1)}\Dleg{n}{P}\frac{1}{n^s}.
\end{aligned}\right.
\end{equation*}
We must now put $s=1+\varrho$, still regarding the positive variable $\varrho$ as infinitely small, and see what the different terms on the left become under this assumption. According to the results established in \S.~5, the simultaneous values to be assigned to $x$ and $y$ in each of these double sums, in the first for example, can be distributed into systems of the form
\begin{equation*}\tag*{(18)}
x=2D_1v+\alpha,\quad y=2D_1w+\gamma,
\end{equation*}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{470}{XXVIII}{450}\DHead{450}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}}%
\Folio{L0470}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0470}{450}}%
\noindent so the sum in question can be decomposed into as many partial sums as there are such systems, each partial sum having the form
\[
\Dsum\frac{1}{(ax^2+2bxy+cy^2)^{1+\varrho}},
\]
where we substitute the preceding expressions for $x$ and $y$ and then sum over the integers $v$ and $w$ from $-\infty$ to $\infty$. To obtain this partial sum, we will seek the integer giving the number of times the trinomial $ax^2+2bxy+cy^2$ in this sum has a value not exceeding an arbitrary positive quantity $\sigma$. The latter question is evidently equivalent to asking how many points lie inside or on the boundary of the ellipse determined by the equation
\[
ax^2+2bxy+cy^2=\sigma,
\]
whose coordinates $x$ and $y$ are of the form (18). If we observe that the area of this ellipse is
\[
\frac{\pi}{\sqrt{(ac-b^2)}}\,\sigma=\frac{\pi}{\sqrt{D_1}}\,\sigma,
\]
where $\pi$ has its usual meaning, we conclude at once from the second lemma of \S.~1\DMark{*)}\PrintNote{L0470-1}{450}{\DMark{*)}\, It is evident from the nature of the lemma that points on the boundary of the curve may be considered interior or exterior at will. It follows that we may also count some of these points among the interior points and others among the exterior points, as we shall do below when we deal with positive determinants.} that the number to be determined can be put in the form
\[
\frac{\pi}{4\sqrt{D_1^5}}\,\sigma+\sigma^\delta\,\psi(\sigma)
\]
the constant exponent $\delta$ having any value between $\frac{1}{2}$ and 1, and the function $\psi(\sigma)$ remaining bounded however large the variable $\sigma$ may be. From this and the first theorem of the section just cited, it follows that the partial sum under consideration has the value
\[
\frac{\pi}{4\sqrt{D_1^5}}\cdot\frac{1}{\varrho},
\]
from which we conclude, considering that according to \S.~5 the number of systems (18), and consequently of partial sums into which the sum
\[
\Dsum'\frac{1}{(ax^2+2bxy+cy^2)^{1+\varrho}}
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{471}{XXVIII}{451}\DHead{451}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}\DSig{}{57\textsuperscript{*}}}%
\Folio{L0471}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0471}{451}}%
\noindent has been divided, is $2D_1\varDelta$ or $4D_1\varDelta$ according as $D$ is odd or even, that in these two cases the preceding sum equals
\[
\frac{\pi\varDelta}{2\sqrt{D_1^3}}\cdot\frac{1}{\varrho}\qquad\text{or}\qquad\frac{\pi\varDelta}{\sqrt{D_1^3}}\cdot\frac{1}{\varrho}.
\]
Since this result contains nothing particular to the form $ax^2+2bxy+cy^2$ and involves only the determinant common to all forms (15), we see that the left-hand side of equation (17), still supposing $\varrho$ infinitely small and distinguishing the cases of odd $D$ and even $D$, is
\[
\frac{h\pi\varDelta}{2\sqrt{D_1^3}}\cdot\frac{1}{\varrho}\qquad\text{or}\qquad\frac{h\pi\varDelta}{\sqrt{D_1^3}}\cdot\frac{1}{\varrho}.
\]
By means of these expressions and results (13) and (14) established above, equation (17) becomes, for an infinitely small value of $\varrho$, the following remarkable equation in which the cases of even and odd $D$ are brought together:
\begin{equation*}\tag*{(19)}
h=\frac{2}{\pi}\sqrt{D}\,\Dsum\delta^{\frac{1}{2}(n-1)}\,\varepsilon^{\frac{1}{8}(n^2-1)}\Dleg{n}{P}\frac{1}{n}.
\end{equation*}
There is one exception to this equation, occurring when $D$ is $-1$, which results from the exception to Theorem I of \S.~4 in the same case. To restore accuracy in this exceptional case, the right-hand side must be doubled, as follows from the preceding analysis and as may also be verified \textit{a posteriori}. In fact, in this case we have $h=1$, $D_1=1$, $\delta=-1$, $\varepsilon=1$, $P=-1$. Thus the equation, modified as just described, becomes
\[
1=\frac{4}{\pi}\left(1-\frac{1}{3}+\frac{1}{5}-\frac{1}{7}+\Dcdots{3}\right),
\]
which is correct by the known series of \textsc{Leibniz}.

II. The determinant $D$ is still negative and satisfies $D\equiv1\Dmod{4}$. Assume the forms (15) are those of the improperly primitive order. With this assumption we have $\delta=1$, $\varepsilon=1$, and equality (16) must be replaced by
\[
\Dsum\frac{2^{\mu+1}}{(2m)^s}=\Dsum\frac{1}{(ax^2+2bxy+cy^2)^s}+\Dsum\frac{1}{(a'x^2+2b'xy+c'y^2)^s}+\Dcdots{3},
\]
where the double summation in each term extends over all simultaneous values of $x$ and $y$ that have no common divisor and that make half the form in that term relatively prime to $2D$. Substituting the%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{472}{XXVIII}{452}\DHead{452}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}}%
\Folio{L0472}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0472}{452}}%
preceding expression into equation (12) gives
\begin{gather*}
\Dsum\frac{1}{n^{2s}}\cdot\Dsum\frac{1}{(ax^2+2bxy+cy^2)^s}+\Dsum\frac{1}{n^{2s}}\cdot\Dsum\frac{1}{(a'x^2+2b'xy+c'y^2)^s}+\Dcdots{3}\\
=2^{1-s}\Dsum\frac{1}{n^s}\cdot\Dsum\Dleg{n}{P}\frac{1}{n^s},
\end{gather*}
from which, as in the case already examined, we pass to the equation
\begin{equation*}\tag*{(20)}
\left\{\begin{gathered}
\Dsum\nolimits'\frac{1}{(ax^2+2bxy+cy^2)^s}+\Dsum\nolimits'\frac{1}{(a'x^2+2b'xy+c'y^2)^s}+\Dcdots{3}\\
=2^{1-s}\Dsum\frac{1}{n^s}\cdot\Dsum\Dleg{n}{P}\frac{1}{n^s},
\end{gathered}\right.
\end{equation*}
the sign $\Dsum\nolimits'$ indicating that in the double summation half of the quadratic form is only to take values relatively prime to $2D$. Now put $s=1+\varrho$, with $\varrho$ still an infinitely small positive variable. The solution is completed as in the case already treated, if we recall that, by what was proved in \S.~5, the number of systems of the form
\[x=2D_1v+\alpha,\quad y=2D_1w+\gamma,\]
that make half an improperly primitive form of determinant $D$ relatively prime to $2D$ is $D_1\varDelta$ or $3D_1\varDelta$ according as $D\equiv1$ or $D\equiv5\Dmod{8}$. We thus find for the number $h$ of improperly primitive forms:
\begin{equation*}\tag*{(21)}
\left\{\begin{aligned}
h&=\phantom{\frac{1}{3}\,}\frac{2}{\pi}\sqrt{D_1}\,\Dsum\Dleg{n}{P}\frac{1}{n}, &\qquad& D\equiv1\Dmod{8},\\
h&=\frac{1}{3}\,\frac{2}{\pi}\sqrt{D_1}\,\Dsum\Dleg{n}{P}\frac{1}{n}, && D\equiv5\Dmod{8}.
\end{aligned}\right.
\end{equation*}
It must be added that the second of these equations fails when $D=-3$, as follows from the exception to Theorem I of \S.~4 in the same case. To restore accuracy the right-hand side must be tripled.

III. We pass now to the case of positive determinants, that is, where $D=D_1$. First we will assume that the distinct forms (15) belong to the properly primitive order and that each satisfies conditions (7) of \S.~4. By Theorem III of \S.~4 we then have
\[\Dsum\frac{2^\mu}{m^s}=\Dsum\frac{1}{(ax^2+2bxy+cy^2)^s}+\Dsum\frac{1}{(a'x^2+2b'xy+c'y^2)^s}+\Dcdots{3},\]
where the double summation in each term on the right is to extend%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{473}{XXVIII}{453}\DHead{453}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}}%
\Folio{L0473}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0473}{453}}%
over all pairs of simultaneous relatively prime values of $x$ and $y$ that give a value relatively prime to $2D$ when substituted into the trinomial and in addition satisfy inequalities (8) of the section cited for the first term, or analogous inequalities for all the other terms.

Since the numbers that can be represented by a form of positive determinant may be positive or negative, it at first appears necessary to add the condition that the indeterminates be chosen to give the quadratic form a positive value. But this condition is easily seen to be already implicit in those above. Indeed, since $a$, $b$, $x$ and $y$ are positive, the condition
\[x\geqq\frac{T-bU}{aU}\,y\]
evidently implies
\[ax^2+2bxy+cy^2\geqq\frac{y^2}{aU^2}\,(T^2-(b^2-ac)\,U^2)=\frac{y^2}{aU^2}.\]
Substituting the preceding expression for $\Dsum\frac{2^\mu}{m^s}$ into equation (12), we obtain
\begin{gather*}
\Dsum\frac{1}{n^{2s}}\cdot\Dsum\frac{1}{(ax^2+2bxy+cy^2)^s}+\Dsum\frac{1}{n^{2s}}\cdot\Dsum\frac{1}{(a'x^2+2b'xy+c'y^2)^s}+\Dcdots{3}\\
=\Dsum\frac{1}{n^s}\cdot\Dsum\delta^{\frac{1}{2}(n-1)}\,\varepsilon^{\frac{1}{8}(n^2-1)}\Dleg{n}{P}\frac{1}{n^s}.
\end{gather*}
It is readily seen that the product
\[\Dsum\frac{1}{n^s}\cdot\Dsum\frac{1}{(ax^2+2bxy+cy^2)^s}\]
can be put in the simpler form
\[\Dsum\nolimits'\frac{1}{(ax^2+2bxy+cy^2)^s},\]
where the double summation is assumed to extend over all simultaneous values of $x$ and $y$ that make the trinomial relatively prime to $2D$ and also satisfy
\[x>0,\quad y>0,\quad y\leqq\frac{aU}{T-bU}\,x.\]
To see this it suffices to note that conditions (8) of \S.~4 keep the same form when $x$ and $y$ are replaced by $nx$ and $ny$, with $n$ positive. If we then write $x$ and $y$ in place of $nx$ and $ny$, the new indeterminates $x$ and $y$ are no longer required to be relatively prime. Thus, by%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{474}{XXVIII}{454}\DHead{454}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}}%
\Folio{L0474}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0474}{454}}%
giving the sign $\Dsum\nolimits'$ the meaning just defined, and of course assuming that for the second form $a$, $b$ in the last of the preceding inequalities must be replaced by $a'$, $b'$, and so on, we obtain the equation
\begin{equation*}\tag*{(22)}
\left\{\begin{gathered}
\Dsum\nolimits'\frac{1}{(ax^2+2bxy+cy^2)^s}+\Dsum\nolimits'\frac{1}{(a'x^2+2b'xy+c'y^2)^s}+\Dcdots{3}\\
=\Dsum\frac{1}{n^s}\cdot\Dsum\delta^{\frac{1}{2}(n-1)}\,\varepsilon^{\frac{1}{8}(n^2-1)}\Dleg{n}{P}\frac{1}{n^s}.
\end{gathered}\right.
\end{equation*}

Our task now is to see what the different terms of this equation become when, on putting $s=1+\varrho$, the positive variable $\varrho$ becomes smaller than any given quantity. To that end we will decompose each term on the left, the first
\[\Dsum\nolimits'\frac{1}{(ax^2+2bxy+cy^2)^{1+\varrho}},\]
for example, into as many partial sums as there are systems of the form
\[x=2Dv+\alpha,\quad y=2Dw+\gamma,\]
that make the trinomial $ax^2+2bxy+cy^2$ relatively prime to $2D$. Let
\begin{gather*}
\Dsum\frac{1}{(ax^2+2bxy+cy^2)^{1+\varrho}}\;;\quad x>0,\quad y>0,\quad y\leqq\frac{aU}{T-bU}\,x,\\
x=2Dv+\alpha,\quad y=2Dw+\gamma,
\end{gather*}
be one of these partial sums, in which the double summation with respect to $v$ and $w$ is to extend to all integer values from $-\infty$ to $\infty$\DMark{*)}\PrintNote{L0474-1}{454}{\DMark{*)}\, Compatible with the preceding conditions.\DMark{\textsuperscript{1)}}}\PrintNote{L0474-2}{454}{\DMark{\textsuperscript{1)}}\, Note in Dirichlet’s hand in the copy sent to Gauss.\quad K.}. To obtain an expression for this sum, we will denote by $\sigma$ an arbitrary positive variable and seek the number of times the trinomial $ax^2+2bxy+cy^2$ in the double summation obtains a value not exceeding $\sigma$. By the geometrical construction indicated in \S.~4, the required investigation clearly comes down to counting, within or on the boundary of the hyperbolic sector bounded on the one hand by the lines
\[y=0,\quad y=\frac{aU}{T-bU}\,x,\]
and on the other by the arc of the first branch of the hyperbola
\[ax^2+2bxy+cy^2=\sigma,\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{475}{XXVIII}{455}\DHead{455}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}}%
\Folio{L0475}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0475}{455}}%
\noindent the points whose coordinates $x$ and $y$ have the form
\[x=2Dv+\alpha,\quad y=2Dw+\gamma.\]
To be entirely precise, although it does not affect the final result, we must disregard any of these points that might lie on the part of the boundary formed by the axis of $x$. If we use polar coordinates $r$ and $\varphi$, related to rectangular coordinates $x$ and $y$ by the equations $x=r\cos\varphi$, $y=r\sin\varphi$, the area of the sector is
\[\tfrac{1}{2}\!\int r^2d\varphi=\tfrac{1}{2}\sigma\!\int\frac{d\varphi}{a\cos^2\varphi+2b\cos\varphi\sin\varphi+c\sin^2\varphi},\]
where the limits of the integral are zero and the acute angle whose tangent is $\frac{aU}{T-bU}$. On integrating by the known methods, we find for the area in question the very simple expression
\[\frac{\sigma}{2\sqrt{D}}\log(T+U\sqrt{D}).\]
By means of this result and the second lemma of \S.~1, we conclude that the number we set out to determine can be put in the form
\[\frac{\sigma}{8\sqrt{D^5}}\log(T+U\sqrt{D})+\sigma^\delta\psi(\sigma),\]
the constant exponent $\delta$ lying between $\frac{1}{2}$ and 1, and the function $\psi(\sigma)$ remaining bounded however large the variable $\sigma$ may be. From this and the first theorem of \S.~1, it follows that the partial sum under consideration is
\[\frac{1}{8\sqrt{D^5}}\log(T+U\sqrt{D})\,\frac{1}{\varrho},\]
and since by the results of \S.~5 the number of partial sums contained in the same total sum is $4D\varDelta$ or $2D\varDelta$ according as $D$ is even or odd, we conclude that in the two cases, for an infinitely small value of $\varrho$, each term on the left-hand side of equation (22) is
\[\frac{\varDelta}{2\sqrt{D^3}}\log(T+U\sqrt{D})\,\frac{1}{\varrho},\quad\text{or}\quad\frac{\varDelta}{4\sqrt{D^3}}\log(T+U\sqrt{D})\,\frac{1}{\varrho}.\]
If, then, we denote by $h$ the number of distinct forms of determinant $D$, the left-hand side is
\[\frac{h\varDelta}{2\sqrt{D^3}}\log(T+U\sqrt{D})\,\frac{1}{\varrho},\quad\text{or}\quad\frac{h\varDelta}{4\sqrt{D^3}}\log(T+U\sqrt{D})\,\frac{1}{\varrho},\]
according as $D$ is even or odd.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{476}{XXVIII}{456}\DHead{456}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}}%
\Folio{L0476}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0476}{456}}%
On the other hand, by (13) and (14), the right-hand side in the two cases is, respectively,
\[\frac{\varDelta}{D}\cdot\frac{1}{\varrho}\,\Dsum\delta^{\frac{1}{2}(n-1)}\,\varepsilon^{\frac{1}{8}(n^2-1)}\Dleg{n}{P}\frac{1}{n}\quad\text{or}\quad\frac{\varDelta}{2D}\cdot\frac{1}{\varrho}\,\Dsum\delta^{\frac{1}{2}(n-1)}\,\varepsilon^{\frac{1}{8}(n^2-1)}\Dleg{n}{P}\frac{1}{n},\]
so cancelling the factor $\frac{1}{\varrho}$ common to both sides gives
\begin{equation*}\tag*{(23)}
h=\frac{2\sqrt{D}}{\log(T+U\sqrt{D})}\Dsum\delta^{\frac{1}{2}(n-1)}\,\varepsilon^{\frac{1}{8}(n^2-1)}\Dleg{n}{P}\frac{1}{n},
\end{equation*}
This equation holds for any positive nonsquare determinant, even or odd, and $T$ and $U$ are the least positive integers, other than 1 and 0, that satisfy the equation $t^2-Du^2=1$.

IV. The case where the positive determinant $D$ is of the form $4\nu+1$ and the forms of this determinant whose number $h$ is to be determined belong to the improperly primitive order is entirely analogous to the case just treated in detail. We shall therefore merely state the result for this case, which is given in the following equations,
\begin{equation*}\tag*{(24)}
\left\{\begin{aligned}
h&=\phantom{\frac{1}{3}\,}\frac{2\sqrt{D}}{\log\tfrac{1}{2}(T+U\sqrt{D})}\Dsum\Dleg{n}{P}\frac{1}{n}, &\quad& D\equiv1\Dmod{8},\\
h&=\frac{1}{3}\,\frac{2\sqrt{D}}{\log\tfrac{1}{2}(T+U\sqrt{D})}\Dsum\Dleg{n}{P}\frac{1}{n}, && D\equiv5\Dmod{8},
\end{aligned}\right.
\end{equation*}
where $T$ and $U$ denote the least positive integers, other than 2 and 0, that satisfy the equation $t^2-Du^2=4$.

V. We shall now take up the question raised in \S.~3 and prove that the genera enumerated according to the familiar principles recalled there all actually exist and each contain the same number of forms. For this purpose, let
\begin{equation*}\tag*{(25)}
\varphi,\quad\varphi',\quad\varphi'',\quad\Ddots{3}\qquad|\qquad\psi,\quad\psi',\quad\psi'',\quad\Ddots{3}
\end{equation*}
be the expressions used to enumerate the genera for any determinant, whether we are considering the properly primitive forms or the forms belonging to the improperly primitive order, when this order exists for the given determinant. Since square determinants are excluded, the first part of the preceding line contains at least one term. Inspection of the two tables in \S.~3 shows that the expressions%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{477}{XXVIII}{457}\DHead{457}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}\DSig{G. Lejeune Dirichlet’s Works.}{58}}%
\Folio{L0477}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0477}{457}}%
$\varphi$, $\varphi'$, $\varphi''$, \Ddots{3} forming this first part always satisfy
\begin{equation*}
\tag*{(26)}
\varphi\varphi'\varphi''\Dcdots{3}=\delta^{\frac{1}{2}(m-1)}\varepsilon^{\frac{1}{8}(m^2-1)}\Dleg{m}{P}.
\end{equation*}

We shall use $\chi$ to denote any one of the expressions (25), any product formed by taking these expressions two at a time, three at a time, and so on, or finally the product of them all, with only the product (26) excluded. In other words, we use $\chi$ to denote any term in the expansion of
\begin{equation*}
\tag*{(27)}
[(1+\varphi)(1+\varphi')(1+\varphi'')\Ddots{3}][(1+\psi)(1+\psi')(1+\psi'')\Ddots{3}]-\varphi\varphi'\varphi''\Dcdots{3}-1.
\end{equation*}
\noindent If we give $\lambda$ the same meaning as in \S. 3, the number of expressions $\chi$ is $2^\lambda-2$. Now divide the total number $h$ of forms belonging to the given determinant into two groups containing $H$ and $H'$ forms, respectively, putting in the first group all those satisfying $\chi=1$ and in the second those satisfying the opposite condition $\chi=-1$. We shall show that we always have
\[H-H'=0.\]
\noindent To prove this it will suffice to apply the analysis we used starting from (12) to the more general equation (11), after giving $\theta$, $\eta$, $P_2$ and $R_1$ values in the latter equation for which the expression $\theta^{\frac{1}{2}(m-1)}\eta^{\frac{1}{8}(m^2-1)}\Dleg{m}{P_2R_1}$ coincides with $\chi$. It is easy to see that, under this condition, one cannot have either
\[\theta=1,\quad \eta=1,\quad P_2R_1=\pm1,\]
\noindent or
\[\delta\theta=1,\quad \varepsilon\eta=1,\quad P_1R_1=\pm1.\]
\noindent The first system of simultaneous values is impossible because $\chi$ contains at least one factor of one of the forms
\[(-1)^{\frac{1}{2}(m-1)},\quad (-1)^{\frac{1}{8}(m^2-1)},\quad \Dleg{m}{p},\quad \Dleg{m}{r};\]
\noindent and for the second to occur we would need $\theta=\delta$, $\eta=\varepsilon$, $P_2R_1=\pm P$, which would give $\chi$ the form
\[\delta^{\frac{1}{2}(m-1)}\varepsilon^{\frac{1}{8}(m^2-1)}\Dleg{m}{P}=\varphi\varphi'\varphi''\Ddots{3},\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{478}{XXVIII}{458}\DHead{458}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}}%
\Folio{L0478}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0478}{458}}%
\noindent that we excluded above. It follows that each of the two factors on the right-hand side of (11) is of the same kind as the second factor on the right-hand side of (12), and therefore that both factors converge to a finite limit of the form (14) as the variable $\varrho$ becomes infinitely small. To discuss the left-hand side of (11) under the same conditions, we must replace (16) by the following equality in the case of a negative determinant and the properly primitive order,
\[\Dsum\chi\frac{2^{\mu+1}}{m^s}=\pm\Dsum\frac{1}{(ax^2+2bxy+cy^2)^s}\pm\Dsum\frac{1}{(a'x^2+2b'xy+c'y^2)^s}\pm\Dcdots{3},\]
\noindent where the upper or lower sign is to be chosen in each term on the right-hand side according as the form in that term satisfies $\chi=1$ or $\chi=-1$. An analogous substitution must be made in the other three cases. With this understood, one sees readily, without going into any detail, that, with the variable $\varrho$ still assumed to be infinitely small, and apart from a purely numerical factor that varies among the four cases, the left-hand side of (11) is the product of $(H-H')\frac{1}{\varrho}$ and an expression such as
\[\frac{\varDelta}{\sqrt{D_1^3}}\pi,\quad \frac{\varDelta}{\sqrt{D^3}}\log(T+U\sqrt{D})\quad\text{or}\quad\frac{\varDelta}{\sqrt{D^3}}\log\tfrac{1}{2}(T+U\sqrt{D}).\]
\noindent This last expression is manifestly different from zero. For the left-hand side to remain finite like the right-hand side, we must therefore have
\[H-H'=0,\]
\noindent which is what we had to show.

This result readily shows that the forms are distributed equally among the genera enumerated by the rules of \S. 3. For brevity set $2^{\lambda-1}=\varkappa$, and let $h_1$, $h_2$, $h_3$, \Ddots{3}, $h_\varkappa$ denote the numbers of forms in the different genera in any order, with the terms of this sequence that would correspond to nonexistent genera taken to be zero. Now the forms belonging to any one genus all satisfy either $\chi=1$ or the opposite condition $\chi=-1$. Thus any equation of the form
\[H-H'=0\]
\noindent may be written as follows.
\begin{equation*}
\tag*{(28)}
h_1\pm h_2\pm h_3\pm\Ddots{3}\pm h_\varkappa=0.
\end{equation*}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{479}{XXVIII}{459}\DHead{459}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}\DSig{}{58\textsuperscript{*}}}%
\Folio{L0479}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0479}{459}}%
\noindent In this equation we have given the first term the sign $+$. Any other term has the sign $+$ or $-$ according as the genus to which it corresponds satisfies the same condition $\chi=\pm1$ as the genus to which $h_1$ refers, or the opposite condition. We shall now determine how many times, among all the equations analogous to the preceding one, whose number is $2^\lambda-2$, the same as the number of expressions $\chi$, any term $h_\omega$ other than the first has sign $+$ or sign $-$, that is, how many times its sign agrees with or is opposite to that of the first term. For this purpose, let
\[\varphi=\alpha,\quad \varphi'=\alpha',\quad \varphi''=\alpha'',\quad \Ddots{3}\quad|\quad \psi=\beta,\quad \psi'=\beta',\quad \psi''=\beta'',\quad \Ddots{3}\]
\noindent be the complete character of the genus whose number of forms is denoted by $h_1$, where $\alpha$, $\alpha'$, $\alpha''$, \Ddots{3}; $\beta$, $\beta'$, $\beta''$, \Ddots{3} are specified values of the form $\pm1$ and the first set satisfies $\alpha\alpha'\alpha''\Dcdots{3}=1$. Similarly, let
\[\varphi=\mathrm{a},\quad \varphi'=\mathrm{a}',\quad \varphi''=\mathrm{a}'',\quad \Ddots{3}\quad|\quad \psi=\mathrm{b},\quad \psi'=\mathrm{b}',\quad \psi''=\mathrm{b}'',\quad \Ddots{3}\]
\noindent be the complete character of the genus to which $h_\omega$ refers. Now we need only refer to (27), whose expansion gives all the expressions $\chi$, to see that the excess of the number of cases in which $h_1$ and $h_\omega$ have the same sign over the number in which they are preceded by opposite signs is given by the following expression,
\[[(1+\alpha\mathrm{a})(1+\alpha'\mathrm{a}')\Ddots{3}][(1+\beta\mathrm{b})(1+\beta'\mathrm{b}')\Ddots{3}]-\alpha\mathrm{a}\alpha'\mathrm{a}'\Ddots{3}-1.\]
\noindent The two complete characters are different, so we cannot simultaneously have
\[\alpha\mathrm{a}=1,\quad \alpha'\mathrm{a}'=1,\quad \Ddots{3};\quad \beta\mathrm{b}=1,\quad \beta'\mathrm{b}'=1,\quad \Ddots{3};\]
\noindent The first part of the preceding expression therefore has value zero, and since we plainly have
\[\alpha\mathrm{a}\pdot\alpha'\mathrm{a}'\Dcdots{3}=1,\]
\noindent the excess in question is $-2$. It follows that if we add all the equations of the form (28), numbering $2^\lambda-2$, and the evident equation
\[2h_1+2h_2+2h_3+\Dcdots{3}+2h_\varkappa=2h,\]
\noindent we obtain $2^\lambda h_1=2h$, and hence $h_1=\frac{h}{2^{\lambda-1}}$. This proves that the totality of the forms is divided equally among the different genera, since the genus to which the number $h_1$ refers was chosen arbitrarily.

This gives a new and very simple proof of one of the principal theorems in the theory of quadratic forms, which had been established%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{480}{XXVIII}{460}\DHead{460}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}}%
\Folio{L0480}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0480}{460}}%
until now only by bringing together many different considerations. See the work of Mr. \textsc{Gauss}, arts. 252, 261 and 287, III.

It would now remain to develop the theorems contained in the equations established in the four preceding parts of this section. They are of two kinds. Some follow from the expressions for $h$ as obtained above, while others require first evaluating the sums indicated by these expressions so that the number $h$ takes a purely arithmetical form. As the results in question are very numerous and for the most part entirely new, it will be appropriate to present them at some length. For this reason I shall defer their exposition to the continuation of these investigations and conclude this first part by fulfilling the undertaking I made in the memoir already cited on the arithmetic progression. By \S. 11 of that memoir\DMark{*)}\PrintNote{L0480-1}{460}{\DMark{*)}\, P. 341 of this edition of G. Lejeune Dirichlet’s Works.\quad K.}, it remains to prove that the sum
\[\Dsum(\pm1)^\alpha(\pm1)^\beta(\pm1)^\gamma(\pm1)^{\gamma'}\Dcdots{3}\frac{1}{n}\]
\noindent in which the upper signs do not all occur together, has a value different from zero.

Divide the positive primes $p$, $p'$, $p''$, \Ddots{3}, to which the two-valued signs of the form $\pm1$ from the third onward refer, into two groups, putting in the first group all the primes to which the lower sign corresponds. Continuing to denote the numbers of the first group by $p$, $p'$, $p''$, \Ddots{3}, let
\[\pm pp'p''\Ddots{3}=P,\]
\noindent with the choice of sign still to be made. Also let $r$, $r'$, $r''$, \Ddots{3} be the numbers of the second group and put
\[rr'r''\Ddots{3}=R.\]
\noindent With this understood, it follows from the meaning of the letters $\alpha$, $\beta$, $\gamma$, $\gamma'$, \Ddots{3} explained in \S. 7 of the cited memoir that the preceding sum can be put in the form
\[\Dsum(\pm1)^{\frac{1}{2}(n-1)}(\pm1)^{\frac{1}{8}(n^2-1)}\Dleg{n}{P}\frac{1}{n}\mathpunct{\cdot}\]
\noindent Now suppose that the arbitrary sign in the equation
\[\pm pp'p''\Ddots{3}=P\;.\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{481}{XXVIII}{461}\DHead{461}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}}%
\Folio{L0481}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0481}{461}}%
\noindent is chosen so that the number $P$ is of the form $4\mu+1$ or of the form $4\mu+3$, according as the sign given in the expression $(\pm1)^{\frac{1}{2}(n-1)}$ is the upper or the lower sign. Then the preceding sum clearly coincides with the sum contained in the expression obtained above for the number $h$ of forms belonging to the determinant $D$, if we take this determinant equal to $PR^2$ or $2PR^2$ according as the sign given in the expression $(\pm1)^{\frac{1}{8}(n^2-1)}$ is the upper or the lower sign. We conclude that the sum we had to consider is indeed always different from zero, since otherwise the number $h$ itself would be zero. This is impossible, as is apparent from the form $x^2-Dy^2$, which exists whatever the determinant $D$.\DMark{*)}\PrintNote{L0481-1}{461}{\DMark{*)}\, Here ends the first part of the memoir, printed in vol. 19 of CRELLE’s Journal and dated 4 July 1839.\quad K.}

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 7.
\end{center}

We shall now develop the consequences of the equations established in the first 4 parts of the preceding section, starting with those obtained independently of the summation of the two general series contained in the expressions for $h$. We shall then turn to those obtained by summing these series, which can be done either by integrating a rational fraction or by using the familiar sine or cosine series.

Let us return to (17), in which the two sums over $n$ are to extend over all positive odd integers relatively prime to the negative determinant $D$. If in the first of these two sums we write $n'$ in place of $n$, the equation can be put in the form
\begin{equation*}
\tag*{(1)}
\Dsum'\frac{1}{(ax^2+2bxy+cy^2)^s}+\Dsum'\frac{1}{(a'x^2+2b'xy+c'y^2)^s}+\Dcdots{3}=2\Dsum\delta^{\frac{1}{2}(n-1)}\varepsilon^{\frac{1}{8}(n^2-1)}\Dleg{n}{P}\frac{1}{(nn')^s},
\end{equation*}
\noindent where the sign $\Dsum$ denotes a double sum over $n$ and $n'$. It is easy to put this series in the form of a single series by collecting into one term all the terms for which the product $nn'$ has the same value. Its general term is then $\sigma_n\frac{1}{n^s}$, where $n$ has the same meaning as before and $\sigma_n$ denotes the excess of the number of divisors $k$ of $n$ that satisfy the condition
\[\delta^{\frac{1}{2}(k-1)}\varepsilon^{\frac{1}{8}(k^2-1)}\Dleg{k}{P}=1,\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{482}{XXVIII}{462}\DHead{462}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}}%
\Folio{L0482}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0482}{462}}%
\noindent over the number of those divisors that satisfy the opposite condition,
\[
\delta^{\frac{1}{2}(k-1)}\varepsilon^{\frac{1}{8}(k^2-1)}\Dleg{k}{P}=-1.
\]

\noindent The left-hand side can likewise be reduced to a single series of analogous form, the coefficient of its general term being the number of representations of the integer $n$ by the full set of quadratic forms, with the indeterminates $x$ and $y$ allowed to take any positive or negative values, whether relatively prime or not. If we denote this number by $\tau_n$, we have
\[
\Dsum\tau_n\frac{1}{n^s}=2\Dsum\sigma_n\frac{1}{n^s}\mathpunct{\cdot}
\]

\noindent Since this equation holds for every value of the indeterminate $s$ greater than one, we readily conclude that $\tau_n=2\sigma_n$.

This result and the one deduced in the same way from (20), after putting its right-hand side in the form
\[
2\Dsum\Dleg{n}{P}\frac{1}{(2nn')^s},
\]

\noindent can be combined in the following statement. We distinguish as forms of the first and second kinds those previously called properly and improperly primitive, respectively\DMark{*)}\PrintNote{L0482-1}{462}{\DMark{*)}\, I thought it necessary to depart here from the terminology adopted in the Disq. arithm., so that the terminology would preserve the analogy between the objects it serves to designate. The quadratic forms with complex coefficients that we shall consider in the continuation of these investigations exhibit greater variety in this respect than the ordinary forms, and Mr. \textsc{Gauss}’s terms would be difficult to adapt to them. Indeed, for forms of this nature the greatest common divisor of $a$, $2b$, $c$ may be unity, the number $1+\sqrt{-1}$, or finally the number 2, the greatest common divisor of $a$, $b$, $c$ being assumed in every case to be unity.}.

“Let $n$ be a positive odd integer relatively prime to the negative determinant $D$, and let $\sigma$ denote the excess of the number of divisors $k$ of $n$ for which $\delta^{\frac{1}{2}(k-1)}\varepsilon^{\frac{1}{8}(k^2-1)}\Dleg{k}{P}=1$ (where $\delta$, $\varepsilon$ and $P$ have the meanings fixed in \S.~6) over the number of those divisors satisfying the opposite condition $\delta^{\frac{1}{2}(k-1)}\varepsilon^{\frac{1}{8}(k^2-1)}\Dleg{k}{P}=-1$. Then twice the number $\sigma$ gives the number of distinct ways in which the integer $n$ $(2n)$ can be represented by the complete system of forms of the first (second) kind with determinant $D$.”%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{483}{XXVIII}{463}\DHead{463}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}}%
\Folio{L0483}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0483}{463}}%
It is important to note that this result has the same exceptional cases as Theorem I of \S.~4 and that the number of representations in those two cases is $4\sigma$ or $6\sigma$, respectively.

By giving $D$ particular values we obtain very simple theorems such as these.

\begin{quote}
“The number of solutions of the equation $x^2+y^2=n$ is four times the excess of the number of divisors of $n$ of the form $4\nu+1$ over the number of divisors of the form $4\nu+3$.”

“The number of solutions of the equation $x^2+2y^2=n$ is twice the excess of the number of divisors of $n$ of either form $8\nu+1$, 3 over the number of those divisors of either form $8\nu+5$, 7.”
\end{quote}

\noindent And so on.

The first of these particular theorems was already known. Mr. \textsc{Jacobi}, who initially deduced it by comparing two series belonging to the theory of elliptic functions, has since given a purely arithmetical proof of it\DMark{*)}\PrintNote{L0483-1}{463}{\DMark{*)}\, See vol. XII of \textsc{Crelle}’s Journal, p.~167.}.

By reasoning of the same kind one can reach the general result stated above starting from the theorem of \S.~4 already cited. We shall show this briefly, confining ourselves to the case of forms of the first kind, since the same argument applies to the other case. Suppose first that the prime divisors of $n$ are all of the kind we have denoted by $f$, and put $n=f_1^{\lambda_1}f_2^{\lambda_2}f_3^{\lambda_3}\Ddots{3}$, where $f_1$, $f_2$, $f_3$, \Ddots{3} denote distinct primes. To enumerate all the possible representations of $n$, we shall arrange them in groups, putting into the same group the representations for which the greatest common divisor of the indeterminates $x$ and $y$ has the same value $l$, whose square must plainly divide $n$. It is clear that the number of representations in such a group equals the number of representations of the integer $\frac{n}{l^2}$ with the indeterminates $x$ and $y$ required to be relatively prime. Now by the assumption on the nature of $f_1$, $f_2$, \Ddots{3} and the theorem already cited, this last number is expressed by $2\pdot2^\mu$, where $\mu$ denotes the number of distinct prime divisors of $\frac{n}{l^2}\cdot$%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{484}{XXVIII}{464}\DHead{464}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}}%
\Folio{L0484}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0484}{464}}%
We therefore need only determine the sum of the powers $2^\mu$ corresponding to the integers of the form $\frac{n}{l^2}\cdot$ To obtain this sum consider the polynomial
\[
F_1=2f_1^{\lambda_1}+2f_1^{\lambda_1-2}+2f_1^{\lambda_1-4}+\Dcdots{3}
\]

\noindent which is to be continued as long as the exponents do not become negative. The coefficient of the last term is taken to be 2 or 1 according as the exponent in that term is 1 or 0. The expanded product of this polynomial and the analogous polynomials corresponding to $f_2$, $f_3$, \Ddots{3} plainly consists of all the terms of the form $2^\mu\frac{n}{l^2}$, so the sum of the powers $2^\mu$ is obtained by replacing the numbers $f_1$, $f_2$, \Ddots{3} with unity. On making this change, $F_1$, $F_2$, \Ddots{3} become $\lambda_1+1$, $\lambda_2+1$, \Ddots{3}, respectively. It follows that the number of representations sought is twice the product $(\lambda_1+1)(\lambda_2+1)\Ddots{3}$, which, as is known, gives the number of divisors of $n$. We see that the result in this first case agrees with the general statement, since here the divisors all satisfy the first of the two conditions in the statement, and their number therefore equals the excess denoted by $\sigma$. Let us pass to the general case, where $n$ also contains primes $g$ such that
\[
\delta^{\frac{1}{2}(g-1)}\varepsilon^{\frac{1}{8}(g^2-1)}\Dleg{g}{P}=-1,
\]

\noindent and put
\[
n=f_1^{\lambda_1}f_2^{\lambda_2}\Ddots{3}\times g_1^{\nu_1}g_2^{\nu_2}\Ddots{4}
\]

From the case already examined, we readily conclude that in this situation the number of representations of $n$ is expressed by $2(\lambda_1+1)(\lambda_2+1)\Ddots{3}$ when the exponents $\nu_1$, $\nu_2$, \Ddots{3} are all even, and is zero otherwise. We therefore have to prove that the excess $\sigma$ is $(\lambda_1+1)(\lambda_2+1)\Ddots{3}$ or zero, according as $n$ falls under the first or the second of these two cases. To do so, take the product of the expressions
\[
1+f_1+\Dcdots{3}+f_1^{\lambda_1},\quad 1+f_2+\Dcdots{3}f_2^{\lambda_2},\quad \Ddots{3},\quad 1+g_1+\Dcdots{3}+g_1^{\nu_1},\quad 1+g_2+\Dcdots{3}g_2^{\nu_2},\quad \Ddots{3}
\]

\noindent whose individual terms give all the divisors of $n$. If any one of these divisors is denoted by $k$, we have $\delta^{\frac{1}{2}(k-1)}\varepsilon^{\frac{1}{8}(k^2-1)}\Dleg{k}{P}=\pm1$, with the upper or the lower sign according as the number of factors $g_1$, $g_2$, \Ddots{3}%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{485}{XXVIII}{465}\DHead{465}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}\DSig{G. Lejeune Dirichlet’s Works.}{59}}%
\Folio{L0485}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0485}{465}}%
contained in $k$ is even or odd. It follows that the preceding product becomes $\sigma$ if we set $1=f_1=f_2=\Dcdots{3}$, $-1=g_1=g_2=\Dcdots{4}$ The product then becomes
\[
(\lambda_1+1)(\lambda_2+1)\Ddots{3}\times\frac{1-(-1)^{\nu_1+1}}{2}\cdot\frac{1-(-1)^{\nu_2+1}}{2}\Dcdots{3},
\]

\noindent and this expression is indeed $(\lambda_1+1)(\lambda_2+1)\Ddots{3}$ if $\nu_1$, $\nu_2$, \Ddots{3} are all even, and zero in every other case.

The preceding results concern the case where the determinant $D$ is a negative integer. There are analogous properties for forms with positive determinant. To establish them one can use the series considered in parts III and IV of \S.~6. One can also reach them by purely arithmetical arguments entirely similar to those just given, taking Theorem III of \S.~4 as a starting point.

Further details on this point would therefore be superfluous, and we shall merely state the results for forms with positive determinant. But it is helpful to precede the statement with a remark that simplifies it and concerns the conditions imposed on the coefficients of forms with positive determinant in \S\S.~4 and 6. There the first two coefficients of each such form, say $ax^2+2bxy+cy^2$, were assumed positive and the third negative. Of these conditions, only the first and third are necessary, and everything proved in the sections cited still holds when $b$ is negative or zero. Indeed, we took account of the sign of the middle coefficient only in part III of \S.~6, to prove that the expression $ax^2+2bxy+cy^2$ is positive when we assume
\[
x>0,\quad y>0,\quad y\leqq\frac{aU}{T-bU}x.
\]

\noindent It is easy to see, however, that this result too is independent of the sign of $b$. Indeed, the last of the preceding inequalities can be written in the form $(ax+by)U\geqq yT$, whence, since the right-hand side is positive, $(ax+by)^2U^2\geqq y^2T^2$. On the other hand, we have $T^2>DU^2$, and hence by multiplication $(ax+by)^2>Dy^2$, or equivalently, since the coefficient $a$ is positive, $ax^2+2bxy+cy^2>0$. This is what we had to prove.

Taking account of this remark and, as%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{486}{XXVIII}{466}\DHead{466}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}}%
\Folio{L0486}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0486}{466}}%
before, using $\omega$ to denote unity or the number 2 according as the forms are of the first or the second kind, we can combine the results in the following statement.

“Let $D$ be a positive nonsquare integer and let $T$ and $U$ denote the least positive values of $t$ and $u$ (other than $\omega$ and 0) that satisfy the equation $t^2-Du^2=\omega^2$. Suppose that
\[
ax^2+2bxy+cy^2,\quad a'x^2+2b'xy+c'y^2,\quad \Ddots{3}
\]

\noindent are the distinct forms of the first (second) kind with determinant $D$, chosen so that the coefficients of $x^2$ are all positive and those of $y^2$ all negative. Suppose also that the indeterminates $x$ and $y$ take only positive values and are further subject to the condition $y\leqq\frac{aU}{T-bU}x$ in the first of these forms and to analogous conditions in the others. Then, if $n$ is a positive odd integer relatively prime to $D$, I say that the number of distinct representations of $\omega n$ by the given forms is the excess of the number of divisors $k$ of $n$ for which the expression $\delta^{\frac{1}{2}(k-1)}\varepsilon^{\frac{1}{8}(k^2-1)}\Dleg{k}{P}$ has the value 1 over the number of those divisors that give the same expression the value $-1$.”

To apply this theorem to a particular case, let $D=2$. Then $\omega=1$, $T=3$, $U=2$, $\delta=1$, $\varepsilon=-1$, $P=1$, and the complete system of forms reduces to a single term, for which we may take the form $x^2-2y^2$. The result in this case is accordingly as follows.

“If in the equation $x^2-2y^2=n$, where $n$ is odd and positive, the indeterminates $x$ and $y$ can take only positive values that also satisfy $3y\leqq2x$, then the number of solutions of this equation is the excess of the number of divisors of $n$ of either form $8\nu\pm1$ over the number of those divisors of either form $8\nu\pm5$.”

In (1) above, as in the three analogous equations omitted for brevity, the two sides are equal term by term after grouping, in the sense that the single term formed by collecting all the individual terms of the right-hand side for which the product $nn'$ has a specified value is identical to the term formed on the left-hand side from all the individual terms for which%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{487}{XXVIII}{467}\DHead{467}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}\DSig{}{59\textsuperscript{*}}}%
\Folio{L0487}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0487}{467}}%
the quadratic forms have that same specified value. Hence the validity of these equations is independent of the particular form of the function they contain. This function, which in the equations as they originally appeared is a power with exponent $-s$, can thus be replaced by an entirely arbitrary function. Writing only the equation referring to the first of the four general cases as before, we obtain
\begin{equation*}
\tag*{(2)}\Dsum'\varphi(ax^2+2bxy+cy^2)+\Dsum'\varphi(a'x^2+2b'xy+c'y^2)+\Dcdots{3}=2\Dsum\delta^{\frac{1}{2}(n-1)}\varepsilon^{\frac{1}{8}(n^2-1)}\Dleg{n}{P}\varphi(nn'),
\end{equation*}
the summation signs having the same meaning as before. We need only add that the function denoted by the symbol $\varphi$ must be such that the preceding series converge and are among those we have called series of the first kind. This condition is satisfied, for instance, if we assume
\[\varphi(z)=q^z,\]
where $q$ is a real or nonreal constant whose absolute value or modulus, respectively, is less than unity. This case is particularly noteworthy because it allows one of the sums on the right-hand side to be evaluated and the double series on the left-hand side to be transformed into sums of products of single series. The equation then expresses a relation between certain single series that are precisely those arising in the theory of elliptic functions. This simplification is possible only for (2) and the analogous equation applying to a negative value of $D$. It does not extend to the case of a positive determinant. Even in the latter case one can still perform one of the summations on the right-hand side, but the inequalities imposed on the summations over $x$ and $y$ prevent the double series in $x$ and $y$ from being transformed into products of single series.

The formulas to which the reduction just described leads are new and appear to have some interest, so we shall briefly indicate how the reduction can be carried out. When the function $\varphi$ is given exponential form, (2) becomes
\begin{equation*}
\tag*{(3)}\Dsum'q^{ax^2+2bxy+cy^2}+\Dsum'q^{a'x^2+2b'xy+c'y^2}+\Dcdots{3}=2\Dsum\delta^{\frac{1}{2}(n-1)}\varepsilon^{\frac{1}{8}(n^2-1)}\Dleg{n}{P}q^{nn'}.
\end{equation*}
In the particular case where the middle coefficients $b$, $b'$, \Ddots{3} are all equal%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{488}{XXVIII}{468}\DHead{468}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}}%
\Folio{L0488}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0488}{468}}%
to zero, the left-hand side immediately takes the form of a sum of a finite number of products of single series. Let $D=-2$, for example. In this case only the form $x^2+2y^2$ exists, and the sum $\Dsum'q^{x^2+2y^2}$, in which $x^2+2y^2$ is to take only odd values, must extend over all odd integers $x$ and all integers $y$, even or odd. By combining the terms corresponding to opposite values of $x$ or $y$, we put the left-hand side in the form of the following product.
\[2(q+q^{3^2}+q^{5^2}+\Dcdots{3})(1+2q^2+2q^{2\pdot2^2}+2q^{2\pdot3^2}+\Dcdots{3}).\]
\begingroup\emergencystretch=5em 
On the right-hand side, since $\delta=-1$, $\varepsilon=-1$, $P=-1$, we obtain $2\Dsum(-1)^{\frac{1}{2}(n-1)+\frac{1}{8}(n^2-1)}q^{nn'}$, with the sign $\Dsum$ extending over all positive odd values of $n$ and $n'$. Carrying out the summation over $n'$ gives\par\endgroup
\[2\Dsum(-1)^{\frac{1}{2}(n-1)+\frac{1}{8}(n^2-1)}\frac{q^n}{1-q^{2n}}.\]
We thus have the equation for this particular case,
\[(q+q^9+q^{25}+\Dcdots{3})(1+2q^2+2q^8+2q^{18}+\Dcdots{3})=\frac{q}{1-q^2}+\frac{q^3}{1-q^6}-\frac{q^5}{1-q^{10}}-\frac{q^7}{1-q^{14}}+\Dcdots{3},\]
which is easily verified from the familiar formulas of the theory of elliptic functions.

Let us pass to a more general case that will suffice to show how the reduction in question can be carried out whatever negative value is assigned to $D$. Let $D=-p$, where $p$ denotes a prime of the form $4\nu+3$. In this case $\delta=1$, $\varepsilon=1$, $P=-p$, so the right-hand side, after replacing $\Dleg{n}{-p}$ by the equivalent expression $\Dleg{n}{p}$, becomes
\[2\Dsum\Dleg{n}{p}q^{nn'}.\]
Since $n$ and $n'$ take all positive odd values relatively prime to $p$, performing the sum over $n'$ changes the preceding expression to
\begin{equation*}
\tag*{(4)}2\Dsum\Dleg{n}{p}\frac{q^n}{1-q^{2n}}-2\Dsum\Dleg{n}{p}\frac{q^{np}}{1-q^{2np}}.
\end{equation*}

Now consider one of the double sums on the left-hand side of (3), say the first. From what we saw in \S. 5, the simultaneous values that $x$ and $y$ must take in%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{489}{XXVIII}{469}\DHead{469}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}}%
\Folio{L0489}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0489}{469}}%
this sum can be distributed into a certain number of systems of the form $x=2pu+\alpha$, $y=2pv+\gamma$, where $\alpha$ and $\gamma$ are fixed integers and $u$ and $v$ are indeterminate integers taking all values from $-\infty$ to $\infty$. Thus for the partial sum corresponding to this system, after writing $ax^2+2bxy+cy^2$ in the form $\frac{1}{a}((ax+by)^2+py^2)$, we obtain
\[\Dsum q^{\frac{1}{a}(2p(au+bv)+a\alpha+b\gamma)^2}q^{\frac{p}{a}(2pv+\gamma)^2}.\]
Let us now decompose this partial sum in turn into other sums, writing $av$, $av+1$, \Ddots{3}, $av+a-1$ successively in place of $v$. For any one of these new partial sums, whose number is $a$, we obtain the following expression, corresponding to the substitution of $av+\lambda$, where for brevity we have put $2pb\lambda+a\alpha+b\gamma=k$, $2p\lambda+\gamma=l$.
\[\Dsum q^{\frac{1}{a}(2pa(u+bv)+k)^2}q^{\frac{p}{a}(2pav+l)^2}.\]
Now if the summation over $u$ is to be carried out first, we may freely replace $u+bv$ by $u$. The result takes the form of a product of two single series.
\begin{equation*}
\tag*{(5)}\Dsum q^{\frac{1}{a}(2pau+k)^2}\Dsum q^{\frac{p}{a}(2pav+l)^2}.
\end{equation*}
It is easy to see, moreover, that these two series can be reduced to the remarkable function that Mr. \textsc{Jacobi} introduced into the theory of elliptic functions and whose expression is
\[1-q\cos2x+2q^4\cos4x-2q^9\cos6x+\Dcdots{3}.\]
On the other hand, the two series (4) can also be reduced to elliptic functions by combining the known formulas of that theory with the beautiful expressions Mr. \textsc{Gauss} gave for expressing $\Dleg{n}{p}$ as a finite series of sines or cosines.

What strikes me most about the formulas thus obtained is that the products of the form (5) making up the left-hand side depend, as to their number and the constants $a$, $k$, $l$ they contain, on the number and coefficients of the distinct quadratic forms that exist for the corresponding determinant. We may hope that further examination of the connection just indicated will lead to more important results and shed new light on the nature of%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{490}{XXVIII}{470}\DHead{470}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}}%
\Folio{L0490}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0490}{470}}%
quadratic forms with negative determinant. At least it is this consideration that leads me to draw mathematicians’ attention to this outline, incomplete as it is.

\par\Needspace{6\baselineskip}%
\begin{center}\S. 8.\end{center}

In this section we propose 1\textsuperscript{st}. to establish the very simple relation between the numbers of forms of the first and second kinds corresponding to the same determinant and 2\textsuperscript{nd}. to examine how the number of forms with an arbitrary determinant depends on that corresponding to the determinant divided by the largest square it contains.

I. Let $h$ and $h'$ be the numbers of forms of the first and second kinds, respectively, whose determinant $D$ is an integer of the form $4\nu+1$. If we first assume $D$ to be negative, then (19) of \S. 6 gives, since $\delta=1$, $\varepsilon=1$,
\[h=\frac{2}{\pi}\sqrt{D_1}\Dsum\Dleg{n}{P}\frac{1}{n}.\]
Comparison of this expression with (21) immediately gives
\[h=h',\quad D\equiv1\Dmod{8};\qquad h=3h',\quad D\equiv5\Dmod{8}.\]
We need only add that the second of these equations fails when $D=-3$, and that we then have $h=h'$.

II. When $D$ is positive, the relation between $h$ and $h'$ follows in the same way from comparing (23) and (24). If $T$, $U$ and $T'$, $U'$ denote the least positive values satisfying the respective equations
\[\text{(1)}\quad t^2-Du^2=1,\qquad\qquad\text{(2)}\quad t'^2-Du'^2=4,\]
the relation in question is then expressed as follows.
\begin{align*}
h&=\phantom{3}h'\frac{\log\frac{1}{2}(T'+U'\sqrt{D})}{\log(T+U\sqrt{D})},\quad D\equiv1\Dmod{8};\\
h&=3h'\frac{\log\frac{1}{2}(T'+U'\sqrt{D})}{\log(T+U\sqrt{D})},\quad D\equiv5\Dmod{8}.
\end{align*}

To put this result in a simpler form, note that the solutions of (1) are all included in those of (2). We need only consider those of the latter for which $t'$ and $u'$ are even and set $t=\frac{1}{2}t'$, $u=\frac{1}{2}u'$. It follows that if $T'$ and $U'$ are even, we have $T=\frac{1}{2}T'$, $U=\frac{1}{2}U'$, and it is easy to see that this is always the case%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{491}{XXVIII}{471}\DHead{471}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}}%
\Folio{L0491}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0491}{471}}%
when $D$ is of the form $8\nu+1$, since under this assumption (2) cannot be satisfied by odd values of $t'$ and $u'$. It remains to consider the case where $D$ has the form $8\nu+5$ and $T'$ and $U'$ are odd. Since all positive solutions of (2) are given by
\[\frac{t'+u'\sqrt{D}}{2}=\left(\frac{T'+U'\sqrt{D}}{2}\right)^n,\]
where $n$ is a positive integer, it follows from the preceding remark that the values $T$ and $U$ are obtained by finding the least exponent $n$ for which $t'$ and $u'$ are even and then putting $T=\frac{1}{2}t'$, $U=\frac{1}{2}u'$. It is easy to see that this exponent is the number 3. Indeed, putting $n=2$ gives $u'$ the odd value $T'U'$, while the value corresponding to $n=3$, namely $\frac{1}{4}U'(3T'^2+DU'^2)$, is plainly even. We therefore have
\[T+U\sqrt{D}=\left(\frac{T'+U'\sqrt{D}}{2}\right)^3.\]
Applying these results to the two equations given above, we see that for a determinant of the form $8\nu+1$ we always have $h=h'$, and that when $D$ is of the form $8\nu+5$ everything depends on the integers $T'$ and $U'$. According as these integers are even or odd, we have $h=3h'$ or $h=h'$.

III. Turning to the second of the questions stated above, we first note that, having established the relation between forms of the first and second kinds that belong to the same determinant, we may treat the forms whose numbers are to be compared in the remaining question as belonging to the first kind. Let $D$ and $D'=DS^2$ be the two determinants, where $D$ has no square factor and $S$ is assumed positive, and let $h$ and $h'$ denote the numbers of forms corresponding to these two determinants, respectively. Since $\delta$, $\varepsilon$, $P$ are plainly the same for the two determinants, if we first assume $D$ negative, (19) of \S. 6 gives
\[h=\frac{2\sqrt{D_1}}{\pi}\Dsum\delta^{\frac{1}{2}(n-1)}\varepsilon^{\frac{1}{8}(n^2-1)}\Dleg{n}{P}\frac{1}{n},\quad h'=\frac{2S\sqrt{D_1}}{\pi}\Dsum\delta^{\frac{1}{2}(n-1)}\varepsilon^{\frac{1}{8}(n^2-1)}\Dleg{n}{P}\frac{1}{n}.\]

Although the general terms of the two series in these expressions have the same form, the series have different values. In the first equation the summation extends over all odd integers $n$ relatively prime to $D$, whereas in the second $n$ must%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{492}{XXVIII}{472}\DHead{472}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}}%
\Folio{L0492}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0492}{472}}%
take only odd values relatively prime to $D'$. To discover the relation between these two sums, refer to (6) of \S.~6. If in that equation we assume $\theta=\delta$, $\eta=\varepsilon$, $P_2=P$, $R_1=1$, we see that either of the preceding series can be regarded as the limit to which the product
\[
\Dprod\frac{1}{1-\delta^{\frac{1}{2}(q-1)}\varepsilon^{\frac{1}{8}(q^2-1)}\Dleg{q}{P}\frac{1}{q^s}}
\]
converges as the variable $s$ approaches unity indefinitely. The difference is that for the first series we must exclude from this product all positive odd primes $q$ dividing $D$, while to obtain the second series we must exclude all such numbers $q$ dividing $D'=DS^2$. Consequently, if $r$, $r'$, $r''$, \Ddots{3} denote the distinct positive odd primes dividing $D'$ but not $D$, the ratio of the first series to the second is expressed by
\[
\Dprod\frac{1}{1-\delta^{\frac{1}{2}(r-1)}\varepsilon^{\frac{1}{8}(r^2-1)}\Dleg{r}{P}\frac{1}{r}},
\]
where $\Dprod$ extends over all the values of $r$ just defined.

With this result, comparison of the equations for $h$ and $h'$ gives the following equation,
\[
h'=hS\Dprod\left(1-\delta^{\frac{1}{2}(r-1)}\varepsilon^{\frac{1}{8}(r^2-1)}\Dleg{r}{P}\frac{1}{r}\right),
\]
which expresses the desired relation between $h$ and $h'$. It should be added that this equation does not apply when $D=-1$, in which case its left-hand side must be doubled.

IV. The case where $D$ and $D'$ are positive admits an entirely analogous analysis, so we shall merely state the corresponding result. If $T$, $U$ and $T'$, $U'$ denote the least positive values satisfying the equations $t^2-Du^2=1$, $t'^2-D'u'^2=1$, the result is
\[
h'=hS\frac{\log(T+U\sqrt{D})}{\log(T'+U'\sqrt{D'})}\left(1-\delta^{\frac{1}{2}(r-1)}\varepsilon^{\frac{1}{8}(r^2-1)}\Dleg{r}{P}\frac{1}{r}\right),
\]
and one may observe that the logarithmic factor obviously equals unity divided by the least positive exponent $\lambda$ for which the coefficient of $\sqrt{D}$ in the expanded power $(T+U\sqrt{D})^\lambda$ is divisible by $S$.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{493}{XXVIII}{473}\DHead{473}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}\DSig{G. Lejeune Dirichlet’s Works.}{60}}%
\Folio{L0493}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0493}{473}}%
In closing this section, and before taking up the summation mentioned at the beginning of the preceding section, we observe that the two questions just treated were already solved in Mr. \textsc{Gauss}’s work (arts. 253--256) by other means. As for the results, those of the distinguished author agree with ours in the case of negative determinants. When forms of positive determinant are to be compared, his results differ substantially and appear in a more complicated form.

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 9.
\end{center}

The summation that remains to be performed can be carried out by two different methods, using the remarkable formulas established by Mr. \textsc{Gauss} in the fine memoir entitled “\textit{Summatio quarumdam serierum singularium.}”\DMark{*)}\PrintNote{L0493-1}{473}{\DMark{*)}\, Gauss’ Werke, vol. II, p. 9.\quad K.} The first method rests on certain familiar series of sines or cosines of multiple angles. In using it in the note\DMark{**)}\PrintNote{L0493-2}{473}{\DMark{**)}\, See vol. XVIII of \textsc{Crelle}’s Journal, p. 259.\textsuperscript{1})}\PrintNote{L0493-3}{473}{\DMark{\textsuperscript{1})}\, P. 357 of this edition of G. Lejeune Dirichlet’s Works.\quad K.} preceding the present memoir, we already observed that it applies in the same way and with equal ease to all the series expressing the number of forms for an arbitrary determinant, that is, to the two general series (19) and (23) of \S.~6. We further added that series of this form can also be summed by the same means in several cases apart from that in which the exponent $s$ of the power $\frac{1}{n^s}$ in the general term is unity, as was evident. Indeed, the method consists in replacing the factor multiplying $\frac{1}{n^s}$, by means of Mr. \textsc{Gauss}’s formulas, by a finite number of terms of either form $\sin nx$, $\cos nx$. After this transformation the series is therefore a sum of trigonometric series, each having as its general term an expression such as $\frac{\sin nx}{n^s}$ or $\frac{\cos nx}{n^s}$, so it can be summed for the same values of $s$ for which D. \textsc{Bernoulli} gave the sums of the latter series.

The second method is based on the familiar procedure for integrating rational fractions. The series (19) and (23) of \S.~6 already cited coincide%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{494}{XXVIII}{474}\DHead{474}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}}%
\Folio{L0494}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0494}{474}}%
with those that make up the second of the three classes of infinite series that we had to distinguish in the memoir on the arithmetic progression. In \S.~10 of the cited memoir we already observed that the series of the second and third classes can be summed by the method explained in detail in \S.~4 of that memoir. The two methods just described are both quite simple. The second suggests itself more naturally, so we shall use it first. Before undertaking the calculation, however, we must recall Mr. \textsc{Gauss}’s formulas. Here is a proof of these expressions based on the same principles that I used in an earlier memoir\DMark{*)}\PrintNote{L0494-1}{474}{\DMark{*)}\, P. 237 and p. 257 of this edition of G. Lejeune Dirichlet’s Works.\quad K.}, but simpler in some respects.

Let $f(x)$ denote a function of $x$ which I assume to be continuous between the limits $x=0$ and $x=\pi$. If we put
\[
\int_0^\pi f(x)\cos sx\,dx=c_s,
\]
then, as is known, we have
\[
c_0+2\Dsum c_s\cos sx=\pi f(x),
\]
with $\Dsum$ extending over all integers from $s=1$ to $s=\infty$. Since this expansion holds between the limits $x=0$ and $x=\pi$ inclusively, we have in particular
\[
c_0+2\Dsum c_s=\pi f(0).
\]
It is easy to see how this equation must be modified when the integral $c_s$ has arbitrary limits. Consider, for example, the limits $0$ and $2h\pi$, where $h$ denotes a positive integer, and put
\begin{equation*}\tag*{(1)}
\int_0^{2h\pi} f(x)\cos sx\,dx=c_s,
\end{equation*}
where the function is still continuous between these limits. Divide the preceding integral into $2h$ partial integrals with limits
\[
0\text{ and }\pi,\quad \pi\text{ and }2\pi,\quad \Ddots{3},\quad (2h-1)\pi\text{ and }2h\pi,
\]
and bring all the new integrals to the common limits $0$ and $\pi$. The left-hand side of (1) then becomes
\[
\int_0^\pi[f(x)+f(2\pi-x)+f(2\pi+x)+\Dcdots{3}+f(2(h-1)\pi-x)+f(2(h-1)\pi+x)+f(2h\pi-x)]\cos sx\,dx.
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{495}{XXVIII}{475}\DHead{475}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}\DSig{}{60\textsuperscript{*}}}%
\Folio{L0495}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0495}{475}}%
\noindent Since this expression for $c_s$ is of the same form as the one given above, we have
\begin{equation*}\tag*{(2)}
c_0+2\Dsum\limits_{s=1}^{s=\infty}c_s=\pi(f(0)+f(2h\pi)+2\Dsum\limits_{s=1}^{s=h-1}f(2s\pi)),
\end{equation*}
the general term $c_s$ on the left-hand side being given by (1). Now consider the integral
\[
\int_{-\infty}^{\infty}\cos(x^2)\,dx=a,
\]
where $a$ is a numerical quantity. In this integral put $x=\frac{z}{2}\sqrt{\frac{n}{2\pi}}$, where $z$ denotes the new variable and $n$ is a positive integer divisible by 4. We then obtain
\[
\int_{-\infty}^{\infty}\cos\left(\frac{n}{8\pi}z^2\right)dz=2a\sqrt{\frac{2\pi}{n}}.
\]
Divide this integral into infinitely many integrals whose limits are consecutive multiples of $2\pi$, such as $2s\pi$ and $2(s+1)\pi$, and put them all in terms of the common limits $0$ and $2\pi$ by replacing $z$ by $2s\pi+z$. This gives
\[
\Dsum\int_0^{2\pi}\cos\frac{n}{8\pi}(2s\pi+z)^2dz=2a\sqrt{\frac{2\pi}{n}},
\]
with $\Dsum$ extending from $s=-\infty$ to $s=\infty$.

Expanding the argument of the cosine, omitting the term $\frac{1}{2}ns^2\pi$, a multiple of $2\pi$, and combining the terms of the sum corresponding to opposite values of $s$, we obtain
\[
\int_0^{2\pi}\cos\left(\frac{n}{8\pi}z^2\right)dz+2\Dsum\int_0^{2\pi}\cos\left(\frac{n}{8\pi}z^2\right)\cos\left(s\frac{nz}{2}\right)dz=2a\sqrt{\frac{2\pi}{n}},
\]
with $\Dsum$ extending from $s=1$ to $s=\infty$. Now putting $nz=2x$ gives
\[
\int_0^{n\pi}\cos\left(\frac{x^2}{2n\pi}\right)dx+2\Dsum\int_0^{n\pi}\cos\left(\frac{x^2}{2n\pi}\right)\cos sx\,dx=a\sqrt{2n\pi}.
\]
Since the integer $n$ is even, the left-hand side is of the same form as that of (2), with $f(x)$ equal to $\cos\left(\frac{x^2}{2n\pi}\right)\cdot$ By virtue of that equation we therefore have
\[
\cos0+\cos\left(\frac{n}{2}\right)^2\frac{2\pi}{n}+2\Dsum\limits_{s=1}^{s=\frac{1}{2}n-1}\cos s^2\frac{2\pi}{n}=a\sqrt{\frac{2n}{\pi}}.
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{496}{XXVIII}{476}\DHead{476}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}}%
\Folio{L0496}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0496}{476}}%
\noindent Noting that $\cos s^2\frac{2\pi}{n}=\cos(n-s)^2\frac{2\pi}{n}$, we can put the preceding equation in the simpler form
\[
\Dsum\limits_{s=0}^{s=n-1}\cos s^2\frac{2\pi}{n}=a\sqrt{\frac{2n}{\pi}}.
\]
To determine the quantity $a$, which is independent of $n$, it suffices to give $n$ a particular value. Putting $n=4$, for example, gives $a=\sqrt{\frac{1}{2}\pi}$. Thus for every integer $n=4\mu$ we finally have
\[
\Dsum\limits_{s=0}^{s=n-1}\cos s^2\frac{2\pi}{n}=\sqrt{n}.
\]
Proceeding in the same way with the integral $\int_{-\infty}^{\infty}\sin(x^2)\,dx$, we also find
\[
\Dsum\limits_{s=0}^{s=n-1}\sin s^2\frac{2\pi}{n}=\sqrt{n}.
\]

A similar analysis would readily give sums like these when $n$ is of any of the three forms $4\mu+1$, $4\mu+2$, $4\mu+3$, but it is even simpler to reduce these cases to that in which $n$ has the form $4\mu$.

To do so, let $n$ and $m$ be any two integers, with the first assumed positive, and put
\[
\Dsum\limits_{s=0}^{s=n-1}e^{s^2\frac{2m\pi i}{n}}=\varphi(m,n),
\]
where $i$ denotes the imaginary quantity $\sqrt{-1}$ for brevity.

The function $\varphi(m,n)$ has several remarkable properties. First, if $m'$ denotes a third integer such that $m'\equiv m\Dmod{n}$, we plainly have
\begin{equation*}\tag*{(3)}
\varphi(m,n)=\varphi(m',n).
\end{equation*}
We have also, assuming $c$ relatively prime to $n$,
\begin{equation*}\tag*{(4)}
\varphi(m,n)=\varphi(c^2m,n).
\end{equation*}
This follows because the expression $cs$, on setting successively
\[
s=0,\ 1,\ \Ddots{3},\ n-1,
\]
gives the same numbers as remainders on division by $n$.

A third property is expressed by the equation
\begin{equation*}\tag*{(5)}
\varphi(m,n)\varphi(n,m)=\varphi(1,mn),
\end{equation*}
which assumes that the integers $n$ and $m$ are both positive and relatively prime.%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{497}{XXVIII}{477}\DHead{477}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}}%
\Folio{L0497}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0497}{477}}%
Indeed, since
\[
\Dsum\limits_{s=0}^{s=n-1} e^{s^2\frac{2m\pi i}{n}}=\varphi(m,\,n),\qquad
\Dsum\limits_{t=0}^{t=m-1} e^{t^2\frac{2n\pi i}{m}}=\varphi(n,\,m),
\]
multiplying gives
\[
\Dsum\Dsum e^{(m^2s^2+n^2t^2)\frac{2\pi i}{mn}}=\varphi(m,\,n)\varphi(n,\,m),
\]
or, on adding to the exponent the expression $2st\pi i$, a multiple of $2\pi i$,
\[
\Dsum\Dsum e^{(ms+nt)^2\frac{2\pi i}{mn}}=\varphi(m,\,n)\varphi(n,\,m).
\]
The binomial $ms+nt$ may be replaced by its remainder on division by $mn$. Since $m$ and $n$ are relatively prime, it is easy to see that the values of this remainder within the limits of the double summation coincide, disregarding order, with the terms of the sequence $0,\ 1,\ 2,\ \Ddots{3},\ mn-1$. The result therefore takes the form of a single sum, and we have
\[
\Dsum\limits_{s=0}^{s=mn-1} e^{s^2\frac{2\pi i}{mn}}=\varphi(m,\,n)\varphi(n,\,m),
\]
as required.

By virtue of the equations just established, one readily obtains the value of $\varphi(1,n)$ whatever the form of the integer $n$. Assuming first $n=4\mu$, we have, by the sums evaluated above,
\[
\varphi(1,\,n)=(1+i)\sqrt{n}.
\]
Next let $n$ be an odd integer. Putting $m=4$ in (5) gives
\[
\varphi(4,\,n)\varphi(n,\,4)=\varphi(1,\,4n).
\]
By the preceding equation the right-hand side equals $2(1+i)\sqrt{n}$. On the other hand, by (3) and (4) the two expressions $\varphi(4,n)$, $\varphi(n,4)$ may be replaced, the first by $\varphi(1,n)$ and the second by $\varphi(1,4)$ or $\varphi(3,4)$ according as $n$ is of the form $4\mu+1$ or $4\mu+3$. Now it is easy to see that
\[
\varphi(1,\,4)=2(1+i),\qquad \varphi(3,\,4)=2(1-i).
\]
We conclude that
\[
\varphi(1,\,n)=\sqrt{n},\quad n=4\mu+1;\qquad \varphi(1,\,n)=i\sqrt{n},\quad n=4\mu+3.
\]
It remains to consider the case where $n$ has the form $4\mu+2$. In that case, since $\frac{n}{2}$ and 2 are relatively prime, (5) gives%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{498}{XXVIII}{478}\DHead{478}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}}%
\Folio{L0498}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0498}{478}}%
\[
\varphi\left(2,\,\frac{n}{2}\right)\cdot\varphi\left(\frac{n}{2},\,2\right)=\varphi(1,\,n),
\]
and since on the other hand $\varphi\left(\frac{n}{2},\,2\right)=\varphi(1,\,2)=0$, it follows that
\[
\varphi(1,\,n)=0.
\]
Let us consider in particular the case where $n$ is an odd prime $p$, and let $a$ and $b$ denote the quadratic residues and non-residues of $p$, respectively, that are less than that prime. Noting that the expression $i^{\left(\frac{p-1}{2}\right)^2}$ reduces to 1 or $i$ according as $p$ is of the form $4\mu+1$ or $4\mu+3$, we then have
\[
\varphi(1,\,p)=i^{\left(\frac{p-1}{2}\right)^2}\sqrt{p},
\]
which, on replacing $s^2$ by its remainder, can be put in the form
\[
1+2\Dsum e^{a\frac{2\pi i}{p}}=i^{\left(\frac{p-1}{2}\right)^2}\sqrt{p},
\]
with the sign $\Dsum$ extending over all values of $a$. If $m$ denotes an integer not divisible by $p$, then by replacing $ms^2$ by its remainder we likewise have
\[
\varphi(m,\,p)=1+2\Dsum e^{a\frac{2\pi i}{p}}\qquad\text{or}\qquad\varphi(m,\,p)=1+2\Dsum e^{b\frac{2\pi i}{p}},
\]
according as
\[
\Dleg{m}{p}=1\qquad\text{or}\qquad\Dleg{m}{p}=-1.
\]
Since on the other hand
\[
\Dsum e^{a\frac{2\pi i}{p}}+\Dsum e^{b\frac{2\pi i}{p}}=-1,
\]
we can combine the two results in the formula
\[
\varphi(m,\,p)=\Dleg{m}{p}i^{\left(\frac{p-1}{2}\right)^2}\sqrt{p}.
\]
Putting the expression $\varphi(m,p)$ in terms of the remainder of $s^2$ gives the following form,
\[
\varphi(m,\,p)=1+2\Dsum e^{a\frac{2m\pi i}{p}}
\]
and comparison of the two equations then gives
\[
1+2\Dsum e^{a\frac{2m\pi i}{p}}=\Dleg{m}{p}i^{\left(\frac{p-1}{2}\right)^2}\sqrt{p}.
\]
If we now observe that plainly $\Dsum e^{a\frac{2m\pi i}{p}}+\Dsum e^{b\frac{2m\pi i}{p}}=-1$, the preceding equation can be changed to
\[
1+2\Dsum e^{b\frac{2m\pi i}{p}}=-\Dleg{m}{p}i^{\left(\frac{p-1}{2}\right)^2}\sqrt{p}.
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{499}{XXVIII}{479}\DHead{479}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}}%
\Folio{L0499}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0499}{479}}%
\noindent Subtracting this equation from the preceding one and dividing the result by 2, we finally obtain
\[
\Dsum e^{a\frac{2m\pi i}{p}}-\Dsum e^{b\frac{2m\pi i}{p}}=\Dleg{m}{p}i^{\left(\frac{p-1}{2}\right)^2}\sqrt{p}.
\]
This equation holds whatever the integer $m$, provided it is not divisible by $p$. When $m$ is a multiple of $p$, the left-hand side is plainly zero. We shall write the equation more briefly as follows.
\begin{equation*}
\tag*{(6)}
\Dsum\Dleg{g}{p}e^{g\frac{2m\pi i}{p}}=\Dleg{m}{p}i^{\left(\frac{p-1}{2}\right)^2}\sqrt{p},
\end{equation*}
where the summation extends from $g=1$ to $g=p-1$.

\par\Needspace{6\baselineskip}%
\begin{center}
\S.~10.
\end{center}

By the results of \S.~8, where we showed that determining the number $h$ of quadratic forms corresponding to an arbitrary determinant always reduces to the same question for a determinant with no square divisor and for forms of the first kind, we need only consider the 4 determinants
\[
P,\quad 2P,\quad -P,\quad -2P,
\]
where $P=pp'p''\ \Ddots{3}$ denotes a positive odd integer whose prime factors $p,\ p',\ p'',\ \Ddots{3}$ are all distinct.

It is important to observe that the letter $P$ as just defined has the same meaning as in \S\S.~5 and 6 when the determinant, which we shall still denote by $D$, is positive. In the case of negative $D$, however, that letter as used in the cited sections corresponds to what we now denote by $-P$. This leaves unchanged the expression $\Dleg{n}{P}$ in (19) of \S.~6 and the value of $\varepsilon$ fixed by (9) of the same section, which is $+1$ or $-1$ according as the determinant, with all square divisors removed, is odd or even. The value of $\delta$, however, depends on the remainder of $P$, taken with its sign, on division by 4. Thus if for brevity we put
\[
V=\Dsum\delta^{\frac{1}{2}(n-1)}\varepsilon^{\frac{1}{8}(n^2-1)}\Dleg{n}{P}\frac{1}{n},
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{500}{XXVIII}{480}\DHead{480}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}}%
\Folio{L0500}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0500}{480}}%
\noindent where the sign $\Dsum$ extends over all positive odd integers $n$ relatively prime to $P$, the values $\delta=\pm1$, $\varepsilon=\pm1$ to be used in the series $V$ contained in (19) or (23), according as the determinant is negative or positive, are determined as follows.
\[
\begin{array}{l}
\left.\begin{array}{l@{\qquad}l}
D=P, & P=4\mu+1\\
D=-P, & P=4\mu+3
\end{array}\right\}\delta=1,\quad\varepsilon=1;\\
\left.\begin{array}{l@{\qquad}l}
D=P, & P=4\mu+3\\
D=-P, & P=4\mu+1
\end{array}\right\}\delta=-1,\quad\varepsilon=1;\\
\left.\begin{array}{l@{\qquad}l}
D=2P, & P=4\mu+1\\
D=-2P, & P=4\mu+3
\end{array}\right\}\delta=1,\quad\varepsilon=-1;\\
\left.\begin{array}{l@{\qquad}l}
D=2P, & P=4\mu+3\\
D=-2P, & P=4\mu+1
\end{array}\right\}\delta=-1,\quad\varepsilon=-1.
\end{array}
\]
With this understood, we must consider in turn the four combinations given by the simultaneous equations $\delta=\pm1$, $\varepsilon=\pm1$.

I. First assume $\delta=1$, $\varepsilon=1$. Dividing the series $V$ by $\left(1-\Dleg{2}{P}\frac{1}{2}\right)$ gives
\[
\frac{V}{1-\Dleg{2}{P}\frac{1}{2}}=\Dsum\Dleg{n}{P}\frac{1}{n},
\]
where the sign $\Dsum$ extends over all positive integers $n$ relatively prime to $P$, even or odd.

Expressing the series as an integral, as in \S.~1, we have
\[
\frac{V}{1-\Dleg{2}{P}\frac{1}{2}}=-\int_0^1\frac{\frac{1}{x}f(x)dx}{x^P-1},
\]
where, for brevity, we put $f(x)=\Dsum\Dleg{n}{P}x^n$, with the sign $\Dsum$ extending over the integers just described that are less than $P$. Applying the ordinary method of decomposition to this integral gives
\[
\frac{V}{1-\Dleg{2}{P}\frac{1}{2}}=-\frac{1}{P}\Dsum f\left(e^{\frac{2m\pi i}{P}}\right)\int_0^1\frac{dx}{x-e^{\frac{2m\pi i}{P}}},
\]
where the sign $\Dsum$ extends over all integers $m$ from $m=0$ to $m=P-1$.

We therefore need only find the function $f\left(e^{\frac{2m\pi i}{P}}\right)=\Dsum\Dleg{n}{P}e^{\frac{n}{P}2m\pi i}$.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{501}{XXVIII}{481}\DHead{481}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}\DSig{G. Lejeune Dirichlet’s Works.}{61}}%
\Folio{L0501}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0501}{481}}%
To do so, let us put the fraction $\frac{n}{P}$ occurring in the exponent in the form
\[
\frac{n}{P}=\mu+\frac{g}{p}+\frac{g'}{p'}+\Dcdots{3},
\]
where $\mu$ is a positive or negative integer and $g,\ g',\ \Ddots{3}$ denote positive integers less than $p,\ p',\ \Ddots{4}$, respectively. As is known, this can be done in only one way (\textit{Disq. arith.} 311), and since $n$ is relatively prime to $P$, none of the integers $g,\ g',\ \Ddots{3}$ can be zero. It is also easy to see that, on giving $n$ all the values it is to take in the summation, $g,\ g',$ \Ddots{2}\kern.16em: take all the combinations that can be formed with the integers from $g=1$ to $g=p-1$, from $g'=1$ to $g'=p'-1$, etc. As for the integer $\mu$, we may disregard it because in the exponent it is multiplied by $2m\pi i$. If we now put for the moment $\frac{P}{p}=r$, $\frac{P}{p'}=r'$, \Ddots{3}, the preceding equation gives
\[
n\equiv gr+g'r'+\Dcdots{3}\Dmod{P},
\]
whence we deduce the equalities
\[
\Dleg{n}{p}=\Dleg{g}{p}\Dleg{r}{p},\quad\Dleg{n}{p'}=\Dleg{g'}{p'}\Dleg{r'}{p'},\quad\Ddots{3}
\]
by means of which the function $f\left(e^{\frac{2m\pi i}{P}}\right)$ becomes the product $\Dleg{r}{p}\Dleg{r'}{p'}\Dcdots{3}$ multiplied by the sums
\[
\Dsum\Dleg{g}{p}e^{g\frac{2m\pi i}{p}},\quad\Dsum\Dleg{g'}{p'}e^{g'\frac{2m\pi i}{p'}},\quad\Ddots{4}
\]
Replacing these sums by their values given in (6) of the preceding section, we obtain
\[
f\left(e^{\frac{2m\pi i}{P}}\right)=\Dleg{r}{p}\Dleg{r'}{p'}\Dcdots{3}\,i^{\left(\frac{p-1}{2}\right)^2+\left(\frac{p'-1}{2}\right)^2+\Dcdots{3}}\Dleg{m}{P}\sqrt{P}
\]
on the assumption that $m$ is relatively prime to $P$. Otherwise $f\left(e^{\frac{2m\pi i}{P}}\right)$ vanishes because at least one of the preceding sums is zero. As for the product $\Dleg{r}{p}\Dleg{r'}{p'}\Dcdots{3}$, it consists of as many partial products of the form $\Dleg{p}{p'}\Dleg{p'}{p}$ as there are ways of combining the numbers $p,\ p',\ \Ddots{3}$ two%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{502}{XXVIII}{482}\DHead{482}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}}%
\Folio{L0502}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0502}{482}}%
at a time. Now, since
\[\Dleg{p}{p'}\Dleg{p'}{p}=(-1)^{\frac{p-1}{2}\frac{p'-1}{2}}=i^{2\frac{p-1}{2}\frac{p'-1}{2}},\]
the expression multiplying $\Dleg{m}{P}\sqrt{P}$ in the equation obtained above can be put in the form
\[i^{\left(\frac{p-1}{2}+\frac{p'-1}{2}+\Dcdots{3}\right)^2}=i^{\left(\frac{P-1}{2}\right)^2}.\]
Thus we have finally
\begin{equation*}
f\left(e^{\frac{2m\pi i}{P}}\right)=0\quad\text{or}\quad f\left(e^{\frac{2m\pi i}{P}}\right)=i^{\left(\frac{P-1}{2}\right)^2}\Dleg{m}{P}\sqrt{P},\tag*{(1)}
\end{equation*}
according as $m$ does or does not have a nontrivial common divisor with $P$. Substituting this value and noting that as long as $m<P$ we have
\[\int_0^1\frac{dx}{x-e^{\frac{2m\pi i}{P}}}=\log\left(2\sin\frac{m\pi}{P}\right)+\frac{\pi}{2}\left(1-\frac{2m}{P}\right)i,\]
we obtain
\[\frac{V}{1-\Dleg{2}{P}\frac{1}{2}}=-\frac{i^{\left(\frac{P-1}{2}\right)^2}}{\sqrt{P}}\Dsum\Dleg{m}{P}\left\{\log\left(2\sin\frac{m\pi}{P}\right)+\frac{\pi}{2}\left(1-\frac{2m}{P}\right)i\right\},\]
where the sum extends over all integers $m$ less than and relatively prime to $P$. The preceding equation simplifies on noting that $\Dsum\Dleg{m}{P}=0$, and becomes
\[\frac{V}{1-\Dleg{2}{P}\frac{1}{2}}=-\frac{i^{\left(\frac{P-1}{2}\right)^2}}{\sqrt{P}}\Dsum\Dleg{m}{P}\left(\log\sin\frac{m\pi}{P}-\frac{m\pi}{P}i\right).\]
Since the left-hand side is real, the imaginary terms must cancel on the right, as is also easy to check.

Let us now distinguish the two forms that $P$ can take by assuming successively $P=4\mu+1$ and $P=4\mu+3$. We then have
\begin{equation*}
\left\{\begin{array}{>{\displaystyle}l@{\qquad}>{\displaystyle}l}
P=4\mu+1, & V=-\frac{1}{\sqrt{P}}\left(1-\Dleg{2}{P}\frac{1}{2}\right)\Dsum\Dleg{m}{P}\log\sin\frac{m\pi}{P},\\[2ex]
P=4\mu+3, & V=-\frac{\pi}{(\sqrt{P})^3}\left(1-\Dleg{2}{P}\frac{1}{2}\right)\Dsum\Dleg{m}{P}m,
\end{array}\right.\tag*{($a$)}
\end{equation*}
where the sign $\Dsum$ still extends over the integers $m$ less than and relatively prime to $P$.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{503}{XXVIII}{483}\DHead{483}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}\DSig{}{61\textsuperscript{*}}}%
\Folio{L0503}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0503}{483}}%
II. Next let $\delta=-1$, $\varepsilon=1$. Since the factor multiplying $\frac{1}{n}$ in the series $V$ is the same for values of $n$ differing by a multiple of $4P$, we have by what was said in \S.~1
\[V=-\int_0^1\frac{\frac{1}{x}F(x)dx}{x^{4P}-1},\]
where for brevity we put
\[F(x)=\Dsum(-1)^{\frac{1}{2}(n-1)}\Dleg{n}{P}x^n,\]
with the sign $\Dsum$ extending over all integers $n$ less than and relatively prime to $4P$.

The familiar method of decomposition of rational fractions gives
\[V=-\frac{1}{4P}\Dsum F\left(e^{\frac{2m\pi i}{4P}}\right)\int_0^1\frac{dx}{x-e^{\frac{2m\pi i}{4P}}},\]
where the sign $\Dsum$ extends over all integers from $m=0$ to $m=4P-1$. Thus we need only determine the expression $F\left(e^{\frac{2m\pi i}{4P}}\right)$.

We can do so by reasoning analogous to that used in the preceding part to find $f\left(e^{\frac{2m\pi i}{P}}\right)$, but it is simpler to reduce this case to the one already examined. For this purpose, decompose the fraction $\frac{n}{4P}$ in the exponent as follows.
\[\frac{n}{4P}=\mu+\frac{\gamma}{4}+\frac{n'}{P},\]
Here, if $\gamma$ and $n'$ are positive and less than 4 and $P$, respectively, it is easy to see that the values of $\gamma$ and $n'$ in the sum over $n$ give every combination of integers $\gamma$ less than and relatively prime to 4 with integers $n'$ less than and relatively prime to $P$. From the preceding equation, written in the form
\[n\equiv P\gamma+4n'\Dmod{4P},\]
we easily conclude that
\[(-1)^{\frac{1}{2}(n-1)}=(-1)^{\frac{1}{2}(P-1)}(-1)^{\frac{1}{2}(\gamma-1)},\qquad\Dleg{n}{P}=\Dleg{n'}{P}.\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{504}{XXVIII}{484}\DHead{484}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}}%
\Folio{L0504}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0504}{484}}%
Substituting these values, the function $F\left(e^{\frac{2m\pi i}{4P}}\right)$ becomes
\[F\left(e^{\frac{2m\pi i}{4P}}\right)=(-1)^{\frac{1}{2}(P-1)}\Dsum(-1)^{\frac{1}{2}(\gamma-1)}e^{\gamma\frac{2m\pi i}{4}}\pdot\Dsum\Dleg{n'}{P}e^{n'\frac{2m\pi i}{P}}.\]
The second of the two sums on the right-hand side is evidently identical to the function $f\left(e^{\frac{2m\pi i}{P}}\right)$, since $n'$ has the same meaning here as $n$ in the preceding part. The first sum could be deduced from the formulas in \S.~9. But since it has only two terms, corresponding to $\gamma=1$, $3$, we readily see without those formulas that for odd $m$ it reduces to $2i(-1)^{\frac{1}{2}(m-1)}$ and that otherwise it vanishes. Substituting the values of the two sums and at the same time replacing $(-1)^{\frac{1}{2}(P-1)}$ by $(i^2)^{\frac{1}{2}(P-1)}$, we obtain
\begin{equation*}
F\left(e^{\frac{2m\pi i}{4P}}\right)=i^{\left(\frac{P+1}{2}\right)^2}(-1)^{\frac{1}{2}(m-1)}\Dleg{m}{P}\sqrt{4P}\tag*{(2)}
\end{equation*}
on the assumption that $m$ is relatively prime to $4P$. Otherwise the left-hand side vanishes because at least one of the sums just considered is zero. From this result we conclude that
\[V=-\frac{i^{\left(\frac{P+1}{2}\right)^2}}{\sqrt{4P}}\Dsum(-1)^{\frac{1}{2}(m-1)}\Dleg{m}{P}\left(\log2\sin\frac{m\pi}{4P}+i\frac{\pi}{2}\left(1-\frac{m}{2P}\right)\right),\]
where the sum extends over the integers $m$ less than and relatively prime to $4P$. Noting that for these values we have
\[\Dsum(-1)^{\frac{1}{2}(m-1)}\Dleg{m}{P}=0,\]
we put the preceding equation in the simpler form
\[V=-\frac{i^{\left(\frac{P+1}{2}\right)^2}}{\sqrt{4P}}\Dsum(-1)^{\frac{1}{2}(m-1)}\Dleg{m}{P}\left(\log\sin\frac{m\pi}{4P}-i\pi\frac{m}{4P}\right).\]
Now distinguishing the two forms that the number $P$ can have according to its remainder on division by 4, we obtain
\begin{equation*}
\left\{\begin{array}{>{\displaystyle}l@{\qquad}>{\displaystyle}l}
P=4\mu+3, & V=-\frac{1}{\sqrt{4P}}\Dsum(-1)^{\frac{1}{2}(m-1)}\Dleg{m}{P}\log\sin\frac{m\pi}{4P},\\[2ex]
P=4\mu+1, & V=-\frac{\pi}{(\sqrt{4P})^3}\Dsum(-1)^{\frac{1}{2}(m-1)}\Dleg{m}{P}m,
\end{array}\right.\tag*{($b$)}
\end{equation*}
where the sum is over the integers $m$ less than and relatively prime to $4P$.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{505}{XXVIII}{485}\DHead{485}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}}%
\Folio{L0505}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0505}{485}}%
III. The remaining cases, corresponding to $\delta=1$, $\varepsilon=-1$ and to $\delta=-1$, $\varepsilon=-1$, are entirely analogous to those just treated, so we shall indicate the calculation for them briefly. First retaining both possibilities in $\delta=\pm1$, we have
\[V=-\int_0^1\frac{\frac{1}{x}\Dsum\delta^{\frac{1}{2}(n-1)}(-1)^{\frac{1}{8}(n^2-1)}\Dleg{n}{P}x^n}{x^{8P}-1}dx,\]
where the sign $\Dsum$ extends over the integers $n$ less than and relatively prime to $8P$. It follows that
\[V=-\frac{1}{8P}\Dsum A_m\int_0^1\frac{dx}{x-e^{\frac{2m\pi i}{8P}}},\]
where the sign $\Dsum$ refers to the integers from $m=0$ to $m=8P-1$, inclusive, and $A_m$ denotes, for brevity, the sum
\[\Dsum\delta^{\frac{1}{2}(n-1)}(-1)^{\frac{1}{8}(n^2-1)}\Dleg{n}{P}e^{\frac{n}{8P}2m\pi i},\]
extending over the integers $n$ defined above. On putting
\[\frac{n}{8P}=\mu+\frac{\gamma}{8}+\frac{n'}{P},\]
it is easy to see that $n$ takes all the values to which the summation must extend if we combine the integers $\gamma$ less than and relatively prime to 8 with the integers $n'$ less than and relatively prime to $P$. Noting further that by \S.~2 the congruence $n\equiv P\gamma+8n'\Dmod{8P}$ implies the equations
\begin{gather*}
\delta^{\frac{1}{2}(n-1)}=\delta^{\frac{1}{2}(P-1)}\delta^{\frac{1}{2}(\gamma-1)},\qquad(-1)^{\frac{1}{8}(n^2-1)}=(-1)^{\frac{1}{8}(P^2-1)}(-1)^{\frac{1}{8}(\gamma^2-1)},\\
\Dleg{n}{P}=\Dleg{2}{P}\Dleg{n'}{P}=(-1)^{\frac{1}{8}(P^2-1)}\Dleg{n'}{P},
\end{gather*}
we can write the expression $A_m$ in the form
\[A_m=\delta^{\frac{1}{2}(P-1)}f\left(e^{\frac{2m\pi i}{P}}\right)\Dsum\delta^{\frac{1}{2}(\gamma-1)}(-1)^{\frac{1}{8}(\gamma^2-1)}e^{\gamma\frac{2m\pi i}{8}}.\]
Thus it remains only to find the sum over $\gamma$. It could be deduced from the preceding section, but since it consists of only a finite number of terms corresponding to $\gamma=1$, $3$, $5$, $7$, we see at once that when $\delta=1$ the sum is zero or $(-1)^{\frac{1}{8}(m^2-1)}\sqrt{8}$, and that when $\delta=-1$,%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{506}{XXVIII}{486}\DHead{486}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}}%
\Folio{L0506}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0506}{486}}%
it is zero or $(-1)^{\frac{1}{2}(m-1)+\frac{1}{8}(m^2-1)}i\sqrt{8}$ according as $m$ is even or odd. We deduce the two equations
\begin{align*}
\Dsum(-1)^{\frac{1}{8}(n^2-1)}\Dleg{n}{P}e^{n\frac{2m\pi i}{8P}}&=(-1)^{\frac{1}{8}(m^2-1)}\Dleg{m}{P}i^{\left(\frac{P-1}{2}\right)^2}\sqrt{8P},\tag*{(3)}\\
\Dsum(-1)^{\frac{1}{2}(n-1)+\frac{1}{8}(n^2-1)}\Dleg{n}{P}e^{n\frac{2m\pi i}{8P}}&=(-1)^{\frac{1}{2}(m-1)+\frac{1}{8}(m^2-1)}\Dleg{m}{P}i^{\left(\frac{P+1}{2}\right)^2}\sqrt{8P},\tag*{(4)}
\end{align*}
which assume $m$ relatively prime to $8P$. Otherwise their right-hand sides must be replaced by zero. With these expressions the calculation is completed as in the cases already considered, and we find
\begin{equation*}
\left\{\begin{array}{l}
\delta=1,\quad\varepsilon=-1\left\{\begin{array}{>{\displaystyle}l@{\qquad}>{\displaystyle}l}
P=4\mu+1, & V=-\frac{1}{\sqrt{8P}}\Dsum(-1)^{\frac{1}{8}(m^2-1)}\Dleg{m}{P}\log\sin\frac{m\pi}{8P},\\[2ex]
P=4\mu+3, & V=-\frac{\pi}{(\sqrt{8P})^3}\Dsum(-1)^{\frac{1}{8}(m^2-1)}\Dleg{m}{P}m,
\end{array}\right.\\[6ex]
\delta=-1,\ \varepsilon=-1\left\{\begin{array}{>{\displaystyle}l@{\qquad}>{\displaystyle}l}
P=4\mu+3, & V=-\frac{1}{\sqrt{8P}}\Dsum(-1)^{\frac{1}{2}(m-1)+\frac{1}{8}(m^2-1)}\Dleg{m}{P}\log\sin\frac{m\pi}{8P},\\[2ex]
P=4\mu+1, & V=-\frac{\pi}{(\sqrt{8P})^3}\Dsum(-1)^{\frac{1}{2}(m-1)+\frac{1}{8}(m^2-1)}\Dleg{m}{P}m,
\end{array}\right.
\end{array}\right.\tag*{($c$)}
\end{equation*}
where the sums extend over the integers $m$ less than and relatively prime to $8P$.

IV. We shall now solve the same question by the first of the two methods indicated above, namely by trigonometric series, restricting ourselves for brevity to the series $V$ corresponding to negative determinants.

First let $\delta=1$, $\varepsilon=1$, $P=4\mu+3$. Then we have
\[V=\Dsum\Dleg{n}{P}\frac{1}{n},\]
with the sign $\Dsum$ referring to odd integers $n$ relatively prime to $P$. From (1), for a number $P$ of the form $4\mu+3$, we have
\[\frac{1}{\sqrt{P}}\Dsum\Dleg{m}{P}\sin n\frac{2m\pi}{P}=\Dleg{n}{P}\quad\text{or}\quad=0,\]
according as $n$ is or is not relatively prime to $P$, the sign $\Dsum$ extending over the integers $m$ less than and relatively prime to $P$. If in the series $V$ we put this expression in place of $\Dleg{n}{P}$, we may extend the sum over $n$ to all odd integers, since the preceding expression vanishes for values of%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{507}{XXVIII}{487}\DHead{487}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}}%
\Folio{L0507}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0507}{487}}%
$n$ that are not relatively prime to $P$. Interchanging the order of the two sums, we obtain
\[V=\frac{1}{\sqrt{P}}\Dsum\Dleg{m}{P}\Dsum\frac{1}{n}\sin n\,\frac{2m\pi}{P}.\]
The sum to be evaluated first can be found from the familiar result that the series
\begin{equation*}
\frac{\sin x}{1}+\frac{\sin 3x}{3}+\frac{\sin 5x}{5}+\Dcdots{3}
\tag*{(5)}
\end{equation*}
has the value $\frac{\pi}{4}$ or $-\frac{\pi}{4}$ according as $x$ lies between $0$ and $\pi$ or between $\pi$ and $2\pi$. Distinguishing the values of $m$ less than $\frac{1}{2}P$ from those greater than $\frac{1}{2}P$, and denoting them by $m'$ and $m''$, respectively, we obtain
\[V=\frac{\pi}{4\sqrt{P}}\left(\Dsum\Dleg{m'}{P}-\Dsum\Dleg{m''}{P}\right).\]
Since in the second sum $m''$ can plainly be replaced by $P-m'$, and since with $P$ of the form $4\mu+3$ we have
\[\Dleg{P-m'}{P}=\Dleg{-1}{P}\Dleg{m'}{P}=-\Dleg{m'}{P},\]
we obtain
\[V=\frac{\pi}{2\sqrt{P}}\Dsum\Dleg{m'}{P},\]
an expression different in form from the one found above. Had we divided by $\left(1-\Dleg{2}{P}\frac{1}{2}\right)$ before summing, we would have reached the same result as by the other method.

Next let $\delta=-1$, $\varepsilon=1$, $P=4\mu+1$. Then we have
\[V=\Dsum(-1)^{\frac{1}{2}(n-1)}\Dleg{n}{P}\frac{1}{n},\]
where $n$ may take only values relatively prime to $4P$. Equation (2) gives in this case
\[\frac{1}{\sqrt{4P}}\Dsum(-1)^{\frac{1}{2}(m-1)}\Dleg{m}{P}\sin n\,\frac{2m\pi}{4P}=(-1)^{\frac{1}{2}(n-1)}\Dleg{n}{P}\quad\text{or}\quad=0,\]
according as $n$ is or is not relatively prime to $4P$, the sign $\Dsum$ extending over the integers $m$ less than and relatively prime to $4P$. Substituting this expression into the series $V$,%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{508}{XXVIII}{488}\DHead{488}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}}%
\Folio{L0508}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0508}{488}}%
we obtain
\[V=\frac{1}{\sqrt{4P}}\Dsum(-1)^{\frac{1}{2}(m-1)}\Dleg{m}{P}\Dsum\frac{1}{n}\sin n\,\frac{2m\pi}{4P}.\]
Since the substituted expression vanishes when $n$ is not relatively prime to $4P$, in the sum
\[\Dsum\frac{1}{n}\sin n\,\frac{2m\pi}{4P},\]
we may let $n$ take all positive integer values or only the odd ones, as we please.

On the first assumption, by the equation
\[\tfrac{1}{2}(\pi-x)=\frac{\sin x}{1}+\frac{\sin 2x}{2}+\frac{\sin 3x}{3}+\Dcdots{3}\]
which holds from $x=0$ to $x=2\pi$, we have
\[\Dsum\frac{1}{n}\sin n\,\frac{2m\pi}{4P}=\tfrac{1}{2}\left(\pi-\frac{m\pi}{2P}\right),\]
and hence
\[V=\frac{\pi}{2\sqrt{4P}}\Dsum(-1)^{\frac{1}{2}(m-1)}\Dleg{m}{P}-\frac{\pi}{(\sqrt{4P})^3}\Dsum(-1)^{\frac{1}{2}(m-1)}\Dleg{m}{P}m,\]
or, equivalently, since the first sum is plainly zero,
\[V=-\frac{\pi}{(\sqrt{4P})^3}\Dsum(-1)^{\frac{1}{2}(m-1)}\Dleg{m}{P}m,\]
which agrees with the value obtained by the other method.

If instead $n$ takes only odd values, then by (5), denoting by $m'$ or $m''$ the values of $m$ according as they are less or greater than $2P$, we find
\[V=\frac{\pi}{4\sqrt{4P}}\left(\Dsum(-1)^{\frac{1}{2}(m'-1)}\Dleg{m'}{P}-\Dsum(-1)^{\frac{1}{2}(m''-1)}\Dleg{m''}{P}\right).\]
Putting $4P-m'$ in place of $m''$ and noting that
\[(-1)^{\frac{1}{2}(4P-m'-1)}\Dleg{4P-m'}{P}=-(-1)^{\frac{1}{2}(m'-1)}\Dleg{m'}{P},\]
we obtain this new expression for $V$.
\[V=\frac{\pi}{2\sqrt{4P}}\Dsum(-1)^{\frac{1}{2}(m'-1)}\Dleg{m'}{P}.\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{509}{XXVIII}{489}\DHead{489}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}\DSig{G. Lejeune Dirichlet’s Works.}{62}}%
\Folio{L0509}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0509}{489}}%
Treating the other two cases in the same way, we find, in addition to the results already obtained by the other method, two new results, which we shall collect together with the preceding two.
\begin{equation*}
\left\{\begin{array}{lll>{\displaystyle}l}
\delta=1, & \varepsilon=1,\cdot & P=4\mu+3, & V=\frac{\pi}{2\sqrt{P}}\Dsum\Dleg{m'}{P},\\[3ex]
\delta=-1, & \varepsilon=1, & P=4\mu+1, & V=\frac{\pi}{2\sqrt{4P}}\Dsum(-1)^{\frac{1}{2}(m'-1)}\Dleg{m'}{P},\\[3ex]
\delta=1, & \varepsilon=-1, & P=4\mu+3, & V=\frac{\pi}{2\sqrt{8P}}\Dsum(-1)^{\frac{1}{8}(m'^2-1)}\Dleg{m'}{P},\\[3ex]
\delta=-1, & \varepsilon=-1, & P=4\mu+1, & V=\frac{\pi}{2\sqrt{8P}}\Dsum(-1)^{\frac{1}{2}(m'-1)+\frac{1}{8}(m'^2-1)}\Dleg{m'}{P}.
\end{array}\right.
\tag*{($d$)}
\end{equation*}
The values $m'$ are relatively prime to $P$ and in the last three equations are also odd. As to the limits of the sums, the values of $m'$ must be less than $\frac{1}{2}P$, $2P$, $4P$, $4P$, respectively.

The expressions for $V$ can take many other forms. We obtain different and simpler expressions, for example, if in cases where the general term contains either of the factors
\[(-1)^{\frac{1}{2}(n-1)},\quad(-1)^{\frac{1}{8}(n^2-1)},\]
or both, we retain them in the series and introduce Mr. \textsc{Gauss}’s formulas only to replace the expression $\Dleg{n}{P}$. We shall do this for the last three cases of table ($d$).

In the first of these three cases we have
\[V=\Dsum(-1)^{\frac{1}{2}(n-1)}\Dleg{n}{P}\frac{1}{n},\qquad P=4\mu+1,\]
and (1) then gives
\[\Dsum\Dleg{m}{P}\cos n\,\frac{2m\pi}{P}=\Dleg{n}{P}\sqrt{P}\quad\text{or}\quad=0,\]
according as $n$ is or is not relatively prime to $P$, with $m$ taking all values less than and relatively prime to $P$. Substituting this expression for $\Dleg{n}{P}$ gives
\[V=\frac{1}{\sqrt{P}}\Dsum\Dleg{m}{P}\Dsum(-1)^{\frac{1}{2}(n-1)}\frac{1}{n}\cos n\,\frac{2m\pi}{P},\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{510}{XXVIII}{490}\DHead{490}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}}%
\Folio{L0510}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0510}{490}}%
\noindent where the sum over $n$ can now extend over all positive odd integers. Now it is known that the series
\[\frac{\cos x}{1}-\frac{\cos 3x}{3}+\frac{\cos 5x}{5}-\Dcdots{3}\]
has the values
\[\frac{\pi}{4},\qquad-\frac{\pi}{4},\qquad\frac{\pi}{4},\]
according as $x$ lies in the three intervals
\[0\quad\text{and}\quad\frac{\pi}{2},\qquad\frac{\pi}{2}\quad\text{and}\quad\frac{3\pi}{2},\qquad\frac{3\pi}{2}\quad\text{and}\quad2\pi.\]
If $m'$, $m''$, $m'''$ denote the values of $m$ in the respective intervals
\[0\ \text{ and }\ \tfrac{1}{4}P,\qquad\tfrac{1}{4}P\ \text{ and }\ \tfrac{3}{4}P,\qquad\tfrac{3}{4}P\ \text{ and }\ P,\]
then we have
\[V=\frac{\pi}{4\sqrt{P}}\left[\Dsum\Dleg{m'}{P}-\Dsum\Dleg{m''}{P}+\Dsum\Dleg{m'''}{P}\right].\]
We also plainly have
\[\Dsum\Dleg{m'}{P}=\Dsum\Dleg{m'''}{P}\quad\text{and}\quad\Dsum\Dleg{m'}{P}+\Dsum\Dleg{m''}{P}+\Dsum\Dleg{m'''}{P}=0,\]
whence
\begin{equation*}
V=\frac{\pi}{\sqrt{P}}\Dsum\Dleg{m'}{P},
\tag*{($e$)}
\end{equation*}
where $m'$ denotes values relatively prime to $P$ and between $0$ and $\frac{1}{4}P$.

In the second case we have
\[V=\Dsum(-1)^{\frac{1}{8}(n^2-1)}\Dleg{n}{P}\frac{1}{n},\quad P=4\mu+3.\]
Substituting the value of $\Dleg{n}{P}$ given by (1), we obtain
\[V=\frac{1}{\sqrt{P}}\Dsum\Dleg{m}{P}\Dsum(-1)^{\frac{1}{8}(n^2-1)}\frac{1}{n}\sin n\,\frac{2m\pi}{P},\]
where $n$ can now take all odd values, whether relatively prime to $P$ or%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{511}{XXVIII}{491}\DHead{491}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}\DSig{}{62\textsuperscript{*}}}%
\Folio{L0511}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0511}{491}}%
not. Now summing the series
\[\frac{\sin x}{1}-\frac{\sin 3x}{3}-\frac{\sin 5x}{5}+\frac{\sin 7x}{7}+\Dcdots{3}\]
by the familiar methods gives the respective values
\[0,\qquad\frac{\pi}{2\sqrt{2}},\qquad0,\qquad-\frac{\pi}{2\sqrt{2}},\qquad0,\]
according as $x$ lies in the five intervals
\[0\quad\text{and}\quad\frac{\pi}{4},\qquad\frac{\pi}{4}\quad\text{and}\quad\frac{3\pi}{4},\qquad\frac{3\pi}{4}\quad\text{and}\quad\frac{5\pi}{4},\qquad\frac{5\pi}{4}\quad\text{and}\quad\frac{7\pi}{4},\qquad\frac{7\pi}{4}\quad\text{and}\quad2\pi.\]
Thus denoting by $m'$ the values of $m$ between $\frac{1}{8}P$ and $\frac{3}{8}P$, and by $m''$ those lying between $\frac{5}{8}P$ and $\frac{7}{8}P$, we have
\[V=\frac{\pi}{2\sqrt{2P}}\left[\Dsum\Dleg{m'}{P}-\Dsum\Dleg{m''}{P}\right],\]
or, more simply, since we may replace $m''$ by $P-m'$ and have $\Dleg{P-m'}{P}=-\Dleg{m'}{P}$,
\begin{equation*}
V=\frac{\pi}{\sqrt{2P}}\Dsum\Dleg{m'}{P}.
\tag*{($f$)}
\end{equation*}
Similarly, when $P$ is of the form $4\mu+1$, we find
\begin{equation*}
V=\Dsum(-1)^{\frac{1}{2}(n-1)+\frac{1}{8}(n^2-1)}\Dleg{n}{P}\frac{1}{n}=\frac{\pi}{\sqrt{2P}}\left(\Dsum\Dleg{m'}{P}-\Dsum\Dleg{m''}{P}\right),
\tag*{($g$)}
\end{equation*}
where $m'$ and $m''$ denote the values relatively prime to $P$ in the intervals from $0$ to $\frac{1}{8}P$ and from $\frac{3}{8}P$ to $\frac{1}{2}P$, respectively. It is important to observe that equations ($e$) and ($g$) do not apply when $P=1$.

\par\Needspace{6\baselineskip}%
\begin{center}
\S.~11.
\end{center}

Many other forms could be given to the expression for the series $V$, for negative as well as positive determinants. Since these details present no difficulty, we shall pass straight to enumerating the different theorems that follow from (19) and (23) of \S.~6 once the expressions just obtained are substituted into them.%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{512}{XXVIII}{492}\DHead{492}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}}%
\Folio{L0512}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0512}{492}}%
\begin{center}
\textit{Positive determinants.}
\end{center}
\begin{equation*}
D=P,\quad P=4\mu+1,\quad h=\frac{2-\Dleg{2}{P}}{\log(T+U\sqrt{P})}\log\frac{\Dprod\sin\frac{b\pi}{P}}{\Dprod\sin\frac{a\pi}{P}},\tag*{(I)}
\end{equation*}
Here the integers $m$ less than and relatively prime to $P$ are denoted by $a$ or $b$ according as the upper or lower sign holds in the equation $\Dleg{m}{P}=\pm1$.
\begin{equation*}
D=P,\quad P=4\mu+3,\quad h=\frac{1}{\log(T+U\sqrt{P})}\log\frac{\Dprod\sin\frac{b\pi}{4P}}{\Dprod\sin\frac{a\pi}{4P}},\tag*{(II)}
\end{equation*}
Here the integers $m$ less than and relatively prime to $4P$ are denoted by $a$ or $b$ according as the sign in the equation $(-1)^{\frac{1}{2}(m-1)}\Dleg{m}{P}=\pm1$ is the upper or lower one.
\begin{equation*}
D=2P,\quad P=4\mu+1,\quad h=\frac{1}{\log(T+U\sqrt{2P})}\log\frac{\Dprod\sin\frac{b\pi}{8P}}{\Dprod\sin\frac{a\pi}{8P}},\tag*{(III)}
\end{equation*}
Here the integers $m$ less than and relatively prime to $8P$ are denoted by $a$ or $b$ according as the sign in the equation $(-1)^{\frac{1}{8}(m^2-1)}\Dleg{m}{P}=\pm1$ is the upper or lower one.
\begin{equation*}
D=2P,\quad P=4\mu+3,\quad h=\frac{1}{\log(T+U\sqrt{2P})}\log\frac{\Dprod\sin\frac{b\pi}{8P}}{\Dprod\sin\frac{a\pi}{8P}},\tag*{(IV)}
\end{equation*}
Here the integers $m$ less than and relatively prime to $8P$ are denoted by $a$ or $b$ according as we have $(-1)^{\frac{1}{2}(m-1)+\frac{1}{8}(m^2-1)}\Dleg{m}{P}=+1$ or $=-1$.
\begin{center}
\textit{Negative determinants.}
\end{center}
\begin{equation*}
D=-P,\quad P=4\mu+3,\quad h=\left(2-\Dleg{2}{P}\right)\frac{\Dsum b-\Dsum a}{P}=A-B.\tag*{(V)}
\end{equation*}
In this equation $a$ and $b$ have the same meaning as in the first case, and $A$ and $B$ denote respectively the numbers of values $a$ and $b$ below $\frac{1}{2}P$.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{513}{XXVIII}{493}\DHead{493}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}}%
\Folio{L0513}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0513}{493}}%
\begin{equation*}
D=-P,\quad P=4\mu+1,\quad h=\frac{\Dsum b-\Dsum a}{4P}=\frac{A-B}{2}.\tag*{(VI)}
\end{equation*}
The letters $a$ and $b$ have the same meaning as in the second case, and $A$ and $B$ denote respectively the numbers of values $a$ and $b$ less than $2P$. Also, in this sixth case, if $A'$ and $B'$ denote the numbers of values $a$ and $b$ below $\frac{1}{4}P$, with $a$ and $b$ having the same meanings as in the first case, we have
\[h=2(A'-B').\]
\begin{equation*}
D=-2P,\quad P=4\mu+3,\quad h=\frac{\Dsum b-\Dsum a}{8P}=\frac{A-B}{2}.\tag*{(VII)}
\end{equation*}
The letters $a$ and $b$ have the same meaning as in the third case, and $A$ and $B$ denote respectively the numbers of values $a$ and $b$ less than $4P$. Also, in this seventh case, if $A'$ and $B'$ denote the numbers of values $a$ and $b$ between $\frac{1}{8}P$ and $\frac{3}{8}P$, with $a$ and $b$ having the same meanings as in the first case, we have
\[h=2(A'-B').\]
\begin{equation*}
D=-2P,\quad P=4\mu+1,\quad h=\frac{\Dsum b-\Dsum a}{8P}=\frac{A-B}{2},\tag*{(VIII)}
\end{equation*}
where $a$ and $b$ have the same meaning as in the fourth case, and $A$ and $B$ denote the numbers of values $a$ and $b$ below $4P$. If we also let the letters $a$ and $b$ keep the meanings they have in the first case and denote by $A'$, $B'$ and $A''$, $B''$ the numbers of values $a$, $b$ in the two intervals from $0$ to $\frac{1}{8}P$ and from $\frac{3}{8}P$ to $\frac{1}{2}P$, we have
\[h=2(A'-B'-A''+B'').\]
\DRule

A few remarks remain to be made on these results. First, the expressions for the first four cases, though very simple, are not in the form that shows their true significance. To put them in such a form, we shall consider the first of these cases in particular. The other three give rise to entirely analogous remarks. Let $x$ be an indeterminate and consider the two products
\[\Dprod\left(x-e^{\frac{2a\pi i}{P}}\right),\quad\Dprod\left(x-e^{\frac{2b\pi i}{P}}\right).\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{514}{XXVIII}{494}\DHead{494}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}}%
\Folio{L0514}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0514}{494}}%
\noindent If we put
\[X=\Dprod\left(x-e^{\frac{2a\pi i}{P}}\right)\Dprod\left(x-e^{\frac{2b\pi i}{P}}\right),\]
then the polynomial $X$ is evidently just the left-hand side of the equation obtained by removing the non-primitive roots from the binomial equation $x^P-1=0$. It readily follows that for $x=1$ we have
\[X=1\qquad\text{or}\qquad X=P\]
according as the number of prime factors $p$, $p'$, $p''$, \Ddots{3} of $P$ is greater than unity or equal to it, respectively. (If $P=1$, the determinant is a square, and that case is excluded.)

Thus in the two cases just distinguished we have
\[\Dprod\left(1-e^{\frac{2a\pi i}{P}}\right)\Dprod\left(1-e^{\frac{2b\pi i}{P}}\right)=1\quad\text{or}\quad=P.\]
We also have
\begin{align*}
\Dprod\left(1-e^{\frac{2a\pi i}{P}}\right)&=\Dprod\left(-2i\sin\frac{a\pi}{P}\right)e^{\frac{\pi i}{P}\Dsum a},\\
\Dprod\left(1-e^{\frac{2b\pi i}{P}}\right)&=\Dprod\left(-2i\sin\frac{b\pi}{P}\right)e^{\frac{\pi i}{P}\Dsum b};
\end{align*}
Hence, noting that the values $a$ and $b$ are equal in number, that the sequence of values $a$ always includes the complement of each number $a$, namely $P-a$, and that the same holds for the sequence of values $b$, we conclude that
\[\frac{\Dprod\sin\frac{b\pi}{P}}{\Dprod\sin\frac{a\pi}{P}}=\frac{\Dprod\left(1-e^{\frac{2b\pi i}{P}}\right)}{\Dprod\left(1-e^{\frac{2a\pi i}{P}}\right)},\]
and then, taking account of an earlier equation,
\[\frac{\Dprod\sin\frac{b\pi}{P}}{\Dprod\sin\frac{a\pi}{P}}=\Dprod\left(1-e^{\frac{2b\pi i}{P}}\right)^2\quad\text{or}\quad=\frac{1}{P}\Dprod\left(1-e^{\frac{2b\pi i}{P}}\right)^2\]
according to the two cases already distinguished. Determining $h$ therefore depends on the product
\[\Dprod\left(1-e^{\frac{2b\pi i}{P}}\right).\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{515}{XXVIII}{495}\DHead{495}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}}%
\Folio{L0515}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0515}{495}}%
Now it follows from a known theorem of Mr. \textsc{Gauss}, which is easily extended to a composite number $P$, that the polynomial
\[\Dprod\left(x-e^{\frac{2b\pi i}{P}}\right)\]
is always of the form $\frac{1}{2}(Y+Z\sqrt{P})$, where $Y$ and $Z$ are polynomials with integer coefficients. Thus if $Y_1$ and $Z_1$ denote the values of $Y$ and $Z$ at $x=1$, then, on passing from logarithms to numbers, the equation determining $h$ becomes
\[(T+U\sqrt{P})^h=\left(\frac{Y_1+Z_1\sqrt{P}}{2}\right)^{4-2\Dleg{2}{P}}\quad\text{or}\quad(T+U\sqrt{P})^h=\left(\frac{Y_1+Z_1\sqrt{P}}{2\sqrt{P}}\right)^{4-2\Dleg{2}{P}},\]
according as the number of prime factors of $P$ is greater than unity or equal to it, respectively.

In this form the results for a positive determinant will appear quite remarkable, if, as a distinguished mathematician has said, the interest of arithmetical investigations stems not only from the difficulty of the subject but above all from the close relations these investigations disclose between theories one would scarcely suspect of having anything in common.

The polynomials $Y$ and $Z$ can be calculated either by Mr. \textsc{Gauss}’s method or by a method used by \textsc{Legendre}, based on the familiar relations between the coefficients of an equation and the sums of like powers of its roots. With these relations one can readily obtain the coefficients of an equation in succession when the sums of the powers of its roots are known, as here, where the sum of the $m$\textsuperscript{th} powers of the roots of the equation
\[\Dprod\left(x-e^{\frac{2b\pi i}{P}}\right)=0\]
follows without difficulty from formula (1) of the preceding section.

In this way, taking $P=3\cdot11$ for example, we find
\begin{align*}
Y&=2x^{10}-x^9+8x^8+5x^7+2x^6+14x^5+2x^4+5x^3+8x^2-x+2,\\
Z&=x^9+x^7+2x^6+2x^4+x^3+x,
\end{align*}
and hence
\[Y_1=46,\qquad Z_1=8,\]
and since $\Dleg{2}{P}=1$,
\[\left(\frac{Y_1+Z_1\sqrt{P}}{2}\right)^{4-2\Dleg{2}{P}}=(23+4\sqrt{33})^2.\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{516}{XXVIII}{496}\DHead{496}{\footnotesize APPLICATIONS OF INFINITESIMAL ANALYSIS TO NUMBER THEORY.}}%
\Folio{L0516}{Volume I\enspace / \enspace XXVIII}{contents-b}{\PrintNumber{L0516}{496}}%
\noindent On the other hand, we have
\[T+U\sqrt{P}=23+4\sqrt{33},\]
whence $h=2$, as is indeed correct, the forms corresponding to the determinant $33$ being $x^2-33y^2$, $33x^2-y^2$.

To give an example in which $P$ is a prime, let $P=17$. We then find $Y_1=34$, $Z_1=8$, and the expression
\[\left(\frac{Y_1+Z_1\sqrt{P}}{2\sqrt{P}}\right)^{4-2\Dleg{2}{P}}\]
becomes $(4+\sqrt{17})^2=33+8\sqrt{17}$, which is the first power of $T+U\sqrt{P}$, as it should be, since for the determinant $17$ there is only the one form $x^2-17y^2$.

The expressions for $h$ for negative determinants need no explanation. We shall add only that in a particular case under No. V the result had already been indicated by Mr. \textsc{Jacobi}. (See \textsc{Crelle}’s Journal, vol. IX.)

We shall conclude this memoir by indicating an application of the expressions for $h$ in the case of negative determinants. It is known that when an integer $k$ can be decomposed into three squares, or in other words when the equation $x^2+y^2+z^2=k$ is soluble, the number of its solutions depends on the number of forms with determinant $-k$. The theorems specifying this dependence were first discovered by \textsc{Legendre} in the simplest cases and by induction. Mr. \textsc{Gauss} then proved them very ingeniously in general in the 5\textsuperscript{th} section of his work. Comparing these theorems with the results reached in this section and in \S.~8, and simply eliminating the number of quadratic forms that occurs in both, gives new expressions for the number of solutions of the equation $x^2+y^2+z^2=k$, which contain nothing that refers to quadratic forms. I shall confine myself to this remark here and leave the enumeration of the new theorems for another time. Those details will be better placed in another memoir, where I shall try to establish the results directly without bringing in both of the theories just mentioned.
\DRule%
\par\endgroup%
\Needspace{.49\textheight}\bigskip%
\DMarkPage{L0517}{XXIX. Property of quadratic forms}%
\begingroup%
\PrintInfo{\DPage{517}{XXIX}{497}\DHead{}{}\DSig{G. Lejeune Dirichlet’s Works.}{63}}%
\PrintInfo{\DPage{518}{XXIX}{498}\DHead{}{}}%
\Folio{L0517}{Volume I\enspace / \enspace XXIX}{contents-b}{\PrintNumber{L0517}{497}--\PrintNumber{L0518}{498}}%
\begin{center}
{\LARGE ON A PROPERTY\\
OF QUADRATIC FORMS.}

\smallskip\smallskip
{\small BY}

\smallskip\smallskip
G. LEJEUNE DIRICHLET.
\end{center}

\smallskip\smallskip

\DBand{Bericht über die Verhandlungen der Königl. Preuss. Akademie der Wissenschaften. 1840 volume, pp. 49---52.}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{519}{XXIX}{499}\DHead{}{}\DSig{}{63\textsuperscript{*}}}%
\Folio{L0519}{Volume I\enspace / \enspace XXIX}{contents-b}{\PrintNumber{L0519}{499}}%
\begin{center}
{\Large\textbf{ON}}\\[2pt]
{\Large\textbf{A PROPERTY OF QUADRATIC FORMS.}}\\[2pt]
{\small [Extract from a memoir read at the Academy of Sciences on 5 March 1840.]}
\end{center}
\DRule

The memoir read here is to be regarded as a continuation of an earlier one, printed in the volume for 1837, in which the first rigorous proof was given of the theorem that every arithmetic progression whose first term and common difference are integers with no common factor contains infinitely many primes\DMark{*)}\PrintNote{L0519-1}{499}{\DMark{*)}\, P. 313 of this edition of G. Lejeune Dirichlet’s Works. \quad K.}. The present memoir extends this theorem to quadratic forms, i.e. expressions of the form $ax^2+2bxy+cy^2$, under the restriction that the given numbers $a$, $2b$, $c$ appearing in them have no common factor.

The principles of the proof of this property, though essentially the same as those used in the cited memoir, require some modifications for this new application. We shall try to indicate them in a particular case. This is the case in which the determinant is a negative prime $-p$ of the form $4n+3$ apart from its sign, and it is also one of the determinants called regular \textit{(determinans regularis, Disq. arith. art. 306, VI)}.

Let $h=2\lambda+1$ be the number of distinct forms that exist for the determinant $-p$. Under the assumption made, they can all be obtained from one of them, $\varphi_1$, by successive composition. These forms, which we shall denote by $\varphi$ and distinguish by their indices, can always be arranged in the following%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{520}{XXIX}{500}\DHead{500}{\footnotesize ON A PROPERTY OF QUADRATIC FORMS.}}%
\Folio{L0520}{Volume I\enspace / \enspace XXIX}{contents-b}{\PrintNumber{L0520}{500}}%
order,
\begin{equation*}
\tag*{(1)}\varphi_{-\lambda},\quad \varphi_{-(\lambda-1)},\quad \Ddots{3},\quad \varphi_{-1},\quad \varphi_0,\quad \varphi_1,\quad \Ddots{3},\quad \varphi_{\lambda-1},\quad \varphi_\lambda,
\end{equation*}
a sequence to be regarded as cyclic, so that $\varphi_\lambda$ is followed again by $\varphi_{-\lambda}$. Each form is composed of the preceding form and the form $\varphi_1$, $\varphi_0$ denotes the principal form $x^2+py^2$, and opposite forms
\[
ax^2+2bxy+cy^2,\qquad ax^2-2bxy+cy^2,
\]
correspond to opposite indices.

Divide all positive odd primes (except $p$) into two classes, the first containing all primes with respect to which $-p$ is a quadratic residue, and the second all the remaining primes. Denote the numbers in the two classes generally by $f$ and $g$, respectively. As is known, it is precisely the primes in the first class that are representable by the forms (1), and each prime $f$ can be represented by the two opposite forms
\[
\varphi_\gamma\quad\text{and}\quad\varphi_{-\gamma},
\]
and only by these. It goes without saying that when $\gamma=0$ these two forms reduce to the principal form. The double value
\[
\pm\gamma
\]
shall be called the index of $f$.

Let further
\[
\frac{2\pi}{h}=\omega,
\]
where $\pi$ has its ordinary meaning, let $t$ be one of the numbers
\begin{equation*}
\tag*{(2)}0,\quad 1,\quad 2,\quad \Ddots{3},\quad \lambda
\end{equation*}
and finally let $s$ be a positive quantity greater than unity. Then the following equation holds, as follows readily from the known theorems on the composition of forms.
\[
2\Dprod\frac{1}{1-\dfrac{1}{g^{2s}}}\cdot\Dprod\frac{1}{1-2\dfrac{\cos t\gamma\omega}{f^s}+\dfrac{1}{f^{2s}}}=\Dsum\frac{1}{\varphi_0^s}+2\cos t\omega\Dsum\frac{1}{\varphi_1^s}+\Dcdots{3}+2\cos\lambda t\omega\Dsum\frac{1}{\varphi_\lambda^s}.
\]
In this equation the first product sign refers to all the primes $g$, the second to all the primes $f$, and $\pm\gamma$ is the index in each instance%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{521}{XXIX}{501}\DHead{501}{\footnotesize ON A PROPERTY OF QUADRATIC FORMS.}}%
\Folio{L0521}{Volume I\enspace / \enspace XXIX}{contents-b}{\PrintNumber{L0521}{501}}%
of $f$. The sign $\Dsum$ means that, in the quadratic form which it precedes, the indeterminate numbers $x$ and $y$ must be assigned all pairs of positive or negative values for which the corresponding value of the form is odd and not divisible by $p$. If for brevity we put
\[
2\Dprod\frac{1}{1-\dfrac{1}{g^{2s}}}=G
\]
denote the right-hand side of the equation by $L_t$, take logarithms of both sides, and expand each logarithm involving $f$ by the familiar formula
\[
-\tfrac{1}{2}\log(1-2z\cos\alpha+z^2)=\frac{z}{1}\cos\alpha+\frac{z^2}{2}\cos2\alpha+\Dcdots{3},
\]
then we obtain
\[
\Dsum\frac{\cos t\gamma\omega}{f^s}+\tfrac{1}{2}\Dsum\frac{\cos2t\gamma\omega}{f^{2s}}+\Dcdots{3}=-\tfrac{1}{2}\log G+\tfrac{1}{2}\log L_t.
\]

Like the earlier equation, this general equation comprises $\lambda+1$ particular equations corresponding to the different values (2) of $t$. Multiply these particular equations in order by
\[
1,\quad 2\cos\mu\omega,\quad 2\cos2\mu\omega,\quad \Ddots{3},\quad 2\cos\lambda\mu\omega
\]
and add them, taking $\mu$ to be one of the numbers 1, 2, \Ddots{3}, $\lambda$. This gives
\begin{equation*}
\tag*{(3)}\Dsum\frac{1}{f^s}+\tfrac{1}{2}\Dsum\frac{1}{f^{2s}}+\Dcdots{3}=\frac{1}{h}(\log L_0+2\cos\mu\omega\log L_1+\Dcdots{3}+2\cos\lambda\mu\omega\log L_\lambda),
\end{equation*}
where the first sum extends over all primes with index $\pm\mu$, the second over those whose index doubled is congruent to $\pm\mu\Dmod{h}$, and so on. The same procedure gives for $\mu=0$
\begin{equation*}
\tag*{(4)}\Dsum\frac{1}{f^s}+\tfrac{1}{2}\Dsum\frac{1}{f^{2s}}+\Dcdots{3}=-\tfrac{1}{2}\log G+\frac{1}{2h}(\log L_0+2\log L_1+\Dcdots{3}+2\log L_\lambda),
\end{equation*}
where the sums extend respectively over all primes whose indices, multiplied by 1, 2, \Ddots{3}, respectively, are divisible by $h$.

Equations (3) and (4), like those from which they are derived, hold for every value of $s$ greater than 1. Therefore, putting
\[
s=1+\varrho,
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{522}{XXIX}{502}\DHead{502}{\footnotesize ON A PROPERTY OF QUADRATIC FORMS.}}%
\Folio{L0522}{Volume I\enspace / \enspace XXIX}{contents-b}{\PrintNumber{L0522}{502}}%
\noindent where $\varrho$ is assumed positive, we may let the variable $\varrho$ become infinitely small. On examining the expressions under the logarithm signs under this assumption, we find by very simple considerations, which cannot be set out here, that $L_0$ becomes infinite, that $L_t$ approaches a finite nonzero limit if $t$ is different from 0, and that the product $G$ has the same property. It follows at once that the right-hand side, and hence the left-hand side, of each of (3) and (4) becomes infinitely large for infinitely small $\varrho$. Then, just as in the earlier memoir, we conclude that the sum
\[
\Dsum\frac{1}{f^{1+\varrho}}
\]
consists of infinitely many terms, or equivalently that each of the forms (1) represents infinitely many primes.

\DRule%
\par\endgroup%
\Needspace{.49\textheight}\bigskip%
\DMarkPage{L0523}{XXX. Complex numbers, shorter account}%
\begingroup%
\PrintInfo{\DPage{523}{XXX}{503}\DHead{}{}}%
\PrintInfo{\DPage{524}{XXX}{504}\DHead{}{}}%
\Folio{L0523}{Volume I\enspace / \enspace XXX}{contents-b}{\PrintNumber{L0523}{503}--\PrintNumber{L0524}{504}}%
\begin{center}
{\Large INVESTIGATIONS\\
ON THE THEORY OF COMPLEX NUMBERS.\par}

\smallskip
{\small BY}

\smallskip
G. LEJEUNE DIRICHLET.
\end{center}

\smallskip{}
\DBand{Bericht über die Verhandlungen der Königl. Preuss. Akademie der Wissenschaften. 1841 volume, pp.~190---194.}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{525}{XXX}{505}\DHead{}{}\DSig{G. Lejeune Dirichlet’s Works.}{64}}%
\Folio{L0525}{Volume I\enspace / \enspace XXX}{contents-b}{\PrintNumber{L0525}{505}}%
\begin{center}
{\large INVESTIGATIONS\\
ON THE THEORY OF COMPLEX NUMBERS.\par}
{\small [Extract from a memoir read at the Academy of Sciences on 27 May 1841.]\par}
\end{center}
\DRule

These investigations follow earlier work by the author both in method and in results. To make the account to be given here easier to understand, it will be useful to preface it with a brief mention of some of the questions previously treated.

A memoir printed among those of the Academy for 1837\DMark{*)}\PrintNote{L0525-1}{505}{\DMark{*)}\, P.~313 of this edition of G. Lejeune Dirichlet’s Works.\qquad K.} undertook to prove rigorously the theorem, long known and often used as a lemma, that every arithmetic progression whose first term and common difference have no common factor contains infinitely many primes. What is remarkable about the proof given there is that, despite the purely arithmetical nature of the theorem, it depends essentially on the consideration of continuously varying quantities. It starts by forming infinite series which, like those already treated by \textsc{Euler} in the \textit{Introd. in Anal. inf.}, arise by multiplying infinitely many factors. These new series differ from \textsc{Euler}’s in that the factors, each containing one term of the sequence of primes, also involve powers of roots of unity. The exponents coincide with the so-called indices of the primes when these primes, along with all the other numbers, are referred to a system of primitive roots. Once one takes the route just outlined, the proof seems to take shape with the greatest ease%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{526}{XXX}{506}\DHead{506}{\footnotesize ON THE THEORY OF COMPLEX NUMBERS.}}%
\Folio{L0526}{Volume I\enspace / \enspace XXX}{contents-b}{\PrintNumber{L0526}{506}}%
and, so to speak, quite of its own accord. On closer consideration, however, one notices a difficulty without whose removal the procedure would be entirely ineffectual or at best applicable only in special cases. The crucial point is to show that certain series, which are easily seen to converge, have sums different from zero. At first one might suppose that this difficulty comes from an inability to perform the summation. In fact the summation is easy in every case. The finite expression it yields, however, does nothing to help with the necessary proof, and in general it is as hard to see from the finite form that the sum is nonzero as it was from the original series.

After several fruitless attempts it proved possible to overcome this difficulty entirely. But the considerations to which we had to resort were so complicated and indirect that they could scarcely be satisfactory and made it very desirable to find a shorter procedure better suited to the nature of the problem. Renewed efforts eventually had the intended effect and led to the unexpected result that these series are connected with a problem whose solution fills a long-felt gap in one of the most important parts of number theory. The theory in question is that of quadratic forms, founded by \textsc{Lagrange} and subsequently brought to a high degree of development by \textsc{Legendre} and especially by \textsc{Gauss}. As is known, the properties of such forms depend chiefly on an integer determined by their coefficients, called the determinant of the form. \textsc{Lagrange} showed that to every determinant, positive or negative, there correspond only finitely many essentially distinct forms, and this great mathematician also gave a procedure for finding the essentially distinct forms for any numerically given determinant. The question of the general relation between the number of forms and the determinant is still open when we know only this procedure, which can be carried out in individual cases. It is this question that the investigations mentioned above answer.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{527}{XXX}{507}\DHead{507}{\footnotesize ON THE THEORY OF COMPLEX NUMBERS.}\DSig{}{64\textsuperscript{*}}}%
\Folio{L0527}{Volume I\enspace / \enspace XXX}{contents-b}{\PrintNumber{L0527}{507}}%
Of the results obtained in this way, which were developed fully in \textsc{Crelle}’s Journal (vols.~XIX and~XXI)\DMark{*)}\PrintNote{L0527-1}{507}{\DMark{*)}\, P.~411 of this edition of G. Lejeune Dirichlet’s Works.\qquad K.}, we need mention here only that the dependence of the number of forms on the determinant takes an entirely different form according as the determinant is negative or positive. In the former case this dependence is purely arithmetical, while in the latter the expression for the number of forms contains certain combinations of the coefficients of the auxiliary equations arising in cyclotomy.

The purpose of the new investigations, whose first part is contained in the memoir presented to the Academy, is to extend these results to the theory of complex numbers. We owe the idea of introducing complex integers, i.e. expressions of the form $t+u\sqrt{-1}$, into higher arithmetic to the famous author of the \textit{Disq. arithm.} His investigations into biquadratic residues led him to this extension, since their fundamental theorems appear in their greatest simplicity and full beauty only when they are referred to complex primes. The importance of the extended concept of integer reaches beyond this application. Its introduction opens up a new domain for investigation in higher arithmetic, where almost every property of real numbers has its analogue, often equalling or even surpassing the original in simplicity and elegance. For example, the theorem cited on the arithmetic progression still holds for complex numbers, i.e. the expression $an+b$ contains infinitely many complex primes when $a$ and $b$ are fixed complex numbers without a common factor and $n$ is an indeterminate complex number. The proof remains very similar to that for real numbers, and the similarity extends to the fact that here too one must show that certain convergent series have sums different from zero. The analogy made it highly probable that there would be a relation between these series and the number of quadratic forms for the corresponding complex determinant similar to the one previously established for real determinants.%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{528}{XXX}{508}\DHead{508}{\footnotesize ON THE THEORY OF COMPLEX NUMBERS.}}%
\Folio{L0528}{Volume I\enspace / \enspace XXX}{contents-b}{\PrintNumber{L0528}{508}}%
Yet this connection was much harder to find in the theory of complex numbers, partly because the subject is more complicated, but chiefly because the theory of quadratic forms over the complex numbers was still entirely undeveloped. It was therefore necessary to go through the known theorems on quadratic forms in the ordinary sense, one by one, to see what modifications they require for complex numbers.

After this preliminary investigation one does indeed succeed in proving the expected connection. It then remains only to sum the series mentioned, to obtain an expression giving the number of forms for a complex determinant as a function of that determinant. The final result is that this dependence is entirely analogous to that in the second of the cases above, with the difference that the role played there by the auxiliary equations of cyclotomy now falls to the equations for division of the lemniscate, or equivalently for division of the elliptic functions corresponding to the modulus $\sqrt{\frac{1}{2}}$.

More remarkable still is a special case in which the number of forms can be determined independently of the division of the lemniscate. This is the case of a real determinant $D$. For such a determinant, considered in the theory of complex numbers, the number of forms is the product of three factors. The first is a simple algebraic function of the determinant, while the second and third are the numbers of forms that exist in the ordinary theory of quadratic forms for the determinants $+D$ and $-D$. If we are not much mistaken, this result embodies one of the most beautiful theorems in the theory of complex numbers. It is all the more surprising because in the theory of real numbers there appears to be no connection between the forms corresponding to two opposite determinants.

\DRule%
\par\endgroup%
\Needspace{.49\textheight}\bigskip%
\DMarkPage{L0529}{XXXI. Complex numbers, longer account}%
\begingroup%
\PrintInfo{\DPage{529}{XXXI}{509}\DHead{}{}}%
\PrintInfo{\DPage{530}{XXXI}{510}\DHead{}{}}%
\Folio{L0529}{Volume I\enspace / \enspace XXXI}{contents-b}{\PrintNumber{L0529}{509}--\PrintNumber{L0530}{510}}%
\begin{center}
{\Large INVESTIGATIONS}\\
{\Large ON THE THEORY OF COMPLEX NUMBERS.}

\smallskip
{\footnotesize BY}

\smallskip
G. LEJEUNE DIRICHLET.
\end{center}

\DBand{Abhandlungen der Königlich Preussischen Akademie der Wissenschaften for 1841, pp.~141---161.}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{531}{XXXI}{511}\DHead{}{}}%
\Folio{L0531}{Volume I\enspace / \enspace XXXI}{contents-b}{\PrintNumber{L0531}{511}}%
\begin{center}
{\large INVESTIGATIONS}\\
{\large ON THE THEORY OF COMPLEX NUMBERS.}\\
{\small [Read at the Academy of Sciences on 27 May 1841.]}
\end{center}

\DRule

This memoir forms part of a larger work whose purpose is to transfer to the domain of complex numbers several questions concerning real integers that I solved earlier, and to treat them by the method used in those investigations. I was led to this extension partly by the prospect of the new results it promised, and still more by the desire to put the earlier method to a test. I wanted to see clearly whether its success was due to a genuine fitness of the method to the nature of the questions solved or, as often happens in mathematical investigations, to more accidental circumstances. The method has passed this test successfully. Only minor modifications, arising of themselves from the changed nature of the subject, were needed to make it applicable to the analogous questions in the theory of complex numbers.

By far the greater part of the new investigations, whose purpose I have just described, concerns the theory of quadratic forms and will shortly appear elsewhere.\DMark{*)}\PrintNote{L0531-1}{511}{\DMark{*)}\, P. 533 of this edition of G. Lejeune Dirichlet’s Works. \quad K.} In the present memoir I am concerned exclusively with proving the theorem that the expression $kt+l$, in which $t$ denotes an indeterminate complex integer and $k$, $l$ given complex integers with no common factor, always contains infinitely many primes. This proof%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{532}{XXXI}{512}\DHead{512}{\footnotesize ON THE THEORY OF COMPLEX NUMBERS.}}%
\Folio{L0532}{Volume I\enspace / \enspace XXXI}{contents-b}{\PrintNumber{L0532}{512}}%
presupposes, like the earlier proof of the analogous theorem for real numbers, certain properties of quadratic forms in addition to the fundamental theorems on complex numbers. To avoid needless repetition I shall refer to the investigations just mentioned\DMark{*)}\PrintNote{L0532-1}{512}{\DMark{*)}\, Since the present memoir was submitted to the Academy, these investigations have appeared under the title “\textit{Recherches sur les formes quadratiques à coefficients et à indéterminées complexes}” in \textsc{Crelle}’s Journal, vol. XXIV.\DMark{\textsuperscript{1})} In addition to the subject named in its title the cited memoir contains a brief account of the elements of the theory of complex numbers, in which, however, I confined myself to the propositions required for understanding that memoir. A fuller account of these elements can be found in \textsc{Gauss}’s second memoir on biquadratic residues, in which that great mathematician first introduced the concept of complex number into the subject, and to which I refer the reader.}\PrintNote{L0532-2}{512}{\DMark{\textsuperscript{1})}\, P. 533 of this edition of G. Lejeune Dirichlet’s Works. \quad K.}.

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 1.
\end{center}

Although, as already noted, the elementary properties of complex numbers are assumed known, it will be useful to state very briefly some of the properties that matter particularly for what follows.

We put $\sqrt{-1}=i$ as usual and call every expression $f+gi$ with $f$ and $g$ real integers a complex integer. The positive number corresponding to the complex number $f+gi$, namely $f^2+g^2$, is called its norm and will be denoted by $N(f+gi)$. Four complex numbers
\[f+gi,\quad -g+fi,\quad -f-gi,\quad g-fi,\]
related in such a way that any three can be obtained from the fourth by multiplying it by $-1$, $\pm i$ are called \textit{associated}.

For any given complex modulus $m$ one can always form a sequence of numbers with the twofold property that among its terms there is one, and only one, congruent to any given number modulo $m$.

The number of terms in such a system of incongruent numbers is $N(m)$. One can also determine in general how many terms in such a system have no common factor with $m$.

For if we put
\begin{equation*}\tag*{(1)}
m=i^\mu a^\alpha b^\beta c^\gamma\Ddots{3},
\end{equation*}
where $a$, $b$, $c$, \Ddots{3} denote primes, none of which is equal to another%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{533}{XXXI}{513}\DHead{513}{\footnotesize ON THE THEORY OF COMPLEX NUMBERS.}\DSig{G. Lejeune Dirichlet’s Works.}{65}}%
\Folio{L0533}{Volume I\enspace / \enspace XXXI}{contents-b}{\PrintNumber{L0533}{513}}%
or associated with it, and further put
\[N(a)=A,\quad N(b)=B,\quad N(c)=C,\quad \Ddots{3},\]
the following equation gives the number $\psi(m)$
\[\psi(m)=(A-1)A^{\alpha-1}\pdot(B-1)B^{\beta-1}\pdot(C-1)C^{\gamma-1}\Ddots{3}\]
as required.

If
\begin{equation*}\tag*{(2)}
\mu,\quad \mu',\quad \mu'',\quad \Ddots{3}
\end{equation*}
are the terms whose number has just been determined and $l$ denotes a number having no common factor with $m$, it is easy to prove that the numbers
\[l\mu,\quad l\mu',\quad l\mu'',\quad \Ddots{3},\]
taken without regard to their order, are congruent to the numbers (2) modulo $m$. We infer from this, as in the familiar proof of \textsc{Fermat}’s theorem for real numbers, the congruence
\begin{equation*}\tag*{(3)}
l^{\psi(m)}\equiv1\Dmod{m}.
\end{equation*}

Just as in ordinary number theory positive numbers are regarded as the original numbers and negative ones as obtained from them by multiplying by the factor $-1$, so the treatment of complex numbers is often much simplified if we call one out of every four associated numbers, chosen according to a fixed principle, the original or \textls{primary} number and regard the others as its products with $-1$, $\pm i$. The need for such a distinction is particularly apparent when considering odd numbers. In making the choice we must ensure that the product of primary factors is primary, just as the product of positive factors is positive. As one easily sees, in every group of associated odd numbers there is exactly one number $f+gi$ for which $f$ and $g$ have the forms $4\mu+1$ and $2\mu$, respectively, and exactly one for which $f-1$ and $g$ are either both of the form $4\mu$ or both of the form $4\mu+2$. It is easy to verify that the condition just stated is satisfied whichever of these numbers is regarded as primary in general, i.e. for all groups of associated numbers. In the memoir cited above we chose the first definition. Everything said there still holds word for word%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{534}{XXXI}{514}\DHead{514}{\footnotesize ON THE THEORY OF COMPLEX NUMBERS.}}%
\Folio{L0534}{Volume I\enspace / \enspace XXXI}{contents-b}{\PrintNumber{L0534}{514}}%
when the second definition is adopted. The latter is preferable for our present purposes. We shall therefore regard as primary in this memoir those odd numbers $f+gi$ for which $f-1$ and $g$ are both of the form $4\mu$ or both of the form $4\mu+2$. To make the definition easier to apply, we add only that it amounts to calling primary the number in each group of associated odd numbers congruent to positive unity modulo $2+2i$.

On this assumption we have for any odd primary number $m$,
\begin{equation*}\tag*{(4)}
m=a^\alpha b^\beta c^\gamma\Ddots{3},
\end{equation*}
where $a$, $b$, $c$, \Ddots{3} denote distinct primary primes, which, like their exponents, are completely determined by $m$.

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 2.
\end{center}

Before we can take up the main question of this memoir, we must derive some properties of power residues for complex moduli.

Let $k$ and $l$ be two complex numbers with no common factor, and let $e$ be the least nonzero exponent for which $l^e\equiv1\Dmod{k}$. We then say that $l$, for the modulus $k$, belongs to the exponent $e$. It is easy to see that
\[1,\quad l,\quad l^2,\quad \Ddots{3},\quad l^{e-1}\]
are incongruent modulo $k$, and that on continuing the sequence the same residues recur periodically, so that only powers with exponents divisible by $e$ are congruent to unity. Since
\[l^{\psi(k)}\equiv1\Dmod{k}\]
it follows that $e$ is always a divisor of $\psi(k)$. In the particular case $e=\psi(k)$, the powers
\[1,\quad l,\quad l^2,\quad \Ddots{3},\quad l^{\psi(k)-1}\]
form a system of the kind considered in the preceding section, in that it contains one term, and only one, congruent to any given number relatively prime to $k$ modulo $k$.%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{535}{XXXI}{515}\DHead{515}{\footnotesize ON THE THEORY OF COMPLEX NUMBERS.}\DSig{}{65\textsuperscript{*}}}%
\Folio{L0535}{Volume I\enspace / \enspace XXXI}{contents-b}{\PrintNumber{L0535}{515}}%
Then $l$ is called a primitive root of $k$. If we know the exponent $e$ to which $l$ belongs, we can easily determine the exponent to which any power $l^s$ of $l$ belongs. One readily sees that this exponent equals $\frac{e}{\delta}$, where $\delta$ denotes the greatest common (positive) divisor of $s$ and $e$.

I. We first consider the case where the modulus is a power $(a+bi)^f$ of an odd binomial prime $a+bi$, so that
\[N(a+bi)=a^2+b^2=p\]
is a real prime of the form $4\mu+1$. In this case it is easy to show that a primitive root exists. If the real number $\mathfrak{a}$ is a primitive root for the modulus $p^f$, it will also be one for the modulus $(a+bi)^f$. For by assumption the powers
\[1,\quad \mathfrak{a},\quad \mathfrak{a}^2,\quad \Ddots{3},\quad \mathfrak{a}^{(p-1)p^{f-1}-1}\]
are incongruent modulo $p^f$. They therefore have the same property for the modulus $(a+bi)^f$, and on the other hand
\[\psi((a+bi)^f)=(p-1)p^{f-1}.\]
Having chosen such a primitive root $\mathfrak{a}$, we shall call the exponent
\[\alpha_n<(p-1)p^{f-1},\]
for which
\[\mathfrak{a}^{\alpha_n}\equiv n\Dmod{(a+bi)^f}\]
the index of any number not divisible by $a+bi$, say $n$. It follows directly from this definition that the index of a product is obtained by subtracting from the sum of the indices of its factors the greatest multiple of $(p-1)p^{f-1}$ contained in that sum.

The number $\mathfrak{a}$ is always a quadratic non-residue of $a+bi$, since otherwise every $n$ would be a quadratic residue of $a+bi$. It follows at once that $\alpha_n$ is even or odd according as $n$ is a quadratic residue or non-residue of $a+bi$. Thus, using the symbol introduced in the memoir cited above, we have
\begin{equation*}
\Dsqleg{n}{a+bi}=(-1)^{\alpha_n}.\tag*{(5)}
\end{equation*}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{536}{XXXI}{516}\DHead{516}{\footnotesize ON THE THEORY OF COMPLEX NUMBERS.}}%
\Folio{L0536}{Volume I\enspace / \enspace XXXI}{contents-b}{\PrintNumber{L0536}{516}}%
II. The case now to be treated is that of a modulus of the form $r^g$, where $r$ denotes a monomial prime. Since $r$ may be assumed real and positive, $r$ is a prime of the form $4\mu+3$.

For this investigation we need the congruence
\[(b+zr)^{er^{g-2}}\equiv b^{er^{g-2}}+ezb^{er^{g-2}-1}r^{g-1}\Dmod{r^g}\]
already used in the \textit{Disq. arith.} (art.~86). There $b$ and $z$ were assumed real, but the same proof applies when $b$ and $z$ are complex numbers. The numbers $e$ and $g\mathrel{\overset{=}{>}}2$ appearing in the exponent are, of course, positive.

For the modulus $r^g$ there is no primitive root unless $g=1$. For the preceding congruence readily shows that the highest exponent to which a number can belong for this modulus is $(r^2-1)r^{g-1}$, while
\[\psi(r^g)=(r^2-1)r^{2g-2}\]
It can, however, be shown as follows that there are numbers belonging to the exponent $(r^2-1)r^{g-1}$. Since the assertion is already proved for $g=1$ (\textit{Theor. res. biq. auct.} C.~F. \textsc{Gauss} art.~53), let $b$ be a number belonging for the modulus $r$ to the exponent $r^2-1$, i.e. a primitive root of $r$. Under this assumption
\[(b+zr)^e-1\]
is divisible by $r$ only when $e$ is a multiple of $r^2-1$. It follows that the exponent to which $b+zr$ belongs for the modulus $r^g$ is divisible by $r^2-1$. Since, on the other hand, we also have
\[(b+zr)^{(r^2-1)r^{g-1}}\equiv1\Dmod{r^g}\]
as follows immediately from the foregoing congruence if we set
\[(b+zr)^{r^2-1}=1+ur\]
we see that this exponent must be a divisor of $(r^2-1)r^{g-1}$. Hence we can find a number belonging to the exponent $(r^2-1)r^{g-1}$ and having the form $b+zr$ if $z$ can be chosen so that the congruence
\[(b+zr)^{(r^2-1)r^{g-2}}\equiv1\Dmod{r^g}\]
does not hold. Now by the lemma above,
\[-1+(b+zr)^{(r^2-1)r^{g-2}}\equiv-1+b^{(r^2-1)r^{g-2}}+(r^2-1)zb^{(r^2-1)r^{g-2}-1}r^{g-1}\Dmod{r^g}.\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{537}{XXXI}{517}\DHead{517}{\footnotesize ON THE THEORY OF COMPLEX NUMBERS.}}%
\Folio{L0537}{Volume I\enspace / \enspace XXXI}{contents-b}{\PrintNumber{L0537}{517}}%
\noindent Now noting that
\[-1+b^{(r^2-1)r^{g-2}}=Br^{g-1}\]
where $B$ denotes an integer, and putting for brevity
\[(r^2-1)b^{(r^2-1)r^{g-2}-1}=C,\]
we see that the required condition is satisfied whenever $z$ is chosen so that the congruence $Cz+B\equiv0\Dmod{r}$ fails. This can always be done, since $C$ is not a multiple of $r$.

The result just obtained could easily be completed by determining in general how many distinct, i.e. incongruent, numbers belong to the exponent $(r^2-1)r^{g-1}$ or to any divisor of it. If $er^\nu$ is such a divisor, where $e$ divides $r^2-1$ and $\nu\mathrel{\overset{=}{<}}g-1$, the number in question is given by the expression $\varphi(e)\psi(r^\nu)$, where $\varphi(e)$ denotes the number of terms of the sequence $0,\ 1,\ 2,\ \Ddots{3},\ e-1$ having no common factor with $e$. Since this count is unnecessary for our purposes, we shall pass over its determination. What we need to know for what follows is the form of the numbers belonging to the exponent $r^{g-1}$, which is very easily determined. If $\mathfrak{c}$ belongs to that exponent, so that $\mathfrak{c}^{r^{g-1}}-1$ is divisible by $r^g$ and hence also by $r$, then $r^{g-1}$ is a multiple of the exponent to which $\mathfrak{c}$ belongs for the modulus $r$. Since the latter exponent must also divide $r^2-1$, it has the value 1, i.e. $\mathfrak{c}$ is of the form $1+zr$. We need only find the condition to which $z$ must be subject for $1+zr$, for the modulus $r^g$, actually to belong to the exponent $r^{g-1}$. For this purpose, note that by the lemma above
\[(1+zr)^{r^{g-1}}-1\]
is plainly divisible by $r^g$, so the exponent to which $1+zr$ belongs divides $r^{g-1}$ and is therefore $r^{g-1}$ itself if $z$ is such that the congruence
\[(1+zr)^{r^{g-2}}\equiv1\Dmod{r^g}\]
does not hold. Using the lemma to put it in the form
\[zr^{g-1}\equiv0\Dmod{r^g},\]
we see that the necessary and sufficient condition for $\mathfrak{c}$ to belong to%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{538}{XXXI}{518}\DHead{518}{\footnotesize ON THE THEORY OF COMPLEX NUMBERS.}}%
\Folio{L0538}{Volume I\enspace / \enspace XXXI}{contents-b}{\PrintNumber{L0538}{518}}%
the exponent $r^{g-1}$ is that $\mathfrak{c}$ be of the form $1+zr$ and that $z$ not be a multiple of $r$.

With this understood, it is easy to show that if $\mathfrak{b}$ is a given number belonging to the exponent $(r^2-1)r^{g-1}$, we can always find a second number belonging to the exponent $r^{g-1}$, of the form $\mathfrak{c}=1+zr$, such that the congruence
\[\mathfrak{b}^\beta\equiv\mathfrak{c}^\gamma\Dmod{r^g},\]
in which $\beta$ and $\gamma$ are numbers from the sequences
\[0,\quad 1,\quad 2,\quad \Ddots{3},\quad (r^2-1)r^{g-1}-1;\quad 0,\quad 1,\quad \Ddots{3},\quad r^{g-1}-1\]
respectively, can hold only if $\beta=0$, $\gamma=0$ simultaneously. First note that either of the two equations $\beta=0$, $\gamma=0$ plainly implies the other. We need therefore only show that $\mathfrak{c}$ can be chosen so that the congruence cannot hold when $\beta$ and $\gamma$ are both different from zero. It is also easy to see that the congruence can hold only if $\beta$ is divisible by $r^2-1$. Hence let
\[\beta=(r^2-1)\beta',\quad \mathfrak{b}^{r^2-1}=1+kr,\]
where $k$ denotes a given number not divisible by $r$. The congruence then becomes
\[(1+kr)^{\beta'}\equiv(1+zr)^\gamma\Dmod{r^g},\]
and what remains is to choose $z$ so that it cannot hold when $\beta'$ and $\gamma$ are both taken from the sequence $1,\ 2,\ \Ddots{3},\ r^{g-1}-1$. Since $1+kr$ and $1+zr$ belong to the exponent $r^{g-1}$, the powers $(1+kr)^{\beta'}$ and $(1+zr)^\gamma$ belong to the exponents $r^{g-1-\lambda}$ and $r^{g-1-\mu}$, where $r^\lambda$ and $r^\mu$ give the respective largest divisors of $\beta'$ and $\gamma$ that are powers of $r$. Thus the congruence requires $\lambda=\mu$, and on putting $\beta'=r^\lambda\beta''$ and $\gamma=r^\lambda\gamma'$ it takes the form
\[(1+kr)^{\beta''r^\lambda}\equiv(1+zr)^{\gamma'r^\lambda}\Dmod{r^g}.\]
Since $\lambda\mathrel{\overset{=}{<}}g-2$, and since this last congruence if valid for $\lambda<g-2$ would also hold for $\lambda=g-2$, we need only show that, for a suitably chosen $z$, the congruence
\[(1+kr)^{\beta''r^{g-2}}\equiv(1+zr)^{\gamma'r^{g-2}}\Dmod{r^g}\]
cannot hold. By the lemma above it is equivalent%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{539}{XXXI}{519}\DHead{519}{\footnotesize ON THE THEORY OF COMPLEX NUMBERS.}}%
\Folio{L0539}{Volume I\enspace / \enspace XXXI}{contents-b}{\PrintNumber{L0539}{519}}%
to the congruence
\[(\gamma'z-\beta''k)r^{g-1}\equiv0\Dmod{r^g},\]
or, equivalently, to
\[\gamma'z\equiv\beta''k\Dmod{r}.\]
Now observe that since the numbers not divisible by $r$, namely $\gamma'$ and $\beta''$, are real, we can always choose a real number, plainly not divisible by $r$, denoted by $\delta$, such that $\beta''\equiv\gamma'\delta\Dmod{r}$. The last congruence then becomes
\[z\equiv k\delta\Dmod{r}\]
Since $\delta$ and hence $k\delta$ can take only $r-1$ values incongruent modulo $r$, while for $z$, with the sole condition that it is not divisible by $r$, there are $r^2-1$ distinct possible values, we see that there are $r^2-1-(r-1)=r(r-1)$ incongruent values of $z$ for which the last congruence is impossible, as was to be shown.

The result just obtained says that for the bases $\mathfrak{b}$ and $\mathfrak{c}$, chosen as prescribed to belong to the respective exponents $(r^2-1)r^{g-1}$ and $r^{g-1}$, the congruence
\[\mathfrak{b}^\beta\equiv\mathfrak{c}^\gamma\Dmod{r^g},\]
in which $\beta$ and $\gamma$ denote terms of the respective sequences
\[0,\quad 1,\quad 2,\quad \Ddots{3},\quad (r^2-1)r^{g-1}-1;\quad 0,\quad 1,\quad 2,\quad \Ddots{3},\quad r^{g-1}-1\]
can hold only if $\beta=\gamma=0$. This can be stated somewhat differently. It is easy to see from it that the expression
\[\mathfrak{b}^\beta\mathfrak{c}^\gamma\]
for all combinations of $\beta$, $\gamma$, whose number is
\[(r^2-1)r^{g-1}\pdot r^{g-1}=(r^2-1)r^{2g-2}=\psi(r^g)\]
gives only numbers incongruent modulo $r^g$, i.e. is congruent once and only once to every number not divisible by $r$, say $n$.

The values $\beta$, $\gamma$ for which this occurs will be called the indices of $n$ and denoted by $\beta_n$, $\gamma_n$. Congruent numbers plainly have the same indices, and one easily sees how to deduce the indices of a product from those of its factors.%
\par\endgroup%
\begingroup%
\providecommand{\Deqgtr}{\mathrel{\vcenter{\offinterlineskip\halign{\hfil$##$\hfil\cr=\cr\noalign{\kern-.5ex}>\cr}}}}%
\PrintInfo{\DPage{540}{XXXI}{520}\DHead{520}{\footnotesize ON THE THEORY OF COMPLEX NUMBERS.}}%
\Folio{L0540}{Volume I\enspace / \enspace XXXI}{contents-b}{\PrintNumber{L0540}{520}}%
Since $\mathfrak{c}\equiv1\Dmod{r}$, we infer at once from
\[
\mathfrak{b}^{\beta_n}\mathfrak{c}^{\gamma_n}\equiv n\Dmod{r^g}
\]
\noindent that
\[
\mathfrak{b}^{\beta_n}\equiv n\Dmod{r},
\]
\noindent and then, since $\mathfrak{b}$ is plainly a quadratic non-residue of $r$, that $\beta_n$ is even or odd according as $n$ is a quadratic residue or non-residue of $r$. Thus in the notation used above,
\begin{equation*}\tag*{(6)}
\Dsqleg{n}{r}=(-1)^{\beta_n}.
\end{equation*}

III. It remains to examine the case where the modulus is a power of $1+i$.

Let $\varkappa$ and $e$ be two positive numbers, with the latter assumed odd, and let $t$ also be any odd complex number. Since
\[
(1+t(1+i)^\varkappa)^e=1+et(1+i)^\varkappa+\Dcdots{3}
\]
\noindent and all terms on the right-hand side from the third onward are plainly divisible by $(1+i)^{\varkappa+1}$, it follows that $(1+t(1+i)^\varkappa)^e$ has the form $1+t'(1+i)^\varkappa$, where $t'$ is again odd. Furthermore, assuming $\varkappa\Deqgtr3$, we have
\[
(1+t(1+i)^\varkappa)^2=1+t'(1+i)^{\varkappa+2},
\]
\noindent where $t'$ is likewise odd. Combining the two results, we readily find, still under the assumption $\varkappa\Deqgtr3$, that the equation
\[
(1+t(1+i)^\varkappa)^\vartheta=1+t'(1+i)^{\varkappa+2\varrho}
\]
\noindent holds, in which $t'$ is odd like $t$ and $\varrho$ denotes the exponent of the highest power of $2$ dividing $\vartheta$.

For our purpose it is enough that the exponent of the power of $1+i$ taken as modulus be odd and $\Deqgtr7$. Let the modulus therefore be
\[
(1+i)^{3+2h},
\]
\noindent so that $h\Deqgtr2$. Putting $\varkappa=3$ or $\varkappa=4$ in the result just obtained, we see at once that $1+t(1+i)^\varkappa$, for the modulus $(1+i)^{3+2h}$, belongs to the exponent $2^h$. Given this, one readily sees that the two numbers belonging to the exponent $2^h$, namely $1+t(1+i)^3$ and $1+u(1+i)^4$, with $t$ and $u$ odd, always have the property that the%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{541}{XXXI}{521}\DHead{521}{\footnotesize ON THE THEORY OF COMPLEX NUMBERS.}\DSig{G. Lejeune Dirichlet’s Works.}{66}}%
\Folio{L0541}{Volume I\enspace / \enspace XXXI}{contents-b}{\PrintNumber{L0541}{521}}%
congruence
\[
(1+t(1+i)^3)^\delta\equiv(1+u(1+i)^4)^\varepsilon\Dmod{(1+i)^{3+2h}},
\]
\noindent where $\delta$ and $\varepsilon$ are taken from the sequence $0$, $1$, $2$, $\Ddots{3}$, $2^h-1$, can hold only if
\[
\delta=\varepsilon=0
\]
\noindent holds. Indeed, since either assumption $\delta=0$, $\varepsilon=0$ plainly implies the other, we need only show that the congruence is impossible when $\delta$ and $\varepsilon$ are both different from zero.

Let $2^\varrho$ and $2^\sigma$ be the highest powers of $2$ dividing $\delta$ and $\varepsilon$, respectively, where $\varrho<h$ and $\sigma<h$. Then the two sides are of the respective forms
\[
1+t'(1+i)^{3+2\varrho},\quad 1+u'(1+i)^{4+2\sigma}
\]
\noindent in which $t'$ and $u'$ denote odd numbers. Substituting these values gives
\[
t'(1+i)^{3+2\varrho}\equiv u'(1+i)^{4+2\sigma}\Dmod{(1+i)^{3+2h}},
\]
\noindent This congruence is plainly impossible, since the exponents $3+2\varrho$ and $4+2\sigma$ are unequal and both less than $3+2h$.

Putting specifically $t=1$, $u=-1$, we see that the congruence
\[
(-1+2i)^\delta\equiv5^\varepsilon\Dmod{(1+i)^{3+2h}}
\]
\noindent can hold only if $\delta=\varepsilon=0$, or equivalently, as one readily sees, the expression
\[
(-1+2i)^\delta 5^\varepsilon
\]
\noindent for all combinations of $\delta$, $\varepsilon$, whose number is plainly $2^{2h}$, gives numbers all incongruent modulo $(1+i)^{3+2h}$. All these numbers are primary, i.e. congruent to $1\Dmod{(1+i)^3}$, since $-1+2i$ and $5$ themselves have this property. Now for any modulus divisible by $(1+i)^3$, two congruent odd numbers are plainly either both primary or both non-primary. Our expression can therefore be congruent only to primary numbers. Moreover, for the modulus $(1+i)^{3+2h}$, it is easy to see that there are only $\frac14\psi((1+i)^{3+2h})=2^{2h}$ odd primary numbers incongruent to one another. We therefore see that the expression above%
\endgroup\ifhmode\space\fi%
\begingroup%
\providecommand{\Deqgtr}{\mathrel{\vcenter{\offinterlineskip\halign{\hfil$##$\hfil\cr=\cr\noalign{\kern-.5ex}>\cr}}}}%
\PrintInfo{\DPage{542}{XXXI}{522}\DHead{522}{\footnotesize ON THE THEORY OF COMPLEX NUMBERS.}}%
\Folio{L0542}{Volume I\enspace / \enspace XXXI}{contents-b}{\PrintNumber{L0542}{522}}%
is congruent once and only once to each odd primary number $n$. The exponents $\delta_n$, $\varepsilon_n$ for which this occurs will again be called the indices of $n$. Clearly the first or second index of a product is found by subtracting from the sum of the first or second indices of its factors the greatest multiple of $2^h$ contained in that sum.

The indices $\delta_n$, $\varepsilon_n$ again possess properties analogous to those noted at the end of the preceding two parts, which concern the theory of quadratic residues. Put
\[
(-1+2i)^{\delta_n}5^{\varepsilon_n}=\lambda'+\nu'i,
\]
\noindent where $\lambda'$ and $\nu'$ are odd and even, respectively. Then by what was proved in the cited memoir (\S.~8, equations ($e$) and ($f$))\DMark{\textsuperscript{1})}\PrintNote{L0542-1}{522}{\DMark{\textsuperscript{1})}\, P. 559 of this edition of G. Lejeune Dirichlet’s Works.\quad K.},
\begin{align*}
(-1)^{\frac{\lambda'^2+\nu'^2-1}{4}}&=\Dsqleg{i}{\lambda'+\nu'i}=\Dsqleg{i}{-1+2i}^{\delta_n}\Dsqleg{i}{5}^{\varepsilon_n},\\
(-1)^{\frac{(\lambda'+\nu')^2-1}{8}}&=\Dsqleg{1+i}{\lambda'+\nu'i}=\Dsqleg{1+i}{-1+2i}^{\delta_n}\Dsqleg{1+i}{5}^{\varepsilon_n},
\end{align*}
\noindent and consequently, since
\[
\Dsqleg{i}{-1+2i}=-1,\quad\Dsqleg{i}{5}=1,\quad\Dsqleg{1+i}{-1+2i}=1,\quad\Dsqleg{1+i}{5}=-1
\]
\noindent we have
\[
(-1)^{\frac{\lambda'^2+\nu'^2-1}{4}}=(-1)^{\delta_n},\quad(-1)^{\frac{(\lambda'+\nu')^2-1}{8}}=(-1)^{\varepsilon_n}.
\]
\noindent Now put $n=\lambda+\nu i$ and observe that, by
\[
\lambda+\nu i\equiv\lambda'+\nu'i\Dmod{8},
\]
\noindent a congruence following from the fact that $8$ is a factor of $(1+i)^{3+2h}$, the numbers $\lambda$ and $\nu$ differ from $\lambda'$ and $\nu'$, respectively, by multiples of $8$. Hence in the last equations obtained, $\lambda'$, $\nu'$ may be replaced by $\lambda$, $\nu$, and we obtain
\begin{equation*}\tag*{(7)}
n=\lambda+\nu i,\quad(-1)^{\frac{\lambda^2+\nu^2-1}{4}}=(-1)^{\delta_n},\quad(-1)^{\frac{(\lambda+\nu)^2-1}{8}}=(-1)^{\varepsilon_n}.
\end{equation*}

IV. We are now in a position to consider any number $k$ as a modulus. To avoid needless length, however, we restrict ourselves to the case where $k$ is even, the highest power of $1+i$ dividing it has an exponent of the form $3+2h$, and $h\Deqgtr2$. Let the number $k$ be,%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{543}{XXXI}{523}\DHead{523}{\footnotesize ON THE THEORY OF COMPLEX NUMBERS.}\DSig{}{66\textsuperscript{*}}}%
\Folio{L0543}{Volume I\enspace / \enspace XXXI}{contents-b}{\PrintNumber{L0543}{523}}%
apart from the factor $i^\mu$, the product of the prime powers
\begin{equation*}\tag*{(8)}
(a+bi)^f,\quad(a'+b'i)^{f'},\quad\Ddots{3};\qquad r^g,\quad r'^{g'},\quad\Ddots{3};\qquad(1+i)^{3+2h}.
\end{equation*}
\noindent The odd binomial primes $a+bi$, $a'+b'i$, $\Ddots{3}$, assumed primary for greater simplicity, are distinct, and $r$, $r'$, $\Ddots{3}$ are positive monomial primes, also distinct from one another.

If we now choose one or two bases for each modulus (8) according to the prescriptions of the preceding three parts:
\begin{equation*}\tag*{(9)}
\mathfrak{a},\quad\mathfrak{a}',\quad\Ddots{3};\qquad\mathfrak{b},\quad\mathfrak{c},\quad\mathfrak{b}',\quad\mathfrak{c}',\quad\Ddots{3};\qquad-1+2i,\quad5,
\end{equation*}
\noindent then for every $n$ which is relatively prime to $k$ and in addition primary we obtain a sequence of indices
\begin{equation*}\tag*{(10)}
\alpha_n,\quad\alpha'_n,\quad\Ddots{3};\qquad\beta_n,\quad\gamma_n,\quad\beta'_n,\quad\gamma'_n,\quad\Ddots{3};\qquad\delta_n,\quad\varepsilon_n,
\end{equation*}
\noindent which we shall call \textit{the system of indices of $n$}, and which is fully determined once the bases have been chosen. Clearly congruent numbers $n$ and $n'$ have the same system of indices. Conversely, if the systems of two numbers $n$ and $n'$ are identical, the congruence $n\equiv n'$ holds for every modulus (8) and hence also for the modulus $k$. Counting the values the individual indices (10) can take, we see at once that the number of distinct systems (10) is given by the product
\[
(p-1)p^{f-1}\pdot(p'-1)p'^{f'-1}\Ddots{3}\times(r^2-1)r^{2g-2}\pdot(r'^2-1)r'^{2g'-2}\Ddots{3}\times2^{2h},
\]
\noindent i.e. by $\frac14\psi(k)$, as indeed it must be, since $\frac14\psi(k)$ plainly equals the number of incongruent numbers modulo $k$ that have no common factor with this modulus and are also primary.

As we shall often consider a sequence of numbers of the kind just described, i.e. a sequence in which each primary number relatively prime to $k$ is congruent modulo $k$ to exactly one term, we agree to let
\begin{equation*}\tag*{(11)}
l
\end{equation*}
\noindent denote a general term of such a sequence of $\frac14\psi(k)$ numbers.%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\providecommand{\Deqgtr}{\mathrel{\vcenter{\offinterlineskip\halign{\hfil$##$\hfil\cr=\cr\noalign{\kern-.5ex}>\cr}}}}%
\PrintInfo{\DPage{544}{XXXI}{524}\DHead{524}{\footnotesize ON THE THEORY OF COMPLEX NUMBERS.}}%
\Folio{L0544}{Volume I\enspace / \enspace XXXI}{contents-b}{\PrintNumber{L0544}{524}}%
\par\Needspace{6\baselineskip}%
\begin{center}
\S.~3.
\end{center}

We now turn to the theorem specified in the introduction as the subject of this memoir, according to which
\[
kt+l
\]
\noindent always contains infinitely many primes when the given numbers $k$ and $l$ have no common divisor. We first observe that, without affecting generality, one can plainly regard $k$ as divisible by $1+i$ and the exponent of the highest power of $1+i$ dividing it as odd and $\Deqgtr7$, so that $k$ is of the form assumed in \S.~2, IV. Furthermore, since four associated numbers are either all prime or all nonprime, we can regard $l$ as primary, and hence we can use this letter also in the sense given under (11).

With this understood, retaining all the notation used in \S.~2, IV, form the binomial equations corresponding in order to the bases (9),
\begin{equation*}\tag*{(12)}
\left\{\begin{aligned}
&\varphi^{(p-1)p^{f-1}}=1,\quad\varphi'^{(p'-1)p'^{f'-1}}=1,\quad\Ddots{3},\\
&\psi^{(r^2-1)r^{g-1}}=1,\quad\chi^{r^{g-1}}=1;\quad\psi'^{(r'^2-1)r'^{g'-1}}=1,\quad\chi'^{r'^{g'-1}}=1;\quad\Ddots{3},\\
&\vartheta^{2^h}=1,\quad\eta^{2^h}=1,
\end{aligned}\right.
\end{equation*}
\noindent and for brevity put
\[
\varOmega_n=\varphi^{\alpha_n}\varphi'^{\alpha'_n}\Ddots{3}\times\psi^{\beta_n}\chi^{\gamma_n}\psi'^{\beta'_n}\chi'^{\gamma'_n}\Ddots{3}\times\vartheta^{\delta_n}\eta^{\varepsilon_n}.
\]
\noindent The product thus formed has several properties which are very easy to prove and important for what follows. We shall consider them first.

If we first regard the roots of unity in $\varOmega$ as constant, we plainly have
\begin{equation*}\tag*{(13)}
\varOmega_{nn'}=\varOmega_n\varOmega_{n'},
\end{equation*}
\noindent and if we assume $n'\equiv n\Dmod{k}$,
\begin{equation*}\tag*{(13$'$)}
\varOmega_{n'}=\varOmega_n.
\end{equation*}
\noindent Furthermore, still assuming that we do not change the roots of unity appearing in $\varOmega$, and letting the sign $\Dsum$ extend over all%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{545}{XXXI}{525}\DHead{525}{\footnotesize ON THE THEORY OF COMPLEX NUMBERS.}}%
\Folio{L0545}{Volume I\enspace / \enspace XXXI}{contents-b}{\PrintNumber{L0545}{525}}%
values of $l$ defined in (11), we have
\begin{equation*}\tag*{(14)}
\Dsum\varOmega_l=0,\qquad\text{or}\qquad\Dsum\varOmega_l=\tfrac{1}{4}\psi(k),
\end{equation*}
according as at least \textls{one} of the roots $\varphi$, $\varphi'$, $\Ddots{3}$, $\psi$, $\chi$, $\psi'$, $\chi'$, $\Ddots{3}$, $\vartheta$, $\eta$ differs from positive unity or they are all equal to it. Indeed, since all possible systems (10) correspond to the various $l$, our sum can easily be decomposed into factors, each containing only one of the roots just named. The factor involving $\varphi$ is clearly
\[
1+\varphi+\varphi^2+\Dcdots{3}+\varphi^{(p-1)p^{f-1}-1}
\]
and is therefore 0 or $(p-1)p^{f-1}$ according as $\varphi$ is different from or equal to positive unity. Since the analogous result holds for all the remaining factors, the assertion is proved.

If now, as throughout what follows, we use the symbol $S$ for a sum over all combinations of roots of the equations (12), there being plainly $\frac{1}{4}\psi(k)$ such combinations, we have finally
\begin{equation*}\tag*{(15)}
S\varOmega_n=\tfrac{1}{4}\psi(k),\qquad\text{or}\qquad S\varOmega_n=0,
\end{equation*}
according as $n\equiv1$ or it is not $\equiv1\Dmod{k}$.

The first result follows directly because when $n\equiv1$ all the indices (10) vanish. To verify the second, just note that $S\varOmega_n$ can be decomposed into factors each of which contains only the roots of one of (12), and that the factor corresponding to the first of these equations is simply the sum of the $\alpha_n^{\text{th}}$ powers of all its roots. Therefore, since $\alpha_n<(p-1)p^{f-1}$, this factor always vanishes unless $\alpha_n=0$. From this and the analogous results for the remaining factors the second of equations (15) follows at once, since if $n$ is not $\equiv1\Dmod{k}$, at least one of the indices (10) is different from zero.

With these preliminaries, we can readily prove that
\begin{equation*}\tag*{(16)}
\Dprod\frac{1}{1-\varOmega_q\dfrac{1}{(Nq)^s}}=\Dsum\varOmega_n\frac{1}{(Nn)^s}=L
\end{equation*}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{546}{XXXI}{526}\DHead{526}{\footnotesize ON THE THEORY OF COMPLEX NUMBERS.}}%
\Folio{L0546}{Volume I\enspace / \enspace XXXI}{contents-b}{\PrintNumber{L0546}{526}}%
\noindent holds. In this equation $s$ denotes any positive quantity greater than unity. For the product sign $\Dprod$ and the summation sign $\Dsum$, the former extends over all primary primes $q$ not dividing $k$, and the latter over all primary numbers $n$ with no common divisor with $k$. The roots in $\varOmega$, namely $\varphi$, $\varphi'$, $\Ddots{3}$, may be chosen at will but must be the same in each $\varOmega$. Thus our general equation represents $\frac{1}{4}\psi(k)$ particular equations corresponding to the different combinations of roots.

To verify (16), expand the general factor on the left-hand side using (13). This gives
\[
\frac{1}{1-\varOmega_q\dfrac{1}{(Nq)^s}}=1+\varOmega_q\frac{1}{(Nq)^s}+\varOmega_{q^2}\frac{1}{(Nq^2)^s}+\Dcdots{3}\;{\cdot}
\]
Now carry out the multiplication indicated on the left-hand side of (16) and recall that by (4) every number $n$ can be represented in only one way as a product of powers of primary primes. The left-hand side of the equation then becomes the right-hand side, as was to be shown.

\par\Needspace{6\baselineskip}%
\begin{center}
\S.~4.
\end{center}

We must now look more closely at the general series $L$ (16), whose value is finite and independent of the order of its terms as long as $s>1$, as is easy to see. In particular we need to determine how this value changes when we put $s=1+\varrho$ and let the positive variable $\varrho$ become infinitely small. The series $L$ to be examined splits into $\frac{1}{4}\psi(k)$ partial series, each containing all the terms for which $n$ is congruent to the same number $l$ (11) modulo $k$. Any such partial series, after setting aside the factor $\varOmega_l$ common to all its terms, is
\[
W=\Dsum\frac{1}{N(kt+l)^{1+\varrho}},
\]
where the sign $\Dsum$ refers to all complex integers $t$. Now in the memoir\DMark{\textsuperscript{1})}\PrintNote{L0546-1}{526}{\DMark{\textsuperscript{1})}\, P. 533 of this edition of G. Lejeune Dirichlet’s Works.\quad K.} \textit{Recherches sur les formes quadratiques à coefficients et à}%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{547}{XXXI}{527}\DHead{527}{\footnotesize ON THE THEORY OF COMPLEX NUMBERS.}}%
\Folio{L0547}{Volume I\enspace / \enspace XXXI}{contents-b}{\PrintNumber{L0547}{527}}%
\textit{indéterminées complexes} (\S.~18, II.) it was shown that for infinitely small $\varrho$ this latter series becomes equal to the expression $\frac{\pi}{N(k)}\frac{1}{\varrho}$. This result can be made more precise by means of the considerations developed at that place, and one easily proves that
\[
W=\frac{\pi}{N(k)}\frac{1}{\varrho}+A+\varrho F(\varrho)
\]
where $A$ denotes a real constant and $F(\varrho)$ a real function of $\varrho$ approaching a finite limit as $\varrho$ becomes infinitely small. Taking account of (14), it follows immediately that
\begin{equation*}\tag*{(17)}
L=\frac{\pi\psi(k)}{4N(k)}\frac{1}{\varrho}+F(\varrho),\qquad\text{or}\qquad L=A+A'i+\varrho(\varPhi(\varrho)+i\varPhi'(\varrho))
\end{equation*}
according as the roots of unity occurring in $L$ are all equal to positive unity or at least one differs from it. Here $A$ and $A'$ are real constants, and $F(\varrho)$, $\varPhi(\varrho)$, $\varPhi'(\varrho)$ are real functions of $\varrho$ approaching finite limits as the positive variable $\varrho$ becomes infinitely small.

The series $L$ fall into three classes according to the combinations of roots they contain. The first class consists of the single series in which every root of unity has value 1, to which the first of equations (17) pertains. The second class comprises all other series containing only real roots. Noting now that only in those equations (12) whose roots are denoted by $\chi$, $\chi'$, $\Ddots{3}$ are the exponents odd, we see that to represent all the series of the second class, the double signs in
\[
\varphi=\pm1,\enspace\varphi'=\pm1,\enspace\Ddots{3};\enspace\psi=\pm1,\enspace\chi=1,\enspace\psi'=\pm1,\enspace\chi'=1,\enspace\Ddots{3};\enspace\vartheta=\pm1,\enspace\eta=\pm1
\]
must be combined in every possible way, excluding only the single combination of all upper signs, which belongs to the first class. Finally, the third class comprises all series containing at least \textls{one} nonreal root of unity. It is easy to see that the series of this class are always paired, since under the stated assumption the two combinations of roots
\[
\varphi,\ \varphi',\ \Ddots{3};\ \psi,\ \chi,\ \psi',\ \chi',\ \Ddots{3};\ \vartheta,\ \eta\qquad\text{and}\qquad\frac{1}{\varphi},\frac{1}{\varphi'},\Ddots{3};\ \frac{1}{\psi},\frac{1}{\chi},\frac{1}{\psi'},\frac{1}{\chi'},\Ddots{3};\ \frac{1}{\vartheta},\frac{1}{\eta}
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{548}{XXXI}{528}\DHead{528}{\footnotesize ON THE THEORY OF COMPLEX NUMBERS.}}%
\Folio{L0548}{Volume I\enspace / \enspace XXXI}{contents-b}{\PrintNumber{L0548}{528}}%
\noindent are plainly distinct. For these series, one passes from one to its partner by replacing $i$ by $-i$ in the second of equations (17). For the series of the second class, to which that equation also applies, the imaginary terms in the equation vanish.

As $\varrho$ becomes infinitely small, the value of the series constituting the first class of $L$ grows beyond every positive bound, while the values of all the others approach finite limits, as is evident from (17). This is insufficient for our purpose. We must show that all these limits are different from zero, i.e. that in the second of equations (17) one never has $A=0$, $A'=0$ simultaneously. Let us for the moment assume that this has been proved for all series of the second class. Under this assumption we shall prove the corresponding assertion for the third class in the next section and at the same time deduce the theorem stated at the beginning of \S.~3. Then at the end of the memoir we shall only have to prove the property assumed for the series of the second class.

\par\Needspace{6\baselineskip}%
\begin{center}
\S.~5.
\end{center}

Taking \textsc{Neper}’s logarithms of both sides of (16) and expanding gives
\[
\Dcdots{3}+\frac{1}{\mu}\Dsum\varOmega_{q^\mu}\frac{1}{(Nq)^{\mu+\mu\varrho}}+\Dcdots{3}=\log L,
\]
where for brevity we have written only the general term, in which $\mu$ is to run successively from $\mu=1$ to $\mu=\infty$, and the summation sign extends over all $q$.

Now let $l$ be any specified number among those defined in (11), and put $ll'\equiv1\Dmod{k}$, where $l'$, like $l$, is primary and relatively prime to $k$. Multiplying the equation by $\varOmega_{l'}$ and summing over all the combinations of roots, we obtain
\[
\Dcdots{3}+\frac{1}{\mu}\Dsum(S\varOmega_{l'q^\mu})\frac{1}{(Nq)^{\mu+\mu\varrho}}+\Dcdots{3}=S\varOmega_{l'}\log L.
\]
Now by (15),
\[
S\varOmega_{l'q^\mu}=0,
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{549}{XXXI}{529}\DHead{529}{\footnotesize ON THE THEORY OF COMPLEX NUMBERS.}\DSig{G. Lejeune Dirichlet’s Works.}{67}}%
\Folio{L0549}{Volume I\enspace / \enspace XXXI}{contents-b}{\PrintNumber{L0549}{529}}%
\noindent except when $l'q^\mu\equiv1$ or, equivalently, when $q^\mu\equiv l\Dmod{k}$, in which case
\[
S\varOmega_{l'q^\mu}=\tfrac{1}{4}\psi(k)
\]
and the equation therefore becomes
\begin{equation*}
\tag*{(18)}
\Dsum\frac{1}{(Nq)^{1+\varrho}}+\tfrac{1}{2}\Dsum\frac{1}{(Nq)^{2+2\varrho}}+\Dcdots{3}=\frac{4}{\psi(k)}S\varOmega_{l'}\log L,
\end{equation*}
where the sign $\Dsum$ in the first, second, \Ddots{3} terms extends over the primes $q$ whose first, second, \Ddots{3} powers, respectively, are congruent to $l\Dmod{k}$. Taking $l\equiv1$ in particular, we have
\[
l'\equiv1\Dmod{k},\qquad\varOmega_{l'}=1,
\]
and the general result becomes
\[
\Dsum\frac{1}{(Nq)^{1+\varrho}}+\tfrac{1}{2}\Dsum\frac{1}{(Nq)^{2+2\varrho}}+\Dcdots{3}=\frac{4}{\psi(k)}S\log L.
\]

We now consider the sum $S\log L$ as $\varrho$ becomes infinitely small. The terms corresponding to series of the second class all approach finite limits, whereas the term corresponding to the first class takes an infinitely large positive value, since by (17) it can be put in the form
\[
\log\left(\frac{1}{\varrho}\right)+\log\left(\frac{\pi\psi(k)}{4N(k)}+\varrho F(\varrho)\right)
\]
whose first part becomes infinite while the second approaches a finite limit. Now if the finite limit of a series of the third class were zero, i.e. if in (17) we had $A=0$, $A'=0$, combining the two terms in our sum corresponding to this series and its partner would give
\[
-2\log\left(\frac{1}{\varrho}\right)+\log(\varPhi(\varrho)^2+\varPhi'(\varrho)^2)
\]
Adding this to the term just considered would give the sum a term
\[
-\log\left(\frac{1}{\varrho}\right)
\]
which takes an infinitely large negative value%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{550}{XXXI}{530}\DHead{530}{\footnotesize ON THE THEORY OF COMPLEX NUMBERS.}}%
\Folio{L0550}{Volume I\enspace / \enspace XXXI}{contents-b}{\PrintNumber{L0550}{530}}%
and cannot be cancelled by $\log(\varPhi(\varrho)^2+\varPhi'(\varrho)^2)$, since this latter logarithm either approaches a finite limit or itself takes an infinitely large negative value. This contradicts the equation above, whose left-hand side contains only positive terms. The contradiction would clearly be stronger still if one supposed that the limits of more than one pair of associated series of the third class vanished. Subject to the proof still to be given for series of the second class, we have thus shown that $\log L$ always approaches a finite limit, except in the single case in which $L$ denotes the series of the first class, when the logarithm grows beyond every positive number, however large.

Returning now to the general equation (18), we see that its right-hand side, and hence also its left-hand side, becomes infinite as $\varrho$ becomes infinitely small. But the sum of all the series on the left-hand side from the second onward remains finite because, as is easy to see,
\[
\tfrac{1}{2}\Dsum\frac{1}{(Nq)^2}+\tfrac{1}{3}\Dsum\frac{1}{(Nq)^3}+\Dcdots{3}
\]
remains finite even if we extend the sums over all complex integers whose norm exceeds unity, beyond the particular primes $q$ to which we have confined them here. Thus the sum
\[
\Dsum\frac{1}{(Nq)^{1+\varrho}}
\]
must grow beyond every finite bound, which can occur only if it has infinitely many terms, i.e. if there are infinitely many primes of the form $kt+l$, as was to be shown.

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 6.
\end{center}

To complete the proof just given, we still have to show that the limit of every series of the second class as $\varrho$ becomes infinitely small is different from zero. Such a series contains a combination of roots of the form
\[
\varphi=\pm1,\ \ \varphi'=\pm1,\ \ \Ddots{3};\ \ \psi=\pm1,\ \ \chi=1,\ \ \psi'=\pm1,\ \ \chi'=1,\ \ \Ddots{3};\ \ \vartheta=\pm1,\ \ \eta=\pm1.
\]
If one forms the product of those among the primes $a+bi$, $a'+b'i$, \Ddots{3},%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{551}{XXXI}{531}\DHead{531}{\footnotesize ON THE THEORY OF COMPLEX NUMBERS.}\DSig{}{67\textsuperscript{*}}}%
\Folio{L0551}{Volume I\enspace / \enspace XXXI}{contents-b}{\PrintNumber{L0551}{531}}%
$r$, $r'$, \Ddots{3}, whose corresponding root, among $\varphi$, $\varphi'$, \Ddots{3}, $\psi$, $\psi'$, \Ddots{3}, is equal to negative unity, and denotes this product by $Q$ and the product of all remaining primes by $V$ (with $Q$ or $V$ taken as unity if its group contains no prime), then by the results obtained in (5) and (6), the expression $\varOmega_n$ in the general term of the series can take the form
\[
\varOmega_n=\Dsqleg{n}{Q}\vartheta^{\delta_n}\eta^{\varepsilon_n}.
\]

Further, putting $n=\lambda+\nu i$ as above, we have
\[
\vartheta^{\delta_n}=\vartheta^{\frac{\lambda^2+\nu^2-1}{4}},\qquad\eta^{\varepsilon_n}=\eta^{\frac{(\lambda+\nu)^2-1}{8}}.
\]

If $\vartheta=1$ the first of these equations is evident. If $\vartheta=-1$ it agrees with one of those proved in (7), and similarly for the second equation. Hence the limit of any series of the second class is
\[
\Dsum\vartheta^{\frac{\lambda^2+\nu^2-1}{4}}\eta^{\frac{(\lambda+\nu)^2-1}{8}}\Dsqleg{\lambda+\nu i}{Q}\frac{1}{(\lambda^2+\nu^2)^{1+\varrho}},
\]
where $\varrho$ is assumed infinitely small, $\Dsum$ extends over all odd primary numbers $\lambda+\nu i$ with no factor in common with $k$ or, equivalently, with $QV$, and we must note that one cannot have $Q=1$, $\vartheta=1$, $\eta=1$ simultaneously, since then the combination of roots considered above would correspond to the series $L$ of the first class. Now, under the stated restriction, our series is always contained in the general series which, as we showed in the memoir\DMark{\textsuperscript{1})}\PrintNote{L0551-1}{531}{\DMark{\textsuperscript{1})}\, P. 533 of this edition of G. Lejeune Dirichlet’s Works.\qquad K.} already cited repeatedly, expresses, apart from a finite factor, the number of classes into which all quadratic forms with an arbitrary nonsquare determinant fall. Comparing the series obtained in that memoir (\S. 18, IV. equation (18)) to determine this number with the one above, we see that for the four combinations of roots
\[
\vartheta=1,\ \ \eta=1;\qquad\vartheta=-1,\ \ \eta=1;\qquad\vartheta=1,\ \ \eta=-1;\qquad\vartheta=-1,\ \ \eta=-1,
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{552}{XXXI}{532}\DHead{532}{\footnotesize ON THE THEORY OF COMPLEX NUMBERS.}}%
\Folio{L0552}{Volume I\enspace / \enspace XXXI}{contents-b}{\PrintNumber{L0552}{532}}%
\noindent that it admits, our series corresponds to the four determinants
\[
QV^2,\quad iQV^2,\quad (1+i)QV^2,\quad i(1+i)QV^2
\]
respectively.

The property to be proved now follows immediately. If our series were zero, the number of classes of quadratic forms for the corresponding determinant would also vanish, which is impossible, since this number is always at least unity.

We conclude with a remark that facilitates the comparison just mentioned. In the series obtained at the cited place we may, without changing its value, sum over those odd primary numbers $\lambda+\nu i$ having no common factor with the determinant which are primary in the sense adopted in the present memoir. This follows at once because in any group of associated odd numbers, the number that is primary by one definition is plainly equal or opposite to the one given by the other definition, and because any term of the series remains unchanged when $\lambda+\nu i$ is replaced by $-\lambda-\nu i$.

\DRule%
\par\endgroup%
\Needspace{.49\textheight}\bigskip%
\DMarkPage{L0553}{XXXII. Quadratic forms with complex coefficients}%
\begingroup%
\PrintInfo{\DPage{553}{XXXII}{533}\DHead{}{}}%
\PrintInfo{\DPage{554}{XXXII}{534}\DHead{}{}}%
\Folio{L0553}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0553}{533}--\PrintNumber{L0554}{534}}%
\begin{center}
{\large INVESTIGATIONS\\
ON QUADRATIC FORMS\\
WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}

\smallskip

{\small BY}

\smallskip

MR. G. LEJEUNE DIRICHLET.
\end{center}

\smallskip{}

\DBand{\textls{Crelle}, Journal für die reine und angewandte Mathematik, vol. 24 pp. 291---371.}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{555}{XXXII}{535}\DHead{}{}}%
\Folio{L0555}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0555}{535}}%
\begin{center}
{\large INVESTIGATIONS\\
ON QUADRATIC FORMS\\
WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}
\end{center}

\DRule

\begin{center}
\textls{First part.}
\end{center}

The investigations to be presented in this memoir bear a close resemblance, both in their subject and in the results to which they lead, to other investigations already published\DMark{*)}\PrintNote{L0555-1}{535}{\DMark{*)}\, Recherches sur diverses applications de l’Analyse infinitésimale à la Théorie des Nombres. Vols. XIX and XXI of \textsc{Crelle}’s Journal\DMark{\textsuperscript{1})}.}\PrintNote{L0555-2}{535}{\DMark{\textsuperscript{1})}\, P. 411 of this edition of G. Lejeune Dirichlet’s Works.\qquad K.}. Before giving a general account of them, it is therefore fitting to recall briefly the question treated in the memoir just cited. That memoir concerns the theory of \textit{quadratic forms}. Begun with several statements by \textsc{Fermat} and the ingenious investigations of \textsc{Euler}, and established on a firm basis by \textsc{Lagrange}, the theory was later considerably enlarged by the work of \textsc{Legendre} and especially of Mr. \textsc{Gauss}, who devoted the greater part of his “\textit{Disquisitiones arithmeticae}” to it. It is now one of the principal branches of the science of numbers. As is well known, the properties of such an expression depend chiefly on an integer that is a very simple function of its coefficients and is therefore called the \textit{determinant} of the quadratic form. Although there are infinitely many forms with any given determinant, positive or negative, these forms always reduce to a finite number of distinct expressions, that is, expressions that cannot be transformed into one another. This fundamental property was established by \textsc{Lagrange}, who also gave the arithmetical operations by which the non-equivalent forms can be found when the numerical value of the determinant is given. But although the procedure sufficed for the purpose for which its illustrious author intended it, it shed no light on the general relation that must hold%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{556}{XXXII}{536}\DHead{536}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}}%
\Folio{L0556}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0556}{536}}%
between the determinant and the number of distinct forms that correspond to it. Thus the law expressing this dependence remained entirely unknown, although knowing it would be of great interest in itself and was indispensable for other investigations. This is precisely the question posed and solved in the memoir cited. The basic principle of its analysis is to express the characteristic properties of the system of non-equivalent forms corresponding to an arbitrary determinant by means of an equation one side of which contains nothing relating to those forms, while the other consists of as many infinite double series as there are forms, each having one of the quadratic expressions in its general term. The equation thus formed contains a variable subject only to the condition that it remain greater than unity. If we pass to the limiting case in which this variable approaches unity indefinitely, the double series all tend to a common limit that is easy to determine, and the equation is transformed so as to express the number of forms by an infinite series governed by a very simple law and easily summed with the aid of known formulas. This last operation shows two quite distinct cases in the expression for the number of forms corresponding to an arbitrary determinant, according as that determinant is negative or positive. In the first case the law has a purely arithmetical expression. For a positive determinant the expression is more complicated and in a sense mixed, since in addition to the arithmetical elements on which it depends, it contains others that originate in certain auxiliary equations occurring in the theory of binomial equations and so belong to algebra. This last result is especially remarkable and provides another example of the hidden relations that a thorough study of mathematical analysis reveals between apparently quite disparate questions.

The solution whose basic idea we have just recalled draws on only the most elementary properties of quadratic forms and is readily completed once those properties have been identified and expressed in an equation. It was therefore natural to try to extend the applications of this kind of analysis and use it to solve other similar questions of a higher order. The questions to be regarded%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{557}{XXXII}{537}\DHead{537}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}\DSig{G. Lejeune Dirichlet’s Works.}{68}}%
\Folio{L0557}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0557}{537}}%
as such are fairly numerous. In investigations of this kind we may replace quadratic forms by homogeneous functions of higher degree. We may also remain within the second degree, which is the case we took up first and the only one we treat in this memoir, and modify the nature of the quadratic forms, supposing, for example, that their coefficients are complex integers. The idea of considering such integers\DMark{*)}\PrintNote{L0557-1}{537}{\DMark{*)}\, Theoria residuorum biquadraticorum. Commentatio secunda.} is due to Mr. \textsc{Gauss}, who, as is well known, was led to it by his investigations on biquadratic residues. They showed him that the theory of these residues, which seems very complicated as long as it is referred to real integers, presents quite a different aspect from this new point of view and then reduces to a law of reciprocity of the utmost simplicity and elegance, quite analogous to the one long known for quadratic residues. The great importance of this profound idea goes beyond the simplifications it brings about. Its use is much wider, and it must be regarded as opening up a new field for arithmetical investigation.

Before transferring the question treated previously to the theory of numbers thus generalized, we had to undertake an indispensable preliminary investigation to determine how the fundamental propositions of the theory of quadratic forms must be modified to apply to complex integers. Once this was done, we found that the principles used in the memoir cited apply with equal success to the new question. Only, since the new question is more complicated, its solution requires more extensive discussion. For example, to pass to what we called the limiting case above we must now evaluate a quadruple definite integral, whereas previously we had to consider only double integrals, which moreover reduced at once to the quadrature of the ellipse or the hyperbola.

Without entering here into further details of the solution, we shall confine ourselves to saying that the final result is quite similar to the one corresponding to the second of the two cases distinguished above.%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{558}{XXXII}{538}\DHead{538}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}}%
\Folio{L0558}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0558}{538}}%
Indeed, for a complex determinant the number of forms is generally connected with the division of the complete elliptic function of the first kind whose modulus is $\sqrt{\frac{1}{2}}$, or equivalently with the division of the lemniscate into equal parts, the divisor or number of parts being a complex integer.

In addition to the result whose nature we have just indicated, the question yields two very singular and wholly unexpected special results. These concern the cases in which the determinant is a real integer or the product of such an integer by $\sqrt{-1}$. The number of forms can then be determined without using the equations for dividing elliptic functions. To speak only of the first case, since the second is essentially the same, the result is that, for a real integer $D$ regarded as the determinant of quadratic forms with complex coefficients, the number of distinct forms equals the product, or twice the product, of the two numbers that give the counts of forms for the opposite determinants $D$ and $-D$ in the ordinary sense. A very simple criterion distinguishes the two alternatives.

The investigations we have just outlined require rather extensive development, so we have had to divide our work into two parts. The first, which we publish now, contains the preliminary discussions and takes the solution of the main question as far as the point where it depends on summing a double series. We conclude this first part by examining the two special cases mentioned above, which can be treated completely without carrying out the double summation. In the second part we shall complete the general solution and discuss some subsidiary questions, such as those concerning the distribution of quadratic forms into genera. We have had to set those aside in the first part to avoid interrupting the treatment of the main question.

Although the elementary propositions of the theory of complex integers have already been set out by the illustrious mathematician cited above, we thought it might be convenient for the reader to find in a brief introduction those propositions that we shall use later.%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{559}{XXXII}{539}\DHead{539}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}\DSig{}{68\textsuperscript{*}}}%
\Folio{L0559}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0559}{539}}%
\par\Needspace{9\baselineskip}%
\begin{center}
\textls{Preliminary definitions and theorems.}

\S. 1.
\end{center}

Every expression of the following form is called a \textit{complex number}:
\[a+bi,\]
where $i$ denotes the imaginary quantity $\sqrt{-1}$, and $a$ and $b$ have arbitrary real values. As we often need to distinguish the case in which one of the real values $a$ and $b$ vanishes from the case in which both are different from zero, we shall call the preceding expression a \textit{monomial} or a \textit{binomial} according to which case applies.

The real number
\[a^2+b^2,\]
which is positive except when both $a=0$ and $b=0$, will be called the \textit{norm} of the complex number $a+bi$. This norm is therefore the square of what is commonly called the modulus of the imaginary expression $a+bi$. Since this square will occur much more often in our investigations than the modulus itself, it is appropriate to give it the special name proposed by Mr. \textsc{Gauss}, especially since the word modulus might lead to ambiguity.

We shall denote the norm by placing the symbol $N$ before the complex number in question and writing
\[N(a+bi).\]
With this notation we have the following evident equations, which we shall often have occasion to use:
\[N(kl)=N(k)N(l),\quad N\left(\frac{k}{l}\right)=\frac{N(k)}{N(l)}.\]

In the theory of complex numbers we must consider the four units:
\[1,\quad i,\quad -1,\quad -i,\]
any one of which may be denoted by $i^\varrho$, with $\varrho=0$, $1$, $2$, $3$.

The following four numbers are called associated complex numbers:
\[a+bi,\quad -b+ai,\quad -a-bi,\quad b-ai,\]
each of them gives the other three when multiplied by $i$, $-1$, and $-i$. These four numbers are always unequal unless both $a=0$ and $b=0$.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{560}{XXXII}{540}\DHead{540}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}}%
\Folio{L0560}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0560}{540}}%
Two complex numbers
\[a+bi,\quad a-bi\]
are called conjugates, since each is changed into the other when $i$ is replaced by $-i$. Such numbers are always unequal except when $b=0$.

Associated numbers have a common norm, and the same is true of two conjugate numbers.

The preceding remarks apply to arbitrary complex numbers.

The names given to complex numbers $a+bi$ depend on the nature of the real numbers $a$ and $b$ that constitute their components. A complex number $a+bi$ is called integral when $a$ and $b$ are both integers, rational when $a$ and $b$ are both rational, and irrational in every other case. Since the numbers we shall consider are nearly always complex integers, we shall generally omit these adjectives unless doing so could cause ambiguity.

When a complex integer $k$ satisfies $N(k)=1$, we can conclude that $k=i^\varrho$. We also see from the equation $N(kl)=N(k)N(l)$ that the norm of an integer $kl$ which is a multiple of another integer $l$ is itself a multiple of the norm of the latter. It follows that the divisors of any integer $m$ always have norms less than or at most equal to the norm of $m$, and that equality can hold only when the divisor coincides with the number in question or one of its three associates.

If, then, for brevity we call a complex number greater than another when its norm exceeds that of the other, we may say that the greatest divisors of a complex integer are the integer itself and its associates.

A complex integer $a+bi$ other than $i^\varrho$ is called composite if it can be decomposed into two factors, neither of the form $i^\varrho$. Otherwise it is called prime.

It is easy to see that associated numbers are always either all prime or all composite, and that the same is true of two conjugate numbers.

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 2.
\end{center}

If $m$ and $m_1$ denote any two complex integers, we can always find a complex integer $q$ such that
\[N(m-m_1q)\mathrel{\overset{=}{<}}\tfrac{1}{2}N(m_1).\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{561}{XXXII}{541}\DHead{541}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}}%
\Folio{L0561}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0561}{541}}%
\noindent To see this, it is enough to observe that
\[N(m-m_1q)=N(m_1)N\left(\frac{m}{m_1}-q\right),\]
and that the two real integers that enter into $q$ can always be chosen so as to differ from the real part of $\frac{m}{m_1}$ and from the coefficient of $i$ in that expression by real quantities whose absolute values do not exceed $\frac{1}{2}$. It is easy to base on this a procedure for finding the greatest common divisor of any two complex integers $m$ and $m_1$. We form the equations
\[m=m_1q+m_2,\quad m_1=m_2q_1+m_3,\quad \Ddots{3},\quad m_h=m_{h+1}q_h,\]
where the integers $q$, $q_1$, \Ddots{3} are chosen so that
\[N(m_2)\leqq\tfrac{1}{2}N(m_1),\quad N(m_3)\leqq\tfrac{1}{2}N(m_2),\quad \Ddots{3},\]
and thus we necessarily arrive at a last equation in which $m_{h+2}=0$. Looking through the preceding equations then shows that every common divisor of $m$ and $m_1$ also divides the integers $m_2$, $m_3$, \Ddots{3}, $m_{h+1}$. On reading the same equations in reverse, we see at once that, conversely, every divisor of $m_{h+1}$ is also a common divisor of $m$ and $m_1$. Hence the greatest common divisor sought is the integer $m_{h+1}$ or one of its associates, and in the special case when $m$ and $m_1$ are relatively prime, $m_{h+1}$ is always of the form $i^\varrho$.

This procedure leads to a proof of the following theorem:

“If $m$ and $m_1$ are relatively prime and the product $mn$ is divisible by $m_1$, then $n$ is necessarily a multiple of $m_1$.”

Indeed, by the foregoing we must have $m_{h+1}=i^\varrho$. On the other hand, since $mn$ is assumed to be divisible by $m_1$, the preceding equations multiplied by $n$ show that the products $m_2n$, $m_3n$, \Ddots{3}, $m_{h+1}n$ are also multiples of $m_1$. The last of these conclusions is the result to be established.

The theorem just proved is entirely analogous to the one that in the ordinary theory underlies every investigation of numbers insofar as they are divisible by one another, decomposable into prime factors, and so forth. It will therefore yield the same consequences for the theory of complex numbers.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{562}{XXXII}{542}\DHead{542}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}}%
\Folio{L0562}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0562}{542}}%
In particular, if $m_1$ is prime in the absolute sense, we conclude that such a number must divide at least one of the factors whenever it divides a product of two or more factors. It also follows that an integer relatively prime to several others is relatively prime to their product, that an integer divisible by several others which are pairwise relatively prime is also divisible by their product, and so forth.

The well-known theorem that a real number can be decomposed into real prime factors in only one way also has its analogue in the theory of complex numbers. Just as the prime factors in that theorem are tacitly taken to be positive, or at least each is taken with a specified sign, we must proceed in an analogous way here. Suppose for this purpose that in each group of associated numbers we single out one of them, chosen arbitrarily, and call it a primary number. On this assumption, any integer $m$ can always be put in the form
\[m=i^\varrho abc\Ddots{3},\]
where $a$, $b$, $c$ are primary primes, equal or unequal, and it is easy to see that this decomposition is always unique. Indeed, suppose also that
\[m=i^{\varrho'}a'b'c'\Ddots{3},\]
where $a'$, $b'$, $c'$ are likewise primary primes. For the two equations to agree, $a$ must necessarily divide one of the numbers $a'$, $b'$, $c'$, \Ddots{4} Now since these are prime and primary, $a$ must coincide with one of them, say $a'$. Dividing the two equations by $a$ and continuing in the same manner establishes that the decompositions are identical. If, as in the ordinary theory, we collect equal prime factors into powers, we thus obtain uniquely
\[m=i^\varrho a^\alpha b^\beta c^\gamma\Ddots{3},\]
where $a$, $b$, $c$, \Ddots{3} denote distinct primary primes and the exponents $\alpha$, $\beta$, \Ddots{3} are all at least unity. That is, the bases and their exponents, as well as the factor $i^\varrho$, are completely determined once the number $m$ is given.

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 3.
\end{center}

Before proceeding further, we should seek conditions that determine whether a complex integer is prime or composite.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{563}{XXXII}{543}\DHead{543}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}}%
\Folio{L0563}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0563}{543}}%
I. Let us first consider a binomial number $a+bi$, and let $N(a+bi)=p$. It is easy to prove that $a+bi$ is prime or not according as its norm, considered in the ordinary sense, is itself prime or composite. First observe that if $a+bi$ is composite, so that we may suppose
\[a+bi=(c+di)(f+gi),\quad N(c+di)>1,\quad N(f+gi)>1,\]
then
\[N(a+bi)=N(c+di)N(f+gi),\]
that is, $N(a+bi)$ is composite. Having established this first point, we need only prove that if $N(a+bi)=a^2+b^2$ is composite, then $a+bi$ is also composite. Let
\[a^2+b^2=mn,\]
where $m$ and $n$ are real integers both different from unity. If $a+bi$, and hence $a-bi$ as well, were assumed to be prime, then by the theorem proved at the end of the preceding section, the preceding equation in the form $(a+bi)(a-bi)=mn$ would require that $m$ and $n$ also be prime, for otherwise the right-hand side would contain more prime factors than the left. Moreover, $m$, apart from a factor of the form $i^\varrho$, would have to coincide with one of the numbers $a+bi$, $a-bi$. This is impossible, since they are binomials whereas $m$ is a monomial.

II. The preceding proof shows that finding all binomial primes comes down to finding which positive real primes can be written as a sum of two squares. For primes of the form $4n+3$ such a decomposition is impossible, since the sum of two squares always has one of the forms
\[4n,\quad 4n+1,\quad 4n+2.\]
Thus there remain only primes $4n+1$ and the number 2.

Let $p$ be a prime of the form $4n+1$. It is easy to prove that there are always two groups of associated binomial primes with common norm $p$. This follows at once from the well-known theorem that a prime $4n+1$ is always the sum of two squares in exactly one way. But we have no need of that theorem, which may instead be regarded as a corollary of the theory of complex numbers. We shall assume only that the real integer $\xi$ can%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{564}{XXXII}{544}\DHead{544}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}}%
\Folio{L0564}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0564}{544}}%
always be chosen so as to make the expression $\xi^2+1$ divisible by $p$. This follows, among other ways, from \textsc{Wilson}’s theorem, by virtue of which we may put
\[\xi=1\pdot2\Ddots{3}\tfrac{1}{2}(p-1).\]
Since the product $(\xi+i)(\xi-i)$ is thus divisible by the number $p$, which clearly divides neither of these two factors, we conclude that $p$ is composite. Accordingly, let
\[p=(a+bi)(c+di),\quad a^2+b^2>1,\quad c^2+d^2>1,\]
then $p^2=(a^2+b^2)(c^2+d^2)$. Since the only decomposition of the real number $p^2$ into positive factors different from unity is $p\times p$, we conclude that
\[p=a^2+b^2=(a+bi)(a-bi),\]
where the two factors $a+bi$, $a-bi$, which are clearly binomials and whose common norm is a real prime, are themselves prime.

Observe also that the primes $a+bi$ and $a-bi$ are always distinct, that is, they are neither equal nor associated. Indeed, since one of $a$, $b$ is clearly even and the other odd, the assumption
\[a-bi=i^\varrho(a+bi)\]
would first require $i^\varrho=\pm1$, and consequently one of the two equations $a=0$, $b=0$, which are plainly impossible.

Thus there are always two distinct groups of binomial primes with any positive prime $4n+1$ as their common norm. Moreover, there are only two such groups, for it follows from the theorem already cited that if we assume
\[(a'+b'i)(a'-b'i)=(a+bi)(a-bi),\]
each of the factors on the left is necessarily equal to or associated with one of those on the right.

The number 2, which can also be written as a sum of two squares, gives rise to only one group of binomial primes, since in this case the two conjugate numbers $1+i$, $1-i$ belong to the same group.

III. It remains to examine which monomial numbers play the part of primes in the theory of complex integers. Since any number belongs, in this respect, to the same category as its associates, we need consider only positive monomial numbers. Among these, those that are composite in the ordinary sense are also composite in the theory of complex integers, so%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{565}{XXXII}{545}\DHead{545}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}\DSig{G. Lejeune Dirichlet’s Works.}{69}}%
\Folio{L0565}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0565}{545}}%
the question concerns only positive primes. The primes $4n+1$ and the number 2 have already been found to be composite, so in the end only primes $4n+3$ remain to be considered. It is easy to see that these are prime here, just as they are in the ordinary sense. Indeed, if for a number $q$ of this kind we had
\[q=(a+bi)(c+di),\quad N(a+bi)>1,\quad N(c+di)>1,\]
and consequently $q^2=(a^2+b^2)(c^2+d^2)$, then, since $q^2$ can be decomposed into positive factors different from unity in only one way, we would have to have $q=a^2+b^2$, which is impossible, as we have already observed.

IV. Complex numbers, considered with respect to the divisor $1+i$ and its second power $(1+i)^2=2i$, fall into three classes, for which it is useful to introduce special names.

A number will be called \textit{odd} when it is not divisible by $1+i$, \textit{semi-even} when it is divisible by $1+i$ but not by $(1+i)^2$ or, equivalently, by 2, and finally \textit{even} when it is divisible by 2. A complex integer $a+bi$ plainly falls into the first case when one of the two real integers $a$ and $b$ is even and the other odd, into the second when both are odd, and finally into the third when $a$ and $b$ are both even.

V. We have already observed that it can be useful to single out one of the four associated numbers in a group and regard it, as it were, as the primitive or primary number of that group, the other three being regarded as derived from it by multiplying it by $-1$, $\pm i$. The need for a fixed rule for this distinction is felt especially with odd numbers. We shall therefore agree to call the plainly unique number $a+bi$ satisfying both of the following congruences the \textit{primary} number in a group of odd complex integers:
\[a\equiv1\Dmod{4},\qquad b\equiv0\Dmod{2}.\]
It follows readily from this definition that the product of two, and hence of any number of, primary odd integers is itself primary.

This convention already covers all primes except those derived from the number 2, namely $1+i$, $-1+i$, $-1-i$, $1-i$. Although choosing a primary number is of little use for these, for the sake of uniformity we shall regard $1+i$ as primary.%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{566}{XXXII}{546}\DHead{546}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}}%
\Folio{L0566}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0566}{546}}%
\par\Needspace{6\baselineskip}%
\begin{center}\S. 4.\end{center}

Given an arbitrary complex integer $m$, we can always conceive of all the complex integers as divided into classes, two integers being placed in the same class or in different classes according as their difference is or is not a multiple of $m$. If we then choose any term from each of these classes, we obtain what we shall call \textit{a system of residues} for the given modulus $m$. Such a system thus contains, for every integer, exactly one term congruent to it modulo the corresponding modulus. To construct a system of residues we need only find a condition satisfied by exactly one term of each class and then determine all the distinct integers that satisfy it. We arrive at such a condition, for example, if we first let $x+yi$ denote the general term of one class, find the terms in that class for which $y$ has the least nonnegative value, and then choose from these infinitely many terms the necessarily unique one in which $x$, likewise assumed nonnegative, is in turn a minimum. To find the nature of such a term, let $m=a+bi$, and let $\alpha+\beta i$ denote an arbitrarily chosen complex integer. Then the general term of the class to which this integer belongs is given by
\[x+yi=(a+bi)(t+ui)+\alpha+\beta i,\quad x=at-bu+\alpha,\quad y=bt+au+\beta,\]
where $t$ and $u$ range over all real integers from $-\infty$ to $\infty$. The last of these equations shows that all possible values of $y$ satisfy $y\equiv\beta\Dmod{h}$, where $h$ denotes the greatest common divisor (taken positive) of $a$ and $b$. It follows that $y$ can always equal one, and only one, of the integers $0$, $1$, $2$, $\Ddots{3}$, $h-1$. Let $y_0$ be the integer among these that satisfies the preceding congruence. For $y$ to attain this particular value, we must satisfy the equation
\[bt+au=y_0-\beta,\]
which is always solvable, and whose complete solution, expressed in terms of a particular solution $t_0$, $u_0$, is
\[t=t_0+\frac{a}{h}z,\quad u=u_0-\frac{b}{h}z,\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{567}{XXXII}{547}\DHead{547}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}\DSig{}{69\textsuperscript{*}}}%
\Folio{L0567}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0567}{547}}%
\noindent where $z$ denotes an arbitrary real integer. Using these expressions, the equation in $x$ becomes
\[x=at_0-bu_0+\frac{p}{h}z,\]
where we assume $a^2+b^2=p$. Since the indeterminate $z$ can still be chosen at will, we see that the least nonnegative value that $x$ can take is one of the following:
\[0,\quad 1,\quad 2,\quad \Ddots{3},\quad \frac{p}{h}-1,\]
and it is equally clear that only one of these values is possible for $x$. We have thus found that every class contains exactly one term in which $x$ and $y$ respectively lie in the sequences
\[x=0,\quad 1,\quad 2,\quad \Ddots{3},\quad \frac{p}{h}-1,\qquad y=0,\quad 1,\quad 2,\quad \Ddots{3},\quad h-1,\]
and see that to obtain a system of residues for the modulus $a+b\imath$ we need only put the foregoing values into the expression $x+yi$ in all possible combinations.

One special case merits particular attention, namely when $a$ and $b$ are relatively prime. The required system then reduces simply to the sequence
\[0,\quad 1,\quad 2,\quad \Ddots{3},\quad p-1,\]
so that for a modulus $m$ of this kind we can always find a real integer $\xi$ satisfying the congruence
\[\xi\equiv k\Dmod{m},\]
where $k$ denotes an arbitrary complex integer.

\par\Needspace{6\baselineskip}%
\begin{center}\S. 5.\end{center}

The result just obtained has several important consequences, which we shall indicate briefly.

I. We see first that the system of residues corresponding to an arbitrary modulus $m$ always contains the following number of terms:
\[N(m),\]
for $\frac{p}{h}h=p=N(m)$.

II. We can also determine separately how many of these terms are divisible by a factor $k$ of $m$. Indeed, it is easy to%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{568}{XXXII}{548}\DHead{548}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}}%
\Folio{L0568}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0568}{548}}%
see that these terms, when divided by $k$, form a system of residues for the modulus $\frac{m}{k}$, so the number to be found is expressed by
\[N\left(\frac{m}{k}\right).\]

III. Knowing from the foregoing the number of terms of which every system of residues for the modulus $m$ must consist, we can conclude that if we have $N(m)$ integers such that the difference between any two of them is never a multiple of $m$, then these integers necessarily form a system of residues for the modulus $m$.

For an application of this principle, let $\mu$ be the general term of a system of residues for the modulus $m$, and let $n$ and $l$ denote two fixed integers, the first of which is relatively prime to $m$. I say that the expression $n\mu+l$ also represents such a system. Since it takes the required number of values, we need only check that no two of them can differ by a multiple of $m$. This is evident, for if $\mu'$ and $\mu''$ denote two of the possible values of $\mu$, the difference $n\mu'+l-(n\mu''+l)$ equals the product $n(\mu'-\mu'')$, whose first factor is relatively prime to $m$ and whose second factor is not a multiple of that integer.

Since the expression $n\mu+l$ represents a system of residues, there is always a unique value among those that $\mu$ takes for which the expression is divisible by $m$. In other words, the congruence
\[nx+l\equiv0\quad\Dmod{m},\]
is always solvable when $n$ is relatively prime to $m$, and its general solution is of the form
\[x\equiv x_0\quad\Dmod{m},\]
where $x_0$ denotes a particular solution. The congruence thus has a unique root when we follow the usual practice of treating as a single root all values that differ from one another by multiples of the modulus. Since the congruence in question is equivalent to the equation
\[nx+my+l=0,\]
we see also that the general solution of the equation is given by the formulas
\[x=x_0+mz,\quad y=y_0-nz,\]
where $x_0$, $y_0$ denote any particular solution, and $z$ is an arbitrary%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{569}{XXXII}{549}\DHead{549}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}}%
\Folio{L0569}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0569}{549}}%
complex integer. As for actually solving this equation or the equivalent congruence, this can be done by the algorithm used above to find the greatest common divisor of two complex integers. Since we shall have no need of it, we shall not dwell on the solution, which is entirely analogous to that for real integers.

IV. Let $a$, $b$, $c$, \Ddots{3} now be any number of pairwise relatively prime complex integers. Construct systems of residues for each of these integers and for their product $m=abc\Ddots{3}$, and denote the general terms of those systems by $\alpha$, $\beta$, $\gamma$, \Ddots{3} and $\mu$. If, for each of the integers $\mu$, we determine the numbers $\alpha$, $\beta$, $\gamma$, \Ddots{3} that differ from it respectively by a multiple of $a$, $b$, $c$, \Ddots{3}, then to each integer $\mu$ there corresponds a unique combination of the form $\alpha$, $\beta$, $\gamma$, \Ddots{4} Conversely, let us show that every such combination always arises from one of the integers $\mu$ and can arise from only one of them. The latter assertion is easy to justify. If the same combination corresponded to two distinct integers $\mu$, their difference would be divisible by $a$, $b$, $c$, \Ddots{3} and therefore also by $m$, contrary to the nature of the system of which $\mu$ is the general term. Having thus found that all the combinations arising from the integers $\mu$ are distinct, we need only observe that the number of all possible combinations is plainly
\[
N(a)N(b)N(c)\Ddots{3}=N(m),
\]
that is, equal to the number of integers $\mu$, to establish the proposition.

V. It is easy to see that if $\mu$ is relatively prime to $m$, the corresponding integers $\alpha$, $\beta$, $\gamma$, \Ddots{3} are \textit{all} relatively prime to $a$, $b$, $c$, \Ddots{3} respectively, and conversely. Accordingly, if for any integer $l$ we let $\psi(l)$ denote the number of terms in a system of residues for the modulus $l$ that are relatively prime to that modulus, then for a modulus $m$ decomposed into pairwise relatively prime factors $a$, $b$, $c$, \Ddots{3} we have
\[
\psi(m)=\psi(a)\psi(b)\psi(c)\Ddots{4}
\]

VI. By means of the preceding observation we can determine the function $\psi(m)$ for an arbitrary modulus $m$. First let $m=a^\alpha$, where $a$ denotes a prime and the exponent $\alpha$ is at least equal%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{570}{XXXII}{550}\DHead{550}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}}%
\Folio{L0570}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0570}{550}}%
to unity. In this case the number of terms in the system of residues for the modulus $m$ that are relatively prime to $m$ is plainly obtained by taking the total number of terms in the system and subtracting the number of terms divisible by $a$. The first of these numbers is $N(a^\alpha)$ and the second is $N(a^{\alpha-1})$ (see I and II above), so we obtain for the difference sought
\[
N(a^\alpha)-N(a^{\alpha-1})=(A-1)A^{\alpha-1},
\]
assuming $A=N(a)$.

It is then easy to see that for an arbitrary number
\[
m=i^\varrho a^\alpha b^\beta c^\gamma\Ddots{3},
\]
where $a$, $b$, $c$, \Ddots{3} are distinct primary primes and the exponents $\alpha$, $\beta$, $\gamma$, \Ddots{3} are all different from zero, we have
\[
\psi(m)=(A-1)A^{\alpha-1}\pdot(B-1)B^{\beta-1}\pdot(C-1)C^{\gamma-1}\Ddots{3},
\]
putting for brevity
\[
N(a)=A,\quad N(b)=B,\quad N(c)=C,\quad\Ddots{3},
\]
and we should add that when $m$ is of the form $i^\varrho$, the function $\psi(m)$ reduces to positive unity.

\par\Needspace{9\baselineskip}%
\begin{center}
\textls{Theory of quadratic residues.}

\S. 6.
\end{center}

Given any two complex integers $k$ and $m$, the first is called a \textit{quadratic residue} or \textit{non-residue} with respect to the second according as the congruence
\[
x^2\equiv k\Dmod{m},
\]
in which the unknown $x$ is also regarded as complex, is or is not solvable.

To proceed from the simple to the composite in looking for conditions that distinguish these cases, we first take $m$ to be an odd prime\DMark{*)}\PrintNote{L0570-1}{550}{\DMark{*)}\, The case in which the modulus reduces to the form $i^\varrho$ raises no question, since any integer is a quadratic residue of such a modulus. It is worth observing, however, that the formulas to be established give nothing inaccurate if $m$ is assumed to have this form, so that we may dispense with considering this exceptional case in the general investigations.} that does not divide $k$, which remains arbitrary. Let
\begin{equation*}
\tag*{($M$)}
\mu_1,\quad\mu_2,\quad\mu_3,\quad\Ddots{3}
\end{equation*}
be the system of residues for the modulus $m$, excluding the term%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{571}{XXXII}{551}\DHead{551}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}}%
\Folio{L0571}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0571}{551}}%
of that system which is a multiple of $m$. The congruence
\[
\mu x\equiv k\Dmod{m},
\]
in which $\mu$ denotes any integer of the system $(M)$, is then always satisfied by exactly one value $x$ in the sequence $(M)$. Let us now distinguish the two cases that the relation of $k$ to $m$ can present, and suppose first that $k$ is a quadratic non-residue with respect to $m$. On this assumption $x$ always differs from $\mu$, so the integers $(M)$ can be divided into groups of two terms whose product is congruent to $k\Dmod{m}$. Since there are clearly $\frac{1}{2}(p-1)$ such groups, where we assume $p=N(m)$, multiplying gives
\[
\mu_1\mu_2\mu_3\Dcdots{3}\equiv k^{\frac{1}{2}(p-1)}\Dmod{m}.
\]
In the second case, where $k$ is a quadratic residue with respect to $m$, the terms of the sequence $(M)$ can again be grouped after we remove the terms $\mu$ such that $\mu^2\equiv k\Dmod{m}$. There are plainly always two terms satisfying this last condition, one congruent to the other with its sign changed. Their product is therefore congruent to $-k\Dmod{m}$, so that multiplying it by all the other terms arranged in groups gives
\[
\mu_1\mu_2\mu_3\Dcdots{3}\equiv-k^{\frac{1}{2}(p-1)}\Dmod{m}.
\]
Since the product $\mu_1\mu_2\mu_3\Ddots{3}$ is independent of the integer $k$, we can determine it by assigning a particular value to $k$. If we assume $k=1$ for this purpose, which clearly belongs to the second case, we find
\[
\mu_1\mu_2\mu_3\Dcdots{3}\equiv-1\Dmod{m},
\]
which is analogous to \textsc{Wilson}’s well-known theorem. With its aid the preceding congruences combine into the simpler form
\[
k^{\frac{1}{2}(p-1)}\equiv\pm1\Dmod{m},
\]
where we must take the upper or lower sign according as $k$ is or is not a quadratic residue with respect to $m$.

We shall henceforth denote by $\Dsqleg{k}{m}$ the number $\pm1$ appearing in the preceding congruence, so that
\[
k^{\frac{1}{2}(p-1)}\equiv\Dsqleg{k}{m}\Dmod{m}.
\]
The symbol $\Dsqleg{k}{m}$ is analogous to the one introduced by \textsc{Legendre}, which is now in general use. It is important, however, to distinguish%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{572}{XXXII}{552}\DHead{552}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}}%
\Folio{L0572}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0572}{552}}%
these two kinds of notation, since the second, restricted to real integers, does not always express the value that our proposed notation gives in that special case. For example, taking $k=2$, $m=3$, we have
\[
\Dsqleg{2}{3}=1,\qquad\Dleg{2}{3}=-1.
\]
There is nothing surprising about this, since a congruence such as $x^2\equiv2\Dmod{3}$, which is insoluble while the unknown is assumed real, may have solutions when the unknown is allowed imaginary values.

With the notation we have just adopted, we have the following two evident equations:
\begin{equation*}
\tag*{($a$)}
\Dsqleg{k}{m}=\Dsqleg{l}{m},\quad\Dsqleg{k}{m}\Dsqleg{k'}{m}\Dsqleg{k''}{m}\Ddots{3}=\Dsqleg{kk'k''\Ddots{3}}{m},
\end{equation*}
where we assume $k\equiv l\Dmod{m}$, and $k$, $k'$, $k''$, \Ddots{3} are arbitrary integers not divisible by $m$.

We shall now show that the question whether $k$ is or is not a quadratic residue with respect to $m$ can always be reduced to an analogous question involving real integers alone. In other words, we shall prove that an expression such as $\Dsqleg{k}{m}$ can always be reduced to one of the form $\left(\vphantom{\frac{k}{m}}\;\right)$.

Before showing how this reduction can be made, observe that the expression $\Dsqleg{k}{m}$ clearly remains unchanged when the number $m$ is replaced by one of its associates. We may therefore assume from now on that $m=a+bi$, with $a$ and $b$ odd and even, respectively. We shall treat in turn the case where $b=0$ and the case where $b$ is different from zero.

1. In the first of these cases $m=a$, where $a$ denotes, apart from its sign, a real prime $4n+3$. Put also $k=\alpha+\beta i$. To obtain the value of $\Dsqleg{\alpha+\beta i}{a}$ we need only decide whether the congruence
\begin{equation*}
\tag*{(1)}
x^2\equiv\alpha+\beta i\Dmod{a}
\end{equation*}
is solvable. If we put $x=\varphi+\psi i$ in it, this congruence splits into the following two equivalent simultaneous congruences, which contain%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{573}{XXXII}{553}\DHead{553}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}\DSig{G. Lejeune Dirichlet’s Works.}{70}}%
\Folio{L0573}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0573}{553}}%
only real integers:
\begin{equation*}
\tag*{(2)}
\varphi^2-\psi^2\equiv\alpha,\quad 2\varphi\psi\equiv\beta\Dmod{a}.
\end{equation*}
Squaring the last two congruences and adding gives
\[
(\varphi^2+\psi^2)^2\equiv\alpha^2+\beta^2\Dmod{a},
\]
or equivalently, since $\alpha^2+\beta^2$ is not divisible by $a$,
\begin{equation*}
\tag*{(3)}
\Dleg{\alpha^2+\beta^2}{a}=1,
\end{equation*}
so that condition (3) is necessary for congruence (1) to be solvable. Conversely, I say that if this condition holds, congruence (1) is solvable, or equivalently, the two simultaneous congruences (2) are solvable. Consider first the case in which $\alpha\equiv0\Dmod{a}$. In this case condition (3) plainly holds. The first of congruences (2) is then satisfied by putting $\psi=\pm\varphi$, which changes the second to $2\varphi^2\equiv\pm\beta\Dmod{a}$, plainly solvable if the sign is suitably chosen. It remains to consider the case where $\alpha$ is not divisible by $a$. By condition (3), assumed satisfied, there exists a real integer $s$ with $s^2\equiv\alpha^2+\beta^2$, and hence $(s+\beta)(s-\beta)\equiv\alpha^2\Dmod{a}$. Since $\alpha$ is not divisible by $a$, we conclude from this last congruence that
\[
\Dleg{s+\beta}{a}=\Dleg{s-\beta}{a}=\pm1,
\]
and we observe that it is always possible to arrange for the upper sign to hold. Indeed, the congruence in $s$ from which we started contains only the square $s^2$, so when the lower sign holds we may replace $s$ by $-s$, which changes the expressions $\Dleg{s+\beta}{a}$, $\Dleg{s-\beta}{a}$ into $-\Dleg{s-\beta}{a}$, $-\Dleg{s+\beta}{a}$, respectively. Thus if $s$ is suitably chosen we have
\[
\Dleg{s+\beta}{a}=\Dleg{s-\beta}{a}=1.
\]
On this assumption we can find two real integers $t$ and $u$ such that
\[
t^2\equiv s+\beta,\quad u^2\equiv s-\beta\Dmod{a},
\]
and hence
\[
(tu)^2\equiv s^2-\beta^2\equiv\alpha^2,\quad tu\equiv\pm\alpha\Dmod{a},
\]
the ambiguous sign depending on the choice of $t$ and $u$. Also, since the integers $t$ and $u$ can be chosen even or odd at will, we can always%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{574}{XXXII}{554}\DHead{554}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}}%
\Folio{L0574}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0574}{554}}%
choose them of the same parity, that is, either both even or both odd. It is then easy to see that congruences (2) are satisfied by the following integral expressions:
\[\varphi=\tfrac{1}{2}(t\pm u),\quad \psi=\tfrac{1}{2}(t\mp u),\]
\noindent where we assume that the signs are chosen in accordance with the sign that holds in the congruence $tu\equiv\pm\alpha$. This is readily checked by substitution, taking into account the conditions that $s$, $t$, $u$ are assumed to satisfy.

It follows from the foregoing that if $\Dsqleg{\alpha+\beta i}{a}=1$, then $\Dleg{\alpha^2+\beta^2}{a}=1$, and that the converse also holds. This and the fact that both preceding expressions are always of the form $\pm1$ show that, for any integer $\alpha+\beta i$ not divisible by the prime $a$, we always have
\begin{equation*}\tag*{($b$)}\Dsqleg{\alpha+\beta i}{a}=\Dleg{\alpha^2+\beta^2}{a}.\end{equation*}
\noindent Observe that in the special case where one of the integers $\alpha$, $\beta$ vanishes, we have
\[\Dsqleg{\alpha+\beta i}{a}=1.\]

II. Consider now the case where the imaginary part of $m=a+bi$ is nonzero. To decide whether the congruence $x^2\equiv\alpha+\beta i\Dmod{m}$ is solvable in this case, observe that by what was proved above about the residues for a modulus $a+bi$ in which $a$ and $b$ are relatively prime, we may take $x$ to be real. The preceding congruence is then equivalent to the equation
\[x^2-\alpha-\beta i=(\varphi+\psi i)(a+bi),\]
\noindent or to the simultaneous equations involving real integers alone:
\begin{equation*}\tag*{(4)}x^2-\alpha=a\varphi-b\psi,\quad -\beta=b\varphi+a\psi.\end{equation*}
\noindent Multiplying the two equations by $a$ and $b$, respectively, and adding, we find
\begin{equation*}\tag*{(5)}ax^2-a\alpha-b\beta=p\varphi.\end{equation*}
\noindent Observe now that $a\alpha+b\beta$ cannot be divisible by $p$. If it were, then $p$ would also divide $x$, which is impossible by virtue of the congruence $x^2\equiv\alpha+\beta i\Dmod{a+bi}$. Its left-hand side is, like the right-hand side, relatively prime to $a+bi$ and consequently also to $p$, since $x$ is real. Equation (5) therefore%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{575}{XXXII}{555}\DHead{555}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}\DSig{}{70\textsuperscript{*}}}%
\Folio{L0575}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0575}{555}}%
gives
\begin{equation*}\tag*{(6)}\Dleg{a}{p}=\Dleg{a\alpha+b\beta}{p}.\end{equation*}
\noindent Now I say that if this equation, which is a very simple consequence of the congruence $x^2\equiv\alpha+\beta i\Dmod{m}$, is assumed to hold, then the congruence, or equivalently equations (4), is solvable. Indeed, condition (6) immediately gives equation (5), which, upon substituting the value of $p$, namely $a^2+b^2$, becomes
\[a(x^2-\alpha-a\varphi)=b(\beta+b\varphi).\]
\noindent Since $a$ and $b$ are relatively prime, we must have $\beta+b\varphi=-a\psi$, where $\psi$ is an integer, and consequently $x^2-\alpha-a\varphi=-b\psi$. These equations coincide with the ones whose solvability we wish to prove.

Equation (6) can be written as
\[\Dleg{a}{p}\Dleg{a\alpha+b\beta}{p}=1,\]
\noindent and we see that each of the two equations
\[\Dsqleg{\alpha+\beta i}{a+bi}=1,\quad \Dleg{a}{p}\Dleg{a\alpha+b\beta}{p}=1\]
\noindent is always a necessary consequence of the other. From this, and since their left-hand sides are always of the form $\pm1$, we conclude that
\[\Dsqleg{\alpha+\beta i}{a+bi}=\Dleg{a}{p}\Dleg{a\alpha+b\beta}{p}.\]
\noindent This equality can be put in a simpler form, since we always have
\[\Dleg{a}{p}=1.\]
\noindent Indeed, the equation $a^2+b^2=p$ immediately gives $\Dleg{p}{a}=1$ if we use \textsc{Legendre}’s symbol extended, as Mr. \textsc{Jacobi} proposed, to composite numbers\DMark{\textsuperscript{1})}\PrintNote{L0575-1}{555}{\DMark{\textsuperscript{1})}\, The theorems constituting the theory of quadratic residues for real numbers are generally known, so when we use them we shall omit their statements. For the less familiar use of \textsc{Legendre}’s symbol extended to composite numbers, one may consult the report of the Berlin Academy, Oct. 1837, or \S. 2 of the memoir already cited: “Recherches sur diverses applications de l’Analyse infinitésimale à la Théorie des Nombres.”\DMark{*)}}\PrintNote{L0575-2}{555}{\DMark{*)}\, P. 422 of this edition of G. Lejeune Dirichlet’s Works.\qquad K.}, and hence $\Dleg{a}{p}=1$, since $p$ is positive and of the form $4n+1$.%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{576}{XXXII}{556}\DHead{556}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}}%
\Folio{L0576}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0576}{556}}%
Thus for any integer $\alpha+\beta i$ not divisible by the prime $a+bi$ in which $b$ is even and nonzero, we have
\begin{equation*}\tag*{($c$)}\Dsqleg{\alpha+\beta i}{a+bi}=\Dleg{a\alpha+b\beta}{p}.\end{equation*}
\noindent It is important to observe that equation ($b$) is entirely distinct from the one just established and is not obtained from it by setting $b=0$.

\par\Needspace{6\baselineskip}%
\begin{center}\S. 7.\end{center}

We may now address what must be regarded as the most important question in the theory of quadratic residues. Given any complex integer $k$, the aim is to find criteria that distinguish the odd primes $m$ for which $k$ is a quadratic residue from those to which it bears the opposite relation. By equation ($a$), proved above, if $k$ is composite the question at once reduces to similar questions concerning the factors of $k$. We therefore need consider only the four possibilities
\[k=\pm1,\quad i,\quad 1+i,\quad \alpha+\beta i,\]
\noindent where $\alpha+\beta i$ is an odd prime which we could take to be primary, although we shall assume only that $\beta$ is even and may vanish.

The first case presents no question, since $\pm1$ is a square. The other three are settled by the following equations, in which the odd prime $a+bi$ is likewise such that $b$ is even and may be zero, and we have put $a^2+b^2=p$ for brevity:
\begin{equation*}\tag*{($d$)}\Dsqleg{i}{a+bi}=(-1)^{\frac{1}{4}(p-1)},\quad \Dsqleg{1+i}{a+bi}=(-1)^{\frac{1}{8}((a+b)^2-1)},\quad \Dsqleg{\alpha+\beta i}{a+bi}=\Dsqleg{a+bi}{\alpha+\beta i}.\end{equation*}

The first equation follows easily either from the formula $k^{\frac{1}{2}(p-1)}\equiv\Dsqleg{k}{m}\Dmod{m}$ obtained above or from the two equations ($b$) and ($c$), if in the latter approach we take in turn $b=0$ and $b$ different from zero.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{577}{XXXII}{557}\DHead{557}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}}%
\Folio{L0577}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0577}{557}}%
To prove the second of equations ($d$), first let $b=0$. Then, by equation ($b$) and a known theorem,
\[\Dsqleg{1+i}{a}=\Dleg{2}{a}=(-1)^{\frac{1}{8}(a^2-1)},\]
\noindent as required by the equation to be established. Suppose next that $b$ is different from zero. Equation ($c$) then gives
\[\Dsqleg{1+i}{a+bi}=\Dleg{a+b}{p}.\]
\noindent To find the value of the right-hand side we use the identity $2p=(a+b)^2+(a-b)^2$, from which we successively conclude, by known theorems,
\[\Dleg{p}{a+b}=\Dleg{2}{a+b},\quad \Dleg{a+b}{p}=\Dleg{2}{a+b}=(-1)^{\frac{1}{8}((a+b)^2-1)},\]
\noindent which also agrees with the equation we set out to verify.

The proof of the third of equations ($d$), to which we now turn, concerns a law of reciprocity between two different odd primes, that is, primes that are neither equal nor opposite. It gives rise to three cases. The first is when $b$ and $\beta$ both equal zero. In this case the equation is plainly true, since by formula ($b$) we have both
\[\Dsqleg{\alpha}{a}=1,\quad \Dsqleg{a}{\alpha}=1.\]
\noindent Consider next the case in which one of the integers $b$ and $\beta$ is zero, and let $\beta$ be the vanishing integer, as the symmetric form of our equation plainly allows us to assume. Then, by equations ($c$) and ($b$) and an earlier observation\DMark{*)}\PrintNote{L0577-1}{557}{\DMark{*)}\, P. 555: $\Dleg{a}{p}=1$.\qquad K.},
\[\Dsqleg{\alpha}{a+bi}=\Dleg{a\alpha}{p}=\Dleg{\alpha}{p},\quad \Dsqleg{a+bi}{\alpha}=\Dleg{p}{\alpha},\]
\noindent so the desired result follows from the known equation
\[\Dleg{\alpha}{p}=\Dleg{p}{\alpha}.\]
\noindent In the third case, in which $b$ and $\beta$ are both different from zero, we apply formula ($c$) to each side of the equation%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{578}{XXXII}{558}\DHead{558}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}}%
\Folio{L0578}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0578}{558}}%
to be proved, which thus becomes
\[\Dleg{a\alpha+b\beta}{p}=\Dleg{a\alpha+b\beta}{\varpi},\]
\noindent putting, for the moment, $\alpha^2+\beta^2=\varpi$. To verify this last equation it suffices to use the identity
\[(a\alpha+b\beta)^2+(b\alpha-a\beta)^2=p\varpi,\]
\noindent from which, since $a\alpha+b\beta$ is odd, it follows successively that
\[\Dleg{p}{a\alpha+b\beta}=\Dleg{\varpi}{a\alpha+b\beta},\quad \Dleg{a\alpha+b\beta}{p}=\Dleg{a\alpha+b\beta}{\varpi},\quad\text{q. e. d.}\]

We shall close this section by observing that equations ($d$) are due to Mr. \textsc{Gauss}, who gave them, at least the last of them, without proof in the memoir cited above. The proof just developed, already indicated in a note in \textsc{Crelle}’s Journal\DMark{\textsuperscript{1})}\PrintNote{L0578-1}{558}{\DMark{\textsuperscript{1})}\, P. 173 of this edition of G. Lejeune Dirichlet’s Works.\qquad K.}, is, as we see, a very simple application of theorems ($b$) and ($c$). Besides their use here, these theorems will be indispensable in solving the question that is the main subject of this memoir.

\par\Needspace{6\baselineskip}%
\begin{center}\S. 8.\end{center}

The symbol $\Dsqleg{k}{m}$, as we have used it up to now, presupposes that $m$ is an odd prime. It is often necessary to consider products of the form
\[\Dsqleg{k}{m}\Dsqleg{k}{m'}\Dsqleg{k}{m''}\Ddots{3},\]
\noindent where $m$, $m'$, $m''$, $\Ddots{3}$ are odd primes that do not divide $k$, and may be equal or unequal. Let $M=mm'm''\Ddots{3}$, and let us agree henceforth to denote the preceding product simply by
\[\Dsqleg{k}{M},\]
\noindent The value of our symbol, generalized in this way, is always either $+1$ or $-1$. These two alternatives no longer indicate whether $k$ is or is not a quadratic residue with respect to $M$. They tell us only whether, among the prime factors of $M$, counted with multiplicity, there are an even or an odd number%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{579}{XXXII}{559}\DHead{559}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}}%
\Folio{L0579}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0579}{559}}%
with respect to which $k$ is not a quadratic residue. The extension just indicated is entirely analogous to the one Mr. \textsc{Jacobi} proposed for \textsc{Legendre}’s symbol, of which we have already made frequent use. It leads to several theorems analogous to those proved in the preceding section and easily deduced from them. First we plainly have the equations
\begin{equation*}\tag*{($e$)}
\Dsqleg{k}{M}=\Dsqleg{l}{M},\quad \Dsqleg{kk'}{M}=\Dsqleg{k}{M}\Dsqleg{k'}{M},\quad \Dsqleg{k}{MM'}=\Dsqleg{k}{M}\Dsqleg{k}{M'},
\end{equation*}
The first assumes that $k$, which is always relatively prime to the odd integer $M$, satisfies $k\equiv l\Dmod{M}$. The second assumes that $k$ and $k'$ are relatively prime to $M$, and the third that $k$ is relatively prime to the odd integers $M$ and $M'$.

We now give the equations analogous to equations ($d$), or rather identical to them in form:
\begin{equation*}\tag*{($f$)}
\Dsqleg{i}{A+Bi}=(-1)^{\frac{1}{4}(P-1)},\quad \Dsqleg{1+i}{A+Bi}=(-1)^{\frac{1}{8}((A+B)^2-1)},\quad \Dsqleg{\alpha+\beta i}{A+Bi}=\Dsqleg{A+Bi}{\alpha+\beta i}.
\end{equation*}
In these equations $A+Bi$ and $\alpha+\beta i$ are any two relatively prime odd complex integers in which the coefficients $B$ and $\beta$, always taken even, may be zero. Moreover, $P=A^2+B^2$.

The first equation coincides with the first of equations ($d$) already established when $A+Bi$ reduces to the prime $a+bi$. To make sure that it holds in general, it therefore suffices to show that if it is assumed true for an arbitrary number $A+Bi$, it still holds when that number is replaced by the product
\[(a+bi)(A+Bi)\]
which we shall denote by $A'+B'i$. We must therefore show that the third of the equations
\[\Dsqleg{i}{a+bi}=(-1)^{\frac{1}{4}(p-1)},\quad \Dsqleg{i}{A+Bi}=(-1)^{\frac{1}{4}(P-1)},\quad \Dsqleg{i}{A'+B'i}=(-1)^{\frac{1}{4}(P'-1)},\]
where we assume $p=a^2+b^2$, $P'=A'^2+B'^2$, follows from the first two. For this it plainly suffices to prove that the two real integers
\[\tfrac{1}{4}(p-1)+\tfrac{1}{4}(P-1),\quad \tfrac{1}{4}(P'-1)\]
always have the same parity, that is, are both even or both odd. This follows at once from the identity
\[\tfrac{1}{4}(Pp-1)-\tfrac{1}{4}(p-1)-\tfrac{1}{4}(P-1)=\tfrac{1}{4}(P-1)(p-1)\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{580}{XXXII}{560}\DHead{560}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}}%
\Folio{L0580}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0580}{560}}%
\noindent whose right-hand side is even and indeed divisible by 4, since $P$ and $p$ are of the form $4n+1$.

The same method of proof can be applied to the second of equations ($f$). We see that the task is then to prove that the two numbers
\[\tfrac{1}{8}((a+b)^2-1)+\tfrac{1}{8}((A+B)^2-1),\quad \tfrac{1}{8}((A'+B')^2-1)\]
always have the same parity. Observe that, by the identity
\[\tfrac{1}{8}((rs)^2-1)-\tfrac{1}{8}(r^2-1)-\tfrac{1}{8}(s^2-1)=\tfrac{1}{8}(r^2-1)(s^2-1),\]
whose right-hand side is even if $r$ and $s$ are odd integers, the first of the two integers under consideration has the same parity as $\frac{1}{8}\{((a+b)(A+B))^2-1\}$. On the other hand, two squares whose roots differ by a multiple of 8 themselves differ by a multiple of 16. The last integer therefore in turn has the same parity as
\[\tfrac{1}{8}\{((a+b)(A+B)-2Bb)^2-1\}=\tfrac{1}{8}\{(A'+B')^2-1\},\]
and the assertion is established.

The third of equations ($f$) is equally easy to obtain. By the assumption made about the integers $A+Bi$, $\alpha+\beta i$, each can be decomposed into prime factors with odd real parts. Let $n$ be a factor of $A+Bi$ and $m$ a factor of $\alpha+\beta i$. Repeated application of the last two of equations ($e$) lets us replace the expression $\Dsqleg{\alpha+\beta i}{A+Bi}$ by a product of expressions of the form $\Dsqleg{m}{n}$, where every factor $m$ is to be combined with every factor $n$. If we now replace each symbol $\Dsqleg{m}{n}$ by $\Dsqleg{n}{m}$, which is equivalent to it by the third of equations ($d$), and multiply using the equations already cited, the left-hand side of the equation to be verified becomes identical to the right-hand side.

It remains to carry out in general the reduction that, in the special case of a prime $a+bi$, can be obtained by equations ($b$) and ($c$) of the preceding section. Let $A+Bi$ be any odd integer (with $B$ even and possibly zero) and $\alpha+\beta i$ a second integer subject only to being relatively prime to $A+Bi$. We are to replace the expression $\Dsqleg{\alpha+\beta i}{A+Bi}$ by analogous expressions containing only real integers.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{581}{XXXII}{561}\DHead{561}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}\DSig{G. Lejeune Dirichlet’s Works.}{71}}%
\Folio{L0581}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0581}{561}}%
Consider first the case where $B$ vanishes and the case where $A$ and $B$ are relatively prime. We shall then see that the general case reduces at once to these. For the two cases just indicated we have, respectively,
\begin{equation*}\tag*{($g$)}
\Dsqleg{\alpha+\beta i}{A}=\Dleg{\alpha^2+\beta^2}{A},\quad \Dsqleg{\alpha+\beta i}{A+Bi}=\Dleg{A\alpha+B\beta}{P},
\end{equation*}
where $P$ denotes, for brevity, the binomial $A^2+B^2$ in the second equation.

To prove the first equation, observe that we may take $A$ to be positive, since neither side changes when $A$ is replaced by $-A$. Let
\[A=\mathrm{a}\mathrm{a}'\Ddots{4}\times pp'\Ddots{4},\]
where $\mathrm{a}$, $\mathrm{a}'$, $\Ddots{3}$, $p$, $p'$, $\Ddots{3}$ denote positive real primes, the first group $\mathrm{a}$, $\mathrm{a}'$, $\Ddots{3}$ being of the form $4n+3$ and the second group $p$, $p'$, $\Ddots{3}$ of the form $4n+1$. By equation ($b$), each prime of the first group gives an equation of the form
\[\Dsqleg{\alpha+\beta i}{\mathrm{a}}=\Dleg{\alpha^2+\beta^2}{\mathrm{a}},\]
while for each prime of the second group, for example $p$, which can be decomposed as the product of two binomial primes $(a+bi)(a-bi)$, with $b$ assumed even, we have by equation ($c$)
\[\Dsqleg{\alpha+\beta i}{p}=\Dsqleg{\alpha+\beta i}{a+bi}\Dsqleg{\alpha+\beta i}{a-bi}=\Dleg{a\alpha+b\beta}{p}\Dleg{a\alpha-b\beta}{p}=\Dleg{a^2\alpha^2-b^2\beta^2}{p},\]
and consequently, since $-b^2\equiv a^2\Dmod{p}$,
\[\Dsqleg{\alpha+\beta i}{p}=\Dleg{a^2}{p}\Dleg{\alpha^2+\beta^2}{p}=\Dleg{\alpha^2+\beta^2}{p}.\]
Multiplying these two systems of relations together yields the formula to be established.

Let us pass to the verification of the second of equations ($g$).

We first assume $\beta=0$, to which the case where $\beta$ is nonzero can readily be reduced. Since, by hypothesis, $A$ and $B$ are relatively prime, we may put
\[A+Bi=(a+bi)(a'+b'i)\Ddots{3},\]
where the factors on the right denote binomial primes in which $b$, $b'$, $\Ddots{3}$ are assumed even. Equation ($c$) gives, for the factor $a+bi$,
\[\Dsqleg{\alpha}{a+bi}=\Dleg{a\alpha}{p}=\Dleg{\alpha}{p},\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{582}{XXXII}{562}\DHead{562}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}}%
\Folio{L0582}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0582}{562}}%
\noindent putting $a^2+b^2=p$ for brevity. Multiplying this equation by the analogous equations gives
\[\Dsqleg{\alpha}{A+Bi}=\Dleg{\alpha}{pp'\Ddots{3}}=\Dleg{\alpha}{P}.\]
Now under the assumption $\beta=0$ the equation to be proved reduces to
\[\Dsqleg{\alpha}{A+Bi}=\Dleg{A\alpha}{P}=\Dleg{A}{P}\Dleg{\alpha}{P},\]
so we need only prove that $\Dleg{A}{P}=1$. Since $A$ and $B$ are relatively prime, the equation $A^2+B^2=P$ shows that $A$ and $P$ are also relatively prime, so that $\Dleg{P}{A}=1$, and hence $\Dleg{A}{P}=1$.

It remains to consider the case where $\beta$ is nonzero. We then seek a real integer $s$ such that
\[s\equiv\alpha+\beta i\Dmod{A+Bi},\]
whose existence follows from the assumption on the numbers $A$ and $B$. We then have
\[\Dsqleg{\alpha+\beta i}{A+Bi}=\Dsqleg{s}{A+Bi}\]
and consequently, by the case already proved,
\[\Dsqleg{\alpha+\beta i}{A+Bi}=\Dleg{As}{P}.\]
On the other hand, if we replace the preceding congruence by two equivalent equations, we see at once that $s$ satisfies the condition
\[As\equiv A\alpha+B\beta\Dmod{P}.\]
This last congruence leads to the equation
\[\Dleg{As}{P}=\Dleg{A\alpha+B\beta}{P},\]
which, when compared with the one obtained above, gives a result in agreement with the second of formulas ($g$).

Finally, we take the odd integer $A+Bi$ to be entirely arbitrary, except that we still take $B$ to be even, which entails%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{583}{XXXII}{563}\DHead{563}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}\DSig{}{71\textsuperscript{*}}}%
\Folio{L0583}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0583}{563}}%
no loss of generality. Let $L$ be the greatest common (real) divisor of $A$ and $B$, and put
\[A=A'L,\quad B=B'L,\quad A'^2+B'^2=P'.\]
The expression $\Dsqleg{\alpha+\beta i}{A+Bi}$, in which $\alpha+\beta i$ is subject only to being relatively prime to $A+Bi$, then decomposes into two factors
\[\Dsqleg{\alpha+\beta i}{L},\quad \Dsqleg{\alpha+\beta i}{A'+B'i}\]
of the same form as the left-hand sides of equations ($g$), respectively. We therefore have
\begin{equation*}\tag*{($h$)}
\Dsqleg{\alpha+\beta i}{A+Bi}=\Dleg{\alpha^2+\beta^2}{L}\Dleg{A'\alpha+B'\beta}{P'}.
\end{equation*}

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 9.
\end{center}

We shall conclude our discussion of quadratic residues by considering the congruence
\begin{equation*}\tag*{(1)}
x^2\equiv k\Dmod{m},
\end{equation*}
where $k$ and $m$ are any two relatively prime complex integers, the second odd. For this congruence to be solvable, it must plainly be solvable modulo every prime factor of $m$. Let
\[f,\quad f',\quad f'',\quad \Ddots{3}\]
be the distinct primary primes that divide $m$, and let $\mu$ be their number. We must therefore have
\begin{equation*}\tag*{(2)}
\Dsqleg{k}{f}=1,\quad \Dsqleg{k}{f'}=1,\quad \Dsqleg{k}{f''}=1,\quad \Ddots{3}
\end{equation*}

I say further that when these conditions are satisfied the congruence is solvable and the number of roots is $2^{\mu}$, regarding as a single root, as usual, the infinitely many integers that differ from one another by multiples of the modulus $m$. Consider first the congruence $x^2\equiv k\Dmod{f^h}$, with any positive exponent. If it is satisfied when we put $x=\alpha$, and hence by the more general assumption $x=\alpha+tf^h$, where $t$ is an arbitrary integer, a solution for the congruence of the same form can easily be deduced for the modulus%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{584}{XXXII}{564}\DHead{564}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}}%
\Folio{L0584}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0584}{564}}%
$f^{h+l}$, where we assume $l\leqq h$. Indeed, substitution of the expression for $x$ gives
\[\frac{x^2-k}{f^h}=\frac{\alpha^2-k}{f^h}+2\alpha t+t^2f^h,\]
where the first term on the right is an integer by hypothesis. To satisfy the congruence $x^2\equiv k\Dmod{f^{h+l}}$ we thus need only arrange that $2\alpha t\equiv-\dfrac{\alpha^2-k}{f^h}\Dmod{f^l}$, which is always possible since $\alpha$, and hence $2\alpha$, is plainly relatively prime to the modulus. As this procedure lets us pass to larger and larger exponents starting with the exponent $h=1$, we see that the condition for solvability of the congruence
\[x^2\equiv k\Dmod{f^h},\]
for any $h$ is the one corresponding to $h=1$, namely that
\[\Dsqleg{k}{f}=1.\]
Let us now find the number of roots of the preceding congruence. Still taking $\alpha$ to be one of its roots, we can write it in the form
\[x^2-\alpha^2=(x+\alpha)(x-\alpha)\equiv0\Dmod{f^h}.\]
Since $x+\alpha$ and $x-\alpha$ cannot both be divisible by $f$, this congruence can be satisfied only by taking
\[x\equiv\alpha\quad\text{or}\quad x\equiv-\alpha\Dmod{f^h},\]
which gives only two roots, always distinct, since their difference $2\alpha$ is not divisible by $f$.

Now, if we observe that on putting $m=i^\varrho f^hf'^{h'}\Ddots{3}$, congruence (1) is plainly equivalent to the simultaneous congruences
\[x^2\equiv k\Dmod{f^h},\quad x^2\equiv k\Dmod{f'^{h'}},\quad\Ddots{3},\]
each of which by the foregoing has two distinct roots of the form $\pm\alpha$, we readily conclude from the earlier observation (\S. 5, IV.) that congruence (1) itself has $2^\mu$ distinct roots whenever all conditions (2), necessary for its solvability, are satisfied. It is worth adding that when $m$ is of the form $i^\varrho$, and when there is no condition to satisfy, the number of solutions of congruence (1) is still given by the formula $2^\mu$, since in this case $\mu=0$.%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{585}{XXXII}{565}\DHead{565}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}}%
\Folio{L0585}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0585}{565}}%
\par\Needspace{9\baselineskip}%
\begin{center}
\textls{Fundamental theorems on quadratic forms.}\\
\S. 10.
\end{center}

Before entering upon the subject indicated by the title, we should make a remark necessary if the following exposition is to be viewed in its proper light. The object of this memoir is purely theoretical, so we have sought to solve the questions under consideration by the arguments that seem to us simplest from a theoretical standpoint, without seeking to make the solutions suitable for numerical calculation. Meeting that last requirement would call for rather extensive developments of very little interest and of no use for the purely theoretical purpose we have in view. Within these limits, the elements of the theory of quadratic forms with complex coefficients and indeterminates can be presented in a few pages if we add to the means already employed by the illustrious mathematicians who founded or perfected the analogous theory for real integers a few new principles that seem to us worthy of mathematicians’ attention. Their full fruitfulness will be apparent only in further investigations we have undertaken on forms of higher degrees, which we shall present later.

Every expression
\begin{equation*}\tag*{(1)}
ax^2+2bxy+cy^2,
\end{equation*}
in which $a$, $b$, $c$ are fixed complex integers and $x$, $y$ are indeterminate integers of the same kind, is what we shall call a \textit{binary quadratic form}, or simply a \textit{form}, since the abbreviation can cause no ambiguity here. It is essential to keep a fixed order both for the indeterminates $x$ and $y$, which will be called the first and the second respectively, and for the coefficients $a$, $b$, $c$, whose names will always indicate their positions in the expression just written.

Since the properties of form (1) depend chiefly on the number $D$ given by the equation $D=b^2-ac$, this number will be called the \textit{determinant} of the form. In the special case where $D$ is a square, which includes the assumption $D=0$, the form plainly decomposes into two%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{586}{XXXII}{566}\DHead{566}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}}%
\Folio{L0586}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0586}{566}}%
linear factors with rational coefficients, so its properties can easily be deduced from the well-known properties of expressions of that kind. We shall therefore always exclude this special case. Under this restriction the extreme coefficients $a$ and $c$ are both different from zero. One of them, $c$ for instance, is therefore uniquely determined by the other, $a$, the middle coefficient $b$ and the determinant $D$, assumed known, by the formula
\[c=\frac{b^2-D}{a}.\]

If in form (1) we replace the indeterminates $x$ and $y$ by new indeterminates $x'$ and $y'$ related to the former by the equations
\begin{equation*}\tag*{(2)}
x=\alpha x'+\beta y',\quad y=\gamma x'+\delta y',
\end{equation*}
where $\alpha$, $\beta$, $\gamma$, $\delta$ are given integers, it becomes
\begin{equation*}\tag*{(3)}
a'x'^2+2b'x'y'+c'y'^2,
\end{equation*}
where we have
\begin{equation*}\tag*{(4)}
a'=a\alpha^2+2b\alpha\gamma+c\gamma^2,\quad b'=a\alpha\beta+b(\alpha\delta+\beta\gamma)+c\gamma\delta,\quad c'=a\beta^2+2b\beta\delta+c\delta^2,
\end{equation*}
We then say that the new form (3) is \textit{contained} in the original form (1). Substituting the coefficients $a'$, $b'$, $c'$ of form (3) into the expression for its determinant $D'$ gives
\begin{equation*}\tag*{(5)}
D'=(\alpha\delta-\beta\gamma)^2D.
\end{equation*}
Thus a form contained in another always has determinant a multiple of that of the other form, and the quotient of their determinants is a square. Consequently, if two forms contain one another, their determinants must be equal or opposite.

Conversely, if the determinants of two forms such as (1) and (3) are equal or opposite and the first form contains the second, I say that the second contains the first. To prove this, observe that the assumption $D'=\pm D$, compared with equation (5), gives
\begin{equation*}\tag*{(6)}
\alpha\delta-\beta\gamma=i^\varrho,
\end{equation*}
since zero determinants are always excluded. If we now solve equations (2) for $x'$ and $y'$, we obtain the expressions
\begin{equation*}\tag*{(7)}
x'=\frac{\delta}{i^\varrho}x-\frac{\beta}{i^\varrho}y,\quad y'=-\frac{\gamma}{i^\varrho}x+\frac{\alpha}{i^\varrho}y,
\end{equation*}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{587}{XXXII}{567}\DHead{567}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}}%
\Folio{L0587}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0587}{567}}%
\noindent whose four coefficients are integers. When introduced into form (3), these expressions plainly make it coincide with form (1), as required.

Two forms each of which contains the other are called \textit{equivalent}. Although the relation between forms expressed by this designation can hold between forms with opposite determinants just as between forms with equal determinants, we shall restrict ourselves to the latter case. It is easy to see that these cases differ in no essential respect, for given two forms in the first case, it suffices to multiply the three coefficients of one of them respectively by $1$, $i$, $-1$ to bring the pair of forms into the second case.

Equivalence, when restricted in this way, admits a further subdivision that is essential to consider. Since $D'=D$, and consequently by equation (5)
\begin{equation*}\tag*{(8)}
\alpha\delta-\beta\gamma=\pm1=\varepsilon,
\end{equation*}
we may distinguish the cases according to the sign preceding unity in this equation. We shall henceforth say that the substitution given by formulas (2), which transforms form (1) into the equivalent form (3), is \textit{proper} or \textit{improper} according as the upper or lower sign holds in equation (8). Observe first that the inverse substitution (7), which takes us from form (3) back to form (1) and in the present case reduces to
\[x'=\frac{\delta}{\varepsilon}x-\frac{\beta}{\varepsilon}y,\quad y'=-\frac{\gamma}{\varepsilon}x+\frac{\alpha}{\varepsilon}y,\]
always has the same designation as the direct substitution (2). To see this, it is enough to replace the integers $\alpha$, $\beta$, $\gamma$, $\delta$ in expression (8) by $\dfrac{\delta}{\varepsilon}$, $-\dfrac{\beta}{\varepsilon}$, $-\dfrac{\gamma}{\varepsilon}$, $\dfrac{\alpha}{\varepsilon}$, respectively, which changes that expression to
\[\frac{\alpha\delta-\beta\gamma}{\varepsilon^2}=\varepsilon.\]

Since the two substitutions are of the same kind in this respect, we can transfer the designation to the pair of forms and call their equivalence proper or improper according as the value $\varepsilon$ common to the two substitutions is%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{588}{XXXII}{568}\DHead{568}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}}%
\Folio{L0588}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0588}{568}}%
$+1$ or $-1$. Our purpose does not require us to consider improper equivalence, which moreover always becomes proper when the sign of the middle coefficient of one of the forms is reversed. When we say henceforth that two forms are equivalent, we shall always mean proper equivalence, that is, we can pass from either form to the other by a substitution such as (2) with $\alpha\delta-\beta\gamma=1$. Likewise, when we seek all transformations that change these forms into one another, we shall consider only those satisfying this condition and exclude all transformations with $\alpha\delta-\beta\gamma=-1$. As in what follows it will usually be unnecessary to designate the indeterminates by particular letters, we shall agree to indicate a form such as (1) or a substitution such as (2) by the abbreviated notations
\[(a,\ b,\ c),\quad\begin{pmatrix}\alpha,&\beta\\\gamma,&\delta\end{pmatrix}.\]

The notion of equivalence we have just fixed gives rise to the following very simple theorems:

I. Every form is equivalent to itself, since it is plainly unchanged by applying the substitution $\bigl(\begin{smallmatrix}1,&0\\0,&1\end{smallmatrix}\bigr)$.

II. Two forms equivalent to a third are equivalent to one another. Indeed, if the form $f$, assumed equivalent to $f'$, is transformed into it by the substitution $\bigl(\begin{smallmatrix}\alpha,&\beta\\\gamma,&\delta\end{smallmatrix}\bigr)$, and if $f'$ becomes identical to $f''$ in turn by the substitution $\bigl(\begin{smallmatrix}\alpha',&\beta'\\\gamma',&\delta'\end{smallmatrix}\bigr)$, we obviously pass from $f$ to $f''$ by the single substitution $\bigl(\begin{smallmatrix}\alpha'',&\beta''\\\gamma'',&\delta''\end{smallmatrix}\bigr)$, where
\begin{align*}
\alpha''&=\alpha\alpha'+\beta\gamma', &\quad \beta''&=\alpha\beta'+\beta\delta',\\
\gamma''&=\gamma\alpha'+\delta\gamma', &\quad \delta''&=\gamma\beta'+\delta\delta',
\end{align*}
and it only remains to prove that $\alpha''\delta''-\beta''\gamma''=1$. But this equation follows at once from the identity
\[\alpha''\delta''-\beta''\gamma''=(\alpha\delta-\beta\gamma)(\alpha'\delta'-\beta'\gamma'),\]
in which we have by hypothesis $\alpha\delta-\beta\gamma=1$ and $\alpha'\delta'-\beta'\gamma'=1$.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{589}{XXXII}{569}\DHead{569}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}\DSig{G. Lejeune Dirichlet’s Works.}{72}}%
\Folio{L0589}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0589}{569}}%
The substitution $\bigl(\begin{smallmatrix}\alpha'',&\beta''\\\gamma'',&\delta''\end{smallmatrix}\bigr)$, which produces the same effect as the two substitutions $\bigl(\begin{smallmatrix}\alpha,&\beta\\\gamma,&\delta\end{smallmatrix}\bigr)$, $\bigl(\begin{smallmatrix}\alpha',&\beta'\\\gamma',&\delta'\end{smallmatrix}\bigr)$ applied one after another, may appropriately be called a \textit{composite substitution}. It is important to observe that the order of the component substitutions cannot be reversed.

III. Assume that the two forms $(a, b, c)$ and $(a', b', c')$ are equivalent. The greatest common divisor of the integers $a$, $b$, $c$ is the same as that of $a'$, $b'$, $c'$, and the same equality holds between the two groups $a$, $2b$, $c$ and $a'$, $2b'$, $c'$.

Indeed, the assumed equivalence presupposes a transformation such as (2), hence equations (4). It follows immediately that any common divisor of $a$, $b$, $c$ also divides $a'$, $b'$, $c'$. A similar result follows for the groups $a$, $2b$, $c$ and $a'$, $2b'$, $c'$ if we first multiply both sides of the second of equations (4) by 2. An analogous argument in the other direction establishes the proposition.

Observe that there would be no point in considering forms $(a, b, c)$ for which the greatest common divisor $\sigma$ of their coefficients $a$, $b$, $c$ is different from unity, since such forms are plainly just forms of determinant $\frac{D}{\sigma^2}$ multiplied by the integral factor $\sigma$. We shall therefore always assume that $a$, $b$, $c$ have no common nonunit divisor. The greatest common divisor of $a$, $2b$, $c$, which we shall consistently denote by $\omega$, can then have only one of the three values 1, $1+i$ or 2. This leads us to divide quadratic forms into three \textit{kinds}, called, in the order of the cases stated, the \textit{first}, \textit{second} and \textit{third}, so that equivalent forms are always of the same kind.

\par\Needspace{6\baselineskip}%
\begin{center}
\S. 11.
\end{center}

Two principal questions present themselves concerning the equivalence of forms. Given two forms that have the same determinant and belong to the same kind, we may ask 1\textsuperscript{st} whether these forms are equivalent, and if the equivalence has been established, we may seek 2\textsuperscript{nd} to determine all substitutions by which these forms are transformed%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{590}{XXXII}{570}\DHead{570}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}}%
\Folio{L0590}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0590}{570}}%
into one another. We are not yet in a position to address the first of these two questions, but we can deal at once with the second, putting it as follows:

\begingroup\leftskip=2.2em\noindent “Given two equivalent forms and a transformation of the first into the second, find all transformations that produce the same effect.”\par\endgroup

I. This question can be reduced to a simpler one which is in essence a special case, but of the same nature as the original question. This special question is to find all substitutions by which a given form is changed into itself, or in other words remains unchanged in its coefficients. To prove this, let
\begin{equation*}
\begin{pmatrix}\alpha,&\beta\\\gamma,&\delta\end{pmatrix}
\tag*{(1)}
\end{equation*}
be the given substitution by which the first form $f$ is changed into the second $f'$. Now let
\begin{equation*}
\begin{pmatrix}\lambda,&\mu\\\nu,&\varrho\end{pmatrix}
\tag*{(2)}
\end{equation*}
be any substitution that changes form $f$ into itself. It follows from the preceding section (II.) that under the composite substitution of the preceding ones in the order (2), (1),
\begin{equation*}
\begin{pmatrix}\alpha',&\beta'\\\gamma',&\delta'\end{pmatrix}
\tag*{(3)}
\end{equation*}
where
\begin{equation*}
\left\{\begin{aligned}
\alpha'&=\alpha\lambda+\gamma\mu, & \beta'&=\beta\lambda+\delta\mu,\\
\gamma'&=\alpha\nu+\gamma\varrho, & \delta'&=\beta\nu+\delta\varrho,
\end{aligned}\right.
\tag*{(4)}
\end{equation*}
$f$ is changed into $f'$. I say that by successively introducing all substitutions (2) into equations (4), we obtain all possible transformations of $f$ into $f'$, and that each occurs in this way only once. To prove the latter point first, observe that equations (4), when $\lambda$, $\mu$, $\nu$, $\varrho$ are treated as unknowns, give these completely determined values:
\begin{align*}
\lambda&=\delta\alpha'-\gamma\beta', & \mu&=\alpha\beta'-\beta\alpha',\\
\nu&=\delta\gamma'-\gamma\delta', & \varrho&=\alpha\delta'-\beta\gamma'.
\end{align*}
It remains to show that there is no transformation $\bigl(\begin{smallmatrix}\alpha',&\beta'\\\gamma',&\delta'\end{smallmatrix}\bigr)$ of $f$ into $f'$ which%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{591}{XXXII}{571}\DHead{571}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}\DSig{}{72\textsuperscript{*}}}%
\Folio{L0591}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0591}{571}}%
is not contained in formulas (4) when $\lambda$, $\mu$, $\nu$, $\varrho$ are regarded in general as the coefficients of substitutions (2) defined above.

Solving the equations in question gave integer values. Since we conclude from the identity
\[
(\lambda\varrho-\mu\nu)(\alpha\delta-\beta\gamma)=\alpha'\delta'-\beta'\gamma',
\]
in combination with the equations
\[
\alpha\delta-\beta\gamma=1,\quad \alpha'\delta'-\beta'\gamma'=1,
\]
that we also have $\lambda\varrho-\mu\nu=1$, it only remains to check that the substitution $\bigl(\begin{smallmatrix}\lambda,&\mu\\\nu,&\varrho\end{smallmatrix}\bigr)$ formed from the integers $\lambda$, $\mu$, $\nu$, $\varrho$ obtained by solving those equations is indeed one of those which change form $f$ into itself. Denote for a moment by $\chi$ the as yet unknown form into which $f$ is transformed by the substitution in question. We see first that $\chi$ becomes $f'$ by the substitution $\bigl(\begin{smallmatrix}\alpha,&\beta\\\gamma,&\delta\end{smallmatrix}\bigr)$, so $f'$ changes into $\chi$ by the inverse substitution $\bigl(\begin{smallmatrix}\delta,&-\beta\\-\gamma,&\alpha\end{smallmatrix}\bigr)$. But the latter also changes $f'$ into $f$, from which it follows that $f=\chi$, as required.

II. Everything therefore reduces to finding all substitutions $\bigl(\begin{smallmatrix}\lambda,&\mu\\\nu,&\varrho\end{smallmatrix}\bigr)$ by which the given form $f=(a, b, c)$ changes into itself. To solve this question we have to determine all the integral values $\lambda$, $\mu$, $\nu$, $\varrho$ such that in the expression
\[
ax^2+2bxy+cy^2,
\]
or equivalently, since $a$ is nonzero, in the expression
\[
a(ax^2+2bxy+cy^2),
\]
replacing $x$ and $y$ by $\lambda x+\mu y$ and $\nu x+\varrho y$, respectively, leaves the expression identically the same. We shall first set aside the condition $\lambda\varrho-\mu\nu=1$, always required for the transformations we employ, and we shall also allow $\lambda$, $\mu$, $\nu$, $\varrho$ to take arbitrary rational values. Once this generalized question is solved, it will be easy to take account of the conditions previously set aside.

The expression in question decomposes into the two linear factors
\[
(ax+(b+\sqrt{D})y),\quad (ax+(b-\sqrt{D})y),
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{592}{XXXII}{572}\DHead{572}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}}%
\Folio{L0592}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0592}{572}}%
\noindent where by $\sqrt{D}$ we mean a fixed value that can be chosen arbitrarily from the two opposite values that a square root generally admits. The indicated substitution changes the preceding product into
\[
[(a\lambda+b\nu+\nu\sqrt{D})x+(a\mu+b\varrho+\varrho\sqrt{D})y][(a\lambda+b\nu-\nu\sqrt{D})x+(a\mu+b\varrho-\varrho\sqrt{D})y].
\]
If we denote the eight coefficients of $x$ and $y$ for the moment by individual letters, putting
\[
p=a,\quad q=b+\sqrt{D},\quad \Ddots{3},\quad p'=a\lambda+b\nu+\nu\sqrt{D},\quad q'=a\mu+b\varrho+\varrho\sqrt{D},\quad \Ddots{3}
\]
the equality to be established between the two products is written as
\[
(px+qy)(rx+sy)=(p'x+q'y)(r'x+s'y).
\]
Since the four given constants $p$, $q$, $r$, $s$ are plainly all nonzero, the necessary and sufficient conditions for the two expressions to be identical are plainly 1\textsuperscript{st} that $\frac{p'r'}{pr}=1$, and in addition 2\textsuperscript{nd} that one or the other of the following systems of equations hold:
\[
\frac{p'}{p}=\frac{q'}{q},\quad \frac{r'}{r}=\frac{s'}{s};\quad \frac{r'}{p}=\frac{s'}{q},\quad \frac{p'}{r}=\frac{q'}{s}.
\]
If now, according as we are considering the first or the second case, we put
\[
\frac{p'}{p}=\varphi+\psi\sqrt{D},\quad\text{or}\quad \frac{r'}{p}=\varphi+\psi\sqrt{D},
\]
where we assume $\varphi$ and $\psi$ rational, which is permissible since the coefficients $p$, $q$, \Ddots{3} contain only the single irrational quantity $\sqrt{D}$, we have, respectively,
\[
\frac{r'}{r}=\varphi-\psi\sqrt{D},\quad\text{or}\quad \frac{p'}{r}=\varphi-\psi\sqrt{D},
\]
and the equation $\frac{p'r'}{pr}=1$, common to the two cases, takes the form
\begin{equation*}
\varphi^2-D\psi^2=1.
\tag*{(5)}
\end{equation*}
As for the other condition, expressed by two equations, it suffices in either case to write the first equation. The second follows from the first, which differs from it only in the sign of the radical.

Consequently, according to which case applies, we have
\[
\frac{a\lambda+b\nu+\nu\sqrt{D}}{a}=\frac{a\mu+b\varrho+\varrho\sqrt{D}}{b+\sqrt{D}}=\varphi+\psi\sqrt{D},
\]
or
\[
\frac{a\lambda+b\nu-\nu\sqrt{D}}{a}=\frac{a\mu+b\varrho-\varrho\sqrt{D}}{b+\sqrt{D}}=\varphi+\psi\sqrt{D}.
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{593}{XXXII}{573}\DHead{573}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}}%
\Folio{L0593}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0593}{573}}%
\noindent Equating separately the rational parts and the coefficients of $\sqrt{D}$ in these formulas, then solving the resulting equations for $\lambda$, $\mu$, $\nu$, $\varrho$, we find the following unique values for the two cases:
\[
\begin{array}{l@{\qquad}l|l@{\qquad}l}
\lambda=\varphi-b\psi, & \mu=-c\psi, & \lambda=\varphi+b\psi, & \mu=\dfrac{2b}{a}\varphi+\dfrac{b^2+D}{a}\psi,\\[1.5ex]
\nu=a\psi, & \varrho=\varphi+b\psi, & \nu=-a\psi, & \varrho=-\varphi-b\psi.
\end{array}
\]
Thus all the rational values $\lambda$, $\mu$, $\nu$, $\varrho$ satisfying the required condition of invariance are given by these two very simple systems of formulas, where $\varphi$ and $\psi$ range over all simultaneous rational values compatible with equation (5).

We must now take account of the conditions set aside, one of which is expressed by the equation $\lambda\varrho-\mu\nu=1$. By a very simple calculation, substituting the preceding expressions shows that the first system satisfies this condition, while for the second we obtain $\lambda\varrho-\mu\nu=-1$. The latter must therefore be set aside, and we need only examine under what conditions the expressions for $\lambda$, $\mu$, $\nu$, $\varrho$ given by the first system are integers. It is easy to see that this requires the products $\omega\varphi$, $\omega\psi$ (where $\omega$ still denotes the greatest common divisor of $a$, $2b$, $c$) to be integers. Indeed, since it readily follows from the preceding equations that
\[
\nu=\frac{a}{\omega}\omega\psi,\quad \varrho-\lambda=\frac{2b}{\omega}\omega\psi,\quad -\mu=\frac{c}{\omega}\omega\psi,
\]
we see that if the product $\omega\psi$, in lowest terms, had a denominator other than unity, this denominator would be a common divisor of the integers $\frac{a}{\omega}$, $\frac{2b}{\omega}$, $\frac{c}{\omega}$, which admit no such divisor. The conclusion obtained for $\omega\psi$ extends to $\omega\varphi$ by the equation $\omega\varphi=\omega\lambda+b\omega\psi$. The converse also holds. It is easy to see that if we take values of $\varphi$ and $\psi$ that satisfy equation (5) and have the form $\varphi=\frac{t}{\omega}$, $\psi=\frac{u}{\omega}$, with integers $t$ and $u$, then integral values result for $\lambda$, $\mu$, $\nu$, $\varrho$. To see this, substitute these expressions into the equations obtained above. This gives
\begin{gather*}
t^2-Du^2=\omega^2,
\tag*{(6)}\\
\lambda=\frac{t-bu}{\omega},\quad \mu=-\frac{cu}{\omega},\quad \nu=\frac{au}{\omega},\quad \varrho=\frac{t+bu}{\omega}.
\tag*{(7)}
\end{gather*}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{594}{XXXII}{574}\DHead{574}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}}%
\Folio{L0594}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0594}{574}}%
\noindent For $\mu$ and $\nu$ there is nothing to prove, since $a$ and $c$ are divisible by $\omega$. For $\lambda$ and $\varrho$, since their difference $\varrho-\lambda=\frac{2bu}{\omega}$ is plainly an integer, we need only show that one of the expressions $\frac{t+bu}{\omega}$, $\frac{t-bu}{\omega}$ is likewise an integer. Now, writing the equation that $t$ and $u$ are assumed to satisfy in the form
\[\frac{(t+bu)(t-bu)}{\omega^2}=1-\frac{ac}{\omega^2}u^2,\]
we conclude that the product of the two factors $t+bu$ and $t-bu$ is a multiple of $\omega^2$. Since $\omega$ does not contain several distinct primes, at least one of the two factors is divisible by $\omega$, as required. Thus by substituting successively all integral solutions of equation (6) into formulas (7), we obtain all transformations $\bigl(\begin{smallmatrix}\lambda,&\mu\\\nu,&\varrho\end{smallmatrix}\bigr)$ of the form $(a, b, c)$ into itself. Moreover, each of these transformations plainly occurs only once, for the first two formulas show that fixed values of $\lambda$ and $\mu$ always determine the values of $t$ and $u$ uniquely.

\textit{Remark.} The analysis that has led us in the simplest way to the solution of the proposed question has the further advantage of showing clearly what distinguishes proper transformations, the only ones we have to consider, from those called improper. For transformations of a form into itself, the two linear expressions whose product is the given form are each left unchanged by proper transformations, apart from the constant factors they acquire. Improper transformations interchange the two expressions. They exist only for forms of a special kind and then correspond to the second of the two systems of equations obtained above. This observation extends to substitutions that change the given form into a distinct but equivalent form. Combining the foregoing with the result of the preceding numbered paragraph, we easily see that if, after decomposing the original form and the form derived from it into linear factors, we regard as corresponding those factors containing the radical $\sqrt{D}$ with the same sign, every transformation%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{595}{XXXII}{575}\DHead{575}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}}%
\Folio{L0595}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0595}{575}}%
of the first form into the second is proper or improper according as the linear factors are or are not changed into their corresponding factors.

III. If we now substitute expressions (7) into equations (4), the latter take the form
\begin{align*}
\alpha'&=\frac{\alpha t-(b\alpha+c\gamma)u}{\omega}, & \beta'&=\frac{\beta t-(b\beta+c\delta)u}{\omega},\\
\gamma'&=\frac{\gamma t+(a\alpha+b\gamma)u}{\omega}, & \delta'&=\frac{\delta t+(a\beta+b\delta)u}{\omega}.
\end{align*}
By these equations, given one transformation $\bigl(\begin{smallmatrix}\alpha,&\beta\\\gamma,&\delta\end{smallmatrix}\bigr)$ of a form $(a,\ b,\ c)$ into another equivalent form $(a',\ b',\ c')$, we can deduce all possible transformations, provided the complete solution of equation (6) is also known.

\par\Needspace{6\baselineskip}%
\begin{center}
\S.~12.
\end{center}

When the form
\begin{equation*}\tag*{(1)}
ax^2+2bxy+cy^2,
\end{equation*}
whose determinant we shall denote by $D$, and whose coefficients $a$, $b$, $c$ we shall initially allow to have any common divisor, takes a fixed value $m$ on assigning particular values $r$ and $s$ to the indeterminates $x$ and $y$, we shall say that the integer $m$ is \textit{represented} by the given form. Unless expressly stated otherwise, we shall always suppose the fixed integers $r$ and $s$ relatively prime. With this restriction $m$ is always nonzero, for it is easy to see that $m=0$ implies $r=0$, $s=0$, and any number is a common divisor of those values. We now wish to draw the consequences of a representation as just defined. Notice first that if we choose two integers $\varrho$ and $\sigma$ that satisfy the equation
\begin{equation*}\tag*{(2)}
r\sigma-s\varrho=1,
\end{equation*}
which is plainly solvable, and then apply the substitution $\bigl(\begin{smallmatrix}r,&\varrho\\s,&\sigma\end{smallmatrix}\bigr)$ to form (1), it is changed into the equivalent form
\begin{equation*}\tag*{(3)}
\left(m,\ n,\ \frac{n^2-D}{m}\right),
\end{equation*}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{596}{XXXII}{576}\DHead{576}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}}%
\Folio{L0596}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0596}{576}}%
\noindent where
\begin{equation*}\tag*{(4)}
m=ar^2+2brs+cs^2,\qquad\qquad\text{(5)}\quad n=ar\varrho+b(r\sigma+s\varrho)+cs\sigma.
\end{equation*}
Since the third coefficient of form (3) is an integer, $n$ satisfies the congruence
\begin{equation*}\tag*{(6)}
z^2\equiv D\Dmod{m}.
\end{equation*}

Thus a necessary though by no means sufficient condition for $m$ to be represented by form (1) is that $D$ be a quadratic residue for the modulus $m$. Given a representation, we can always deduce a root $n$ of congruence (6) by substituting any solution of equation (2) into formula (5). As equation (2) always has infinitely many solutions, it is natural to ask how $n$ changes when we pass from one solution to another. To find out, let $\varrho_0$, $\sigma_0$ be a particular solution and $n_0$ the corresponding value of $n$. If we now introduce into formula (5) the general solution $\varrho=\varrho_0+r\xi$, $\sigma=\sigma_0+s\xi$, where $\xi$ denotes an arbitrary complex integer, we obtain for the general value of $n$
\[n=n_0+m\xi,\]
We conclude that the infinitely many possible values of $n$ form a single root of congruence (6), since they are all congruent to one another modulo $m$. We should add that the arbitrary integer $\xi$ can always be chosen so that $n$ coincides with any one of the infinitely many values that may be regarded as different expressions for the same root of the congruence.

We shall therefore say henceforth, for brevity, that the representation of the integer $m$ by form (1) in which $x=r$, $y=s$ \textit{belongs to the value $n$ of the expression $\sqrt{D}$}$\Dmod{m}$, obtained from equation (5) by substituting any pair of integers $\varrho$ and $\sigma$ that satisfy equation (2).

The conclusion we have just obtained, that the representation $x=r$, $y=s$ belonging to the value $n$ of $\sqrt{D}\Dmod{m}$ always entails the equivalence of forms (1) and (3), holds in the reverse direction as well. Indeed, if we suppose the forms equivalent and%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{597}{XXXII}{577}\DHead{577}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}\DSig{G. Lejeune Dirichlet’s Works.}{73}}%
\Folio{L0597}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0597}{577}}%
denote by $\bigl(\begin{smallmatrix}r,&\varrho\\s,&\sigma\end{smallmatrix}\bigr)$ any substitution that changes the first into the second, we plainly obtain equations (2), (4) and (5). The second gives a representation which, by the other two, plainly belongs to the value $n$ of $\sqrt{D}\Dmod{m}$. I say further that every representation satisfying the required condition can be obtained in this way by a transformation of form (1) into form (3), and that each representation occurs only once, that is, it always arises from a unique, determinate transformation. To prove the first point, observe that by the very definition of the value $n$ to which a representation is said to belong, to assume the existence of such a representation of the integer $m$ is to assume equations (4), (2) and (5). It immediately follows that form (1), by the substitution $\bigl(\begin{smallmatrix}r,&\varrho\\s,&\sigma\end{smallmatrix}\bigr)$, changes into another form of the same determinant $D$ whose first two coefficients are $m$ and $n$. Thus the third coefficient is $\frac{n^2-D}{m}$, and the indicated substitution is indeed one of those that change form (1) into (3). For the second point it plainly suffices to show that equations (2) and (5), with $r$ and $s$ regarded as given, can be satisfied by at most one pair of values $\varrho$ and $\sigma$. This is evident, since solving the equations gives these completely determined values:
\[\varrho=\frac{(n-b)r-cs}{m},\quad \sigma=\frac{ar+(n+b)s}{m}.\]

Thus for the integer $m$ to be represented by form (1) in such a way that its representations belong to a given value $n$ of the expression $\sqrt{D}\Dmod{m}$, it is necessary and sufficient that forms (1) and (3) be equivalent. If this condition holds, we need only find all substitutions $\bigl(\begin{smallmatrix}r,&\varrho\\s,&\sigma\end{smallmatrix}\bigr)$ that change form (1) into (3), and put $x=r$, $y=s$. As the substitutions in question were expressed in the preceding section in terms of any one of them, we conclude, returning now to the hypothesis that the coefficients of form (1) have no%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{598}{XXXII}{578}\DHead{578}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}}%
\Folio{L0598}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0598}{578}}%
common nonunit divisor, that the representations sought are all included in these two equations:
\[x=\frac{\alpha t-(b\alpha+c\gamma)u}{\omega},\quad y=\frac{\gamma t+(a\alpha+b\gamma)u}{\omega},\]
where $\alpha$, $\gamma$ belong to a substitution $\bigl(\begin{smallmatrix}\alpha,&\beta\\\gamma,&\delta\end{smallmatrix}\bigr)$ chosen arbitrarily among those that transform form (1) into form (3), and $t$ and $u$ range over the solutions of the equation $t^2-Du^2=\omega^2$. It is worth observing that the result is now entirely independent of form (3), which we had to consider in obtaining it. Indeed, $x=\alpha$, $y=\gamma$ is plainly a particular representation included in the preceding formulas and obtained by putting $t=\omega$, $u=0$. We can therefore say that the equations just obtained express all representations belonging to the same value of $\sqrt{D}\Dmod{m}$ in terms of any one of them.

\par\Needspace{6\baselineskip}%
\begin{center}
\S.~13.
\end{center}

Since the questions treated in the preceding sections have been found to depend on the solution of the indeterminate equation
\[t^2-Du^2=\omega^2,\]
it is time to turn to that equation. To keep this memoir from growing unduly long, however, we shall consider only the case $\omega=1$, the case of forms of the first kind. We leave to readers who would like to try their hand at these matters the comparatively slight modifications needed to apply the following investigations to forms of the other two kinds.

The theory of the equation
\[t^2-Du^2=1\]
can be deduced from the following lemma:

\begin{quote}
“Given an irrational complex number $a$, we can always find infinitely many pairs of complex integers $x$ and $y$ such that
\[N(x-ay)<\frac{4}{N(y)}\,.\text{”}\]
\end{quote}

\noindent Observe first that if the condition of the lemma is satisfied by the pair%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{599}{XXXII}{579}\DHead{579}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}\DSig{}{73\textsuperscript{*}}}%
\Folio{L0599}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0599}{579}}%
$x$, $y$, it is also satisfied by $i^\varrho x$, $i^\varrho y$. In applying the lemma it matters that we do not use pairs derived from one another in this way. We shall avoid this by regarding two pairs as distinct only when their values of $N(x-ay)$ are different. Indeed, for two pairs related as just described, the expression $N(x-ay)$ always has the same value. We see also that the condition of the lemma holds for arbitrary $x$ when $y=0$. We shall set this case aside as well, so that $x-ay$ is always irrational and hence nonzero.

To prove the lemma, let us first show that we can always find two integers $x$ and $y$ satisfying the proposed inequality and such that in addition
\[
N(x-ay)<A,
\]
where $A$ denotes an arbitrarily chosen positive quantity. For this purpose let $n$ be a positive integer such that $A>\frac{1}{2n^2}$, and let $\eta$ denote any complex integer whose two parts, by which I mean the real part and the coefficient of $i$ entering any complex expression, are in the sequence
\[
-n,\quad -(n-1),\quad \Ddots{3},\quad -1,\quad 0,\quad +1,\quad \Ddots{3},\quad n-1,\quad n.
\]
For each of the integers $\eta$, of which there are plainly $(2n+1)^2$, determine the corresponding integer $\xi$ so that the two parts of the expression
\[
\xi-a\eta
\]
have nonnegative values less than unity. It is then clear that if we denote by
\[
p\,\frac{1}{2n},\quad q\,\frac{1}{2n}
\]
the greatest multiples of $\frac{1}{2n}$ not exceeding the two parts in question, respectively, both real integers $p$ and $q$ lie in the sequence
\[
0,\quad 1,\quad 2,\quad \Ddots{3},\quad 2n-1.
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{600}{XXXII}{580}\DHead{580}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}}%
\Folio{L0600}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0600}{580}}%
\noindent Since we can make only $(2n)^2$ distinct combinations of such integers, whereas the number of expressions $\xi-a\eta$ is $(2n+1)^2$, at least one combination $p$, $q$ must occur again. Let
\[
\xi-a\eta,\quad \xi'-a\eta'
\]
be the two expressions, or two of the expressions, for which this occurs. Their difference, on putting
\[
\xi-\xi'=x,\quad \eta-\eta'=y,
\]
is a new expression
\[
x-ay,
\]
in which the integer $y$ is plainly nonzero. The two parts of this expression both have absolute value less than $\frac{1}{2n}$. Thus
\[
N(x-ay)<\frac{1}{2n^2},\quad\text{and hence}\quad N(x-ay)<A,
\]
which agrees with the second of the conditions set above. To prove that the expression $N(x-ay)$ also satisfies the other condition, that of the lemma, observe that the two parts of $y=\eta-\eta'$ clearly have absolute values no greater than $2n$. We therefore have the inequality $N(y)\leqq 8n^2$, which compared with the inequality just obtained gives
\[
N(x-ay)<\frac{4}{N(y)},
\]
as stated in the lemma.

Having thus proved that we can always find a pair $x$, $y$ that satisfies both the condition stated in the lemma and the inequality $N(x-ay)<A$, where $A$ can be arbitrarily small, we can readily deduce the lemma itself. Whatever number of pairs are assumed known, we find a new pair distinct from them by applying the procedure above with $A$ equal to the least of the values taken by $N(x-ay)$ for the pairs already obtained.

Now observe that for any two complex quantities $r$ and $s$ we have the well-known inequality, which is also easy to verify,
\[
\sqrt{N(r+s)}\leqq\sqrt{N(r)}+\sqrt{N(s)},
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{601}{XXXII}{581}\DHead{581}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}}%
\Folio{L0601}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0601}{581}}%
\noindent where the square roots are taken positive. Taking $r=x-ay$, $s=2ay$, we obtain
\[
\sqrt{N(x+ay)}\leqq\sqrt{N(x-ay)}+\sqrt{N(2ay)},
\]
and by the lemma’s inequality, written as
\[
\sqrt{N(x-ay)}<\frac{2}{\sqrt{N(y)}},
\]
this becomes
\[
\sqrt{N(x+ay)}<2\sqrt{N(ay)}+\frac{2}{\sqrt{N(y)}}.
\]
Multiplying these last two inequalities gives
\[
\sqrt{N(x^2-a^2y^2)}<4\sqrt{N(a)}+\frac{4}{N(y)}
\]
and hence, since $y$ is a nonzero complex integer, so that $N(y)\geqq 1$,
\[
\sqrt{N(x^2-a^2y^2)}<4(\sqrt{N(a)}+1).
\]
Thus for all the infinitely many pairs of integers satisfying the lemma, $N(x^2-a^2y^2)$ remains below a fixed bound. Apply this result when $a=\sqrt{D}$, where $D$ is a nonsquare complex integer and the radical denotes a fixed root, the same throughout what follows. Under this assumption $x^2-a^2y^2=x^2-Dy^2$ is a complex integer, and there are only finitely many integers whose norm lies below a given bound. The expression $x^2-Dy^2$ must therefore take the same value $l$ infinitely often. This value is plainly nonzero, since $y$ is nonzero. The equation $x^2-Dy^2=l$ is thus satisfied by infinitely many pairs $x$, $y$. Among these pairs there must be infinitely many for which the differences between the values of $x$, as well as those between the values of $y$, are multiples of $l$. Let
\[
x^2-Dy^2=l,\quad x'^2-Dy'^2=l
\]
be two equations for which this occurs, so that simultaneously $x\equiv x'$, $y\equiv y'\Dmod{l}$. The product of these equations is
\[
(xx'-Dyy')^2-D(xy'-yx')^2=l^2,
\]
and since $xy'-yx'$ is divisible by $l$ by the assumed conditions, $xx'-Dyy'$ is also a multiple of $l$. Dividing by $l^2$, we therefore obtain
\[
t^2-Du^2=1,
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{602}{XXXII}{582}\DHead{582}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}}%
\Folio{L0602}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0602}{582}}%
\noindent where the integers $t$ and $u$ are given by the formulas
\[
t=\frac{xx'-Dyy'}{l},\quad u=\frac{xy'-yx'}{l}.
\]
It cannot happen that $u=0$, since it is easy to see that this would imply $x'=\pm x$, $y'=\pm y$, and the pairs $x$, $y$ and $x'$, $y'$ would not be distinct.

Having thus established that the equation $t^2-Du^2=1$ always has a solution other than those with $u=0$, we must arrive at a solution if we assign to $u$ in turn all integral values whose norms form the increasing sequence of positive integers that can be written as a sum of two squares, until we come upon a value of $u$ for which $Du^2+1$ equals a square. This bare possibility suffices for our purpose. There is a fairly expeditious algorithm, analogous to that of continued fractions, by which we can obtain all solutions of the proposed equation, or rather the one solution to be regarded as fundamental and from which the others follow easily. An account of this algorithm would require lengthy details quite unnecessary for our purpose, so we shall not take it up here.

\par\Needspace{6\baselineskip}%
\begin{center}
\S.~14.
\end{center}

The solvability of the equation
\begin{equation*}
\tag*{(1)} t^2-Du^2=1
\end{equation*}
having been established in the preceding section, it remains to discover the relation among its infinitely many solutions. We shall do so by the following considerations.

I. First observe that the two obvious solutions $t=\pm1$, $u=0$ are the only ones in which either indeterminate is zero. Indeed, the assumption $t=0$ is plainly inadmissible since $D$ is not a square. For these solutions we have $N(t+u\sqrt{D})=1$, and I say further that they are the only ones for which this equation holds. Indeed, since the expressions $N(t+u\sqrt{D})$, $N(t-u\sqrt{D})$ always have reciprocal values, as we have
\[
N(t+u\sqrt{D})N(t-u\sqrt{D})=N(t^2-Du^2)=1,
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{603}{XXXII}{583}\DHead{583}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}}%
\Folio{L0603}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0603}{583}}%
\noindent the preceding condition is equivalent to
\[
N(t+u\sqrt{D})+N(t-u\sqrt{D})=2.
\]
If we now observe that for any complex quantities $r$ and $s$ we have the identity
\[
N(r+s)+N(r-s)=2N(r)+2N(s),
\]
the last condition can take the form
\[
N(t)+N(u)N(\sqrt{D})=1.
\]
Since $N(\sqrt{D})$ is at least unity, this equation plainly requires $u=0$, or $t=0$ when $N(D)=1$. Since the latter assumption cannot hold, the assertion is justified.

II. I say next that if two solutions $t$, $u$ and $t'$, $u'$ have $N(t'+u'\sqrt{D})=N(t+u\sqrt{D})$, they are either identical or opposite, so that $t'=\pm t$, $u'=\pm u$ with corresponding signs. Indeed, from any two solutions $t$, $u$ and $t'$, $u'$ we can plainly deduce a third by means of the equation
\[
\frac{t'+u'\sqrt{D}}{t+u\sqrt{D}}=\tau+\upsilon\sqrt{D},
\]
in which we must equate separately the rational parts and the coefficients of $\sqrt{D}$, giving
\[
\tau=tt'-Duu',\qquad \upsilon=tu'-ut'.
\]
Since for this new solution
\[
N(\tau+\upsilon\sqrt{D})=\frac{N(t'+u'\sqrt{D})}{N(t+u\sqrt{D})}=1,
\]
and consequently $\tau=\pm1$, $\upsilon=0$, we conclude that $t'=\pm t$, $u'=\pm u$, as required.

III. Apart from the two solutions $t=\pm1$, $u=0$, the solutions of equation (1) always occur in groups of four, since the indeterminates can be taken with arbitrary signs. For such a group the expression $t+u\sqrt{D}$ plainly has four distinct values $\pm\chi$, $\pm\frac{1}{\chi}$, where $\chi$ denotes any one of them, while%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{604}{XXXII}{584}\DHead{584}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}}%
\Folio{L0604}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0604}{584}}%
$N(t+u\sqrt{D})$ takes only the two distinct values $N(\chi)$, $N\left(\frac{1}{\chi}\right)$, which are reciprocal. Since $N(t+u\sqrt{D})$ has only one value greater than unity for each group, this value can characterize that group and distinguish it from all others. This follows from the preceding paragraph, where we saw that $N(t+u\sqrt{D})=N(t'+u'\sqrt{D})$ can hold only for identical or opposite solutions, that is, solutions in the same group. We shall call the \textit{fundamental group} the one for which the value of $N(t+u\sqrt{D})$, always taken greater than unity, is smaller than the corresponding value for any other group. If we now observe that when the positive variable $\varrho$ increases starting from $\varrho=1$, the function $\varrho+\frac{1}{\varrho}$ also increases starting from 2, we see that the preceding definition amounts to saying that the fundamental group is the one for which the expression
\[N(t+u\sqrt{D})+\frac{1}{N(t+u\sqrt{D})}=N(t+u\sqrt{D})+N(t-u\sqrt{D})=2\,N(t)+2\,N(u)N(\sqrt{D})\]
takes the least value greater than 2. In this form the definition, though essentially the same, has the advantage of being independent of the assumption $N(t+u\sqrt{D})>1$, for the preceding expression plainly takes the same value for each of the four solutions of a single group. It is now easy to give a method for finding the fundamental group. We are still concerned with what can be done in principle, without regard to convenience for practical computation. Having found one solution $t$, $u$ and determined the corresponding value of $N(t+u\sqrt{D})$, denoted by $b$, we confine our search to pairs of integers $t$ and $u$ such that
\[1<N(t)+N(u)N(\sqrt{D})\leqq\tfrac{1}{2}\left(b+\frac{1}{b}\right),\]
There are plainly finitely many such pairs. Among them we seek those that satisfy equation (1) and give the least value to the expression just written. The four pairs fulfilling these conditions coincide with the four solutions of the desired group.

It remains to show how all solutions of the proposed equation can be deduced from one of the solutions in this group. Although this can be%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{605}{XXXII}{585}\DHead{585}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}\DSig{G. Lejeune Dirichlet’s Works.}{74}}%
\Folio{L0605}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0605}{585}}%
done using any one of them, to avoid wholly unnecessary distinctions we shall always use one of the two opposite solutions that satisfy $N(t+u\sqrt{D})>1$. By $T$, $U$ we shall denote the fundamental solution to be used, and we shall put
\[N(T+U\sqrt{D})=\sigma,\]
as the quantity $\sigma>1$ will occur often in what follows.

IV. I say that all solutions of equation (1) are given by the formula
\begin{equation*}
t+u\sqrt{D}=\pm(T+U\sqrt{D})^n,\tag*{(2)}
\end{equation*}
where each of the two signs is to be used in turn and the exponent $n$ takes every integral value from $-\infty$ to $\infty$. Moreover, each solution is contained in this equation in only one way, that is, corresponds to a definite sign and exponent. It scarcely needs adding that to use formula (2) we must equate separately the rational parts and the coefficients of $\sqrt{D}$ after expanding the right-hand side, first writing it in the form $\pm(T-U\sqrt{D})^{-n}$ if $n$ is negative.

1\textsuperscript{st}. It is easy first to prove that the integers $t$, $u$ given by formula (2) do indeed satisfy equation (1). Observe that equation (2) still holds when $\sqrt{D}$ is replaced by $-\sqrt{D}$, and that multiplying the equation thus modified by the original gives precisely equation (1).

2\textsuperscript{nd}. To show next that every solution of the equation is included in formula (2), put for the moment
\[t_n+u_n\sqrt{D}=(T+U\sqrt{D})^n.\]
Equation (2) is then equivalent to the simultaneous equations
\[t=\pm t_n,\quad u=\pm u_n,\]
where the signs are arbitrary but the same in both equations. Now, since the power $(N(T+U\sqrt{D}))^n=\sigma^n$ increases steadily from zero to infinity as the exponent $n$ itself increases from $-\infty$ to $\infty$, it must follow that for any%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{606}{XXXII}{586}\DHead{586}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}}%
\Folio{L0606}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0606}{586}}%
given solution $\tau$, $\upsilon$ we have
\[N(\tau+\upsilon\sqrt{D})=\sigma^n,\quad\text{or}\quad\sigma^n<N(\tau+\upsilon\sqrt{D})<\sigma^{n+1},\]
with a unique, determinate exponent $n$. In the first case, in which $N(\tau+\upsilon\sqrt{D})=N(t_n+u_n\sqrt{D})$, we conclude by paragraph II that
\[\tau=\pm t_n,\quad\upsilon=\pm u_n,\]
where the sign, which must be the same in both equations, is fully determined, since the given integer $\tau$ cannot be zero. Thus in this first case the given solution $\tau$, $\upsilon$ is contained in equation (2) and corresponds to a fully determined exponent and sign. It remains to consider the second possibility. Dividing its double inequality by $\sigma^n$ gives
\[1<\frac{N(\tau+\upsilon\sqrt{D})}{N(t_n+u_n\sqrt{D})}<N(T+U\sqrt{D}),\]
by virtue of which the new solution $\tau'$, $\upsilon'$ given by the formula
\[\tau'+\upsilon'\sqrt{D}=\frac{\tau+\upsilon\sqrt{D}}{t_n+u_n\sqrt{D}},\]
would satisfy the condition
\[1<N(\tau'+\upsilon'\sqrt{D})<N(T+U\sqrt{D}),\]
This is impossible because the last inequality contradicts the definition of the fundamental group. The second possibility is thus excluded, and the proposition is established.

V. Equation (1) presents two special cases worth mentioning separately, as they will later give rise to a very remarkable application. These are the cases in which $D$ is a real integer or the product of such an integer by $i$. Since in the theory of complex numbers equation (1) does not differ essentially from the equation in which $D$ is replaced by its opposite, we may always suppose the real integer just mentioned to be positive.

1\textsuperscript{st}. Consider first the case where $D$ is real and positive and suppose the radical $\sqrt{D}$ also positive. If equation (1) is then satisfied by the values $t=\alpha+\beta i$, $u=\gamma+\delta i$, it is plainly also satisfied by $t=\alpha-\beta i$, $u=\gamma-\delta i$. Now these solutions give the same value for the expression $N(t+u\sqrt{D})$ and hence are necessarily identical%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{607}{XXXII}{587}\DHead{587}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}\DSig{}{74\textsuperscript{*}}}%
\Folio{L0607}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0607}{587}}%
or opposite, so that
\[\alpha-\beta i=\pm(\alpha+\beta i),\qquad\gamma-\delta i=\pm(\gamma+\delta i)\]
and consequently either $\beta=0$, $\delta=0$ or $\alpha=0$, $\gamma=0$. Thus $t$ and $u$ are either both real integers or both real integers multiplied by the factor $i$. From this and formula (2) it follows that if the fundamental solution falls in the first case, equation (1) has only real solutions. If the fundamental solution is imaginary, equation (1) has both real and imaginary solutions, the former corresponding to even exponents and the latter to odd ones. Observing next that every imaginary solution of equation (1) at once gives a real solution of $t^2-Du^2=-1$, and conversely, we may say that the fundamental solution falls in the second or the first case according as the equation $t^2-Du^2=-1$ does or does not admit real solutions. Observe further that by the condition $N(T+U\sqrt{D})>1$ which the fundamental solution is always assumed to satisfy, the numbers $T$, $U$ in the first case and $T_1$, $U_1$ in the second (putting $T=T_1i$, $U=U_1i$) are plainly always of the same sign. We may therefore take those integers to be positive, since the preceding inequality leaves us a choice between two opposite fundamental solutions. It follows that if in the first case we want only positive solutions of equation (1), we must take the upper sign in formula (2) and likewise restrict $n$ to positive values. With these restrictions, formula (2) plainly gives values of the binomial $t+u\sqrt{D}$, and hence of each of the integers $t$ and $u$, that grow as the exponent $n$ grows. Indeed, the two integers always grow together by equation (1). The two terms $T$, $U$ of the fundamental solution are therefore the least positive integers that solve equation (1).

It would be equally easy to show that in the second case $T_1$, $U_1$ are the least positive integers satisfying $t^2-Du^2=-1$, but for our purpose it is more convenient to use only equation (1). To obtain all positive solutions of this equation we must first put $T=T_1i$, $U=U_1i$ in formula (2), then replace $n$ by $2n$ and suppress the factor $\pm(-1)^n$. We thus obtain
\[t+u\sqrt{D}=(T_1+U_1\sqrt{D})^{2n},\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{608}{XXXII}{588}\DHead{588}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}}%
\Folio{L0608}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0608}{588}}%
\noindent and we see that the least positive solution of equation (1) is given by $(T_1+U_1\sqrt{D})^2$.

Denoting then in general by $\tau$, $\upsilon$ the least positive integers that solve equation (1), in the two cases respectively we have
\[\tau+\upsilon\sqrt{D}=T+U\sqrt{D},\qquad\tau+\upsilon\sqrt{D}=\left(\frac{T+U\sqrt{D}}{i}\right)^2.\]
These two formulas can be combined in the single formula
\begin{equation*}
\sigma=N(T+U\sqrt{D})=(\tau+\upsilon\sqrt{D})^\varkappa,\tag*{(3)}
\end{equation*}
in which $\varkappa$ denotes 1 or 2 according as the equation $t^2-Du^2=-1$ does or does not admit real solutions.

2\textsuperscript{nd}. To treat the other case, let $D=D'i$, with $D'$ positive. It is easy to see that if equation (1) is then satisfied by putting
\[t=\alpha+\beta i,\quad u=\gamma+\delta i,\]
it is likewise satisfied by putting
\[t=\alpha-\beta i,\quad u=\delta+\gamma i.\]
These two solutions plainly give the same value for the expression $N(t)+N(u)N(\sqrt{D})$, which, as we saw above, may serve to characterize the different groups of solutions. Thus the preceding solutions belong to the same group and we have
\[\delta+\gamma i=\pm(\gamma+\delta i)\]
and consequently $\delta=\pm\gamma$. Since by this result $u$ is always divisible by $1-i$, if we put in equation (1)
\[u=(1-i)u',\quad t=t',\]
it takes the form
\[t'^2-2D'u'^2=1,\]
and we return to the case already treated. It follows readily that the expression $\sigma=N(T+U\sqrt{D})$, always assumed greater than unity, is given in the present case by the equation
\begin{equation*}
\sigma=N(T+U\sqrt{D})=(\tau+\upsilon\sqrt{2D'})^\varkappa,\tag*{(4)}
\end{equation*}
where $\tau$, $\upsilon$ are the least positive integers that solve
\[t'^2-2D'u'^2=1,\]
and $\varkappa$ has the value 1 or 2 according as the equation $t'^2-2D'u'^2=-1$ does or does not admit real solutions.%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{609}{XXXII}{589}\DHead{589}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}}%
\Folio{L0609}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0609}{589}}%
\par\Needspace{6\baselineskip}%
\begin{center}\S. 15.\end{center}

Now that the theory of the equation $t^2-Du^2=1$ is known, we can return to the questions addressed above and finish solving them, confining ourselves, as stated earlier, to quadratic forms of the first kind.

I. We shall first take up the question concerning the representations of a given integer $m$ by a given form $(a, b, c)$. Suppose $m$ can be represented by the form in question, and let $x=\alpha$, $y=\gamma$ be particular relatively prime values for which the value of the form is $m$. It then follows from \S. 12 that all representations belonging to the same value of the expression $\sqrt{D}\Dmod{m}$ as the particular representation just chosen are given by the two equations
\[x=\alpha t-(b\alpha+c\gamma)u,\qquad y=\gamma t+(a\alpha+b\gamma)u,\]
into which we substitute all solutions of the equation $t^2-Du^2=1$. Multiplying the preceding equations by $a$ and $b+\sqrt{D}$ respectively and then adding gives the simple result
\[ax+(b+\sqrt{D})y=(a\alpha+(b+\sqrt{D})\gamma)(t+u\sqrt{D}),\]
which, by equation (2) of \S. 14, becomes
\[ax+(b+\sqrt{D})y=\pm(a\alpha+(b+\sqrt{D})\gamma)(T+U\sqrt{D})^n.\]

For brevity let $N(a\alpha+(b+\sqrt{D})\gamma)=A$, and use the notation of the section just cited. Let $N(T+U\sqrt{D})=\sigma>1$. Taking the norms of both sides of the preceding equation then gives
\[N(ax+(b+\sqrt{D})y)=A\sigma^n,\]
Notice that each value of $N(ax+(b+\sqrt{D})y)$ given by this last equation occurs twice among all the representations under consideration, which for brevity we shall henceforth call a \textit{group} of representations. This follows immediately from the double sign in the preceding equation before we take norms. Observe further that if $k$ is an arbitrarily chosen positive constant, the real integer $n$, which ranges from $-\infty$%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{610}{XXXII}{590}\DHead{590}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}}%
\Folio{L0610}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0610}{590}}%
to $\infty$, clearly takes exactly one value satisfying the double inequality
\[k<A\sigma^n\leqq k\sigma.\]
Hence in every group of representations, that is, among all the representations belonging to the same value of the expression $\sqrt{D}\Dmod{m}$, there are exactly two for which
\[k<N(ax+(b+\sqrt{D})y)\leqq k\sigma,\]
and the two particular representations in question, which vary with the constant $k$, are evidently always such that if one is given by $x=r$, $y=s$, the other is given by $x=-r$, $y=-s$.

This result gives us a very simple means 1\textsuperscript{st} of deciding whether a given integer $m$ can be represented by a given form $(a, b, c)$, and 2\textsuperscript{nd} of finding, when it can, all representations of $m$ by that form. First, the question reduces to determining whether these two conditions can be satisfied simultaneously
\begin{gather*}
ax^2+2bxy+cy^2=m,\tag*{(1)}\\
k<N(ax+(b+\sqrt{D})y)\leqq k\sigma,\tag*{(2)}
\end{gather*}
by relatively prime integers $x$ and $y$. If this is impossible, $m$ cannot be represented by the given form. Otherwise we shall find one or more pairs of representations such as $x=\pm r$, $y=\pm s$ or $x=\pm r'$, $y=\pm s'$, \Ddots{3}, belonging to as many distinct groups. We obtain all the required representations by taking in turn $\alpha=r$, $\gamma=s$, then $\alpha=r'$, $\gamma=s'$, \Ddots{3} in the two equations recalled at the beginning of this section.

Once reduced to this point, the question presents no further difficulty. Indeed, it is easy to see that if the integers $x$ and $y$ satisfy conditions (1) and (2) simultaneously, their norms must lie within certain readily determined bounds, so that only finitely many combinations $x$, $y$ need be examined. For if we multiply equation (1) by $a$ and then take the norms of its two%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{611}{XXXII}{591}\DHead{591}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}}%
\Folio{L0611}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0611}{591}}%
sides, we get
\[N(ax+(b+\sqrt{D})y)N(ax+(b-\sqrt{D})y)=N(am).\]
Comparing this equation with the double inequality (2), we obtain
\[\frac{N(am)}{k\sigma}\leqq N(ax+(b-\sqrt{D})y)<\frac{N(am)}{k},\]
and adding this last inequality to (2) gives
\[k+\frac{N(am)}{k\sigma}<2N(ax+by)+2N(\sqrt{D})N(y)<k\sigma+\frac{N(am)}{k}.\]
It is easy to see that only finitely many readily listed pairs of integers $x$ and $y$, and hence only finitely many relatively prime pairs $x$ and $y$, can satisfy this double inequality, which is a necessary consequence of (1) and (2). We can therefore always decide whether any of these pairs of integers satisfy the two conditions in question, as we set out to show.

Condition (2), when joined to equation (1), picks out two particular representations from each group of representations of the integer $m$ by the form $(a, b, c)$. The condition takes a remarkable form when we choose its arbitrary constant $k$ suitably.

Let $k=N(\sqrt{am})$. The condition in question then becomes
\[N(\sqrt{am})<N(ax+(b+\sqrt{D})y)\leqq\sigma N(\sqrt{am}).\]
Since only positive quantities occur, this double inequality is entirely equivalent to
\[N(am)<(N(ax+(b+\sqrt{D})y))^2\leqq\sigma^2N(am)\]
which in turn can be replaced by the one obtained on dividing by $N(ax+(b+\sqrt{D})y)$ and observing that
\[N(am)=N(ax+(b+\sqrt{D})y)N(ax+(b-\sqrt{D})y).\]
We thus obtain
\begin{equation*}
N(ax+(b-\sqrt{D})y)<N(ax+(b+\sqrt{D})y)\leqq\sigma^2N(ax+(b-\sqrt{D})y).\tag*{(3)}
\end{equation*}

From now on we shall use this last form of the condition that reduces each group of representations to two of its members.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{612}{XXXII}{592}\DHead{592}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}}%
\Folio{L0612}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0612}{592}}%
II. Of the two questions we posed about equivalence of forms, the one that asks how to deduce all transformations of a form into an equivalent one from a single given transformation has turned out to depend on the equation $t^2-Du^2=1$, whose general solution we have given. There remains the first question stated at the beginning of \S. 11. Given two forms $(a, b, c)$ and $(a', b', c')$ with a common determinant $D$, we must show how to decide whether they are equivalent and, if so, how to find one substitution transforming the first into the second. To solve this question, recall that by \S. 12 it is enough to see whether there are representations of the integer $a'$ by the form $(a, b, c)$ which belong to the value $b'$ of the expression $\sqrt{D}\Dmod{a'}$. If no representation satisfies the stated condition, the two forms cannot be equivalent. Otherwise any of the representations obtained gives the desired transformation immediately. This reduces the question to the one solved in the preceding part of this section, and therefore solves it.

III. Before coming to the main subject of this memoir, we must still explain how, given a form $ax^2+2bxy+cy^2$ of determinant $D$, to determine in general the pairs of values $x$ and $y$ for which the value of the form is odd and relatively prime to $D$ or, more simply, relatively prime to $(1+i)D=\varDelta$. On putting $x\equiv\alpha$, $y\equiv\gamma\Dmod{\varDelta}$, where $\alpha$ and $\gamma$ may be chosen from a system of residues modulo $\varDelta$, we have
\[ax^2+2bxy+cy^2\equiv a\alpha^2+2b\alpha\gamma+c\gamma^2\Dmod{\varDelta},\]
so the question reduces to determining for which of the pairs $\alpha$, $\gamma$, or rather for how many of them, since only their number matters here, the right-hand side is relatively prime to $\varDelta$. We may assume without loss of generality that the coefficient $a$ is relatively prime to $\varDelta$. Indeed, if the given form, which is assumed to be of the first kind, fails to satisfy this condition, we can always transform it into one%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{613}{XXXII}{593}\DHead{593}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}\DSig{G. Lejeune Dirichlet’s Works.}{75}}%
\Folio{L0613}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0613}{593}}%
that does satisfy it. It is also easy to prove that the number of pairs in question for the new form is the same as for the given form. The reasoning is very simple and quite similar to that already used for the analogous question about real integers\DMark{*)}\PrintNote{L0613-1}{593}{\DMark{*)}\, Recherches sur diverses applications de l’Analyse infinitésimale à la théorie des Nombres, \S. 5\DMark{\textsuperscript{1})}.}\PrintNote{L0613-2}{593}{\DMark{\textsuperscript{1})}\, p. 437 of this edition of G. Lejeune Dirichlet’s Works. \qquad K.}, so we shall omit it here.

The expression $a\alpha^2+2b\alpha\gamma+c\gamma^2$ is thus relatively prime to $\varDelta=(1+i)D$ if and only if the same is true of the product
\[a(a\alpha^2+2b\alpha\gamma+c\gamma^2)=(a\alpha+b\gamma)^2-D\gamma^2.\]
We now distinguish the case in which $D$ is odd from the case in which $D$ is divisible by $1+i$. In the first case, if $\gamma$ is divisible by $1+i$, then $a\alpha+b\gamma$ must be relatively prime to $\varDelta$, while if $\gamma$ is odd, then $a\alpha+b\gamma$ must be divisible by $1+i$ and relatively prime to $D$. Now for a fixed value of $\gamma$, the expression $a\alpha+b\gamma$, in which $\alpha$ is the general term of a system of residues modulo $\varDelta$, itself describes such a system (\S. 5, III.). We must therefore find how many terms in a system of residues modulo $\varDelta$ are relatively prime to $\varDelta$, or how many are relatively prime to $D$ and also divisible by $1+i$, according as $\gamma$ is or is not divisible by $1+i$. The first of these two numbers is $\psi(\varDelta)$. To obtain the second, recall that dividing by $1+i$ those terms of the system that contain the factor $1+i$ gives a system of residues modulo $D$ (\S. 5, II.). The required number is therefore $\psi(D)$. The latter expression can be replaced by $\psi(\varDelta)$, since $D$ and $1+i$ are relatively prime and hence (\S. 5, V.)
\[\psi(\varDelta)=\psi((1+i)D)=\psi(1+i)\psi(D)=\psi(D).\]
We have thus found that to each fixed value $\gamma$ there correspond $\psi(\varDelta)$ values $\alpha$ satisfying the required conditions. Since $\gamma$ can take $N(\varDelta)$ values, we conclude that the number of pairs $\alpha$, $\gamma$ for which $a\alpha^2+2b\alpha\gamma+c\gamma^2$ is relatively prime to $\varDelta$ is $N(\varDelta)\psi(\varDelta)$.

If $D$ is divisible by $1+i$, we reach the same result. Indeed, since the term $D\gamma^2$ is then divisible by $1+i$, it is%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{614}{XXXII}{594}\DHead{594}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}}%
\Folio{L0614}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0614}{594}}%
enough to ensure that $a\alpha+b\gamma$ is relatively prime to $\varDelta$. It is easy to see that, of the values of $\alpha$ that correspond to a fixed value of $\gamma$, exactly $\psi(\varDelta)$ satisfy this condition. The number of pairs in question is therefore $N(\varDelta)\psi(\varDelta)$, as in the first case.

Thus the pairs of values of $x$ and $y$ that make the expression $ax^2+2bxy+cy^2$ relatively prime to $(1+i)D=\varDelta$ when substituted into it can always be arranged in systems of the form
\[x=\varDelta v+\alpha,\quad y=\varDelta w+\gamma,\]
where $v$ and $w$ are indeterminate integers and $\alpha$ and $\gamma$ are fixed integers. The number of these systems is always $N(\varDelta)\psi(\varDelta)$.

\par\Needspace{9\baselineskip}%
\begin{center}
\textls{Classification of forms and related theorems.}

\S.~16.
\end{center}

The classification in question assigns any two forms with a common determinant $D$ to the same class if they are equivalent, and to distinct classes otherwise. We shall first prove that there are always only finitely many classes for any given determinant. To do so, we show that each class contains at least one form $(a,\ b,\ c)$ satisfying both $\frac{1}{2}N(a)\geqq N(b)$ and $N(a)\leqq N(c)$, and then prove that there are always only finitely many forms of this type, which are called \textit{reduced} forms.

To establish the first point, we must show that any form $(a,\ b,\ a')$ can be transformed into an equivalent reduced form. Consider the substitution $\bigl(\begin{smallmatrix}\alpha,&\beta\\\gamma,&\delta\end{smallmatrix}\bigr)$, where the only condition is $\alpha\delta-\beta\gamma=1$. This condition is satisfied if, with $\delta$ left arbitrary, we set $\alpha=0$, $\beta=1$, $\gamma=-1$. With this choice the substitution transforms the form $(a,\ b,\ a')$ into another form $(a',\ b',\ a'')$, for which $b'=-b-a'\delta$. By the remark at the beginning of \S.~2, we can always choose the indeterminate $\delta$ so that $\frac{1}{2}N(a')\geqq N(b')$. The new form $(a',\ b',\ a'')$ then satisfies the first of the two conditions defining reduced forms. If in addition $N(a')\leqq N(a'')$, it has all the required properties. Otherwise, by the same procedure we obtain from it a third%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{615}{XXXII}{595}\DHead{595}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}\DSig{}{75\textsuperscript{*}}}%
\Folio{L0615}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0615}{595}}%
form $(a'',\ b'',\ a''')$, for which $\frac{1}{2}N(a'')\geqq N(b'')$. It is therefore reduced if we also have $N(a'')\leqq N(a''')$. Continuing in this way, we must eventually arrive at a reduced form equivalent to the given one. Otherwise, the sequence $N(a')>N(a'')>N(a''')>\Dcdots{3}$ could be continued indefinitely, which is clearly impossible, since the integers $a'$, $a''$, $a'''$, \Ddots{3} are all nonzero if, as we always assume, $D$ is not a square.

Having established the first point, we must show that the reduced forms $(a,\ b,\ c)$ with a given determinant $D$ are finite in number and can always be found easily. The two conditions $\frac{1}{2}N(a)\geqq N(b)$, $N(a)\leqq N(c)$ give $N(ac)\geqq 4N(b^2)$ and hence $\sqrt{N(ac)}\geqq 2N(b)$. Applying to the equation $ac=b^2-D$ the theorem already used in \S.~13, we obtain
\[\sqrt{N(ac)}\leqq\sqrt{N(b^2)}+\sqrt{N(-D)},\]
or equivalently
\[\sqrt{N(ac)}\leqq N(b)+\sqrt{N(D)},\]
which on comparison with the inequality already obtained gives
\[N(b)\leqq\sqrt{N(D)}.\]
Since $N(b)$, and hence also $b$, can take only finitely many readily determined values, we can obtain all reduced forms of determinant $D$ by decomposing each corresponding value of $b^2-D$ in all possible ways into two factors $a$ and $c$ with $N(a)\leqq N(c)$, and retaining only those combinations $a$, $b$, $c$ for which $\frac{1}{2}N(a)\geqq N(b)\DMark{*)}$\PrintNote{L0615-1}{595}{\DMark{*)}\, The method we have just used to find the reduced forms is entirely analogous to the one used for the same purpose in the theory of real integers. We add that the applicability of the latter method to complex integers had already been noted by Mr. \textsc{Jacobi} (vol. XIX, p.~314 of \textsc{Crelle}’s Journal.)\DMark{\textsuperscript{1})}.}\PrintNote{L0615-2}{595}{\DMark{\textsuperscript{1})}\, Bericht über die Verhandlungen der Königl. Preuss. Akademie der Wissenschaften, 1839 volume, p.~86\hfill K.}.

Having obtained all the reduced forms $(a,\ b,\ c)$ for a given determinant, if we are concerned, as we now assume, only with forms of the first kind, we need only discard the forms found for which $a$, $b$, $c$ or $a$, $2b$, $c$ have a common nonunit divisor.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{616}{XXXII}{596}\DHead{596}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}}%
\Folio{L0616}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0616}{596}}%
We must now make a complete enumeration of the classes for determinant $D$ by choosing any one form from each class. Forms chosen in this way will constitute what we shall call a complete system of inequivalent forms, or more simply \textit{a system of forms} for the determinant in question. Such a system evidently contains exactly one form equivalent to any given form whose determinant is the integer $D$ and which is of the first kind. To construct such a system we may use the reduced forms determined above. Indeed, since there is always at least one reduced form in any given class, all we have to do is remove the redundant forms. We arrange the reduced forms in any order, compare the first with each subsequent form, and discard all those equivalent to it. Then we compare the second of the forms left by this first operation with each subsequent form, again discarding all those equivalent to it, and proceed in the same way.

This procedure suffices to determine the number of classes, or equivalently the number of members of a system of forms for any determinant whose numerical value is given. The main object of this memoir is to discover the general law connecting the number of classes with their determinant. To solve this problem, we must look more closely at what we have called a system of forms and understand how such a collection is related to the totality of integers that these forms can represent.

\par\Needspace{6\baselineskip}%
\begin{center}
\S.~17.
\end{center}

Let
\begin{equation*}
ax^2+2bxy+cy^2,\quad a'x^2+2b'xy+c'y^2,\quad \Ddots{3}
\tag*{(1)}
\end{equation*}
\noindent be a system of forms (of the first kind) for determinant $D$, and let us%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{617}{XXXII}{597}\DHead{597}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}}%
\Folio{L0617}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0617}{597}}%
determine under what conditions an integer $m$, which we suppose to be odd and relatively prime to $D$ or, combining these two conditions, relatively prime to $\varDelta=(1+i)D$, can be represented by one or more of these forms. We shall also determine the number of groups into which the representations fall when there are any. As before, we consider only representations in which the indeterminates $x$ and $y$ are relatively prime. According to \S.~12, the first condition is that $D$ must be a quadratic residue modulo $m$, and by \S.~9 this condition is satisfied if and only if, for every prime divisor $f$ of $m$,
\begin{equation*}
\Dsqleg{D}{f}=1.
\tag*{(2)}
\end{equation*}
Suppose these individual conditions hold. If $\mu$ denotes the number of distinct primary prime factors of the integer $m$, the congruence $z^2\equiv D\Dmod{m}$ has $2^\mu$ roots, and we must find the groups of representations that correspond to these roots. Let $l$ be any one of these roots, and let us determine the representations belonging to it. By \S.~12, we must see whether any of the forms (1) is equivalent to
\[\left(m,\ l,\ \frac{l^2-D}{m}\right).\]
The coefficients of the latter form clearly have no common nonunit divisor. Such a divisor would also divide the determinant $D$, contrary to our assumption that $m$ is relatively prime to $D$. Since $m$ is assumed odd, the preceding form is of the first kind, so it has an equivalent in system (1). From this and the section already cited, it follows that exactly one group of representations belongs to any given root $l$. Hence the representations of the integer $m$ by the expressions (1) always form a number of distinct groups equal to the power $2^\mu$.

We can now reduce each of the groups in question to two individual representations by restricting, in each of the forms (1),%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{618}{XXXII}{598}\DHead{598}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}}%
\Folio{L0618}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0618}{598}}%
the indeterminates $x$ and $y$ by means of the inequality already given in \S.~15. For the first of the expressions (1) this condition is
\begin{equation*}
N(ax+(b-\sqrt{D})y)<N(ax+(b+\sqrt{D})y)\leqq\sigma^2N(ax+(b-\sqrt{D})y),
\tag*{(3)}
\end{equation*}
and for the others it is obtained by adding primes to the letters $a$, $b$, $c$. When these conditions are imposed on the forms (1), the number of representations of $m$ by the forms in question is finite and equal to $2^{\mu+1}$.

This result readily gives the general equation
\begin{equation*}
\Dsum 2^{\mu+1}F(m)=\Dsum F(ax^2+2bxy+cy^2)+\Dsum F(a'x^2+2b'xy+c'y^2)+\Dcdots{5}\,\mathord{\cdot}
\tag*{(4)}
\end{equation*}
The summation on the left-hand side is taken over all integers $m$ relatively prime to $\varDelta$ whose prime divisors $f$ all satisfy condition (2), with $\mu$ denoting, for each such integer $m$, the number of its distinct primary prime factors. On the right-hand side there is one sum for each of the forms (1). In each of these sums the symbol $\Dsum$ must range over all pairs of values $x$ and $y$ satisfying three conditions. The two values are relatively prime, they give the form in which they are substituted a value relatively prime to $\varDelta$, and they satisfy the double inequality (3) for the first sum or analogous inequalities for the other sums. The function denoted by $F$ is arbitrary, subject only to the condition that the series in the equation converge with sums independent of the order of their terms. The equation thus formed is plainly true. It simply expresses the two facts noted above. An integer relatively prime to $\varDelta$ can be represented by the forms (1) only if it is one of the integers denoted by $m$, and each of the latter integers has exactly $2^{\mu+1}$ representations by the expressions (1) when a condition of the type (3) is imposed on each of them. From the way the preceding equation holds, it is clear that it will still hold if throughout it we replace the complex integers appearing%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{619}{XXXII}{599}\DHead{599}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}}%
\Folio{L0619}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0619}{599}}%
under the symbol $F$ by their norms. We therefore also have
\[
\Dsum 2^{\mu+1}F(N(m))=\Dsum F(N(ax^2+2bxy+cy^2))+\Dsum F(N(a'x^2+2b'xy+c'y^2))+\Dcdots{5},
\]
where the summation signs retain their meanings.

Let us specialize the arbitrary function in the equation to a power with exponent $-s$, where $s$ is a positive quantity greater than one. This gives
\[
\Dsum\frac{2^{\mu+1}}{(N(m))^s}=\Dsum\frac{1}{(N(ax^2+2bxy+cy^2))^s}+\Dsum\frac{1}{(N(a'x^2+2b'xy+c'y^2))^s}+\Dcdots{3}.
\]
By the definition of the integers $m$, any four associated numbers are either all among the integers $m$ or all absent from them. We can therefore restrict the sum on the left-hand side to integers $m$ that satisfy the conditions stated above and are also primary, that is, for which, on setting $m=\alpha+\beta i$, we have $\alpha\equiv1\Dmod{4}$, $\beta\equiv0\Dmod{2}$, provided that we multiply the left-hand side by four. This gives
\begin{equation*}
8\Dsum\frac{2^\mu}{(N(m))^s}=\Dsum\frac{1}{(N(ax^2+2bxy+cy^2))^s}+\Dsum\frac{1}{(N(a'x^2+2b'xy+c'y^2))^s}+\Dcdots{3}.\tag*{(5)}
\end{equation*}
Since the integer $m$ is primary, we have the unique decomposition (\S\S. 2 and 3, V.) $m=f'^{h'}f''^{h''}\Ddots{3}$, with exponents $h'$, $h''$, \Ddots{3} all different from zero and with $f'$, $f''$, \Ddots{3} denoting distinct primary primes satisfying condition (2), whose number is $\mu$. It is then easy to see that
\begin{equation*}
\Dsum\frac{2^\mu}{(N(m))^s}=\Dprod\frac{1+\dfrac{1}{(N(f))^s}}{1-\dfrac{1}{(N(f))^s}},\tag*{(6)}
\end{equation*}
where $\Dprod$ extends over all odd primary primes $f$ that do not divide the determinant $D$ and satisfy condition (2). We need only expand the general factor as follows
\[
\frac{1+\dfrac{1}{(N(f))^s}}{1-\dfrac{1}{(N(f))^s}}=1+\frac{2}{(N(f))^s}+\frac{2}{(N(f^2))^s}+\frac{2}{(N(f^3))^s}+\Dcdots{3}
\]
and carry out the multiplication to verify by the preceding remark that equation (6) holds.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{620}{XXXII}{600}\DHead{600}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}}%
\Folio{L0620}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0620}{600}}%
To transform the right-hand side of this equation further, let $q$ be the general term of the sequence of odd primary primes other than those dividing $D$, and consider the product
\[
\Dprod\frac{1}{1-\dfrac{1}{(N(q))^s}},
\]
in which the product sign is taken over all the values $q$ just defined. Now
\[
\frac{1}{1-\dfrac{1}{(N(q))^s}}=1+\frac{1}{(N(q))^s}+\frac{1}{(N(q^2))^s}+\frac{1}{(N(q^3))^s}+\Dcdots{3}
\]
and every odd primary integer has only one decomposition into primary prime factors. Thus the preceding product is equal to a series of a very simple form, namely
\begin{equation*}
\Dprod\frac{1}{1-\dfrac{1}{(N(q))^s}}=\Dsum\frac{1}{(N(n))^s},\tag*{(7)}
\end{equation*}
where $\Dsum$ ranges over all odd integers $n$ that are primary and relatively prime to $D$. If in place of the preceding product we consider
\[
\Dprod\frac{1}{1-\Dsqleg{D}{q}\dfrac{1}{(N(q))^s}},
\]
we see that the new product, treated in the same way, becomes a series with general term $\chi\dfrac{1}{(N(n))^s}$, where the coefficient $\chi$ is given by
\[
\chi=\Dsqleg{D}{q'}^{h'}\Dsqleg{D}{q''}^{h''}\Ddots{3},
\]
if $n=q'^{h'}q''^{h''}\Ddots{3}$, with positive exponents and with $q'$, $q''$, \Ddots{3} denoting the distinct primes $q$ contained in the integer $n$. By the third of equations ($e$) in \S. 8, the expression $\chi$ can be replaced by
\[
\Dsqleg{D}{q'^{h'}}\Dsqleg{D}{q''^{h''}}\Dcdots{3}=\Dsqleg{D}{q'^{h'}q''^{h''}\Ddots{3}}=\Dsqleg{D}{n},
\]
and we obtain the equation
\begin{equation*}
\Dprod\frac{1}{1-\Dsqleg{D}{q}\dfrac{1}{(N(q))^s}}=\Dsum\Dsqleg{D}{n}\frac{1}{(N(n))^s},\tag*{(8)}
\end{equation*}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{621}{XXXII}{601}\DHead{601}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}\DSig{G. Lejeune Dirichlet’s Works.}{76}}%
\Folio{L0621}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0621}{601}}%
\noindent in which the signs $\Dprod$ and $\Dsum$ have the same meaning as in equation (7). Multiply equations (7) and (8) together, and divide their product by equation (7) with $s$ replaced by $2s$. The general factor on the left-hand side of the resulting equation is evidently
\[
\frac{1-\dfrac{1}{(N(q))^{2s}}}{\left(1-\dfrac{1}{(N(q))^s}\right)\left(1-\Dsqleg{D}{q}\dfrac{1}{(N(q))^s}\right)}=\frac{1+\dfrac{1}{(N(q))^s}}{1-\Dsqleg{D}{q}\dfrac{1}{(N(q))^s}}.
\]
There are two cases for this factor, according as
\[
\Dsqleg{D}{q}=1,\quad\text{or}\quad\Dsqleg{D}{q}=-1.
\]
In the second case it reduces to one and may be omitted, while in the first case it takes the form
\[
\frac{1+\dfrac{1}{(N(q))^s}}{1-\dfrac{1}{(N(q))^s}}.
\]
Now the primes $q$ for which $\Dsqleg{D}{q}=1$ are the same as those previously denoted by $f$, so the equation we sought to obtain is
\[
\Dprod\frac{1+\dfrac{1}{(N(f))^s}}{1-\dfrac{1}{(N(f))^s}}=\frac{\Dsum\dfrac{1}{(N(n))^s}\cdot\Dsum\Dsqleg{D}{n}\dfrac{1}{(N(n))^s}}{\Dsum\dfrac{1}{(N(n))^{2s}}}.
\]

Using this result and equation (6), we can rewrite equation (5) as
\[
8\Dsum\frac{1}{(N(n))^s}\cdot\Dsum\Dsqleg{D}{n}\frac{1}{(N(n))^s}=\Dsum\frac{1}{(N(n^2))^s}\cdot\Dsum\frac{1}{(N(ax^2+2bxy+cy^2))^s}+\Dcdots{3},
\]
where the sums involving $n$ range over all primary integers relatively prime to $\varDelta$, while those involving the pairs of values $x$ and $y$ retain their earlier meaning. The products of series on the right-hand side take a much simpler form when the%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{622}{XXXII}{602}\DHead{602}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}}%
\Folio{L0622}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0622}{602}}%
indicated multiplication is carried out. To put them in this new form, we shall consider the first of these products, since the same transformation applies to all the others. Multiplying the general terms of the two sums gives
\[
\frac{1}{(N(n^2))^s(N(ax^2+2bxy+cy^2))^s}=\frac{1}{(N(ax'^2+2bx'y'+cy'^2))^s},
\]
where we have set $x'=nx$, $y'=ny$. Let us determine the pairs $x'$, $y'$ over which the new sum is to extend. Since
\[
n^2(ax^2+2bxy+cy^2)=ax'^2+2bx'y'+cy'^2,
\]
and in view of the conditions on $x$, $y$, $n$, we see 1\textsuperscript{st} that for each of the pairs under consideration $ax'^2+2bx'y'+cy'^2$ is relatively prime to $\varDelta$, and 2\textsuperscript{nd} that the integers $x'$, $y'$ satisfy the double inequality
\[
N(ax'+(b-\sqrt{D})y')<N(ax'+(b+\sqrt{D})y')\leqq\sigma^2N(ax'+(b-\sqrt{D})y')
\]
which is of the same form as (3) and is obtained from it by multiplying by $N(n)$. Conversely, it is easy to prove that every pair $x'$, $y'$ satisfying these two conditions occurs in the new sum, and occurs only once. To do so, we determine the unique integer $n$ and pair $x$, $y$ whose combination gives the given pair $x'$, $y'$. For this purpose let $x'=nx$, $y'=ny$, where $n$ denotes the primary greatest common divisor of $x$ and $y$, which will be completely determined, as will the integers $x$ and $y$. It is then clear that $n$ is relatively prime to $\varDelta$, and it is also easy to see that the relatively prime integers $x$ and $y$ satisfy the other two conditions imposed on pairs $x$, $y$. It is clear that $ax^2+2bxy+cy^2$ must be relatively prime to $\varDelta$. To see that the double inequality (3) holds as well, we need only divide by $N(n)$ the inequality written above, which $x'$ and $y'$ are assumed to satisfy.

Having established the nature of the pairs $x'$, $y'$ over which the new sum extends, we can drop the primes on the indeterminates $x'$ and $y'$. The equation we wished to transform then becomes
\begin{equation*}
8\Dsum\frac{1}{(N(n))^s}\cdot\Dsum\Dsqleg{D}{n}\frac{1}{(N(n))^s}=\Dsum\frac{1}{(N(ax^2+2bxy+cy^2))^s}+\Dcdots{3},\tag*{(9)}
\end{equation*}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{623}{XXXII}{603}\DHead{603}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}\DSig{}{76\textsuperscript{*}}}%
\Folio{L0623}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0623}{603}}%
\noindent where the double sum in the first term on the right-hand side extends over pairs of values $x$ and $y$ for which $ax^2+2bxy+cy^2$ is relatively prime to $\varDelta$ and which also satisfy (3). The other terms are of the same kind as the one just described and are obtained from it by adding primes to the letters $a$, $b$, $c$, so we shall continue to leave them unwritten. We must now transform the equation just obtained so that it expresses the number of inequivalent forms of determinant $D$. This is the subject of the following section.

\par\Needspace{9\baselineskip}%
\begin{center}
\textls{Expression for the number of classes by means of a double infinite series.}

\S. 18.
\end{center}

To achieve this, we must examine what becomes of the different terms in equation (9) of the preceding section as its variable $s$ tends to its limit, one.

I. Consider the right-hand side first, still confining ourselves to the first of its sums. In addition to satisfying the double inequality, $x$ and $y$ must make the value of the trinomial $ax^2+2bxy+cy^2$ relatively prime to $\varDelta$. It follows from \S. 15, III that the pairs of values of $x$ and $y$ in the sum can be arranged in systems of the form
\begin{equation*}
x=v\varDelta+\alpha,\quad y=w\varDelta+\gamma,\tag*{(1)}
\end{equation*}
where $v$, $w$ and $\alpha$, $\gamma$ are complex integers, the first two indeterminate and the last two fixed. The number of these systems is always $N(\varDelta)\psi(\varDelta)$. The sum in question thus breaks up into $N(\varDelta)\psi(\varDelta)$ partial sums, such as
\begin{equation*}
\Dsum\frac{1}{(N(ax^2+2bxy+cy^2))^s},\tag*{(2)}
\end{equation*}
where the summation sign ranges over all the values of $x$ and $y$ given by formulas (1) that also satisfy
\begin{equation*}
N(ax+(b-\sqrt{D})y)<N(ax+(b+\sqrt{D})y)\leqq\sigma^2N(ax+(b-\sqrt{D})y).\tag*{(3)}
\end{equation*}%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{624}{XXXII}{604}\DHead{604}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}}%
\Folio{L0624}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0624}{604}}%
To evaluate the partial sum (2), let $z$ be a positive variable and let us determine the positive integer $Z$ that counts how often the expression $N(ax^2+2bxy+cy^2)$ in the sum takes a value no greater than $z$. Clearly $Z$ is a very complicated discontinuous function of $z$. We need only find its limiting expression, that is, an expression whose ratio to $Z$ tends to one as $z$ tends to infinity. By the foregoing, the integer $Z$ counts the pairs $v$, $w$ satisfying, besides (3), the condition
\[N(ax^2+2bxy+cy^2)\leqq z,\]
or equivalently
\begin{equation*}
N(ax+(b+\sqrt{D})y)N(ax+(b-\sqrt{D})y)\leqq zN(a),\tag*{(4)}
\end{equation*}
where $x$ and $y$ in conditions (3) and (4) are to be replaced by the expressions (1).

Since we need only count the pairs $v$, $w$ satisfying the preceding inequalities, we can replace the integers $v$, $w$ by other indeterminates $v'$, $w'$, which need not be integers. They need only be related to $v$ and $w$ so that each pair $v$, $w$ corresponds to exactly one pair $v'$, $w'$, and conversely. For brevity put $z=\frac{1}{\zeta^4}$, with $\zeta$ positive. The stated condition is readily satisfied by the linear equations
\[v'=\left(v+\frac{\alpha}{\varDelta}\right)\zeta,\quad w'=\left(w+\frac{\gamma}{\varDelta}\right)\zeta,\]
because, with $\zeta$ real and $v$, $w$ denoting indeterminate complex integers, each of $v'$ and $w'$ is a complex number whose two components are general terms of real arithmetic progressions with common difference $\zeta$. With these expressions, formulas (1), which we are to substitute in conditions (3) and (4), become
\[x=\frac{v'\varDelta}{\zeta},\quad y=\frac{w'\varDelta}{\zeta}.\]
If we make this substitution and then multiply inequalities (3) and (4) by $\frac{\zeta^2}{N(\varDelta)}$ and $\frac{\zeta^4}{N(\varDelta^2)}$ respectively, we obtain%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{625}{XXXII}{605}\DHead{605}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}}%
\Folio{L0625}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0625}{605}}%
the simpler system
\begin{equation*}
\left\{\begin{aligned}
&N(av'+(b-\sqrt{D})w')<N(av'+(b+\sqrt{D})w')\leqq\sigma^2N(av'+(b-\sqrt{D})w'),\\
&N(av'+(b+\sqrt{D})w')N(av'+(b-\sqrt{D})w')\leqq N\left(\frac{a}{\varDelta^2}\right),
\end{aligned}\right.\tag*{(5)}
\end{equation*}
so that the required number $Z$ is now the number of pairs $v'$, $w'$ satisfying these last inequalities, with $v'$ and $w'$ having the meanings given above.

We must now replace the complex numbers in these inequalities by their real components. For this purpose set
\begin{equation*}
v'=x+x'i,\quad w'=y+y'i,\tag*{(6)}
\end{equation*}
where the four real quantities $x$, $x'$, $y$, $y'$ are the general terms of four arithmetic progressions that extend indefinitely in both directions and have the common difference $\zeta$. Also put
\begin{equation*}
a=\alpha+\alpha'i,\quad b=\beta+\beta'i,\quad \sqrt{D}=\delta+\delta'i,\tag*{(7)}
\end{equation*}
with $\alpha$, $\alpha'$, $\beta$, $\beta'$, $\delta$, $\delta'$ real constants, and finally set, for brevity,
\begin{equation*}
\left\{\begin{alignedat}{3}
p&=\alpha x-\alpha'x',&\quad q&=\beta y-\beta'y',&\quad r&=\delta y-\delta'y',\\
p'&=\alpha'x+\alpha x',&\quad q'&=\beta'y+\beta y',&\quad r'&=\delta'y+\delta y'.
\end{alignedat}\right.\tag*{(8)}
\end{equation*}
On substituting expressions (6) and (7), inequalities (5) take the form
\begin{equation*}
\left\{\begin{aligned}
&(p+q-r)^2+(p'+q'-r')^2<(p+q+r)^2+(p'+q'+r')^2\\
&\qquad\qquad\qquad\qquad\leqq\sigma^2((p+q-r)^2+(p'+q'-r')^2),\\
&((p+q+r)^2+(p'+q'+r')^2)((p+q-r)^2+(p'+q'-r')^2)\leqq N\left(\frac{a}{\varDelta^2}\right).
\end{aligned}\right.\tag*{(9)}
\end{equation*}

It is now easy to see that the integer $Z$, when the variable $\zeta$ of which it is a function becomes infinitely small, depends on the following integral
\begin{equation*}
\int\!\int\!\int\!\int dx\,dx'\,dy\,dy'=A,\tag*{(10)}
\end{equation*}
in which the differentials $dx$, $dx'$, $dy$, $dy'$ are taken as positive, and which extends over all values of the variables $x$, $x'$, $y$, $y'$ compatible with conditions (9). Indeed, if the four differentials in the preceding integral are treated as constants equal to $\zeta$, all elements of the integral have the common value $\zeta^4$. The integral is therefore the product of $\zeta^4$ and the number of combinations $x$, $x'$, $y$, $y'$ satisfying conditions (9), with the variables assumed%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{626}{XXXII}{606}\DHead{606}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}}%
\Folio{L0626}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0626}{606}}%
to increase by the constant difference $\zeta$. Since this number is precisely the integer $Z$, we have, for an infinitely small value of $\zeta$,
\[Z\zeta^4=A,\]
or equivalently
\begin{equation*}
Z=Az,\tag*{(11)}
\end{equation*}
where $z$ is assumed infinite. It is also easy to see that as the ratio of the two sides of the last equation tends to the limit 1, their difference grows less rapidly than a power of $z$ whose fixed exponent is ever so slightly greater than $\frac{3}{4}$, or more generally than $\frac{m-1}{m}$ if the integral is of order $m$\DMark{*)}\PrintNote{L0626-1}{606}{\DMark{*)}\, The principle used in the text is evident from the very notion of a multiple integral as a sum of infinitely small elements when, as here, the variables are bounded on the domain of integration. We should add that if the latter condition were dropped while the integral itself remained finite, applying the same principle could give entirely erroneous results. The reason is easy to see, and one can verify it by considering, for example, a double integral representing a finite area bounded by a curve and its asymptote. That the variables $x$, $x'$, $y$, $y'$ are bounded here follows directly from conditions (9).}.

It thus remains to find the value $A$ of integral (10). We could use a single substitution, but several successive substitutions simplify the calculation considerably. Since the order of integrations is arbitrary, we may carry out the integrations with respect to $x$ and $x'$ first. We may then replace the variables $x$ and $x'$ by new variables $t$ and $t'$ related to them by equations involving $y$ and $y'$, provided that we treat $y$ and $y'$ as constants in those equations. Let
\[t=p+q,\quad t'=p'+q',\]
with $p$, $q$, $p'$, $q'$ denoting the linear expressions (8). Applying the usual formula for transforming double integrals, we find that the product $dx\,dx'$ must be replaced by
\[\frac{1}{\alpha^2+\alpha'^2}\,dt\,dt'=\frac{1}{N(a)}\,dt\,dt'.\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{627}{XXXII}{607}\DHead{607}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}}%
\Folio{L0627}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0627}{607}}%
Substituting this last expression in the integral and the new variables in conditions (9), which specify the domain of integration, gives
\begin{gather*}
\int\!\int\!\int\!\int dt\,dt'\,dy\,dy'=AN(a),\\
(t-r)^2+(t'-r')^2<(t+r)^2+(t'+r')^2<\sigma^2((t-r)^2+(t'-r')^2),\\
((t+r)^2+(t'+r')^2)((t-r)^2+(t'-r')^2)<N\left(\frac{a}{\varDelta^2}\right),
\end{gather*}
where we have dropped the equality signs accompanying the inequality signs, since the conditions now concern continuous variables. Next keep $t$ and $t'$ constant and in turn replace the variables $y$ and $y'$ by new variables $r$ and $r'$, related to $y$ and $y'$ by the last two formulas in (8). The integral becomes
\[\int\!\int\!\int\!\int dt\,dt'\,dr\,dr'=AN(a\sqrt{D}),\]
with its domain still given by the conditions just written. Now arrange the four variables in two groups, $t$, $r$ and $t'$, $r'$, and replace them respectively by the new groups $x$, $x'$ and $y$, $y'$, related to the preceding ones by the equations
\[x=t-r,\quad x'=t+r;\quad y=t'-r',\quad y'=t'+r',\]
by which $\frac{1}{2}dx\,dx'$, $\frac{1}{2}dy\,dy'$ replace $dt\,dr$, $dt'\,dr'$ respectively. The integral and its conditions thus become
\begin{gather*}
\int\!\int\!\int\!\int dx\,dy\,dx'\,dy'=4AN(a\sqrt{D}),\\
x^2+y^2<x'^2+y'^2<\sigma^2(x^2+y^2),\quad (x^2+y^2)(x'^2+y'^2)<N\left(\frac{a}{\varDelta^2}\right).
\end{gather*}
Now replace the variables in each of the groups $x$, $y$ and $x'$, $y'$ by polar coordinates, setting
\[x=\varrho\cos\theta,\quad y=\varrho\sin\theta;\quad x'=\varrho'\cos\theta',\quad y'=\varrho'\sin\theta',\]
Besides the restrictions on the new variables imposed by the preceding inequalities, it is important to take $\varrho$ positive and $\theta$ between 0 and $2\pi$, so that a single pair $x$, $y$ does not correspond to more than one pair $\varrho$, $\theta$. The same restrictions apply to $\varrho'$, $\theta'$. Introducing%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{628}{XXXII}{608}\DHead{608}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}}%
\Folio{L0628}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0628}{608}}%
these new variables gives
\[\int\!\int\!\int\!\int\varrho\varrho'\,d\varrho\,d\varrho'\,d\theta\,d\theta'=4AN(a\sqrt{D}),\quad \varrho^2<\varrho'^2<\sigma^2\varrho^2,\quad \varrho^2\varrho'^2<N\left(\frac{a}{\varDelta^2}\right).\]
Since the inequalities do not involve the variables $\theta$ and $\theta'$, their integrations run from 0 to $2\pi$. Carrying out these two integrations and replacing $\varrho^2$, $\varrho'^2$ by $\varrho$, $\varrho'$ respectively, with these new variables taken as positive, gives
\[\int\!\int d\varrho\,d\varrho'=\frac{4}{\pi^2}AN(a\sqrt{D}),\quad \varrho<\varrho'<\sigma^2\varrho,\quad \varrho\varrho'<N\left(\frac{a}{\varDelta^2}\right).\]
Now keep $\varrho$ constant and replace $\varrho'$ by a new variable $\nu$ determined by the equation $\varrho'=\nu\varrho$. By the foregoing this variable is positive, and we obtain first
\[\int\!\int\varrho\,d\varrho\,d\nu=\frac{4}{\pi^2}AN(a\sqrt{D}),\quad 1<\nu<\sigma^2,\quad \varrho^2<\frac{1}{\nu}N\left(\frac{a}{\varDelta^2}\right),\]
and then integrate with respect to $\varrho$ from $\varrho^2=0$ to $\varrho^2=\frac{1}{\nu}N\left(\frac{a}{\varDelta^2}\right)$, which gives
\[\int\frac{d\nu}{\nu}=\frac{8}{\pi^2}AN(\varDelta^2\sqrt{D}),\quad 1<\nu<\sigma^2,\]
from which we finally conclude that
\[A=\frac{\pi^2\log\sigma}{4N(\varDelta^2\sqrt{D})}.\]

Once the coefficient $A$ in equation (11) has been found, it is easy to determine what becomes of the partial sum (2) as the exponent $s$ tends to one, or equivalently when the positive variable $\varrho$, related to $s$ by the equation $s=1+\varrho$, is taken to be infinitely small. Indeed, the function $Z$ counts how often in the sum in question the expression $N(ax^2+2bxy+cy^2)$ takes a value at most $z$, and is such that the two ratios
\[\frac{Z}{Az},\quad\frac{Z-Az}{z^\gamma},\]
where $\gamma$ denotes a constant greater than $\frac{3}{4}$, tend respectively to one and zero as $z$ grows beyond every given bound. We conclude at once from the%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{629}{XXXII}{609}\DHead{609}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}\DSig{G. Lejeune Dirichlet’s Works.}{77}}%
\Folio{L0629}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0629}{609}}%
lemma proved in \S. 1 of the memoir already cited several times\DMark{\textsuperscript{1})}\PrintNote{L0629-2}{609}{\DMark{\textsuperscript{1})}\, pp. 415 and 416 of this edition of G. Lejeune Dirichlet’s Works.\qquad K.} that for an infinitely small value of $\varrho$ the sum (2) takes the very simple form
\[
\frac{A}{\varrho}=\frac{\pi^2\log\sigma}{4N(\varDelta^2\sqrt{D})}\,\frac{1}{\varrho}\DMark{*)}.
\]\PrintNote{L0629-1}{609}{\DMark{*)}\, Both properties just used follow directly from the preceding considerations, but it may be worth pointing out that the first alone suffices for the conclusion just stated. This follows from a remark already made in the preceding memoir, to the effect that the lemma in question holds more generally than was needed at the place cited. Indeed, it is easy to see that this lemma requires only one condition, namely that the function denoted by $f(t)$ in its statement satisfy $\frac{f(t)}{t}=c$ when $t$ takes an infinite value. A slight and readily apparent modification of the proof given in the preceding memoir suffices to verify this.}
This expression is common to all the partial sums and even to all the total sums of which they form part, since it depends only on the determinant $D$ common to all the quadratic forms on the right-hand side of equation (9) in \S. 17. It is enough to multiply the expression by the number $N(\varDelta)\psi(\varDelta)$ of partial sums in each total sum and by the number of forms in a complete system for determinant $D$. The right-hand side for infinitely small $\varrho$ is therefore
\begin{equation*}\tag*{(12)}
H\,\frac{\pi^2\psi(\varDelta)\log\sigma}{4N(\varDelta\sqrt{D})}\,\frac{1}{\varrho},
\end{equation*}
where $H$ denotes the number of classes for determinant $D$.

II. We must now consider the left-hand side of the equation just cited. It can be written as
\[
4\Dsum\frac{1}{(N(n))^s}\cdot2\Dsum\Dsqleg{D}{n}\frac{1}{(N(n))^s},
\]
so we shall first consider the first of these two factors. Since the sum in question ranges over all integers $n$ that are relatively prime to $\varDelta$ and are also primary, we may disregard the latter condition if we also omit the factor 4. The values of $n$ can be arranged in systems of the form%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{630}{XXXII}{610}\DHead{610}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}}%
\Folio{L0630}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0630}{610}}%
$n=v\varDelta+\alpha$, where $v$ and $\alpha$ are complex integers. The former is indeterminate, and the latter is fixed for each system and takes in turn each term relatively prime to $\varDelta$ in a system of residues modulo $\varDelta$. Consider the partial sum corresponding to any one of these terms, which is
\[
\Dsum\frac{1}{(N(v\varDelta+\alpha))^{1+\varrho}}.
\]
To find its value, let $z$ be a positive variable and $Z$ the discontinuous function of $z$ that counts the integers $v$ for which
\[
N(v\varDelta+\alpha)\leqq z.
\]
If, for brevity, we put $z=\frac{1}{\zeta^2}$ with $\zeta$ positive and replace $v$ by a new indeterminate $v'$ such that
\[
v'=\left(v+\frac{\alpha}{\varDelta}\right)\zeta,
\]
the preceding inequality becomes
\[
N(v')\leqq\frac{1}{N(\varDelta)},
\]
and $Z$ now counts the values of $v'$ satisfying this condition. If we put $v'=x+x'i$, then $x$ and $x'$ are evidently the general terms of two sequences with constant first difference $\zeta$. It follows as above that for an infinite value of $z$ we have $Z=Bz$, where $B$ denotes the integral
\[
\int\!\int dx\,dx',\quad x^2+x'^2<\frac{1}{N(\varDelta)}.
\]
This integral is plainly $\frac{\pi}{N(\varDelta)}$. The lemma already used in the preceding part of this section therefore shows that the partial sum under consideration reduces simply to $\frac{\pi}{N(\varDelta)}\frac{1}{\varrho}$ as the variable $\varrho$ becomes smaller than any given positive quantity. Hence
\begin{equation*}\tag*{(13)}
4\Dsum\frac{1}{(N(n))^{1+\varrho}}=\frac{\pi\psi(\varDelta)}{N(\varDelta)}\,\frac{1}{\varrho},
\end{equation*}
where the summation, as in equation (9) in \S. 17, extends over all integers $n$ that are relatively prime to $\varDelta$ and are also primary.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{631}{XXXII}{611}\DHead{611}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}\DSig{}{77\textsuperscript{*}}}%
\Folio{L0631}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0631}{611}}%
III. To put the second of the two sums recalled at the beginning of the preceding part into a form suited to our purpose, we must distinguish several cases for the determinant $D$. Combining all pairs of equal prime factors of $D$ into one square, we can always put this integer in the form
\begin{equation*}\tag*{(14)}
D=\chi QV^2,
\end{equation*}
with $\chi$ taking one of the four values
\begin{equation*}\tag*{(15)}
\chi=1,\quad\chi=i,\quad\chi=1+i,\quad\chi=i(1+i),
\end{equation*}
and with $Q$ or $-Q$ a product of distinct odd primary prime factors. We allow the case $Q=\pm1$, which can occur only if the equality $\chi=1$ does not hold, since square determinants are always excluded. For any given determinant, the integers $\chi$, $Q$, $V$ so defined are completely determined, up to simultaneous replacement of $Q$, $V^2$ by $-Q$, $(Vi)^2$.

We now transform the expression $\Dsqleg{D}{n}$ by means of equations ($e$) and ($f$) of \S. 8. The cited equations give at once
\[
\Dsqleg{D}{n}=\Dsqleg{\chi QV^2}{n}=\Dsqleg{\chi}{n}\Dsqleg{Q}{n}=\Dsqleg{\chi}{n}\Dsqleg{n}{Q}.
\]
To transform the factor $\Dsqleg{\chi}{n}$, we must introduce explicitly the two real integers contained in $n$. Let $n=\lambda+\nu i$, with $\lambda$ and $\nu$ respectively of the forms $4k+1$, $2k$. For the four cases distinguished in (15), the first two of equations ($f$) give
\begin{gather*}
\Dsqleg{\chi}{n}=1,\quad\Dsqleg{\chi}{n}=(-1)^{\frac{1}{4}(\lambda^2+\nu^2-1)},\\
\Dsqleg{\chi}{n}=(-1)^{\frac{1}{8}((\lambda+\nu)^2-1)},\quad\Dsqleg{\chi}{n}=(-1)^{\frac{1}{4}(\lambda^2+\nu^2-1)+\frac{1}{8}((\lambda+\nu)^2-1)}.
\end{gather*}
To combine these four expressions into one formula, we set $\delta=\pm1$, $\varepsilon=\pm1$, with the signs chosen according to the four cases for $\chi$ in equations (15), as follows
\begin{equation*}\tag*{(16)}
\delta=1,\quad\varepsilon=1;\quad\delta=-1,\quad\varepsilon=1;\quad\delta=1,\quad\varepsilon=-1;\quad\delta=-1,\quad\varepsilon=-1.
\end{equation*}
With this convention we have in all cases
\[
\Dsqleg{\chi}{n}=\delta^{\frac{1}{4}(\lambda^2+\nu^2-1)}\,\varepsilon^{\frac{1}{8}((\lambda+\nu)^2-1)}.
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{632}{XXXII}{612}\DHead{612}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}}%
\Folio{L0632}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0632}{612}}%
\noindent With this last expression and those already obtained, the factor on the left-hand side of equation (9) in \S. 17 that we wished to transform takes the form
\begin{equation*}\tag*{(17)}
2\Dsum\Dsqleg{D}{n}\frac{1}{(N(n))^{1+\varrho}}=2\Dsum\delta^{\frac{1}{4}(\lambda^2+\nu^2-1)}\,\varepsilon^{\frac{1}{8}((\lambda+\nu)^2-1)}\Dsqleg{\lambda+\nu i}{Q}\frac{1}{(\lambda^2+\nu^2)^{1+\varrho}}.
\end{equation*}

IV. If we substitute expressions (12), (13) and (17) in the cited equation and cancel the factor $\frac{1}{\varrho}$ along with the other factors common to the two sides, the equation becomes
\begin{equation*}\tag*{(18)}
H=\frac{8N(\sqrt{D})}{\pi\log\sigma}\Dsum\delta^{\frac{1}{4}(\lambda^2+\nu^2-1)}\,\varepsilon^{\frac{1}{8}((\lambda+\nu)^2-1)}\Dsqleg{\lambda+\nu i}{Q}\frac{1}{(\lambda^2+\nu^2)^{1+\varrho}}.
\end{equation*}
This is the double infinite series that gives the number of classes for any nonsquare determinant $D$. We have kept the infinitely small quantity $\varrho$, which is to be set equal to zero only after fixing the order of terms in the double sum so that the resulting sum really is the limit of the sum for an infinitely small value of the positive variable $\varrho$. The meanings of the letters in the equation were fixed above. Recall that the double summation must extend over all pairs of real integers $\lambda$ and $\nu$ respectively of the forms $4k+1$, $2k$, for which the corresponding complex integer $\lambda+\nu i$ is relatively prime to $D$.

To carry out the double summation, first transform the factor $\Dsqleg{\lambda+\nu i}{Q}$ by equation ($h$) of \S. 8 and then replace the symbols thereby introduced by a finite series of sines or cosines, using the well-known formulas due to Mr. \textsc{Gauss}. After these two substitutions, one of the two summations can be performed by means of a trigonometric series whose sum was given by \textsc{Euler}. The double infinite series then reduces to a single series, which breaks up into several partial series of the type in which \textsc{Abel} and Mr. \textsc{Jacobi} expanded the trigonometric functions of the amplitude of an elliptic function of the first kind. With the aid of the formulas by which these illustrious mathematicians have enriched analysis, the summation itself presents no real difficulty and requires little space. The same cannot be said of the discussion needed to establish the true nature of%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{633}{XXXII}{613}\DHead{613}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}}%
\Folio{L0633}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0633}{613}}%
the resulting expression. This expression depends on dividing the complete elliptic function of the first kind into equal parts in the case where the modulus is $\sqrt{\frac{1}{2}}$ and the number of equal parts is a complex integer. The theory of the algebraic equations arising from such a division has so far only been sketched\DMark{*)}\PrintNote{L0633-1}{613}{\DMark{*)}\, See a memoir by \textsc{Abel} in \textsc{Crelle}’s Journal, vol. III, p. 160\DMark{\textsuperscript{1})}.}\PrintNote{L0633-2}{613}{\DMark{\textsuperscript{1})}\, Oeuvres complètes de N. H. Abel, 1839 edition, vol. I, p. 221, and 1881 edition, vol. I, p. 352.\qquad K.}. We would therefore need to go into new developments far beyond the limits imposed on this first part of our work. As already announced, we shall accordingly reserve these details for the second part and finish the first by examining the two special cases mentioned in the introduction to this memoir.

\par\Needspace{9\baselineskip}%
\begin{center}
\textls{Examination of two special cases.}\\
\S. 19.
\end{center}

The cases to be considered are those in which the determinant $D$ is a real integer or the product of such an integer by $i$. By equation (18) of the preceding section, two opposite determinants clearly give the same number of classes. Thus we may always take the integer just mentioned to be positive.

I. Let $D$ first be a positive nonsquare integer, and let $S^2$ be the largest real square dividing $D$. Then we have one of the two cases
\begin{equation*}\tag*{(1)}
D=PS^2,\quad D=2PS^2,
\end{equation*}
where $P$ is a product of distinct positive odd primes, possibly reducing to one in the second case. If we treat $P$ as a complex integer, either this integer or its opposite is primary and has only distinct prime factors. We need only write the second of equations (1) as $D=iP((1-i)S)^2$ to see that equations (14), (15) and (16) of \S. 18, which refer to an arbitrary determinant, give in this particular case $Q=P$, $\varepsilon=1$, $\delta=\pm1$. We choose the upper or lower sign in the last equation according as $D$ falls under the first or the second case in (1). Substituting%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{634}{XXXII}{614}\DHead{614}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}}%
\Folio{L0634}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0634}{614}}%
these values into the general expression for $H$, replacing at the same time $\sigma$ by its value from formula (3) in \S.~14 and $\Dsqleg{\lambda+\nu i}{P}$ by the equivalent expression given by the first of equations ($g$) in \S.~8, gives
\begin{equation*}\tag*{(2)}
H=\frac{8D}{\pi\varkappa\log(\tau+\upsilon\sqrt{D})}\Dsum\delta^{\frac{1}{4}(\lambda^2+\nu^2-1)}\Dleg{\lambda^2+\nu^2}{P}\frac{1}{(\lambda^2+\nu^2)^{1+\varrho}},
\end{equation*}
This eliminates the complex integer $\lambda+\nu i$ from the double sum, leaving only its norm $\lambda^2+\nu^2$. The integer may seem to enter implicitly because $\lambda+\nu i$ must be relatively prime to $D$. But since the latter integer is real, this condition amounts to requiring $D$ and $\lambda^2+\nu^2$ to be relatively prime.

II. Next consider a determinant of the form $D=D'i$, where $D'$ is a positive integer such that $2D'$ is not a square, since otherwise $D$ would itself be a square. Let $S'^2$ be the largest real square dividing $2D'$. Then we have one or the other of the equations
\begin{equation*}\tag*{(3)}
2D'=P'S'^2,\quad 2D'=2P'S'^2,
\end{equation*}
in which $P'$ is a product of distinct positive odd primes, and $S'$ is even in the first equation. These equations give respectively
\[D=P'((1+i)\tfrac{1}{2}S')^2,\qquad D=P'iS'^2,\]
which, on comparison with the cited equations in \S.~18, give $Q=P'$, $\varepsilon=1$, $\delta=\pm1$. The upper or lower sign is chosen according as $2D'$ falls under the first or the second case in (3). Using these values and transformations analogous to those in the preceding part, we obtain
\begin{equation*}\tag*{(4)}
H=\frac{8D'}{\pi\varkappa\log(\tau+\upsilon\sqrt{2D'})}\Dsum\delta^{\frac{1}{4}(\lambda^2+\nu^2-1)}\Dleg{\lambda^2+\nu^2}{P'}\frac{1}{(\lambda^2+\nu^2)^{1+\varrho}},
\end{equation*}
where $\varkappa$, $\tau$, $\upsilon$ have the same meaning as in equation (4) of \S.~14, and the double summation extends over all pairs of real integers $\lambda$, $\nu$ respectively of the forms $4k+1$, $2k$, for which $\lambda^2+\nu^2$ is relatively prime to $D'$.

III. We shall now show that each of the double sums (2) and (4) can be replaced by a product of two single series. The%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{635}{XXXII}{615}\DHead{615}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}}%
\Folio{L0635}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0635}{615}}%
transformation to be made is a very special application of certain general equations used in the preceding memoir (\S.~6, V.)\DMark{\textsuperscript{1})}\PrintNote{L0635-1}{615}{\DMark{\textsuperscript{1})}\, p. 456 of this edition of G. Lejeune Dirichlet’s Works.\qquad K.}. To bring out the underlying principle more clearly, we prefer to relate it to a very simple arithmetical theorem that admits an elementary proof. The theorem is as follows.

“Let $m$ be a given positive odd integer. Then the number of solutions of the equation $m=x^2+y^2$, where $x$ and $y$ are indeterminate real integers, is four times the excess of the number of (positive) divisors of $m$ of the form $4k+1$ over the number of those of the form $4k+3$.”\,\DMark{*)}\PrintNote{L0635-2}{615}{\DMark{*)}\, For the proof of this theorem, which is due to Mr. \textsc{Jacobi}, see vol. XII of \textsc{Crelle}’s Journal, p. 167, or the cited memoir, \S.~7.\DMark{\textsuperscript{2})}}\PrintNote{L0635-3}{615}{\DMark{\textsuperscript{2})}\, p. 463 of this edition of G. Lejeune Dirichlet’s Works.\qquad K.}

Since one of the integers $x$ and $y$ satisfying the preceding equation is always even and the other odd, requiring the second, for example, to be even halves the number of solutions. If we further require $x$, taken with its sign, to have the form $4k+1$, the number of solutions is halved again and is simply the excess specified in the theorem. Indeed, to every value of $y$ there correspond two opposite values of $x$, one of the form $4k+1$ and the other of the form $4k+3$. This result gives the general equation
\[\Dsum F(x^2+y^2)=\Dsum(-1)^{\frac{1}{2}(n-1)}F(nn'),\]
in which the double summation on the left-hand side extends over all positive or negative integers $x$ and $y$ respectively of the forms $4k+1$, $2k$, while that on the right-hand side is taken over all positive odd integers $n$ and $n'$. It is also clear from the way this equation holds that it continues to hold if we further require $x^2+y^2$ to be relatively prime to a given real integer $K$, and likewise for the product $nn'$. These additional conditions remove the same terms from both sides. With these restrictions, the indeterminates $x$ and $y$ have the same meaning%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{636}{XXXII}{616}\DHead{616}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}}%
\Folio{L0636}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0636}{616}}%
as the indeterminates denoted by $\lambda$ and $\nu$ in sums (2) and (4) on taking $K=D$ or $K=D'$ respectively, while both $n$ and $n'$ must be taken relatively prime to $D$ in the first sum and to $D'$ in the second. Now in both sums (2) and (4) replace the exponent of $\delta$ by the product
\[\tfrac{1}{4}(\lambda^2+\nu^2-1)\cdot\tfrac{1}{2}(\lambda^2+\nu^2+1)=\tfrac{1}{8}((\lambda^2+\nu^2)^2-1),\]
which is permissible since the factor introduced is odd. It is enough to take the arbitrary function $F(z)$ in the form
\[\delta^{\frac{1}{8}(z^2-1)}\Dleg{z}{P}\frac{1}{z^{1+\varrho}},\]
to conclude from the equation in question that the double sum (2) is equal to
\[\Dsum(-1)^{\frac{1}{2}(n-1)}\,\delta^{\frac{1}{8}((nn')^2-1)}\Dleg{nn'}{P}\frac{1}{(nn')^{1+\varrho}},\]
where the sign $\Dsum$ refers to all positive integers $n$ and $n'$ that are odd and relatively prime to $D$. The exponent of $\delta$ has the same parity as $\frac{1}{8}(n^2-1)+\frac{1}{8}(n'^2-1)$, as we have already observed in \S.~8, so we may replace it by the latter. This substitution turns the general term of the preceding sum into a product of two factors, each involving just one of the integers $n$ and $n'$. Thus the sum itself takes the form of a product of two single series. Substituting this product in equation (2) gives
\begin{equation*}\tag*{($2'$)}
H=\frac{8D}{\pi\varkappa\log(\tau+\upsilon\sqrt{D})}\Dsum\delta^{\frac{1}{8}(n^2-1)}\Dleg{n}{P}\frac{1}{n}\cdot\Dsum(-1)^{\frac{1}{2}(n-1)}\delta^{\frac{1}{8}(n^2-1)}\Dleg{n}{P}\frac{1}{n},
\end{equation*}
where each summation extends over all positive integers $n$ that are odd and relatively prime to $D$. For simplicity we have replaced $n'$ by $n$. This is permissible because the two letters have the same meaning and no longer occur in the same summation. We have also set the infinitely small variable $\varrho$ equal to zero. The preceding sums are in fact the limits of the sums in which $\varrho$ would have been retained, provided that in these sums the integers $n$ are taken in increasing order. This can readily be verified and was moreover proved in establishing the results we shall recall in the next part.%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{637}{XXXII}{617}\DHead{617}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}\DSig{G. Lejeune Dirichlet’s Works.}{78}}%
\Folio{L0637}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0637}{617}}%
Subjecting equation (4) to the same transformations gives
\begin{equation*}\tag*{($4'$)}
H=\frac{8D'}{\pi\varkappa\log(\tau+\upsilon\sqrt{2D'})}\Dsum\delta^{\frac{1}{8}(n^2-1)}\Dleg{n}{P'}\frac{1}{n}\cdot\Dsum(-1)^{\frac{1}{2}(n-1)}\delta^{\frac{1}{8}(n^2-1)}\Dleg{n}{P'}\frac{1}{n}.
\end{equation*}

IV. We must now recall the results for quadratic forms with real coefficients in order to compare them with those just established. We choose the notation to facilitate the comparison. The preceding memoir (\S.~6, eq.~23)\DMark{\textsuperscript{1})}\PrintNote{L0637-1}{617}{\DMark{\textsuperscript{1})}\, p. 456 of this edition of G. Lejeune Dirichlet’s Works.\qquad\DMark{\textsuperscript{2})}\,p. 451 of this edition of G. Lejeune Dirichlet’s Works.\quad K} shows that for a positive nonsquare determinant $D$ the number of classes, which we shall denote by $h_1$, is given by the equation
\begin{equation*}\tag*{(5)}
h_1=\frac{2\sqrt{D}}{\log(\tau+\upsilon\sqrt{D})}\Dsum\theta^{\frac{1}{2}(n-1)}\,\delta^{\frac{1}{8}(n^2-1)}\Dleg{n}{P}\frac{1}{n}.
\end{equation*}
Here $\tau$, $\upsilon$, $\delta$, $P$ and $n$ have the same meanings as in the preceding equations (1), (2) and ($2'$), and the summation has the same range as in the last of these equations. The letter $\theta$ denotes positive or negative unity according as $P$ is of the form $4k+1$ or $4k+3$. If we next take the opposite determinant $-D$ and denote the number of classes for it by $h_2$, equation (19)\DMark{\textsuperscript{2})} of the section already cited gives
\begin{equation*}\tag*{(6)}
h_2=\frac{2\sqrt{D}}{\pi}\Dsum(-\theta)^{\frac{1}{2}(n-1)}\,\delta^{\frac{1}{8}(n^2-1)}\Dleg{n}{P}\frac{1}{n},
\end{equation*}
with all letters and the range of summation retaining their meanings. Since $\theta$ is always of the form $\pm1$, the two series in equations (5) and (6) are the same as those in equation ($2'$). Dividing this last equation by the product of the other two, (5) and (6), gives the simple result
\[H=\frac{2}{\varkappa}h_1h_2.\]
The other case, of a determinant of the form $D'i$, leads to an analogous result. To obtain it, we need only replace equations (5) and (6) in the preceding argument by those expressing the numbers $h_1$ and $h_2$ of classes%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{638}{XXXII}{618}\DHead{618}{\footnotesize ON QUADRATIC FORMS WITH COMPLEX COEFFICIENTS AND INDETERMINATES.}}%
\Folio{L0638}{Volume I\enspace / \enspace XXXII}{contents-b}{\PrintNumber{L0638}{618}}%
of real forms for the determinants $2D'$ and $-2D'$. We then find
\[H=\frac{1}{\varkappa}h_1h_2.\]
We thus have the following two remarkable theorems.

“Let $D$ be a positive nonsquare integer and let $H$ be the number of classes into which the forms with complex coefficients and determinant $D$ are divided. Let $h_1$ and $h_2$ be the numbers of classes of forms with real coefficients for the respective determinants $D$ and $-D$. In all these forms assume that the outer coefficients and twice the middle coefficient have no common nonunit divisor. Then we always have
\[H=2h_1h_2\quad\text{or}\quad H=h_1h_2,\]
according as the indeterminate equation $t^2-Du^2=-1$ admits solutions in real integers or not.”

“Let $D$ be a positive integer whose double is not a square, and suppose that the letters $H$, $h_1$, $h_2$, retaining meanings analogous to those in the preceding statement, now refer to the determinants $Di$, $2D$, $-2D$. Then
\[H=h_1h_2\quad\text{or}\quad 2H=h_1h_2,\]
according as the equation $t^2-2Du^2=-1$ admits solutions in real integers or not.”\,\DMark{*)}\PrintNote{L0638-1}{618}{\DMark{*)}\, These statements tacitly follow the usual convention that for a negative determinant one admits only real forms whose outer coefficients are positive. Without this convention, the number $h_2$ would be twice the value we assign to it, and both statements would have to be modified accordingly.}

Although the preceding theorems involve only integers, they appear difficult to establish by purely arithmetical reasoning. The mixed method we have just used draws in part on quantities varying by imperceptible degrees and has led to these theorems in the most natural way, almost without effort.
\DRule%
\par\endgroup%
\Needspace{.49\textheight}\bigskip%
\DMarkPage{L0639}{XXXIII. Theory of numbers}%
\begingroup%
\PrintInfo{\DPage{639}{XXXIII}{619}\DHead{}{}\DSig{}{78\textsuperscript{*}}}%
\PrintInfo{\DPage{640}{XXXIII}{620}\DHead{}{}}%
\Folio{L0639}{Volume I\enspace / \enspace XXXIII}{contents-b}{\PrintNumber{L0639}{619}--\PrintNumber{L0640}{620}}%
\begin{center}
{\Large ON NUMBER THEORY.}

\smallskip

{\small BY}

\smallskip

G. LEJEUNE DIRICHLET.
\end{center}

\DBand{Comptes rendus hebdomadaires des séances de l’Académie des Sciences, vol. X, p. 285---288.}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{641}{XXXIII}{621}\DHead{}{}}%
\Folio{L0641}{Volume I\enspace / \enspace XXXIII}{contents-b}{\PrintNumber{L0641}{621}}%
\begin{center}
{\large ON NUMBER THEORY.}

[Extract from a letter to Mr. \textsc{Liouville}.]
\end{center}

\DRule

On seeing in your journal the elegant translation that Mr. \textsc{Terquem} kindly made of my \textit{Mémoire sur la progression arithmétique}\DMark{*)}\PrintNote{L0641-1}{621}{\DMark{*)}\, Vol. IV of \textsc{Liouville}’s Journal, p. 393\DMark{\textsuperscript{1})}.}\PrintNote{L0641-2}{621}{\DMark{\textsuperscript{1})}\, Vol.~II of this edition of G. Lejeune Dirichlet’s Works.\qquad K.}, I was led to extend the same analysis to quadratic forms. Combining this analysis with the ingenious considerations developed by Mr. \textsc{Gauss} in the last articles of his fifth section, one can prove that every quadratic form contains infinitely many primes and that among them there are primes of any linear form compatible with the given quadratic form.

I have also devoted much of my time lately to extending the theorems for ordinary real integers to quadratic forms with complex coefficients and indeterminates, that is, of the form $t+u\sqrt{-1}$. In particular, if we seek the number of distinct quadratic forms for a given determinant in this setting, we reach the rather remarkable result that this number depends on the division of the lemniscate, just as the corresponding number for real forms of positive determinant is related to the division of the circle. What has pleased me most in this work is the use it makes of geometric considerations, especially the theory of perspective properties of figures. With this aid, a problem that at first appears extremely complicated from a purely analytical point of view becomes almost as simple as when the determinants are real.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{642}{XXXIII}{622}\DHead{622}{\footnotesize ON NUMBER THEORY.}}%
\Folio{L0642}{Volume I\enspace / \enspace XXXIII}{contents-b}{\PrintNumber{L0642}{622}}%
The investigations whose subject I have just described to you have led me to a theorem remarkable for its simplicity and of some apparent importance for the theory of indeterminate equations of degree higher than the second, a subject as yet little studied. The theorem is as follows.

“If the equation
\begin{equation*}
\tag*{(1)}
s^n+a s^{n-1}+\Dcdots{3}+gs+h=0,
\end{equation*}
with integer coefficients has no rational factor, and if among its roots
\[
\alpha,\ \beta,\quad\Ddots{3},\quad\omega
\]
there is at least one real root, then I say that the indeterminate equation
\begin{equation*}
\tag*{(2)}
F(x,\ y,\ \Ddots{3},\ z)=\varphi(\alpha)\varphi(\beta)\Ddots{3}\varphi(\omega)=1,
\end{equation*}
where for brevity we have put
\[
\varphi(\alpha)=x+\alpha y+\Dcdots{3}+\alpha^{n-1}z,
\]
always has infinitely many integer solutions.”

To establish this theorem, we must first show that there is at least one integer $m$ such that the equation
\begin{equation*}
\tag*{(3)}
F(x,\ y,\ \Ddots{3},\ z)=m
\end{equation*}
has infinitely many solutions. This can be done in several ways. For the second degree, where the result is already known, it follows immediately from the properties of continued fractions.

Since equation (3) has infinitely many solutions, there are two for which
\[
F(x,\ y,\ \Ddots{3},\ z)=m,\qquad F(x',\ y',\ \Ddots{3},\ z')=m,
\]
and at the same time
\begin{equation*}
\tag*{(4)}
x\equiv x',\ \ y\equiv y',\ \ \Ddots{3},\ \ z\equiv z'\Dmod{m}.
\end{equation*}
If we now consider the fraction
\[
\frac{x'+\alpha y'+\Dcdots{3}+\alpha^{n-1}z'}{x+\alpha y+\Dcdots{3}+\alpha^{n-1}z},
\]
we may evidently multiply its numerator and denominator by
\[
\varphi(\beta)\quad\Ddots{3}\quad\varphi(\omega),
\]
to put it in the form
\[
\frac{X+\alpha Y+\Dcdots{3}+\alpha^{n-1}Z}{m},
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{643}{XXXIII}{623}\DHead{623}{\footnotesize ON NUMBER THEORY.}}%
\PrintInfo{\DPage{644}{XXXIII}{624}\DHead{}{}}%
\Folio{L0643}{Volume I\enspace / \enspace XXXIII}{contents-b}{\PrintNumber{L0643}{623}--\PrintNumber{L0644}{624}}%
\noindent where $X,\ Y,\ \Ddots{3},\ Z$ are polynomials with integer coefficients in
\[
x,\ y,\quad\Ddots{3},\quad z,\qquad x',\ y',\quad\Ddots{3},\quad z'.
\]
I now claim that $X,\ Y,\ \Ddots{3},\ Z$ are multiples of $m$. To see this, suppose for a moment that in these expressions
\[
x',\quad y',\quad\Ddots{3},\quad z'
\]
are replaced by
\[
x,\quad y,\quad\Ddots{3},\quad z,
\]
This substitution leaves $X,\ Y,\ \Ddots{3},\ Z$ congruent to their former values by congruences (4). Under this substitution,
\[
X+\alpha Y+\Dcdots{3}+\alpha^{n-1}Z
\]
must become equal to $m$, which can occur [since equation (1) has no rational factors] only if
\[
X,\quad Y,\quad\Ddots{3},\quad Z
\]
become, respectively,
\[
m,\quad 0,\quad\Ddots{3},\quad 0.
\]
Thus $X,\ Y,\ \Ddots{3},\ Z$ are divisible by $m$, and the fraction considered above is
\[
\xi+\alpha\eta+\Dcdots{3}+\alpha^{n-1}\zeta,
\]
where $\xi,\ \eta,\ \Ddots{3},\ \zeta$ are integers. Hence
\[
F(\xi,\ \eta,\ \Ddots{3},\ \zeta)=1,
\]
and this solution will yield infinitely many others.

One of the many consequences of this theorem presents itself almost at once. The functions that \textsc{Lagrange} first considered in the \textit{Mémoires de Berlin} and later in his \textit{Additions à l’Algèbre} to the work of \textsc{Euler}, and that are reproduced by multiplication, have the following property. If they can take a certain value, they take that same value for infinitely many sets of values of the indeterminates $x,\ y,\ \Ddots{3},\ z$, provided that the algebraic equation from which the functions arise satisfies the conditions stated above.

\DRule%
\par\endgroup%
\Needspace{.58\textheight}\bigskip%
\DMarkPage{L0645}{XXXIV. Homogeneous functions}%
\begingroup%
\PrintInfo{\DPage{645}{XXXIV}{625}\DHead{}{}\DSig{G Lejeune Dirichlet’s Works.}{79}}%
\PrintInfo{\DPage{646}{XXXIV}{626}\DHead{}{}}%
\Folio{L0645}{Volume I\enspace / \enspace XXXIV}{contents-b}{\PrintNumber{L0645}{625}--\PrintNumber{L0646}{626}}%
\begin{center}
{\Large SOME RESULTS OF INVESTIGATIONS\\
ON A CLASS OF HOMOGENEOUS FUNCTIONS\\
OF THE THIRD AND HIGHER DEGREES.\par}
\end{center}

\smallskip

\begin{center}
{\small BY}
\end{center}

\smallskip

\begin{center}
G. LEJEUNE DIRICHLET.
\end{center}

\smallskip

\DBand{Bericht über die Verhandlungen der Königl. Preuss. Akademie der Wissenschaften. 1841 volume, p. 280---285.}

\smallskip%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{647}{XXXIV}{627}\DHead{}{}\DSig{}{79\textsuperscript{*}}}%
\Folio{L0647}{Volume I\enspace / \enspace XXXIV}{contents-b}{\PrintNumber{L0647}{627}}%
\begin{center}
{\large SOME RESULTS OF INVESTIGATIONS\\
ON A CLASS OF HOMOGENEOUS FUNCTIONS\\
OF THE THIRD AND HIGHER DEGREES.\par}
\end{center}

\begin{center}
{\small [Communicated at the meeting of the Physical and Mathematical Class\\
of the Academy of Sciences on 11 October 1841.]\par}
\end{center}

\DRule

The homogeneous functions with integer coefficients to which these investigations relate are, in each degree, those particular functions that have as many indeterminate integers as their degree and can be decomposed into linear factors with irrational coefficients. In the second degree they coincide with the much-studied binary quadratic forms. Just as the theory of these forms is one of the most fruitful parts of arithmetic, the analogous expressions of higher degree have many properties of great interest whose investigation promises significant advances both in number theory and in related disciplines. Of the many avenues of investigation opened by this subject, the communication made to the Class concerns only the problem of

\begin{quote}
“Finding all representations of a given number by a given function of the type described, or establishing that the given number has no such representation.”
\end{quote}

To bring out the considerations underlying the solution of this problem, it is convenient to apply them first to the second degree, although the problem in this case has long been completely solved by other methods.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{648}{XXXIV}{628}\DHead{628}{\footnotesize ON A CLASS OF HOMOGENEOUS FUNCTIONS.}}%
\Folio{L0648}{Volume I\enspace / \enspace XXXIV}{contents-b}{\PrintNumber{L0648}{628}}%
In this case the problem is to give all the solutions of the indeterminate equation
\begin{equation*}
\tag*{(1)} ax^2+2bxy+cy^2=m
\end{equation*}
in which
\[b^2-ac=D\]
may be assumed positive and unequal to any square, the question otherwise presenting no difficulty. The method we shall outline makes the solution of this problem depend on knowing any pair of values satisfying the equation
\begin{equation*}
\tag*{(2)} t^2-Du^2=1
\end{equation*}
which, as is well known, is always solvable. If
\[T,\quad U\]
are two such values (both of which we may assume positive), and if we also have some solution
\[(X,\; Y)\]
of equation (1), then, by a remark of \textsc{Euler}, we can derive countless new solutions, which are given by the formula
\begin{equation*}
\tag*{(3)} ax+(b+\sqrt{D})y=\pm(aX+[b+\sqrt{D}]\,Y)(T+U\sqrt{D})^n
\end{equation*}
where $n$ denotes any positive or negative integer. After expansion we separately equate the rational parts and the coefficients of $\sqrt{D}$ on the two sides. Important as \textsc{Euler}’s remark is, it does not yet completely reduce equation (1) to equation (2), since it gives no means of finding a first solution
\[(X,\; Y)\]
and, as \textsc{Lagrange} has shown, expression (3) need not contain all solutions of equation (1) even if we choose for
\[T,\quad U\]
the smallest values satisfying equation (2).

To obtain the complete reduction required above, observe that the solutions contained in (3) form a group%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{649}{XXXIV}{629}\DHead{629}{\footnotesize ON A CLASS OF HOMOGENEOUS FUNCTIONS.}}%
\Folio{L0649}{Volume I\enspace / \enspace XXXIV}{contents-b}{\PrintNumber{L0649}{629}}%
that continues to contain the same solutions if we replace the solution $(X, Y)$ by any solution derived from it. Hence all solutions of equation (1) can be divided into groups of this kind. To solve our problem completely we need only know one solution from each group, since the whole group is then given by (3). But (3) makes it clear that in each group the expression
\[ax+(b+\sqrt{D})y\]
necessarily takes exactly one value between the two bounds
\[\sigma\quad\text{and}\quad\sigma(T+U\sqrt{D})\]
with one of them excluded, if $\sigma$ denotes any positive or negative value. If we take $\sigma$ positive, for example, there is exactly one solution in each group such that
\begin{equation*}
\tag*{(4)} \sigma<ax+(b+\sqrt{D})y\leqq\sigma(T+U\sqrt{D}).
\end{equation*}

This result settles the question. By finitely many trials we can readily find all solutions satisfying inequalities (4) among those of equation (1), or establish that there are none. This is immediately apparent if we interpret the question geometrically. Viewed as the equation of a curve in rectangular coordinates, (1) represents a hyperbola of which only a finite arc satisfies conditions (4). It is therefore easy to find all the points on that arc whose coordinates are integers. Each such point determines a group of solutions of equation (1). If there are no such points, the equation has no solutions.

The success of this procedure is evidently entirely independent of the choice of solution $(T, U)$ as the starting point. The calculation is shortest, however, if the solution is the one expressed in the smallest numbers, from which, as is well known, all the other solutions can be obtained by taking powers. Choosing one of these derived solutions has only the disadvantage of increasing the eventual number of groups.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{650}{XXXIV}{630}\DHead{630}{\footnotesize ON A CLASS OF HOMOGENEOUS FUNCTIONS.}}%
\Folio{L0650}{Volume I\enspace / \enspace XXXIV}{contents-b}{\PrintNumber{L0650}{630}}%
In passing to the third degree, for brevity and to avoid writing excessively complicated expressions, we shall confine ourselves to a particular function of the third degree. Its relation to the most general function of the type described above is like the relation, in the second degree, of the so-called principal form
\[x^2-Dy^2\]
to the general form
\[ax^2+2bxy+cy^2\]
of the same determinant. If
\begin{equation*}
s^3+as^2+bs+c=0\tag*{(5)}
\end{equation*}
is a cubic equation with integer coefficients and no rational factor, and if
\[\alpha,\quad\beta,\quad\gamma\]
denote its roots, then the expression to be considered is
\[F(x,\ y,\ z)\]
the product of
\[x+\alpha y+\alpha^2z\]
and two similar linear functions formed from $\beta$ and $\gamma$. The equation to be solved is then
\begin{equation*}
F(x,\ y,\ z)=m,\tag*{(6)}
\end{equation*}
while the equation corresponding to (2) above is
\begin{equation*}
F(t,\ u,\ v)=1,\tag*{(7)}
\end{equation*}
As for this last equation, considerations that cannot be developed here show that, like (2), it is always solvable. We must now show how one or two solutions of (7) yield all values $x$, $y$, $z$ satisfying equation (6), or how to establish that there are none. Two essentially different cases arise according as equation (5) has just one real root or has three.

In the former case, which is the only one we shall discuss here in detail, equation (7) has in common with equation (2) the property that all%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{651}{XXXIV}{631}\DHead{631}{\footnotesize ON A CLASS OF HOMOGENEOUS FUNCTIONS.}}%
\Folio{L0651}{Volume I\enspace / \enspace XXXIV}{contents-b}{\PrintNumber{L0651}{631}}%
its solutions can be derived from a fundamental solution by taking powers. For our purpose we need not know this simplest solution, however. If we start from one of the derived solutions, the same procedure applies, though the calculation takes longer. Indeed, if
\[(T,\quad U,\quad V)\]
is such a solution\DMark{*)}\PrintNote{L0651-1}{631}{\DMark{*)}\, It goes without saying that the entirely trivial solution $(1,\ 0,\ 0)$ must be excluded.}, and if
\[X,\quad Y,\quad Z\]
are any integers satisfying equation (6), we can derive infinitely many new ones from them if in the equation
\begin{equation*}
x+\alpha y+\alpha^2z=(X+\alpha Y+\alpha^2Z)(T+\alpha U+\alpha^2V)^n\tag*{(8)}
\end{equation*}
we expand both sides and separately equate their rational parts and their coefficients of $\alpha$ and $\alpha^2$. The solutions connected by this formula again form a group, evidently independent of the choice of its initial member $(X,\,Y,\,Z)$, since the group remains the same when that member is replaced by any other member of the group. As before, all solutions of equation (6) must therefore fall into groups of this kind, and we will have all the solutions once we can give one member of each group. Now it is immediately clear from (6) and (8) that if $\alpha$ denotes the real root of equation (5), then
\[x+\alpha y+\alpha^2z\]
has the same sign as $m$, and in each group it takes exactly one value between the bounds
\[\sigma\quad\text{and}\quad\sigma(T+\alpha U+\alpha^2V)\]
with either one excluded at choice. The quantity $\sigma$ is quite arbitrary subject only to having the same sign as $m$. All solutions satisfying this double condition, each representing a different group, can readily be found by a finite number of trials%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{652}{XXXIV}{632}\DHead{632}{\footnotesize ON A CLASS OF HOMOGENEOUS FUNCTIONS.}}%
\Folio{L0652}{Volume I\enspace / \enspace XXXIV}{contents-b}{\PrintNumber{L0652}{632}}%
or shown not to exist, in which case equation (6) has no solutions at all. Indeed, if we regard $x$, $y$, $z$ as rectangular coordinates, equation (6) represents a curved surface extending to infinity. In our case, when only one of the roots $\alpha$, $\beta$, $\gamma$ is real, the surface has a plane and a straight line as asymptotes. The inequalities obtained above then mean geometrically that we need consider only the part of the surface between the planes defined by the equations
\[x+\alpha y+\alpha^2z=\sigma,\qquad x+\alpha y+\alpha^2z=\sigma(T+\alpha U+\alpha^2V)\]
which are parallel to the asymptotic plane just mentioned. This part is easily seen to have finite extent, so that one can always determine by a limited number of trials which of its points have integer coordinates, if any such points exist.

It remains only to observe that in the second of the cases distinguished earlier, equation (7) again admits infinitely many solutions, although they cannot all be derived from one by taking powers. In this case there are two fundamental solutions that generate all the others by multiplication and taking powers. Without knowing these fundamental solutions it suffices to have two derived solutions which cannot both yield one and the same third solution by taking powers. From these two we can then derive all solutions of equation (6) by a procedure similar to the one given above.

\DRule%
\par\endgroup%
\Needspace{.49\textheight}\bigskip%
\DMarkPage{L0653}{XXXV. Continued fractions and applications}%
\begingroup%
\PrintInfo{\DPage{653}{XXXV}{633}\DHead{}{}\DSig{G. Lejeune Dirichlet’s Works.}{80}}%
\PrintInfo{\DPage{654}{XXXV}{634}\DHead{}{}}%
\Folio{L0653}{Volume I\enspace / \enspace XXXV}{contents-b}{\PrintNumber{L0653}{633}--\PrintNumber{L0654}{634}}%
\begin{center}
{\Large GENERALIZATION OF A THEOREM\\
IN THE THEORY OF CONTINUED FRACTIONS\\
WITH SOME APPLICATIONS TO\\
NUMBER THEORY.\par}

\smallskip

{\footnotesize BY}

\smallskip

G. LEJEUNE DIRICHLET.
\end{center}

\smallskip

\DBand{Bericht über die Verhandlungen der Königl. Preuss. Akademie der Wissenschaften.\ \ 1842 volume, p. 93---95.}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{655}{XXXV}{635}\DHead{}{}\DSig{}{80\textsuperscript{*}}}%
\Folio{L0655}{Volume I\enspace / \enspace XXXV}{contents-b}{\PrintNumber{L0655}{635}}%
\begin{center}
{\large GENERALIZATION OF A THEOREM\\
IN THE THEORY OF CONTINUED FRACTIONS WITH\\
SOME APPLICATIONS TO NUMBER THEORY.\par}

{\small [Extract from a paper read at the Academy of Sciences on 14 April 1842.]\par}
\end{center}

\DRule

If $\alpha$ is irrational, there are always infinitely many pairs of integers $x$ and $y$ for which the linear expression $x-\alpha y$ is less than $\frac{1}{y}$ in absolute value, as has long been known from the theory of continued fractions. This property can be generalized as follows.

“Let $\alpha_1$, $\alpha_2$, \Ddots{3}, $\alpha_m$ be given positive or negative values such that the linear expression
\begin{equation*}
x_0+\alpha_1x_1+\alpha_2x_2+\Dcdots{3}+\alpha_mx_m, \tag*{(1)}
\end{equation*}
in which
\begin{equation*}
x_0,\quad x_1,\quad \Ddots{3},\quad x_m \tag*{(2)}
\end{equation*}
denote indeterminate positive or negative integers, can vanish only if $x_1=x_2=\Dcdots{3}=x_m=0$ and hence $x_0=0$. Then there are always infinitely many systems (2) in which
\[x_1=x_2=\Dcdots{3}=x_m=0,\]
the displayed equality does not hold and for which the expression (1) is less than $\frac{1}{s^m}$ in absolute value, where $s$ denotes the greatest of the absolute values of $x_1$, $x_2$, \Ddots{3}, $x_m$.”%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{656}{XXXV}{636}\DHead{636}{\footnotesize GENERALIZATION OF A THEOREM IN THE THEORY OF CONTINUED FRACTIONS}}%
\Folio{L0656}{Volume I\enspace / \enspace XXXV}{contents-b}{\PrintNumber{L0656}{636}}%
To prove this theorem, which is as useful as it is simple, it suffices to show that a system with the required properties can be found for which the absolute value of (1) is also less than a preassigned quantity $\delta$. To obtain such a system, choose a positive integer $n$ satisfying
\[\frac{1}{(2n)^m}<\delta\]
and assign to each of the numbers in expression (1)
\[x_1,\quad x_2,\quad \Ddots{3},\quad x_m\]
all the values in the sequence
\[-n,\quad -(n-1),\quad \Ddots{3},\quad -1,\ \ 0,\ \ 1,\quad \Ddots{3},\quad n-1,\ \ n\]
For each of these $(2n+1)^m$ combinations, determine $x_0$ so that (1) has a nonnegative value less than one. This yields $(2n+1)^m$ proper fractions, at least two of which must lie in \textit{one and the same} interval with endpoints among the values
\[0,\ \ \frac{1}{(2n)^m},\ \ \frac{2}{(2n)^m},\ \ \Ddots{3},\ \ \frac{(2n)^m-1}{(2n)^m},\ \ 1\]
displayed above, there being $(2n)^m$ such intervals. Subtracting two expressions corresponding to such values gives a new expression of the form (1) in which \textit{first}, the numbers $x_1$, $x_2$, \Ddots{3}, $x_m$ do not all vanish, \textit{second}, none of these numbers exceeds $2n$ in absolute value, and \textit{third}, the absolute value of the expression is less than
\[\frac{1}{(2n)^m}<\delta\]
and hence is also less than $\frac{1}{s^m}$.

It follows at once that there are infinitely many systems (2) satisfying the statement of the theorem. No matter how many such systems are already known, expression (1) vanishes for none of them. By what we have just shown, a new system distinct from those given can therefore be obtained simply by choosing for $\delta$ the smallest absolute value of expression (1) among the systems already known.%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{657}{XXXV}{637}\DHead{637}{\footnotesize WITH SOME APPLICATIONS TO NUMBER THEORY.}}%
\Folio{L0657}{Volume I\enspace / \enspace XXXV}{contents-b}{\PrintNumber{L0657}{637}}%
There are analogous theorems for two or more simultaneous expressions of the form (1), which can be proved by the same simple considerations. The theorem for two expressions is as follows.

“If
\[\alpha_1,\quad \alpha_2,\quad \Ddots{3},\quad \alpha_m\]
and
\[\beta_1,\quad \beta_2,\quad \Ddots{3},\quad \beta_m\]
(with $m>2$) are two sequences of given values such that the sums
\begin{gather*}
\alpha_1x_1+\alpha_2x_2+\Dcdots{3}+\alpha_mx_m, \tag*{(3)}\\
\beta_1x_1+\beta_2x_2+\Dcdots{3}+\beta_mx_m, \tag*{(4)}
\end{gather*}
can vanish simultaneously only if
\[x_1=x_2=\Dcdots{3}=x_m=0\]
then there are always infinitely many systems $x_1$, $x_2$, \Ddots{3}, $x_m$ of numbers that do not all vanish, for which the absolute values of (3) and (4) are respectively less than
\[\frac{A}{s^a}\]
and
\[\frac{B}{s^{m-2-a}},\]
where $A$ and $B$ are fixed constants depending on
\[\alpha_1,\quad \alpha_2,\quad \Ddots{3},\quad \alpha_m,\qquad \beta_1,\quad \beta_2,\quad \Ddots{3},\quad \beta_m\]
and $a$ is an arbitrary constant between 0 and $m-2$.”

A case of particular importance for applications to number theory occurs when the exponents $a$ and $m-2-a$ are taken equal and the expressions become $\dfrac{A}{s^{\frac{m}{2}-1}}$ and $\dfrac{B}{s^{\frac{m}{2}-1}}$.

We add that these theorems and their proofs can be extended to complex numbers with slight modifications.

The results just obtained give an entirely elementary proof of the lemma on which the generalization of \textsc{Fermat}’s equation $t^2-Du^2=1$ rests\DMark{*)}\PrintNote{L0657-1}{637}{\DMark{*)}\, Comptes rendus des séances de l’Académie des sciences de Paris.\ \ First half of 1840, p. 286.\DMark{\textsuperscript{1)}}}\PrintNote{L0657-2}{637}{\DMark{\textsuperscript{1)}}\, p. 622 of this edition of G. Lejeune Dirichlet’s Works.\qquad K.}. They also show that the lemma and the%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{658}{XXXV}{638}\DHead{638}{\footnotesize GENERALIZATION OF A THEOREM IN THE THEORY OF CONTINUED FRACTIONS ETC.}}%
\Folio{L0658}{Volume I\enspace / \enspace XXXV}{contents-b}{\PrintNumber{L0658}{638}}%
theorem based on it still hold even if the algebraic equation
\[s^n+as^{n-1}+\Dcdots{3}+gs+h=0,\]
has only nonreal roots, provided in that case that $n$ is greater than 2. The extension in question calls for showing that there is always at least \textit{one} integer $m$ for which the indeterminate equation
\[F(x,\ y,\ z,\ \Ddots{3})=m\]
admits infinitely many solutions. This follows very easily from the first of the above theorems or from the special case mentioned of the second, according as at least one root of the equation is real or all the roots are nonreal.

\DRule%
\par\endgroup%
\Needspace{.49\textheight}\bigskip%
\DMarkPage{L0659}{XXXVI. Complex units}%
\begingroup%
\PrintInfo{\DPage{659}{XXXVI}{639}\DHead{}{}}%
\PrintInfo{\DPage{660}{XXXVI}{640}\DHead{}{}}%
\Folio{L0659}{Volume I\enspace / \enspace XXXVI}{contents-b}{\PrintNumber{L0659}{639}--\PrintNumber{L0660}{640}}%
\linespread{1.01}\normalsize\parskip=0pt%
\begin{center}
{\Large ON THE THEORY\\
OF COMPLEX UNITS.\par}

\smallskip
{\footnotesize BY\par}

\smallskip
G. LEJEUNE DIRICHLET.
\end{center}

\DBand{Bericht über die Verhandlungen der Königl. Preuss. Akademie der Wissenschaften. 1846 volume, p. 103---107.}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\PrintInfo{\DPage{661}{XXXVI}{641}\DHead{}{}\DSig{G. Lejeune Dirichlet’s Works.}{81}}%
\Folio{L0661}{Volume I\enspace / \enspace XXXVI}{contents-b}{\PrintNumber{L0661}{641}}%
\linespread{1.01}\normalsize\parskip=0pt%
\begin{center}
{\large ON THE THEORY OF COMPLEX UNITS.\DMark{\textsuperscript{1})}\PrintNote{L0661-1}{641}{\DMark{\textsuperscript{1})}\, The opening words of the report on the session are as follows. “Mr. \textls{Lejeune Dirichlet} gave an account of \textls{an investigation of his own concerning the theory of complex units} which will shortly be published elsewhere”.\quad K.}\par}
{\small [Communicated at the meeting of the Physical and Mathematical Class\\
of the Academy of Sciences on 30 March 1846.]\par}
\end{center}
\DRule

Let
\begin{equation*}
F(\omega)=\omega^n+p_1\omega^{n-1}+p_2\omega^{n-2}+\Dcdots{3}+p_n=0 \tag*{(1)}
\end{equation*}

\noindent be an equation of arbitrary degree with integer coefficients $p_1$, $p_2$, $\Ddots{3}$, $p_n$, irreducible over the rationals and with roots denoted by $\alpha$, $\beta$, $\Ddots{3}$, $\varrho$. If we form, with $n$ indeterminate integers $t$, $u$, $\Ddots{3}$, $z$, expressions of the form
\[
\varphi(\alpha)=t+u\alpha+\Dcdots{3}+z\alpha^{n-1},\quad \varphi(\beta)=t+u\beta+\Dcdots{3}+z\beta^{n-1},\quad \Ddots{4},
\]
then the product
\[
\varphi(\alpha)\varphi(\beta)\Dcdots{3}\varphi(\varrho)
\]
is a homogeneous function of $t$, $u$, $\Ddots{3}$, $z$ with integer coefficients which, as \textsc{Lagrange} first observed, has the remarkable property of reproducing itself by multiplication and hence also by taking powers. Of the utmost importance for the theory of functions thus formed is the question of which sets of values of $t$, $u$, $\Ddots{3}$, $z$ make the functions equal to one. Thus the complete solution of the equation
\begin{equation*}
\varphi(\alpha)\varphi(\beta)\Dcdots{3}\varphi(\varrho)=1 \tag*{(2)}
\end{equation*}
must be regarded as a fundamental problem of the theory.

Leaving aside certain special solutions of this equation, which are always easy to find and for which the factors
\[
\varphi(\alpha),\ \varphi(\beta),\ \Ddots{3},\ \varphi(\varrho)
\]
are roots of unity, any given solution generates infinitely many new ones when raised to an arbitrary positive or negative integer power. It is likewise clear that, given two or more solutions, we can combine arbitrary powers of them by multiplication for the%
\endgroup\ifhmode\space\fi%
\begingroup%
\PrintInfo{\DPage{662}{XXXVI}{642}\DHead{642}{\footnotesize ON THE THEORY OF COMPLEX UNITS.}}%
\Folio{L0662}{Volume I\enspace / \enspace XXXVI}{contents-b}{\PrintNumber{L0662}{642}}%
\linespread{1.01}\normalsize\parskip=0pt%
same purpose. In the special case $F(\omega)=\omega^2-D$, our equation becomes the well-known \textsc{Pell} equation, whose solutions are all obtained from a fundamental solution by taking powers and multiplying by $\pm1$. The question then arises whether the general equation has a similar property, and whether it too has fundamental solutions from which all solutions can be formed by taking powers and multiplying. The following theorem, remarkable for its generality, completely answers this question.

{\leftskip=2.5em\relax “Let $h$ be the number of real roots of equation (1) plus the number of its conjugate pairs of nonreal roots. There are always $h-1$ fundamental solutions such that, by raising them to powers, multiplying the results and adjoining in turn each of the special solutions mentioned above as a factor to the general product so formed, one obtains all solutions of (2), and obtains each exactly once.”\par}

For the degrees immediately above the second, this theorem could be proved without much difficulty. We stated the result for the third degree several years ago in an earlier note\DMark{*)}\PrintNote{L0662-1}{642}{\DMark{*)}\, Monatsbericht for October 1841.\DMark{\textsuperscript{1})}}\PrintNote{L0662-2}{642}{\DMark{\textsuperscript{1})}\, p. 625 of this edition of G. Lejeune Dirichlet’s Works.\quad K.}. The theorem in its full generality soon suggested itself by induction, but proving it presented the greatest difficulties. These were completely overcome only after many fruitless attempts. Further work on the subject eventually simplified the proof so greatly that we can now describe its main points intelligibly in a few words.

The heart of the proof is to find $h-1$ independent solutions. By this we mean solutions that, when raised to arbitrary powers and multiplied together, never yield the obvious solution $t=1$, $u=0$, $\Ddots{3}$, $z=0$ unless all the exponents are zero. Indeed, if $h-1$ such solutions are known, the method developed in the previously cited note always either gives a complete solution of the equation
\[
\varphi(\alpha)\varphi(\beta)\Dcdots{3}\varphi(\varrho)=r,
\]%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{663}{XXXVI}{643}\DHead{643}{\footnotesize ON THE THEORY OF COMPLEX UNITS.}}%
\Folio{L0663}{Volume I\enspace / \enspace XXXVI}{contents-b}{\PrintNumber{L0663}{643}}%
\linespread{1.01}\normalsize\parskip=0pt%
\noindent where $r$ denotes a given integer, or shows that the equation has no solution. Applied to the special case $r=1$, the procedure completely solves equation (2) and, after a few transformations of the result, gives that solution in exactly the form stated in our theorem.

As for proving that there are always $h-1$ independent solutions, the required principle comes from certain general theorems that give a remarkable generalization of the properties of continued fractions and were communicated to the Academy four years ago\DMark{*)}\PrintNote{L0663-1}{643}{\DMark{*)}\, Monatsbericht for April 1842.\DMark{\textsuperscript{1})}}\PrintNote{L0663-2}{643}{\DMark{\textsuperscript{1})}\, p. 633 of this edition of G. Lejeune Dirichlet’s Works.\quad K.}. With their help one can always find a solution of (2) for which the absolute value of each expression $\varphi(\alpha)$, $\varphi(\beta)$, $\Ddots{3}$, $\varphi(\varrho)$ corresponding to a real root, and each product of two expressions corresponding to conjugate nonreal roots, can be made less than or greater than one as desired. One need only exclude the two plainly impossible combinations in which all these quantities are simultaneously greater than one or all simultaneously less than one. Once this is established, the assertion about independent solutions can be proved as follows.

For a given solution, denote by
\[
a,\ b,\ \Ddots{3},\ k
\]
those of the expressions $\varphi(\alpha)$, $\varphi(\beta)$, $\Ddots{3}$, $\varphi(\varrho)$ which are real, and the products of each pair of conjugate nonreal ones. Then
\[
ab\Dcdots{3}k=1.
\]

Now if, for example, three solutions, for which we give $a$, $b$, $\Ddots{3}$, $k$ the indices 1, 2, 3, are to be independent of one another, the equation
\[
a_1^{m_1}\,a_2^{m_2}\,a_3^{m_3}=1
\]
must hold only if the integers $m_1$, $m_2$, $m_3$ all vanish. Observe that if this equation holds, it remains true when $a$ is replaced by $b$ or $c$. Denote by capital letters the logarithms of the absolute values of the quantities represented by the corresponding lowercase letters. Then the condition for the independence of the three solutions is that the three linear equations%
\par\endgroup%
\begingroup%
\PrintInfo{\DPage{664}{XXXVI}{644}\DHead{644}{\footnotesize ON THE THEORY OF COMPLEX UNITS.}}%
\Folio{L0664}{Volume I\enspace / \enspace XXXVI}{contents-b}{\PrintNumber{L0664}{644}}%
\linespread{1.01}\normalsize\parskip=0pt%
\[
A_1m_1+A_2m_2+A_3m_3=0,\quad B_1m_1+B_2m_2+B_3m_3=0,\quad C_1m_1+C_2m_2+C_3m_3=0
\]
\noindent admit no integer solution other than
\[
m_1=0,\quad m_2=0,\quad m_3=0.
\]
This condition is evidently satisfied when the so-called determinant formed from the nine coefficients, or in the usual notation the expression
\[
\Dsum\pm A_1B_2C_3
\]
is nonzero, since in that case the equations can be satisfied only as indicated, even without requiring $m_1$, $m_2$, $m_3$ to be integers.

This result, together with the preceding one, gives a way to increase the number of independent solutions step by step until it reaches $h-1$. For example, to add a fourth solution to three known solutions for which $\Dsum\pm A_1B_2C_3$ is nonzero, we need only choose $A_4$, $B_4$, $C_4$, $D_4$ so that $\Dsum\pm A_1B_2C_3D_4$ is also nonzero. As is well known,
\[
\Dsum\pm A_1B_2C_3D_4=D_4\Dsum\pm A_1B_2C_3+C_4F+B_4G+A_4H,
\]
where $F$, $G$, $H$ contain nothing relating to the newly added solution. Give $D_4$ the same sign as $\Dsum\pm A_1B_2C_3$, and give $C_4$, $B_4$, $A_4$ respectively the signs of $F$, $G$, $H$ when these are nonzero. Then the right-hand side, and hence the left-hand side, is positive. Thus the new solution and the three already obtained form a system of independent solutions.

Finally, the investigations we have just outlined can be extended much further by the same principles. We have taken \textit{one} equation as the basis here. We can consider several equations and form the factors of the function from the individual combinations of the roots of those equations. We can also replace the integers appearing as coefficients or variables of the homogeneous function by complex numbers of any form. The same principles apply to all these extensions, a strong indication that they come from the very nature of the subject.

\DRule%
\par\endgroup%
\ReadEnd

%% file: appendix.tex
\begingroup
\color{Ink}\parindent=0pt\parskip=6pt
\hypertarget{dirichlet-werke-I-bi-notation}{}\bookmark[dest=dirichlet-werke-I-bi-notation,level=0]{Notation and glossary}
\DTitle{EDITORIAL APPENDIX}{Reading the notation}
The examples below follow the Berlin printing of 1889. Select any page reference to read the passage in its original language. Select a page number in the margin to switch to English.

\DSub{Two memoirs, two conventions}
Paper~I, \Link{dirichlet-werke-I-bi-o-L0031}{p.~11}, puts the abbreviation for the modulus in italics.
Paper~II, \Link{dirichlet-werke-I-bi-o-L0045}{p.~25}, uses upright letters followed by a point. In the second line the modulus is the lower-case letter $l$.
\[
\begin{gathered}
x^5\equiv x,\quad y^5\equiv y,\quad z^5\equiv z,\Dimod{5}.\\[4pt]
d\equiv2^{n-1}\delta^n\Dmod{l}.
\end{gathered}
\]
\DSub{Two kinds of bracket}
On \Link{dirichlet-werke-I-bi-o-L0087}{p.~67}, Dirichlet attributes the sign $\Dleg{M}{c}$ to Legendre. In Paper~XXXII the square brackets distinguish a residue symbol with a complex denominator from the ordinary symbol on the right (\Link{dirichlet-werke-I-bi-o-L0577}{p.~557}).
\[
\Dsqleg{1+i}{a+bi}=\Dleg{a+b}{p}.
\]
\DSub{Counting the integral signs}
The French paper (\Link{dirichlet-werke-I-bi-o-L0398}{p.~378}) and the German notice (\Link{dirichlet-werke-I-bi-o-L0406}{p.~386}) both print three differentials. The first uses three integral signs, the second one.
\[
-\frac{1}{p-1}\int\!\int\!\int\frac{dx\,dy\,dz}{\varrho^{p-1}}
\qquad\qquad
-\frac{1}{p-1}\int\frac{dx\,dy\,dz}{\varrho^{p-1}}
\]
\DSub{Letters and points}
The letter $h$ appears at both ends of the sum $\Dsum\limits_{h=1}^{h=2k}$ on \Link{dirichlet-werke-I-bi-o-L0270}{p.~250}. In $0{,}5772156649\Ddots{5}$ on \Link{dirichlet-werke-I-bi-o-L0375}{p.~355}, the comma separates the decimal places and the five points sit on the baseline. The typesetting follows the conventions of the Gauss and Eisenstein editions for counting points and placing labels. The forms and their number follow this volume.
\vfill
\DReturn\hfill\Link{dirichlet-werke-I-bi-symbols}{Symbols}\quad\Link{dirichlet-werke-I-bi-gloss-guide}{Glossary guide}\quad\Link{dirichlet-werke-I-bi-glossary}{Glossary}
\clearpage
\input{symbols.tex}
\hypertarget{dirichlet-werke-I-bi-gloss-guide}{}\bookmark[dest=dirichlet-werke-I-bi-gloss-guide,level=1]{Using the glossary}
\DTitle{EDITORIAL APPENDIX}{Using the glossary}
\DSub{Finding a term}
The entries follow the papers in order. Each row gives the wording of the original, its English sense in that passage and the printed page or range. Select the term to open the original, or its rendering to open the English. Where the row cites several places, the link opens the first one.

The Roman numerals I--XXXVI identify the papers. The two entries before Paper~I refer to Kronecker's preface and the historical contents. The earlier glossary of Papers III and IV in the working archive also informs the choices here. The bracketed numbers lead to English-language references. Some terms recur because the paper, language or use changes.

\DSub{Historical usage}
The principal authority for each entry is the passage linked in that row. The French \textit{fonction entière} on \Link{dirichlet-werke-I-bi-o-L0023}{p.~3} occurs in a discussion of polynomials. Here ``polynomial function'' avoids the modern association of ``entire function'' with complex analysis.

In Paper~XXXII, the wording ``complete elliptic function of the first kind'' on \Link{dirichlet-werke-I-bi-e-L0558}{p.~538} follows the French. Modern references distinguish elliptic integrals from their inverses. The historical phrase is kept so that the reader can compare the terminology of the paper with that of later accounts.

\DSub{English terminology}
For comparison with present English usage, see the \textit{NIST Digital Library of Mathematical Functions} on
\Ext{https://dlmf.nist.gov/1.8}{Fourier series, \S1.8}
(Papers VIII and IX),
\Ext{https://dlmf.nist.gov/1.12}{continued fractions, \S1.12}
(XIV and XXXV),
\Ext{https://dlmf.nist.gov/19.2}{Legendre's integrals, \S19.2}
(XXXII) and
\Ext{https://dlmf.nist.gov/27.9}{quadratic characters, \S27.9}
(IV, XI and XXXII). The English equivalents here reflect the local sense in the 1889 texts. The reference works supply comparisons, without implying that their authors translated these papers. Across the companion Volume~II (1897) glossary (389 entries), 35 normalized headwords overlap with Volume~I (26 identical English renderings and 9 context-specific variations, recorded in the companion cross-volume glossary comparison).

\vfill
\DReturn\hfill\Link{dirichlet-werke-I-bi-glossary}{First entries}\quad\Link{dirichlet-werke-I-bi-app-D-bib}{English references}
\clearpage
\endgroup

\clearpage\begingroup\normalfont\normalsize\pagestyle{empty}
\definecolor{AppInk}{HTML}{1E3546}\definecolor{AppTeal}{HTML}{185964}\definecolor{AppRed}{HTML}{88471F}
\definecolor{AppLine}{HTML}{A8BBC0}
\setlength{\parindent}{0pt}\setlength{\parskip}{0pt}\setlength{\emergencystretch}{2em}
\newcommand{\ApGo}[2]{\hyperlink{#1}{\textcolor{AppTeal}{#2}}}
\newcommand{\ApRule}{{\color{AppLine}\hrule height .48pt}}
\newbox\AppSheet
\newcommand{\ApBegin}[4]{\clearpage\thispagestyle{empty}\setlength{\parindent}{0pt}\hypertarget{#1}{}%
\bookmark[dest=#1,level=#2]{#3}\noindent{\small\sffamily\bfseries\color{AppRed}EDITORIAL APPENDIX\hfill #4}\par
\vspace{7pt}{\LARGE\color{AppInk}#3\par}\vspace{9pt}\ApRule\vspace{9pt}}
\newcommand{\ApStart}{\setbox\AppSheet=\vbox\bgroup\hsize=\linewidth\setlength{\parindent}{0pt}\raggedright}
\newcommand{\ApFinish}[1]{\par\egroup
\typeout{APPSIZE #1 \the\dimexpr\ht\AppSheet+\dp\AppSheet\relax\space IN \the\textheight}%
\ifdim\dimexpr\ht\AppSheet+\dp\AppSheet\relax>\dimexpr\textheight-116pt\relax
\hbox to\linewidth{\hfil\resizebox*{!}{\dimexpr\textheight-116pt\relax}{\box\AppSheet}\hfil}%
\else\unvbox\AppSheet\fi\par\vfill\ApRule\medskip\noindent{\small\sffamily \ApGo{dirichlet-werke-I-bi-opening}{Title}\quad\ApGo{dirichlet-werke-I-bi-notation}{Notation}\quad\ApGo{dirichlet-werke-I-bi-glossary}{Glossary}\quad\ApGo{dirichlet-werke-I-bi-app-D-bib}{English references}\hfill\thepage\par}\clearpage}
\newcommand{\ApCol}[2]{\parbox[t]{#1\linewidth}{\raggedright\strut#2\strut}}
\newcommand{\ApCols}[4]{\noindent\ApCol{.345}{#1}\hfill\ApCol{.348}{#2}\hfill\ApCol{.172}{#3}\hfill\ApCol{.081}{\raggedleft#4}\par}
\newcommand{\ApLabel}{\ApStart\fontsize{10.5}{12.7}\selectfont
{\sffamily\bfseries\footnotesize\color{AppInk}\ApCols{Source expression}{English rendering}{Print}{Ref.}}\vspace{4pt}\ApRule\medskip}
\newcommand{\ApItem}[8]{\noindent\ApCols{\hypertarget{dirichlet-werke-I-bi-app-D-term-#1}{}\ApGo{#2}{#3}}{\ApGo{#4}{#5}}{\footnotesize #6}{\sffamily\small\ApGo{dirichlet-werke-I-bi-app-D-ref-#7}{[#7]}}%
\if\relax\detokenize{#8}\relax\else\nobreak\noindent{\footnotesize\color{AppInk}\itshape #8\par}\fi\vspace{6.5pt}}
\newcommand{\ApBib}[4]{\par\noindent\ApCol{.082}{\hypertarget{dirichlet-werke-I-bi-app-D-ref-#1}{}{\sffamily\small\ApGo{dirichlet-werke-I-bi-app-D-term-#4}{[#1]}}}\hfill
 \ApCol{.91}{#2\enspace\href{#3}{\textcolor{AppTeal}{\footnotesize\sffamily Source}}}\par\vspace{9pt}}

\ApBegin{dirichlet-werke-I-bi-glossary}{1}{Glossary}{Dirichlet I\enspace / \enspace 1 / 20}
{\small Select a source expression or its English rendering to open the corresponding passage. The numbers in brackets lead to English references for the terms and their uses. Printed page numbers belong to the 1889 Berlin edition.\par}\medskip
\ApLabel
\ApItem{1}{dirichlet-werke-I-bi-o-L0013}{Nachlass}{dirichlet-werke-I-bi-e-L0013}{papers}{Front, V}{1}{}
\ApItem{2}{dirichlet-werke-I-bi-o-L0015}{veniam docendi}{dirichlet-werke-I-bi-e-L0015}{permission to teach}{Front, VII}{2}{}
\ApItem{3}{dirichlet-werke-I-bi-o-L0023}{équations indéterminées}{dirichlet-werke-I-bi-e-L0023}{indeterminate equations}{I, 3}{3}{}
\ApItem{4}{dirichlet-werke-I-bi-o-L0023}{fonctions entières}{dirichlet-werke-I-bi-e-L0023}{polynomial functions}{I, 3}{4}{}
\ApItem{5}{dirichlet-werke-I-bi-o-L0024}{nombre déterminé}{dirichlet-werke-I-bi-e-L0024}{fixed number}{I, 4}{5}{}
\ApItem{6}{dirichlet-werke-I-bi-o-L0024}{parties rationnelles}{dirichlet-werke-I-bi-e-L0024}{rational parts}{I, 4}{6}{}
\ApItem{7}{dirichlet-werke-I-bi-o-L0024}{premiers entre eux}{dirichlet-werke-I-bi-e-L0024}{relatively prime}{I, 4}{7}{}
\ApItem{8}{dirichlet-werke-I-bi-o-L0028}{facteur trinome}{dirichlet-werke-I-bi-e-L0028}{trinomial factor}{I, 8}{4}{}
\ApItem{9}{dirichlet-werke-I-bi-o-L0033}{addition au mémoire précédent}{dirichlet-werke-I-bi-e-L0033}{addition to the preceding memoir}{I, 13}{8}{}
\ApItem{10}{dirichlet-werke-I-bi-o-L0043}{fonctions entières}{dirichlet-werke-I-bi-e-L0043}{polynomial functions}{II, 23}{4}{}
\ApItem{11}{dirichlet-werke-I-bi-o-L0044}{nombre déterminé}{dirichlet-werke-I-bi-e-L0044}{fixed number}{II, 24}{5}{}
\ApItem{12}{dirichlet-werke-I-bi-o-L0045}{congruences}{dirichlet-werke-I-bi-e-L0045}{congruences}{II, 25}{7}{}
\ApItem{13}{dirichlet-werke-I-bi-o-L0045}{parties rationnelles}{dirichlet-werke-I-bi-e-L0045}{rational parts}{II, 25}{6}{}
\ApItem{14}{dirichlet-werke-I-bi-o-L0045}{premiers entre eux}{dirichlet-werke-I-bi-e-L0045}{relatively prime}{II, 25}{7}{}
\ApItem{15}{dirichlet-werke-I-bi-o-L0054}{facteur trinôme}{dirichlet-werke-I-bi-e-L0054}{trinomial factor}{II, 34}{4}{}
\ApItem{16}{dirichlet-werke-I-bi-o-L0058}{addition au mémoire précédent}{dirichlet-werke-I-bi-e-L0058}{addition to the preceding memoir}{II, 38}{8}{}
\ApItem{17}{dirichlet-werke-I-bi-o-L0067}{divisores primi}{dirichlet-werke-I-bi-e-L0067}{prime divisors}{III, 47}{7}{}
\ApFinish{dirichlet-werke-I-bi-glossary}
\ApBegin{dirichlet-werke-I-bi-app-D-g2}{2}{Glossary   III 47--IV 67}{Dirichlet I\enspace / \enspace 2 / 20}
\ApLabel
\ApItem{18}{dirichlet-werke-I-bi-o-L0067}{formis linearibus}{dirichlet-werke-I-bi-e-L0067}{linear forms}{III, 47}{3}{}
\ApItem{19}{dirichlet-werke-I-bi-o-L0067}{formularum graduum superiorum}{dirichlet-werke-I-bi-e-L0067}{formulae of higher degrees}{III, 47}{9}{}
\ApItem{20}{dirichlet-werke-I-bi-o-L0067}{veniam docendi}{dirichlet-werke-I-bi-e-L0067}{permission to teach}{III, 47}{2}{}
\ApItem{21}{dirichlet-werke-I-bi-o-L0069}{residuis quadraticis}{dirichlet-werke-I-bi-e-L0069}{quadratic residues}{III, 49}{10}{}
\ApItem{22}{dirichlet-werke-I-bi-o-L0070}{divisores primi}{dirichlet-werke-I-bi-e-L0070}{prime divisors}{III, 50}{7}{}
\ApItem{23}{dirichlet-werke-I-bi-o-L0072}{non-residuum quadraticum}{dirichlet-werke-I-bi-e-L0072}{quadratic non-residue}{III, 52}{10}{}
\ApItem{24}{dirichlet-werke-I-bi-o-L0073}{analysi Diophantaeae}{dirichlet-werke-I-bi-e-L0073}{Diophantine analysis}{III, 53}{5}{}
\ApItem{25}{dirichlet-werke-I-bi-o-L0075}{quadrinomium}{dirichlet-werke-I-bi-e-L0075}{quadrinomial}{III, 55}{11}{}
\ApItem{26}{dirichlet-werke-I-bi-o-L0077}{divisionis circuli}{dirichlet-werke-I-bi-e-L0077}{division of the circle}{III, 57}{12}{}
\ApItem{27}{dirichlet-werke-I-bi-o-L0077}{functiones rationales integrae}{dirichlet-werke-I-bi-e-L0077}{rational integral functions}{III, 57}{4}{Here polynomials.}
\ApItem{28}{dirichlet-werke-I-bi-o-L0077}{functio par / functio impar}{dirichlet-werke-I-bi-e-L0077}{even function / odd function}{III, 57}{13}{Here polynomials with exponents all even or all odd, respectively.}
\ApItem{29}{dirichlet-werke-I-bi-o-L0085}{analyse indéterminée}{dirichlet-werke-I-bi-e-L0085}{indeterminate analysis}{IV, 65}{5}{}
\ApItem{30}{dirichlet-werke-I-bi-o-L0085}{diviseurs premiers}{dirichlet-werke-I-bi-e-L0085}{prime divisors}{IV, 65}{7}{}
\ApItem{31}{dirichlet-werke-I-bi-o-L0086}{non-résidu biquadratique}{dirichlet-werke-I-bi-e-L0086}{biquadratic non-residue}{IV, 66}{14}{}
\ApItem{32}{dirichlet-werke-I-bi-o-L0086}{résidu biquadratique}{dirichlet-werke-I-bi-e-L0086}{biquadratic residue}{IV, 66}{14}{}
\ApItem{33}{dirichlet-werke-I-bi-o-L0086}{résidu quadratique}{dirichlet-werke-I-bi-e-L0086}{quadratic residue}{IV, 66}{10}{}
\ApItem{34}{dirichlet-werke-I-bi-o-L0087}{loi de réciprocité}{dirichlet-werke-I-bi-e-L0087}{law of reciprocity}{IV, 67}{15}{}
\ApFinish{dirichlet-werke-I-bi-app-D-g2}
\ApBegin{dirichlet-werke-I-bi-app-D-g3}{2}{Glossary   IV 67--V 103}{Dirichlet I\enspace / \enspace 3 / 20}
\ApLabel
\ApItem{35}{dirichlet-werke-I-bi-o-L0087}{signe}{dirichlet-werke-I-bi-e-L0087}{sign}{IV, 67}{16}{The Legendre symbol.}
\ApItem{36}{dirichlet-werke-I-bi-o-L0088}{facteurs simples}{dirichlet-werke-I-bi-e-L0088}{prime factors}{IV, 68}{7}{}
\ApItem{37}{dirichlet-werke-I-bi-o-L0090}{plus grand diviseur commun}{dirichlet-werke-I-bi-e-L0090}{greatest common divisor}{IV, 70}{7}{}
\ApItem{38}{dirichlet-werke-I-bi-o-L0095}{facteur simple}{dirichlet-werke-I-bi-e-L0095}{prime factor}{IV, 75}{7}{}
\ApItem{39}{dirichlet-werke-I-bi-o-L0098}{diviseur quadratique}{dirichlet-werke-I-bi-e-L0098}{quadratic divisor}{IV, 78}{17}{A quadratic form representing divisors of the given form.}
\ApItem{40}{dirichlet-werke-I-bi-o-L0105}{proposition subsidiaire}{dirichlet-werke-I-bi-e-L0105}{subsidiary proposition}{IV, 85}{18}{}
\ApItem{41}{dirichlet-werke-I-bi-o-L0106}{premiers entre eux, comparés deux à deux}{dirichlet-werke-I-bi-e-L0106}{pairwise relatively prime}{IV, 86}{7}{}
\ApItem{42}{dirichlet-werke-I-bi-o-L0107}{impairement pair}{dirichlet-werke-I-bi-e-L0107}{even with an odd half}{IV, 87}{19}{The number is an odd multiple of 2.}
\ApItem{43}{dirichlet-werke-I-bi-o-L0108}{facteur binôme}{dirichlet-werke-I-bi-e-L0108}{binomial factor}{IV, 88}{4}{}
\ApItem{44}{dirichlet-werke-I-bi-o-L0109}{prise au hasard / les signes sont à volonté}{dirichlet-werke-I-bi-e-L0109}{chosen arbitrarily / may choose either sign}{IV, 89}{20}{}
\ApItem{45}{dirichlet-werke-I-bi-o-L0114}{indéterminées}{dirichlet-werke-I-bi-e-L0114}{indeterminates}{IV, 94}{4}{}
\ApItem{46}{dirichlet-werke-I-bi-o-L0119}{démonstrations nouvelles de quelques théorèmes relatifs aux nombres}{dirichlet-werke-I-bi-e-L0119}{new proofs of some theorems in number theory}{V, 99}{21}{}
\ApItem{47}{dirichlet-werke-I-bi-o-L0121}{congruence}{dirichlet-werke-I-bi-e-L0121}{congruence}{V, 101}{7}{}
\ApItem{48}{dirichlet-werke-I-bi-o-L0121}{nombres correspondants (numeri socii)}{dirichlet-werke-I-bi-e-L0121}{corresponding numbers (numeri socii)}{V, 101}{21}{Dirichlet generalizes pairing by a product congruent to a fixed nonzero residue.}
\ApItem{49}{dirichlet-werke-I-bi-o-L0121}{reste}{dirichlet-werke-I-bi-e-L0121}{remainder}{V, 101}{7}{}
\ApItem{50}{dirichlet-werke-I-bi-o-L0122}{résidu quadratique par rapport à / de}{dirichlet-werke-I-bi-e-L0122}{quadratic residue modulo}{V, 102}{10}{}
\ApItem{51}{dirichlet-werke-I-bi-o-L0123}{double signe}{dirichlet-werke-I-bi-e-L0123}{double sign}{V, 103}{22}{}
\ApFinish{dirichlet-werke-I-bi-app-D-g3}
\ApBegin{dirichlet-werke-I-bi-app-D-g4}{2}{Glossary   V 103--VIII 128}{Dirichlet I\enspace / \enspace 4 / 20}
\ApLabel
\ApItem{52}{dirichlet-werke-I-bi-o-L0123}{premier membre}{dirichlet-werke-I-bi-e-L0123}{left-hand side}{V, 103}{7}{}
\ApItem{53}{dirichlet-werke-I-bi-o-L0123}{signe supérieur ou inférieur}{dirichlet-werke-I-bi-e-L0123}{upper or lower sign}{V, 103}{20}{}
\ApItem{54}{dirichlet-werke-I-bi-o-L0125}{analyse indéterminée}{dirichlet-werke-I-bi-e-L0125}{indeterminate analysis}{VI, 105}{5}{}
\ApItem{55}{dirichlet-werke-I-bi-o-L0127}{corollaires}{dirichlet-werke-I-bi-e-L0127}{corollaries}{VI, 107}{21}{}
\ApItem{56}{dirichlet-werke-I-bi-o-L0127}{nombre premier impair}{dirichlet-werke-I-bi-e-L0127}{odd prime}{VI, 107}{21}{}
\ApItem{57}{dirichlet-werke-I-bi-o-L0128}{résidu quadratique de}{dirichlet-werke-I-bi-e-L0128}{quadratic residue modulo}{VI, 108}{10}{The modulus here is the rational prime p.}
\ApItem{58}{dirichlet-werke-I-bi-o-L0128}{signe convenable}{dirichlet-werke-I-bi-e-L0128}{appropriate sign}{VI, 108}{20}{}
\ApItem{59}{dirichlet-werke-I-bi-o-L0131}{intégrales définies}{dirichlet-werke-I-bi-e-L0131}{definite integrals}{VII, 111}{23}{}
\ApItem{60}{dirichlet-werke-I-bi-o-L0131}{intégrales doubles}{dirichlet-werke-I-bi-e-L0131}{double integrals}{VII, 111}{24}{}
\ApItem{61}{dirichlet-werke-I-bi-o-L0131}{partie réelle}{dirichlet-werke-I-bi-e-L0131}{real part}{VII, 111}{25}{}
\ApItem{62}{dirichlet-werke-I-bi-o-L0133}{deux membres}{dirichlet-werke-I-bi-e-L0133}{both sides}{VII, 113}{23}{}
\ApItem{63}{dirichlet-werke-I-bi-o-L0134}{J'accentue maintenant les lettres}{dirichlet-werke-I-bi-e-L0134}{I now put primes on the letters}{VII, 114}{26}{}
\ApItem{64}{dirichlet-werke-I-bi-o-L0139}{séries de sinus et de cosinus}{dirichlet-werke-I-bi-e-L0139}{series of sines and cosines}{VIII, 119}{27}{}
\ApItem{65}{dirichlet-werke-I-bi-o-L0140}{terme général}{dirichlet-werke-I-bi-e-L0140}{general term}{VIII, 120}{28}{}
\ApItem{66}{dirichlet-werke-I-bi-o-L0142}{valeur numérique}{dirichlet-werke-I-bi-e-L0142}{absolute value}{VIII, 122}{29}{}
\ApItem{67}{dirichlet-werke-I-bi-o-L0145}{abstraction faite du signe}{dirichlet-werke-I-bi-e-L0145}{in absolute value}{VIII, 125}{29}{}
\ApItem{68}{dirichlet-werke-I-bi-o-L0148}{solution de continuité}{dirichlet-werke-I-bi-e-L0148}{discontinuity}{VIII, 128}{30}{}
\ApFinish{dirichlet-werke-I-bi-app-D-g4}
\ApBegin{dirichlet-werke-I-bi-app-D-g5}{2}{Glossary   VIII 130--X 166}{Dirichlet I\enspace / \enspace 5 / 20}
\ApLabel
\ApItem{69}{dirichlet-werke-I-bi-o-L0150}{infiniment petit}{dirichlet-werke-I-bi-e-L0150}{infinitely small}{VIII, 130}{30}{}
\ApItem{70}{dirichlet-werke-I-bi-o-L0151}{valeurs extrêmes}{dirichlet-werke-I-bi-e-L0151}{endpoints}{VIII, 131}{31}{}
\ApItem{71}{dirichlet-werke-I-bi-o-L0155}{ganz gesetzlos}{dirichlet-werke-I-bi-e-L0155}{follow no law at all}{IX, 135}{27}{An arbitrary function.}
\ApItem{72}{dirichlet-werke-I-bi-o-L0155}{stetige oder continuirliche Function}{dirichlet-werke-I-bi-e-L0155}{continuous or uninterrupted function}{IX, 135}{30}{}
\ApItem{73}{dirichlet-werke-I-bi-o-L0156}{Abscissenachse}{dirichlet-werke-I-bi-e-L0156}{abscissa axis}{IX, 136}{29}{}
\ApItem{74}{dirichlet-werke-I-bi-o-L0156}{Flächenraum}{dirichlet-werke-I-bi-e-L0156}{area}{IX, 136}{23}{}
\ApItem{75}{dirichlet-werke-I-bi-o-L0156}{Grenzwerth}{dirichlet-werke-I-bi-e-L0156}{limiting value}{IX, 136}{32}{}
\ApItem{76}{dirichlet-werke-I-bi-o-L0156}{Infinitesimalrechnung}{dirichlet-werke-I-bi-e-L0156}{infinitesimal calculus}{IX, 136}{23}{}
\ApItem{77}{dirichlet-werke-I-bi-o-L0159}{Uebergang vom Endlichen zum Unendlichen}{dirichlet-werke-I-bi-e-L0159}{passage from the finite to the infinite}{IX, 139}{32}{}
\ApItem{78}{dirichlet-werke-I-bi-o-L0169}{nie zunimmt}{dirichlet-werke-I-bi-e-L0169}{never increases}{IX, 149}{30}{Non-increasing, allowing constant intervals.}
\ApItem{79}{dirichlet-werke-I-bi-o-L0179}{einwerthig}{dirichlet-werke-I-bi-e-L0179}{has just one value}{IX, 159}{30}{A single-valued function. The prose specifies one value for each x.}
\ApItem{80}{dirichlet-werke-I-bi-o-L0179}{Unterbrechung der Stetigkeit}{dirichlet-werke-I-bi-e-L0179}{discontinuity}{IX, 159}{30}{}
\ApItem{81}{dirichlet-werke-I-bi-o-L0184}{équation aux différences partielles}{dirichlet-werke-I-bi-e-L0184}{partial differential equation}{X, 164}{33}{}
\ApItem{82}{dirichlet-werke-I-bi-o-L0184}{état initial}{dirichlet-werke-I-bi-e-L0184}{initial state}{X, 164}{34}{}
\ApItem{83}{dirichlet-werke-I-bi-o-L0184}{rayonnement latéral}{dirichlet-werke-I-bi-e-L0184}{lateral radiation}{X, 164}{33}{}
\ApItem{84}{dirichlet-werke-I-bi-o-L0186}{constantes arbitraires}{dirichlet-werke-I-bi-e-L0186}{arbitrary constants}{X, 166}{35}{}
\ApItem{85}{dirichlet-werke-I-bi-o-L0186}{intégrales complètes}{dirichlet-werke-I-bi-e-L0186}{complete solutions}{X, 166}{35}{}
\ApFinish{dirichlet-werke-I-bi-app-D-g5}
\ApBegin{dirichlet-werke-I-bi-app-D-g6}{2}{Glossary   X 167--XII 193}{Dirichlet I\enspace / \enspace 6 / 20}
\ApLabel
\ApItem{86}{dirichlet-werke-I-bi-o-L0187}{variable auxiliaire}{dirichlet-werke-I-bi-e-L0187}{auxiliary variable}{X, 167}{34}{}
\ApItem{87}{dirichlet-werke-I-bi-o-L0190}{différentielles secondes}{dirichlet-werke-I-bi-e-L0190}{second derivatives}{X, 170}{35}{}
\ApItem{88}{dirichlet-werke-I-bi-o-L0190}{Intégrant ensuite deux fois par parties}{dirichlet-werke-I-bi-e-L0190}{Then integrate \ldots{} by parts twice}{X, 170}{23}{}
\ApItem{89}{dirichlet-werke-I-bi-o-L0193}{loi de réciprocité}{dirichlet-werke-I-bi-e-L0193}{law of reciprocity}{XI, 173}{15}{}
\ApItem{90}{dirichlet-werke-I-bi-o-L0195}{analyse indéterminée}{dirichlet-werke-I-bi-e-L0195}{indeterminate analysis}{XI, 175}{5}{}
\ApItem{91}{dirichlet-werke-I-bi-o-L0196}{nombre entier complexe}{dirichlet-werke-I-bi-e-L0196}{complex integer}{XI, 176}{36}{A Gaussian integer.}
\ApItem{92}{dirichlet-werke-I-bi-o-L0196}{nombre premier réel}{dirichlet-werke-I-bi-e-L0196}{real prime}{XI, 176}{36}{A rational prime.}
\ApItem{93}{dirichlet-werke-I-bi-o-L0197}{nombre premier complexe}{dirichlet-werke-I-bi-e-L0197}{complex prime}{XI, 177}{36}{A Gaussian prime.}
\ApItem{94}{dirichlet-werke-I-bi-o-L0198}{résidu quadratique de}{dirichlet-werke-I-bi-e-L0198}{quadratic residue of}{XI, 178}{15}{The passage describes two Gaussian integers as residues of one another.}
\ApItem{95}{dirichlet-werke-I-bi-o-L0199}{module}{dirichlet-werke-I-bi-e-L0199}{modulus}{XI, 179}{7}{}
\ApItem{96}{dirichlet-werke-I-bi-o-L0199}{nombre premier de première espèce}{dirichlet-werke-I-bi-e-L0199}{prime of the first kind}{XI, 179}{36}{A rational prime of the form 4n+3, up to unit factors.}
\ApItem{97}{dirichlet-werke-I-bi-o-L0200}{non-résidu}{dirichlet-werke-I-bi-e-L0200}{non-residue}{XI, 180}{15}{}
\ApItem{98}{dirichlet-werke-I-bi-o-L0202}{nombres premiers de seconde espèce}{dirichlet-werke-I-bi-e-L0202}{primes of the second kind}{XI, 182}{36}{Gaussian primes arising from rational primes expressible as a sum of two squares, including the prime above 2.}
\ApItem{99}{dirichlet-werke-I-bi-o-L0205}{facteurs simples}{dirichlet-werke-I-bi-e-L0205}{prime factors}{XI, 185}{36}{}
\ApItem{100}{dirichlet-werke-I-bi-o-L0209}{14ièmes puissances}{dirichlet-werke-I-bi-e-L0209}{14th powers}{XII, 189}{37}{}
\ApItem{101}{dirichlet-werke-I-bi-o-L0211}{premiers entre eux}{dirichlet-werke-I-bi-e-L0211}{relatively prime}{XII, 191}{7}{}
\ApItem{102}{dirichlet-werke-I-bi-o-L0213}{pris deux à deux}{dirichlet-werke-I-bi-e-L0213}{taken in pairs}{XII, 193}{7}{}
\ApFinish{dirichlet-werke-I-bi-app-D-g6}
\ApBegin{dirichlet-werke-I-bi-app-D-g7}{2}{Glossary   XIII 197--XIV 221}{Dirichlet I\enspace / \enspace 7 / 20}
\ApLabel
\ApItem{103}{dirichlet-werke-I-bi-o-L0217}{Formen des ersten und des zweiten Grades}{dirichlet-werke-I-bi-e-L0217}{forms of the first and second degrees}{XIII, 197}{9}{}
\ApItem{104}{dirichlet-werke-I-bi-o-L0218}{dreigliedrigen Form}{dirichlet-werke-I-bi-e-L0218}{trinomial form}{XIII, 198}{17}{}
\ApItem{105}{dirichlet-werke-I-bi-o-L0218}{einfachen Divisoren}{dirichlet-werke-I-bi-e-L0218}{prime divisors}{XIII, 198}{7}{}
\ApItem{106}{dirichlet-werke-I-bi-o-L0218}{Linearform}{dirichlet-werke-I-bi-e-L0218}{linear form}{XIII, 198}{3}{}
\ApItem{107}{dirichlet-werke-I-bi-o-L0219}{quadratischen Divisoren}{dirichlet-werke-I-bi-e-L0219}{quadratic divisors}{XIII, 199}{17}{Quadratic forms representing divisors of another form.}
\ApItem{108}{dirichlet-werke-I-bi-o-L0219}{reducirten quadratischen Formen}{dirichlet-werke-I-bi-e-L0219}{reduced quadratic forms}{XIII, 199}{38}{}
\ApItem{109}{dirichlet-werke-I-bi-o-L0222}{quadratischer Rest oder Nichtrest}{dirichlet-werke-I-bi-e-L0222}{quadratic residue or non-residue}{XIII, 202}{39}{}
\ApItem{110}{dirichlet-werke-I-bi-o-L0222}{Reciprocitätsgesetz}{dirichlet-werke-I-bi-e-L0222}{law of reciprocity}{XIII, 202}{39}{}
\ApItem{111}{dirichlet-werke-I-bi-o-L0227}{biquadratischer Rest oder Nichtrest}{dirichlet-werke-I-bi-e-L0227}{biquadratic residue or non-residue}{XIII, 207}{40}{}
\ApItem{112}{dirichlet-werke-I-bi-o-L0228}{biquadratische Nichtreciprocität}{dirichlet-werke-I-bi-e-L0228}{biquadratic non-reciprocity}{XIII, 208}{41}{Dirichlet's term here for opposite statuses.}
\ApItem{113}{dirichlet-werke-I-bi-o-L0228}{biquadratische Reciprocität}{dirichlet-werke-I-bi-e-L0228}{biquadratic reciprocity}{XIII, 208}{41}{Here the two biquadratic residue statuses of the primes relative to one another agree.}
\ApItem{114}{dirichlet-werke-I-bi-o-L0228}{Klasse}{dirichlet-werke-I-bi-e-L0228}{class}{XIII, 208}{38}{In this passage the two classes distinguish the biquadratic relationships with the fixed prime.}
\ApItem{115}{dirichlet-werke-I-bi-o-L0230}{conjugirte Divisoren}{dirichlet-werke-I-bi-e-L0230}{conjugate divisors}{XIII, 210}{42}{The term denotes the particular pairing of quadratic divisors defined on this page.}
\ApItem{116}{dirichlet-werke-I-bi-o-L0236}{sich selbst conjugirte Divisor}{dirichlet-werke-I-bi-e-L0236}{self-conjugate divisor}{XIII, 216}{42}{The divisor is fixed by the pairing defined on p. 210.}
\ApItem{117}{dirichlet-werke-I-bi-o-L0239}{unbestimmte Gleichungen}{dirichlet-werke-I-bi-e-L0239}{indeterminate equations}{XIV, 219}{38}{}
\ApItem{118}{dirichlet-werke-I-bi-o-L0241}{Kettenbruch}{dirichlet-werke-I-bi-e-L0241}{continued fraction}{XIV, 221}{43}{}
\ApItem{119}{dirichlet-werke-I-bi-o-L0241}{Rationalzahlen}{dirichlet-werke-I-bi-e-L0241}{rational values}{XIV, 221}{38}{}
\ApFinish{dirichlet-werke-I-bi-app-D-g7}
\ApBegin{dirichlet-werke-I-bi-app-D-g8}{2}{Glossary   XIV 222--XVI 259}{Dirichlet I\enspace / \enspace 8 / 20}
\ApLabel
\ApItem{120}{dirichlet-werke-I-bi-o-L0242}{Auflösung / Lösbarkeit}{dirichlet-werke-I-bi-e-L0242}{solution / solvability}{XIV, 222}{38}{Auflösung also appears as solving where it denotes the procedure.}
\ApItem{121}{dirichlet-werke-I-bi-o-L0242}{Fermat'schen Gleichung}{dirichlet-werke-I-bi-e-L0242}{Fermat's equation}{XIV, 222}{44}{Usually called Pell's equation in current literature.}
\ApItem{122}{dirichlet-werke-I-bi-o-L0243}{grössten gemeinschaftlichen Theiler}{dirichlet-werke-I-bi-e-L0243}{greatest common divisors}{XIV, 223}{45}{}
\ApItem{123}{dirichlet-werke-I-bi-o-L0243}{relative Primzahlen}{dirichlet-werke-I-bi-e-L0243}{relatively prime}{XIV, 223}{45}{}
\ApItem{124}{dirichlet-werke-I-bi-o-L0244}{Ausschliessungsmethode}{dirichlet-werke-I-bi-e-L0244}{method of exclusion}{XIV, 224}{46}{}
\ApItem{125}{dirichlet-werke-I-bi-o-L0246}{Doppelgleichung}{dirichlet-werke-I-bi-e-L0246}{double equation}{XIV, 226}{47}{A pair of equations written together with the two signs $\pm$.}
\ApItem{126}{dirichlet-werke-I-bi-o-L0259}{bestimmter Integrale}{dirichlet-werke-I-bi-e-L0259}{definite integrals}{XV, 239}{48}{}
\ApItem{127}{dirichlet-werke-I-bi-o-L0259}{Kreistheilung}{dirichlet-werke-I-bi-e-L0259}{division of the circle}{XV, 239}{49}{Gauss's geometrical division problem. Compare cyclotomy on p. 507.}
\ApItem{128}{dirichlet-werke-I-bi-o-L0259}{reinen quadratischen Gleichung}{dirichlet-werke-I-bi-e-L0259}{pure quadratic equation}{XV, 239}{50}{A quadratic equation lacking the term of first degree.}
\ApItem{129}{dirichlet-werke-I-bi-o-L0259}{zweigliedrigen Gleichungen}{dirichlet-werke-I-bi-e-L0259}{binomial equations}{XV, 239}{49}{}
\ApItem{130}{dirichlet-werke-I-bi-o-L0260}{Product von Sinus}{dirichlet-werke-I-bi-e-L0260}{product of sines}{XV, 240}{51}{}
\ApItem{131}{dirichlet-werke-I-bi-o-L0261}{unaufhörlichem Wachsen}{dirichlet-werke-I-bi-e-L0261}{increases without bound}{XV, 241}{52}{}
\ApItem{132}{dirichlet-werke-I-bi-o-L0265}{Summationsformel}{dirichlet-werke-I-bi-e-L0265}{summation formula}{XV, 245}{47}{}
\ApItem{133}{dirichlet-werke-I-bi-o-L0273}{quadratischer Rest oder Nichtrest}{dirichlet-werke-I-bi-e-L0273}{quadratic residue or non-residue}{XV, 253}{39}{}
\ApItem{134}{dirichlet-werke-I-bi-o-L0276}{Reciprocitätsgesetz}{dirichlet-werke-I-bi-e-L0276}{law of reciprocity}{XV, 256}{39}{}
\ApItem{135}{dirichlet-werke-I-bi-o-L0279}{arcs équidifférents}{dirichlet-werke-I-bi-e-L0279}{arcs in arithmetic progression}{XVI, 259}{51}{}
\ApItem{136}{dirichlet-werke-I-bi-o-L0279}{Extrait}{dirichlet-werke-I-bi-e-L0279}{Extract}{XVI, 259}{53}{}
\ApFinish{dirichlet-werke-I-bi-app-D-g8}
\ApBegin{dirichlet-werke-I-bi-app-D-g9}{2}{Glossary   XVI 259--XIX 283}{Dirichlet I\enspace / \enspace 9 / 20}
\ApLabel
\ApItem{137}{dirichlet-werke-I-bi-o-L0279}{signe supérieur}{dirichlet-werke-I-bi-e-L0279}{upper sign}{XVI, 259}{49}{}
\ApItem{138}{dirichlet-werke-I-bi-o-L0279}{sommation des séries finies ou infinies}{dirichlet-werke-I-bi-e-L0279}{summation of finite or infinite series}{XVI, 259}{47}{}
\ApItem{139}{dirichlet-werke-I-bi-o-L0281}{croissante / décroissante}{dirichlet-werke-I-bi-e-L0281}{increasing / decreasing}{XVI, 261}{48}{}
\ApItem{140}{dirichlet-werke-I-bi-o-L0288}{logarithmes népériens}{dirichlet-werke-I-bi-e-L0288}{natural logarithms}{XVI, 268}{54}{}
\ApItem{141}{dirichlet-werke-I-bi-o-L0293}{intégrales Eulériennes de première et de seconde espèce}{dirichlet-werke-I-bi-e-L0293}{Eulerian integrals of the first and second kinds}{XVII, 273}{55}{The beta and gamma integrals, respectively.}
\ApItem{142}{dirichlet-werke-I-bi-o-L0293}{transcendantes}{dirichlet-werke-I-bi-e-L0293}{transcendental functions}{XVII, 273}{55}{}
\ApItem{143}{dirichlet-werke-I-bi-o-L0294}{développements infinis}{dirichlet-werke-I-bi-e-L0294}{infinite expansions}{XVII, 274}{56}{}
\ApItem{144}{dirichlet-werke-I-bi-o-L0297}{quantité assignable}{dirichlet-werke-I-bi-e-L0297}{assignable quantity}{XVII, 277}{52}{}
\ApItem{145}{dirichlet-werke-I-bi-o-L0297}{singulières}{dirichlet-werke-I-bi-e-L0297}{singular}{XVII, 277}{57}{Cauchy's historical terminology in the discussion of the second integral in (15).}
\ApItem{146}{dirichlet-werke-I-bi-o-L0298}{différentiée logarithmiquement}{dirichlet-werke-I-bi-e-L0298}{differentiate logarithmically}{XVII, 278}{58}{}
\ApItem{147}{dirichlet-werke-I-bi-o-L0299}{Methode der kleinsten Quadrate}{dirichlet-werke-I-bi-e-L0299}{method of least squares}{XVIII, 279}{59}{}
\ApItem{148}{dirichlet-werke-I-bi-o-L0301}{arithmetischen Mittel}{dirichlet-werke-I-bi-e-L0301}{arithmetic mean}{XVIII, 281}{59}{}
\ApItem{149}{dirichlet-werke-I-bi-o-L0301}{Bedingungsgleichungen}{dirichlet-werke-I-bi-e-L0301}{equations of condition}{XVIII, 281}{59}{}
\ApItem{150}{dirichlet-werke-I-bi-o-L0301}{Factorensysteme}{dirichlet-werke-I-bi-e-L0301}{systems of factors}{XVIII, 281}{60}{}
\ApItem{151}{dirichlet-werke-I-bi-o-L0301}{Fehlergrenzen}{dirichlet-werke-I-bi-e-L0301}{error bounds}{XVIII, 281}{59}{}
\ApItem{152}{dirichlet-werke-I-bi-o-L0302}{Beobachtungsfehler}{dirichlet-werke-I-bi-e-L0302}{errors of observation}{XVIII, 282}{59}{}
\ApItem{153}{dirichlet-werke-I-bi-o-L0303}{terme général}{dirichlet-werke-I-bi-e-L0303}{general term}{XIX, 283}{47}{}
\ApFinish{dirichlet-werke-I-bi-app-D-g9}
\ApBegin{dirichlet-werke-I-bi-app-D-g10}{2}{Glossary   XIX 285--XXI 315}{Dirichlet I\enspace / \enspace 10 / 20}
\ApLabel
\ApItem{154}{dirichlet-werke-I-bi-o-L0305}{expression rationnelle et entière}{dirichlet-werke-I-bi-e-L0305}{rational integral expression}{XIX, 285}{61}{A polynomial in the indicated quantities.}
\ApItem{155}{dirichlet-werke-I-bi-o-L0306}{équation aux différences partielles}{dirichlet-werke-I-bi-e-L0306}{partial differential equation}{XIX, 286}{58}{}
\ApItem{156}{dirichlet-werke-I-bi-o-L0308}{coefficient différentiel}{dirichlet-werke-I-bi-e-L0308}{derivative}{XIX, 288}{58}{}
\ApItem{157}{dirichlet-werke-I-bi-o-L0309}{intégration aux différences finies}{dirichlet-werke-I-bi-e-L0309}{finite-difference integration}{XIX, 289}{62}{}
\ApItem{158}{dirichlet-werke-I-bi-o-L0310}{valeur numérique}{dirichlet-werke-I-bi-e-L0310}{absolute value}{XIX, 290}{52}{}
\ApItem{159}{dirichlet-werke-I-bi-o-L0316}{coordonnées rectangulaires}{dirichlet-werke-I-bi-e-L0316}{rectangular coordinates}{XIX, 296}{63}{}
\ApItem{160}{dirichlet-werke-I-bi-o-L0321}{coordonnées polaires sphériques}{dirichlet-werke-I-bi-e-L0321}{spherical polar coordinates}{XIX, 301}{63}{}
\ApItem{161}{dirichlet-werke-I-bi-o-L0321}{petit cercle}{dirichlet-werke-I-bi-e-L0321}{small circle}{XIX, 301}{64}{}
\ApItem{162}{dirichlet-werke-I-bi-o-L0322}{cercle infiniment petit}{dirichlet-werke-I-bi-e-L0322}{infinitely small circle}{XIX, 302}{64}{}
\ApItem{163}{dirichlet-werke-I-bi-o-L0323}{quatre droits}{dirichlet-werke-I-bi-e-L0323}{four right angles}{XIX, 303}{64}{}
\ApItem{164}{dirichlet-werke-I-bi-o-L0329}{Differenz der Progression}{dirichlet-werke-I-bi-e-L0329}{common difference of the progression}{XX, 309}{47}{}
\ApItem{165}{dirichlet-werke-I-bi-o-L0329}{höhere Arithmetik}{dirichlet-werke-I-bi-e-L0329}{higher arithmetic}{XX, 309}{65}{}
\ApItem{166}{dirichlet-werke-I-bi-o-L0329}{Linearformen der einfachen Divisoren}{dirichlet-werke-I-bi-e-L0329}{linear forms of the prime divisors}{XX, 309}{66}{The arithmetic progressions containing primes represented by the respective quadratic forms.}
\ApItem{167}{dirichlet-werke-I-bi-o-L0330}{Index}{dirichlet-werke-I-bi-e-L0330}{index}{XX, 310}{67}{}
\ApItem{168}{dirichlet-werke-I-bi-o-L0330}{primitive Wurzel}{dirichlet-werke-I-bi-e-L0330}{primitive root}{XX, 310}{67}{}
\ApItem{169}{dirichlet-werke-I-bi-o-L0332}{Summe der reciproken Primzahlen}{dirichlet-werke-I-bi-e-L0332}{sum of the reciprocals of the primes}{XX, 312}{68}{}
\ApItem{170}{dirichlet-werke-I-bi-o-L0335}{gemeinschaftlichen Factor}{dirichlet-werke-I-bi-e-L0335}{common factor}{XXI, 315}{45}{}
\ApFinish{dirichlet-werke-I-bi-app-D-g10}
\ApBegin{dirichlet-werke-I-bi-app-D-g11}{2}{Glossary   XXI 315--XXIII 354}{Dirichlet I\enspace / \enspace 11 / 20}
\ApLabel
\ApItem{171}{dirichlet-werke-I-bi-o-L0335}{unbegrenzte arithmetische Reihe}{dirichlet-werke-I-bi-e-L0335}{infinite arithmetic progression}{XXI, 315}{68}{}
\ApItem{172}{dirichlet-werke-I-bi-o-L0336}{primitive Wurzel}{dirichlet-werke-I-bi-e-L0336}{primitive root}{XXI, 316}{67}{}
\ApItem{173}{dirichlet-werke-I-bi-o-L0337}{Index}{dirichlet-werke-I-bi-e-L0337}{index}{XXI, 317}{67}{}
\ApItem{174}{dirichlet-werke-I-bi-o-L0337}{Nichtquadratrest}{dirichlet-werke-I-bi-e-L0337}{quadratic non-residue}{XXI, 317}{39}{}
\ApItem{175}{dirichlet-werke-I-bi-o-L0337}{Quadratrest}{dirichlet-werke-I-bi-e-L0337}{quadratic residue}{XXI, 317}{39}{}
\ApItem{176}{dirichlet-werke-I-bi-o-L0341}{unendlich kleines}{dirichlet-werke-I-bi-e-L0341}{infinitely small}{XXI, 321}{52}{}
\ApItem{177}{dirichlet-werke-I-bi-o-L0345}{Kreistheilung}{dirichlet-werke-I-bi-e-L0345}{division of the circle}{XXI, 325}{49}{}
\ApItem{178}{dirichlet-werke-I-bi-o-L0353}{Potenzreste}{dirichlet-werke-I-bi-e-L0353}{power residues}{XXI, 333}{42}{}
\ApItem{179}{dirichlet-werke-I-bi-o-L0355}{System der Indices}{dirichlet-werke-I-bi-e-L0355}{system of indices}{XXI, 335}{67}{}
\ApItem{180}{dirichlet-werke-I-bi-o-L0362}{positiven oder negativen Determinante}{dirichlet-werke-I-bi-e-L0362}{positive or negative determinant}{XXI, 342}{38}{For the Gaussian form $ax^2 + 2bxy + cy^2$ the determinant is $b^2 - ac$, one quarter of the modern discriminant.}
\ApItem{181}{dirichlet-werke-I-bi-o-L0365}{équations binômes}{dirichlet-werke-I-bi-e-L0365}{binomial equations}{XXII, 345}{49}{}
\ApItem{182}{dirichlet-werke-I-bi-o-L0365}{fonctions circulaires}{dirichlet-werke-I-bi-e-L0365}{trigonometric functions}{XXII, 345}{49}{}
\ApItem{183}{dirichlet-werke-I-bi-o-L0365}{fraction continue périodique}{dirichlet-werke-I-bi-e-L0365}{periodic continued fraction}{XXII, 345}{43}{}
\ApItem{184}{dirichlet-werke-I-bi-o-L0368}{extrêmes}{dirichlet-werke-I-bi-e-L0368}{extremal terms}{XXII, 348}{47}{Here the outermost terms in the polynomial, of highest and lowest degree.}
\ApItem{185}{dirichlet-werke-I-bi-o-L0370}{fonction entière}{dirichlet-werke-I-bi-e-L0370}{polynomial}{XXII, 350}{61}{}
\ApItem{186}{dirichlet-werke-I-bi-o-L0373}{asymptotische Gesetz}{dirichlet-werke-I-bi-e-L0373}{asymptotic law}{XXIII, 353}{69}{Here introduced by the ratio of the two functions tending to unity.}
\ApItem{187}{dirichlet-werke-I-bi-o-L0374}{Anzahl der Divisoren}{dirichlet-werke-I-bi-e-L0374}{number of divisors}{XXIII, 354}{69}{}
\ApFinish{dirichlet-werke-I-bi-app-D-g11}
\ApBegin{dirichlet-werke-I-bi-app-D-g12}{2}{Glossary   XXIII 354--XXV 380}{Dirichlet I\enspace / \enspace 12 / 20}
\ApLabel
\ApItem{188}{dirichlet-werke-I-bi-o-L0374}{mittleren Werth}{dirichlet-werke-I-bi-e-L0374}{mean value}{XXIII, 354}{69}{}
\ApItem{189}{dirichlet-werke-I-bi-o-L0375}{echter Bruch}{dirichlet-werke-I-bi-e-L0375}{proper fraction}{XXIII, 355}{47}{}
\ApItem{190}{dirichlet-werke-I-bi-o-L0379}{loi de réciprocité}{dirichlet-werke-I-bi-e-L0379}{law of reciprocity}{XXIV, 359}{39}{}
\ApItem{191}{dirichlet-werke-I-bi-o-L0380}{Analyse infinitésimale}{dirichlet-werke-I-bi-e-L0380}{infinitesimal analysis}{XXIV, 360}{70}{}
\ApItem{192}{dirichlet-werke-I-bi-o-L0380}{Arithmétique transcendante}{dirichlet-werke-I-bi-e-L0380}{transcendental arithmetic}{XXIV, 360}{70}{Historical term for higher arithmetic, the theory of numbers.}
\ApItem{193}{dirichlet-werke-I-bi-o-L0381}{équivalence impropre}{dirichlet-werke-I-bi-e-L0381}{improper equivalence}{XXIV, 361}{38}{}
\ApItem{194}{dirichlet-werke-I-bi-o-L0381}{équivalence propre}{dirichlet-werke-I-bi-e-L0381}{proper equivalence}{XXIV, 361}{38}{}
\ApItem{195}{dirichlet-werke-I-bi-o-L0385}{coefficient moyen}{dirichlet-werke-I-bi-e-L0385}{middle coefficient}{XXIV, 365}{38}{}
\ApItem{196}{dirichlet-werke-I-bi-o-L0385}{forme ambiguë}{dirichlet-werke-I-bi-e-L0385}{ambiguous form}{XXIV, 365}{38}{}
\ApItem{197}{dirichlet-werke-I-bi-o-L0387}{genres}{dirichlet-werke-I-bi-e-L0387}{genera}{XXIV, 367}{38}{}
\ApItem{198}{dirichlet-werke-I-bi-o-L0392}{expression-limite}{dirichlet-werke-I-bi-e-L0392}{limiting expression}{XXIV, 372}{69}{}
\ApItem{199}{dirichlet-werke-I-bi-o-L0397}{ellipsoïdes homogènes}{dirichlet-werke-I-bi-e-L0397}{homogeneous ellipsoids}{XXV, 377}{71}{}
\ApItem{200}{dirichlet-werke-I-bi-o-L0397}{étendue des intégrations}{dirichlet-werke-I-bi-e-L0397}{range of integration}{XXV, 377}{72}{}
\ApItem{201}{dirichlet-werke-I-bi-o-L0397}{quadratures}{dirichlet-werke-I-bi-e-L0397}{quadratures}{XXV, 377}{72}{}
\ApItem{202}{dirichlet-werke-I-bi-o-L0398}{composante de l'attraction}{dirichlet-werke-I-bi-e-L0398}{component of attraction}{XXV, 378}{71}{}
\ApItem{203}{dirichlet-werke-I-bi-o-L0400}{moments d'inertie}{dirichlet-werke-I-bi-e-L0400}{moments of inertia}{XXV, 380}{72}{}
\ApItem{204}{dirichlet-werke-I-bi-o-L0400}{points correspondants}{dirichlet-werke-I-bi-e-L0400}{corresponding points}{XXV, 380}{71}{}
\ApFinish{dirichlet-werke-I-bi-app-D-g12}
\ApBegin{dirichlet-werke-I-bi-app-D-g13}{2}{Glossary   XXVI 381--XXVII 409}{Dirichlet I\enspace / \enspace 13 / 20}
\ApLabel
\ApItem{205}{dirichlet-werke-I-bi-o-L0401}{Bestimmung vielfacher Integrale}{dirichlet-werke-I-bi-e-L0401}{evaluating multiple integrals}{XXVI, 381}{72}{}
\ApItem{206}{dirichlet-werke-I-bi-o-L0403}{discontinuirliche Functionen}{dirichlet-werke-I-bi-e-L0403}{discontinuous functions}{XXVI, 383}{73}{}
\ApItem{207}{dirichlet-werke-I-bi-o-L0404}{discontinuirlichen Factor}{dirichlet-werke-I-bi-e-L0404}{discontinuous factor}{XXVI, 384}{73}{The factor used on p. 384 is unity in the interior of the ellipsoid and zero outside.}
\ApItem{208}{dirichlet-werke-I-bi-o-L0404}{halben Hauptaxen}{dirichlet-werke-I-bi-e-L0404}{principal semiaxes}{XXVI, 384}{71}{}
\ApItem{209}{dirichlet-werke-I-bi-o-L0405}{Dichtigkeit}{dirichlet-werke-I-bi-e-L0405}{density}{XXVI, 385}{63}{}
\ApItem{210}{dirichlet-werke-I-bi-o-L0405}{rationale ganze Function}{dirichlet-werke-I-bi-e-L0405}{polynomial}{XXVI, 385}{61}{}
\ApItem{211}{dirichlet-werke-I-bi-o-L0406}{Differentialquotienten}{dirichlet-werke-I-bi-e-L0406}{derivative}{XXVI, 386}{58}{}
\ApItem{212}{dirichlet-werke-I-bi-o-L0409}{körperlichen Inhaltes / Schwerpunktes / Trägheitsmomentes}{dirichlet-werke-I-bi-e-L0409}{volume / centre of gravity / moment of inertia}{XXVI, 389}{72}{}
\ApItem{213}{dirichlet-werke-I-bi-o-L0409}{Quadraturen}{dirichlet-werke-I-bi-e-L0409}{quadratures}{XXVI, 389}{72}{}
\ApItem{214}{dirichlet-werke-I-bi-o-L0415}{numerischen oder absoluten Werth}{dirichlet-werke-I-bi-e-L0415}{numerical or absolute value}{XXVII, 395}{52}{}
\ApItem{215}{dirichlet-werke-I-bi-o-L0415}{völlig bestimmten}{dirichlet-werke-I-bi-e-L0415}{completely determinate}{XXVII, 395}{48}{}
\ApItem{216}{dirichlet-werke-I-bi-o-L0418}{Integrale der ersten Gattung / der zweiten}{dirichlet-werke-I-bi-e-L0418}{integrals of the first kind / of the second}{XXVII, 398}{55}{Euler's beta and gamma integrals, respectively.}
\ApItem{217}{dirichlet-werke-I-bi-o-L0418}{vieldeutig}{dirichlet-werke-I-bi-e-L0418}{multivalued}{XXVII, 398}{54}{}
\ApItem{218}{dirichlet-werke-I-bi-o-L0423}{ächter Bruch}{dirichlet-werke-I-bi-e-L0423}{proper fraction}{XXVII, 403}{47}{}
\ApItem{219}{dirichlet-werke-I-bi-o-L0424}{partiellen Differentialquotienten}{dirichlet-werke-I-bi-e-L0424}{partial derivative}{XXVII, 404}{58}{}
\ApItem{220}{dirichlet-werke-I-bi-o-L0429}{Elementarwirkung}{dirichlet-werke-I-bi-e-L0429}{action between elements}{XXVII, 409}{74}{}
\ApItem{221}{dirichlet-werke-I-bi-o-L0429}{Hülfsintegralen}{dirichlet-werke-I-bi-e-L0429}{auxiliary integrals}{XXVII, 409}{74}{}
\ApFinish{dirichlet-werke-I-bi-app-D-g13}
\ApBegin{dirichlet-werke-I-bi-app-D-g14}{2}{Glossary   XXVII 410--XXVIII 433}{Dirichlet I\enspace / \enspace 14 / 20}
\ApLabel
\ApItem{222}{dirichlet-werke-I-bi-o-L0430}{conjugirten Durchmessern}{dirichlet-werke-I-bi-e-L0430}{conjugate diameters}{XXVII, 410}{75}{}
\ApItem{223}{dirichlet-werke-I-bi-o-L0430}{schiefwinkliger Coordinaten}{dirichlet-werke-I-bi-e-L0430}{oblique coordinates}{XXVII, 410}{75}{}
\ApItem{224}{dirichlet-werke-I-bi-o-L0433}{analyse infinitésimale}{dirichlet-werke-I-bi-e-L0433}{infinitesimal analysis}{XXVIII, 413}{76}{}
\ApItem{225}{dirichlet-werke-I-bi-o-L0433}{formes quadratiques}{dirichlet-werke-I-bi-e-L0433}{quadratic forms}{XXVIII, 413}{77}{}
\ApItem{226}{dirichlet-werke-I-bi-o-L0434}{formes du second degré}{dirichlet-werke-I-bi-e-L0434}{quadratic forms (forms of the second degree)}{XXVIII, 414}{77}{}
\ApItem{227}{dirichlet-werke-I-bi-o-L0433}{progression arithmétique indéfinie}{dirichlet-werke-I-bi-e-L0433}{infinite arithmetic progression}{XXVIII, 413}{78}{}
\ApItem{228}{dirichlet-werke-I-bi-o-L0441}{résidu quadratique}{dirichlet-werke-I-bi-e-L0441}{quadratic residue}{XXVIII, 421}{79}{}
\ApItem{229}{dirichlet-werke-I-bi-o-L0442}{non-résidu quadratique}{dirichlet-werke-I-bi-e-L0442}{quadratic non-residue}{XXVIII, 422}{79}{}
\ApItem{230}{dirichlet-werke-I-bi-o-L0443}{ordre proprement primitif; ordre improprement primitif}{dirichlet-werke-I-bi-e-L0443}{properly primitive order; improperly primitive order}{XXVIII, 423}{77}{}
\ApItem{231}{dirichlet-werke-I-bi-o-L0444}{diviseurs quadratiques}{dirichlet-werke-I-bi-e-L0444}{quadratic divisors}{XXVIII, 424}{80}{}
\ApItem{232}{dirichlet-werke-I-bi-o-L0444}{équivalence propre; impropre}{dirichlet-werke-I-bi-e-L0444}{proper equivalence; improper equivalence}{XXVIII, 424}{77}{}
\ApItem{233}{dirichlet-werke-I-bi-o-L0444}{système complet des formes différentes}{dirichlet-werke-I-bi-e-L0444}{complete system of distinct forms}{XXVIII, 424}{77}{}
\ApItem{234}{dirichlet-werke-I-bi-o-L0445}{caractère particulier; caractère complet}{dirichlet-werke-I-bi-e-L0445}{particular character; complete character}{XXVIII, 425}{77}{}
\ApItem{235}{dirichlet-werke-I-bi-o-L0448}{genres}{dirichlet-werke-I-bi-e-L0448}{genera}{XXVIII, 428}{77}{}
\ApItem{236}{dirichlet-werke-I-bi-o-L0450}{diviseurs premiers inégaux}{dirichlet-werke-I-bi-e-L0450}{distinct prime divisors}{XXVIII, 430}{81}{}
\ApItem{237}{dirichlet-werke-I-bi-o-L0451}{facteurs simples inégaux}{dirichlet-werke-I-bi-e-L0451}{distinct prime factors}{XXVIII, 431}{81}{}
\ApItem{238}{dirichlet-werke-I-bi-o-L0453}{formes contiguës}{dirichlet-werke-I-bi-e-L0453}{adjacent forms}{XXVIII, 433}{77}{Successive reduced forms in the period of a class.}
\ApFinish{dirichlet-werke-I-bi-app-D-g14}
\ApBegin{dirichlet-werke-I-bi-app-D-g15}{2}{Glossary   XXVIII 434--XXVIII 478}{Dirichlet I\enspace / \enspace 15 / 20}
\ApLabel
\ApItem{239}{dirichlet-werke-I-bi-o-L0454}{groupes partiels}{dirichlet-werke-I-bi-e-L0454}{parts}{XXVIII, 434}{82}{}
\ApItem{240}{dirichlet-werke-I-bi-o-L0455}{groupe partiel}{dirichlet-werke-I-bi-e-L0455}{part of the group}{XXVIII, 435}{82}{}
\ApItem{241}{dirichlet-werke-I-bi-o-L0457}{impairement paire}{dirichlet-werke-I-bi-e-L0457}{oddly even}{XXVIII, 437}{77}{Even with odd half.}
\ApItem{242}{dirichlet-werke-I-bi-o-L0466}{facteur général; terme général}{dirichlet-werke-I-bi-e-L0466}{general factor; general term}{XXVIII, 446}{83}{}
\ApItem{243}{dirichlet-werke-I-bi-o-L0470}{somme partielle}{dirichlet-werke-I-bi-e-L0470}{partial sum}{XXVIII, 450}{83}{Here the sum over one system of simultaneous residue classes.}
\ApItem{244}{dirichlet-werke-I-bi-o-L0474}{secteur hyperbolique}{dirichlet-werke-I-bi-e-L0474}{hyperbolic sector}{XXVIII, 454}{84}{}
\ApItem{245}{dirichlet-werke-I-bi-o-L0476}{ordre improprement primitif}{dirichlet-werke-I-bi-e-L0476}{improperly primitive order}{XXVIII, 456}{77}{}
\ApItem{246}{dirichlet-werke-I-bi-o-L0478}{genre}{dirichlet-werke-I-bi-e-L0478}{genus}{XXVIII, 458}{77}{}
\ApItem{247}{dirichlet-werke-I-bi-o-L0478}{ordre proprement primitif}{dirichlet-werke-I-bi-e-L0478}{properly primitive order}{XXVIII, 458}{77}{}
\ApItem{248}{dirichlet-werke-I-bi-o-L0479}{caractère complet}{dirichlet-werke-I-bi-e-L0479}{complete character}{XXVIII, 459}{77}{}
\ApItem{249}{dirichlet-werke-I-bi-o-L0480}{progression arithmétique}{dirichlet-werke-I-bi-e-L0480}{arithmetic progression}{XXVIII, 460}{78}{}
\ApItem{250}{dirichlet-werke-I-bi-o-L0482}{formes de première et de seconde espèce}{dirichlet-werke-I-bi-e-L0482}{forms of the first and second kinds}{XXVIII, 462}{77}{Dirichlet's names for the properly and improperly primitive forms of XXVIII.}
\ApItem{251}{dirichlet-werke-I-bi-o-L0483}{diviseurs simples}{dirichlet-werke-I-bi-e-L0483}{prime divisors}{XXVIII, 463}{81}{}
\ApItem{252}{dirichlet-werke-I-bi-o-L0487}{coefficients moyens}{dirichlet-werke-I-bi-e-L0487}{middle coefficients}{XXVIII, 467}{77}{}
\ApItem{253}{dirichlet-werke-I-bi-o-L0487}{séries de première espèce}{dirichlet-werke-I-bi-e-L0487}{series of the first kind}{XXVIII, 467}{83}{Absolutely convergent series, in Dirichlet's classification.}
\ApItem{254}{dirichlet-werke-I-bi-o-L0493}{fractions rationnelles}{dirichlet-werke-I-bi-e-L0493}{rational fractions}{XXVIII, 473}{84}{}
\ApItem{255}{dirichlet-werke-I-bi-o-L0498}{résidus et les non-résidus quadratiques}{dirichlet-werke-I-bi-e-L0498}{quadratic residues and non-residues}{XXVIII, 478}{79}{}
\ApFinish{dirichlet-werke-I-bi-app-D-g15}
\ApBegin{dirichlet-werke-I-bi-app-D-g16}{2}{Glossary   XXVIII 494--XXXI 515}{Dirichlet I\enspace / \enspace 16 / 20}
\ApLabel
\ApItem{256}{dirichlet-werke-I-bi-o-L0514}{équation binôme}{dirichlet-werke-I-bi-e-L0514}{binomial equation}{XXVIII, 494}{85}{}
\ApItem{257}{dirichlet-werke-I-bi-o-L0514}{racines non-primitives}{dirichlet-werke-I-bi-e-L0514}{non-primitive roots}{XXVIII, 494}{85}{}
\ApItem{258}{dirichlet-werke-I-bi-o-L0519}{regelmässig (determinans regularis)}{dirichlet-werke-I-bi-e-L0519}{regular determinant}{XXIX, 499}{77}{}
\ApItem{259}{dirichlet-werke-I-bi-o-L0520}{entgegengesetzte Formen}{dirichlet-werke-I-bi-e-L0520}{opposite forms}{XXIX, 500}{77}{}
\ApItem{260}{dirichlet-werke-I-bi-o-L0520}{Hauptform}{dirichlet-werke-I-bi-e-L0520}{principal form}{XXIX, 500}{77}{}
\ApItem{261}{dirichlet-werke-I-bi-o-L0520}{Zusammensetzung der Formen}{dirichlet-werke-I-bi-e-L0520}{composition of forms}{XXIX, 500}{77}{}
\ApItem{262}{dirichlet-werke-I-bi-o-L0525}{stetig veränderlicher Grössen}{dirichlet-werke-I-bi-e-L0525}{continuously varying quantities}{XXX, 505}{84}{}
\ApItem{263}{dirichlet-werke-I-bi-o-L0527}{biquadratischen Reste}{dirichlet-werke-I-bi-e-L0527}{biquadratic residues}{XXX, 507}{86}{}
\ApItem{264}{dirichlet-werke-I-bi-o-L0527}{Kreistheilung}{dirichlet-werke-I-bi-e-L0527}{cyclotomy}{XXX, 507}{85}{The theory of the auxiliary equations for the division of the circle.}
\ApItem{265}{dirichlet-werke-I-bi-o-L0528}{Theilung der Lemniscate}{dirichlet-werke-I-bi-e-L0528}{division of the lemniscate}{XXX, 508}{87}{}
\ApItem{266}{dirichlet-werke-I-bi-o-L0532}{complexe ganze Zahl}{dirichlet-werke-I-bi-e-L0532}{complex integer}{XXXI, 512}{86}{Gaussian integer in modern terminology.}
\ApItem{267}{dirichlet-werke-I-bi-o-L0532}{incongruenter Zahlen}{dirichlet-werke-I-bi-e-L0532}{incongruent numbers}{XXXI, 512}{88}{}
\ApItem{268}{dirichlet-werke-I-bi-o-L0532}{zusammengehörig}{dirichlet-werke-I-bi-e-L0532}{associated}{XXXI, 512}{86}{Related by multiplication by a unit.}
\ApItem{269}{dirichlet-werke-I-bi-o-L0534}{Potenzreste}{dirichlet-werke-I-bi-e-L0534}{power residues}{XXXI, 514}{89}{}
\ApItem{270}{dirichlet-werke-I-bi-o-L0534}{primär}{dirichlet-werke-I-bi-e-L0534}{primary}{XXXI, 514}{86}{In XXXI, the odd associate congruent to 1 modulo 2+2i.}
\ApItem{271}{dirichlet-werke-I-bi-o-L0534}{zum Exponenten gehören}{dirichlet-werke-I-bi-e-L0534}{belongs to the exponent}{XXXI, 514}{90}{The exponent is the multiplicative order modulo the specified modulus.}
\ApItem{272}{dirichlet-werke-I-bi-o-L0535}{primitive Wurzel}{dirichlet-werke-I-bi-e-L0535}{primitive root}{XXXI, 515}{90}{}
\ApFinish{dirichlet-werke-I-bi-app-D-g16}
\ApBegin{dirichlet-werke-I-bi-app-D-g17}{2}{Glossary   XXXI 515--XXXII 541}{Dirichlet I\enspace / \enspace 17 / 20}
\ApLabel
\ApItem{273}{dirichlet-werke-I-bi-o-L0535}{zweigliedrige Primzahl}{dirichlet-werke-I-bi-e-L0535}{binomial prime}{XXXI, 515}{86}{Binomial primes have both components nonzero.}
\ApItem{274}{dirichlet-werke-I-bi-o-L0536}{eingliedrige Primzahl}{dirichlet-werke-I-bi-e-L0536}{monomial prime}{XXXI, 516}{86}{Monomial primes have one component zero.}
\ApItem{275}{dirichlet-werke-I-bi-o-L0543}{Indices / System der Indices}{dirichlet-werke-I-bi-e-L0543}{indices / system of indices}{XXXI, 523}{90}{}
\ApItem{276}{dirichlet-werke-I-bi-o-L0546}{Partialreihe}{dirichlet-werke-I-bi-e-L0546}{partial series}{XXXI, 526}{78}{A subseries over a fixed residue class.}
\ApItem{277}{dirichlet-werke-I-bi-o-L0548}{Neper'sche Logarithmen}{dirichlet-werke-I-bi-e-L0548}{Neper's logarithms}{XXXI, 528}{91}{Natural logarithms in this context.}
\ApItem{278}{dirichlet-werke-I-bi-o-L0551}{Anzahl der Classen}{dirichlet-werke-I-bi-e-L0551}{number of classes}{XXXI, 531}{92}{}
\ApItem{279}{dirichlet-werke-I-bi-o-L0555}{formes quadratiques}{dirichlet-werke-I-bi-e-L0555}{quadratic forms}{XXXII, 535}{77}{}
\ApItem{280}{dirichlet-werke-I-bi-o-L0556}{cas-limite}{dirichlet-werke-I-bi-e-L0556}{limiting case}{XXXII, 536}{84}{}
\ApItem{281}{dirichlet-werke-I-bi-o-L0556}{suites infinies doubles}{dirichlet-werke-I-bi-e-L0556}{infinite double series}{XXXII, 536}{83}{}
\ApItem{282}{dirichlet-werke-I-bi-o-L0558}{fonction elliptique complète de première espèce}{dirichlet-werke-I-bi-e-L0558}{complete elliptic function of the first kind}{XXXII, 538}{93}{The historical terminology refers to the complete elliptic integral of the first kind.}
\ApItem{283}{dirichlet-werke-I-bi-o-L0559}{associés}{dirichlet-werke-I-bi-e-L0559}{associated}{XXXII, 539}{86}{}
\ApItem{284}{dirichlet-werke-I-bi-o-L0560}{conjugués}{dirichlet-werke-I-bi-e-L0560}{conjugates}{XXXII, 540}{86}{}
\ApItem{285}{dirichlet-werke-I-bi-o-L0559}{monôme / binôme}{dirichlet-werke-I-bi-e-L0559}{monomial / binomial}{XXXII, 539}{94}{Dirichlet's terms for a complex number with one component zero or both components nonzero, respectively.}
\ApItem{286}{dirichlet-werke-I-bi-o-L0559}{nombre complexe}{dirichlet-werke-I-bi-e-L0559}{complex number}{XXXII, 539}{87}{}
\ApItem{287}{dirichlet-werke-I-bi-o-L0559}{norme}{dirichlet-werke-I-bi-e-L0559}{norm}{XXXII, 539}{86}{For $a + bi$, the norm is $a^2 + b^2$.}
\ApItem{288}{dirichlet-werke-I-bi-o-L0560}{entier complexe}{dirichlet-werke-I-bi-e-L0560}{complex integer}{XXXII, 540}{86}{Gaussian integer in modern terminology.}
\ApItem{289}{dirichlet-werke-I-bi-o-L0561}{plus grand diviseur commun}{dirichlet-werke-I-bi-e-L0561}{greatest common divisor}{XXXII, 541}{86}{}
\ApFinish{dirichlet-werke-I-bi-app-D-g17}
\ApBegin{dirichlet-werke-I-bi-app-D-g18}{2}{Glossary   XXXII 542--XXXII 584}{Dirichlet I\enspace / \enspace 18 / 20}
\ApLabel
\ApItem{290}{dirichlet-werke-I-bi-o-L0562}{facteurs simples}{dirichlet-werke-I-bi-e-L0562}{prime factors}{XXXII, 542}{86}{}
\ApItem{291}{dirichlet-werke-I-bi-o-L0562}{nombre premier absolu}{dirichlet-werke-I-bi-e-L0562}{prime in the absolute sense}{XXXII, 542}{86}{The prime element property for divisibility of a product.}
\ApItem{292}{dirichlet-werke-I-bi-o-L0565}{impair / semi-pair / pair}{dirichlet-werke-I-bi-e-L0565}{odd / semi-even / even}{XXXII, 545}{86}{The three cases are determined by the exponent of 1+i dividing the Gaussian integer, zero, one, or at least two.}
\ApItem{293}{dirichlet-werke-I-bi-o-L0565}{nombre primaire}{dirichlet-werke-I-bi-e-L0565}{primary number}{XXXII, 545}{86}{The convention in XXXII chooses the associate with real component congruent to 1 modulo 4 and even imaginary component, for odd integers.}
\ApItem{294}{dirichlet-werke-I-bi-o-L0566}{système de résidus}{dirichlet-werke-I-bi-e-L0566}{system of residues}{XXXII, 546}{81}{}
\ApItem{295}{dirichlet-werke-I-bi-o-L0570}{résidu ou non-résidu quadratique}{dirichlet-werke-I-bi-e-L0570}{quadratic residue or non-residue}{XXXII, 550}{86}{}
\ApItem{296}{dirichlet-werke-I-bi-o-L0577}{loi de réciprocité}{dirichlet-werke-I-bi-e-L0577}{law of reciprocity}{XXXII, 557}{86}{}
\ApItem{297}{dirichlet-werke-I-bi-o-L0585}{déterminant}{dirichlet-werke-I-bi-e-L0585}{determinant}{XXXII, 565}{77}{Dirichlet's determinant of $ax^2 + 2bxy + cy^2$ is $b^2 - ac$.}
\ApItem{298}{dirichlet-werke-I-bi-o-L0585}{forme quadratique binaire}{dirichlet-werke-I-bi-e-L0585}{binary quadratic form}{XXXII, 565}{92}{}
\ApItem{299}{dirichlet-werke-I-bi-o-L0586}{contenue sous}{dirichlet-werke-I-bi-e-L0586}{contained in}{XXXII, 566}{77}{}
\ApItem{300}{dirichlet-werke-I-bi-o-L0587}{substitution propre / impropre}{dirichlet-werke-I-bi-e-L0587}{proper / improper substitution}{XXXII, 567}{77}{}
\ApItem{301}{dirichlet-werke-I-bi-o-L0588}{équivalence propre / impropre}{dirichlet-werke-I-bi-e-L0588}{proper / improper equivalence}{XXXII, 568}{77}{}
\ApItem{302}{dirichlet-werke-I-bi-o-L0589}{première, seconde, troisième espèce}{dirichlet-werke-I-bi-e-L0589}{first, second, third kind}{XXXII, 569}{92}{The kinds are distinguished by the greatest common divisor of a, 2b and c, with that of a, b and c taken to be 1.}
\ApItem{303}{dirichlet-werke-I-bi-o-L0589}{substitution composée}{dirichlet-werke-I-bi-e-L0589}{composite substitution}{XXXII, 569}{81}{}
\ApItem{304}{dirichlet-werke-I-bi-o-L0595}{représenté par la forme donnée}{dirichlet-werke-I-bi-e-L0595}{represented by the given form}{XXXII, 575}{92}{}
\ApItem{305}{dirichlet-werke-I-bi-o-L0596}{appartient à la valeur}{dirichlet-werke-I-bi-e-L0596}{belongs to the value}{XXXII, 576}{92}{Here a representation is attached to a root of a determinant congruence.}
\ApItem{306}{dirichlet-werke-I-bi-o-L0604}{groupe fondamental}{dirichlet-werke-I-bi-e-L0604}{fundamental group}{XXXII, 584}{92}{The fundamental group is a group of solutions of the associated indeterminate equation.}
\ApFinish{dirichlet-werke-I-bi-app-D-g18}
\ApBegin{dirichlet-werke-I-bi-app-D-g19}{2}{Glossary   XXXII 585--XXXII 618}{Dirichlet I\enspace / \enspace 19 / 20}
\ApLabel
\ApItem{307}{dirichlet-werke-I-bi-o-L0605}{solutions fondamentales}{dirichlet-werke-I-bi-e-L0605}{fundamental solution}{XXXII, 585}{92}{}
\ApItem{308}{dirichlet-werke-I-bi-o-L0609}{formes quadratiques qui appartiennent à la première espèce}{dirichlet-werke-I-bi-e-L0609}{quadratic forms of the first kind}{XXXII, 589}{92}{}
\ApItem{309}{dirichlet-werke-I-bi-o-L0609}{norme}{dirichlet-werke-I-bi-e-L0609}{norm}{XXXII, 589}{86}{}
\ApItem{310}{dirichlet-werke-I-bi-o-L0610}{groupe de représentations}{dirichlet-werke-I-bi-e-L0610}{group of representations}{XXXII, 590}{92}{}
\ApItem{311}{dirichlet-werke-I-bi-o-L0612}{système de résidus}{dirichlet-werke-I-bi-e-L0612}{system of residues}{XXXII, 592}{81}{}
\ApItem{312}{dirichlet-werke-I-bi-o-L0614}{forme réduite}{dirichlet-werke-I-bi-e-L0614}{reduced form}{XXXII, 594}{92}{}
\ApItem{313}{dirichlet-werke-I-bi-o-L0616}{système complet de formes non-équivalentes}{dirichlet-werke-I-bi-e-L0616}{complete system of inequivalent forms}{XXXII, 596}{92}{}
\ApItem{314}{dirichlet-werke-I-bi-o-L0618}{diviseurs simples / facteurs simples}{dirichlet-werke-I-bi-e-L0618}{prime divisors / prime factors}{XXXII, 598}{86}{}
\ApItem{315}{dirichlet-werke-I-bi-o-L0619}{nombres associés}{dirichlet-werke-I-bi-e-L0619}{associated numbers}{XXXII, 599}{86}{}
\ApItem{316}{dirichlet-werke-I-bi-o-L0620}{facteurs simples primaires}{dirichlet-werke-I-bi-e-L0620}{primary prime factors}{XXXII, 600}{86}{}
\ApItem{317}{dirichlet-werke-I-bi-o-L0622}{plus grand diviseur commun primaire}{dirichlet-werke-I-bi-e-L0622}{primary greatest common divisor}{XXXII, 602}{86}{The greatest common divisor is normalized by a specified choice of associate.}
\ApItem{318}{dirichlet-werke-I-bi-o-L0623}{suite infinie double}{dirichlet-werke-I-bi-e-L0623}{double infinite series}{XXXII, 603}{83}{}
\ApItem{319}{dirichlet-werke-I-bi-o-L0624}{fonction discontinue}{dirichlet-werke-I-bi-e-L0624}{discontinuous function}{XXXII, 604}{84}{}
\ApItem{320}{dirichlet-werke-I-bi-o-L0624}{raison commune}{dirichlet-werke-I-bi-e-L0624}{common difference}{XXXII, 604}{95}{}
\ApItem{321}{dirichlet-werke-I-bi-o-L0632}{entiers réels / entier complexe}{dirichlet-werke-I-bi-e-L0632}{real integers / complex integer}{XXXII, 612}{86}{Ordinary integer and Gaussian integer in current terminology.}
\ApItem{322}{dirichlet-werke-I-bi-o-L0632}{fonction elliptique de première espèce}{dirichlet-werke-I-bi-e-L0632}{elliptic function of the first kind}{XXXII, 612}{93}{Elliptic integral of the first kind in modern terminology.}
\ApItem{323}{dirichlet-werke-I-bi-o-L0638}{solutions réelles}{dirichlet-werke-I-bi-e-L0638}{solutions in real integers}{XXXII, 618}{92}{}
\ApFinish{dirichlet-werke-I-bi-app-D-g19}
\ApBegin{dirichlet-werke-I-bi-app-D-g20}{2}{Glossary   XXXIII 621--XXXVI 642}{Dirichlet I\enspace / \enspace 20 / 20}
\ApLabel
\ApItem{324}{dirichlet-werke-I-bi-o-L0641}{division de la lemniscate}{dirichlet-werke-I-bi-e-L0641}{division of the lemniscate}{XXXIII, 621}{87}{}
\ApItem{325}{dirichlet-werke-I-bi-o-L0641}{propriétés perspectives}{dirichlet-werke-I-bi-e-L0641}{perspective properties}{XXXIII, 621}{96}{}
\ApItem{326}{dirichlet-werke-I-bi-o-L0641}{section du cercle}{dirichlet-werke-I-bi-e-L0641}{division of the circle}{XXXIII, 621}{87}{}
\ApItem{327}{dirichlet-werke-I-bi-o-L0643}{fonctions entières et à coefficients entiers}{dirichlet-werke-I-bi-e-L0643}{polynomials with integer coefficients}{XXXIII, 623}{94}{}
\ApItem{328}{dirichlet-werke-I-bi-o-L0647}{homogenen Functionen}{dirichlet-werke-I-bi-e-L0647}{homogeneous functions}{XXXIV, 627}{97}{}
\ApItem{329}{dirichlet-werke-I-bi-o-L0649}{rechtwinklige Coordinaten}{dirichlet-werke-I-bi-e-L0649}{rectangular coordinates}{XXXIV, 629}{75}{}
\ApItem{330}{dirichlet-werke-I-bi-o-L0650}{Hauptform}{dirichlet-werke-I-bi-e-L0650}{principal form}{XXXIV, 630}{77}{}
\ApItem{331}{dirichlet-werke-I-bi-o-L0651}{Fundamental-Auflösung}{dirichlet-werke-I-bi-e-L0651}{fundamental solution}{XXXIV, 631}{97}{}
\ApItem{332}{dirichlet-werke-I-bi-o-L0652}{Grundauflösungen}{dirichlet-werke-I-bi-e-L0652}{fundamental solutions}{XXXIV, 632}{97}{}
\ApItem{333}{dirichlet-werke-I-bi-o-L0656}{ächte Brüche}{dirichlet-werke-I-bi-e-L0656}{proper fractions}{XXXV, 636}{98}{Here the fractional part of a real number, in [0,1).}
\ApItem{334}{dirichlet-werke-I-bi-o-L0656}{numerischer Werth / Zahlenwerth}{dirichlet-werke-I-bi-e-L0656}{absolute value}{XXXV, 636}{99}{}
\ApItem{335}{dirichlet-werke-I-bi-o-L0657}{simultane Ausdrücke}{dirichlet-werke-I-bi-e-L0657}{simultaneous expressions}{XXXV, 637}{99}{}
\ApItem{336}{dirichlet-werke-I-bi-o-L0658}{imaginäre Wurzeln}{dirichlet-werke-I-bi-e-L0658}{nonreal roots}{XXXV, 638}{87}{}
\ApItem{337}{dirichlet-werke-I-bi-o-L0661}{complexen Einheiten}{dirichlet-werke-I-bi-e-L0661}{complex units}{XXXVI, 641}{100}{}
\ApItem{338}{dirichlet-werke-I-bi-o-L0661}{Wurzeln der Einheit}{dirichlet-werke-I-bi-e-L0661}{roots of unity}{XXXVI, 641}{100}{}
\ApItem{339}{dirichlet-werke-I-bi-o-L0662}{von einander unabhängigen Auflösungen}{dirichlet-werke-I-bi-e-L0662}{independent solutions}{XXXVI, 642}{100}{Independence is multiplicative, with integer exponents.}
\ApFinish{dirichlet-werke-I-bi-app-D-g20}
\ApBegin{dirichlet-werke-I-bi-app-D-bib}{1}{English references}{Dirichlet I\enspace / \enspace 1 / 9}
{\small Select a reference number to return to its first occurrence in the glossary. Source links lead to open editions, repositories, or bibliographic records.\par}\medskip
\ApStart\fontsize{10.0}{12.3}\selectfont
\ApBib{1}{Oxford Advanced Learner's Dictionary, entry ``paper'' (plural: private documents)}{https://www.oxfordlearnersdictionaries.com/us/definition/english/paper_1}{1}
\ApBib{2}{German National Academy of Sciences Leopoldina, acatech, and Union of the German Academies of Sciences and Humanities, Doctorate in Transition (2017), section 3.2, p. 35 (habilitation)}{https://en.acatech.de/publication/promotion-im-umbruch/download-pdf/?lang=en\#page=37}{2}
\ApBib{3}{Carl Friedrich Gauss, Disquisitiones Arithmeticae, trans. Arthur A. Clarke, corrected English ed. (1986), section V (forms and indeterminate equations of the second degree)}{https://doi.org/10.1007/978-1-4939-7560-0}{3}
\ApBib{4}{George Chrystal, Algebra: An Elementary Text-Book, Part I (1904), general notions regarding algebraical functions and factorisation of integral functions}{https://archive.org/details/algebraanelemen01chrygoog}{4}
\ApBib{5}{Leonard Eugene Dickson, History of the Theory of Numbers, Vol. II: Diophantine Analysis (1920), indeterminate equations}{https://archive.org/details/historyoftheoryo02dickuoft}{5}
\ApBib{6}{John Stillwell, Elements of Number Theory (2003), chapter 7, Quadratic Integers}{https://doi.org/10.1007/978-0-387-21735-2}{6}
\ApBib{7}{Carl Friedrich Gauss, Disquisitiones Arithmeticae, trans. Arthur A. Clarke, corrected English ed. (1986), sections I--II (congruences and divisibility)}{https://doi.org/10.1007/978-1-4939-7560-0}{7}
\ApBib{8}{The American Heritage Dictionary of the English Language, 5th ed., entry ``memoir'' (scientific report)}{https://www.ahdictionary.com/word/search.html?q=memoir}{9}
\ApBib{9}{Leonard Eugene Dickson, History of the Theory of Numbers, Vol. III: Quadratic and Higher Forms (1923), with a chapter on the class number by G. H. Cresse, binary quadratic forms}{https://archive.org/details/historyoftheoryo03dickuoft}{19}
\ApBib{10}{Carl Friedrich Gauss, Disquisitiones Arithmeticae, trans. Arthur A. Clarke, corrected English ed. (1986), section IV (quadratic congruences)}{https://doi.org/10.1007/978-1-4939-7560-0}{21}
\ApBib{11}{Collins English Dictionary, entry ``quadrinomial''}{https://www.collinsdictionary.com/dictionary/english/quadrinomial}{25}
\ApBib{12}{Carl Friedrich Gauss, Disquisitiones Arithmeticae, trans. Arthur A. Clarke, corrected English ed. (1986), section VII (equations defining sections of a circle)}{https://doi.org/10.1007/978-1-4939-7560-0}{26}
\ApFinish{dirichlet-werke-I-bi-app-D-bib}
\ApBegin{dirichlet-werke-I-bi-app-D-b2}{2}{English references   13--24}{Dirichlet I\enspace / \enspace 2 / 9}
\ApStart\fontsize{10.0}{12.3}\selectfont
\ApBib{13}{Encyclopedia of Mathematics, entry ``Even function'' (also odd function)}{https://encyclopediaofmath.org/wiki/Even_function}{28}
\ApBib{14}{Eric W. Weisstein, MathWorld, entry ``Biquadratic Residue''}{https://mathworld.wolfram.com/BiquadraticResidue.html}{31}
\ApBib{15}{Franz Lemmermeyer, Reciprocity Laws: From Euler to Eisenstein (2000), The Genesis of Quadratic Reciprocity}{https://doi.org/10.1007/978-3-662-12893-0}{34}
\ApBib{16}{NIST Digital Library of Mathematical Functions, section 27.9, Quadratic Characters}{https://dlmf.nist.gov/27.9}{35}
\ApBib{17}{Leonard Eugene Dickson, History of the Theory of Numbers, Vol. II: Diophantine Analysis (1920), chapter VII, sums of three squares (Legendre's quadratic divisors)}{https://archive.org/details/historyoftheoryo02dickuoft}{39}
\ApBib{18}{Faculty of Mathematics, University of Waterloo, Reading, Discovering and Writing Proofs, version 1.0 (2015 course copy), section 2.3, Propositions, Proofs and Axioms (lemma)}{https://cs.uwaterloo.ca/~cbruni/pdfs/Math135SeptDec2015/RDW_1.pdf\#page=15}{40}
\ApBib{19}{Euclid, The Thirteen Books of Euclid's Elements, trans. and commentary T. L. Heath, 2nd ed. (1926), Vol. II, Book VII, commentary on definition 9 (even-odd numbers)}{https://geometor.github.io/euclid/heath/volume_II/book_vii/definitions/commentary_def_09.html}{42}
\ApBib{20}{George Chrystal, Algebra: An Elementary Text-Book, Part I (1904), Table of Identities, p. 82 (upper and lower signs)}{https://www.survivorlibrary.com/library/algebra_part_1_chrystal_1904.pdf\#page=107}{44}
\ApBib{21}{Carl Friedrich Gauss, Disquisitiones Arithmeticae, trans. Arthur A. Clarke, corrected English ed. (1986), section III, arts. 76--78 (Wilson's theorem)}{https://doi.org/10.1007/978-1-4939-7560-0}{46}
\ApBib{22}{I. Todhunter, Algebra for the Use of Colleges and Schools (1889), art. 54 (double sign)}{https://archive.org/details/algebraforuseofc00todhuoft}{51}
\ApBib{23}{G. H. Hardy, A Course of Pure Mathematics, 3rd ed., chapters VI--VII, Differential and Integral Calculus}{https://www.gutenberg.org/ebooks/38769}{59}
\ApBib{24}{Eric W. Weisstein, MathWorld, entry ``Double Integral''}{https://mathworld.wolfram.com/DoubleIntegral.html}{60}
\ApFinish{dirichlet-werke-I-bi-app-D-b2}
\ApBegin{dirichlet-werke-I-bi-app-D-b3}{2}{English references   25--36}{Dirichlet I\enspace / \enspace 3 / 9}
\ApStart\fontsize{10.0}{12.3}\selectfont
\ApBib{25}{E. T. Whittaker and G. N. Watson, A Course of Modern Analysis, 3rd ed. (1920), chapter I, Complex Numbers}{https://mathshistory.st-andrews.ac.uk/Extras/Watson_books/}{61}
\ApBib{26}{Eric W. Weisstein, MathWorld, entry ``Prime'' (prime mark as notation for related quantities)}{https://mathworld.wolfram.com/Prime.html}{63}
\ApBib{27}{Joseph Fourier, The Analytical Theory of Heat, trans. Alexander Freeman (1878), chapter III (expansions of arbitrary functions)}{https://doi.org/10.1017/CBO9780511693205}{64}
\ApBib{28}{E. T. Whittaker and G. N. Watson, A Course of Modern Analysis, 3rd ed. (1920), chapter II, The Theory of Convergence}{https://mathshistory.st-andrews.ac.uk/Extras/Watson_books/}{65}
\ApBib{29}{G. H. Hardy, A Course of Pure Mathematics, 3rd ed., chapter I, Real Variables}{https://www.gutenberg.org/ebooks/38769}{66}
\ApBib{30}{G. H. Hardy, A Course of Pure Mathematics, 3rd ed., chapter V, Continuous and Discontinuous Functions}{https://www.gutenberg.org/ebooks/38769}{68}
\ApBib{31}{NIST Digital Library of Mathematical Functions, section 1.8, Fourier Series}{https://dlmf.nist.gov/1.8}{70}
\ApBib{32}{G. H. Hardy, A Course of Pure Mathematics, 3rd ed., chapter IV, Limits of Functions of a Positive Integral Variable}{https://www.gutenberg.org/ebooks/38769}{75}
\ApBib{33}{Joseph Fourier, The Analytical Theory of Heat, trans. Alexander Freeman (1878), chapters I--II, principles and equations of the movement of heat}{https://doi.org/10.1017/CBO9780511693205}{81}
\ApBib{34}{Joseph Fourier, The Analytical Theory of Heat, trans. Alexander Freeman (1878), chapter IX (diffusion of heat and initial temperatures)}{https://doi.org/10.1017/CBO9780511693205}{82}
\ApBib{35}{George Boole, A Treatise on Differential Equations (1859), chapter I (solutions, derivatives, and arbitrary constants)}{https://www.cambridge.org/core/books/treatise-on-differential-equations/23B935EE5DF926EB369EAA8FC361DBF1}{84}
\ApBib{36}{John Stillwell, Elements of Number Theory (2003), chapter 6, The Gaussian Integers}{https://doi.org/10.1007/978-0-387-21735-2}{91}
\ApFinish{dirichlet-werke-I-bi-app-D-b3}
\ApBegin{dirichlet-werke-I-bi-app-D-b4}{2}{English references   37--48}{Dirichlet I\enspace / \enspace 4 / 9}
\ApStart\fontsize{10.0}{12.3}\selectfont
\ApBib{37}{Leonard Eugene Dickson, History of the Theory of Numbers, Vol. II: Diophantine Analysis (1920), chapter on Fermat's last theorem}{https://archive.org/details/historyoftheoryo02dickuoft}{100}
\ApBib{38}{Carl Friedrich Gauss, Disquisitiones Arithmeticae, trans. Arthur A. Clarke (Yale University Press, 1965), Section V, Forms and Indeterminate Equations of the Second Degree.}{https://www.jstor.org/stable/j.ctt1cc2mnd.11}{108}
\ApBib{39}{Tom M. Apostol, Introduction to Analytic Number Theory (Springer, 1976), ch. 9, Quadratic Residues and the Quadratic Reciprocity Law.}{https://link.springer.com/book/10.1007/978-1-4757-5579-4}{109}
\ApBib{40}{David A. Cox, Primes of the Form x$^2$ + ny$^2$: Fermat, Class Field Theory, and Complex Multiplication, 2nd ed. (Wiley, 2013), \S\,4, Gauss and higher reciprocity.}{https://www.wiley.com/en-us/primes-of-the-form-x2-ny2-fermat-class-field-theory-and-complex-multiplication-2nd-edition-p-9781118400746}{111}
\ApBib{41}{David E. Rowe, Gauss, Dirichlet, and the Law of Biquadratic Reciprocity, in A Richer Picture of Mathematics (Springer, 2018), pp. 29--39.}{https://link.springer.com/chapter/10.1007/978-3-319-67819-1_3}{112}
\ApBib{42}{Franz Lemmermeyer, Reciprocity Laws: From Euler to Eisenstein (Springer, 2000), chapters on power residues, rational reciprocity laws and quartic reciprocity.}{https://link.springer.com/book/10.1007/978-3-662-12893-0}{115}
\ApBib{43}{G. H. Hardy and E. M. Wright, An Introduction to the Theory of Numbers, 6th ed. (Oxford University Press, 2008), ch. X, Continued Fractions.}{https://academic.oup.com/book/54489}{118}
\ApBib{44}{Friedrich Katscher, Extracting Square Roots Made Easy: A Little Known Medieval Method (Convergence, Mathematical Association of America, May 2010), subsection The Fermat Equation (Better Known as the Pell Equation).}{https://old.maa.org/press/periodicals/convergence/extracting-square-roots-made-easy-a-little-known-medieval-method-the-fermat-equation-better-known-as}{121}
\ApBib{45}{P. G. L. Dirichlet, Lectures on Number Theory, with supplements by Richard Dedekind, trans. John Stillwell (AMS and LMS, 1999), ch. 1, On the Divisibility of Numbers.}{https://books.google.com/books/about/Lectures_on_Number_Theory.html?id=6b8jDwAAQBAJ}{122}
\ApBib{46}{Carl Friedrich Gauss, Disquisitiones Arithmeticae, trans. Arthur A. Clarke (Yale University Press, 1965), Section VI, Various Applications of the Preceding Discussions, art. 308 and following.}{https://www.jstor.org/stable/j.ctt1cc2mnd.12}{124}
\ApBib{47}{H. S. Hall and S. R. Knight, Higher Algebra: A Sequel to Elementary Algebra for Schools (Macmillan, 1891), chapters on progressions, equations, binomial expansions and summation of series.}{https://archive.org/details/higheralgebraseq00hall}{125}
\ApBib{48}{E. T. Whittaker and G. N. Watson, A Course of Modern Analysis, 5th ed., ed. Victor H. Moll (Cambridge University Press, 2021), ch. 4, The Theory of Riemann Integration, including improper integrals.}{https://www.cambridge.org/core/books/course-of-modern-analysis/B2DDAE32B565419FA452C51FA03F6F3D}{126}
\ApFinish{dirichlet-werke-I-bi-app-D-b4}
\ApBegin{dirichlet-werke-I-bi-app-D-b5}{2}{English references   49--60}{Dirichlet I\enspace / \enspace 5 / 9}
\ApStart\fontsize{10.0}{12.3}\selectfont
\ApBib{49}{Carl Friedrich Gauss, Disquisitiones Arithmeticae, trans. Arthur A. Clarke (Yale University Press, 1965), Section VII, Equations Defining Sections of a Circle.}{https://www.jstor.org/stable/j.ctt1cc2mnd.13}{127}
\ApBib{50}{Encyclopædia Britannica, 7th ed. (1842), entry Algebra, discussion of pure quadratic equations.}{https://jimclifford.ca/britannica-articles-4/a/EB.15/192984259/1525.html}{128}
\ApBib{51}{E. T. Whittaker and G. N. Watson, A Course of Modern Analysis, 5th ed., ed. Victor H. Moll (Cambridge University Press, 2021), ch. 9, Fourier Series and Trigonometric Series.}{https://www.cambridge.org/core/books/course-of-modern-analysis/B2DDAE32B565419FA452C51FA03F6F3D}{130}
\ApBib{52}{Edward West Nichols, Differential and Integral Calculus (D. C. Heath, 1918), treatment of limits, continuity, infinitely small and infinitely large quantities, and absolute value.}{https://ndl.iitkgp.ac.in/he_document/internet_archive_he/ia_books_he/differentialinte00nich}{131}
\ApBib{53}{Merriam-Webster.com Dictionary, entry Extract (noun, sense 1).}{https://www.merriam-webster.com/dictionary/extract}{136}
\ApBib{54}{E. T. Whittaker and G. N. Watson, A Course of Modern Analysis, 4th ed. (Cambridge University Press, 1927), Appendix, logarithm and exponential functions.}{https://cdlbb.github.io/WandW/CMA24-Appendix-I-LogrithmAndExponentialMN.html}{140}
\ApBib{55}{E. T. Whittaker and G. N. Watson, A Course of Modern Analysis, 5th ed., ed. Victor H. Moll (Cambridge University Press, 2021), ch. 12, The Gamma-Function, especially \S\,\S\,12.1 and 12.4 on Eulerian integrals.}{https://www.cambridge.org/core/books/course-of-modern-analysis/B2DDAE32B565419FA452C51FA03F6F3D}{141}
\ApBib{56}{E. T. Whittaker and G. N. Watson, A Course of Modern Analysis, 5th ed., ed. Victor H. Moll (Cambridge University Press, 2021), ch. 7, The Expansion of Functions in Infinite Series.}{https://www.cambridge.org/core/books/course-of-modern-analysis/B2DDAE32B565419FA452C51FA03F6F3D}{143}
\ApBib{57}{Jeremy Gray, The Real and the Complex: A History of Analysis in the 19th Century (Springer, 2015), ch. 6, Cauchy and Complex Functions to 1830, pp. 61--62.}{https://link.springer.com/book/10.1007/978-3-319-23715-2}{145}
\ApBib{58}{Isaac Todhunter, A Treatise on the Differential Calculus: With Numerous Examples (Macmillan, 1878), differentiation and differential coefficients, including implicit and partial differentiation.}{https://ndl.iitkgp.ac.in/ch_document/internet_archive/ia_books/atreatiseondiff01todhgoog}{146}
\ApBib{59}{Mansfield Merriman, A Text-Book on the Method of Least Squares (John Wiley, 1904), theory of observations, equations of condition and probable errors.}{https://ndl.iitkgp.ac.in/ch_document/internet_archive/ia_books/atextbookonmeth01merrgoog}{147}
\ApBib{60}{Augustin-Louis Cauchy, On the New Method of Interpolation Compared with the Method of Least Squares, Comptes rendus 37 (1853), pp. 100--109, English translation by Richard J. Pulskamp (2010), pp. 2 and 6 of the translation.}{https://probabilityandfinance.com/pulskamp/Cauchy/1853_CR\%20523.pdf}{150}
\ApFinish{dirichlet-werke-I-bi-app-D-b5}
\ApBegin{dirichlet-werke-I-bi-app-D-b6}{2}{English references   61--72}{Dirichlet I\enspace / \enspace 6 / 9}
\ApStart\fontsize{10.0}{12.3}\selectfont
\ApBib{61}{George Chrystal, Algebra: An Elementary Text-Book, Part I, 5th ed. (Adam and Charles Black, 1904), p. 58, rational integral algebraical functions.}{https://openlibrary.org/works/OL19801152W/Algebra_Part_I?edition=algebraanelemen01chrygoog}{154}
\ApBib{62}{George Boole, A Treatise on the Calculus of Finite Differences (Macmillan, 1860), theory of finite differences and integration.}{https://www.cambridge.org/core/books/treatise-on-the-calculus-of-finite-differences/2F1D680746A9DFECC9B818E3A6FE2B99}{157}
\ApBib{63}{Oliver Dimon Kellogg, Foundations of Potential Theory (Springer, 1967 reprint of the 1929 work), geometrical coordinates and the Newtonian potential of mass distributions.}{https://link.springer.com/book/10.1007/978-3-642-86748-4}{159}
\ApBib{64}{Isaac Todhunter, Spherical Trigonometry for the Use of Colleges and Schools, 4th ed. (Macmillan, 1878), definitions and geometrical properties of spherical figures.}{https://openlibrary.org/works/OL1098603W/Spherical_trigonometry_for_the_use_of_colleges_and_schools}{161}
\ApBib{65}{Harold Davenport, The Higher Arithmetic: An Introduction to the Theory of Numbers, 8th ed. (Cambridge University Press, 2008), title and introductory material.}{https://www.cambridge.org/core/books/higher-arithmetic/DDEFF69B28C5E3D66C228102D920F566}{165}
\ApBib{66}{Franz Lemmermeyer, The Development of the Principal Genus Theorem (2002 preprint), p. 5, historical discussion of Legendre's quadratic and linear divisors.}{https://www.math.purdue.edu/~jlipman/MA598/Lemmermeyer-principal\%20genus.pdf}{166}
\ApBib{67}{Tom M. Apostol, Introduction to Analytic Number Theory (Springer, 1976), ch. 10, Primitive Roots, including the treatment of indices.}{https://link.springer.com/book/10.1007/978-1-4757-5579-4}{167}
\ApBib{68}{Tom M. Apostol, Introduction to Analytic Number Theory (Springer, 1976), ch. 7, Dirichlet's Theorem on Primes in Arithmetical Progressions.}{https://link.springer.com/book/10.1007/978-1-4757-5579-4}{169}
\ApBib{69}{Tom M. Apostol, Introduction to Analytic Number Theory (Springer, 1976), ch. 3, Averages of Arithmetical Functions.}{https://link.springer.com/book/10.1007/978-1-4757-5579-4}{186}
\ApBib{70}{Catherine Goldstein and Norbert Schappacher, A Book in Search of a Discipline (1801--1860), in The Shaping of Arithmetic after C. F. Gauss's Disquisitiones Arithmeticae (Springer, 2007), pp. 3--65, especially the discussion of Dirichlet at p. 31 and n. 103.}{https://irma.math.unistra.fr/~schappa/NSch/Publications_files/2007a1_2_ShapingCGNSch.pdf}{191}
\ApBib{71}{James Ivory, On the Attractions of Homogeneous Ellipsoids, Philosophical Transactions of the Royal Society of London 99 (1809), pp. 345--372, the theorem on corresponding points.}{https://wellcomecollection.org/works/tvw2emcr}{199}
\ApBib{72}{Isaac Todhunter, A Treatise on the Integral Calculus and Its Applications with Numerous Examples, 2nd ed. (Macmillan, 1862), definite and multiple integrals and geometrical applications.}{https://play.google.com/store/books/details/Isaac_TODHUNTER_A_Treatise_on_the_Integral_Calculu?id=Mm1aAAAAcAAJ}{200}
\ApFinish{dirichlet-werke-I-bi-app-D-b6}
\ApBegin{dirichlet-werke-I-bi-app-D-b7}{2}{English references   73--84}{Dirichlet I\enspace / \enspace 7 / 9}
\ApStart\fontsize{10.0}{12.3}\selectfont
\ApBib{73}{Richard Courant and David Hilbert, Methods of Mathematical Physics, vol. I (Interscience, 1953), ch. II, \S\,7, Examples of Fourier Integrals, p. 81.}{https://books.google.com/books/about/Methods_of_Mathematical_Physics_Volume_1.html?id=XaTvAAAAMAAJ}{206}
\ApBib{74}{Oliver Dimon Kellogg, Foundations of Potential Theory (1929; Springer reprint, 1967), chapters I and IV, attraction and the reduction of volume integrals.}{https://doi.org/10.1007/978-3-642-86748-4}{220}
\ApBib{75}{George Salmon, A Treatise on the Analytic Geometry of Three Dimensions (1882), coordinates and conjugate diameters of quadrics.}{https://books.google.com/books?id=8WMSAAAAIAAJ}{222}
\ApBib{76}{Leonhard Euler, The Fundamentals of Differential Calculus (1755), translated by Ian Bruce, Part I, preface, discussion of infinitesimal analysis.}{https://17centurymaths.com/contents/euler/diffcal/part1ch1.pdf}{224}
\ApBib{77}{Carl Friedrich Gauss, Disquisitiones Arithmeticae (1801), translated by Arthur A. Clarke, revised by William C. Waterhouse (Springer, 1986), section V, Forms and Indeterminate Equations of the Second Degree.}{https://doi.org/10.1007/978-1-4939-7560-0}{225}
\ApBib{78}{P. G. L. Dirichlet, Lectures on Number Theory, with supplements by Richard Dedekind, translated by John Stillwell (AMS/LMS, 1999), the theorem on primes in arithmetic progressions and its series.}{https://iucat.iu.edu/iuc/4667900}{227}
\ApBib{79}{Carl Friedrich Gauss, Disquisitiones Arithmeticae (1801), translated by Arthur A. Clarke, revised by William C. Waterhouse (Springer, 1986), section IV, Congruences of the Second Degree.}{https://doi.org/10.1007/978-1-4939-7560-0}{228}
\ApBib{80}{Franz Lemmermeyer, The Development of the Principal Genus Theorem (2002 preprint), introductory discussion of Legendre's quadratic divisors.}{https://arxiv.org/abs/math/0207306}{231}
\ApBib{81}{George Ballard Mathews, Theory of Numbers, Part I (1892), divisions, residues and linear substitutions.}{https://books.google.com/books?id=mX-4AAAAIAAJ}{236}
\ApBib{82}{Leonard Eugene Dickson, History of the Theory of Numbers, vol. III, Quadratic and Higher Forms (1923), chapters I and IV--VI, representations, orders, genera and class numbers.}{https://archive.org/details/historyoftheoryo03dickuoft}{239}
\ApBib{83}{E. T. Whittaker and G. N. Watson, A Course of Modern Analysis, 4th ed. (1927), chapter II, convergence, double series and infinite products.}{https://doi.org/10.1017/CBO9780511608759}{242}
\ApBib{84}{Richard Courant and Fritz John, Introduction to Calculus and Analysis, vol. I (Springer, 1998), chapters I--III and VII, limits, continuity, rational integration, hyperbolic functions, infinite sums and products.}{https://doi.org/10.1007/978-3-642-58604-0}{244}
\ApFinish{dirichlet-werke-I-bi-app-D-b7}
\ApBegin{dirichlet-werke-I-bi-app-D-b8}{2}{English references   85--96}{Dirichlet I\enspace / \enspace 8 / 9}
\ApStart\fontsize{10.0}{12.3}\selectfont
\ApBib{85}{Carl Friedrich Gauss, Disquisitiones Arithmeticae (1801), translated by Arthur A. Clarke, revised by William C. Waterhouse (Springer, 1986), section VII, Equations Defining Sections of a Circle.}{https://doi.org/10.1007/978-1-4939-7560-0}{256}
\ApBib{86}{Kenneth Ireland and Michael Rosen, A Classical Introduction to Modern Number Theory, 2nd ed. (1990), chapters 1, 3, 5 and 9, unique factorization, congruences, quadratic and biquadratic reciprocity.}{https://doi.org/10.1007/978-1-4757-2103-4}{263}
\ApBib{87}{David A. Cox, Galois Theory, 2nd ed. (2012), chapter 15, The Lemniscate, and appendix A.2, Complex Numbers.}{https://www.wiley.com/en-us/shop/general-introductory-mathematics/galois-theory-2nd-edition-p-9781118218426}{265}
\ApBib{88}{Carl Friedrich Gauss, Disquisitiones Arithmeticae (1801), translated by Arthur A. Clarke, revised by William C. Waterhouse (Springer, 1986), section I, Congruent Numbers in General.}{https://doi.org/10.1007/978-1-4939-7560-0}{267}
\ApBib{89}{Carl Friedrich Gauss, Disquisitiones Arithmeticae (1801), translated by Arthur A. Clarke, revised by William C. Waterhouse (Springer, 1986), section III, Residues of Powers.}{https://doi.org/10.1007/978-1-4939-7560-0}{269}
\ApBib{90}{Robert Daniel Carmichael, The Theory of Numbers (1914), chapter V, Primitive Roots, especially the discussion of belonging to an exponent.}{https://en.wikisource.org/wiki/The_Theory_of_Numbers/Chapter_5}{271}
\ApBib{91}{Daniel Zwillinger (ed.), CRC Standard Mathematical Tables and Formulae, 31st ed. (2003), section 6.6.1, natural or Napierian logarithm.}{https://www.math.stonybrook.edu/~bishop/classes/math126.F20/CRC-math-tables.pdf\#page=530}{277}
\ApBib{92}{Leonard Eugene Dickson, History of the Theory of Numbers, vol. III, Quadratic and Higher Forms (1923), chapters VII--VIII, binary quadratic forms over complex integers and their class numbers, pp. 198--205.}{https://archive.org/details/historyoftheoryo03dickuoft}{278}
\ApBib{93}{Arthur Cayley, An Elementary Treatise on Elliptic Functions (1876), general outline, elliptic integrals and the amplitude and modulus.}{https://books.google.com/books?id=YPRVwoeln-wC}{282}
\ApBib{94}{Lynn Marecek, MaryAnne Anthony-Smith and Andrea Honeycutt Mathis, Elementary Algebra 2e (OpenStax, 2020), section 6.1, monomials, binomials and polynomials.}{https://openstax.org/books/elementary-algebra-2e/pages/6-1-add-and-subtract-polynomials}{285}
\ApBib{95}{Jay Abramson, Algebra and Trigonometry 2e (OpenStax, 2021), section 13.2, arithmetic sequences and common difference.}{https://openstax.org/books/algebra-and-trigonometry-2e/pages/13-key-concepts}{320}
\ApBib{96}{Luigi Cremona, Elements of Projective Geometry, translated by Charles Leudesdorf (1885), chapters X--XI, forms in perspective and Chasles's theorems.}{https://search.worldcat.org/title/317318168}{325}
\ApFinish{dirichlet-werke-I-bi-app-D-b8}
\ApBegin{dirichlet-werke-I-bi-app-D-b9}{2}{English references   97--100}{Dirichlet I\enspace / \enspace 9 / 9}
\ApStart\fontsize{10.0}{12.3}\selectfont
\ApBib{97}{Leonard Eugene Dickson, History of the Theory of Numbers, vol. III, Quadratic and Higher Forms (1923), concluding chapters on cubic forms and forms of degree n.}{https://archive.org/details/historyoftheoryo03dickuoft}{328}
\ApBib{98}{Lynn Marecek, MaryAnne Anthony-Smith and Andrea Honeycutt Mathis, Prealgebra 2e (OpenStax, 2020), chapter 4, proper fractions.}{https://openstax.org/books/prealgebra-2e/pages/4-key-concepts}{333}
\ApBib{99}{J. W. S. Cassels, An Introduction to Diophantine Approximation (Cambridge, 1957), simultaneous approximation and linear forms.}{https://catalog.library.tamu.edu/Record/in00000104281/Details}{334}
\ApBib{100}{Daniel A. Marcus, Number Fields, 2nd ed. (Springer, 2018), chapter 5, the unit group and Dirichlet's unit theorem.}{https://doi.org/10.1007/978-3-319-90233-3}{337}
\ApFinish{dirichlet-werke-I-bi-app-D-b9}
\endgroup

\begingroup\color{Ink}\parindent=0pt\parskip=6pt
\hypertarget{dirichlet-werke-I-bi-d-provenance}{}\bookmark[dest=dirichlet-werke-I-bi-d-provenance,level=1]{Production and sources}
\DTitle{EDITORIAL APPENDIX}{Production and sources}
\DSub{Transcription and translation}
Claude Opus 5.5 at extra-high effort transcribed the preliminaries and
Papers V--XXXVI. GPT-6.2 Sol at maximum reasoning effort translated these
texts, prepared the paired texts of I--IV and compared readings with the scans.
Separate sessions compared both languages with the Toronto copy for the 523 leaves of the preliminaries and Papers V--XXXVI. A further comparison covered
21 selected pages of I--IV. The depth of comparison varies by passage.

GPT-6.3 Astra at maximum reasoning effort checked selected readings
against the scans, edited both parts and typeset the volume. The comparisons
concern the wording and notation of the texts. They do not certify the proofs. Gemini 4 Neon (extra-high effort) checked the page sequence, references and layout and compared 16 selected pages with the Toronto copy.

\DSub{Texts for Papers I to IV}
The \Link{dirichlet-werke-I-bi-about}{account of the Berlin volume} gives the source of the earlier working texts and credits the translation of Paper IV. The two early papers with similar titles follow separate versions of the memoir.

\DSub{Using the editable text}
For a translation, work from the original-language file. Retain the identifiers of the printed leaves, the item numbers and the formula labels. Translate the words inside displays, tables and signed notes. Compare the terminology against the \Link{dirichlet-werke-I-bi-app-D-bib}{English references} and the formulas against the printing. The source guide explains the paired links.

\vfill\DReturn\hfill\Link{dirichlet-werke-I-bi-notation}{Notation}\quad\Link{dirichlet-werke-I-bi-glossary}{Glossary}\par\clearpage\endgroup

%% file: symbols.tex
\clearpage\hypertarget{dirichlet-werke-I-bi-symbols}{}\bookmark[dest=dirichlet-werke-I-bi-symbols,level=1]{Symbols by paper}
\DTitle{EDITORIAL APPENDIX}{Symbols by paper}
The symbols are grouped by paper. The printed page numbers refer to the 1889 edition. A range identifies the passage in which a symbol occurs. Select either end of the range to read from that page.\par
\begingroup
\makeatletter
\def\ps@Dsymbols{%
 \let\@oddhead\@empty\let\@evenhead\@empty
 \def\@oddfoot{\small\sffamily\Link{dirichlet-werke-I-bi-notation}{Notation}\quad\Link{dirichlet-werke-I-bi-gloss-guide}{Glossary guide}\hfill\thepage}%
 \let\@evenfoot\@oddfoot}
\pagestyle{Dsymbols}\makeatother
\providecommand{\Deqgtr}{\mathrel{\vcenter{\offinterlineskip\hbox{$=$}\kern.1ex\hbox{$>$}}}}
\small\setlength{\tabcolsep}{0pt}\renewcommand{\arraystretch}{1.1}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.177\linewidth}@{\hspace{10pt}}>{\raggedright\arraybackslash}p{.32\linewidth}@{\hspace{10pt}}>{\raggedright\arraybackslash}p{.455\linewidth}@{}}
{\sffamily\bfseries Paper and page}&{\sffamily\bfseries Symbol}&{\sffamily\bfseries Use in this passage}\\[3pt]\hline\noalign{\vskip 6pt}\endhead
\noalign{\vskip 3pt}\hline\endfoot
\textcolor{Bronze}{I}\enspace \Link{dirichlet-werke-I-bi-o-L0024}{4}--\Link{dirichlet-werke-I-bi-o-L0026}{6}&$\mathrm{P,\allowbreak{} Q}$&upright capitals for the original norm coefficients\\[5.5pt]
\textcolor{Bronze}{I}\enspace \Link{dirichlet-werke-I-bi-o-L0024}{4}--\Link{dirichlet-werke-I-bi-o-L0026}{6}&$\mathrm{M,\allowbreak{} N}$&upright capitals for coefficients before taking a fifth power\\[5.5pt]
\textcolor{Bronze}{I}\enspace \Link{dirichlet-werke-I-bi-o-L0025}{5}--\Link{dirichlet-werke-I-bi-o-L0026}{6}&$\varphi{},\allowbreak{} \psi{}$&new relatively prime coefficients of opposite parity\\[5.5pt]
\textcolor{Bronze}{I}\enspace \Link{dirichlet-werke-I-bi-o-L0027}{7}--\Link{dirichlet-werke-I-bi-o-L0032}{12}&$\mathrm{A}$&upright fixed multiplier with the prime-divisor restrictions in Theorem II\\[5.5pt]
\textcolor{Bronze}{I}\enspace \Link{dirichlet-werke-I-bi-o-L0027}{7}&$(\alpha{})$&inline equation label for $x^5\pm y^5=2^m5^nAz^5$\\[5.5pt]
\textcolor{Bronze}{I}\enspace \Link{dirichlet-werke-I-bi-o-L0029}{9}--\Link{dirichlet-werke-I-bi-o-L0030}{10}&$(\beta{}),\allowbreak{} (\beta{}')$&right-adjacent labels for the product and descent equation\\[5.5pt]
\textcolor{Bronze}{I}\enspace \Link{dirichlet-werke-I-bi-o-L0031}{11}&$\mathrm{H}$&upright residue of $2^mA$ modulo 25 in the stated test\\[5.5pt]
\textcolor{Bronze}{I}\enspace \Link{dirichlet-werke-I-bi-o-L0037}{17}&$(\gamma{})$&right-adjacent equation label for $x^5\pm y^5=5^nAz^5$\\[5.5pt]
\textcolor{Bronze}{I}\enspace \Link{dirichlet-werke-I-bi-o-L0039}{19}--\Link{dirichlet-werke-I-bi-o-L0040}{20}&$(\delta{}),\allowbreak{} (\delta{}')$&right-adjacent labels in the descent with the factor $2^4$\\[5.5pt]
\textcolor{Bronze}{II}\enspace \Link{dirichlet-werke-I-bi-o-L0044}{24}--\Link{dirichlet-werke-I-bi-o-L0047}{27}&$l$&sloping lower-case l, the odd prime in the preliminary theorems\\[5.5pt]
\textcolor{Bronze}{II}\enspace \Link{dirichlet-werke-I-bi-o-L0044}{24}--\Link{dirichlet-werke-I-bi-o-L0045}{25}&$\delta{},\allowbreak{} \varepsilon{}$&input coefficients with norm l in Theorem I\\[5.5pt]
\textcolor{Bronze}{II}\enspace \Link{dirichlet-werke-I-bi-o-L0046}{26}&$i$&the sign chosen to make the earlier quotient integral\\[5.5pt]
\textcolor{Bronze}{II}\enspace \Link{dirichlet-werke-I-bi-o-L0047}{27}&$i'$&the sign chosen according to the sign of the indicated parenthesized expression\\[5.5pt]
\textcolor{Bronze}{II}\enspace \Link{dirichlet-werke-I-bi-o-L0047}{27}&$D',\allowbreak{} E'$&sloping capitals for the relatively prime coefficients used in Theorem III\\[5.5pt]
\textcolor{Bronze}{II}\enspace \Link{dirichlet-werke-I-bi-o-L0048}{28}--\Link{dirichlet-werke-I-bi-o-L0052}{32}&$P,\allowbreak{} Q. M,\allowbreak{} N$&sloping capitals for the norm coefficients and the corresponding auxiliary coefficients\\[5.5pt]
\textcolor{Bronze}{II}\enspace \Link{dirichlet-werke-I-bi-o-L0052}{32}--\Link{dirichlet-werke-I-bi-o-L0054}{34}&$A$&sloping fixed multiplier with the 10k+1 exclusion in Theorem V\\[5.5pt]
\textcolor{Bronze}{II}\enspace \Link{dirichlet-werke-I-bi-o-L0052}{32}, \Link{dirichlet-werke-I-bi-o-L0054}{34}--\Link{dirichlet-werke-I-bi-o-L0055}{35}, \Link{dirichlet-werke-I-bi-o-L0062}{42}, \Link{dirichlet-werke-I-bi-o-L0065}{45}--\Link{dirichlet-werke-I-bi-o-L0066}{46}&$(\alpha{}),\allowbreak{} (\beta{}),\allowbreak{} (\beta{}'),\allowbreak{} (\gamma{}),\allowbreak{} (\delta{}),\allowbreak{} (\delta{}')$&left-hand equation and product labels\\[5.5pt]
\textcolor{Bronze}{II}\enspace \Link{dirichlet-werke-I-bi-o-L0056}{36}--\Link{dirichlet-werke-I-bi-o-L0057}{37}&$H$&sloping residue of $2^mA$ modulo 25 in the stated test\\[5.5pt]
\textcolor{Bronze}{II}\enspace \Link{dirichlet-werke-I-bi-o-L0059}{39}--\Link{dirichlet-werke-I-bi-o-L0062}{42}&$L$&sloping odd integer with $P^2-5Q^2=4L$\\[5.5pt]
\textcolor{Bronze}{III}\enspace \Link{dirichlet-werke-I-bi-o-L0071}{51}&$U,\allowbreak{} V$&Parts of $(x+\sqrt b)^n$ written $U+V\sqrt b$\\[5.5pt]
\textcolor{Bronze}{III}\enspace \Link{dirichlet-werke-I-bi-o-L0071}{51}--\Link{dirichlet-werke-I-bi-o-L0072}{52}&$\delta{}$&Supposed common prime divisor of U and V\\[5.5pt]
\textcolor{Bronze}{III}\enspace \Link{dirichlet-werke-I-bi-o-L0071}{51}&$x$&Integer indeterminate.\\[5.5pt]
\textcolor{Bronze}{III}\enspace \Link{dirichlet-werke-I-bi-o-L0071}{51}&$n$&Integer exponent in the binomial expansion.\\[5.5pt]
\textcolor{Bronze}{III}\enspace \Link{dirichlet-werke-I-bi-o-L0071}{51}&$b$&Integer under the radical.\\[5.5pt]
\textcolor{Bronze}{III}\enspace \Link{dirichlet-werke-I-bi-o-L0071}{51}&$U,\allowbreak{}V$&Coefficients of 1 and the radical in the expansion.\\[5.5pt]
\textcolor{Bronze}{III}\enspace \Link{dirichlet-werke-I-bi-o-L0071}{51}--\Link{dirichlet-werke-I-bi-o-L0072}{52}&$\delta$&Supposed prime common divisor of U and V in the proof. The argument then shows that it divides x squared minus b.\\[5.5pt]
\textcolor{Bronze}{III}\enspace \Link{dirichlet-werke-I-bi-o-L0072}{52}--\Link{dirichlet-werke-I-bi-o-L0073}{53}, \Link{dirichlet-werke-I-bi-o-L0079}{59}--\Link{dirichlet-werke-I-bi-o-L0080}{60}&$\mu{}$&A square root of b modulo k in the residue case\\[5.5pt]
\textcolor{Bronze}{III}\enspace \Link{dirichlet-werke-I-bi-o-L0072}{52}&$p$&Odd prime exponent in the first case.\\[5.5pt]
\textcolor{Bronze}{III}\enspace \Link{dirichlet-werke-I-bi-o-L0072}{52}&$k$&Prime divisor under consideration.\\[5.5pt]
\textcolor{Bronze}{III}\enspace \Link{dirichlet-werke-I-bi-o-L0072}{52}&$\mu$&A square root of b modulo k in the residue case.\\[5.5pt]
\textcolor{Bronze}{III}\enspace \Link{dirichlet-werke-I-bi-o-L0073}{53}, \Link{dirichlet-werke-I-bi-o-L0080}{60}&$y$&Auxiliary residue variable.\\[5.5pt]
\textcolor{Bronze}{III}\enspace \Link{dirichlet-werke-I-bi-o-L0074}{54}, \Link{dirichlet-werke-I-bi-o-L0080}{60}&$g,\allowbreak{}h$&Integers chosen for the local exponent relation.\\[5.5pt]
\textcolor{Bronze}{III}\enspace \Link{dirichlet-werke-I-bi-o-L0076}{56}&$\alpha{},\allowbreak{} \alpha{}',\allowbreak{} \alpha{}''. \beta{},\allowbreak{} \beta{}',\allowbreak{} \beta{}''$&Representatives used in the two lists (2) and (3)\\[5.5pt]
\textcolor{Bronze}{III}\enspace \Link{dirichlet-werke-I-bi-o-L0077}{57}--\Link{dirichlet-werke-I-bi-o-L0079}{59}&$R,\allowbreak{} S. R',\allowbreak{} S'$&Gauss decomposition and the functions obtained upon substitution\\[5.5pt]
\textcolor{Bronze}{III}\enspace \Link{dirichlet-werke-I-bi-o-L0077}{57}&$\alpha$&The common coefficient of the two monomials paired by symmetry.\\[5.5pt]
\textcolor{Bronze}{III}\enspace \Link{dirichlet-werke-I-bi-o-L0077}{57}--\Link{dirichlet-werke-I-bi-o-L0078}{58}&$R,\allowbreak{}S,\allowbreak{}R',\allowbreak{}S'$&Letters in the cyclotomic factorization. Preserve every prime.\\[5.5pt]
\textcolor{Bronze}{III}\enspace \Link{dirichlet-werke-I-bi-o-L0079}{59}&$\alpha$&Power of two in the second case.\\[5.5pt]
\textcolor{Bronze}{III}\enspace \Link{dirichlet-werke-I-bi-o-L0080}{60}--\Link{dirichlet-werke-I-bi-o-L0081}{61}&$\alpha{},\allowbreak{} \beta{}$&Power of 2 used for n. highest power of 2 dividing k+1 in the supposition\\[5.5pt]
\textcolor{Bronze}{III}\enspace \Link{dirichlet-werke-I-bi-o-L0080}{60}--\Link{dirichlet-werke-I-bi-o-L0081}{61}&$M,\allowbreak{}N,\allowbreak{}M',\allowbreak{}N'$&Coefficient pairs for powers involving the radical.\\[5.5pt]
\textcolor{Bronze}{III}\enspace \Link{dirichlet-werke-I-bi-o-L0080}{60}&$\beta$&Largest power of two dividing k+1. Distinguish the power from its exponent.\\[5.5pt]
\textcolor{Bronze}{III}\enspace \Link{dirichlet-werke-I-bi-o-L0081}{61}&$P,\allowbreak{}Q,\allowbreak{}P',\allowbreak{}Q'$&Coefficient pairs in auxiliary expressions involving the radical.\\[5.5pt]
\textcolor{Bronze}{IV}\enspace \Link{dirichlet-werke-I-bi-o-L0087}{67}&$(M/c)$&Barred Legendre sign in the prose\\[5.5pt]
\textcolor{Bronze}{IV}\enspace \Link{dirichlet-werke-I-bi-o-L0087}{67}&$\nu{}$&Exponent of the highest power of 2 dividing u\\[5.5pt]
\textcolor{Bronze}{IV}\enspace \Link{dirichlet-werke-I-bi-o-L0087}{67}&$\Dleg{M}{c}$&Barred round sign attributed here to Legendre.\\[5.5pt]
\textcolor{Bronze}{IV}\enspace \Link{dirichlet-werke-I-bi-o-L0087}{67}&$\nu$&Exponent in the highest power of two dividing u.\\[5.5pt]
\textcolor{Bronze}{IV}\enspace \Link{dirichlet-werke-I-bi-o-L0087}{67}, \Link{dirichlet-werke-I-bi-o-L0095}{75}&$\Dleg{x}{y}$&Generic barred sign in the earlier register. Use the actual arguments on each page. The source invokes Legendre.\\[5.5pt]
\textcolor{Bronze}{IV}\enspace \Link{dirichlet-werke-I-bi-o-L0089}{69}--\Link{dirichlet-werke-I-bi-o-L0090}{70}&$\varphi{},\allowbreak{} \psi{}$&Terms in the two-square representation with $\psi{}$ constrained to be even or divisible by 4, as specified\\[5.5pt]
\textcolor{Bronze}{IV}\enspace \Link{dirichlet-werke-I-bi-o-L0091}{71}&$\varrho{},\allowbreak{} \sigma{}. r,\allowbreak{} s$&Note's least solutions of the equations with right-hand sides $\pm 2$ and 1, respectively\\[5.5pt]
\textcolor{Bronze}{IV}\enspace \Link{dirichlet-werke-I-bi-o-L0091}{71}, \Link{dirichlet-werke-I-bi-o-L0098}{78}&$b$&Prime of the form 4n+3 in this argument.\\[5.5pt]
\textcolor{Bronze}{IV}\enspace \Link{dirichlet-werke-I-bi-o-L0094}{74}&$\varphi,\allowbreak{}\psi$&Components in a representation of p by a sum of squares.\\[5.5pt]
\textcolor{Bronze}{IV}\enspace \Link{dirichlet-werke-I-bi-o-L0094}{74}--\Link{dirichlet-werke-I-bi-o-L0095}{75}&$E,\allowbreak{}F,\allowbreak{}K,\allowbreak{}L$&Four auxiliary integers. E and F are treated as a coprime pair on 75.\\[5.5pt]
\textcolor{Bronze}{IV}\enspace \Link{dirichlet-werke-I-bi-o-L0094}{74}, \Link{dirichlet-werke-I-bi-o-L0099}{79}&$t,\allowbreak{}u$&Integers in the representations with coefficient b or a.\\[5.5pt]
\textcolor{Bronze}{IV}\enspace \Link{dirichlet-werke-I-bi-o-L0096}{76}, \Link{dirichlet-werke-I-bi-o-L0098}{78}, \Link{dirichlet-werke-I-bi-o-L0103}{83}--\Link{dirichlet-werke-I-bi-o-L0104}{84}&$\chi{}$&Either root of the stated congruence modulo b or a\\[5.5pt]
\textcolor{Bronze}{IV}\enspace \Link{dirichlet-werke-I-bi-o-L0096}{76}&$\chi$&Root of the congruence modulo b.\\[5.5pt]
\textcolor{Bronze}{IV}\enspace \Link{dirichlet-werke-I-bi-o-L0098}{78}&$b$&Prime of the form 4n+3 in the theorem.\\[5.5pt]
\textcolor{Bronze}{IV}\enspace \Link{dirichlet-werke-I-bi-o-L0098}{78}&$p$&Prime in the representation under discussion.\\[5.5pt]
\textcolor{Bronze}{IV}\enspace \Link{dirichlet-werke-I-bi-o-L0098}{78}&$\varphi,\allowbreak{}\psi$&Components of the sum of squares, with the printed parity condition.\\[5.5pt]
\textcolor{Bronze}{IV}\enspace \Link{dirichlet-werke-I-bi-o-L0099}{79}&$a$&Prime of the form 4n+1 in the next case.\\[5.5pt]
\textcolor{Bronze}{IV}\enspace \Link{dirichlet-werke-I-bi-o-L0099}{79}&$g,\allowbreak{}g',\allowbreak{}g'',\allowbreak{}h,\allowbreak{}h',\allowbreak{}h''$&Prime factors in the decomposition of t. Preserve the two families.\\[5.5pt]
\textcolor{Bronze}{IV}\enspace \Link{dirichlet-werke-I-bi-o-L0106}{86}--\Link{dirichlet-werke-I-bi-o-L0112}{92}&$s$&Auxiliary integer appearing in $p s^2$ in the Addition\\[5.5pt]
\textcolor{Bronze}{IV}\enspace \Link{dirichlet-werke-I-bi-o-L0108}{88}&$\varphi{}^2s'^2$&Literal printed factor in the final row of the p. 88 equations\\[5.5pt]
\textcolor{Bronze}{IV}\enspace \Link{dirichlet-werke-I-bi-o-L0112}{92}--\Link{dirichlet-werke-I-bi-o-L0113}{93}&$\mu{},\allowbreak{} \nu{}$&Exponents of the highest powers of 2 dividing t and u, respectively\\[5.5pt]
\textcolor{Bronze}{IV}\enspace \Link{dirichlet-werke-I-bi-o-L0114}{94}--\Link{dirichlet-werke-I-bi-o-L0118}{98}&$(\vartheta{}')$&Label that scopes the two parity cases and both alternatives in each case\\[5.5pt]
\textcolor{Bronze}{V}\enspace \Link{dirichlet-werke-I-bi-o-L0121}{101}--\Link{dirichlet-werke-I-bi-o-L0124}{104}&$p,\allowbreak{} a$&Prime modulus and a fixed integer not divisible by that prime.\\[5.5pt]
\textcolor{Bronze}{V}\enspace \Link{dirichlet-werke-I-bi-o-L0121}{101}--\Link{dirichlet-werke-I-bi-o-L0122}{102}&$m,\allowbreak{} n$&Corresponding representatives in 1 through $p-1$ whose product is congruent to a modulo p.\\[5.5pt]
\textcolor{Bronze}{V}\enspace \Link{dirichlet-werke-I-bi-o-L0122}{102}--\Link{dirichlet-werke-I-bi-o-L0123}{103}&$k$&A square root of the given residue a modulo p.\\[5.5pt]
\textcolor{Bronze}{VI}\enspace \Link{dirichlet-werke-I-bi-o-L0127}{107}--\Link{dirichlet-werke-I-bi-o-L0128}{108}&$p$&An odd prime. The concluding question concerns primes of the form 4n+3.\\[5.5pt]
\textcolor{Bronze}{VI}\enspace \Link{dirichlet-werke-I-bi-o-L0127}{107}--\Link{dirichlet-werke-I-bi-o-L0128}{108}&$1\pdot 2\Ddots{3}\frac{p-1}{2}$&Product of the integers from 1 to $(p-1)$/2. The last question asks which sign to use with this product.\\[5.5pt]
\textcolor{Bronze}{VII}\enspace \Link{dirichlet-werke-I-bi-o-L0131}{111}--\Link{dirichlet-werke-I-bi-o-L0132}{112}&$k,\allowbreak{}m,\allowbreak{}p$&Positive real parameters at the outset and their extensions in (2) and (3), with the stated restriction on real parts.\\[5.5pt]
\textcolor{Bronze}{VII}\enspace \Link{dirichlet-werke-I-bi-o-L0132}{112}&$\theta,\allowbreak{}l,\allowbreak{}x$&Real shift parameter, auxiliary real quantity and real integration variable in the passage to (3). The separate notation $l(\,\cdot\,)$ denotes the logarithm defined in the footnote.\\[5.5pt]
\textcolor{Bronze}{VII}\enspace \Link{dirichlet-werke-I-bi-o-L0132}{112}&$r,\allowbreak{}\varphi$&Positive modulus and the angle between $-\pi/2$ and $\pi/2$ in the footnote's logarithm convention.\\[5.5pt]
\textcolor{Bronze}{VII}\enspace \Link{dirichlet-werke-I-bi-o-L0132}{112}--\Link{dirichlet-werke-I-bi-o-L0133}{113}&$\alpha,\allowbreak{}b,\allowbreak{}c$&Positive real parameters $\alpha$ and c, and the quantity b of positive real part, in the respective applications of Laplace's formula.\\[5.5pt]
\textcolor{Bronze}{VII}\enspace \Link{dirichlet-werke-I-bi-o-L0134}{114}--\Link{dirichlet-werke-I-bi-o-L0136}{116}&$h,\allowbreak{}q$&Parameter with real part greater than unity and exponent parameter with positive real part in the logarithmic factors.\\[5.5pt]
\textcolor{Bronze}{VIII}\enspace \Link{dirichlet-werke-I-bi-o-L0141}{121}&$h,\allowbreak{}\beta,\allowbreak{}f(\beta),\allowbreak{}i$&Positive upper limit at most $\pi/2$, integration variable, function under the initial continuity and sign hypotheses, and positive growth parameter. The prose prints $\imath$ twice.\\[5.5pt]
\textcolor{Bronze}{VIII}\enspace \Link{dirichlet-werke-I-bi-o-L0141}{121}&$r,\allowbreak{}\nu$&Integer giving the last complete subinterval and index of a pair of successive subinterval integrals.\\[5.5pt]
\textcolor{Bronze}{VIII}\enspace \Link{dirichlet-werke-I-bi-o-L0143}{123}--\Link{dirichlet-werke-I-bi-o-L0144}{124}&$\varrho_\nu,\allowbreak{}K_\nu,\allowbreak{}k_\nu$&Intermediate value of the function, absolute value of the $\nu$-th kernel integral, and absolute value of its limiting kernel integral.\\[5.5pt]
\textcolor{Bronze}{VIII}\enspace \Link{dirichlet-werke-I-bi-o-L0144}{124}--\Link{dirichlet-werke-I-bi-o-L0145}{125}&$S_n,\allowbreak{}m,\allowbreak{}\omega,\allowbreak{}\omega'$&Alternating partial sum, fixed even truncation index, and positive arbitrarily small error bounds.\\[5.5pt]
\textcolor{Bronze}{VIII}\enspace \Link{dirichlet-werke-I-bi-o-L0147}{127}--\Link{dirichlet-werke-I-bi-o-L0148}{128}&$g,\allowbreak{}h,\allowbreak{}\varepsilon$&Lower and upper limits for the extended integral statement and positive infinitesimal used to express one-sided values.\\[5.5pt]
\textcolor{Bronze}{VIII}\enspace \Link{dirichlet-werke-I-bi-o-L0148}{128}--\Link{dirichlet-werke-I-bi-o-L0151}{131}&$\varphi(x),\allowbreak{}\alpha,\allowbreak{}\beta,\allowbreak{}n$&Function to be expanded, original integration variable, shifted variable in the two integrals of (9), and partial-sum index.\\[5.5pt]
\textcolor{Bronze}{VIII}\enspace \Link{dirichlet-werke-I-bi-o-L0149}{129}&$l,\allowbreak{}l',\allowbreak{}l'',\allowbreak{}l^{(\nu)}$&Ordered values of $\beta$ at discontinuities or extrema in the partition of the second integral.\\[5.5pt]
\textcolor{Bronze}{IX}\enspace \Link{dirichlet-werke-I-bi-o-L0155}{135}--\Link{dirichlet-werke-I-bi-o-L0156}{136}&$a,\allowbreak{}b,\allowbreak{}x,\allowbreak{}y,\allowbreak{}f(x)$&Endpoint abscissae, variable abscissa and its ordinate, and the function defining that ordinate.\\[5.5pt]
\textcolor{Bronze}{IX}\enspace \Link{dirichlet-werke-I-bi-o-L0156}{136}&$A,\allowbreak{}B,\allowbreak{}\alpha\gamma\beta,\allowbreak{}\delta$&Points on the axis, curve above or below the axis, and common subinterval length in the sum of rectangles.\\[5.5pt]
\textcolor{Bronze}{IX}\enspace \Link{dirichlet-werke-I-bi-o-L0157}{137}&$M,\allowbreak{}N,\allowbreak{}\varphi(x),\allowbreak{}F(x)$&Greatest and least values of $\varphi(x)$ in (8) and the multiplier $F(x)$, which keeps its sign.\\[5.5pt]
\textcolor{Bronze}{IX}\enspace \Link{dirichlet-werke-I-bi-o-L0158}{138}--\Link{dirichlet-werke-I-bi-o-L0159}{139}&$m,\allowbreak{}\vartheta,\allowbreak{}z$&Nonzero integer in (10), argument of the cosine series, and its finite sum.\\[5.5pt]
\textcolor{Bronze}{IX}\enspace \Link{dirichlet-werke-I-bi-o-L0159}{139}--\Link{dirichlet-werke-I-bi-o-L0166}{146}&$a_m,\allowbreak{}b_m$&Sine and cosine coefficients. Their definitions use the applicable interval and normalization on each page.\\[5.5pt]
\textcolor{Bronze}{IX}\enspace \Link{dirichlet-werke-I-bi-o-L0167}{147}--\Link{dirichlet-werke-I-bi-o-L0173}{153}&$k,\allowbreak{}\varrho_\nu,\allowbreak{}R_\nu,\allowbreak{}S$&Odd index 2n+1, absolute values of the unweighted and weighted subintegrals, and value of the full weighted integral.\\[5.5pt]
\textcolor{Bronze}{IX}\enspace \Link{dirichlet-werke-I-bi-o-L0168}{148}&$\varDelta$&Abbreviation for the integral $\int_0^\pi\sin\beta\,d\beta$, independent of k.\\[5.5pt]
\textcolor{Bronze}{IX}\enspace \Link{dirichlet-werke-I-bi-o-L0176}{156}--\Link{dirichlet-werke-I-bi-o-L0179}{159}&$\varphi(\beta-0),\allowbreak{}\varphi(\beta+0)$&Values at the left and right sides of a discontinuity, in the order of the ending and starting curve segments.\\[5.5pt]
\textcolor{Bronze}{X}\enspace \Link{dirichlet-werke-I-bi-o-L0183}{163}--\Link{dirichlet-werke-I-bi-o-L0184}{164}&$x,\allowbreak{}t,\allowbreak{}u,\allowbreak{}k$&Distance from the first end, time, temperature and coefficient set to unity in (1).\\[5.5pt]
\textcolor{Bronze}{X}\enspace \Link{dirichlet-werke-I-bi-o-L0183}{163}--\Link{dirichlet-werke-I-bi-o-L0185}{165}&$F(t),\allowbreak{}f(t),\allowbreak{}\varphi(x)$&First-end temperature, second-end temperature, and initial temperature profile. The end data remain distinct in (2).\\[5.5pt]
\textcolor{Bronze}{X}\enspace \Link{dirichlet-werke-I-bi-o-L0184}{164}--\Link{dirichlet-werke-I-bi-o-L0189}{169}&$v,\allowbreak{}v',\allowbreak{}v'',\allowbreak{}w,\allowbreak{}\chi(x)$&First-three-condition solution, its two parts, the homogeneous-end correction, and the initial trace of v.\\[5.5pt]
\textcolor{Bronze}{X}\enspace \Link{dirichlet-werke-I-bi-o-L0186}{166}--\Link{dirichlet-werke-I-bi-o-L0187}{167}&$\alpha,\allowbreak{}r,\allowbreak{}s,\allowbreak{}R,\allowbreak{}S$&Arbitrary parameter, functions in the trial solution, and their specializations with endpoint values specified before (5).\\[5.5pt]
\textcolor{Bronze}{X}\enspace \Link{dirichlet-werke-I-bi-o-L0187}{167}--\Link{dirichlet-werke-I-bi-o-L0191}{171}&$\psi(\alpha),\allowbreak{}\mu,\allowbreak{}i$&Arbitrary weight to be chosen, auxiliary integration variable, and positive integer sine index.\\[5.5pt]
\textcolor{Bronze}{X}\enspace \Link{dirichlet-werke-I-bi-o-L0189}{169}--\Link{dirichlet-werke-I-bi-o-L0192}{172}&$b_i,\allowbreak{}c_i$&Sine coefficients in the expansions of R and S, depending on $\alpha$.\\[5.5pt]
\textcolor{Bronze}{XI}\enspace \Link{dirichlet-werke-I-bi-o-L0195}{175}--\Link{dirichlet-werke-I-bi-o-L0196}{176}&$t+u\sqrt{-1};\allowbreak{}\ g+h\sqrt{-1}$&The general complex integer. The letters in each pair are real integer components.\\[5.5pt]
\textcolor{Bronze}{XI}\enspace \Link{dirichlet-werke-I-bi-o-L0196}{176}--\Link{dirichlet-werke-I-bi-o-L0198}{178}&$\pm1,\allowbreak{}\ \pm\sqrt{-1}$&The four factors permitted for every complex integer and excluded from nontrivial factorizations.\\[5.5pt]
\textcolor{Bronze}{XI}\enspace \Link{dirichlet-werke-I-bi-o-L0196}{176}--\Link{dirichlet-werke-I-bi-o-L0197}{177}&$c,\allowbreak{}d,\allowbreak{}e,\allowbreak{}f$&Components of factors in the conjugate-product argument.\\[5.5pt]
\textcolor{Bronze}{XI}\enspace \Link{dirichlet-werke-I-bi-o-L0196}{176}--\Link{dirichlet-werke-I-bi-o-L0201}{181}&$q$&Real prime of the first kind. The later systems and Legendre signs use q as the modulus.\\[5.5pt]
\textcolor{Bronze}{XI}\enspace \Link{dirichlet-werke-I-bi-o-L0197}{177}&$p=c^2+d^2$&A real prime divisor of the squared norm used to exhibit a complex factor.\\[5.5pt]
\textcolor{Bronze}{XI}\enspace \Link{dirichlet-werke-I-bi-o-L0198}{178}, \Link{dirichlet-werke-I-bi-o-L0202}{182}--\Link{dirichlet-werke-I-bi-o-L0208}{188}&$A+B\sqrt{-1};\allowbreak{}\ P=A^2+B^2$&Complex modulus, generally a prime of the second kind with B even in the later argument. P is its real prime norm.\\[5.5pt]
\textcolor{Bronze}{XI}\enspace \Link{dirichlet-werke-I-bi-o-L0198}{178}--\Link{dirichlet-werke-I-bi-o-L0203}{183}&$s;\allowbreak{}\ \varphi,\allowbreak{}\psi$&Real representative s modulo the complex modulus and integer coefficients of the auxiliary complex multiple.\\[5.5pt]
\textcolor{Bronze}{XI}\enspace \Link{dirichlet-werke-I-bi-o-L0198}{178}--\Link{dirichlet-werke-I-bi-o-L0205}{185}&$\alpha+\beta\sqrt{-1};\allowbreak{}\ \alpha'+\beta'\sqrt{-1}$&The complex number tested for residue status and a second one used in products.\\[5.5pt]
\textcolor{Bronze}{XI}\enspace \Link{dirichlet-werke-I-bi-o-L0199}{179}--\Link{dirichlet-werke-I-bi-o-L0200}{180}&$(k),\allowbreak{} K$&The set of $q^2-1$ representatives obtained by omitting the all-zero pair and the product of those representatives.\\[5.5pt]
\textcolor{Bronze}{XI}\enspace \Link{dirichlet-werke-I-bi-o-L0199}{179}--\Link{dirichlet-werke-I-bi-o-L0200}{180}&$r,\allowbreak{}s,\allowbreak{}r',\allowbreak{}s'$&Coordinates of paired representatives in the product congruence modulo q.\\[5.5pt]
\textcolor{Bronze}{XI}\enspace \Link{dirichlet-werke-I-bi-o-L0201}{181}--\Link{dirichlet-werke-I-bi-o-L0208}{188}&$\Dleg{M}{q}$&Legendre's barred round sign. The arguments and modulus follow the actual formulas.\\[5.5pt]
\textcolor{Bronze}{XI}\enspace \Link{dirichlet-werke-I-bi-o-L0205}{185}&$\varepsilon,\allowbreak{}\varepsilon'$&The residue signs for the two factors relative to the second-kind prime modulus.\\[5.5pt]
\textcolor{Bronze}{XI}\enspace \Link{dirichlet-werke-I-bi-o-L0207}{187}--\Link{dirichlet-werke-I-bi-o-L0208}{188}&$p=\alpha^2+\beta^2,\allowbreak{}\ P=A^2+B^2$&The distinct real norms of the first and second complex primes in the reciprocity proof.\\[5.5pt]
\textcolor{Bronze}{XII}\enspace \Link{dirichlet-werke-I-bi-o-L0211}{191}--\Link{dirichlet-werke-I-bi-o-L0212}{192}&$t,\allowbreak{}u,\allowbreak{}v$&Integers in the equation of degree 14, assumed relatively prime in pairs. The possible multiple of 7 is assigned to v.\\[5.5pt]
\textcolor{Bronze}{XII}\enspace \Link{dirichlet-werke-I-bi-o-L0211}{191}--\Link{dirichlet-werke-I-bi-o-L0212}{192}&$\delta$&A common factor scaled out of a presumed solution.\\[5.5pt]
\textcolor{Bronze}{XII}\enspace \Link{dirichlet-werke-I-bi-o-L0211}{191}--\Link{dirichlet-werke-I-bi-o-L0213}{193}&$\varphi,\allowbreak{}\psi$&Abbreviations for $t^2-u^2$ and $tu(t^4-t^2u^2+u^4)$, respectively.\\[5.5pt]
\textcolor{Bronze}{XII}\enspace \Link{dirichlet-werke-I-bi-o-L0212}{192}&$g,\allowbreak{}h$&Coefficients associated with the odd fourteenth power and its root $g^2+7h^2$.\\[5.5pt]
\textcolor{Bronze}{XII}\enspace \Link{dirichlet-werke-I-bi-o-L0212}{192}--\Link{dirichlet-werke-I-bi-o-L0214}{194}&$w,\allowbreak{}m,\allowbreak{}n$&After $v=7w$, the more general equation (5) uses m,n nonnegative in the factors $2^m$ and $7^{1+n}$.\\[5.5pt]
\textcolor{Bronze}{XII}\enspace \Link{dirichlet-werke-I-bi-o-L0213}{193}--\Link{dirichlet-werke-I-bi-o-L0214}{194}&$\chi$&Quotient defined by the relation $\varphi{}=7\chi{}$.\\[5.5pt]
\textcolor{Bronze}{XII}\enspace \Link{dirichlet-werke-I-bi-o-L0213}{193}--\Link{dirichlet-werke-I-bi-o-L0214}{194}&$r,\allowbreak{}s,\allowbreak{}R$&Coefficients in the conjugate powers involving the square root of $-7$ and the auxiliary expression R defined in p. 193, line 23.\\[5.5pt]
\textcolor{Bronze}{XII}\enspace \Link{dirichlet-werke-I-bi-o-L0214}{194}&$v',\allowbreak{} t',\allowbreak{} u',\allowbreak{} n',\allowbreak{} w'$&Parameters of the equation derived by descent. w' abbreviates the cube of v'.\\[5.5pt]
\textcolor{Bronze}{XIII}\enspace \Link{dirichlet-werke-I-bi-o-L0218}{198}--\Link{dirichlet-werke-I-bi-o-L0221}{201}&$c;\allowbreak{}g,\allowbreak{}h,\allowbreak{}k$&Signed coefficient c and parameters in the trinomial quadratic divisor, related by $gk-h^2=c$.\\[5.5pt]
\textcolor{Bronze}{XIII}\enspace \Link{dirichlet-werke-I-bi-o-L0222}{202}&$\Dleg{k}{p}$&Legendre sign for k indivisible by the odd prime p.\\[5.5pt]
\textcolor{Bronze}{XIII}\enspace \Link{dirichlet-werke-I-bi-o-L0222}{202}--\Link{dirichlet-werke-I-bi-o-L0227}{207}&$a,\allowbreak{}p,\allowbreak{}q$&Prime a of form 8n+1 and primes p,q of form 4n+1, with a a quadratic residue of each.\\[5.5pt]
\textcolor{Bronze}{XIII}\enspace \Link{dirichlet-werke-I-bi-o-L0223}{203}--\Link{dirichlet-werke-I-bi-o-L0233}{213}&$t,\allowbreak{}u$&Indeterminate integers in the quadratic form, or the chosen integer representations in the displayed equations.\\[5.5pt]
\textcolor{Bronze}{XIII}\enspace \Link{dirichlet-werke-I-bi-o-L0223}{203}--\Link{dirichlet-werke-I-bi-o-L0225}{205}, \Link{dirichlet-werke-I-bi-o-L0231}{211}--\Link{dirichlet-werke-I-bi-o-L0233}{213}&$g,\allowbreak{}g',\allowbreak{}g'';\allowbreak{}\ h,\allowbreak{}h',\allowbreak{}h''$&Odd prime factors of the indicated first and second entries after the powers of two are separated.\\[5.5pt]
\textcolor{Bronze}{XIII}\enspace \Link{dirichlet-werke-I-bi-o-L0223}{203}--\Link{dirichlet-werke-I-bi-o-L0224}{204}, \Link{dirichlet-werke-I-bi-o-L0231}{211}&$\alpha,\allowbreak{}\beta$&Exponents of 2 in the corresponding decompositions of t or u. Their use as form coefficients on p. 209 is separate.\\[5.5pt]
\textcolor{Bronze}{XIII}\enspace \Link{dirichlet-werke-I-bi-o-L0227}{207}--\Link{dirichlet-werke-I-bi-o-L0228}{208}, \Link{dirichlet-werke-I-bi-o-L0232}{212}, \Link{dirichlet-werke-I-bi-o-L0234}{214}&$\varepsilon,\allowbreak{}\varepsilon';\allowbreak{}\ \delta,\allowbreak{}\delta'$&Quarter-power signs for a modulo p and q, and for p and q modulo a, in the stated orders.\\[5.5pt]
\textcolor{Bronze}{XIII}\enspace \Link{dirichlet-werke-I-bi-o-L0229}{209}--\Link{dirichlet-werke-I-bi-o-L0230}{210}, \Link{dirichlet-werke-I-bi-o-L0236}{216}--\Link{dirichlet-werke-I-bi-o-L0238}{218}&$\alpha,\allowbreak{}\beta,\allowbreak{}\gamma$&Odd positive coefficients of the form $2\alpha{}t^2+2\beta{}tu+\gamma{}u^2$. In (14), the self-conjugate case has $\gamma{}=\alpha{}$.\\[5.5pt]
\textcolor{Bronze}{XIII}\enspace \Link{dirichlet-werke-I-bi-o-L0229}{209}&$\Deqgtr$&The custom printed relation with the equality bars above $>$, used in the coefficient inequalities.\\[5.5pt]
\textcolor{Bronze}{XIII}\enspace \Link{dirichlet-werke-I-bi-o-L0234}{214}--\Link{dirichlet-werke-I-bi-o-L0237}{217}&$\varrho$&The sign of the quarter-power of 2 modulo a.\\[5.5pt]
\textcolor{Bronze}{XIII}\enspace \Link{dirichlet-werke-I-bi-o-L0235}{215}--\Link{dirichlet-werke-I-bi-o-L0238}{218}&$\varphi,\allowbreak{}\psi$&Components of the representation of a as a sum of two squares, with $\psi{}$ even.\\[5.5pt]
\textcolor{Bronze}{XIII}\enspace \Link{dirichlet-werke-I-bi-o-L0236}{216}--\Link{dirichlet-werke-I-bi-o-L0237}{217}&$g,\allowbreak{}g',\allowbreak{}g'';\allowbreak{}\ h,\allowbreak{}h',\allowbreak{}h''$&The odd prime factors of $\alpha{}$ and $\beta{}$ in the self-conjugate test, respectively.\\[5.5pt]
\textcolor{Bronze}{XIV}\enspace \Link{dirichlet-werke-I-bi-o-L0242}{222}--\Link{dirichlet-werke-I-bi-o-L0243}{223}&$A;\allowbreak{}t,\allowbreak{}u$&Coefficient and two unknowns in Fermat's equation and its variant with right-hand side $-1$.\\[5.5pt]
\textcolor{Bronze}{XIV}\enspace \Link{dirichlet-werke-I-bi-o-L0243}{223}--\Link{dirichlet-werke-I-bi-o-L0244}{224}&$p,\allowbreak{}q$&The least chosen values satisfying (1), with the trivial pair excluded in the original statement.\\[5.5pt]
\textcolor{Bronze}{XIV}\enspace \Link{dirichlet-werke-I-bi-o-L0243}{223}--\Link{dirichlet-werke-I-bi-o-L0248}{228}&$M,\allowbreak{}N;\allowbreak{}r,\allowbreak{}s$&Factors of A and variables of the induced equations (2). The greatest common divisors giving M,N depend on the parity of p.\\[5.5pt]
\textcolor{Bronze}{XIV}\enspace \Link{dirichlet-werke-I-bi-o-L0245}{225}--\Link{dirichlet-werke-I-bi-o-L0250}{230}&$a,\allowbreak{}b$&Odd prime factors in the cases A=2a and A=ab, with separate congruence assumptions.\\[5.5pt]
\textcolor{Bronze}{XIV}\enspace \Link{dirichlet-werke-I-bi-o-L0246}{226}&$t=2^rgg'g''\Ddots{3}$&Here r denotes the exponent of 2 in t, distinct from the variable r in (2).\\[5.5pt]
\textcolor{Bronze}{XIV}\enspace \Link{dirichlet-werke-I-bi-o-L0247}{227}&$\varphi,\allowbreak{}\psi$&The two coordinates of the sum-of-two-squares representation of a. $\psi{}$ is even.\\[5.5pt]
\textcolor{Bronze}{XIV}\enspace \Link{dirichlet-werke-I-bi-o-L0249}{229}, \Link{dirichlet-werke-I-bi-o-L0251}{231}--\Link{dirichlet-werke-I-bi-o-L0253}{233}&$\nu,\allowbreak{}\mu$&Exponents of 2 in u and t in the stated branches. The exceptional bold $\nu{}$ in the prose on p. 232 is preserved.\\[5.5pt]
\textcolor{Bronze}{XIV}\enspace \Link{dirichlet-werke-I-bi-o-L0250}{230}&$\Dleg{k}{c}_4$&Quarter-power sign $\pm 1$ modulo a prime c of form 4n+1, only defined there when the ordinary Legendre sign is +1.\\[5.5pt]
\textcolor{Bronze}{XIV}\enspace \Link{dirichlet-werke-I-bi-o-L0251}{231}--\Link{dirichlet-werke-I-bi-o-L0254}{234}&$a,\allowbreak{}b,\allowbreak{}c$&Three prime factors of A, each of form 4n+1, with the displayed pairwise residue and biquadratic conditions.\\[5.5pt]
\textcolor{Bronze}{XIV}\enspace \Link{dirichlet-werke-I-bi-o-L0255}{235}--\Link{dirichlet-werke-I-bi-o-L0256}{236}&$P,\allowbreak{}Q;\allowbreak{}M',\allowbreak{}N';\allowbreak{}R,\allowbreak{}S$&A general solution of (10), the corresponding factors of A, and the unknowns of the induced equations (11) and (12).\\[5.5pt]
\textcolor{Bronze}{XIV}\enspace \Link{dirichlet-werke-I-bi-o-L0255}{235}--\Link{dirichlet-werke-I-bi-o-L0256}{236}&$n$&Integer exponent in the formula for P, treated separately for odd and even n.\\[5.5pt]
\textcolor{Bronze}{XV}\enspace \Link{dirichlet-werke-I-bi-o-L0259}{239}&$p,\allowbreak{}\ \mu$&Odd prime in the two forms given and integer parameter of those forms.\\[5.5pt]
\textcolor{Bronze}{XV}\enspace \Link{dirichlet-werke-I-bi-o-L0259}{239}&$\pi$&Half the circumference of a circle of radius 1.\\[5.5pt]
\textcolor{Bronze}{XV}\enspace \Link{dirichlet-werke-I-bi-o-L0261}{241}&$b,\allowbreak{}\ c$&Integration endpoints with the stated inequality involving pi/2. For the first limit the lower endpoint is zero.\\[5.5pt]
\textcolor{Bronze}{XV}\enspace \Link{dirichlet-werke-I-bi-o-L0261}{241}--\Link{dirichlet-werke-I-bi-o-L0264}{244}&$k$&Growing positive integer in the sine kernel.\\[5.5pt]
\textcolor{Bronze}{XV}\enspace \Link{dirichlet-werke-I-bi-o-L0262}{242}--\Link{dirichlet-werke-I-bi-o-L0264}{244}&$l$&Integer counting the full multiples of pi up to the upper endpoint c.\\[5.5pt]
\textcolor{Bronze}{XV}\enspace \Link{dirichlet-werke-I-bi-o-L0264}{244}--\Link{dirichlet-werke-I-bi-o-L0267}{247}&$a,\allowbreak{}\ b$&Values of the two improper integrals of cosine and sine of the square, respectively. Here b is the integral value.\\[5.5pt]
\textcolor{Bronze}{XV}\enspace \Link{dirichlet-werke-I-bi-o-L0265}{245}--\Link{dirichlet-werke-I-bi-o-L0272}{252}&$n,\allowbreak{}\ h$&Positive integer n and the index h of shifted intervals in the integrals.\\[5.5pt]
\textcolor{Bronze}{XV}\enspace \Link{dirichlet-werke-I-bi-o-L0268}{248}--\Link{dirichlet-werke-I-bi-o-L0269}{249}&$i$&Positive constant subsequently treated as an integer, then the index in the cosine expansion. The imaginary unit is written separately as a square root.\\[5.5pt]
\textcolor{Bronze}{XV}\enspace \Link{dirichlet-werke-I-bi-o-L0269}{249}&$b_i,\allowbreak{}\ F(\alpha)$&Coefficients independent of alpha and their finite or infinite cosine series.\\[5.5pt]
\textcolor{Bronze}{XV}\enspace \Link{dirichlet-werke-I-bi-o-L0269}{249}--\Link{dirichlet-werke-I-bi-o-L0272}{252}&$G,\allowbreak{}\ H$&Sums obtained from the cosine-series coefficients by using cosine and sine of the quadratic argument, respectively.\\[5.5pt]
\textcolor{Bronze}{XV}\enspace \Link{dirichlet-werke-I-bi-o-L0273}{253}--\Link{dirichlet-werke-I-bi-o-L0274}{254}&$a_s,\allowbreak{}\ b_s$&Remainders of nonzero squares and the complementary remainders modulo p, respectively.\\[5.5pt]
\textcolor{Bronze}{XV}\enspace \Link{dirichlet-werke-I-bi-o-L0274}{254}--\Link{dirichlet-werke-I-bi-o-L0276}{256}&$\delta,\allowbreak{}\ \varepsilon$&Signs for the residue status of q modulo p and of p modulo q, respectively.\\[5.5pt]
\textcolor{Bronze}{XVI}\enspace \Link{dirichlet-werke-I-bi-o-L0279}{259}&$s,\allowbreak{}\ t$&Cosine and sine sums respectively for primes in the two stated classes.\\[5.5pt]
\textcolor{Bronze}{XVI}\enspace \Link{dirichlet-werke-I-bi-o-L0280}{260}--\Link{dirichlet-werke-I-bi-o-L0287}{267}&$F(\alpha),\allowbreak{}\ c_i$&Original cosine series and its coefficients in (1). The same coefficients occur in the transformed series.\\[5.5pt]
\textcolor{Bronze}{XVI}\enspace \Link{dirichlet-werke-I-bi-o-L0281}{261}--\Link{dirichlet-werke-I-bi-o-L0282}{262}&$a,\allowbreak{}\ l$&General positive upper endpoint, with l pi its greatest included multiple of pi.\\[5.5pt]
\textcolor{Bronze}{XVI}\enspace \Link{dirichlet-werke-I-bi-o-L0283}{263}--\Link{dirichlet-werke-I-bi-o-L0287}{267}&$a,\allowbreak{}\ b$&Two improper integral values from the beginning of section 2, distinct from earlier endpoint symbols.\\[5.5pt]
\textcolor{Bronze}{XVI}\enspace \Link{dirichlet-werke-I-bi-o-L0284}{264}&$i,\allowbreak{}\ n,\allowbreak{}\ k$&i and n are positive constants treated as integers. k is the positive integer governing the finite truncation.\\[5.5pt]
\textcolor{Bronze}{XVI}\enspace \Link{dirichlet-werke-I-bi-o-L0284}{264}--\Link{dirichlet-werke-I-bi-o-L0287}{267}&$G,\allowbreak{}\ H$&Cosine and sine sums defined in (3).\\[5.5pt]
\textcolor{Bronze}{XVI}\enspace \Link{dirichlet-werke-I-bi-o-L0288}{268}--\Link{dirichlet-werke-I-bi-o-L0290}{270}&$p,\allowbreak{}\ q$&Odd primes in the final reciprocity deduction.\\[5.5pt]
\textcolor{Bronze}{XVI}\enspace \Link{dirichlet-werke-I-bi-o-L0289}{269}&$P$&Exponential sum with exponent depending on q and p.\\[5.5pt]
\textcolor{Bronze}{XVI}\enspace \Link{dirichlet-werke-I-bi-o-L0289}{269}--\Link{dirichlet-werke-I-bi-o-L0290}{270}&$\delta,\allowbreak{}\ \varepsilon$&Positive or negative unity according to residue or non-residue, for q modulo p and p modulo q respectively.\\[5.5pt]
\textcolor{Bronze}{XVII}\enspace \Link{dirichlet-werke-I-bi-o-L0293}{273}&$\Dleg{b}{a}$&Parenthesized fraction for the Eulerian integral of the first kind in (1).\\[5.5pt]
\textcolor{Bronze}{XVII}\enspace \Link{dirichlet-werke-I-bi-o-L0293}{273}&$\varGamma(a)$&Eulerian integral of the second kind. The domain stated is that the real part of a be positive.\\[5.5pt]
\textcolor{Bronze}{XVII}\enspace \Link{dirichlet-werke-I-bi-o-L0294}{274}--\Link{dirichlet-werke-I-bi-o-L0295}{275}&$\varGamma'(a)$&Derivative first appearing in (9) and defined explicitly on p. 275.\\[5.5pt]
\textcolor{Bronze}{XVII}\enspace \Link{dirichlet-werke-I-bi-o-L0294}{274}&$s$&Positive scaling constant in (7), later also a variable of integration.\\[5.5pt]
\textcolor{Bronze}{XVII}\enspace \Link{dirichlet-werke-I-bi-o-L0295}{275}&$S$&Sum of the logarithmic derivatives over the arguments in (11).\\[5.5pt]
\textcolor{Bronze}{XVII}\enspace \Link{dirichlet-werke-I-bi-o-L0296}{276}&$p,\allowbreak{}\ q$&Constants independent of a introduced in deriving the multiplication formula. Integration introduces q.\\[5.5pt]
\textcolor{Bronze}{XVII}\enspace \Link{dirichlet-werke-I-bi-o-L0297}{277}&$\varepsilon$&Positive lower cutoff for separating the two parts of (10).\\[5.5pt]
\textcolor{Bronze}{XVII}\enspace \Link{dirichlet-werke-I-bi-o-L0298}{278}&$a,\allowbreak{}\ b,\allowbreak{}\ c,\allowbreak{}\ k$&Positive constants in the final integral relation before the specialization c=0. z is a variable of integration.\\[5.5pt]
\textcolor{Bronze}{XVIII}\enspace \Link{dirichlet-werke-I-bi-o-L0301}{281}--\Link{dirichlet-werke-I-bi-o-L0302}{282}&$f(x),\allowbreak{}\ a$&Law of errors of observation, even in x, with errors bounded between minus a and plus a.\\[5.5pt]
\textcolor{Bronze}{XIX}\enspace \Link{dirichlet-werke-I-bi-o-L0305}{285}, \Link{dirichlet-werke-I-bi-o-L0309}{289}&$P_n$&Coefficient of the nth power of alpha in the stated reciprocal radical.\\[5.5pt]
\textcolor{Bronze}{XIX}\enspace \Link{dirichlet-werke-I-bi-o-L0305}{285}--\Link{dirichlet-werke-I-bi-o-L0306}{286}&$\theta,\allowbreak{}\ \varphi,\allowbreak{}\ \theta',\allowbreak{}\ \varphi'$&Evaluation angles and the independent integration angles, respectively.\\[5.5pt]
\textcolor{Bronze}{XIX}\enspace \Link{dirichlet-werke-I-bi-o-L0306}{286}&$X_n$&General term of the expansion, satisfying (c).\\[5.5pt]
\textcolor{Bronze}{XIX}\enspace \Link{dirichlet-werke-I-bi-o-L0308}{288}&$k$&Positive constant less than unity in the example of an unbounded derivative.\\[5.5pt]
\textcolor{Bronze}{XIX}\enspace \Link{dirichlet-werke-I-bi-o-L0309}{289}--\Link{dirichlet-werke-I-bi-o-L0312}{292}&$\gamma,\allowbreak{}\ \psi$&Angle in the argument of $P_n$ and auxiliary angle independent of it.\\[5.5pt]
\textcolor{Bronze}{XIX}\enspace \Link{dirichlet-werke-I-bi-o-L0311}{291}&$G,\allowbreak{}\ H$&Cosine and sine series with coefficients $P_n$. G contains $P_0$ and H does not.\\[5.5pt]
\textcolor{Bronze}{XIX}\enspace \Link{dirichlet-werke-I-bi-o-L0312}{292}--\Link{dirichlet-werke-I-bi-o-L0313}{293}&$Q_n,\allowbreak{}\ R_n$&The first and second integral expressions from the right-hand side of (3), with their displayed prefactors.\\[5.5pt]
\textcolor{Bronze}{XIX}\enspace \Link{dirichlet-werke-I-bi-o-L0315}{295}&$S,\allowbreak{}\ T,\allowbreak{}\ U$&Partial sum through degree n and its two contributions.\\[5.5pt]
\textcolor{Bronze}{XIX}\enspace \Link{dirichlet-werke-I-bi-o-L0315}{295}, \Link{dirichlet-werke-I-bi-o-L0321}{301}&$F(\gamma),\allowbreak{}\ F(\theta')$&Mean of f over the azimuth, with gamma or theta prime as the angular radius in the special case.\\[5.5pt]
\textcolor{Bronze}{XIX}\enspace \Link{dirichlet-werke-I-bi-o-L0316}{296}--\Link{dirichlet-werke-I-bi-o-L0320}{300}&$\varPi(\psi),\allowbreak{}\ \varTheta(\psi)$&Two auxiliary functions for the analysis of T and U, respectively.\\[5.5pt]
\textcolor{Bronze}{XIX}\enspace \Link{dirichlet-werke-I-bi-o-L0316}{296}--\Link{dirichlet-werke-I-bi-o-L0318}{298}&$M$&Largest absolute value of F used in the integral bounds.\\[5.5pt]
\textcolor{Bronze}{XIX}\enspace \Link{dirichlet-werke-I-bi-o-L0319}{299}&$r,\allowbreak{}\ s,\allowbreak{}\ g,\allowbreak{}\ h$&Two integrals in Theta and the extreme values of F on the short integration interval, respectively.\\[5.5pt]
\textcolor{Bronze}{XIX}\enspace \Link{dirichlet-werke-I-bi-o-L0325}{305}--\Link{dirichlet-werke-I-bi-o-L0326}{306}&$g,\allowbreak{}\ h,\allowbreak{}\ c,\allowbreak{}\ k$&Endpoints of the addition's integral, the point of an interior singularity, and the growing positive parameter, respectively.\\[5.5pt]
\textcolor{Bronze}{XIX}\enspace \Link{dirichlet-werke-I-bi-o-L0325}{305}--\Link{dirichlet-werke-I-bi-o-L0326}{306}&$F(\beta)$&Antiderivative integral of f from zero in the addition, distinct from the azimuthal mean in the memoir.\\[5.5pt]
\textcolor{Bronze}{XX}\enspace \Link{dirichlet-werke-I-bi-o-L0330}{310}&$p,\allowbreak{}\ q,\allowbreak{}\ \alpha,\allowbreak{}\ \mu$&Fixed odd prime, any other prime, primitive root modulo p, and stated index of q, respectively.\\[5.5pt]
\textcolor{Bronze}{XX}\enspace \Link{dirichlet-werke-I-bi-o-L0330}{310}&$a_0,\allowbreak{}\ a_1,\allowbreak{}\ldots,\allowbreak{}\ a_{p-2}$&Remainders associated with the successive powers of the primitive root.\\[5.5pt]
\textcolor{Bronze}{XX}\enspace \Link{dirichlet-werke-I-bi-o-L0330}{310}--\Link{dirichlet-werke-I-bi-o-L0331}{311}&$\omega$&A root of (1). It is chosen to generate the roots when they are listed by powers.\\[5.5pt]
\textcolor{Bronze}{XX}\enspace \Link{dirichlet-werke-I-bi-o-L0330}{310}--\Link{dirichlet-werke-I-bi-o-L0332}{312}&$s$&Real parameter initially greater than one and then decreasing to one.\\[5.5pt]
\textcolor{Bronze}{XX}\enspace \Link{dirichlet-werke-I-bi-o-L0331}{311}&$G_m,\allowbreak{}\ H_m$&Sum of negative s-th powers of primes in the specified progression and remainder contribution in the displayed logarithm expansion.\\[5.5pt]
\textcolor{Bronze}{XX}\enspace \Link{dirichlet-werke-I-bi-o-L0331}{311}&$L_0,\allowbreak{}\ldots,\allowbreak{}L_{p-2}$&Values of L corresponding to successive powers of the chosen root.\\[5.5pt]
\textcolor{Bronze}{XX}\enspace \Link{dirichlet-werke-I-bi-o-L0331}{311}--\Link{dirichlet-werke-I-bi-o-L0332}{312}&$A,\allowbreak{}\ B$&Sums of the quadratic residues and non-residues below p, respectively.\\[5.5pt]
\textcolor{Bronze}{XX}\enspace \Link{dirichlet-werke-I-bi-o-L0332}{312}&$g,\allowbreak{}\ h$&The least numbers in the stated Pell-type equation tied to the limiting value for the second prime class.\\[5.5pt]
\textcolor{Bronze}{XXI}\enspace \Link{dirichlet-werke-I-bi-o-L0336}{316}&$p,\allowbreak{}c$&Odd prime and chosen primitive root modulo it\\[5.5pt]
\textcolor{Bronze}{XXI}\enspace \Link{dirichlet-werke-I-bi-o-L0337}{317}&$\gamma_n$&Index of n with respect to the chosen primitive root\\[5.5pt]
\textcolor{Bronze}{XXI}\enspace \Link{dirichlet-werke-I-bi-o-L0338}{318}&$\omega$&Root of unity used in the product and series\\[5.5pt]
\textcolor{Bronze}{XXI}\enspace \Link{dirichlet-werke-I-bi-o-L0338}{318}&$L,\allowbreak{}L_0$&Corresponding product or series value, with subscript zero for the root 1\\[5.5pt]
\textcolor{Bronze}{XXI}\enspace \Link{dirichlet-werke-I-bi-o-L0339}{319}&$\varrho$&Positive real quantity in $s=1+\varrho$\\[5.5pt]
\textcolor{Bronze}{XXI}\enspace \Link{dirichlet-werke-I-bi-o-L0341}{321}&$a$&Common difference of the progression in the displayed estimate\\[5.5pt]
\textcolor{Bronze}{XXI}\enspace \Link{dirichlet-werke-I-bi-o-L0342}{322}&$L_0-\frac{p-1}{p}\cdot\frac1\varrho$&Quantity that remains finite as $\varrho$ becomes infinitely small\\[5.5pt]
\textcolor{Bronze}{XXI}\enspace \Link{dirichlet-werke-I-bi-o-L0355}{335}&$k$&Modulus formed from the prime powers in the factorization\\[5.5pt]
\textcolor{Bronze}{XXI}\enspace \Link{dirichlet-werke-I-bi-o-L0355}{335}&$\alpha_n,\allowbreak{}\beta_n,\allowbreak{}\gamma_n,\allowbreak{}\gamma'_n,\allowbreak{}\dots$&System of indices of n modulo the indicated prime powers\\[5.5pt]
\textcolor{Bronze}{XXI}\enspace \Link{dirichlet-werke-I-bi-o-L0357}{337}&$\theta,\allowbreak{}\varphi,\allowbreak{}\omega,\allowbreak{}\omega',\allowbreak{}\dots$&Roots in the combinations that define the series L\\[5.5pt]
\textcolor{Bronze}{XXI}\enspace \Link{dirichlet-werke-I-bi-o-L0357}{337}&$K$&Number of different series in the classification\\[5.5pt]
\textcolor{Bronze}{XXII}\enspace \Link{dirichlet-werke-I-bi-o-L0365}{345}&$p,\allowbreak{}t,\allowbreak{}u$&Positive nonsquare integer and unknowns of $t^2-pu^2=1$\\[5.5pt]
\textcolor{Bronze}{XXII}\enspace \Link{dirichlet-werke-I-bi-o-L0366}{346}&$p,\allowbreak{}m$&Odd prime in the binomial equation and exponent index of its roots\\[5.5pt]
\textcolor{Bronze}{XXII}\enspace \Link{dirichlet-werke-I-bi-o-L0366}{346}&$X,\allowbreak{}Y,\allowbreak{}Z$&Binomial quotient and the two integer-coefficient polynomials in its decomposition\\[5.5pt]
\textcolor{Bronze}{XXII}\enspace \Link{dirichlet-werke-I-bi-o-L0366}{346}&$g,\allowbreak{}h$&Integer values of Y,Z at x=1 in the first case\\[5.5pt]
\textcolor{Bronze}{XXII}\enspace \Link{dirichlet-werke-I-bi-o-L0367}{347}&$k$&Integer for which g=pk in the first case\\[5.5pt]
\textcolor{Bronze}{XXII}\enspace \Link{dirichlet-werke-I-bi-o-L0369}{349}&$g,\allowbreak{}h$&Real integer factors in the evaluations of Y,Z at $x=\sqrt{-1}$ in the second case\\[5.5pt]
\textcolor{Bronze}{XXIII}\enspace \Link{dirichlet-werke-I-bi-o-L0374}{354}&$b_n$&Number of divisors of n, including 1 and n\\[5.5pt]
\textcolor{Bronze}{XXIII}\enspace \Link{dirichlet-werke-I-bi-o-L0375}{355}&$\varrho,\allowbreak{}\alpha$&Series argument and the positive quantity in its exponential representation\\[5.5pt]
\textcolor{Bronze}{XXIII}\enspace \Link{dirichlet-werke-I-bi-o-L0375}{355}&$C$&Euler's constant, given to ten decimal places followed by dots\\[5.5pt]
\textcolor{Bronze}{XXIII}\enspace \Link{dirichlet-werke-I-bi-o-L0376}{356}&$b_1+b_2+\dots+b_n$&Divisor counts summed up to n\\[5.5pt]
\textcolor{Bronze}{XXIV}\enspace \Link{dirichlet-werke-I-bi-o-L0380}{360}&$q,\allowbreak{}f,\allowbreak{}g$&Prime $4\nu+3$ and the two kinds of other positive odd primes distinguished by the symbol with denominator q\\[5.5pt]
\textcolor{Bronze}{XXIV}\enspace \Link{dirichlet-werke-I-bi-o-L0381}{361}&$\mu$&Number of distinct prime divisors of m in the sum\\[5.5pt]
\textcolor{Bronze}{XXIV}\enspace \Link{dirichlet-werke-I-bi-o-L0382}{362}&$a,\allowbreak{}b,\allowbreak{}c$&Coefficients in the quadratic form $ax^2+2bxy+cy^2$\\[5.5pt]
\textcolor{Bronze}{XXIV}\enspace \Link{dirichlet-werke-I-bi-o-L0383}{363}&$a,\allowbreak{}b$&Quadratic residues and non-residues below q, reusing the letters from the coefficients\\[5.5pt]
\textcolor{Bronze}{XXIV}\enspace \Link{dirichlet-werke-I-bi-o-L0383}{363}&$h,\allowbreak{}S$&Number of forms in the selected class count and the series to be evaluated\\[5.5pt]
\textcolor{Bronze}{XXIV}\enspace \Link{dirichlet-werke-I-bi-o-L0385}{365}&$p$&Prime $4\nu+1$ for the second count\\[5.5pt]
\textcolor{Bronze}{XXIV}\enspace \Link{dirichlet-werke-I-bi-o-L0387}{367}&$A,\allowbreak{}A',\allowbreak{}A'',\allowbreak{}B,\allowbreak{}B',\allowbreak{}B''$&Counts of residues and non-residues in the three respective intervals\\[5.5pt]
\textcolor{Bronze}{XXIV}\enspace \Link{dirichlet-werke-I-bi-o-L0387}{367}&$k,\allowbreak{}l$&Numbers of forms in the two respective genera\\[5.5pt]
\textcolor{Bronze}{XXIV}\enspace \Link{dirichlet-werke-I-bi-o-L0389}{369}&$D$&Positive nonsquare determinant for the analysis of indefinite forms\\[5.5pt]
\textcolor{Bronze}{XXIV}\enspace \Link{dirichlet-werke-I-bi-o-L0389}{369}&$T,\allowbreak{}U$&Positive minimal solution of $T^2-DU^2=1$ in the stated situation\\[5.5pt]
\textcolor{Bronze}{XXIV}\enspace \Link{dirichlet-werke-I-bi-o-L0393}{373}&$f(n),\allowbreak{}\lambda$&Number of decompositions into two relatively prime factors and number of distinct prime divisors\\[5.5pt]
\textcolor{Bronze}{XXIV}\enspace \Link{dirichlet-werke-I-bi-o-L0393}{373}&$C,\allowbreak{}C'$&Euler's constant and the constant defined by the logarithmic series\\[5.5pt]
\textcolor{Bronze}{XXIV}\enspace \Link{dirichlet-werke-I-bi-o-L0393}{373}&$F(n)$&Number of genera belonging to determinant -n\\[5.5pt]
\textcolor{Bronze}{XXIV}\enspace \Link{dirichlet-werke-I-bi-o-L0394}{374}&$v$&Integer in the progressions 8v, 8v+4, 4v+2, 4v+1 and 4v+3.\\[5.5pt]
\textcolor{Bronze}{XXV}\enspace \Link{dirichlet-werke-I-bi-o-L0398}{378}&$x,\allowbreak{}y,\allowbreak{}z$&Coordinates of the attracting mass\\[5.5pt]
\textcolor{Bronze}{XXV}\enspace \Link{dirichlet-werke-I-bi-o-L0398}{378}&$a,\allowbreak{}b,\allowbreak{}c$&Coordinates of the point attracted\\[5.5pt]
\textcolor{Bronze}{XXV}\enspace \Link{dirichlet-werke-I-bi-o-L0398}{378}&$\alpha,\allowbreak{}\beta,\allowbreak{}\gamma$&Axis parameters in the ellipsoid inequality\\[5.5pt]
\textcolor{Bronze}{XXV}\enspace \Link{dirichlet-werke-I-bi-o-L0398}{378}&$\varrho,\allowbreak{}p$&Distance between the points and exponent in the assumed law of attraction\\[5.5pt]
\textcolor{Bronze}{XXV}\enspace \Link{dirichlet-werke-I-bi-o-L0398}{378}&$A,\allowbreak{}U$&Component parallel to the x-axis and product of three single integrals\\[5.5pt]
\textcolor{Bronze}{XXV}\enspace \Link{dirichlet-werke-I-bi-o-L0398}{378}&$q,\allowbreak{}r,\allowbreak{}\psi$&Constants and integration variable in the displayed Euler integral\\[5.5pt]
\textcolor{Bronze}{XXV}\enspace \Link{dirichlet-werke-I-bi-o-L0399}{379}&$s,\allowbreak{}\sigma$&Substitution variable and the sum of the three coordinate fractions in the exponent\\[5.5pt]
\textcolor{Bronze}{XXV}\enspace \Link{dirichlet-werke-I-bi-o-L0399}{379}&$\lambda$&Unique positive root of $\sigma=1$ for an exterior point\\[5.5pt]
\textcolor{Bronze}{XXV}\enspace \Link{dirichlet-werke-I-bi-o-L0400}{380}&$a,\allowbreak{}b,\allowbreak{}c,\allowbreak{}\dots;\allowbreak{}\,\allowbreak{}p,\allowbreak{}q,\allowbreak{}r,\allowbreak{}\dots;\allowbreak{}\,\allowbreak{}\alpha,\allowbreak{}\beta,\allowbreak{}\gamma,\allowbreak{}\dots$&Three lists of positive constants in the final generalized integral\\[5.5pt]
\textcolor{Bronze}{XXVI}\enspace \Link{dirichlet-werke-I-bi-o-L0404}{384}--\Link{dirichlet-werke-I-bi-o-L0408}{388}&$\alpha,\allowbreak{}\beta,\allowbreak{}\gamma$&Ellipsoid semiaxes along the coordinate axes.\\[5.5pt]
\textcolor{Bronze}{XXVI}\enspace \Link{dirichlet-werke-I-bi-o-L0405}{385}--\Link{dirichlet-werke-I-bi-o-L0409}{389}&$a,\allowbreak{}b,\allowbreak{}c. x,\allowbreak{}y,\allowbreak{}z$&Coordinates of the attracted point and of a variable point of the attracting mass, respectively. Their use changes in the general integral on p. 389.\\[5.5pt]
\textcolor{Bronze}{XXVI}\enspace \Link{dirichlet-werke-I-bi-o-L0405}{385}--\Link{dirichlet-werke-I-bi-o-L0408}{388}&$\varrho,\allowbreak{}p,\allowbreak{}A$&Distance between the two points, exponent in the law of attraction, and the x-component of attraction.\\[5.5pt]
\textcolor{Bronze}{XXVI}\enspace \Link{dirichlet-werke-I-bi-o-L0406}{386}--\Link{dirichlet-werke-I-bi-o-L0408}{388}&$\varphi,\allowbreak{}\psi,\allowbreak{}s$&Integration variables and the new variable defined by psi = phi/s.\\[5.5pt]
\textcolor{Bronze}{XXVI}\enspace \Link{dirichlet-werke-I-bi-o-L0407}{387}--\Link{dirichlet-werke-I-bi-o-L0408}{388}&$U,\allowbreak{}S,\allowbreak{}\sigma$&Product of three simple integrals. abbreviated expression in equation (2). unique positive s for which S=1 in the exterior case.\\[5.5pt]
\textcolor{Bronze}{XXVI}\enspace \Link{dirichlet-werke-I-bi-o-L0409}{389}--\Link{dirichlet-werke-I-bi-o-L0410}{390}&$S,\allowbreak{}T$&Positive-sum and negative-sum expressions under the denominator in the closing example, distinct from S in equation (2).\\[5.5pt]
\textcolor{Bronze}{XXVII}\enspace \Link{dirichlet-werke-I-bi-o-L0415}{395}--\Link{dirichlet-werke-I-bi-o-L0417}{397}&$P,\allowbreak{}P_\varepsilon,\allowbreak{}\varepsilon$&Original integrand, regularized integrand, and positive parameter approaching zero.\\[5.5pt]
\textcolor{Bronze}{XXVII}\enspace \Link{dirichlet-werke-I-bi-o-L0416}{396}--\Link{dirichlet-werke-I-bi-o-L0418}{398}&$k,\allowbreak{}a,\allowbreak{}b,\allowbreak{}\sigma$&Positive constants in the first example, with sigma the sum of the variables in its limiting condition.\\[5.5pt]
\textcolor{Bronze}{XXVII}\enspace \Link{dirichlet-werke-I-bi-o-L0420}{400}--\Link{dirichlet-werke-I-bi-o-L0423}{403}&$\varrho,\allowbreak{}\sigma,\allowbreak{}q,\allowbreak{}m$&Abbreviations for the positive affine expression and the signed bound, the proper fraction exponent in the limit, and the abbreviation $p+q-a-b-\cdots $.\\[5.5pt]
\textcolor{Bronze}{XXVII}\enspace \Link{dirichlet-werke-I-bi-o-L0421}{401}--\Link{dirichlet-werke-I-bi-o-L0424}{404}&$U,\allowbreak{}V,\allowbreak{}W$&Two multiple integrals on opposite sides of the boundary and the more general integral from which they are recovered.\\[5.5pt]
\textcolor{Bronze}{XXVII}\enspace \Link{dirichlet-werke-I-bi-o-L0422}{402}, \Link{dirichlet-werke-I-bi-o-L0425}{405}&$Q$&Product of simple integrals in each of two calculations, with distinct definitions.\\[5.5pt]
\textcolor{Bronze}{XXVII}\enspace \Link{dirichlet-werke-I-bi-o-L0424}{404}--\Link{dirichlet-werke-I-bi-o-L0428}{408}&$\varrho,\allowbreak{}p,\allowbreak{}A$&Distance, attraction-law exponent, and component along the axis of x counted positive in the direction of decreasing x.\\[5.5pt]
\textcolor{Bronze}{XXVII}\enspace \Link{dirichlet-werke-I-bi-o-L0427}{407}--\Link{dirichlet-werke-I-bi-o-L0428}{408}&$R,\allowbreak{}S,\allowbreak{}s_1$&Auxiliary complex expression whose real part is taken. rational function of s. root giving the exterior lower endpoint.\\[5.5pt]
\textcolor{Bronze}{XXVII}\enspace \Link{dirichlet-werke-I-bi-o-L0429}{409}--\Link{dirichlet-werke-I-bi-o-L0430}{410}&$dv,\allowbreak{}dv'$&Volume elements of the two masses.\\[5.5pt]
\textcolor{Bronze}{XXVIII}\enspace \Link{dirichlet-werke-I-bi-o-L0434}{414}--\Link{dirichlet-werke-I-bi-o-L0437}{417}&$k,\allowbreak{}\varrho$&Positive fixed shift in series (1) and the positive variable tending to zero.\\[5.5pt]
\textcolor{Bronze}{XXVIII}\enspace \Link{dirichlet-werke-I-bi-o-L0435}{415}--\Link{dirichlet-werke-I-bi-o-L0437}{417}&$l_n,\allowbreak{}f(t),\allowbreak{}c,\allowbreak{}\gamma,\allowbreak{}\psi(t),\allowbreak{}C$&Positive sequence, counting function, leading coefficient, error exponent below 1, bounded function, and its positive bound.\\[5.5pt]
\textcolor{Bronze}{XXVIII}\enspace \Link{dirichlet-werke-I-bi-o-L0436}{416}--\Link{dirichlet-werke-I-bi-o-L0437}{417}&$\delta,\allowbreak{}m,\allowbreak{}\varepsilon_m$&Partition exponent, index of the partial sums, and positive fraction in the expansion of the difference of powers.\\[5.5pt]
\textcolor{Bronze}{XXVIII}\enspace \Link{dirichlet-werke-I-bi-o-L0438}{418}&$a,\allowbreak{}b,\allowbreak{}\alpha,\allowbreak{}\beta,\allowbreak{}\sigma,\allowbreak{}F(\sigma)$&Lattice spacings and shifts, varying area, and number of lattice points inside the curve.\\[5.5pt]
\textcolor{Bronze}{XXVIII}\enspace \Link{dirichlet-werke-I-bi-o-L0439}{419}--\Link{dirichlet-werke-I-bi-o-L0441}{421}&$c_n,\allowbreak{}k,\allowbreak{}s,\allowbreak{}h$&Series coefficients, period length, real parameter, and multiplier for the finite initial segment of hk terms. The later h in \S\,6 counts forms.\\[5.5pt]
\textcolor{Bronze}{XXVIII}\enspace \Link{dirichlet-werke-I-bi-o-L0441}{421}--\Link{dirichlet-werke-I-bi-o-L0443}{423}&$\Dleg{k}{p},\allowbreak{}\Dleg{k}{P}$&Legendre's sign for a positive or negative odd prime, and the sign with composite odd denominator in Jacobi's extension.\\[5.5pt]
\textcolor{Bronze}{XXVIII}\enspace \Link{dirichlet-werke-I-bi-o-L0443}{423}--\Link{dirichlet-werke-I-bi-o-L0445}{425}&$a,\allowbreak{}b,\allowbreak{}c. D$&Coefficients in $ax^2+2bxy+cy^2$ and its determinant $b^2-ac$.\\[5.5pt]
\textcolor{Bronze}{XXVIII}\enspace \Link{dirichlet-werke-I-bi-o-L0446}{426}--\Link{dirichlet-werke-I-bi-o-L0449}{429}, \Link{dirichlet-werke-I-bi-o-L0463}{443}&$S^2,\allowbreak{}P,\allowbreak{}R$&Largest square dividing D, odd part of the signed squarefree quotient under $D=PS^2$ or $D=2PS^2$, and product of the other odd primes dividing D.\\[5.5pt]
\textcolor{Bronze}{XXVIII}\enspace \Link{dirichlet-werke-I-bi-o-L0446}{426}--\Link{dirichlet-werke-I-bi-o-L0449}{429}&$p,\allowbreak{}p',\allowbreak{}p''. r,\allowbreak{}r',\allowbreak{}r''$&Distinct odd prime factors of P and distinct odd prime factors of D not dividing P.\\[5.5pt]
\textcolor{Bronze}{XXVIII}\enspace \Link{dirichlet-werke-I-bi-o-L0448}{428}--\Link{dirichlet-werke-I-bi-o-L0449}{429}&$\lambda$&Number of expressions in the relevant horizontal row of the table of characters.\\[5.5pt]
\textcolor{Bronze}{XXVIII}\enspace \Link{dirichlet-werke-I-bi-o-L0449}{429}--\Link{dirichlet-werke-I-bi-o-L0453}{433}&$m,\allowbreak{}f,\allowbreak{}\mu,\allowbreak{}\omega$&Positive odd integer relatively prime to D, a prime divisor of m, number of its distinct prime factors, and 1 or 2 for the respective primitive orders.\\[5.5pt]
\textcolor{Bronze}{XXVIII}\enspace \Link{dirichlet-werke-I-bi-o-L0452}{432}--\Link{dirichlet-werke-I-bi-o-L0456}{436}&$t,\allowbreak{}u. T,\allowbreak{}U$&Solutions of $t^2-Du^2=\omega{}^2$ and the least positive pair used to generate them, with the trivial values excluded.\\[5.5pt]
\textcolor{Bronze}{XXVIII}\enspace \Link{dirichlet-werke-I-bi-o-L0453}{433}--\Link{dirichlet-werke-I-bi-o-L0455}{435}&$\alpha,\allowbreak{}\gamma$&Coordinates of an initial representation in a group, with alpha chosen positive.\\[5.5pt]
\textcolor{Bronze}{XXVIII}\enspace \Link{dirichlet-werke-I-bi-o-L0457}{437}--\Link{dirichlet-werke-I-bi-o-L0462}{442}&$D_1,\allowbreak{}\varDelta,\allowbreak{}\alpha,\allowbreak{}\gamma$&Absolute value of D, count of the positive integers up to $D_1$ relatively prime to D, and representatives of residue classes for x and y.\\[5.5pt]
\textcolor{Bronze}{XXVIII}\enspace \Link{dirichlet-werke-I-bi-o-L0462}{442}--\Link{dirichlet-werke-I-bi-o-L0463}{443}&$K,\allowbreak{}L,\allowbreak{}\theta,\allowbreak{}\eta$&Product of distinct positive odd primes, divisor of K, and independent signs in the vanishing lemma.\\[5.5pt]
\textcolor{Bronze}{XXVIII}\enspace \Link{dirichlet-werke-I-bi-o-L0463}{443}--\Link{dirichlet-werke-I-bi-o-L0468}{448}&$q,\allowbreak{}f,\allowbreak{}\delta,\allowbreak{}\varepsilon,\allowbreak{}\theta,\allowbreak{}\eta$&Prime in the initial products. prime q satisfying the selected condition. case-dependent signs and arbitrary signs, respectively.\\[5.5pt]
\textcolor{Bronze}{XXVIII}\enspace \Link{dirichlet-werke-I-bi-o-L0463}{443}--\Link{dirichlet-werke-I-bi-o-L0467}{447}&$P_1,\allowbreak{}P_2,\allowbreak{}R_1,\allowbreak{}R_2$&Factors in the chosen decompositions of P and R, allowing unity.\\[5.5pt]
\textcolor{Bronze}{XXVIII}\enspace \Link{dirichlet-werke-I-bi-o-L0468}{448}--\Link{dirichlet-werke-I-bi-o-L0475}{455}&$h$&Number of distinct forms of the determinant in the order under consideration.\\[5.5pt]
\textcolor{Bronze}{XXVIII}\enspace \Link{dirichlet-werke-I-bi-o-L0469}{449}--\Link{dirichlet-werke-I-bi-o-L0475}{455}&$\Dsum',\allowbreak{}\Dsum\nolimits'$&Restricted double summations. In the negative case see p. 449 or p. 452 for the relevant coprimality condition. in the positive case see p. 454 for the additional inequalities.\\[5.5pt]
\textcolor{Bronze}{XXVIII}\enspace \Link{dirichlet-werke-I-bi-o-L0470}{450}, \Link{dirichlet-werke-I-bi-o-L0475}{455}&$\sigma,\allowbreak{}\delta,\allowbreak{}\psi(\sigma)$&Level of a quadratic form in the lattice count, error exponent between 1/2 and 1, and bounded factor. The exponent delta is local and is not the case sign in \S\,6.\\[5.5pt]
\textcolor{Bronze}{XXVIII}\enspace \Link{dirichlet-werke-I-bi-o-L0475}{455}&$r,\allowbreak{}\varphi$&Polar radius and angle in the hyperbolic sector.\\[5.5pt]
\textcolor{Bronze}{XXVIII}\enspace \Link{dirichlet-werke-I-bi-o-L0476}{456}--\Link{dirichlet-werke-I-bi-o-L0478}{458}&$D,\allowbreak{}D_1$&Determinant and the distinct positive quantity used for negative determinants.\\[5.5pt]
\textcolor{Bronze}{XXVIII}\enspace \Link{dirichlet-werke-I-bi-o-L0476}{456}&$T,\allowbreak{}U$&Least positive solution components in (23) and (24), with right-hand sides 1 and 4 respectively.\\[5.5pt]
\textcolor{Bronze}{XXVIII}\enspace \Link{dirichlet-werke-I-bi-o-L0476}{456}--\Link{dirichlet-werke-I-bi-o-L0479}{459}&$h,\allowbreak{}H,\allowbreak{}H',\allowbreak{}h_\omega$&Total number of forms, then two counts for the two values of $\chi$, then the count in one genus.\\[5.5pt]
\textcolor{Bronze}{XXVIII}\enspace \Link{dirichlet-werke-I-bi-o-L0476}{456}--\Link{dirichlet-werke-I-bi-o-L0479}{459}&$\varphi,\allowbreak{}\psi,\allowbreak{}\chi$&The two families of genus conditions and the retained products defining the signs used to split the forms.\\[5.5pt]
\textcolor{Bronze}{XXVIII}\enspace \Link{dirichlet-werke-I-bi-o-L0478}{458}, \Link{dirichlet-werke-I-bi-o-L0482}{462}&$\varrho,\allowbreak{}\sigma_n,\allowbreak{}\tau_n$&Infinitely small positive increment of s and the coefficients of the single series, linked by $\tau_n=2\sigma_n$.\\[5.5pt]
\textcolor{Bronze}{XXVIII}\enspace \Link{dirichlet-werke-I-bi-o-L0486}{466}&$\omega$&Unity or two for forms of the first or the second kind, respectively.\\[5.5pt]
\textcolor{Bronze}{XXVIII}\enspace \Link{dirichlet-werke-I-bi-o-L0487}{467}--\Link{dirichlet-werke-I-bi-o-L0489}{469}&$\varphi(z),\allowbreak{}q$&An arbitrary function subject to series conditions, then the parameter in its exponential specialization.\\[5.5pt]
\textcolor{Bronze}{XXVIII}\enspace \Link{dirichlet-werke-I-bi-o-L0490}{470}--\Link{dirichlet-werke-I-bi-o-L0492}{472}&$h,\allowbreak{}h',\allowbreak{}T',\allowbreak{}U',\allowbreak{}D'$&Counts or minimal solution components for the cases being compared. The primed determinant enters the square-factor comparison.\\[5.5pt]
\textcolor{Bronze}{XXVIII}\enspace \Link{dirichlet-werke-I-bi-o-L0496}{476}--\Link{dirichlet-werke-I-bi-o-L0499}{479}&$\varphi(m,\allowbreak{}n),\allowbreak{}a,\allowbreak{}b$&Finite exponential sum, with the two sets of quadratic residues and non-residues in the prime case.\\[5.5pt]
\textcolor{Bronze}{XXVIII}\enspace \Link{dirichlet-werke-I-bi-o-L0499}{479}--\Link{dirichlet-werke-I-bi-o-L0509}{489}&$P,\allowbreak{}V,\allowbreak{}\delta,\allowbreak{}\varepsilon$&Positive odd squarefree number in \S\,10, common series, and its two sign parameters. Compare the earlier sign convention for P.\\[5.5pt]
\textcolor{Bronze}{XXVIII}\enspace \Link{dirichlet-werke-I-bi-o-L0501}{481}--\Link{dirichlet-werke-I-bi-o-L0506}{486}&$f(x),\allowbreak{}F(x),\allowbreak{}A_m$&Polynomial or finite-sum quantities used in the partial fraction calculations with the three different sets of roots.\\[5.5pt]
\textcolor{Bronze}{XXVIII}\enspace \Link{dirichlet-werke-I-bi-o-L0512}{492}--\Link{dirichlet-werke-I-bi-o-L0513}{493}&$a,\allowbreak{}b,\allowbreak{}A,\allowbreak{}B,\allowbreak{}A',\allowbreak{}B',\allowbreak{}A'',\allowbreak{}B''$&Subsets distinguished by a residue symbol and their counts in the specified intervals.\\[5.5pt]
\textcolor{Bronze}{XXVIII}\enspace \Link{dirichlet-werke-I-bi-o-L0514}{494}--\Link{dirichlet-werke-I-bi-o-L0516}{496}&$X,\allowbreak{}Y,\allowbreak{}Z,\allowbreak{}Y_1,\allowbreak{}Z_1$&Polynomial formed from the primitive roots, the two coefficient polynomials, and their values at unity.\\[5.5pt]
\textcolor{Bronze}{XXIX}\enspace \Link{dirichlet-werke-I-bi-o-L0519}{499}--\Link{dirichlet-werke-I-bi-o-L0520}{500}&$\varphi_1,\allowbreak{}\varphi_0,\allowbreak{}h,\allowbreak{}\lambda$&Generator, principal form, and size parameters satisfying $h=2\lambda+1$.\\[5.5pt]
\textcolor{Bronze}{XXIX}\enspace \Link{dirichlet-werke-I-bi-o-L0520}{500}--\Link{dirichlet-werke-I-bi-o-L0522}{502}&$f,\allowbreak{}g,\allowbreak{}\pm\gamma,\allowbreak{}t,\allowbreak{}\omega,\allowbreak{}L_t,\allowbreak{}G$&Two families of primes, the index of f, series parameter, angular step, right-hand side, and product over the second family.\\[5.5pt]
\textcolor{Bronze}{XXX}\enspace \Link{dirichlet-werke-I-bi-o-L0527}{507}, \Link{dirichlet-werke-I-bi-o-L0528}{508}&$t+u\sqrt{-1},\allowbreak{}an+b,\allowbreak{}D$&General complex integer, progression, and the real determinant of the exceptional case.\\[5.5pt]
\textcolor{Bronze}{XXXI}\enspace \Link{dirichlet-werke-I-bi-o-L0532}{512}--\Link{dirichlet-werke-I-bi-o-L0533}{513}&$N(m),\allowbreak{}\psi(m)$&Norm and the number of incongruent residues relatively prime to m.\\[5.5pt]
\textcolor{Bronze}{XXXI}\enspace \Link{dirichlet-werke-I-bi-o-L0532}{512}--\Link{dirichlet-werke-I-bi-o-L0533}{513}&$a,\allowbreak{}b,\allowbreak{}c;\allowbreak{}A,\allowbreak{}B,\allowbreak{}C$&Prime factors of the modulus and their respective norms.\\[5.5pt]
\textcolor{Bronze}{XXXI}\enspace \Link{dirichlet-werke-I-bi-o-L0534}{514}--\Link{dirichlet-werke-I-bi-o-L0535}{515}&$e,\allowbreak{}\mathfrak{a},\allowbreak{}\alpha_n$&Order for the modulus, a primitive root in the binomial-prime case, and the index assigned to n.\\[5.5pt]
\textcolor{Bronze}{XXXI}\enspace \Link{dirichlet-werke-I-bi-o-L0534}{514}&$k,\allowbreak{} l,\allowbreak{} e$&Modulus, integer under consideration and its exponent for that modulus.\\[5.5pt]
\textcolor{Bronze}{XXXI}\enspace \Link{dirichlet-werke-I-bi-o-L0536}{516}--\Link{dirichlet-werke-I-bi-o-L0540}{520}&$\mathfrak{b},\allowbreak{}\mathfrak{c},\allowbreak{}\beta_n,\allowbreak{}\gamma_n$&Two bases and the indices attached to their powers for the monomial-prime modulus.\\[5.5pt]
\textcolor{Bronze}{XXXI}\enspace \Link{dirichlet-werke-I-bi-o-L0540}{520}--\Link{dirichlet-werke-I-bi-o-L0543}{523}&$h,\allowbreak{}\delta_n,\allowbreak{}\varepsilon_n$&Exponent parameter in the power of 1+i, and the indices on -1+2i and 5.\\[5.5pt]
\textcolor{Bronze}{XXXI}\enspace \Link{dirichlet-werke-I-bi-o-L0542}{522}&$\lambda',\allowbreak{}\nu',\allowbreak{}\lambda,\allowbreak{}\nu$&Integer coordinates of two congruent complex numbers, used to retain the parity data in (7).\\[5.5pt]
\textcolor{Bronze}{XXXI}\enspace \Link{dirichlet-werke-I-bi-o-L0543}{523}--\Link{dirichlet-werke-I-bi-o-L0549}{529}&$k,\allowbreak{}l,\allowbreak{}l',\allowbreak{}n,\allowbreak{}q$&Modulus, designated representative and its inverse class representative, primary summation variable, and primary prime.\\[5.5pt]
\textcolor{Bronze}{XXXI}\enspace \Link{dirichlet-werke-I-bi-o-L0544}{524}--\Link{dirichlet-werke-I-bi-o-L0545}{525}&$\varOmega_n,\allowbreak{}\Dsum,\allowbreak{}S$&Product of powers of roots, sum over representatives or numbers, and separate sum over root combinations.\\[5.5pt]
\textcolor{Bronze}{XXXI}\enspace \Link{dirichlet-werke-I-bi-o-L0545}{525}--\Link{dirichlet-werke-I-bi-o-L0550}{530}&$L,\allowbreak{}W,\allowbreak{}\varrho$&Full series and its unweighted congruence-class partial series, with the limiting positive increment.\\[5.5pt]
\textcolor{Bronze}{XXXI}\enspace \Link{dirichlet-werke-I-bi-o-L0547}{527}--\Link{dirichlet-werke-I-bi-o-L0550}{530}&$A,\allowbreak{}A',\allowbreak{}F,\allowbreak{}\varPhi,\allowbreak{}\varPhi'$&Constants and real functions in the two alternative expansions (17).\\[5.5pt]
\textcolor{Bronze}{XXXI}\enspace \Link{dirichlet-werke-I-bi-o-L0551}{531}--\Link{dirichlet-werke-I-bi-o-L0552}{532}&$Q,\allowbreak{}V,\allowbreak{}\vartheta,\allowbreak{}\eta$&Two complementary products of primes and the final two root choices in the series of the second class.\\[5.5pt]
\textcolor{Bronze}{XXXII}\enspace \Link{dirichlet-werke-I-bi-o-L0558}{538}, \Link{dirichlet-werke-I-bi-o-L0585}{565}&$D$&Determinant, defined in \S\,10 for (a,b,c) as $b^2-ac$.\\[5.5pt]
\textcolor{Bronze}{XXXII}\enspace \Link{dirichlet-werke-I-bi-o-L0559}{539}--\Link{dirichlet-werke-I-bi-o-L0560}{540}&$i$&Imaginary unit. The paper also prints $\sqrt{-1}$.\\[5.5pt]
\textcolor{Bronze}{XXXII}\enspace \Link{dirichlet-werke-I-bi-o-L0559}{539}--\Link{dirichlet-werke-I-bi-o-L0560}{540}&$N$&Complex norm, the square of the modulus.\\[5.5pt]
\textcolor{Bronze}{XXXII}\enspace \Link{dirichlet-werke-I-bi-o-L0559}{539}--\Link{dirichlet-werke-I-bi-o-L0562}{542}&$i^\varrho$&A unit, the exponent ranging over four values in \S\,1.\\[5.5pt]
\textcolor{Bronze}{XXXII}\enspace \Link{dirichlet-werke-I-bi-o-L0560}{540}--\Link{dirichlet-werke-I-bi-o-L0561}{541}&$m,\allowbreak{}m_1,\allowbreak{}q,\allowbreak{}m_h$&Integers, quotient, and remainder sequence in the greatest common divisor argument.\\[5.5pt]
\textcolor{Bronze}{XXXII}\enspace \Link{dirichlet-werke-I-bi-o-L0561}{541}&$m_{h+1}$&Last nonzero remainder, representing the greatest common divisor up to an associate.\\[5.5pt]
\textcolor{Bronze}{XXXII}\enspace \Link{dirichlet-werke-I-bi-o-L0563}{543}--\Link{dirichlet-werke-I-bi-o-L0564}{544}&$p$&Norm of the binomial complex integer, and a real prime in the prime decomposition case.\\[5.5pt]
\textcolor{Bronze}{XXXII}\enspace \Link{dirichlet-werke-I-bi-o-L0565}{545}&$q$&Real prime of the form 4n+3 in the monomial-prime argument.\\[5.5pt]
\textcolor{Bronze}{XXXII}\enspace \Link{dirichlet-werke-I-bi-o-L0566}{546}--\Link{dirichlet-werke-I-bi-o-L0567}{547}&$h,\allowbreak{}p$&Positive greatest common divisor of the modulus components and its norm, respectively.\\[5.5pt]
\textcolor{Bronze}{XXXII}\enspace \Link{dirichlet-werke-I-bi-o-L0567}{547}&$\imath$&Dotless glyph in the modulus $a+b\imath$ at this one occurrence. The following $x+yi$ retains its dotted i.\\[5.5pt]
\textcolor{Bronze}{XXXII}\enspace \Link{dirichlet-werke-I-bi-o-L0569}{549}--\Link{dirichlet-werke-I-bi-o-L0570}{550}&$\psi(m)$&Number of residue representatives relatively prime to the modulus m.\\[5.5pt]
\textcolor{Bronze}{XXXII}\enspace \Link{dirichlet-werke-I-bi-o-L0570}{550}--\Link{dirichlet-werke-I-bi-o-L0572}{552}&$M,\allowbreak{}k,\allowbreak{}m$&In \S\,6, (M) labels the residue representatives excluding the multiple of m. The numerator is k, and the odd prime modulus is m.\\[5.5pt]
\textcolor{Bronze}{XXXII}\enspace \Link{dirichlet-werke-I-bi-o-L0571}{551}--\Link{dirichlet-werke-I-bi-o-L0583}{563}&$\Dsqleg{k}{m}$&Square-bracketed barred residue sign. Its lower entry is an odd prime initially, then a product of odd primes.\\[5.5pt]
\textcolor{Bronze}{XXXII}\enspace \Link{dirichlet-werke-I-bi-o-L0572}{552}--\Link{dirichlet-werke-I-bi-o-L0583}{563}&$\Dleg{k}{m}$&Round barred Legendre sign for real integers in the comparison. The extended sign also occurs.\\[5.5pt]
\textcolor{Bronze}{XXXII}\enspace \Link{dirichlet-werke-I-bi-o-L0574}{554}--\Link{dirichlet-werke-I-bi-o-L0577}{557}&$a+bi,\allowbreak{}\alpha+\beta i,\allowbreak{}p$&Complex prime modulus, numerator, and the real norm of a+bi, respectively.\\[5.5pt]
\textcolor{Bronze}{XXXII}\enspace \Link{dirichlet-werke-I-bi-o-L0578}{558}&$\varpi$&The temporary name for $\alpha^2+\beta^2$ in the proof of reciprocity.\\[5.5pt]
\textcolor{Bronze}{XXXII}\enspace \Link{dirichlet-werke-I-bi-o-L0578}{558}--\Link{dirichlet-werke-I-bi-o-L0579}{559}&$M$&Product $mm'm''\Ddots{3}$ serving as lower entry in the extended sign.\\[5.5pt]
\textcolor{Bronze}{XXXII}\enspace \Link{dirichlet-werke-I-bi-o-L0579}{559}--\Link{dirichlet-werke-I-bi-o-L0583}{563}&$A+Bi,\allowbreak{}P$&Odd complex modulus and its rational norm, with B even.\\[5.5pt]
\textcolor{Bronze}{XXXII}\enspace \Link{dirichlet-werke-I-bi-o-L0581}{561}&$\mathrm{a},\allowbreak{}\mathrm{a}'$&Upright letters for the real prime factors of the form 4n+3. The italic a below belongs to a binomial factor.\\[5.5pt]
\textcolor{Bronze}{XXXII}\enspace \Link{dirichlet-werke-I-bi-o-L0583}{563}&$L$&Real greatest common divisor of A and B.\\[5.5pt]
\textcolor{Bronze}{XXXII}\enspace \Link{dirichlet-werke-I-bi-o-L0583}{563}--\Link{dirichlet-werke-I-bi-o-L0584}{564}&$f,\allowbreak{}f',\allowbreak{}f'',\allowbreak{}\mu$&Distinct primary prime divisors of the modulus and their number.\\[5.5pt]
\textcolor{Bronze}{XXXII}\enspace \Link{dirichlet-werke-I-bi-o-L0585}{565}--\Link{dirichlet-werke-I-bi-o-L0588}{568}&$a,\allowbreak{}b,\allowbreak{}c,\allowbreak{}x,\allowbreak{}y$&First, middle and last coefficients, and first and second indeterminates, of the quadratic form.\\[5.5pt]
\textcolor{Bronze}{XXXII}\enspace \Link{dirichlet-werke-I-bi-o-L0586}{566}--\Link{dirichlet-werke-I-bi-o-L0588}{568}&$\alpha,\allowbreak{}\beta,\allowbreak{}\gamma,\allowbreak{}\delta,\allowbreak{}\varepsilon$&Entries of the substitution and its determinant sign in the proper/improper distinction.\\[5.5pt]
\textcolor{Bronze}{XXXII}\enspace \Link{dirichlet-werke-I-bi-o-L0589}{569}&$\sigma$&Greatest common divisor of a,b,c in the common-factor reduction.\\[5.5pt]
\textcolor{Bronze}{XXXII}\enspace \Link{dirichlet-werke-I-bi-o-L0589}{569}--\Link{dirichlet-werke-I-bi-o-L0593}{573}&$\omega$&Greatest common divisor of a,2b,c, distinguishing the three kinds of form.\\[5.5pt]
\textcolor{Bronze}{XXXII}\enspace \Link{dirichlet-werke-I-bi-o-L0590}{570}--\Link{dirichlet-werke-I-bi-o-L0594}{574}&$\lambda,\allowbreak{}\mu,\allowbreak{}\nu,\allowbreak{}\varrho$&Entries of a substitution carrying a form into itself.\\[5.5pt]
\textcolor{Bronze}{XXXII}\enspace \Link{dirichlet-werke-I-bi-o-L0592}{572}--\Link{dirichlet-werke-I-bi-o-L0593}{573}&$\varphi,\allowbreak{}\psi$&Rational coefficients used to parametrize the products of linear factors and solve the invariance condition.\\[5.5pt]
\textcolor{Bronze}{XXXII}\enspace \Link{dirichlet-werke-I-bi-o-L0594}{574}--\Link{dirichlet-werke-I-bi-o-L0598}{578}&$\omega$&Common divisor parameter in the equation $t^2-Du^2=\omega^2$.\\[5.5pt]
\textcolor{Bronze}{XXXII}\enspace \Link{dirichlet-werke-I-bi-o-L0595}{575}--\Link{dirichlet-werke-I-bi-o-L0598}{578}&$r,\allowbreak{}s,\allowbreak{}\varrho,\allowbreak{}\sigma$&Entries of the substitution from a representation, whose first column is the chosen relatively prime argument pair.\\[5.5pt]
\textcolor{Bronze}{XXXII}\enspace \Link{dirichlet-werke-I-bi-o-L0596}{576}--\Link{dirichlet-werke-I-bi-o-L0598}{578}&$m,\allowbreak{}n,\allowbreak{}z$&Represented integer, associated root of the congruence, and its indeterminate, respectively.\\[5.5pt]
\textcolor{Bronze}{XXXII}\enspace \Link{dirichlet-werke-I-bi-o-L0598}{578}--\Link{dirichlet-werke-I-bi-o-L0601}{581}&$a,\allowbreak{}A,\allowbreak{}x,\allowbreak{}y$&Given irrational complex number, arbitrary positive bound, and the pair of integers in the approximation lemma.\\[5.5pt]
\textcolor{Bronze}{XXXII}\enspace \Link{dirichlet-werke-I-bi-o-L0601}{581}--\Link{dirichlet-werke-I-bi-o-L0605}{585}&$t,\allowbreak{}u,\allowbreak{}T,\allowbreak{}U$&Solution of the indeterminate equation and the chosen fundamental solution.\\[5.5pt]
\textcolor{Bronze}{XXXII}\enspace \Link{dirichlet-werke-I-bi-o-L0603}{583}, \Link{dirichlet-werke-I-bi-o-L0606}{586}, \Link{dirichlet-werke-I-bi-o-L0608}{588}, \Link{dirichlet-werke-I-bi-o-L0634}{614}, \Link{dirichlet-werke-I-bi-o-L0636}{616}--\Link{dirichlet-werke-I-bi-o-L0637}{617}&$\tau,\allowbreak{} \upsilon$&The two entries in the expression with a square root. Section 19 refers back to the least positive integers in \S\,14. The reading of the second character is provisional.\\[5.5pt]
\textcolor{Bronze}{XXXII}\enspace \Link{dirichlet-werke-I-bi-o-L0604}{584}&$\varrho$&Temporary positive variable in the monotonicity comparison.\\[5.5pt]
\textcolor{Bronze}{XXXII}\enspace \Link{dirichlet-werke-I-bi-o-L0605}{585}--\Link{dirichlet-werke-I-bi-o-L0608}{588}&$\sigma$&The norm $N(T+U\sqrt{D})$ of the chosen fundamental expression, greater than unity.\\[5.5pt]
\textcolor{Bronze}{XXXII}\enspace \Link{dirichlet-werke-I-bi-o-L0606}{586}&$\tau,\allowbreak{}\upsilon$&An arbitrary given solution in the comparison with the powers of the fundamental expression.\\[5.5pt]
\textcolor{Bronze}{XXXII}\enspace \Link{dirichlet-werke-I-bi-o-L0607}{587}&$T_1,\allowbreak{}U_1$&Real components of the imaginary fundamental solution, with $T=T_1i$ and $U=U_1i$.\\[5.5pt]
\textcolor{Bronze}{XXXII}\enspace \Link{dirichlet-werke-I-bi-o-L0608}{588}&$\tau,\allowbreak{}\upsilon,\allowbreak{}\varkappa$&Least positive real solution and the exponent, 1 or 2 according as the corresponding equation with right-hand side -1 does or does not admit real solutions.\\[5.5pt]
\textcolor{Bronze}{XXXII}\enspace \Link{dirichlet-werke-I-bi-o-L0609}{589}--\Link{dirichlet-werke-I-bi-o-L0638}{618}&$D$&Determinant $b^2 - ac$ of a quadratic form in the local convention\\[5.5pt]
\textcolor{Bronze}{XXXII}\enspace \Link{dirichlet-werke-I-bi-o-L0609}{589}--\Link{dirichlet-werke-I-bi-o-L0613}{593}&$m$&Integer represented by a quadratic form\\[5.5pt]
\textcolor{Bronze}{XXXII}\enspace \Link{dirichlet-werke-I-bi-o-L0609}{589}--\Link{dirichlet-werke-I-bi-o-L0610}{590}&$T,\allowbreak{}U$&Parameters of the solution of $t^2 - Du^2 = 1$ used to generate the group\\[5.5pt]
\textcolor{Bronze}{XXXII}\enspace \Link{dirichlet-werke-I-bi-o-L0609}{589}&$A$&Norm of the expression attached to the initial representation\\[5.5pt]
\textcolor{Bronze}{XXXII}\enspace \Link{dirichlet-werke-I-bi-o-L0609}{589}--\Link{dirichlet-werke-I-bi-o-L0638}{618}&$\sigma$&Norm of $T+U\sqrt D$, greater than one\\[5.5pt]
\textcolor{Bronze}{XXXII}\enspace \Link{dirichlet-werke-I-bi-o-L0609}{589}--\Link{dirichlet-werke-I-bi-o-L0611}{591}&$k$&Arbitrary positive cutoff used to select two opposite representatives per group\\[5.5pt]
\textcolor{Bronze}{XXXII}\enspace \Link{dirichlet-werke-I-bi-o-L0612}{592}--\Link{dirichlet-werke-I-bi-o-L0637}{617}&$\varDelta$&The modulus (1+i)D\\[5.5pt]
\textcolor{Bronze}{XXXII}\enspace \Link{dirichlet-werke-I-bi-o-L0613}{593}--\Link{dirichlet-werke-I-bi-o-L0630}{610}&$\psi(\varDelta)$&Number of representatives modulo $\Delta{}$ that are relatively prime to $\Delta{}$\\[5.5pt]
\textcolor{Bronze}{XXXII}\enspace \Link{dirichlet-werke-I-bi-o-L0617}{597}--\Link{dirichlet-werke-I-bi-o-L0619}{599}&$l,\allowbreak{}\mu$&A specified root of $z^2 \equiv  D$ modulo m, and the number of distinct primary prime factors of m\\[5.5pt]
\textcolor{Bronze}{XXXII}\enspace \Link{dirichlet-werke-I-bi-o-L0618}{598}--\Link{dirichlet-werke-I-bi-o-L0619}{599}&$F$&Arbitrary function appearing under the sums\\[5.5pt]
\textcolor{Bronze}{XXXII}\enspace \Link{dirichlet-werke-I-bi-o-L0619}{599}--\Link{dirichlet-werke-I-bi-o-L0637}{617}&$s$&Exponent parameter initially greater than one\\[5.5pt]
\textcolor{Bronze}{XXXII}\enspace \Link{dirichlet-werke-I-bi-o-L0620}{600}&$\chi$&Coefficient of the series term before its expression by a barred symbol\\[5.5pt]
\textcolor{Bronze}{XXXII}\enspace \Link{dirichlet-werke-I-bi-o-L0622}{602}&$n,\allowbreak{}x,\allowbreak{}y,\allowbreak{}x',\allowbreak{}y'$&Change of variables x'=nx and y'=ny in combining the series\\[5.5pt]
\textcolor{Bronze}{XXXII}\enspace \Link{dirichlet-werke-I-bi-o-L0624}{604}--\Link{dirichlet-werke-I-bi-o-L0630}{610}&$z,\allowbreak{}Z,\allowbreak{}\zeta$&Positive threshold, count of terms or points, and spacing parameter after rescaling\\[5.5pt]
\textcolor{Bronze}{XXXII}\enspace \Link{dirichlet-werke-I-bi-o-L0625}{605}--\Link{dirichlet-werke-I-bi-o-L0629}{609}&$A$&Value of the fourfold integral and leading coefficient of Z in (11)\\[5.5pt]
\textcolor{Bronze}{XXXII}\enspace \Link{dirichlet-werke-I-bi-o-L0627}{607}--\Link{dirichlet-werke-I-bi-o-L0628}{608}&$\varrho,\allowbreak{}\varrho',\allowbreak{}\theta,\allowbreak{}\theta'$&Two pairs of polar coordinates, with the radial letters subsequently reused for their squares\\[5.5pt]
\textcolor{Bronze}{XXXII}\enspace \Link{dirichlet-werke-I-bi-o-L0628}{608}--\Link{dirichlet-werke-I-bi-o-L0636}{616}&$\varrho$&Positive parameter $s-1$ when taking the limit in the series argument\\[5.5pt]
\textcolor{Bronze}{XXXII}\enspace \Link{dirichlet-werke-I-bi-o-L0629}{609}--\Link{dirichlet-werke-I-bi-o-L0638}{618}&$H,\allowbreak{}h_1,\allowbreak{}h_2$&Number of complex classes and the numbers of real classes for the two indicated real determinants\\[5.5pt]
\textcolor{Bronze}{XXXII}\enspace \Link{dirichlet-werke-I-bi-o-L0631}{611}--\Link{dirichlet-werke-I-bi-o-L0632}{612}&$\chi,\allowbreak{}Q,\allowbreak{}V$&Factors of D in (14), with $\chi{}$ one of the four values in (15)\\[5.5pt]
\textcolor{Bronze}{XXXII}\enspace \Link{dirichlet-werke-I-bi-o-L0631}{611}--\Link{dirichlet-werke-I-bi-o-L0634}{614}&$\lambda,\allowbreak{}\nu$&Real and imaginary components of primary n, with their respective congruence forms\\[5.5pt]
\textcolor{Bronze}{XXXII}\enspace \Link{dirichlet-werke-I-bi-o-L0631}{611}--\Link{dirichlet-werke-I-bi-o-L0636}{616}&$\delta,\allowbreak{}\varepsilon$&Signs assigned to the four cases for $\chi{}$ in (16)\\[5.5pt]
\textcolor{Bronze}{XXXII}\enspace \Link{dirichlet-werke-I-bi-o-L0633}{613}--\Link{dirichlet-werke-I-bi-o-L0637}{617}&$P,\allowbreak{}P'$&Products of distinct positive odd primes for the two cases in \S\,19\\[5.5pt]
\textcolor{Bronze}{XXXII}\enspace \Link{dirichlet-werke-I-bi-o-L0634}{614}--\Link{dirichlet-werke-I-bi-o-L0638}{618}&$\varkappa$&Exponent from \S\,14. Its values 1 and 2 give the two final alternatives\\[5.5pt]
\textcolor{Bronze}{XXXIII}\enspace \Link{dirichlet-werke-I-bi-o-L0642}{622}--\Link{dirichlet-werke-I-bi-o-L0643}{623}&$\varphi(\alpha),\allowbreak{} F$&Linear expression at a root and product of its conjugate expressions\\[5.5pt]
\textcolor{Bronze}{XXXIII}\enspace \Link{dirichlet-werke-I-bi-o-L0642}{622}--\Link{dirichlet-werke-I-bi-o-L0643}{623}&$m$&Fixed integer on the right of (3) and the modulus in (4)\\[5.5pt]
\textcolor{Bronze}{XXXIII}\enspace \Link{dirichlet-werke-I-bi-o-L0642}{622}--\Link{dirichlet-werke-I-bi-o-L0643}{623}&$X,\allowbreak{}Y,\allowbreak{}\ldots,\allowbreak{}Z$&Polynomial coefficients in the numerator obtained after multiplying both terms of the fraction\\[5.5pt]
\textcolor{Bronze}{XXXIV}\enspace \Link{dirichlet-werke-I-bi-o-L0648}{628}--\Link{dirichlet-werke-I-bi-o-L0649}{629}&$D;\allowbreak{}T,\allowbreak{}U$&Determinant $b^2-ac$ and a solution pair for $t^2-Du^2=1$\\[5.5pt]
\textcolor{Bronze}{XXXIV}\enspace \Link{dirichlet-werke-I-bi-o-L0649}{629}--\Link{dirichlet-werke-I-bi-o-L0652}{632}&$\sigma$&Bound used to select one solution per group, with the specified sign in each application\\[5.5pt]
\textcolor{Bronze}{XXXIV}\enspace \Link{dirichlet-werke-I-bi-o-L0650}{630}--\Link{dirichlet-werke-I-bi-o-L0652}{632}&$F;\allowbreak{}\alpha,\allowbreak{}\beta,\allowbreak{}\gamma$&Cubic norm form and the roots of the irreducible cubic\\[5.5pt]
\textcolor{Bronze}{XXXIV}\enspace \Link{dirichlet-werke-I-bi-o-L0651}{631}--\Link{dirichlet-werke-I-bi-o-L0652}{632}&$T,\allowbreak{}U,\allowbreak{}V$&A solution of the cubic unit equation (7) used in (8)\\[5.5pt]
\textcolor{Bronze}{XXXV}\enspace \Link{dirichlet-werke-I-bi-o-L0655}{635}--\Link{dirichlet-werke-I-bi-o-L0657}{637}&$s$&Largest absolute value of $x_1,\ldots ,x_m$\\[5.5pt]
\textcolor{Bronze}{XXXV}\enspace \Link{dirichlet-werke-I-bi-o-L0656}{636}&$\delta,\allowbreak{}n$&Preassigned positive approximation threshold and positive integer chosen for the subdivision\\[5.5pt]
\textcolor{Bronze}{XXXV}\enspace \Link{dirichlet-werke-I-bi-o-L0657}{637}&$A,\allowbreak{}B,\allowbreak{}a$&Two constants depending on the coefficients and the exponent parameter in the simultaneous bounds\\[5.5pt]
\textcolor{Bronze}{XXXVI}\enspace \Link{dirichlet-werke-I-bi-o-L0661}{641}--\Link{dirichlet-werke-I-bi-o-L0663}{643}&$F(\omega);\allowbreak{}\varphi(\alpha)$&Irreducible equation in $\omega{}$ and the linear factor at the root $\alpha{}$\\[5.5pt]
\textcolor{Bronze}{XXXVI}\enspace \Link{dirichlet-werke-I-bi-o-L0662}{642}--\Link{dirichlet-werke-I-bi-o-L0664}{644}&$h$&Number of real roots plus number of conjugate pairs of nonreal roots\\[5.5pt]
\textcolor{Bronze}{XXXVI}\enspace \Link{dirichlet-werke-I-bi-o-L0662}{642}--\Link{dirichlet-werke-I-bi-o-L0663}{643}&$r$&Prescribed integer on the right of the general equation\\[5.5pt]
\textcolor{Bronze}{XXXVI}\enspace \Link{dirichlet-werke-I-bi-o-L0663}{643}--\Link{dirichlet-werke-I-bi-o-L0664}{644}&$a,\allowbreak{}b,\allowbreak{}\ldots,\allowbreak{}k;\allowbreak{}A_i,\allowbreak{}B_i,\allowbreak{}\ldots$&Values for real roots and products for conjugate pairs, and their logarithms for the indexed solutions\\[5.5pt]
\textcolor{Bronze}{XXXVI}\enspace \Link{dirichlet-werke-I-bi-o-L0663}{643}--\Link{dirichlet-werke-I-bi-o-L0664}{644}&$m_1,\allowbreak{}m_2,\allowbreak{}m_3$&Integer exponents in the independence test\\[5.5pt]
\textcolor{Bronze}{XXXVI}\enspace \Link{dirichlet-werke-I-bi-o-L0664}{644}&$F,\allowbreak{}G,\allowbreak{}H$&Coefficients in the expansion of the four-by-four determinant, independent of the fourth solution\\[5.5pt]
\end{longtable}\clearpage\endgroup